\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array}
\usepackage[letterpaper,textwidth=6.13in,textheight=8.60in,centering]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{intervaltheorem}{Interval corollary}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{inputthm}[theorem]{Input}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\newtheorem{assumption}[theorem]{Input}
\newtheorem{convention}[theorem]{Convention}
\newtheorem{fact}{Fact}[section]

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\eps}{\varepsilon}
\newcommand{\im}{\operatorname{im}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\up}{\operatorname{up}}
\newcommand{\cost}{\mathrm{c}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\cj}[1]{\overline{#1}}
\newcommand{\fr}[1]{\{#1\}}
\newcommand{\cg}{\operatorname{HK}}
\newcommand{\fA}{\mathfrak A}
\newcommand{\fT}{\mathfrak T}
\newcommand{\cC}{\mathcal C}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\word}{\mathrm{word}}
\newcommand{\chain}{\mathrm{chain}}
\newcommand{\parhead}[1]{\smallskip\noindent\emph{#1.}\ }
\allowdisplaybreaks[1]
\definecolor{ink}{HTML}{19374C}
\definecolor{deep}{HTML}{006F6A}
\definecolor{clay}{HTML}{994421}
\definecolor{pale}{HTML}{EFF6F5}
\newcommand{\linkedpart}[2]{\hyperref[#1]{#2}}
\newcommand{\papertitle}[1]{\clearpage\part{#1}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\poly}{K^{O(1)}}
\newcommand{\many}{K^{-O(1)}}
\newcommand{\defeq}{\coloneqq}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\HK}{\operatorname{HK}}
\newcommand{\KL}{\operatorname{D}}
\newcommand{\ent}{\mathsf H}

\newcommand{\dual}[1]{\widehat{#1}}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}
\newcommand{\aaa}{\mathfrak a}
\newcommand{\vv}{\mathfrak v}
\newcommand{\kk}{\mathfrak k}
\newcommand{\ttt}{\mathfrak t}
\newcommand{\nn}{\mathfrak n}

\newcommand{\cK}{\mathcal K}

\newcommand{\HH}{\operatorname{H}}
\newcommand{\MI}{\operatorname{I}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dens}{\operatorname{dens}}
\newcommand{\ip}[1]{\langle #1\rangle}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}

\newcommand{\Dc}{\mathsf D}
\newcommand{\Ac}{\mathsf A}
\newcommand{\Bc}{\mathsf B}
\newcommand{\Ec}{\mathsf E}
\newcommand{\Ball}{\mathbb B}
\newcommand{\one}{\mathbf 1}

\newcommand{\lin}{\operatorname{span}}

\newcommand{\fl}[1]{\lfloor #1\rfloor}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\tv}{\operatorname{TV}}
\newcommand{\sgn}{\operatorname{sgn}}

\title[Inverse theorems for cyclic Gowers norms]{Polynomial correlation and sharp dimension bounds\\ for cyclic Gowers norms}
\author[Andrew Kean Gao]{Andrew Kean Gao}

\date{December 21, 2026}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}%
  {\MakeUppercase{\authors}\par\nopagebreak
   {\normalfont\footnotesize\itshape Stanford University}}%
  {}{\PackageError{preamble}{Could not place the affiliation}{}}
\makeatother
\hypersetup{pdftitle={Polynomial correlation and sharp dimension bounds for cyclic Gowers norms},pdfauthor={Andrew Kean Gao},pdfsubject={Higher-order Fourier analysis}}
\newcommand{\nil}{\mathcal N}
\newcommand{\corr}{\operatorname{corr}}
\newcommand{\Hh}{\mathbb H}
\newcommand{\fp}[1]{\left\{#1\right\}}
\newcommand{\LL}{\mathcal L}
\newcommand{\ol}{\overline}
\begin{document}
\raggedbottom
\begin{abstract}
For every fixed $s\ge2$ the optimal dimension exponent in the inverse
theorem for the Gowers $U^s$ norm on finite cyclic groups is $s-2$.
Write $L=\log(2/\delta)$. Every $1$-bounded function of norm at
least $\delta$ has polynomial correlation with a periodic linear
nilsequence of dimension $O_s(L^{s-2})$, unit arithmetic heights
and Lipschitz bound depending only on $s$ and $\delta$.
No smaller exponent suffices even for nonperiodic polynomial orbits
of fixed degree with arbitrarily weak positive correlation depending
on $\delta$. The dimension exponent is also optimal on intervals.
We obtain polynomial correlation with a normalized Lipschitz test
in polylogarithmic dimension at every order. Through order four the
same test attains the optimal dimension exponent. For $U^3$ it uses
a product of $O(L)$ standard three-dimensional Heisenberg nilmanifolds.
For $U^4$ the bound is $O(L^2)$, by a separate formal proof.
A key input is a sharp rank theorem for sparse additive cubes over
finite abelian groups. We give a correlation--dimension tradeoff,
separate scalar bracket phases from Gaussian lattice tests, and reduce
the convex polynomial Freiman--Ruzsa conjecture over the integers
to sets of $O(\log(2K)\log\log(4K))$-bit integers for doubling at most
$K$. We also find five-term progressions in dense subsets of the primes
up to $X$ with common difference $p-1\le(\log X)^{20+o(1)}$, where $p$
is prime, and distinguish nilsystems from general distal systems in
a problem on multiple ergodic averages.
\end{abstract}
\maketitle

\section*{Two quantitative questions}
How many dimensions does a nilsequence need to detect arithmetic
structure, and how regular can one require the function on the
nilmanifold to be? Even in degree three the distinction matters.
Take a cubic phase in ten centred fractional parts in the family
of Theorem~\ref{D:thm:dim}. On a fixed nilmanifold of dimension $76$,
a fixed Lipschitz function on suitable periodic linear orbits detects
this phase with correlation at least $4^{-10}$. In dimension $75$ the
best correlation tends to zero as the period grows. The competing
orbits may be polynomial, even nonperiodic, with arbitrary fixed
bounds on degree, arithmetic height and Lipschitz norm.

The same phenomenon gives an obstruction at every order. Write
$L=\log_2(2/\delta)$. For a fixed integer $s\ge2$, consider functions
$f:\mathbb Z/N\mathbb Z\to\mathbb C$ bounded by one with
$\|f\|_{U^s}\ge\delta>0$. We seek a linear nilsequence
$x\mapsto F(g^x\Gamma)$ of degree at most $s-1$ with least orbit period $N$,
on a nilmanifold with unit bounds on the Lie structure constants and
the basic commutator coordinates. In both conclusions below,
\[
 \left|\mathbb E_{x\in\mathbb Z/N\mathbb Z}
 f(x)\overline{F(g^x\Gamma)}\right|\ge(\delta/2)^{C_s}.
\]
All constants are independent of the order $N$ of the group.
Conjugating $F$ interchanges the two correlation conventions.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Estimate & Dimension at most & Regularity\\
\midrule
A (Theorem~\ref{N:thm:main}) & $C_sL^{C_s}$ &
$\|F\|_\infty+\operatorname{Lip}(F)\le1$\\
B (Theorem~\ref{S:thm:main}(1)) & $C_sL^{s-2}$ &
$\|F\|_\infty\le1$, $\operatorname{Lip}(F)\le B_s(\delta)$\\
\bottomrule
\end{tabular}
\end{center}
In the second line $B_s$ is finite and no rate is asserted. The
dimension bound follows on using Theorem~\ref{R:thm:main} with $E=0$ to supply Input~\ref{S:inp:sharp-rank}. For $s\ge3$ the lower bound of
Theorem~\ref{D:thm:dim} gives optimality as in
Corollary~\ref{S:cor:optimal}. At $s=2$ a nonconstant character is orthogonal to constants. A circle suffices for detection with period dividing $N$, and a clock coordinate can enforce least period $N$.
One may replace a readout $F$ by $F/(1+B_s(\delta))$ to normalize
it, but the same divisor then enters the correlation estimate.
For $2\le s\le4$ one test attains both lines
(Section~\ref{scope}, \emph{Joint bounds through order four}).
Whether this holds for every $s\ge5$ remains open.
The \hyperref[N:sec:interval]{interval corollary} on
page~\pageref{N:sec:interval} gives both estimates and the matching
lower bound on $[N]$.

\subsection*{How the arguments fit together}
The two proofs use different features of additive cubes. The
normalized estimate begins with a graph of large Fourier coefficients
of derivatives. Sparse identities on that graph force agreement with a
nil-polynomial. Sampling by subset sums then puts many pairwise
independent observations on a single nilmanifold. The sharp dimension
estimate instead passes to Haar measure and projects to a quotient.
The key bound is on the dimension of this quotient, independently of
the original dimension and lattice.

Both arguments use the arithmetic of sparse cubes. For the normalized
estimate we need bounds on the size of the coefficients as well as on
the number of generators. For the dimension estimate we can discard
the size information, but the exponent in the rank bound must be exact.
Theorem~\ref{R:thm:main} selects a subset before the labels are chosen.
Theorems~\ref{R:thm:height} and~\ref{R:thm:metric} give the corresponding
integer and metric conclusions with their distinct bounds.

\paragraph{Guide to the proofs.}
Sections~\ref{N:sec:intro}--\ref{N:sec:sparse} treat normalization.
The construction in Sections~\ref{D:sec:dimension}--\ref{D:sec:phase}
explains the lower bound. Sections~\ref{S:sec:intro}--\ref{S:sec:cyclic}
give the matching upper bound, including a proof of the suspension
lemma used earlier. Sections~\ref{R:sec:intro}--\ref{R:sec:metriccubes}
give the common rank and coefficient estimates. The next two
sections supply the metric compression and integral network
estimates invoked in Section~\ref{N:sec:inputs}. Local parameter
conventions are restated where they change. In particular, $s$ in the
lower-bound construction denotes the degree, so the norm there is
$U^{s+1}$.

\subsection*{Further results}
Theorem~\ref{U3:thm:upper} realizes the normalized
third-order bound on a product of $O(L)$ ordinary Heisenberg
nilmanifolds. At the fourth order the joint estimate in
Section~\ref{scope} gives a single normalized witness in dimension
$O(L^2)$. The direct argument in Theorem~\ref{U4:thm:inverse}
explains the role of three-cube equations in a proof specific
to that order.

\paragraph{Which tests can detect the structure?}
A dimension bound does not specify the cost of describing a readout.
For every fixed $j\ge2$, Theorem~\ref{BR:thm:main} gives functions
on prime cyclic groups with $U^{j+1}$ norm $\delta$ for which
polynomial correlation with a scalar bracket phase of formal
degree $j$ requires $\Omega_j(L\log L)$ fractional parts.
Arbitrary nesting, real coefficients and individual interval cutoffs
are allowed. A Gaussian lattice test of rank $O_j(L)$ detects the
same functions with polynomial correlation. The distinction already
arises at $j=2$, where the normalized dimension bound is linear in $L$.

\paragraph{What volume must an integer model have?}
Theorem~\ref{FD:main} reduces the integer convex progression problem
to sets of bounded diameter in terms of the doubling constant.
Theorem~\ref{VN:thm:equivalence} expresses it using a nearest-point
rule for a general quadratic form. A variational construction
(Theorem~\ref{OP:main}) produces a lattice model with a global
Fourier bound. Question~\ref{OP:question} isolates an entropy sum
whose control would suffice for polynomial volume. A separate
inequality for Gaussian smoothing (Theorem~\ref{FI:main}) holds for
every finite law.

\paragraph{Correlation, primes and recurrence.}
Even for balanced signs on large prime cycles, a correlation guarantee
of $c_0\delta^a$ in the $U^k$ inverse problem forces
$d\gg_k c_0\delta^{a-2^{k-1}}$ for $k\ge3$
(Corollary~\ref{AP:T:cor:necessary}). In order four, for instance,
a guarantee of $\delta^{16/5}$ costs at least a constant times
$\delta^{-24/5}$ dimensions.

As an application of the normalized fourth-order theorem, sets of
primes up to $X$ of relative density at least
$\exp(-(\log\log\log X)^c)$ contain five-term arithmetic
progressions of common difference $p-1\le(\log X)^{20+o(1)}$,
with $p$ prime (Theorem~\ref{AP:P:thm:main}). This threshold
uses \cite{AP:P:OAI}. With \cite{AP:P:LSSz} the same conclusion
holds at the threshold with four iterated logarithms.
An independent construction shows that convergence of multiple
averages of every order on every nilsystem can coexist with failure of
weak convergence for double averages on a strictly ergodic distal
system (Theorem~\ref{AP:E:thm:main}).

\subsection*{Origins of the method}
The quantitative programme begins with Gowers's use of additive
quadruples in the frequency graph of a derivative
\cite{Gowers98,Gowers01}. Green and Tao's presentation
\cite[\S5]{GT3} makes this mechanism particularly transparent.
Green, Tao and Ziegler established the qualitative inverse theorem
on intervals in every order \cite{GTZ,GTZerr}. Their erratum
acknowledges the role of Leng, Sah and Sawhney in identifying and
repairing difficulties in that proof. Host and Kra's parallelepiped
structures \cite{HostKra} and the work of Antol\'in Camarena and
Szegedy \cite{ACS} underlie the nilspace approach. The cyclic argument
owes a particular debt to Manners's quantitative theory of approximate
polynomials and his periodic transfer \cite{M,Per}.

An important algebraic precedent is Green and Peluse's analysis of
intersections of random subspaces \cite[Proposition 3.1 and Lemma 3.3]{GP}.
Their treatment of matrix defects \cite[Lemmas 6.2, 7.1 and 7.2]{GP}
shows how comparison of several representations can remove dependence
on auxiliary variables. In Sections~\ref{R:sec:noise} and
\ref{R:sec:projection} the corresponding quantities are an information
cost in the presence of noise and the number of distinct observations
on a set of small doubling. Raghavan's variational argument
\cite[Definition 2.8 and Proposition 2.11]{Rag} is the starting
point for the growth estimate in metric compression.

\clearpage
\begingroup\small\tableofcontents\endgroup
\clearpage

\section{The normalized cyclic estimate}\label{N:sec:intro}

\subsection{The question in plain words}
A bounded function on a cyclic group can look random and still carry
hidden algebraic structure. Gowers norms detect such structure. For a
function $f$ on a finite abelian group and $s\ge1$,
\[
 \|f\|_{U^s}^{2^s}=\E_{x,h_1,\ldots,h_s}\prod_{\omega\in\{0,1\}^s}
 \mathcal C^{|\omega|}f(x+\omega\cdot h),
\]
where $\mathcal C$ is complex conjugation, $|\omega|=\omega_1+\cdots+
\omega_s$, $\omega\cdot h=\sum_i\omega_ih_i$ and all averages use
normalized counting measure. An \emph{inverse theorem} says that if
$\|f\|_{U^s}\ge\delta$ then $f$ correlates with a structured function. For
$s=2$ the structured functions are characters. For $s\ge3$ they are
nilsequences of degree $s-1$: functions $n\mapsto F(g^n\Gamma)$, where
$G/\Gamma$ is a nilmanifold, $g\in G$ and $F$ is a Lipschitz function.

The quantitative question is how strong the correlation must be and how
complicated the nilsequence must be. Complexity has three parts: the
dimension of $G$, the arithmetic size of its structure constants, and the
Lipschitz constant of $F$. A theorem is \emph{normalized} if it bounds the
supremum norm and the Lipschitz constant of $F$ together by one, so that
all of the strength is in the correlation. This paper proves a
normalized inverse theorem on every cyclic group in which the correlation
is polynomial in $\delta$, the dimension is polylogarithmic in $1/\delta$,
and the structure constants are as small as possible.

\subsection{The main theorem}
Write $C_N=\Z/N\Z$, $e(t)=\exp(2\pi it)$, and use logarithms to base two.

\begin{theorem}[Main theorem]\label{N:thm:main}
For every integer $s\ge2$ there is $C_s\ge1$ with the following
property. Let $N\ge1$, $0<\delta\le1$, and let $f:C_N\to\C$ satisfy
$|f|\le1$ and $\|f\|_{U^s}\ge\delta$. There are a connected and simply
connected nilpotent Lie group $G$ with a proper filtration of degree at
most $s-1$, an adapted Mal'cev basis of $G$ whose Lie structure constants
lie in $\{-1,0,1\}$ and for which the ordered coordinates of the
commutator of any two basis one-parameter subgroups at time one lie in
$\{-1,0,1\}$, the lattice $\Gamma$ of points with integer coordinates, an
element $g\in G$ with $g^N\in\Gamma$ and $g^n\notin\Gamma$ for $0<n<N$,
and a function $F:G/\Gamma\to\C$, such that
\begin{gather*}
 \dim G\le C_s\log(2/\delta)^{C_s},\qquad
 \|F\|_\infty+\max\bigl(\Lip_\word(F),\Lip_\chain(F)\bigr)\le1,\\
 \Bigl|\E_{n\in C_N}f(n)F(g^n\Gamma)\Bigr|\ge(\delta/2)^{C_s}.
\end{gather*}
\end{theorem}

\parhead{Reading the conclusion}
\begin{enumerate}
\item The correlation $(\delta/2)^{C_s}$ is polynomial in $\delta$, and
the dimension $C_s\log(2/\delta)^{C_s}$ is polylogarithmic in $1/\delta$.
The exponent $C_s$ depends on $s$, and it must grow with $s$: by a
construction of Theorem~\ref{D:thm:dim}, the dimension cannot in general be
smaller than $c_s\log(1/\delta)^{s-2}$. We make no claim about the optimal exponent under this normalization.
\item The orbit $n\mapsto g^n\Gamma$ is linear and has least period $N$,
so $n\mapsto F(g^n\Gamma)$ is a function on $C_N$.
\item The basis is a Mal'cev basis of rationality one adapted to the
filtration in the sense of Leng, Sah and Sawhney
\cite[Definitions 3.3 and 3.5]{LSS}, and an explicit presentation of
complexity one in the sense of Manners \cite[Definition C.5]{M}. The
chain metric is that of \cite[Definition 3.4]{LSS} and the word metric
that of \cite[Definition C.18]{M}; they are recalled in
Section~\ref{N:sec:coord}. In the notation of \cite{LSS} the normalization
reads $\|F\|_{\Lip}\le1$.
\item The constant $C_s$ does not depend on $N$; in particular the
theorem holds for composite $N$ and for small $N$.
\end{enumerate}

\subsection{Normalized and unnormalized statements}
The three quantitative parameters interact through a simple rescaling. If
$F$ is one-bounded with Lipschitz constant $B$, then $F/(1+B)$ is
normalized, and its correlation is smaller by the factor $1+B$. So a
theorem giving polynomial correlation with a test of Lipschitz constant
$B(\delta)$ gives a normalized theorem with correlation
$(\delta/2)^{C}/(1+B(\delta))$, which is polynomial only if $B(\delta)$ is.
Conversely the Lipschitz constant cannot be ignored: every one-bounded $f$
on $C_N$ is $n\mapsto F(n/N)$ for a function $F$ on the circle with
Lipschitz constant at most $2N$.

Two estimates clarify the tradeoff.
\begin{itemize}
\item \emph{Polynomial correlation without quantified complexity.} By
the work of Candela and Szegedy \cite[Theorem 1.6]{CS} and of Candela,
Gonz\'alez-S\'anchez and Szegedy \cite[\S5]{CGS}, every one-bounded $f$ on
$C_N$ with $\|f\|_{U^s}\ge\delta$ has correlation at least
$\delta^{2^s}/4$ with a nilsequence given by a polynomial orbit of
degree at most $s-1$ on a member of a finite family of nilmanifolds
depending only on $s$ and $\delta$. The dimension, structure constants
and Lipschitz constant are bounded but unquantified. See
Section~\ref{S:subsec:earlier} for this deduction.
\item \emph{Optimal dimension with an unquantified Lipschitz bound.}
Theorem~\ref{S:thm:main}(1), using the sharp
rank estimate of Theorem~\ref{R:thm:main}, gives polynomial correlation in dimension
$O_s(\log(2/\delta)^{s-2})$ with unit structure constants. Its Lipschitz
bound is a finite function of $s$ and $\delta$ obtained by compactness.
\end{itemize}
Theorem~\ref{N:thm:main} gives polynomial correlation with a normalized
test in polylogarithmic dimension. The witnesses for the two dimension
bounds may differ. We use the suspension construction of Lemma~\ref{S:lem:suspension}. We avoid the ineffective regularity step.
For $s=3$ and $s=4$ the companion drafts \cite{PrivU3,PrivU4} prove
normalized theorems by arguments specific to those orders. Here we use
several general tools from \cite{PrivU4}, listed in
Section~\ref{N:subsec:inputs}.

The formal scope and the conventions for comparison with Lean are
given in Section~\ref{scope}.

\subsection{What was known}\label{N:subsec:known}
Green, Tao and Ziegler proved the inverse theorem for intervals in every
order, without bounds \cite{GTZ,GTZerr}. Szegedy developed the nilspace approach
\cite{Sz}, and Candela and Szegedy proved regularity and inverse theorems
for compact nilspaces that are inverse limits of finite-rank coset
nilspaces, including compact abelian groups under their second-countability
convention \cite{CS}. Candela,
Gonz\'alez-S\'anchez and Szegedy proved the Jamneshan--Tao conjecture
\cite{CGS}. Manners gave the first quantitative bounds in all orders on
cyclic groups of prime order \cite[Theorem 1.1.2]{M}, with dimension
$O_s(\delta^{-O_s(1)})$, and the correlation and the other parameters
bounded exponentially in a power of $1/\delta$ for $s\le4$ and double
exponentially for $s\ge5$ (in our indexing); he also developed the
periodic transfer to all cyclic groups \cite{Per}. For $U^4$ on cyclic
groups, Leng \cite[Theorem 4]{Leng} gave quasipolynomial correlation and
polylogarithmic dimension with a $1$-Lipschitz test. That conclusion is
on representatives $[N]$ and does not require the orbit to be periodic.
Leng, Sah and Sawhney
\cite[Theorem 1.2]{LSS} proved quasipolynomial bounds on intervals in every
order: dimension $\log(1/\delta)^{O_s(1)}$, and correlation, complexity and
Lipschitz constant controlled by $\exp(\log(1/\delta)^{O_s(1)})$.
Their proof draws on Leng's efficient equidistribution
theory \cite{LengGeneral,Leng}, in particular
\cite[Theorem 4 in version 5]{LengGeneral} as used in
\cite[Theorem 5.2]{LSS}.
The \hyperref[N:sec:interval]{interval corollary} below puts both
of our estimates in the same interval convention.

For the periodic prime-order fourth-norm estimate see also
\cite[Theorem C.3]{LSSfive}. The earlier bounded-rank result
\cite[Theorem 1.3]{JTk} already covers cyclic groups in the qualitative
setting.

Over finite fields the picture is different. Green and Peluse \cite{GP}
prove a polynomial inverse theorem for $U^4(\mathbf F_p^n)$ with exponents
depending on $p$. Mili\'cevi\'c proved quasipolynomial bounds for
$U^k(\mathbf F_p^n)$ in high characteristic \cite{AlPol} and developed an
inverse theory for $U^4$ covering finite abelian groups of order coprime
to six and groups $(\Z/2^d\Z)^n$ \cite[Theorems 1.2 and 1.3]{MilGen}.
Arisan \cite{Arisan} proposes polynomial inverse bounds over
$\mathbf F_p^n$ for every fixed prime and order, an anonymous manuscript
\cite{HexPrime} proposes polynomial bounds over prime fields of high
characteristic, and Schwarzmaier \cite{ZenSch} presents an AI-generated
argument with a Lean formalization for $U^5(\mathbf F_p^n)$. We do not invoke these finite-field inverse theorems. The random-subspace and matrix comparisons have the precedents described in the introduction.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}L{3.25cm}L{1.70cm}L{2.65cm}L{2.05cm}L{4.34cm}@{}}
\toprule
Source & Domain & Correlation & Dimension & Other conclusions\\
\midrule
Green, Tao and Ziegler \cite{GTZ,GTZerr} & $[N]$ & $c_s(\delta)>0$
 & finite & finite family of nilmanifolds at each threshold\\
\addlinespace
Manners \cite[Thm.~1.1.2]{M} & $C_p$, $p$ prime & $\exp(-\delta^{-O(1)})$
 for $s\le4$, double exponential for $s\ge5$ & $\delta^{-O(1)}$
 & other parameters bounded like the reciprocal correlation\\
\addlinespace
Leng, Sah and Sawhney \cite[Thm.~1.2]{LSS} & $[N]$ & $\exp(-L^{O(1)})$
 & $L^{O(1)}$ & complexity and Lipschitz constant at most $\exp(L^{O(1)})$\\
\addlinespace
Deduction from \cite{CS,CGS} in Section~\ref{S:subsec:earlier}
 & $C_N$ & $\delta^{2^s}/4$ & unquantified
 & finite family of nilmanifolds at each threshold\\
\midrule
Normalized estimate (Thm.~\ref{N:thm:main}) & $C_N$, $[N]$ & $(\delta/2)^{C}$
 & $CL^C$ & unit arithmetic heights, normalized test\\
\addlinespace
Sharp dimension (Thm.~\ref{S:thm:main}(1)) & $C_N$, $[N]$ & $(\delta/2)^{C}$
 & $O_s(L^{s-2})$ & unit arithmetic heights, finite Lipschitz bound $B_s(\delta)$\\
\bottomrule
\end{tabular}
\medskip
\caption{Inverse theorems for $U^s$, with $L=\log_2(2/\delta)$.
Constants and exponents may depend on $s$. The last two rows
use the interval corollary on page~\pageref{N:sec:interval} and may
have different witnesses. Their linear orbits have least period $N$
on $C_N$ and $8N$ for the extension from $[N]$.}\label{N:tab:known}
\end{table}

\parhead{Reading the comparison}
For intervals, Leng, Sah and Sawhney control the dimension by a
power of $L=\log_2(2/\delta)$. Theorem~\ref{N:thm:main} retains
this form of dimension bound and replaces a correlation guarantee
of the form $\exp(-L^{O_s(1)})$ by $2^{-C_sL}$, with a normalized
test. Theorem~\ref{S:thm:main}(1) answers a different question.
If the regularity bound is allowed to be any finite function of the
threshold, the smallest possible power of $L$ is exactly $s-2$.
The next argument places both statements on the same domain.

\clearpage
\subsection*{The interval case}\label{N:sec:interval}
Write $[N]=\{1,\ldots,N\}$. For any interval $I$ of
$N$ consecutive integers, let $\widetilde f$
be the extension of $f:I\to\C$ by zero to $C_M$ via reduction modulo
$M$. We use the convention of Green, Tao and Ziegler \cite[p.~2]{GTZ}
and Leng, Sah and Sawhney \cite[Definition~1.1]{LSS},
\[
  \|f\|_{U^s(I)}
  =\frac{\|\widetilde f\|_{U^s(C_M)}}{\|\ind_I\|_{U^s(C_M)}}.
\]
As Green and Tao observe in \cite[Appendix~B, Lemma~B.5]{GTlinear},
any $M\ge2N$ gives the same ratio. Indeed, each directed
edge of a cube in $I$ has a unique difference in $[-N+1,N-1]$ lifting
its residue. Parallel edges therefore have equal integer differences.
This identifies cubes supported in $I$ with integer cubes, and the
two averages have the same factor $M^{-(s+1)}$, which cancels.
In particular we may take $M=8N$ in every order.

\begin{intervaltheorem}
Let $s\ge2$, $0<\delta\le1$, $L=\log_2(2/\delta)$, and let
$f:I\to\C$ be $1$-bounded with $\|f\|_{U^s(I)}\ge\delta$.
Each of the following bounds is possible for a linear nilsequence
of degree at most $s-1$ with the unit arithmetic bounds of
Theorem~\ref{N:thm:main}, least orbit period $8N$ and
$|\E_{n\in I} f(n)F(g^n\Gamma)|\ge(\delta/2)^{C_s}$.
\begin{enumerate}
\item $\dim G\le C_s L^{C_s}$ and
$\|F\|_\infty+\max(\Lip_\word(F),\Lip_\chain(F))\le1$.
\item $\dim G\le C_s L^{s-2}$, $\|F\|_\infty\le1$ and
$\Lip_\chain(F)\le B_s(\delta)$ for some finite $B_s(\delta)$.
\end{enumerate}
The tests may differ. The exponent $s-2$ in the second bound is
optimal even for the polynomial competitors of
Corollary~\ref{S:cor:optimal} on $[N]$.
\end{intervaltheorem}

\begin{proof}
We have $\|\ind_I\|_{U^s(C_{8N})}\ge|\E\ind_I|=1/8$, so
$\|\widetilde f\|_{U^s(C_{8N})}\ge\delta/8$.
Apply Theorems~\ref{N:thm:main} and~\ref{S:thm:main}(1) separately,
conjugating the second readout. For either resulting test $T$,
\[
  \bigl|\E_{n\in I} f(n)T(n)\bigr|
  =8\bigl|\E_{x\in C_{8N}}\widetilde f(x)T(x)\bigr|
  \ge 8(\delta/16)^{C_s}.
\]
Restriction leaves the model and readout unchanged. Since
$\log_2(16/\delta)=L+3\le4L$ and $\delta/16\ge(\delta/2)^4$,
changing the constants gives both assertions.

For optimality, use $I=\{0,\ldots,N-1\}$, which differs from $[N]$
by translation. Translating the argument of a polynomial sequence
preserves its degree. Given $f$ on $C_N$, write $u$ for its values on
$I$. The pullback of $f$ under $C_{8N}\to C_N$ has the same Gowers
norm, since the base point and increments remain independent and
uniform. It is the sum of the eight translates of $\widetilde u$
by $jN$, $0\le j<8$. Thus
\[
  \|f\|_{U^s(C_N)}\le8\|\widetilde u\|_{U^s(C_{8N})}
       \le 8\|u\|_{U^s(I)}.
\]
An interval estimate at threshold $\delta/8$ therefore gives
the same dimension exponent on cyclic representatives, with the same
polynomial segment and all budgets still independent of $N$.
Conversely, the zero extension argument works even when the test
on $C_{8N}$ is an arbitrary polynomial segment on its standard
representatives. Restrict it to the first $N$ terms. In either direction
$L$ is replaced by $L+3$, so the set of admissible exponents for
such segments is identical. Corollary~\ref{S:cor:optimal} gives the
minimum for $s\ge3$. At $s=2$ a nonconstant character rules out
dimension zero.
\end{proof}

In particular, in the setting of \cite[Theorem~1.2]{LSS}, the first
bound gives polynomial correlation with both complexity and Lipschitz
norm at most one, retaining polylogarithmic dimension. To compare
$U^s$ estimates, take their degree parameter to be $s-1$. The second bound determines the
optimal dimension exponent when the Lipschitz bound may depend
arbitrarily on the threshold.

\subsection{An example: what the proof looks for}
The following example shows the structure that the sparse theorem of
this paper has to find, and why it cannot be found by pigeonholing.

\begin{example}[A polynomial phase]\label{N:ex:phase}
Let $k\ge2$, let $p>k$ be prime, let $a$ be an integer not divisible by
$p$, and let $u(n)=e(an^k/p)$ on $C_p$. Then $\|u\|_{U^{k+1}}=1$, since
the $(k+1)$-fold multiplicative derivatives of a phase of degree $k$ are
identically one. The $(k-1)$-fold multiplicative derivative
$\Delta_{h_1}\cdots\Delta_{h_{k-1}}u(x)$, with
$\Delta_hu(x)=u(x)\overline{u(x+h)}$, is the phase of a polynomial of
degree at most one in $x$ whose coefficient of $x$ is $\pm k!\,a\,h_1\cdots
h_{k-1}/p$. So, as a function of $x$, it is a constant multiple of a
character of frequency
\[
     \xi(h_1,\ldots,h_{k-1})=\pm k!\,a\,h_1\cdots h_{k-1}\pmod p .
\]
The frequency map $\xi:C_p^{k-1}\to C_p$ takes all $p$ values, so fixing
one value by pigeonholing keeps a fraction of order $1/p$ of its domain,
and $p$ is not bounded in terms of $\delta=1$. But $\xi$ is a polynomial of
degree $k-1$, so its $k$th alternating sums vanish on every cube of
$C_p^{k-1}$, and the real function $q=\{\xi/p\}$, with $\{\cdot\}$ the
fractional part, is a nil-polynomial of degree $k-1$ in the sense of
Definition~\ref{N:def:nilpoly}: take the circle $\R/\Z$ with its generator
in weight $k-1$, the polynomial map $h\mapsto\pm k!ah_1\cdots
h_{k-1}/p\bmod1$, the lifts $q(h)\in[0,1)$ and the identity readout. Its
$k$th alternating sums are integers in $[-2^{k-1},2^{k-1}]$ and need
not vanish. The proof obtains exact zeros on many cubes by adding
suitable integers to the labels
(Lemma~\ref{N:lem:realagree}).
\end{example}

For a general $f$ with large $U^{k+1}$ norm the analogous frequencies are
selected separately at each point, may vary arbitrarily, and have
vanishing $k$th alternating sums only on a positive proportion of
cubes. Theorem~\ref{N:thm:sparse} below finds a nil-polynomial of degree
$k-1$ that agrees with them on a set of polynomial density. The number of
values of the labelling plays no role in its bounds; this is what allows
polynomial correlation.

\subsection{The sparse theorem}
The following theorem is the arithmetic heart of the paper. Here a
nil-polynomial of degree at most $k-1$ is a function $x\mapsto
P(\sigma(r(x)))$, where $r(x)$ is an arbitrary bounded lift of a
polynomial map into a nilmanifold of degree at most $k-1$ and $P$ is a
polynomial with arbitrary real coefficients of weighted degree at most
$k-1$ in the ordered coordinates (Definition~\ref{N:def:nilpoly}). Its
complexity is measured by the dimension, the height of the presentation,
and the size of the lifts.

\begin{theorem}[Sparse real agreement]\label{N:thm:sparse}
Let $k,\ell,a\ge1$ be integers. There is $C=C(k,\ell,a)$ such that for
every $K\ge2$ there is $p_0(k,\ell,a,K)$ with the following property.
Let $p\ge p_0$ be prime, $H=(\Z/p^a\Z)^\ell$, $A\subseteq H$ and
$q:A\to\R$, and suppose that at least $|H|^{k+1}/K$ tuples
$(x;h)\in H^{k+1}$ have all their vertices $x+\omega\cdot h$ in $A$ and
satisfy $\sum_{\omega}(-1)^{|\omega|}q(x+\omega\cdot h)=0$. Then there are
$A'\subseteq A$ with $|A'|\ge K^{-C}|H|$ and a nil-polynomial $F$ of degree
at most $k-1$ on $H$, with a model of dimension at most $C\log(2K)^C$ and
height and lift bound at most $\exp(C\log(2K)^C)$, such that $q=F$ on
$A'$.
\end{theorem}

The agreement is exact, the labels are arbitrary real numbers, and no
bound depends on the number of values of $q$, on $p$, or on the real
coefficients of the readout. For $k=1$ the conclusion is that $q$ is
constant on a set of density $1/K$.

The prime threshold can be removed for the models of
Definition~\ref{N:def:nilpoly}. See the end of Section~\ref{N:sec:sparse}.

For $k\ge2$, Theorem~\ref{N:thm:sparse} improves the quantitative bounds
in a variant of Manners' theorem on approximate polynomials
\cite[Theorem 1.3.3]{M}. On a vector space over a large prime field
he obtains polynomial agreement with dimension polynomial in $K$ and
complexity at most exponential in a power of $K$ for $k\le3$, double
exponential for $k\ge4$. His agreement exponent depends only on $k$.
His proof also treats $(\Z/p^a\Z)^\ell$ for sufficiently large $p$.
Indeed, combine \cite[Corollary 2.5.4]{M} and \cite[Theorem 4.1.1]{M},
choosing the exceptional proportion in the latter below half the
agreement density guaranteed by the former. For fixed $(k,\ell,a)$ we
retain polynomial agreement and obtain polylogarithmic dimension and
quasipolynomial complexity. The case $k=3$, $\ell\le2$, $a=1$ for
large primes is \cite[Theorem 11.2]{PrivU4}.

\subsection{The shape of the proof}\label{N:subsec:shape}
Figure~\ref{N:fig:roadmap} shows the logical structure.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\scriptsize,
  box/.style={draw=ink!70, rounded corners=2pt, fill=ink!4, text=ink,
    align=center, inner sep=3pt, text width=4.35cm, minimum height=1.0cm},
  key/.style={box, draw=deep, very thick, fill=deep!8},
  inp/.style={box, draw=clay!80, fill=clay!6},
  arr/.style={-{Stealth[length=2mm]}, thick, ink!60}]
\node[inp] (sr) at (0,0) {\textbf{Rank estimates}: exact and metric
bounded coefficients (Inputs~\ref{N:inp:exact}, \ref{N:inp:metricH})};
\node[box] (tools) at (5.05,0) {\textbf{\S\S\ref{N:sec:propagation}--\ref{N:sec:cochains}}
propagation, correction rules, integer primitives};
\node[inp] (u4) at (10.1,0) {\textbf{Graph estimates}: metric
compression, network (Inputs~\ref{N:inp:metric}, \ref{N:inp:network})};
\node[box] (int) at (5.05,1.9) {\textbf{\S\ref{N:sec:integration}} integration of
a common list on a cover: Prop.~\ref{N:prop:cte}, Thm~\ref{N:thm:Rek}};
\node[box] (met) at (10.1,1.9) {\textbf{\S\ref{N:sec:metric}} metric compression
of cochains: Thm~\ref{N:thm:global}, Prop.~\ref{N:prop:approxint}};
\node[key] (sparse) at (5.05,3.8) {\textbf{\S\ref{N:sec:sparse}, Theorem~\ref{N:thm:sparse}}
initial data, forward pass, reverse pass};
\node[box] (freq) at (0,5.7) {\textbf{\S\ref{N:sec:freq}} frequency graphs,
one fibre orbit, positive averaging};
\node[box] (samp) at (5.05,5.7) {\textbf{\S\ref{N:sec:samples}} sampling on
Host--Kra cubes: one nilsequence};
\node[box] (diag) at (10.1,5.7) {\textbf{\S\ref{N:sec:diagonal}} diagonal
reduction, prime case (Prop.~\ref{N:prop:prime})};
\node[box] (per) at (2.5,7.5) {\textbf{\S\ref{N:sec:period}} long prime,
suspension, all $N$ (Prop.~\ref{N:prop:allN})};
\node[key] (main) at (7.6,7.5) {\textbf{\S\ref{N:sec:resolution}, Theorem~\ref{N:thm:main}}
unit heights, dyadic resolution, normalization};
\draw[arr] (sr) -- (sparse);
\draw[arr] (tools) -- (int);
\draw[arr] (u4) -- (met);
\draw[arr] (int) -- (sparse);
\draw[arr] (met) -- (sparse);
\draw[arr] (sparse) -- (freq);
\draw[arr] (freq) -- (samp);
\draw[arr] (samp) -- (diag);
\draw[arr] (diag) -- (per);
\draw[arr] (per) -- (main);
\end{tikzpicture}
\caption{The logical structure. Part~\ref{N:part:analytic}
(Sections~\ref{N:sec:freq}--\ref{N:sec:resolution}) deduces
Theorem~\ref{N:thm:main} from Theorem~\ref{N:thm:sparse} with $a=1$ and
$\ell=k-1$. Part~\ref{N:part:sparse}
(Sections~\ref{N:sec:propagation}--\ref{N:sec:sparse}) proves
Theorem~\ref{N:thm:sparse}. Boxes with orange frames are inputs proved later in this article, and the two boxes with heavy frames contain the main
theorems.}\label{N:fig:roadmap}
\end{figure}

\parhead{From the sparse theorem to the inverse theorem}
We prove the $U^{k+1}$ statement, $k=s-1$, first on $C_p$ for a prime $p$
that is large in terms of $\delta$. Following Manners \cite[\S5]{M}, the
function $S_ku(h)=\E_x\prod_\omega u(x+\omega\cdot h)$ of $k$ variables
carries the $U^{k+1}$ norm of a real one-bounded $u$. Along one coordinate
axis its Fourier coefficients are nonnegative, so against any prescribed
test one may select one large frequency $\xi(a)$ at each point $a$ of the
other $k-1$ coordinates; a Cauchy--Schwarz argument shows that the
selected frequencies have many vanishing $k$th alternating sums, and the
sparse theorem describes them on a large set by a nil-polynomial. Three
devices turn this into one nilsequence with polynomial losses.
\begin{itemize}
\item \emph{Dummy coordinates} (Lemma~\ref{N:lem:zerocubes}). The frequency
graphs at all stages $s\le k$ are padded to $C_p^{k-1}$, so a single
sparse theorem, at order $k$ and rank $k-1$, suffices.
\item \emph{One orbit for all fibres} (Section~\ref{N:subsec:fibre}). The
integers by which the nil-polynomial misses $\xi/p$ can vary arbitrarily
with $a$. Rounding $ptP$ to an integral polynomial $J_0$ and twisting a
translation module by $J_0$ gives one polynomial orbit whose phase on each
fibre is exactly $e_p(\xi(a)y)$, with Lipschitz bounds independent of the
size of $J_0$.
\item \emph{Positive averaging and sampling}
(Sections~\ref{N:subsec:posavg} and~\ref{N:sec:samples}). Smoothing along the
orbit one axis at a time, by positive self-adjoint contractions, keeps
the correlation; replacing each average by $2^m-1$ pairwise independent
samples, which form one Host--Kra cube of the orbit, keeps the dimension
low.
\end{itemize}
A diagonal argument (Section~\ref{N:sec:diagonal}) returns from $s$
variables to one, lowering the order by one, and the process is repeated
down to $U^2$. A long prime and Manners' suspension
(Section~\ref{N:sec:period}) give every $N$ and a linear orbit of period
$N$. Finally (Section~\ref{N:sec:resolution}) a right-translation
representation into unitriangular matrices gives unit structure constants,
and a family of $O(\log)$ dyadic conjugates of it trades the moderate
Lipschitz constant for a low factor in the dimension, so the
normalization costs only a power of the dimension.

\parhead{The sparse theorem}
Theorem~\ref{N:thm:sparse} is proved by induction on $k$ with $(\ell,a)$
fixed. For many $h$ the derivative $d_hq$ has many exact
$(k-1)$-cubes. We model these derivatives at order $k-1$. Translating whole cubes
assembles the models into an expansion of $\partial^kg$ at the vertices
of a cube, for a total function $g$ agreeing with $q$ on a large set
(Proposition~\ref{N:prop:initial}). The top degree of this expansion is
then removed one degree at a time. The difficulty is that at each vertex
the top term is a different nil-polynomial, from a family of moderate
size, and polynomially many functions cannot be handled with polylogarithmic
dimension. Two ideas resolve this.
\begin{itemize}
\item \emph{Integration in a space of functions with a cost.} The
coefficients of the top terms form an approximately additive cochain whose
values are functions, and the error is measured by the number of
lower-degree terms needed (Example~\ref{N:ex:termcost}). This cost is
invariant under multiplication by nonzero rationals, which makes binary
expansions free of error growth. Section~\ref{N:sec:metric} integrates such
a cochain modulo one common list of low length
(Proposition~\ref{N:prop:approxint}).
\item \emph{Real primitives with integral differences.} A common list is
then integrated exactly (Proposition~\ref{N:prop:cte}). The natural
coefficients are real functions $\lambda$ whose higher differences are
integers, so $\lambda$ cannot multiply lower-degree errors. On a cover
$(\Z/p^{a(e+1)}\Z)^\ell$, the lift $\lambda_0$ of $\lambda$ has divisible
increments, and a semidirect product with a module of polynomials
realizes $\lambda$ as an exact coefficient of a nil-polynomial; the
identity~\eqref{N:eq:star} is applied to coherent lifts before the
designated lifts are substituted, so that only integers multiply lower
terms (Lemma~\ref{N:lem:carry}).
\end{itemize}
After the forward pass the original labelling is described on the cover
as $N+\Theta_x(x)$ with $\Theta_x$ ranging over moderately many functions.
The reverse pass returns to the exact cubes of the labelling and absorbs
$\Theta$ from the top degree down, using Theorem~\ref{R:thm:metric}
(Input~\ref{N:inp:metricH}) at the orders $2,\ldots,k-1$ and its exact form
(Input~\ref{N:inp:exact}) at order $k$. A section of the cover brings the
model back to $H$.

\subsection{Conventions}\label{N:sec:conventions}
Logarithms are to base two. The order is fixed and implied constants may
depend on it, and in Part~\ref{N:part:sparse} also on the rank $\ell$ and the
exponent $a$. With a parameter $K\ge2$ (in Part~\ref{N:part:analytic},
$K$ is a fixed power of $2/\delta$ at each stage) we call a quantity
\emph{low} if it is at most $C\log(2K)^C$, \emph{moderate} if it is at most
$\exp(C\log(2K)^C)$, \emph{popular} if it is at least $K^{-C}$, and
\emph{small} if it is at most $K^C$, where $C$ depends only on the fixed
data and may change a bounded number of times in each argument. In
Part~\ref{N:part:sparse} the parameter is $L=\log(2K/\eta)$ with $\eta$ a
fixed inverse power of $K$; this changes nothing in these classes. A
density is popular; a dimension or a number of generators must be low; a
height, a lift bound, a coefficient bound or a number of alphabet values
may be moderate. No moderate quantity may enter the exponent of a
density. Notation for cubes, splits and moments is introduced in
Sections~\ref{N:sec:cochains} and~\ref{N:sec:integration}.

\subsection{Inputs}\label{N:subsec:inputs}
For ease of reference Section~\ref{N:sec:inputs} states the auxiliary
results in the form in which they will be used.
\begin{itemize}
\item Theorems~\ref{R:thm:height} and~\ref{R:thm:metric} give
Inputs~\ref{N:inp:exact} and~\ref{N:inp:metricH} for
Section~\ref{N:sec:sparse}.
\item Proposition~\ref{A:prop:metric}, Corollary~\ref{A:cor:mixed}
and Lemma~\ref{A:lem:network} supply the metric and network estimates
in Inputs~\ref{N:inp:metric} and~\ref{N:inp:network}.
\item Lemma~\ref{S:lem:suspension} gives the suspension used in
Sections~\ref{N:sec:period} and~\ref{N:subsec:descent}.
Its proof uses only the coordinate theory and is independent of
the inverse estimates.
\item The coordinate facts in Section~\ref{N:sec:coord} follow
Manners \cite[Appendix C]{M}.
\end{itemize}

\section{Coordinates, polynomial maps and nil-polynomials}\label{N:sec:coord}

\emph{What this section does.} It fixes the conventions for filtered
nilpotent Lie groups, their coordinates, metrics and cubes, defines the
nil-polynomials in which the sparse theorem is stated, and proves the
difference hierarchy for nil-polynomials. \emph{Why we need it.} Every
later construction is a manipulation of ordered coordinates, and the
quantitative bounds depend on how coordinates, metrics and heights
compare. \emph{Where it is used.} Everywhere. The hierarchy of
Lemma~\ref{N:lem:hierarchy} and the compression of
Lemma~\ref{N:lem:compression} are the basic tools of
Part~\ref{N:part:sparse}.

Throughout this section $s\ge1$ is a fixed integer, and implied
constants may depend on $s$.

\subsection{Presented filtered groups}
We use the explicit presentations of Manners \cite[Appendix C]{M}.

\begin{definition}[Presented group]\label{N:def:presented}
A \emph{presented filtered group of degree at most $s$} is a connected
and simply connected nilpotent Lie group $G$ with the following data.
\begin{enumerate}
\item A filtration $G=G_0=G_1\supseteq G_2\supseteq\cdots\supseteq
G_{s+1}=\{1\}$ by closed connected subgroups with
$[G_i,G_j]\subseteq G_{i+j}$, where $[g,h]=g^{-1}h^{-1}gh$ and
$G_i=\{1\}$ for $i>s$. Such a filtration is called \emph{proper}
because $G_0=G_1$.
\item One-parameter subgroups $\gamma_1,\ldots,\gamma_D$, with
$\gamma_j(t)=\exp(tX_j)$, and weights $1\le w_1\le\cdots\le w_D\le s$,
such that $\sigma^{-1}(t)=\gamma_1(t_1)\gamma_2(t_2)\cdots\gamma_D(t_D)$
defines a diffeomorphism $\sigma:G\to\R^D$, and for each $i$
\[
         G_i=\{g\in G:\sigma_j(g)=0\text{ whenever }w_j<i\}.
\]
\item For all $i,j$ the coordinates $\sigma([\gamma_i(1),\gamma_j(1)])$
are integers of absolute value at most $M$, where $M\ge1$.
\end{enumerate}
We call $D=\dim G$ the dimension, $M$ the \emph{height}, $\sigma$ the
\emph{ordered coordinates} and $\Gamma=\sigma^{-1}(\Z^D)$ the
\emph{lattice}. A presented filtered group is the same as an explicitly
presented filtered group of degree $s$ and complexity $M$ in the sense
of \cite[Definition C.5]{M}, the generator $\gamma_{i,j}$ of that
definition being our $\gamma_l$ with the $j$th smallest index among
those of weight $i$. The \emph{Lie rationality} of the presentation is
the largest height of a structure constant $c_{ijl}$ in
$[X_i,X_j]=\sum_lc_{ijl}X_l$, where the height of a rational $a/b$ in
lowest terms is $\max(|a|,|b|)$ and the height of an irrational number
is infinite.
\end{definition}

By \cite[Proposition C.6]{M}, $\Gamma$ is a subgroup, every $g\in G$ has
a unique factorization $g=h\gamma$ with $\gamma\in\Gamma$ and
$\sigma(h)\in[0,1)^D$, and $\Gamma\cap G_i$ is cocompact in $G_i$. The
quotient $G/\Gamma$ consists of the cosets $g\Gamma$, and $G$ acts on it
on the left. When the Lie rationality is $Q<\infty$, the basis
$X_1,\ldots,X_D$ is a Mal'cev basis of rationality $Q$ adapted to the
filtration in the sense of Leng, Sah and Sawhney
\cite[Definitions 3.3 and 3.5]{LSS}: their requirement
$\psi_X(\Gamma)=\Z^D$ for the coordinates of the second kind is the
definition of $\Gamma$, and adaptedness is item~2. The conclusion of
Theorem~\ref{N:thm:main} asks for presentations whose height and Lie
rationality are both one.

\begin{example}[Heisenberg group]\label{N:ex:heis}
Let $G$ be the real upper unitriangular $3\times3$ matrices and let
$\gamma_1(t),\gamma_2(t),\gamma_3(t)$ have the single off-diagonal entry
$t$ in positions $(1,2),(2,3),(1,3)$, with weights $1,1,2$. Then
\[
 \gamma_1(x)\gamma_2(y)\gamma_3(z)=
 \begin{pmatrix}1&x&xy+z\\0&1&y\\0&0&1\end{pmatrix},\qquad
 (x,y,z)\cdot(x',y',z')=(x+x',y+y',z+z'-x'y),
\]
where the product is in ordered coordinates. The commutator
$[\gamma_1(1),\gamma_2(1)]$ is $\gamma_3(1)$, so the height is one, and
the only nonzero bracket $[X_1,X_2]=X_3$ shows that the Lie rationality
is one. The weight-two coordinate of a product is the sum of the two
input coordinates plus the term $-x'y$, a polynomial of weighted degree
two in weight-one coordinates that involves both factors. This is the
triangular rule of Lemma~\ref{N:lem:coordfacts}(1).
\end{example}

\subsection{Coordinate facts}
The weight of a monomial $\prod_j\sigma_j^{\nu_j}$ is
$\sum_jw_j\nu_j$, and the weighted degree of a polynomial in the
ordered coordinates is the largest weight of a monomial occurring in it.
For a multi-index $\nu$ write $\binom{\sigma}{\nu}=\prod_j
\binom{\sigma_j}{\nu_j}$. Every real polynomial of weighted degree at
most $i$ is a unique real combination of the $\binom{\sigma}{\nu}$ with
$\sum_jw_j\nu_j\le i$, and a polynomial takes integer values on $\Z^D$
exactly when these coefficients are integers, by finite differences at
the origin.

\begin{lemma}[Coordinate facts]\label{N:lem:coordfacts}
Let $G$ be presented of degree at most $s$, dimension $D$ and height $M$.
\begin{enumerate}
\item For each $j$ there are polynomials $\Phi_j$ and $\Psi_j$ such that
\[
 \sigma_j(gh)=\sigma_j(g)+\sigma_j(h)+\Phi_j(\sigma(g),\sigma(h)),\qquad
 \sigma_j(g^{-1})=-\sigma_j(g)+\Psi_j(\sigma(g)).
\]
Both have weighted degree at most $w_j$, involve only coordinates of
weight less than $w_j$, and have integer coefficients of absolute value
$(2DM)^{O_s(1)}$ in the binomial basis. Every monomial of $\Phi_j$
involves a coordinate of $g$ and a coordinate of $h$, and $\Psi_j$ has
no terms of degree below two.
\item For $g\in G$, $\|g\|_\word\le\|\sigma(g)\|_1\le
D\|\sigma(g)\|_\infty$ and
$\|\sigma(g)\|_\infty\le(2DM)^{O_s(1)}\|g\|_\word(1+\|g\|_\word)^{O_s(1)}$.
\item On $G$ and on $G/\Gamma$, $d_\chain\le d_\word\le D\,d_\chain$.
\item If $\gamma\in\Gamma\setminus\{1\}$ and $g\in G$, then some
coordinate of $g\gamma g^{-1}$ has absolute value at least one.
\item If $x,y\in G_i$ then $\sigma_j(xy)=\sigma_j(x)+\sigma_j(y)$ for
every $j$ with $w_j=i$.
\end{enumerate}
\end{lemma}
Here the word norm, the word metric and the chain metric are those of
the next subsection.

\begin{proof}
For~(1), \cite[Corollary C.16]{M} states that the coordinates of
products, inverses and commutators are polynomials of the form
\cite[(C.6)]{M} in the input coordinates, with integer coefficients
bounded by $O_s(DM)^{O_s(1)}$, where the binomial coefficients occurring
have weight at most the weight of the output coordinate. Setting $h=1$
or $g=1$ shows that $\sigma_j(gh)-\sigma_j(g)-\sigma_j(h)$ vanishes when
either input is the identity, so each of its binomial terms contains a
coordinate of each input, and each such coordinate then has weight at
most $w_j-1$. The same argument applied to
$\sigma_j(g^{-1})+\sigma_j(g)$, which vanishes to second order at the
identity because $g\mapsto g^{-1}$ has differential $-1$ there, gives
the claim for $\Psi_j$.

For~(2), the first inequality holds because the ordered product is a
word, and the last is \cite[Proposition C.19]{M}.

For~(3), let $d_\word$ and $d_\chain$ be as in Definition~\ref{N:def:metrics}.
If $gh^{-1}=\gamma_{j_1}(t_1)\cdots\gamma_{j_K}(t_K)$, the chain
$x_1=g$, $x_{l+1}=\gamma_{j_l}(t_l)^{-1}x_l$ ends at $h$, and each step
$x_lx_{l+1}^{-1}=\gamma_{j_l}(t_l)$ has a single nonzero coordinate
$t_l$, so it costs $|t_l|$. Hence $d_\chain\le d_\word$. Conversely a
chain step $u=x_lx_{l+1}^{-1}$ with $\|\sigma(u)\|_\infty=a$ is the
ordered word $\prod_j\gamma_j(\sigma_j(u))$ of cost at most $Da$, and if
instead $\|\sigma(u^{-1})\|_\infty=a$ then reversing that word for
$u^{-1}$ and negating its parameters gives a word for $u$ of the same
cost. Summing over the chain gives $d_\word\le Dd_\chain$. Both quotient
distances are infima over representatives, so the comparisons pass to
$G/\Gamma$.

For~(5), the correction $\Phi_j$ involves coordinates of weight less
than $i$, which vanish on $G_i$.

For~(4), let $i$ be the least index with $\gamma\notin G_{i+1}$, so
$\gamma\in G_i$ and some coordinate of weight $i$ of $\gamma$ is a
nonzero integer. Since $[G_1,G_i]\subseteq G_{i+1}$ we have
$g\gamma g^{-1}=\gamma u$ with $u=\gamma^{-1}g\gamma g^{-1}\in G_{i+1}$,
and by~(5) the weight-$i$ coordinates of $\gamma u$ equal those of
$\gamma$.
\end{proof}

\begin{lemma}[Height and rationality]\label{N:lem:heightrat}
Let $G$ be presented of degree at most $s$ and dimension $D$.
\begin{enumerate}
\item If the height is $M$, every structure constant $c_{ijl}$ is a
rational number whose denominator divides a positive integer depending
only on $s$ and whose absolute value is at most $(2DM)^{O_s(1)}$. In
particular the Lie rationality is at most $(2DM)^{O_s(1)}$.
\item If the Lie rationality is at most $Q$, the height is at most
$(2DQ)^{O_s(1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathfrak g_w$ be the span of the $X_l$ with $w_l\ge w$. Since
$[G_i,G_j]\subseteq G_{i+j}$, $[\mathfrak g_i,\mathfrak g_j]\subseteq
\mathfrak g_{i+j}$, so $c_{ijl}=0$ unless the excess
$w_l-w_i-w_j$ is nonnegative. The Baker--Campbell--Hausdorff formula
is a finite sum in a nilpotent group of step at most $s$, with rational
coefficients whose denominators divide a constant depending only on
$s$; it expresses first-kind coordinates of products, and the
conversion between coordinates of the first and second kind, by brackets
of length at most $s$.

For~(2), the first-kind coordinates of $[\gamma_i(1),\gamma_j(1)]$ are
combinations of brackets of $X_i,X_j$ of length at most $s$, each of whose
$X_l$-components is a sum of at most $D^{s}$ products of at most $s$
structure constants; conversion to second-kind coordinates adds terms of
the same type. This bounds the height.

For~(1) we induct on the excess. Let $\kappa=[\gamma_i(1),\gamma_j(1)]$,
whose ordered coordinates are integers of absolute value at most $M$ and
vanish in weights below $w_i+w_j$. By the BCH formula, the first-kind
coordinates of $\kappa$ are the $X_l$-components of $[X_i,X_j]$, which
is $c_{ijl}$, plus components of brackets of length at least three in
$X_i,X_j$ containing both letters. In such a bracket tree with output
$X_l$, the sum of the excesses of the structure constants at the nodes
is $w_l$ minus the sum of the leaf weights, which is less than
$w_l-w_i-w_j$, so every structure constant occurring has smaller excess.
The conversion from the second-kind coordinates $\sigma(\kappa)$ to the
first-kind coordinates adds brackets of at least two coordinates of
$\kappa$, whose structure constants have excess at most
$w_l-2(w_i+w_j)$. Hence $c_{ijl}$ equals $\sigma_l(\kappa)$ plus a
polynomial, with $D^{O_s(1)}$ terms and bounded denominators, in
structure constants of smaller excess and in the coordinates of
$\kappa$. When the excess is zero there are no other terms and
$c_{ijl}=\sigma_l(\kappa)$. Induction on the excess, which is at most
$s$, gives the bound.
\end{proof}

\subsection{Metrics}\label{N:subsec:metrics}

\begin{definition}[Metrics]\label{N:def:metrics}
The \emph{word norm} of $g\in G$ is
\[
 \|g\|_\word=\inf\Bigl\{\sum_{l=1}^K|t_l|:
   g=\gamma_{j_1}(t_1)\cdots\gamma_{j_K}(t_K)\Bigr\},
\]
and the right-invariant \emph{word metric} is
$d_\word(g,h)=\|hg^{-1}\|_\word$ \cite[Definition C.18]{M}. The
right-invariant \emph{chain metric} of \cite[Definition 3.4]{LSS} is
\[
 d_\chain(g,h)=\inf\sum_{l=1}^n\min\bigl(\|\sigma(x_lx_{l+1}^{-1})\|_\infty,
 \|\sigma(x_{l+1}x_l^{-1})\|_\infty\bigr),
\]
the infimum over chains $g=x_1,\ldots,x_{n+1}=h$. Both induce metrics
on $G/\Gamma$ by $d(g\Gamma,h\Gamma)=\inf_{\gamma,\gamma'\in\Gamma}
d(g\gamma,h\gamma')$. For $F:G/\Gamma\to\C$ we write
$\Lip_\word(F)$ and $\Lip_\chain(F)$ for the Lipschitz seminorms.
\end{definition}

By Lemma~\ref{N:lem:coordfacts}(3), $\Lip_\word(F)\le\Lip_\chain(F)\le
D\Lip_\word(F)$. In the notation of \cite[Definition 3.4]{LSS} the
quantity $\|F\|_\infty+\Lip_\chain(F)$ is $\|F\|_{\Lip}$.

The word norm can be much smaller than the coordinates. In
Example~\ref{N:ex:heis}, $[\gamma_1(t),\gamma_2(t)]=\gamma_3(t^2)$ is a
word of cost $4t$, so $\gamma_3(c)$ has word norm at most $4\sqrt c$ for
$c\ge0$. This is why Lemma~\ref{N:lem:coordfacts}(2) is polynomial rather
than linear in the word norm.

\subsection{Cubes and polynomial maps}
For $m\ge0$ the Host--Kra cube group $\cg^m(G)\subseteq G^{\{0,1\}^m}$ is
the subgroup generated by the configurations equal to some $g\in G_i$
on a face of $\{0,1\}^m$ of codimension at most $i$ and to the identity
elsewhere \cite[Definition C.3]{M}. On an abelian group $H$ with the
filtration $H=H_0=H_1$, $H_2=0$, the cube group consists of the
configurations $\omega\mapsto x+\omega\cdot h$, $x\in H$, $h\in H^m$,
which we call \emph{$m$-cubes} and write $C=(x;h)$
\cite[Remark C.4]{M}. The cubes of $G/\Gamma$ are the projections of
group cubes. A map between filtered groups or nilmanifolds is
\emph{polynomial} if it maps cubes to cubes in every dimension
\cite[Definition C.10]{M}. A homomorphism $\phi:G\to G'$ with
$\phi(G_i)\subseteq G'_i$ is polynomial \cite[Example C.12]{M}, and if
$\phi(\Gamma)\subseteq\Gamma'$ it induces a polynomial map of the
quotients. Pointwise products of polynomial maps into a group and
compositions of polynomial maps are polynomial \cite[\S C.3]{M}. Affine
maps between abelian groups preserve cubes.

\begin{lemma}[Cubes and lifts]\label{N:lem:cubes}
Let $G$ be presented of degree at most $s$, dimension $D$ and height
$M$.
\begin{enumerate}
\item A configuration $c:\{0,1\}^m\to G$ lies in $\cg^m(G)$ if and only
if each $\omega\mapsto\sigma_j(c(\omega))$ is a multilinear polynomial
in $\omega$ of degree at most $w_j$. If moreover $c(\omega)\in\Gamma$
for all $\omega$, then $c$ is a product of lattice-valued generators
of $\cg^m(G)$.
\item Every cube of $G/\Gamma$ has a group lift in $\cg^m(G)$ whose
ordered coordinates have absolute value at most $2^m$ at every vertex.
\item If $p:\Z^b\to G/\Gamma$ is polynomial, there is a polynomial map
$\tilde p:\Z^b\to G$ with $p(x)=\tilde p(x)\Gamma$ for all $x$. Each
coordinate of $\tilde p$ has the form
$\sum_{|\nu|\le w_j}\alpha_\nu\binom x\nu$ with real $\alpha_\nu$ and
extends to a polynomial on $\R^b$ of ordinary degree at most $w_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is the content of the proof of \cite[Proposition C.13]{M}: a
configuration lies in $\cg^m(G)$ exactly when it is an ordered product
$\prod_j\prod_F[\gamma_j(a_{j,F})]_F$ over faces $F$ of codimension at
most $w_j$, and exactly when its image under $\sigma$ is a cube of the
abelian filtered group $\bigoplus_i\R^{d_i}$ whose weight-$i$ part has
filtration degree $i$. The indicator of a face of codimension $c$ is a
product of $c$ factors $\omega_l$ or $1-\omega_l$, and conversely the
monomial $\omega^A=\prod_{l\in A}\omega_l$ is the indicator of an upper
face of codimension $|A|$. This gives the description by multilinear
polynomials. For a lattice-valued cube, multiply by the inverses of the
generators $[\gamma_j(a)]_F$ indexed by upper faces in increasing order
of $j$. By part~(1) and Lemma~\ref{N:lem:coordfacts}(1) and~(5), the
coefficient of $\omega^A$ in coordinate $j$ is then an integer at each
stage, by M\"obius inversion of integer vertex values over the Boolean
lattice, so all generators used are lattice valued.

For~(2), take any group lift $c$ and process the coordinates
$j=1,\ldots,D$ in order. If $\sigma_j(c(\omega))=\sum_{|A|\le w_j}
\beta_A\omega^A$, right multiply $c$ by the lattice cube
$\omega\mapsto\gamma_j(-\sum_A\lfloor\beta_A\rfloor\omega^A)$, which lies
in $\cg^m(G)$ by part~(1). By Lemma~\ref{N:lem:coordfacts}(1) the
coordinates $l<j$ are unchanged, because the only nonzero coordinate of
the multiplier has weight $w_j\ge w_l$, and coordinate $j$ now has all
Boolean coefficients in $[0,1)$. At the end every coordinate is a sum of
at most $2^m$ Boolean monomials with coefficients in $[0,1)$. The new
cube still projects to the given one.

Part~(3) is \cite[Proposition C.17]{M}, together with
\cite[Propositions C.13 and C.14]{M} for the form of the coordinates.
\end{proof}

A polynomial map $\psi:H\to G/\Gamma$ on a finite abelian group $H$
composes with any homomorphism $\Z^b\to H$ to give a polynomial map on
$\Z^b$, to which Lemma~\ref{N:lem:cubes}(3) applies.

\parhead{Products and quotients}
The product of presented groups $G\times G'$ is presented with the
generators of both factors ordered by weight, interleaving the two
lists; generators of different factors commute, so the height is the
larger of the two heights. A word in the product projects to a word of
no larger cost in each factor, so both projections are contractions for
the word metric, and they are contractions for the chain metric because
coordinates of a factor are coordinates of the product. For $i\ge1$ the
quotient $G/G_{i+1}$, with the generators of weight at most $i$, is
presented of degree at most $i$ with the same height, its coordinates are
the coordinates of weight at most $i$, and the quotient map is a
filtered homomorphism carrying $\Gamma$ onto the lattice of the quotient.

\subsection{Nil-polynomials}

\begin{definition}[Nil-polynomial]\label{N:def:nilpoly}
Let $H$ be a finite abelian group and $i\ge0$. A \emph{model} of degree
at most $i$ on $H$ consists of a presented filtered group $G$ of degree
at most $\max(i,1)$, a polynomial map $\psi:H\to G/\Gamma$, a choice of
lifts $r:H\to G$ with $r(x)\Gamma=\psi(x)$, and a real polynomial $P$ in
the ordered coordinates of weighted degree at most $i$. The function
\[
                      F(x)=P(\sigma(r(x)))
\]
is a \emph{nil-polynomial of degree at most $i$}. The model has
\emph{complexity} $(D,M,R)$ if $\dim G\le D$, the height is at most $M$,
and $\|\sigma(r(x))\|_\infty\le R$ for all $x$. No bound is placed on
the coefficients of $P$ or on the regularity of $x\mapsto r(x)$.
\end{definition}

Nil-polynomials of degree zero are constants. The lifts are the
``designated lifts'' of the model, and the point of the definition is
that they are arbitrary bounded lifts: the same polynomial orbit with
different lifts gives different functions, which differ by lower-degree
terms with integer multipliers (Lemma~\ref{N:lem:hierarchy}).

\begin{example}\label{N:ex:nilpoly}
On $H=\Z/p\Z$ the function $x\mapsto\theta\{x^2/p\}$, with
$\{\cdot\}$ the fractional part and $\theta$ real, is a nil-polynomial
of degree at most two: take $G=\R$ with its generator of weight two,
$\Gamma=\Z$, $\psi(x)=x^2/p\bmod1$, $r(x)=\{x^2/p\}$ and
$P(\sigma)=\theta\sigma$. Its third differences are $\theta$ times
integers in $[-4,4]$, which is the shape of
Lemma~\ref{N:lem:hierarchy} with a list of constants.
\end{example}

\begin{lemma}[Operations on nil-polynomials]\label{N:lem:nilops}
Let $F_1,F_2$ be nil-polynomials on $H$ of degrees at most $i_1,i_2$,
with models of complexities $(D_l,M_l,R_l)$.
\begin{enumerate}
\item $F_1+F_2$ and $F_1F_2$ are nil-polynomials of degrees at most
$\max(i_1,i_2)$ and $i_1+i_2$ on the product model, of complexity
$(D_1+D_2,\max M_l,\max R_l)$.
\item If $\phi:H'\to H$ is affine, then $F_1\circ\phi$ is a
nil-polynomial of the same degree and complexity, with model
$(\psi\circ\phi,r\circ\phi)$.
\item For $w\le i_1$, the polynomial obtained from $P$ by keeping the
monomials of weight at most $w$ gives a nil-polynomial of degree at most
$w$ with model $G/G_{w+1}$ and the same complexity.
\item If $n:H\to\Z$ satisfies $|n|\le B$, then $x\mapsto n(x)F_1(x)$ is a
nil-polynomial of degree at most $i_1+1$, of complexity
$(D_1+1,M_1,\max(R_1,B))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(1)--(3) follow from the remarks on products and quotients, since
the product of polynomial maps into the two factors is a polynomial map
into the product, and a monomial of weight $w$ involves only
coordinates of weight at most $w$. For~(4), adjoin the circle $\R/\Z$
with its generator of weight one, the constant polynomial map to the
identity coset, and the lifts $n(x)\in\Z$; the readout is the product of
the new coordinate with the readout of $F_1$, of weighted degree at most
$i_1+1$.
\end{proof}

\begin{remark}\label{N:rem:zerocircle}
Part~(4) is how bounded integer coefficients are absorbed throughout
the paper: an arbitrary bounded integer-valued function is a designated
lift of the zero polynomial map into a weight-one circle. This is
possible only because the lifts in Definition~\ref{N:def:nilpoly} are not
required to depend continuously or polynomially on the input.
\end{remark}

The degree and complexity of a nil-polynomial always refer to a chosen
model. The bound on the dimension is an essential part of every
statement that uses them: by Remark~\ref{N:rem:zerocircle}, every function
on $H$ with values in $\Z c$ for a real $c$ is a nil-polynomial of degree
one and dimension one, and every real function on $H$ is a combination of
$|H|$ indicator functions, hence a nil-polynomial of degree one in
dimension $|H|$.

\subsection{Lists and the difference hierarchy}\label{N:subsec:lists}

\begin{definition}[Lists and lower classes]\label{N:def:lists}
A \emph{list of degree at most $e$} on $H$ is a finite tuple
$\cL=(c_1,\ldots,c_t;F_1,\ldots,F_u)$ of real constants and
nil-polynomials $F_l$ of degrees $\deg F_l\in[1,e]$. Its
\emph{length} is $t+u$, and its complexity is the largest complexity of
the models of the $F_l$. For a tuple $z=(z_1,\ldots,z_m)\in H^m$ and
$B\ge1$, let $\cN_B[\cL](z)$ be the set of numbers
\[
 \sum_{q=1}^t n_qc_q+\sum_{l=1}^u\sum_{\ell} n_{l,\ell}F_l(\ell(z)),
 \qquad n\in\Z,\quad |n|\le B,
\]
where $\ell$ runs over the integral linear forms
$\ell(z)=\sum_qa_qz_q$ with $\sum_q|a_q|\le\deg F_l$. We call these
\emph{short forms}. Membership in $\cN_B[\cL](z)$ is a pointwise
statement: the integers $n$ may depend on the point $z$.
\end{definition}

The number of short forms of a nil-polynomial of degree $i$ in $m$
variables is at most $(2m+1)^i$.

\begin{lemma}[Difference hierarchy]\label{N:lem:hierarchy}
Let $F=P\circ\sigma\circ r$ be a nil-polynomial of degree at most $i\ge1$
with a model of complexity $(D,M,R)$ on $H$. There is a list
$\cL_F$ of degree at most $i-1$, of length at most $(2+D)^{2i}$ and
complexity $(D,M,R)$, whose members have the form
$Q\circ\sigma\circ r$ with $Q$ of weighted degree at most $i-1$, such
that for all $x,h_1,\ldots,h_{i+1}$ and with
$B=(2DM(1+R))^{O_s(1)}$,
\[
 \Delta_{h_1}\cdots\Delta_{h_{i+1}}F(x)
   =\sum_{\omega\in\{0,1\}^{i+1}}\sum_{Q\in\cL_F}
     n_{\omega,Q}\,(Q\circ\sigma\circ r)(x+\omega\cdot h),
 \qquad n_{\omega,Q}\in\Z,\ |n_{\omega,Q}|\le B .
\]
The members of $\cL_F$ are nil-polynomials on quotients $G/G_{i}$ of
the model of $F$; the integers $n_{\omega,Q}$ depend on the cube.
\end{lemma}

Here $\Delta_hF(x)=F(x+h)-F(x)$.

\begin{proof}
Write $m=i+1$ and $P(\sigma)=\sum_\nu\alpha_\nu\binom\sigma\nu$ over
$\nu$ of weight at most $i$. By Lemma~\ref{N:lem:cubes}(2) choose a group
cube $(g_\omega)$ lifting the cube $(\psi(x+\omega\cdot h))_\omega$ with
coordinates bounded by $2^m$. By Lemma~\ref{N:lem:cubes}(1), each
$\sigma_j(g_\omega)$ is a multilinear polynomial of degree at most
$w_j$ in $\omega$, so $\omega\mapsto P(\sigma(g_\omega))$ is a
multilinear polynomial of degree at most $i$, and its alternating sum
over $\{0,1\}^m$ vanishes. Write $r_\omega=r(x+\omega\cdot h)=
g_\omega\gamma_\omega$ with $\gamma_\omega\in\Gamma$. By
Lemma~\ref{N:lem:coordfacts}(1) the coordinates of $\gamma_\omega=
g_\omega^{-1}r_\omega$ are integers of size $(2DM(1+R))^{O_s(1)}$.
Since $\Delta_{h_1}\cdots\Delta_{h_m}F(x)=(-1)^m\sum_\omega(-1)^{|\omega|}
F(x+\omega\cdot h)$, we obtain
\[
 \Delta_{h_1}\cdots\Delta_{h_m}F(x)=(-1)^{m}\sum_\omega(-1)^{|\omega|}
 \bigl(P(\sigma(r_\omega))-P(\sigma(r_\omega\gamma_\omega^{-1}))\bigr).
\]
For integer vectors $u,v$ the vector $\sigma(\sigma^{-1}(u)\sigma^{-1}(v))$
is integral, so for each $\nu$ the polynomial
$(u,v)\mapsto\binom{\sigma(\sigma^{-1}(u)\sigma^{-1}(v))}{\nu}$ is
integer valued on integer points and has an expansion
$\sum_{\mu,\kappa}m_{\nu\mu\kappa}\binom u\mu\binom v\kappa$ with integer
coefficients and $\mathrm{wt}(\mu)+\mathrm{wt}(\kappa)\le\mathrm{wt}(\nu)$,
because by Lemma~\ref{N:lem:coordfacts}(1) the coordinates of a product
have weighted degree bounded by their weight. The terms with $\kappa=0$
sum to $\binom u\nu$. Hence, with $v=\sigma(\gamma^{-1})$,
\[
 P(\sigma(r\gamma^{-1}))-P(\sigma(r))=
 \sum_{\kappa\ne0}\binom{v}{\kappa}\sum_\mu Q_{\mu\kappa}(\sigma(r)),
 \qquad Q_{\mu\kappa}(u)=\Bigl(\sum_\nu\alpha_\nu m_{\nu\mu\kappa}\Bigr)
 \binom u\mu .
\]
Each $Q_{\mu\kappa}$ has weighted degree at most
$\mathrm{wt}(\nu)-\mathrm{wt}(\kappa)\le i-1$, and each multiplier
$\binom v\kappa$ is an integer bounded by $(2DM(1+R))^{O_s(1)}$, since
$v$ is bounded by Lemma~\ref{N:lem:coordfacts}(1). The coefficients
$m_{\nu\mu\kappa}$ are bounded by $(2DM)^{O_s(1)}$, but they enter only
the real readouts $Q_{\mu\kappa}$, which are not bounded. There are at
most $(1+D)^{2i}$ pairs $(\mu,\kappa)$. Take $\cL_F$ to be the
nil-polynomials $Q_{\mu\kappa}\circ\sigma\circ r$, which involve only
coordinates of weight at most $i-1$ and are therefore nil-polynomials on
$G/G_i$ by Lemma~\ref{N:lem:nilops}(3).
\end{proof}

The proof uses only the vertices of the cube, and the integer
multipliers come from the lattice elements relating the designated lifts
to a coherent lift. A list $\cL$ is \emph{closed} if $\cL_F\subseteq\cL$
for every member $F$ of positive degree; closing a list of degree at
most $e$ multiplies its length by at most $(2+D)^{O_e(1)}$, since $e$
rounds suffice.

\begin{lemma}[Compression of arguments]\label{N:lem:compression}
Let $\cL$ be a closed list of degree at most $e$ and complexity
$(D,M,R)$, and let $B\ge2+D$ be at least the constant of
Lemma~\ref{N:lem:hierarchy} for the members of $\cL$. Let $F\in\cL$ and let
$\ell(z)=\sum_qa_qz_q$ be an integral form in $m$ variables with
$b=\sum_q|a_q|$. Then
\[
                F(\ell(z))\in\cN_{B'}[\cL](z),\qquad
                B'=((2+b)B)^{O_e(1)} .
\]
Consequently $\cN_{B_1}[\cL](\ell_1(z),\ldots,\ell_n(z))\subseteq
\cN_{B_2}[\cL](z)$ for integral forms $\ell_q$ with $\sum|a|\le b$,
where $B_2=B_1(1+|\cL|)((2+b)(2+n)B)^{O_e(1)}$.
\end{lemma}

\begin{proof}
Write $\ell(z)=y_1+\cdots+y_b$ where each $y_l$ is $\pm z_q$ for some
$q$, with repetitions. With $T_y$ the translation by $y$ and
$T_y=1+\Delta_y$, expand the product $T_{y_1}\cdots T_{y_b}$ from the
left and stop each branch as soon as it contains $\deg F+1$ differences.
Applied to $F$ at $0$ this gives the exact identity
\[
 F(\ell(z))=\sum_{S:\,|S|\le\deg F}\Delta_{y_S}F(0)
   +\sum_{S:\,|S|=\deg F+1}\Delta_{y_S}F\Bigl(\sum_{l>\max S}y_l\Bigr),
\]
over $S\subseteq\{1,\ldots,b\}$, where $\Delta_{y_S}$ is the iterated
difference along the $y_l$, $l\in S$. A term of the first sum is a
signed sum of $2^{|S|}$ values $F(\sum_{l\in W}y_l)$, $W\subseteq S$, at
short forms. A term of the second sum is, by Lemma~\ref{N:lem:hierarchy},
an integer combination with coefficients at most $B$ of at most
$2^{i+1}(2+D)^{2i}$ values of members of $\cL_F$, of degree at most
$i-1$ where $i=\deg F$, at integral forms in $z$ with $\ell^1$ norm at
most $b$. Let $\mu_i$ be the largest total absolute coefficient needed to
write such a value of a member of degree at most $i$ at short forms. A
member of degree less than $i$ needs at most $\mu_{i-1}$, and a member of
degree exactly $i$ at a form of norm $b\le i$ is already short. Hence
$\mu_0=1$ and
\[
 \mu_i\le\max\Bigl(\mu_{i-1},\ 2^i(1+b)^i+\binom b{i+1}2^{i+1}(2+D)^{2i}
 B\,\mu_{i-1}\Bigr);
\]
the maximum is needed because $\binom b{i+1}=0$ when $b\le i$, while a
member of lower degree at the same form may need much more than the
second expression. So $\mu_e\le((2+b)B)^{O_e(1)}$, using $B\ge2+D$. Collecting equal short
forms only adds integer coefficients. For the second statement, an
element of the left side is a combination of at most
$|\cL|(2n+1)^e$ values $F(\lambda(\ell_1(z),\ldots,\ell_n(z)))$ with
coefficients at most $B_1$, and each $\lambda\circ\ell$ is an integral form
of $\ell^1$ norm at most $eb$; apply the first statement to each.
\end{proof}

The factor $1+|\cL|$ cannot be omitted: many different members of degree
one may share the same lower list, and their values at $2z$ need not be
visible at the short forms $0,\pm z$.

\begin{corollary}[Hierarchy for lists]\label{N:cor:listhierarchy}
Let $\cL$ be a closed list of degree at most $e$, and $B$ as in
Lemma~\ref{N:lem:compression}. For every member $F$ of degree $i\ge1$, every
$t\ge i+1$, every $x$ and all $h_1,\ldots,h_t$,
\[
 \Delta_{h_1}\cdots\Delta_{h_t}F(x)\in
  \cN_{B'}[\cL_{<i}](x,h_1,\ldots,h_t),\qquad
  B'=2^{t-i-1}((2+t)B)^{O_e(1)},
\]
where $\cL_{<i}$ consists of the constants and members of degree less
than $i$. In particular $B'$ is moderate when $t$ is low and $B$ is
moderate.
\end{corollary}

\begin{proof}
For $t=i+1$, Lemma~\ref{N:lem:hierarchy} expresses the difference by at
most $2^{i+1}(2+D)^{2i}$ terms at the vertices $x+\omega\cdot h$, forms
of $\ell^1$ norm at most $i+2$, and Lemma~\ref{N:lem:compression} moves
them to short forms. For $t>i+1$, the $t$-fold difference is a signed
sum of $2^{t-i-1}$ such $(i+1)$-fold differences at the bases
$x+\sum_{l\in W}h_l$, $W\subseteq\{i+2,\ldots,t\}$, which are forms of
$\ell^1$ norm at most $t+1$.
\end{proof}

The factor $2^{t-i-1}$ is necessary: a bounded integer function of
degree one, such as an alternating sign on the representatives of
$\Z/p\Z$, can have $t$-fold differences of size $2^{t-1}$. We only use
orders $t$ that are fixed or low.

\section{Inputs, costs and elementary lemmas}\label{N:sec:inputs}

We collect the estimates used in Sections~\ref{N:sec:metric}
and~\ref{N:sec:sparse} and establish elementary auxiliary lemmas.

\subsection{Costs and boxes}

\begin{definition}[Costs]\label{N:def:cost}
A \emph{cost} on a vector space $V$ over $\Q$ is a function
$\cost:V\to[0,\infty]$ with $\cost(0)=0$, $\cost(-v)=\cost(v)$,
$\cost(u+v)\le\cost(u)+\cost(v)$ and $\cost(tv)=\cost(v)$ for every
nonzero rational $t$. Write $\mathbb B_D=\{v:\cost(v)\le D\}$. The
\emph{discrete cost} is $\cost(0)=0$ and $\cost(v)=\infty$ for $v\ne0$,
so that $\mathbb B_D=\{0\}$ for every $D$.
\end{definition}

A cost may vanish on a nonzero subspace. Scalar invariance is the
property that drives the metric chapter: multiplying an error vector by
a large integer does not change its cost.

\begin{example}[Counting terms]\label{N:ex:termcost}
Let $V$ be the space of real functions on a finite abelian group $H$,
let $\cF$ be a family of real functions on $H$ closed under
multiplication by real scalars, and let $B\ge1$. Put $\cost(\phi)$
equal to the least $n$ such that
$\phi(y)=\sum_{l=1}^nm_l(y)F_l(y)$ for all $y$, with $F_l\in\cF$ and
integer-valued $m_l$ satisfying $|m_l|\le B$, and $\cost(\phi)=\infty$
if there is no such representation. This is a cost: subadditivity is
concatenation, and $t\phi$ is represented by the functions $tF_l$. In
Section~\ref{N:sec:sparse}, $\cF$ will be the nil-polynomials of degree at
most $j-1$ of bounded complexity with arbitrary readouts, and a vector of
low cost is a function that is a short integer combination of lower
degree terms.
\end{example}

\begin{definition}[Boxes and short combinations]\label{N:def:box}
For a list $P=(P_1,\ldots,P_d)\in V^d$ and $W\ge1$, the \emph{integral
box} is $[P]^\Z_W=\{\sum_im_iP_i:m_i\in\Z,\ |m_i|\le W\}$ and the
\emph{rational box} is $[P]_W=\{\sum_i(m_i/m_0)P_i:m_i,m_0\in\Z,\
|m_i|\le W,\ 1\le m_0\le W\}$; the denominator $m_0$ may depend on the
point. For $S\subseteq V$ and $n,W\ge1$, the \emph{short combinations}
$\operatorname{sh}_{n,W}(S)$ are the sums $\sum_{l\le n'}t_ls_l$ with
$n'\le n$, $s_l\in S$ and rationals $t_l$ whose numerators and
denominators have absolute value at most $W$.
\end{definition}

\subsection{Two estimates for higher additive differences}
Let $H$ be a finite abelian group. For a partial map $q:A\to V$,
$A\subseteq H$, an $r$-cube $(x;h)\in H^{r+1}$ is \emph{internal} if
all its vertices $x+\omega\cdot h$ lie in $A$, and then
\[
 \partial^rq(x;h)=\sum_{\omega\in\{0,1\}^r}(-1)^{|\omega|}q(x+\omega\cdot h).
\]
The argument in Section~\ref{R:sec:intro} uses the opposite overall sign
$(-1)^r\partial^r$; since the boxes below are symmetric, this does not
affect the statements. Here are the two results in the notation of this part.
Logarithms are to base two.

\begin{inputthm}[{Theorem~\ref{R:thm:height}}]\label{N:inp:exact}
For every $r\ge1$ there is $C_r\ge1$ with the following property. Let
$A\subseteq H$, $K\ge2$, and let $\cC$ be a set of at least
$|H|^{r+1}/K$ $r$-cubes internal to $A$. Let $V$ be a rational vector
space, $M,W\ge1$ and $d\ge0$ integers, $p_1,\ldots,p_d\in V$,
$P=\{\sum_in_ip_i:n_i\in\Z,\ |n_i|\le W\}$ and $Q=2+d+\log(2WMK)$. Let
$q:A\to V$ take at most $M$ values, with $\partial^rq(c)\in P$ for every
$c\in\cC$. Then there are $A'\subseteq A$ with $|A'|\ge K^{-C_r}|H|$,
points $x_1,\ldots,x_s\in A'$ and an integer $\Delta\ge1$ with
$s\le d+C_r\log(2K)^{r-1}$ and $\log\Delta\le Q^{C_r}$, such that every
$q(x)$, $x\in A'$, equals $\sum_{j\le s}n_jq(x_j)/\Delta$ with integers
$|n_j|\le2^{Q^{C_r}}$.
\end{inputthm}

\begin{inputthm}[{Theorem~\ref{R:thm:metric}}]\label{N:inp:metricH}
For every $r\ge1$ there is $C_r\ge1$ with the following property. Let
$H,A,K,\cC,V,M,W,d,p_1,\ldots,p_d,P,Q$ be as in Input~\ref{N:inp:exact}, let
$\cost$ be a cost on $V$ and $D\ge0$. Let $q:A\to V$ take at most $M$
values, with $\partial^rq(c)\in P+\mathbb B_D$ for every $c\in\cC$. Then
there are $A'\subseteq A$ with $|A'|\ge K^{-C_r}|H|$ and vectors
$u_1,\ldots,u_s\in V$ with $s\le Q^{C_r}$ such that every $x\in A'$ has
integers $|n_j|\le2^{Q^{C_r}}$ with
\[
          \cost\Bigl(q(x)-\sum_{j\le s}n_ju_j\Bigr)\le Q^{C_r}D .
\]
Each $u_j$ is a rational combination of at most $Q^{C_r}$ elements of
$q(A)\cup\{p_1,\ldots,p_d\}$ whose coefficients have numerators and
denominators of absolute value at most $2^{Q^{C_r}}$.
\end{inputthm}

Three features matter. The density exponent $C_r$ depends on $r$ alone,
and not on $M$, $W$, $d$, $D$ or $H$. The output generators are short
rational combinations of actual labels and input generators, so they
inherit any structure the labels have; in Section~\ref{N:sec:sparse} the
labels are nil-polynomials, and so are the generators. And no arithmetic
condition on $H$ is needed. We use both statements only with integral
input boxes as displayed.

\subsection{Metric and network estimates}
We use the estimates of \cite[Proposition 5.1, Corollary 5.2 and
Lemma 7.2]{PrivU4}, proved here in Sections~\ref{A:sec:metric}
and~\ref{A:sec:network}. All three are stated there for an arbitrary finite abelian
group, and the first two for an arbitrary abelian group with a
translation-invariant pseudometric that may take the value $+\infty$.
The signed span of a list uses coefficients in $\{-1,0,1\}$.

\begin{inputthm}[{Proposition~\ref{A:prop:metric} and Corollary~\ref{A:cor:mixed}}]
\label{N:inp:metric}
Let $H$ be a finite abelian group of order $N$, let $V$ be an abelian
group with a translation-invariant pseudometric, $\|v\|$ the distance
from $v$ to $0$, and $K\ge2$, $L=\log_2(2K)$.
\begin{enumerate}
\item Let $F,G,J$ be partial maps $H\to V$ and $s\in H$, and suppose
that at least $\beta N^2$ pairs $(a,b)$ satisfy
$\|F(a)+G(b)+J(s-a-b)\|\le r$. Put $K_1=\max(2,\beta^{-4})$ and let $M$
be the number of values of $F$. There are a set $S$ in the domain of $F$
with $|S|\ge N/K_1^{C}$, a point $x_0\in S$ and at most
$Q\le(\log_2(2K_1)+\log_2(2M))^{C}$ differences $F(x_l)-F(x_0)$,
$x_l\in S$, such that every $F(x)-F(x_0)$, $x\in S$, lies within $4Qr$
of their signed span. Here $C$ is absolute.
\item Suppose $\|2v\|\le\|v\|$ for all $v$, $F:A\to V$ with $|A|\ge N/K$,
and above each difference $x-y$ the values $F(x)-F(y)$, $x,y\in A$,
are covered by $K$ balls of radius $r$. For all positive integers
$s,J$ there is $S\subseteq A$ with $|S|\ge N/K^C$, $C$ absolute, such
that every value
\[
 \sum_{i=1}^sc_i\bigl(F(x_i)-F(y_i)\bigr),\qquad
 \sum_{i=1}^sc_i(x_i-y_i)=0,\quad c_i\in\Z,\ |c_i|<2^J,\quad
 x_i,y_i\in S,
\]
lies within $Qr$ of the signed span of $Q$ such values, where
$Q\le(L+s+J)^C$.
\end{enumerate}
\end{inputthm}

\begin{inputthm}[{Lemma~\ref{A:lem:network}}]\label{N:inp:network}
Let $B,T\ge1$ and let $H$ be a finite abelian group of order $N$. At each $v\in H$ let
$U_v\in V^d$ be a list in a rational vector space $V$. At each ordered
pair $(x,y)$ specify a finite collection of relations
$U_xu+U_yv+U_{x+y}w=0$ with integer coefficient vectors of sup norm at
most $B$. Suppose the set of all individual terms $U_xu$, $U_yv$,
$U_{x+y}w$ occurring in the relations has at most $T\ge1$ elements.
There is a list formed by concatenating at most
$(2+d+\log_2(2BT))^{C}$ of the $U_v$ such that, off at most $N^2/20$
exceptional pairs, every term of every specified relation lies in the
integral box on this list with $\log_2$ of the side at most
$(2+d+\log_2(2BT))^{C}$. Here $C$ is absolute.
\end{inputthm}

Section~\ref{N:sec:metric} needs Input~\ref{N:inp:network} with
approximate relations. Lemma~\ref{N:lem:mnetwork} proves that version by
indicating the changes to the proof of Lemma~\ref{A:lem:network}.

\subsection{Elementary lemmas}

\begin{lemma}[Covering by sampled lists]\label{N:lem:covering}
Let $X$ and $\Omega\ne\emptyset$ be finite sets, and suppose each $x\in X$ accepts a
set of at least $a|\Omega|$ elements of $\Omega$, where $0<a\le1$. For
$0<\zeta<1$ there is a list of at most $\lceil a^{-1}\log(1/\zeta)\rceil$
elements of $\Omega$ such that all but $\zeta|X|$ elements of $X$
accept some member of the list.
\end{lemma}

\begin{proof}
For $m$ independent uniform elements of $\Omega$, each $x$ accepts none
with probability at most $(1-a)^m\le e^{-am}\le\zeta$, and some list
does at least as well as the average.
\end{proof}

\begin{lemma}[Reflection]\label{N:lem:reflection}
Let $q:A\to V$ be a partial map into an abelian group, $A\subseteq H$,
let $\cE$ be a set of internal $k$-cubes with $\partial^kq=0$, and let
$R\subseteq A$. If at least $\beta|H|^{k+1}$ members of $\cE$ have their
base in $R$, then at least $\beta^{2^k}|H|^{k+1}$ internal $k$-cubes
with $\partial^kq=0$ have all their vertices in $R$.
\end{lemma}

\begin{proof}
For $0\le t\le k$ let $E_t$ be the set of internal $k$-cubes $(x;h)$
with $\partial^kq(x;h)=0$ whose vertices $x+\omega\cdot h$ with
$\omega_{t+1}=\cdots=\omega_k=0$ lie in $R$, and let $e_t=|E_t|/
|H|^{k+1}$. Then $e_0\ge\beta$, and $E_k$ consists of cubes with all
vertices in $R$. We show $e_{t+1}\ge e_t^2$. Write a cube as
$(x;h)$ with $h=(h',h_{t+1})$, where $h'$ lists the other steps, and
put $y=x+h_{t+1}$. For $(y,h')$ fixed, let $\varsigma(y,h')$ be the
proportion of $x\in H$ with $(x;h',y-x)\in E_t$, the step $y-x$ in
position $t+1$. Then $e_t=\E_{y,h'}\varsigma$. Draw $x,x'$
independently. With probability $\E\varsigma^2\ge e_t^2$ both
$C=(x;h',y-x)$ and $C'=(x';h',y-x')$ lie in $E_t$. Splitting a cube into
its two faces in direction $t+1$ gives
$\partial^kq(C)=\partial^{k-1}q(x;h')-\partial^{k-1}q(y;h')$, and
likewise for $C'$, so $\partial^{k-1}q(x;h')=\partial^{k-1}q(x';h')$.
Hence $C^*=(x;h',x'-x)$ has $\partial^kq(C^*)=0$. Its vertices are those
of the faces $\omega_{t+1}=0$ of $C$ and $C'$, so it is internal, and
its vertices with $\omega_{t+2}=\cdots=\omega_k=0$ lie in $R$. Thus
$C^*\in E_{t+1}$. The quadruple $(y,h',x,x')$ ranges over $|H|^{k+2}$
values and determines $C^*$, which forgets only $y$; so
$|E_{t+1}|\ge e_t^2|H|^{k+2}/|H|$.
\end{proof}

The joined cube $C^*$ need not belong to $\cE$. This is why the lemma
is phrased for all exact internal cubes: only exactness of the labels
is reflected.

\begin{lemma}[Divisor representation]\label{N:lem:divisor}
Let $H=(\Z/p^a\Z)^\ell$, let $S\subseteq H$ have density $\alpha>0$, let
$D_0$ be a product of distinct primes with at least $10/\alpha^2$
positive divisors, and suppose $p>D_0$. Then every $t\in H$ can be
written as $t=(a-b)/d-(c-e)/d'$ with $a,b,c,e\in S$ and $d,d'\mid D_0$,
where division means multiplication by the inverse modulo $p^a$.
\end{lemma}

\begin{proof}
Let $\mathcal D$ be the set of positive divisors of $D_0$, of size
$l\ge10/\alpha^2$. For distinct $d,d'\in\mathcal D$ the difference
$d-d'$ is a nonzero integer of absolute value less than $p$, hence a
unit modulo $p^a$, so $(s,v)\mapsto(s+dv,s+d'v)$ is a bijection of
$H^2$. For independent uniform $s,v$ the $l$ indicators
$\ind_S(s+dv)$ are therefore pairwise independent with mean $\alpha$,
and their sum $\nu$ has mean $l\alpha$ and variance at most $l\alpha$,
so $\PP(\nu=0)\le1/(l\alpha)$. Call $v$ bad if no $dv$, $d\in\mathcal D$,
lies in $S-S$, and let $\beta$ be the density of bad $v$. If $v$ is bad
and $s\in S$, then $\nu=0$; hence $\alpha\beta\le1/(l\alpha)$ and
$\beta\le1/10$. The good $v$ form a set $\mathcal V$ of density more
than $1/2$, so for every $t$ there is $v\in\mathcal V$ with
$v-t\in\mathcal V$, that is, $dv=a-b$ and $d'(v-t)=c-e$ with
$a,b,c,e\in S$. Divide by the units $d,d'$.
\end{proof}

The product of the first $k_0$ primes is at most $2^{k_0^2}$, since the
$i$th prime is at most $2^i$ by Bertrand's postulate, and it has $2^{k_0}$
divisors. So for $\alpha\ge K^{-C}$ one may take $k_0=\lceil 2C\log_2K
\rceil+4$, and then $\log_2D_0$ is low.

\begin{lemma}[Representation with many choices]\label{N:lem:fourierrep}
Let $H$ be a finite abelian group in which every nontrivial character has
order at least $p$, let $X\subseteq H$ have density $\beta>0$ with
$\beta p\ge16$, and put $Q_\beta=\lceil64/\beta\rceil$. There are integers
$1=q_1,q_2,\ldots,q_m$ in $[1,Q_\beta]$ with $m\le C\log(2/\beta)$, $C$
absolute, such that for independent uniform $d_i,e_i\in X$ and every
$h\in H$,
\[
 \PP\Bigl(\sum_{i=1}^mq_i(d_i-e_i)=h\Bigr)\ge\frac1{2|H|}.
\]
Conditional on this event, the joint law of the variables other than
$d_1$ is at most $2/\beta$ times their unconditional law.
\end{lemma}

\begin{proof}
For a character $\chi$ put $\mu(\chi)=\E_{u\in X}\chi(u)$. If $\chi$ is
nontrivial of order $n\ge p$, the law of $\chi(u)$, $u\in X$, has atoms
of mass at most $1/(\beta n)$, since $\chi$ takes each value on $|H|/n$
points. Viewing values of $\chi$ as angles in turns, two independent
samples $u,v\in X$ satisfy $\|\chi(u-v)\|_\T<\beta/16$ with probability
at most $\beta/8\cdot(1/\beta)+1/(\beta n)\le1/8+1/16$: indeed the
values within an arc of length $\beta/8$ around $\chi(u)$ number at most
$n\beta/8+1$, each of mass at most $1/(\beta n)$. For $q$ uniform in
$[1,Q_\beta]$ and $\|\theta\|_\T\ge\beta/16$, the geometric series bound
gives $\E_q\Re e(q\theta)\le1/(Q_\beta\|\theta\|_\T)\le1/4$. Since
$|\mu(q\chi)|^2=\E_{u,v}\chi(q(u-v))$, splitting according to the event
above gives $\E_q|\mu(q\chi)|^2\le3/16+1/4<1/2$. Take $q_1=1$ and
independent uniform $q_i$ for $i\ge2$. Then
$\E\sum_{\chi\ne1}\prod_i|\mu(q_i\chi)|^2\le2^{1-m}\sum_\chi|\mu(\chi)|^2
=2^{1-m}/\beta$ by Parseval, which is at most $1/2$ for $m$ as stated.
Fix such $q_i$. Fourier inversion gives
\[
 \PP\Bigl(\sum_iq_i(d_i-e_i)=h\Bigr)=\frac1{|H|}\sum_\chi
 \overline{\chi(h)}\prod_i|\mu(q_i\chi)|^2\ge\frac1{|H|}\Bigl(1-\frac12\Bigr).
\]
For the last statement, the other variables determine at most one value
of $d_1$, which has probability at most $1/(\beta|H|)$.
\end{proof}

\part{From sparse agreement to the inverse theorem}\label{N:part:analytic}

\section{Frequency graphs, fibres and positive averaging}\label{N:sec:freq}

\emph{What this section proves.} Proposition~\ref{N:prop:selection}: if a
real function $u$ on $\Z/p\Z$ has large $U^{s+1}$ norm, then there is a
positive self-adjoint contraction $P$, built from one polynomial orbit
per coordinate axis, such that $\langle S_su,PS_su\rangle$ is polynomially
large. \emph{Why we need it.} The function $S_su$ of $s$ variables
carries the $U^{s+1}$ norm of $u$, and $P$ is the device that will
convert it into one nilsequence. \emph{Where it is used.} In
Section~\ref{N:sec:samples}, which turns $PS_su$ into a nilsequence, and in
Section~\ref{N:sec:diagonal}.

Throughout Part~\ref{N:part:analytic}, $k\ge2$ is fixed, we prove the
$U^{k+1}$ statement, and implied constants may depend on $k$ and on the
constants of Theorem~\ref{N:thm:sparse}. We write $H=\Z/p\Z$ with $p>k$ a
prime, $e_p(x)=e(x/p)$, $\langle F,G\rangle=\E FG$ for real functions,
and $\widehat g(\xi)=\E_yg(y)e_p(-\xi y)$ for the Fourier transform in
one variable. Low, moderate and popular refer to a parameter $K\ge2$
that is a fixed power of $2/\delta$ at each stage; see
Section~\ref{N:sec:conventions}.

\subsection{The function \texorpdfstring{$S_su$}{S u} and frequency selection}
For a real function $u$ on $H$ with $|u|\le1$ and $2\le s\le k$ put
\[
          S(h)=S_su(h)=\E_x\prod_{\omega\in\{0,1\}^s}u(x+\omega\cdot h),
          \qquad h\in H^s .
\]
Taking two independent base points gives $\|S\|_2^2=\|u\|_{U^{s+1}}^{2^{s+1}}$.
Fix one coordinate axis and write $h=(a,y)$ with $a\in H^{s-1}$ the other
coordinates and $y$ the coordinate on that axis. With
$F_a(x)=\prod_{\theta\in\{0,1\}^{s-1}}u(x+\theta\cdot a)$ we have
$S(a,y)=\E_xF_a(x)F_a(x+y)$, so the Fourier transform in $y$ is
\begin{equation}\label{N:eq:mass}
 m(a,\xi):=\widehat{S(a,\cdot)}(\xi)=|\widehat{F_a}(\xi)|^2\ge0,\qquad
 \sum_\xi m(a,\xi)=\E_xF_a(x)^2\le1 .
\end{equation}

\begin{lemma}[Selection against a prescribed test]\label{N:lem:select}
Let $g:H^s\to[-1,1]$ satisfy $\langle S,g\rangle\ge\eta>0$. There is a
set $A\subseteq H^{s-1}$ of density at least $\eta/4$ and, for every
$a\in A$, a frequency $\xi(a)\in H$ with
\begin{equation}\label{N:eq:selected}
        m(a,\xi(a))\ge\eta^2/16,\qquad
        \Re\widehat{g(a,\cdot)}(\xi(a))\ge\eta/2 .
\end{equation}
\end{lemma}

\begin{proof}
By Parseval in $y$, $\E_yS(a,y)g(a,y)=\sum_\xi m(a,\xi)
\overline{\widehat{g(a,\cdot)}(\xi)}$, and since the left side and
$m$ are real this equals $\sum_\xi m(a,\xi)\Re\widehat{g(a,\cdot)}(\xi)$.
At each $a$ the frequencies with $m<\eta^2/16$ contribute at most
$(\sum_{\rm small}m^2)^{1/2}(\sum_\xi|\widehat{g(a,\cdot)}(\xi)|^2)^{1/2}
\le(\eta^2/16)^{1/2}$ in absolute value, by Cauchy--Schwarz,
\eqref{N:eq:mass} and Parseval. The sum $\Phi(a)$ over the remaining
frequencies is at most $\sum_\xi m\le1$ and has mean at least
$3\eta/4$, so $\Phi(a)\ge\eta/2$ on a set $A$ of density at least
$\eta/4$. For $a\in A$ some frequency counted in $\Phi(a)$ has
$\Re\widehat{g(a,\cdot)}\ge\eta/2$, since their masses sum to at most
one.
\end{proof}

Everything below holds for every choice of $A$ and $\xi$ with these
properties. The selected frequency may depend on $a$ in an arbitrary
way; the next lemma shows that it nevertheless has many zero alternating
sums.

\subsection{A cube count for a prescribed graph}
The frequency-graph strategy traces back to Gowers \cite{Gowers98}.
For higher differences, compare Manners
\cite[Proposition 5.1.2 and Corollary 5.1.3]{M}.

\begin{lemma}[Graph inequality]\label{N:lem:graphineq}
Let $d\ge1$, $V=H^d$, let $R:V\to\C$ and $b_\theta:H\to\C$,
$\theta\in\{0,1\}^d$, be one-bounded. Then
\[
 \Bigl|\E_{a'\in V,\,x\in H}R(a')\prod_{\theta\in\{0,1\}^d}
   b_\theta(x+\theta\cdot a')\Bigr|^{2^{2^d}}\le\|R\|_{U^{d+1}(V)} .
\]
\end{lemma}

\begin{proof}
Let $\Lambda$ be the average on the left. Fix a slot $\theta_0$ and write
$\Lambda=\E_zb_{\theta_0}(z)\Psi(z)$, where $\Psi(z)$ is the conditional
mean of the other factors, including $R$, given $x+\theta_0\cdot a'=z$.
By Cauchy--Schwarz $|\Lambda|^2\le\E_z|\Psi(z)|^2$, and the right side is
the average obtained by replacing $b_{\theta_0}$ with the one-bounded
function $\overline\Psi$. For fixed $z$ parametrize the pairs $(x,a')$
with $x+\theta_0\cdot a'=z$ by $u_i=(2\theta_{0,i}-1)a'_i$ for $i\le d$
and $u_{d+1}=z-\sum_{i\le d}u_i$. These are uniform decompositions
$z=u_1+\cdots+u_{d+1}$. The factor $R(a')$ does not depend on $u_{d+1}$,
and for $\omega\ne\theta_0$ the argument
$x+\omega\cdot a'=z-\sum_{i:\omega_i\ne\theta_{0,i}}u_i$ does not depend
on $u_i$ for $\omega_i\ne\theta_{0,i}$. So $\overline\Psi(z)$ is an
average over uniform decompositions $z=\sum_iu_i$ of a product of
one-bounded functions, each of which misses at least one $u_i$. This
remains true when some slots have already been replaced in the same way,
since a replaced slot is again a function of its single argument.

Replace all $2^d$ slots in turn, so that the final average $\Lambda_*$
satisfies $|\Lambda|^{2^{2^d}}\le\Lambda_*$. Now write
$a'=t_1+\cdots+t_{d+1}$ with independent uniform $t_i\in V$, and for
each slot $\theta$ choose, independently of each other and of the $t_i$,
a uniform decomposition $x=\sum_iz_{\theta,i}$, and put
$u_{\theta,i}=z_{\theta,i}+\theta\cdot t_i$. Conditionally on
$x,t_1,\ldots,t_{d+1}$ these are independent uniform decompositions of
the arguments $x+\theta\cdot a'$, so they realize $\Lambda_*$. With $x$
and the $z_{\theta,i}$ fixed, $\Lambda_*$ is an average of
$R(t_1+\cdots+t_{d+1})$ against one-bounded factors each of which does
not depend on some $t_i$. Grouping the factors by one missing index and
applying Cauchy--Schwarz once in each variable $t_i$ bounds the
$2^{d+1}$th power of this average by
$\E\prod_{\omega\in\{0,1\}^{d+1}}\mathcal C^{|\omega|}
R(\sum_it_i^{\omega_i})=\|R\|_{U^{d+1}(V)}^{2^{d+1}}$, where
$\mathcal C$ is complex conjugation and $t_i^0,t_i^1$ are independent
copies; the last equality holds because $\sum_it_i^0$ and the
differences $t_i^1-t_i^0$ are independent and uniform. Averaging over
the auxiliary variables proves the lemma.
\end{proof}

\begin{lemma}[Many zero alternating sums]\label{N:lem:zerocubes}
In Lemma~\ref{N:lem:select}, let $s\le k$ and extend $\xi$ to
$A\times H^{k-s}\subseteq V=H^{k-1}$ by ignoring the last $k-s$
coordinates. The internal $k$-cubes of $A\times H^{k-s}$ on which
$\sum_\omega(-1)^{|\omega|}\xi(v_\omega)\equiv0\pmod p$ have density at
least
\[
                     \Delta(\eta)=(\eta^3/64)^{2^{2^{k-1}+k}}
\]
among all $k$-cubes of $V$.
\end{lemma}

\begin{proof}
For $y\in H$ apply Lemma~\ref{N:lem:graphineq} with $d=k-1$,
$R_y(a,z)=\ind_A(a)e_p(-y\xi(a))$ for $a\in H^{s-1}$, $z\in H^{k-s}$, and
$b_{(\theta,0)}(x)=u(x)u(x+y)$ for $\theta\in\{0,1\}^{s-1}$, all other
slots equal to one. The average on the left is
$\E_a\ind_A(a)e_p(-y\xi(a))S(a,y)$, whose mean over $y$ is
$\E_a\ind_A(a)m(a,\xi(a))\ge\eta^3/64$. By the lemma and Jensen,
$\E_y\|R_y\|_{U^k}^{2^k}\ge(\eta^3/64)^{2^{2^{k-1}+k}}$. Expanding the
Gowers norm and averaging over $y$ first, orthogonality shows that
$\E_y\|R_y\|_{U^k}^{2^k}$ is exactly the density of the internal
$k$-cubes of $A\times H^{k-s}$ with alternating frequency sum zero modulo
$p$.
\end{proof}

The last $k-s$ coordinates are dummy variables. They allow us to use the
sparse theorem in the single dimension $k-1$ and the single order $k$ at
every stage $s$.

\subsection{Agreement with a nil-polynomial}

\begin{lemma}[Real agreement on a large set]\label{N:lem:realagree}
Let $J(\eta)=\lceil2\cdot3^{2^k}/\Delta(\eta)\rceil$ and suppose
$p\ge p_0(k,k-1,1,J(\eta))$ in Theorem~\ref{N:thm:sparse} and
$\binom{2^k}{2}p^{1-k}\le\Delta(\eta)/2$. In Lemma~\ref{N:lem:select} there
are a set $U\subseteq A$ of density at least $J(\eta)^{-C}$ and a
nil-polynomial $F=P\circ\sigma\circ r$ of degree at most $k-1$ on
$H^{s-1}$, with a model of complexity $(D,M,R)$ satisfying
$D\le C\log^C(2J(\eta))$ and $M,R\le\exp(C\log^C(2J(\eta)))$, such that
\begin{equation}\label{N:eq:integralagree}
   pF(a)\in\Z\quad\text{and}\quad pF(a)\equiv\xi(a)\pmod p
   \qquad(a\in U).
\end{equation}
Here $C$ is the constant of Theorem~\ref{N:thm:sparse} for
$(k,k-1,1)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{N:lem:zerocubes} and the bound on repeated vertices, at
least $\Delta(\eta)/2$ of the $k$-cubes of $V$ are internal to
$A\times H^{k-s}$, have distinct vertices, and have alternating
frequency sum zero modulo $p$; two distinct positions of a uniform cube
have independent uniform images, so a repeated vertex has probability at
most $\binom{2^k}2/p^{k-1}$. On $A\times H^{k-s}$ put
$q_0(v)=[\xi(v)]_p/p\in[0,1)$, where $[\cdot]_p$ is the least nonnegative
residue. We use the randomized lift of Manners \cite[Lemma 5.2.1]{M}.
On each counted cube the alternating sum of $q_0$ is an integer
of absolute value less than $2^{k-1}$. Add to $q_0$ an independent
uniform digit $\epsilon(v)\in\{-1,0,1\}$ at every point $v$ of
$A\times H^{k-s}$. On a counted cube the digits at its $2^k$ distinct
vertices are independent, and one of their $3^{2^k}$ patterns makes the
alternating sum of $q=q_0+\epsilon$ vanish: choose $\pm1$ at as many
vertices of the appropriate sign as the absolute value of the integer.
Fixing the digits by averaging, $q:A\times H^{k-s}\to[-1,2)$ has at least
$|V|^{k+1}/J(\eta)$ exact internal $k$-cubes. Theorem~\ref{N:thm:sparse}
on $V=(\Z/p\Z)^{k-1}$ gives a set of density $J(\eta)^{-C}$ in $V$ on
which $q$ agrees with a nil-polynomial of degree at most $k-1$. Choose
$z_0\in H^{k-s}$ such that the slice $\{a:(a,z_0)\text{ in that set}\}$
has density at least $J(\eta)^{-C}$ in $H^{s-1}$, and restrict the model
to this slice by Lemma~\ref{N:lem:nilops}(2). On the slice
$pF(a)=[\xi(a)]_p+p\epsilon(a,z_0)$.
\end{proof}

The digits are drawn at points of $V$, not of $H^{s-1}$, so cubes whose
projections to $H^{s-1}$ repeat a vertex are still treated correctly.
Exactness of the real agreement is used only through the integrality
in~\eqref{N:eq:integralagree}.

We now define the real witness
\begin{equation}\label{N:eq:witness}
 v(a,y)=\ind_U(a)\,m(a,\xi(a))\cos(2\pi y\xi(a)/p),\qquad
 \langle v,g\rangle\ge\kappa(\eta):=J(\eta)^{-C}\eta^3/32 .
\end{equation}
The inequality holds fibre by fibre: for $a\in U$,
$\E_yg(a,y)\cos(2\pi y\xi(a)/p)=\Re\widehat{g(a,\cdot)}(\xi(a))\ge\eta/2$
and $m\ge\eta^2/16$. The function $v$ is never used as a global readout;
it varies arbitrarily between fibres.

\subsection{One polynomial orbit for all fibres}\label{N:subsec:fibre}
Let $G,\Gamma,\psi,r,P$ be the model of Lemma~\ref{N:lem:realagree}, of
complexity $(D,M,R)$. Let $L_0=\R\times G$, where the first factor is a
clock with one generator of weight one, and $\Lambda=\Z\times\Gamma$.
For an integer $j$ let $\cV_j$ be the space of real polynomials on
$L_0$, in its ordered coordinates, of weighted degree at most $j$, with
$\cV_j=0$ for $j<0$;
the binomial monomials of weight at most $j$ form a basis, and the
polynomials taking integer values on $\Lambda$ are exactly those with
integral coordinates in this basis, which we write $\cV_j(\Z)$.
For $l\in L_0$ put $(\tau_lA)(z)=A(l^{-1}z)$. Then $\tau_l\tau_h=\tau_{lh}$,
and
\begin{equation}\label{N:eq:drop}
       (\tau_l-I)\cV_j\subseteq\cV_{j-i}\qquad(l\in(L_0)_i),
\end{equation}
because by Lemma~\ref{N:lem:coordfacts}(1) every term of $A(l^{-1}z)-A(z)$
contains a coordinate of $l^{-1}$, which has weight at least $i$, while
the joint weighted degree is at most $j$.

Form the semidirect product and filtration
\[
 \cH=L_0\ltimes\cV_{k-1},\quad(l,A)(h,B)=(lh,A+\tau_lB),\qquad
 \cH_i=(L_0)_i\ltimes\cV_{k-i}\ (i\ge1),\quad\cH_0=\cH_1 .
\]
The commutator of $(l,A)\in\cH_i$ and $(h,B)\in\cH_j$ has base
component in $(L_0)_{i+j}$ and module component
$\tau_{(hl)^{-1}}\bigl((\tau_l-I)B-(\tau_h-I)A\bigr)\in\cV_{k-i-j}$ by
\eqref{N:eq:drop}, so $\cH_\bullet$ is a filtration of degree at most $k$,
since $(L_0)_{k}$ is trivial and $\cV_j=0$ for $j<0$. The layers are normal,
closed, connected and simply connected. Let $\Delta=\Lambda\ltimes
\cV_{k-1}(\Z)$, a subgroup because integral base elements preserve
$\cV_{k-1}(\Z)$. Order the generators of $L_0$ and the binomial
monomials of $\cV_{k-1}$ by weight, giving a monomial of polynomial weight
$j$ the group weight $k-j$. A module generator inserted after a base
prefix $h$ contributes its coefficient times $\tau_hA$, which is $A$
plus terms of strictly larger group weight, with integral coefficients
when the prefix is integral. So the ordered coordinates are related to
the raw coordinates $(l,A)$ by a unipotent triangular change, they are
global, and they are integral exactly on $\Delta$; thus $\cH$ is a
presented filtered group of degree at most $k$ with lattice $\Delta$. Its
dimension is at most $C_k(2+D)^{k-1}$. A commutator of two unit
generators is an old commutator, trivial, or, for a unit base generator
$\gamma$ and a binomial monomial $A$, the element
$(1,A-\tau_{\gamma^{-1}}A)$, by the commutator formula just displayed; the
polynomial $A-\tau_{\gamma^{-1}}A$ is integer valued on $\Lambda$, and its
binomial coefficients are bounded by $(2DM)^{O_k(1)}$ by
Lemma~\ref{N:lem:coordfacts}(1) and finite differences of order at most
$k-1$,
so the height of $\cH$ is $(2DM)^{O_k(1)}$. A left displacement
$(h,B)$ of word length $\ell\le1$ has all raw module coefficients bounded
by $(2DM)^{O_k(1)}\ell$: in a word, each module letter contributes its
parameter times its monomial translated by the preceding base word, of
length at most one, and the translates have coefficients
$(2DM)^{O_k(1)}$.

The polynomial $ptP(\sigma(g))$ of $l=(t,g)\in L_0$ lies in $\cV_k$.
Round its binomial coordinates to integers:
\[
            ptP(\sigma(g))=J_0(l)+E(l),\qquad J_0\in\cV_k(\Z),
\]
where the binomial coordinates of $E$ have absolute value at most
$1/2$. The map $\iota(l)=(l,J_0-\tau_lJ_0)$ is a homomorphism
$L_0\to\cH$, since $J_0-\tau_lJ_0+\tau_l(J_0-\tau_hJ_0)=J_0-\tau_{lh}J_0$;
it is filtered by \eqref{N:eq:drop} and maps $\Lambda$ into $\Delta$. Define
\[
 \Psi:H^s\to\cH/\Delta,\qquad
 \Psi(a,y)=\iota\bigl(y/p\bmod1,\ \psi(a)\bigr),
\]
the composition of the polynomial map $(a,y)\mapsto(y/p\bmod1,\psi(a))$
into $L_0/\Lambda$ with the map of quotients induced by $\iota$. It is a
polynomial map of degree at most $k$. Its target depends only on the
model, not on $p$, $J_0$ or $\xi$.

\begin{lemma}[Fibre phase]\label{N:lem:fibrephase}
Let $a\in U$, $y\in H$ and $l=(t,r(a))$ with $t\in\R$, $t\equiv y/p
\pmod1$. Every representative $(l,A)$ of $\Psi(a,y)$ with base exactly
$l$ satisfies
\begin{equation}\label{N:eq:fibrephase}
          e\bigl(E(l)+A(l)\bigr)=e_p(\xi(a)y).
\end{equation}
\end{lemma}

\begin{proof}
Such a representative is $\iota(l)(1,B_0)$ with $B_0\in\cV_{k-1}(\Z)$,
so $A=J_0-\tau_lJ_0+\tau_lB_0$ and $A(l)=J_0(l)-J_0(1)+B_0(1)$, where
$J_0(1),B_0(1)\in\Z$. Hence $E(l)+A(l)\equiv ptP(\sigma(r(a)))
\pmod1$. By~\eqref{N:eq:integralagree}, $pP(\sigma(r(a)))=pF(a)=\xi(a)+pn$
for an integer $n$, and with $t=y/p+n'$ we get
$ptP=yF(a)+n'pF(a)\equiv y\xi(a)/p\pmod 1$.
\end{proof}

\begin{lemma}[Fibrewise Lipschitz bound]\label{N:lem:fibrelip}
There is $R_1\le(2DM(1+R))^{O_k(1)}$ such that for all $a\in H^{s-1}$ and
$y,y'\in H$,
\[
          |v(a,y)-v(a,y')|\le R_1\,d_\word(\Psi(a,y),\Psi(a,y')).
\]
\end{lemma}

\begin{proof}
The comparison is immediate for $a\notin U$, since both values of $v$ vanish. Now let $a\in U$
and $b=d_\word(\Psi(a,y),\Psi(a,y'))$. Take the representative
$\iota(l)$ of $\Psi(a,y)$ with $l=(t,r(a))$, $t\in[0,1)$. For
$\epsilon>0$ there is a left displacement $(h,B)$ of word length
$\ell<b+\epsilon$ with $(h,B)\iota(l)$ representing $\Psi(a,y')$. Its
base $hl$ has $G$-component $h_Gr(a)$ in the coset $\psi(a)=r(a)\Gamma$,
so $h_G=r(a)\gamma r(a)^{-1}$ with $\gamma\in\Gamma$. The projection of
$\cH$ onto $G$ does not increase word length, so
Lemma~\ref{N:lem:coordfacts}(2) bounds the coordinates of $h_G$ by
$(2DM)^{O_k(1)}\ell$ when $\ell\le1$. By Lemma~\ref{N:lem:coordfacts}(4),
$\gamma=1$ once $\ell<c_0:=(2DM)^{-C}$ for a suitable $C=C_k$. Then
$hl=(t',r(a))$ with $|t'-t|\le\ell$, and $(h,B)\iota(l)$ has module part
$A'=B+\tau_h(J_0-\tau_lJ_0)$ with $A'(hl)=B(hl)+A(l)$, where
$A=J_0-\tau_lJ_0$. By Lemma~\ref{N:lem:fibrephase} at both points, the
phase changes modulo one by $E(hl)-E(l)+B(hl)$. Since only the clock
coordinate changes from $l$ to $hl$, $|E(hl)-E(l)|\le(2D(1+R))^{O_k(1)}
\ell$, and $|B(hl)|\le(2DM(1+R))^{O_k(1)}\ell$ by the bound on raw module
coefficients. Neither bound depends on $J_0$. Hence $|v(a,y)-v(a,y')|\le
2\pi(2DM(1+R))^{O_k(1)}\ell$; let $\epsilon\to0$. For $b\ge c_0$ use
$|v|\le1$.
\end{proof}

The estimate compares two points with the same $a$ only. The selected
frequency, the set $U$ and the designated lift may vary discontinuously
with $a$.

\subsection{Positive averaging}\label{N:subsec:posavg}
Let $X_*=\cH/\Delta$, of dimension $D_*$ and height $M_*$, let
$\gamma\in(0,1)$, and put $r_0=\gamma/(2R_1)$. Choose an
$(r_0/4)$-net $\{z_j\}_{j\le J_*}$ of $X_*$ for the word metric, put
$\phi_j(z)=(1-2d(z,z_j)/r_0)_+$ and $\theta_j=\phi_j/\sum_i\phi_i$. Then
$\sum_i\phi_i\ge1/2$, each $\theta_j$ is supported on a set of diameter
at most $r_0$ and has Lipschitz constant $O(J_*/r_0)$, and
$\sum_j\theta_j=1$. Representatives with coordinates in $[0,1)^{D_*}$
and Lemma~\ref{N:lem:coordfacts}(1)--(2) show that a grid of mesh
$r_0(2D_*M_*)^{-C}$ in the unit box yields such a net, so
$J_*\le(2D_*M_*/r_0)^{O(D_*)}$.

Write $w_j(a,y)=\theta_j(\Psi(a,y))$, $b_j(a)=\E_yw_j(a,y)$,
$\tau=\gamma^2/(4J_*)$, and define the operator on functions of
$(a,y)$
\begin{equation}\label{N:eq:operator}
 (TF)(a,y)=\sum_jw_j(a,y)\,
   \frac{\E_zw_j(a,z)F(a,z)}{\tau+b_j(a)} .
\end{equation}

\begin{lemma}[Positive averaging]\label{N:lem:posavg}
$T$ is real, self-adjoint, positive semidefinite and a contraction of
$L^2$ and of $L^\infty$, and if $\gamma\le1/2$ and $\gamma$ is chosen as
above then $\|Tv-v\|_2\le\gamma$.
\end{lemma}

\begin{proof}
On each fibre $T$ has the kernel $\sum_jw_j(a,y)w_j(a,z)/(\tau+b_j(a))$
with respect to the uniform probability in $z$: a sum of rank-one
positive operators, symmetric and nonnegative. Its row averages
$\sum_jw_j(a,y)b_j(a)/(\tau+b_j(a))$ are at most $\sum_jw_j=1$, so $T$
contracts $L^\infty$, and by symmetry and the Schur test it contracts
$L^2$. The missing row mass $\sum_jw_j(a,y)\tau/(\tau+b_j(a))$ lies in
$[0,1]$ and has mean over $y$ equal to $\sum_jb_j\tau/(\tau+b_j)\le
J_*\tau$. A nonzero kernel entry joins two points $y,z$ whose images
under $\Psi(a,\cdot)$ lie in the support of one $\theta_j$, so
$|v(a,z)-v(a,y)|\le R_1r_0=\gamma/2$ by Lemma~\ref{N:lem:fibrelip}. Hence
$|Tv-v|\le\gamma/2+\text{(missing mass)}$ pointwise, and the missing mass
has $L^2$ norm at most $(J_*\tau)^{1/2}=\gamma/2$.
\end{proof}

No quantity used in selecting $\xi$, $U$ or the lifts occurs in $T$: only
the orbit $\Psi$ and the fixed cells.

\subsection{One choice per axis}

\begin{proposition}[Selection on every axis]\label{N:prop:selection}
Let $2\le s\le k$ and let $u:H\to[-1,1]$ satisfy
$\|u\|_{U^{s+1}}\ge d_s>0$. Put $\eta_0=d_s^{2^{s+1}}$ and
$\eta_i=(3\kappa(\eta_{i-1})/4)^2$ for $1\le i\le s$, and suppose $p$
satisfies the conditions of Lemma~\ref{N:lem:realagree} for
$\eta=\eta_0,\ldots,\eta_{s-1}$. There are operators $T_1,\ldots,T_s$,
with $T_i$ of the form~\eqref{N:eq:operator} on axis $i$ built from a
polynomial orbit $\Psi_i:H^s\to X_i$ of degree at most $k$ with
low dimension and moderate height and cells with moderate Lipschitz
constants, such that $P_0=I$, $P_i=P_{i-1}T_iP_{i-1}$ satisfy
\[
            \langle S,P_iS\rangle\ge\eta_i\qquad(0\le i\le s).
\]
Each $P_i$ is a real self-adjoint positive contraction of $L^2$ and of
$L^\infty$, and $P_s$ is a word of length $2^s-1$ in $T_1,\ldots,T_s$
containing every $T_i$.
\end{proposition}

\begin{proof}
The case $i=0$ is $\|S\|_2^2\ge d_s^{2^{s+1}}$. Given $P_{i-1}$, the
function $g=P_{i-1}S$ is real, one-bounded, and
$\langle S,g\rangle\ge\eta_{i-1}$. Apply Lemmas~\ref{N:lem:select}
and~\ref{N:lem:realagree} on axis $i$ with $\eta=\eta_{i-1}$, then
Lemma~\ref{N:lem:posavg} with $\gamma=\kappa(\eta_{i-1})/4$. The
properties of $P_i$ follow from those of $P_{i-1}$ and $T_i$. Since
$0\le T_i\le I$, we have $T_i-T_i^2\ge0$, and therefore
\[
 \langle S,P_iS\rangle=\langle g,T_ig\rangle\ge\|T_ig\|_2^2
   \ge\langle v_i,T_ig\rangle^2
   =\bigl(\langle v_i,g\rangle+\langle T_iv_i-v_i,g\rangle\bigr)^2
   \ge(\kappa-\gamma)^2,
\]
using $\|v_i\|_2\le1$, self-adjointness and~\eqref{N:eq:witness}. This is
$\eta_i$. The dimension, height and Lipschitz bounds were proved above,
with $J=J(\eta_{i-1})$ a fixed power of $2/d_s$.
\end{proof}

\section{Sampling the averaging operators into one nilsequence}\label{N:sec:samples}

\emph{What this section proves.} Proposition~\ref{N:prop:onenil}: the
function $P_sS$ of Proposition~\ref{N:prop:selection} can be replaced by
a single real nilsequence $B$ on $H^s$, of degree at most $k$ with low
dimension and moderate height and Lipschitz constant, still having
polynomially large correlation with $S$. \emph{Why we need it.} The
operators $T_i$ average over all of $H$, which cannot be encoded by a
nilmanifold of bounded complexity; a sample of $2^m-1$ points with $m$
low suffices, and the samples form one Host--Kra cube of each orbit.
\emph{Where it is used.} In Section~\ref{N:sec:diagonal}.

\subsection{Pairwise independent samples}
Number the occurrences of operators in the word $P_s$ by
$l=1,\ldots,L_s$, $L_s=2^s-1$, from left to right, and let $i(l)$ be the
axis of the $l$th occurrence. For each occurrence choose $m$ independent
uniform seeds $y_{l,1},\ldots,y_{l,m}\in H$, independently over $l$, and
the $T_0=2^m-1$ points
\[
       y_l^\nu=\sum_{j=1}^m\nu_jy_{l,j},\qquad 0\ne\nu\in\{0,1\}^m .
\]
These points are uniform and pairwise independent: for distinct nonzero
$\nu,\nu'$ there are coordinates $j,j'$ with
$\det\begin{pmatrix}\nu_j&\nu_{j'}\\ \nu'_j&\nu'_{j'}\end{pmatrix}=\pm1$,
so $(y_l^\nu,y_l^{\nu'})$ is a bijective image of $(y_{l,j},y_{l,j'})$
given the other seeds. Replace both averages over $z$ in the $l$th
occurrence of~\eqref{N:eq:operator} by averages over the points
$z=y_l^\nu$, $\nu\ne0$. The resulting empirical operators $\tilde T$
contract $L^\infty$, because each empirical numerator is bounded by the
corresponding empirical mass when the input is one-bounded.

For $|a|\le b$ and $b,\tilde b\ge0$ one has
\begin{equation}\label{N:eq:ratio}
 \Bigl|\frac{\tilde a}{\tau+\tilde b}-\frac a{\tau+b}\Bigr|
 \le\frac{|\tilde a-a|+|\tilde b-b|}{\tau},
\end{equation}
as one sees by writing the difference as
$(\tilde a-a)/(\tau+\tilde b)+a(b-\tilde b)/((\tau+b)(\tau+\tilde b))$.
For a fixed one-bounded input and a fixed point, each of the two empirical
means in a term has root mean square error at most $T_0^{-1/2}$ by
pairwise independence, so by~\eqref{N:eq:ratio} and Minkowski's
inequality the empirical operator differs from the exact one by at most
$2/(\tau\sqrt{T_0})$ in root mean square at each point.

\begin{lemma}[Empirical word]\label{N:lem:empirical}
Let $\tau_{\min}$ be the smallest $\tau$ among the operators. With
$\tilde P$ the empirical word,
$(\E\|\tilde PS-P_sS\|_2^2)^{1/2}\le2L_s/(\tau_{\min}\sqrt{T_0})$.
\end{lemma}

\begin{proof}
Write $P_s=O_1\cdots O_{L_s}$ and $\tilde P=\tilde O_1\cdots\tilde
O_{L_s}$, and telescope:
\[
 \tilde PS-P_sS=\sum_lO_1\cdots O_{l-1}(\tilde O_l-O_l)F_l,\qquad
 F_l=\tilde O_{l+1}\cdots\tilde O_{L_s}S .
\] The function $F_l$ is
one-bounded and depends only on the seeds of later occurrences, which
are independent of the seeds of occurrence $l$. Conditionally on them,
the previous paragraph bounds the root mean square of
$(\tilde O_l-O_l)F_l$ at every point by $2/(\tau\sqrt{T_0})$, hence its
$L^2$ norm in root mean square. The exact prefix contracts $L^2$.
Minkowski's inequality over $l$ finishes the proof.
\end{proof}

Choose $m\ge1$ minimal with $2L_s/(\tau_{\min}\sqrt{2^m-1})\le\eta_s/2$,
so that $m$ is low, and fix seeds with $\|\tilde PS-P_sS\|_2\le\eta_s/2$.
Then $B=\tilde PS$ is real, $|B|\le1$, and since $\|S\|_2\le1$,
\begin{equation}\label{N:eq:jointcorr}
                    \langle S,B\rangle\ge\beta_s:=\eta_s/2 .
\end{equation}

\subsection{The empirical output is one nilsequence}
Put $q=L_sm$ and index the bits by $\nu=(\nu_1,\ldots,\nu_{L_s})\in
(\{0,1\}^m)^{L_s}$. For $0\le l\le L_s$ define $h^{(l)}(h,\nu)\in H^s$ by
letting its coordinate on axis $i$ be $h_i$ if no occurrence $l'\le l$
has $i(l')=i$, and otherwise $y_{l'}^{\nu_{l'}}$ for the largest such
$l'$, where $y_{l'}^0=0$. The maps $(h,\nu)\mapsto h^{(l)}(h,\nu)$ are
affine jointly in $h$ and the $q$ bits, because which coordinates are
replaced depends only on the fixed order of occurrences. Unwinding the
definitions,
\[
 B(h)=\sum_jw^{(1)}_j(h^{(0)})\,
   \frac{T_0^{-1}\sum_{\nu_1\ne0}w^{(1)}_j(h^{(1)})\,G_2(h^{(1)})}
        {\tau_1+T_0^{-1}\sum_{\nu_1\ne0}w^{(1)}_j(h^{(1)})},
\]
where $w^{(l)}_j=\theta^{(l)}_j\circ\Psi_{i(l)}$ are the weights of the
$l$th occurrence, $G_2$ is the empirical output of the remaining
occurrences, and the arguments $h^{(1)}=h^{(1)}(h,\nu)$ depend on
$\nu_1$ only. Repeating this for $G_2,G_3,\ldots$, the value $B(h)$ is
a fixed function of the orbit values
\[
 \Psi_{i(l)}\bigl(h^{(l-1)}(h,\nu)\bigr),\quad
 \Psi_{i(l)}\bigl(h^{(l)}(h,\nu)\bigr)\qquad
 (1\le l\le L_s,\ \nu\in\{0,1\}^q)
\]
and of the leaf values $S(h^{(L_s)}(h,\nu))$. Every axis occurs in the
word, so every coordinate of $h^{(L_s)}$ is a sample, and the leaf
values are scalars $c_\nu$ independent of $h$.

\parhead{Cube groups as presented groups}
Let $G$ be presented of degree at most $k$, dimension $D$ and height $M$,
with generators $\gamma_j$ of weights $w_j$. In $\cg^q(G)$ take the
one-parameter subgroups $t\mapsto(\omega\mapsto\gamma_j(t\omega^A))$ for
$A\subseteq\{1,\ldots,q\}$ with $|A|\le w_j$, of weight $w_j$, ordered
first by $j$ and then by a fixed order of the subsets, and the filtration
by the subgroups of $G_i$-valued cubes.

\begin{lemma}[Cube groups]\label{N:lem:cubegroup}
This is a presented filtered group of degree at most $k$, dimension at
most $D(1+q)^k$ and height $M$, whose lattice is the set of
$\Gamma$-valued cubes, and the map $\cg^q(G)/\cg^q(\Gamma)\to
(G/\Gamma)^{\{0,1\}^q}$ is injective. Evaluation at a vertex does not
increase word length. If $\Psi:H^s\to G/\Gamma$ is polynomial and
$\phi:H^s\times\{0,1\}^q\to H^s$ is affine, then
$h\mapsto(\Psi(\phi(h,\omega)))_\omega$ is a polynomial map into
$\cg^q(G)/\cg^q(\Gamma)$.
\end{lemma}

\begin{proof}
For fixed $\omega$, the ordered product of the generators with
parameters $t_{j,A}$ is
\[
 \prod_j\gamma_j\Bigl(\sum_At_{j,A}\omega^A\Bigr),
\]
in increasing order of $j$, because the factors with the same $j$ lie in one one-parameter
subgroup. This is an ordered product of generators, so its coordinate $j$
is exactly $\sum_At_{j,A}\omega^A$. By Lemma~\ref{N:lem:cubes}(1) the
parameters are therefore exactly the coefficients of the multilinear
polynomials describing the coordinates of a cube, which gives global
coordinates; by M\"obius inversion over the Boolean lattice a cube is
$\Gamma$-valued exactly when all $t_{j,A}$ are integers, and it is
$G_i$-valued exactly when $t_{j,A}=0$ for $w_j<i$. The commutator of the
unit generators indexed by $(j,A)$ and $(j',A')$ is the map
$\omega\mapsto[\gamma_j(1),\gamma_{j'}(1)]^{\omega^{A\cup A'}}$, the
configuration equal to the old commutator on the upper face indexed by
$A\cup A'$ and to $1$ elsewhere. Its parameters are the coordinates of
the old commutator placed at the subset $A\cup A'$, which is permitted
because $|A\cup A'|\le w_j+w_{j'}$ is at most the weight of every
coordinate in the support of that commutator. So the height is $M$. Two
lifts of the same tuple of cosets differ on the right by a
$\Gamma$-valued cube, which gives injectivity, and a generator
evaluates at a vertex to a generator or to the identity.

For the last statement, let $(h_0;k')$ be a $b$-cube in $H^s$. The
configuration $(\epsilon,\omega)\mapsto\Psi(\phi(h_0+\epsilon\cdot k',
\omega))$ is a $(b+q)$-cube of $G/\Gamma$, because $(\epsilon,\omega)
\mapsto\phi(h_0+\epsilon\cdot k',\omega)$ is an affine cube. Lift it to
a group cube $c(\epsilon,\omega)$. In coordinate $j$ the coefficient of
$\omega^A$ is a multilinear polynomial in $\epsilon$ of degree at most
$w_j-|A|\le w_j$, and by the first paragraph it is the parameter
$t_{j,A}$ of $c(\epsilon,\cdot)$. By Lemma~\ref{N:lem:cubes}(1) applied to
the presented group $\cg^q(G)$, $\epsilon\mapsto c(\epsilon,\cdot)$ is a
$b$-cube of $\cg^q(G)$.
\end{proof}

\begin{proposition}[One nilsequence]\label{N:prop:onenil}
In the situation of Proposition~\ref{N:prop:selection}, there are a
presented filtered nilmanifold $Y$ of degree at most $k$, low dimension
and moderate height, a polynomial map $\Upsilon:H^s\to Y$ and a function
$\mathrm{Dec}:Y\to[-1,1]$ with moderate word-Lipschitz constant such
that $B=\mathrm{Dec}\circ\Upsilon$ satisfies~\eqref{N:eq:jointcorr}.
\end{proposition}

\begin{proof}
For each occurrence $l$ take the two arrays
\[
 h\mapsto\bigl(\Psi_{i(l)}(h^{(l-1)}(h,\nu))\bigr)_\nu,\qquad
 h\mapsto\bigl(\Psi_{i(l)}(h^{(l)}(h,\nu))\bigr)_\nu,
\]
including the rows with zero bit blocks, and let $\Upsilon$ be the product
of these $2L_s$ arrays.
By Lemma~\ref{N:lem:cubegroup} it is a polynomial map into the product
$Y$ of $2L_s$ cube nilmanifolds, of dimension at most
$2L_s\max_iD_i(1+q)^k$, which is low, and moderate height.

Define $\mathrm{Dec}$ on all of $Y$ by the nested empirical formula: at
level $l$, evaluate the outer array at the vertex obtained by setting the
current and later bit blocks to zero, and the inner array at the vertices
obtained by setting the later bit blocks to zero, apply the cell
functions $\theta^{(l)}_j$, and form the ratios of~\eqref{N:eq:operator}
with empirical averages over $\nu_l\ne0$, using the same inner weights in
each numerator and denominator; at the leaves use the scalars $c_\nu$.
By induction from the leaves, every level is one-bounded at every point
of $Y$, because each numerator is bounded by its denominator's mass.
On $\Upsilon(H^s)$ this formula is $B$.

For the Lipschitz bound, suppose the level below is one-bounded and
$A_{l+1}$-Lipschitz. The child value at $\nu\ne0$ has weight
\[
 w_\nu=\sum_j\theta_j(\text{outer})
 \frac{T_0^{-1}\theta_j(\text{inner}_\nu)}{\tau+m_j},
 \qquad m_j=T_0^{-1}\sum_{\nu'\ne0}\theta_j(\text{inner}_{\nu'}).
\]
Thus $\sum_{\nu\ne0}w_\nu=\sum_j\theta_j(\text{outer})m_j/(\tau+m_j)\le1$.
Varying only the child values costs at most $A_{l+1}$ times the distance.
Changing the outer weights with
the child values fixed costs at most $J_*\max_j\Lip(\theta_j)$ times the
distance, since each ratio is bounded by one. Changing the inner weights
costs at most $2\max_j\Lip(\theta_j)/\tau$ times the distance,
by~\eqref{N:eq:ratio}. Evaluation at a vertex and projection to a factor
do not increase distances. So
$A_l\le A_{l+1}+J_*\max\Lip(\theta_j)+2\max\Lip(\theta_j)/\tau$, which is
moderate after the fixed number $L_s$ of levels. The number of leaves
enters neither the dimension nor the correlation.
\end{proof}

\section{From the joint estimate to one variable, and the prime case}\label{N:sec:diagonal}
The reduction to a diagonal and the comparison of slopes follow the
strategy of Manners \cite[Lemmas 5.5.1--5.5.5]{M}.

\emph{What this section proves.} Proposition~\ref{N:prop:prime}, the
inverse theorem on $\Z/p\Z$ for primes $p$ large in terms of $\delta$,
with a nilsequence of low dimension and moderate height and Lipschitz
constant. \emph{Why we need it.} Section~\ref{N:sec:samples} gives a
nilsequence $B$ of $s$ variables correlating with $S_su$; we must return
to one variable, lowering the order by one each time. \emph{Where it is
used.} In Section~\ref{N:sec:period}.

\subsection{Gowers norms}
For functions $f_\omega:H\to\C$, $\omega\in\{0,1\}^r$, on a finite
abelian group put
$\langle(f_\omega)\rangle=\E_{x,h}\prod_\omega\mathcal C^{|\omega|}
f_\omega(x+\omega\cdot h)$, so that $\|f\|_{U^r}^{2^r}=\langle(f)\rangle$
with all $f_\omega=f$. The Gowers--Cauchy--Schwarz inequality
$|\langle(f_\omega)\rangle|\le\prod_\omega\|f_\omega\|_{U^r}$ holds:
fix all steps but $h_r$; the average over $x$ and $h_r$ factorizes as the
product of the averages over the two faces $\omega_r=0,1$, so
Cauchy--Schwarz over the other steps bounds $|\langle(f_\omega)\rangle|$
by the geometric mean of the two inner products in which one face is
copied onto the other, with conjugation on the copy; repeating in all
directions gives the claim. Expanding $\|f_1+f_2\|_{U^r}^{2^r}$ as a sum
of $2^{2^r}$ inner products and applying the inequality to each gives the
triangle inequality $\|f_1+f_2\|_{U^r}\le\|f_1\|_{U^r}+\|f_2\|_{U^r}$.

\subsection{Diagonal reduction}

\begin{lemma}[Diagonal reduction]\label{N:lem:diagonal}
Let $p>s\ge2$ be prime, $u:H\to[-1,1]$ and $B:H^s\to[-1,1]$ with
$\E_hS_su(h)B(h)\ge\beta>0$. There are $a\in H^s$, $c\in H$, translates
$v_1,\ldots,v_{b_s}\in H$ and $t\in H$, with $b_s=(s!)^{s-1}$, such that
\[
 W(x)=\prod_{q=1}^{b_s}B\bigl(a+(c(x+t)+v_q)(1,\ldots,1)\bigr)
 \quad\text{satisfies}\quad \|u\cdot W\|_{U^s}\ge\beta^{b_s}.
\]
\end{lemma}

\begin{proof}
For each $t$ the map $a\mapsto a+t(1,\ldots,1)$ is a bijection of $H^s$,
so $\E_{a,t}S_su(a+t\mathbf 1)B(a+t\mathbf1)\ge\beta$; fix $a$ with
$|\E_tS_su(a+t\mathbf1)g(t)|\ge\beta$, $g(t)=B(a+t\mathbf 1)$. Grouping
the vertices by $|\omega|=i$ gives
\[
 \Bigl|\E_{x,t}u(x)g(t)\prod_{i=1}^sF_i(x+it)\Bigr|\ge\beta,\qquad
 F_i(y)=\prod_{|\omega|=i}u(y+\omega\cdot a).
\]
For $i=1,\ldots,s$ in turn, with the earlier increments $h_1,\ldots,
h_{i-1}$ fixed, condition on $x+it$. All the current copies of $F_i$ are
functions of $x+it$ and the earlier increments, so Cauchy--Schwarz over
these variables removes them and replaces the remaining product by two
copies, at $(x,t)$ and at $(x+h_i,t-h_i/i)$ with $h_i$ uniform: these are
two conditionally independent uniform pairs with the same value of
$x+it$. All factors are real.
After $s$ steps, with the earlier increments averaged at each step,
\begin{equation}\label{N:eq:Cc}
 C_c(u,g):=\E_{h\in H^s}S_su(h)\,S_sg(c_1h_1,\ldots,c_sh_s)\ge\beta^{2^s},
 \qquad c_i=-1/i ,
\end{equation}
since the final average factorizes into the average over $x$ of the
$u$-product and the average over $t$ of the $g$-product.

Now let $c$ be any tuple of nonzero multipliers and fix the increments
other than $h_i$. Then $S_su(h)=\E_xU(x)U(x+h_i)$ and
$S_sg(c\cdot h)=\E_tV(t)V(t+c_ih_i)$, where $U$ and $V$ are the products
over the faces $\omega_i=0$. Let $a_\xi=|\widehat U(\xi)|^2$ and
$b_\xi=|\widehat V(\xi)|^2$; they are nonnegative and even, since $U,V$
are real, and have sums at most one. The average over $h_i$ is
$A=\sum_\xi a_\xi b_{c_i^{-1}\xi}$. For a positive integer $l$ coprime to
$p$, Jensen's inequality (with the missing mass $1-\sum a_\xi$ placed at
the value zero) and the diagonal term of an $l$-fold convolution give
\[
 A^l\le\sum_\xi a_\xi b_{c_i^{-1}\xi}^l\le
 \sum_\xi a_\xi\,(b^{*l})_{lc_i^{-1}\xi},
\]
where $b^{*l}$ is the unnormalized $l$-fold convolution on the dual
group. The function $w\mapsto\E_tV(t)V(t+w)$ has Fourier coefficients
$b_\xi$, so its $l$th power has coefficients $(b^{*l})_\xi$, and its $l$th
power is the average over independent uniform $v_1,\ldots,v_l$ of the
autocorrelation of $t\mapsto\prod_qV(t+v_q)$. Hence the right side is
$\E_vC_{c'}(u,\tilde g_v)$ restricted to fixed other increments, where
$c'_i=c_i/l$, $c'_j=c_j$ otherwise, and $\tilde g_v(t)=\prod_qg(t+v_q)$.
Averaging over the other increments and using Jensen, some $v$ satisfies
$C_{c'}(u,\tilde g_v)\ge C_c(u,g)^l$. Apply this with $l=s!/i$ for
$i=1,\ldots,s$; all these $l$ have prime factors at most $s<p$. Then every
multiplier becomes $-1/s!$ and $g$ is replaced by a product of
$\prod_i(s!/i)=(s!)^{s-1}=b_s$ translates. Writing $G$ for this product
and $W_0(x)=G(-x/s!)$, we have $S_sG(-h/s!)=S_sW_0(h)$, so
\[
 \E_t\|u\cdot W_0(\cdot+t)\|_{U^s}^{2^s}=\E_hS_su(h)S_sW_0(h)
 \ge\beta^{2^sb_s},
\]
the equality by independence of the base points of the two
$s$-cubes. Choose $t$ accordingly; then $W=W_0(\cdot+t)$ has the stated
form with $c=-1/s!$.
\end{proof}

\subsection{The prime case}
For a starting threshold $0<\delta_*\le1$ compute, before choosing $p$,
the finite table
\begin{equation}\label{N:eq:table}
\begin{gathered}
 d_k=\delta_*/2,\qquad \eta_{s,0}=d_s^{2^{s+1}},\qquad
 \eta_{s,i}=(3\kappa(\eta_{s,i-1})/4)^2\quad(1\le i\le s),\\
 d_{s-1}=(\eta_{s,s}/2)^{b_s}\quad(s=k,k-1,\ldots,2),\qquad
 \chi_*=d_1^2 ,
\end{gathered}
\end{equation}
with $\kappa$ as in~\eqref{N:eq:witness}. All entries are at least
$(\delta_*/2)^{C}$, with $C$ depending on $k$ and the constants of
Theorem~\ref{N:thm:sparse}. Require $p>k$, and require that $p$ satisfies
the hypotheses of Lemma~\ref{N:lem:realagree} for every $\eta=\eta_{s,i}$
in the table. The lemma is applied only at these tabulated thresholds:
at stage $(s,i)$ the actual correlation is at least $\eta_{s,i-1}$, so
the actual density of exact cubes is at least $1/J(\eta_{s,i-1})$ and we
apply Theorem~\ref{N:thm:sparse} with $K=J(\eta_{s,i-1})$. This avoids any
monotonicity assumption on the thresholds.

\begin{proposition}[Prime case]\label{N:prop:prime}
Let $k\ge1$. There is $C$ such that for $0<\delta_*\le1$ and every prime
$p$ satisfying the requirements above (for $k=1$ none), every
$f:\Z/p\Z\to\C$ with $|f|\le1$ and $\|f\|_{U^{k+1}}\ge\delta_*$ satisfies
\[
             \Bigl|\E_xf(x)\Phi(x)\Bigr|\ge\chi_*\ge(\delta_*/2)^C
\]
for some $\Phi=F\circ\psi$, where $\psi:\Z/p\Z\to X$ is a polynomial map
into a presented nilmanifold of degree at most $k$, of dimension at most
$C\log_2^C(2/\delta_*)$ and height at most $\exp(C\log_2^C(2/\delta_*))$,
and $F:X\to\C$ is one-bounded with word-Lipschitz constant at most
$\exp(C\log_2^C(2/\delta_*))$.
\end{proposition}

\begin{proof}
One of $\Re f,\Im f$ has $U^{k+1}$ norm at least $d_k=\delta_*/2$, by
the triangle inequality. Call it $u_k$; it is real and one-bounded. For
$s=k,k-1,\ldots,2$, given a real one-bounded $u_s$ with
$\|u_s\|_{U^{s+1}}\ge d_s$, apply Propositions~\ref{N:prop:selection}
and~\ref{N:prop:onenil} with the thresholds $\eta_{s,i}$ to get $B_s$ with
$\langle S_su_s,B_s\rangle\ge\eta_{s,s}/2$, and then
Lemma~\ref{N:lem:diagonal} to get $W_s$ with $u_{s-1}=u_sW_s$ satisfying
$\|u_{s-1}\|_{U^s}\ge d_{s-1}$. Each $W_s$ is a product of $b_s$
compositions of $B_s$ with affine maps $H\to H^s$, so it is a one-bounded
nilsequence of degree at most $k$ on the product of $b_s$ copies of the
target of $B_s$, with Lipschitz constant at most $b_s$ times that of
$B_s$, by telescoping and since projections contract. For $k=1$ start
here with $u_1=u_k$. At the end, $\|u_1\|_{U^2}^4=\sum_\xi|\widehat
u_1(\xi)|^4\le\max_\xi|\widehat u_1(\xi)|^2$, so some character satisfies
$|\E_xu_1(x)e_p(-\xi x)|\ge d_1^2=\chi_*$. Since
$u_1=u_k\prod_sW_s$, the function $\Phi_0(x)=e_p(-\xi x)\prod_sW_s(x)$
satisfies $|\E u_k\Phi_0|\ge\chi_*$. It is a nilsequence on the product
of the targets of the $W_s$ and a circle, with the stated bounds, since
there are at most $k$ factors. Finally $u_k=(f+\bar f)/2$ or
$(f-\bar f)/(2i)$, so $|\E f\Phi_0|\ge\chi_*$ or $|\E f\bar\Phi_0|\ge
\chi_*$, and $\bar\Phi_0$ is a nilsequence with the same model.
\end{proof}

\section{Every cyclic order: a long prime and a suspension}\label{N:sec:period}

\emph{What this section proves.} Proposition~\ref{N:prop:allN}: the
conclusion of Proposition~\ref{N:prop:prime} holds on $\Z/N\Z$ for every
$N$, with a \emph{linear} orbit $n\mapsto g^n\Delta$ of least period $N$
on a nilmanifold of low dimension and moderate height, and a test of
moderate Lipschitz constant. \emph{Why we need it.} The prime case lives
on $\Z/p\Z$ with $p$ huge in terms of $\delta$, and its orbit is a
polynomial map, not a linear orbit with period $N$. \emph{Where it is
used.} In Section~\ref{N:sec:resolution}.

\subsection{Small orders and characters}
Fix once and for all a Lipschitz function $\rho:\T\to[0,1]$, not
identically zero, supported in $(0,1/2)$. By Riemann sums there are
$N_0$ and $c_0>0$, depending only on $\rho$, such that
$\E_{n\in\Z/N\Z}\rho(n/N)\ge c_0$ for $N\ge N_0$.

\begin{lemma}[Characters]\label{N:lem:character}
Let $\xi\in\Z/N\Z$. The function $n\mapsto e(-\xi n/N)$ is
$F(g^n\Z^2)$ for $G=\R^2$ with two generators of weight one, $\Gamma=\Z^2$,
$g=(-\xi/N,1/N)$ and $F(t_1,t_2)=e(t_1)$, and $F/(1+2\pi)$ satisfies
$\|F/(1+2\pi)\|_\infty+\max(\Lip_\word,\Lip_\chain)(F/(1+2\pi))\le1$.
Here $g^N\in\Z^2$ and $g^n\notin\Z^2$ for $0<n<N$, and all commutators
and structure constants vanish, so the height and the Lie rationality are
one in the sense of Definition~\ref{N:def:presented}.
\end{lemma}

\begin{proof}
The second coordinate of $g^n$ is $n/N$, which is an integer exactly when
$N\mid n$. A chain from $x$ to $y$ in $\R^2$ changes the first coordinate
by at most the sum of the sup norms of its steps, so for points of
$\R^2/\Z^2$ the circle distance $\|x_1-y_1\|_\T$ of the first coordinates
is at most $d_\chain(x,y)\le d_\word(x,y)$, and
$|e(t)-e(t')|\le2\pi\|t-t'\|_\T$.
\end{proof}

If $N<N_0$, then $\delta\le\|f\|_{U^{k+1}}\le\sum_\xi|\widehat f(\xi)|$
by the triangle inequality, since characters have Gowers norm one; so
some $|\widehat f(\xi)|\ge\delta/N_0$, and Lemma~\ref{N:lem:character}
gives correlation $\delta/(N_0(1+2\pi))$ with a nilsequence of dimension
two. For $k=1$ and every $N$,
$\|f\|_{U^2}^4=\sum|\widehat f|^4\le\max|\widehat f|^2$ gives
$|\widehat f(\xi)|\ge\delta^2$ for some $\xi$.

\subsection{Transfer to a long prime}
Let $k\ge2$, $N\ge N_0$, $|f|\le1$ on $\Z/N\Z$ and
$\|f\|_{U^{k+1}}\ge\delta$. Since
$f(n)=\mu_N^{-1}\E_bf(n)\rho((n-b)/N)$ with
$\mu_N=\E_n\rho(n/N)\ge c_0$, the triangle inequality gives $b$ with
$\|f(\cdot)\rho((\cdot-b)/N)\|_{U^{k+1}}\ge c_0\delta$. Translating,
\[
 f_1(n)=f(n+b)\rho(n/N)\quad\text{satisfies}\quad
 \|f_1\|_{U^{k+1}(\Z/N\Z)}\ge c_0\delta .
\]
Put $r=k+1$ and let $\cD\subseteq\R^{r+1}$ be the polytope of
$(x,h)$ with $0\le x+\omega\cdot h<1/4$ for all $\omega\in\{0,1\}^r$; it
is bounded, has $O_k(1)$ facets and positive volume $v_k$. For a prime
$p$ write $[x]_p\in\{0,\ldots,p-1\}$ and define on $\Z/p\Z$
\[
             f_p(x)=\ind_{[0,p/4)}([x]_p)\,f_1([x]_p\bmod N).
\]

\begin{lemma}[Counting short cubes]\label{N:lem:shortcubes}
For primes $p\ge N$,
$\|f_p\|_{U^r(\Z/p\Z)}^{2^r}=v_k\|f_1\|_{U^r(\Z/N\Z)}^{2^r}+O_k(N/p)$.
\end{lemma}

\begin{proof}
If an $r$-cube of $\Z/p\Z$ has all vertices in the residue interval
$[0,p/4)$, the representatives $[\cdot]_p$ of its vertices form an
integer affine cube: on each two-dimensional face the two opposite sums
are congruent modulo $p$ and lie in $[0,p/2)$, hence equal, and a
configuration all of whose square faces are parallelograms is affine.
Conversely each integer point $(x,h)\in p\cD$ gives such a cube, and
distinct integer points give distinct cubes, since the base and the
differences from it are read from the representatives. So
\[
 \|f_p\|_{U^r}^{2^r}=p^{-r-1}\sum_{(x,h)\in p\cD\cap\Z^{r+1}}
   \prod_\omega\mathcal C^{|\omega|}f_1((x+\omega\cdot h)\bmod N).
\]
The summand depends only on $(x,h)$ modulo $N$. In each residue class
modulo $N$ the number of points of $p\cD$ is
$v_k(p/N)^{r+1}+O_k((1+p/N)^r)$, by counting unit cells of the rescaled
lattice that meet the boundary of $(p/N)\cD$, which lies in the union of
$O_k(1)$ hyperplanes within a box of side $O_k(1+p/N)$. Summing over the
$N^{r+1}$ classes with weights of modulus at most one gives the claim.
\end{proof}

Set $\delta_*=(v_k/2)^{2^{-r}}c_0\delta$, compute the table
\eqref{N:eq:table} for $\delta_*$, and choose a prime $p\ge N$ satisfying
the requirements of Proposition~\ref{N:prop:prime}, so large that the error
in Lemma~\ref{N:lem:shortcubes} is at most $v_k(c_0\delta)^{2^r}/2$ and
$N/p\le\min(\chi_*/2,1/4)$. Then $\|f_p\|_{U^r}\ge\delta_*$, and
Proposition~\ref{N:prop:prime} gives a polynomial $\psi:\Z/p\Z\to X$ and a
test $F_p$ with $|\E_xf_p(x)F_p(\psi(x))|\ge\chi_*$. There is no upper
bound on $p$.

\begin{lemma}[A complete block]\label{N:lem:block}
There is $\beta\in\Z$ with $0\le\beta N$ and $\beta N+N\le\lceil p/4\rceil$
such that $|\E_{n\in\{0,\ldots,N-1\}}f_1(n)F_p(\psi(\beta N+n))|\ge
\chi_*$.
\end{lemma}

\begin{proof}
The function $f_p$ vanishes outside the active interval
$\{0,\ldots,\lceil p/4\rceil-1\}$. Write $\lceil p/4\rceil=BN+u$ with
$0\le u<N$. The last $u$ points of the active interval contribute at
most $u/p<N/p$ to the correlation, so the $B$ complete blocks
$\{\beta N,\ldots,\beta N+N-1\}$, $0\le\beta<B$, contribute at least
$\chi_*-N/p$, that is,
$\sum_{\beta<B}|\E_nf_1(n)F_p(\psi(\beta N+n))|\ge(p/N)(\chi_*-N/p)$.
Since $B\le p/(4N)+1$ and $N/p\le\min(\chi_*/2,1/4)$, some block has
normalized correlation at least $(\chi_*-N/p)/(1/4+N/p)\ge\chi_*$.
\end{proof}

The map $n\mapsto\psi((\beta N+n)\bmod p)$ is a polynomial map
$\Z\to X=G/\Gamma$, so by Lemma~\ref{N:lem:cubes}(3) it lifts to a
polynomial map $a:\Z\to G$ whose coordinates are polynomials of degree at
most their weights; extend them to real arguments. The coefficients of
$a$ may be arbitrarily large. By Lemma~\ref{N:lem:block},
\begin{equation}\label{N:eq:blockcorr}
     \Bigl|\E_{n\in\{0,\ldots,N-1\}}f(n+b)\rho(n/N)F_p(a(n)\Gamma)\Bigr|
     \ge\chi_* .
\end{equation}

\subsection{Suspension}
We use the suspension construction of Lemma~\ref{S:lem:suspension},
which is a quantitative form, in several variables, of Manners'
construction \cite[Theorem 1.5]{Per}. We recall what it provides, with
$a=1$ variable. Let $G/\Gamma$ be a filtered nilmanifold of degree at
most $k$ with an adapted Mal'cev basis of dimension $d$ and Lie
rationality $M'$, let $Q:\R\to G$ have ordered coordinates of degree at
most the respective weights, let $F$ be one-bounded and $B$-Lipschitz on
$G/\Gamma$ for the chain metric, and let $b_*:\R/\Z\to[0,1]$ be
$D'$-Lipschitz and vanish at $0$. Then there are a filtered nilmanifold
$H'/\Delta$ of degree at most $k$, depending only on $G$, its basis and
the number of variables, with an adapted Mal'cev basis of Lie rationality
$O_k(M')$ and dimension $1+\sum_i w_i$, a continuous homomorphism
$h:\R\to H'$ with $h(\Z)\subseteq\Delta$, and a one-bounded $\tilde F$
on $H'/\Delta$ with chain-Lipschitz constant at most
$(1+B)(1+D')(2+d+M')^{O_k(1)}$, such that
\[
 \tilde F(h(v)\Delta)=b_*(v)\,F(Q(\{v\})\Gamma)\qquad(v\in\R),
\]
with $\{v\}\in[0,1)$ the fractional part. In the construction the first
generator of $H'$ is a clock: an element of $H'$ is a pair $(r,t)$ of a
curve and a time, the projection $(r,t)\mapsto t$ is a homomorphism onto
$\R$, it maps $\Delta$ into $\Z$, and $h(v)$ has time $v$. The bounds do
not depend on the coefficients of $Q$.

\begin{lemma}[Left translation]\label{N:lem:lefttrans}
Let $G$ be presented of dimension $D$ and height $M$, let $b_0\in G$ have
coordinates in $[0,1]$, and let $F$ be $L$-Lipschitz on $G/\Gamma$ for
the word metric. Then $x\mapsto F(b_0x)$ is
$(2DM)^{O_k(1)}L$-Lipschitz.
\end{lemma}

\begin{proof}
A word for $yx^{-1}$ can be cut into words of length at most one. For
such a word $u$, the coordinates of $b_0ub_0^{-1}$ are bounded by
$(2DM)^{O_k(1)}\|u\|_\word$ by Lemma~\ref{N:lem:coordfacts}(1)--(2), since
the conjugation is a polynomial map vanishing at $u=1$ on a bounded
set, and its word length is at most $D$ times that. Since
$(b_0y)(b_0x)^{-1}=b_0yx^{-1}b_0^{-1}$ is the product of these
conjugates, the claim follows on $G$ and hence on $G/\Gamma$.
\end{proof}

\begin{proposition}[All cyclic orders]\label{N:prop:allN}
Let $k\ge1$. There is $C$ such that for every $N\ge1$, $0<\delta\le1$
and $f:\Z/N\Z\to\C$ with $|f|\le1$ and $\|f\|_{U^{k+1}}\ge\delta$ there
are a presented filtered group $G$ of degree at most $k$ with lattice
$\Gamma$, $g\in G$ with $g^N\in\Gamma$ and $g^n\notin\Gamma$ for
$0<n<N$, and a one-bounded $F$ on $G/\Gamma$, such that
\begin{gather*}
 \dim G\le C\log^C(2/\delta),\qquad
 \text{height}\le\exp(C\log^C(2/\delta)),\\
 \Lip_\word F\le\exp(C\log^C(2/\delta)),\qquad
 \Bigl|\E_nf(n)F(g^n\Gamma)\Bigr|\ge(\delta/2)^C ,
\end{gather*}
with logarithms to base two.
\end{proposition}

\begin{proof}
For $k=1$ or $N<N_0$ use Lemma~\ref{N:lem:character}. Otherwise
take~\eqref{N:eq:blockcorr}. By Lemma~\ref{N:lem:heightrat} the nilmanifold
$X$ of Proposition~\ref{N:prop:prime} has Lie rationality
$\exp(O(\log^{O(1)}(2/\delta)))$, and by Lemma~\ref{N:lem:coordfacts}(3)
$F_p$ is chain-Lipschitz with a moderate constant. Apply the suspension
with $Q(v)=a(Nv)$, $b_*=\rho$ and $F=F_p$. For an integer $n$,
$\{n/N\}=[n]_N/N$, so $\tilde F(h(n/N)\Delta)=\rho(n/N)F_p(a([n]_N)\Gamma)$,
and with $g_0=h(1/N)$, a homomorphism image, $h(n/N)=g_0^n$. Hence
\[
 \Bigl|\E_{n\in\Z/N\Z}f(n+b)\tilde F(g_0^n\Delta)\Bigr|\ge\chi_* .
\]
Here $g_0^N=h(1)\in\Delta$, and $g_0^n\in\Delta$ forces the time $n/N$ to
be an integer, so $g_0$ has least period $N$. Factor
$g_0^{-b}=a_0\lambda$ with $\lambda\in\Delta$ and the coordinates of
$a_0$ in $[0,1)$. Then $g_0^{n-b}\Delta=a_0(\lambda g_0\lambda^{-1})^n
\Delta$. With $g=\lambda g_0\lambda^{-1}$, which has the same least period,
and $F(x)=\tilde F(a_0x)$, substituting $n\mapsto n-b$ gives
$|\E_nf(n)F(g^n\Delta)|\ge\chi_*$. By Lemma~\ref{N:lem:heightrat} the
height of $H'$ is moderate, and by Lemmas~\ref{N:lem:coordfacts}(3)
and~\ref{N:lem:lefttrans} the word-Lipschitz constant of $F$ is moderate.
The dimension $1+\sum_iw_i\le1+k\dim X$ is low.
\end{proof}

\section{Unit heights and the normalized test}\label{N:sec:resolution}

\emph{What this section proves.} Proposition~\ref{N:prop:resolution}: a
nilsequence with moderate height and Lipschitz constant can be rewritten
on a nilmanifold whose height and Lie rationality are both one, with
dimension larger only by a low factor and with a test function whose
supremum plus Lipschitz constant is at most a low power of the
dimension. \emph{Why we need it.} Dividing the test of
Proposition~\ref{N:prop:allN} by its moderate Lipschitz constant would lose
a quasipolynomial factor in the correlation. Instead we trade resolution
for dimension. \emph{Where it is used.} In the proof of
Theorem~\ref{N:thm:main} at the end of this section.

The construction combines two classical devices. The right-translation
representation of a nilpotent group on polynomials in its coordinates goes
back to Jennings; see Gul and Wei\ss\ \cite{GW} for its history. In fixed
degree it has polynomial dimension, and its image consists of unipotent
matrices whose elementary matrices have unit structure constants
(compare Lemma~\ref{S:lem:unitri}, where the embedding is used
qualitatively). A family of dyadic conjugates of this embedding then makes
the inverse map uniformly Lipschitz at a scale depending only on the
dimension.

\subsection{The unitriangular representation}
Let $G$ be presented of degree at most $k$, dimension $D_0$ and height
$M$, and put $D=1+D_0$. Let $\cW$ be the space of real polynomials on $G$
spanned by the binomial monomials $\binom\sigma\nu$ of weight at most
$k-1$ together with the coordinates $\sigma_j$ of weight $k$. Index this
basis by $v$, with weight $b_v$, the constant monomial having index $0$
and weight $0$, and the coordinate $\sigma_i$ having index $v_i$ and
weight $w_i$. For $g\in G$ let $\iota(g)$ be the matrix of the right
substitution $A\mapsto(x\mapsto A(xg))$ in this basis, its columns being
the images of the basis vectors.

\begin{lemma}\label{N:lem:unitri}
The space $\cW$ is invariant, $\iota$ is a homomorphism, and for
$g\in G_j$ the entry $\iota(g)_{uv}$ vanishes unless $u=v$ or
$b_u\le b_v-j$. Let $U$ be the group of real matrices $I+A$ with
$A_{uv}=0$ unless $b_u<b_v$, filtered by $U_j=\{I+A:A_{uv}=0$ unless
$b_v-b_u\ge j\}$, with the elementary one-parameter subgroups
$t\mapsto I+tE_{uv}$ ordered by increasing gap $b_v-b_u$. Then $U$ is a
presented filtered group of degree at most $k$ whose lattice $\Lambda$ is
the set of integer matrices, whose height and Lie rationality are both
one, and whose dimension is $m_U=O_k(D^{\max(k,2k-3)})$. Moreover
$\iota(G_j)\subseteq U_j$, $\iota(\Gamma)\subseteq\Lambda$, the entries of
$\iota(g)$ are polynomials in $\sigma(g)$ with coefficients bounded by
$(2DM)^{O_k(1)}$, and the map $\cR:U\to G$ defined by
$\sigma_i(\cR(A))=A_{0v_i}$ satisfies $\cR\circ\iota=\id$ and
$\cR(\Lambda)\subseteq\Gamma$. In particular $\iota$ induces an injective
polynomial map $\bar\iota:G/\Gamma\to U/\Lambda$, and
$\bar\iota(g^n\Gamma)=\iota(g)^n\Lambda$.
\end{lemma}

\begin{proof}
By Lemma~\ref{N:lem:coordfacts}(1), for a polynomial $A$ of weighted
degree $b$ the function $x\mapsto A(xg)-A(x)$ is a polynomial of weighted
degree at most $b-j$ in $x$ when $g\in G_j$, since every term contains a
coordinate of $g$, of weight at least $j$. For the coordinates of weight
$k$ this difference has weighted degree at most $k-1$, so $\cW$ is
invariant and the stated vanishing holds. Writing $(\rho_gA)(x)=A(xg)$,
we have $(\rho_g\rho_hA)(x)=(\rho_hA)(xg)=A((xg)h)=(\rho_{gh}A)(x)$, so
$\rho_g\rho_h=\rho_{gh}$, which with columns as images gives
$\iota(g)\iota(h)=\iota(gh)$. Ordered products of the
elementary matrices in increasing gap have each entry equal to its own
parameter plus an integral polynomial in parameters of smaller gap, by
expanding the products along chains of increasing weights; this gives
global coordinates, the filtration by vanishing of smaller gaps, and the
integer matrices as lattice. For two matrix units $E_p,E_q$ at most one
of $E_pE_q$, $E_qE_p$ is nonzero, and every product of three factors from
$\{E_p,E_q\}$ vanishes, because weights strictly increase along nonzero
products. Hence $[I+E_p,I+E_q]$ is $I$ or $I\pm E_r$ for a matrix unit
$E_r$, and $[E_p,E_q]\in\{0,\pm E_r\}$: height and Lie rationality are
one. There are $O_k(D^w)$ basis polynomials of weight $w<k$ and at most
$D$ of weight $k$, and positions pair distinct weights; pairs of weights
below $k$ have weight sum at most $2k-3$, and pairs involving weight $k$
contribute $O_k(D^{k})$. The bounds on the entries follow from
Lemma~\ref{N:lem:coordfacts}(1) and finite differences. If
$\gamma\in\Gamma$, substitution of $\gamma$ preserves the polynomials
taking integer values on $\Z^{D_0}$, and these have integral coefficients
in the binomial basis, so $\iota(\gamma)$ is integral. The coefficient of
the constant in $\iota(g)\sigma_i$ is the value of $x\mapsto\sigma_i(xg)$
at $x=1$, namely $\sigma_i(g)$; this gives $\cR\iota=\id$, and
$\cR(\Lambda)\subseteq\Gamma$ is clear. So $\iota^{-1}(\Lambda)=\Gamma$.
A filtered homomorphism carrying lattice into lattice induces a
polynomial map of quotients.
\end{proof}

For a matrix $A\in U$ write $|A|=\max_{u,v}|(A-I)_{uv}|$. A word of length
$t\le1$ in the elementary generators has $|A|\le\sum_{j=1}^k t^j/j!\le
2t$, by expanding the product; products of more than $k$ matrix units
vanish.

\begin{lemma}[Small displacements]\label{N:lem:smalldisp}
Let $E=4(m_U+1)$, which is at least four times the size of the
matrices in $U$, so that $E=(2D)^{O_k(1)}$. The following hold.
\begin{enumerate}
\item If two cosets of $U/\Lambda$ are at chain distance $\epsilon\le
E^{-1}$, then some $A\in U$ with $|A|\le E\epsilon$ maps the first to
the second by left multiplication.
\item Two elements $A,A'\in U$ with $|A|,|A'|\le E^{-1}$ that map the
same coset to the same coset are equal.
\item There is $C_0=C_0(k)$ such that if $g,h\in G$ have coordinates in
$[0,1)$, $A\in U$, $|A|\le(2DM)^{-C_0}$ and
$A\iota(g)\Lambda=\iota(h)\Lambda$, then
$d_{G/\Gamma,\word}(g\Gamma,h\Gamma)\le D|A|$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), if $\epsilon=0$ take $A=I$. Otherwise, by
Lemma~\ref{N:lem:coordfacts}(3) there is a word of length at most
$2m_U\epsilon\le1$ in the elementary generators mapping a representative
of the first coset into the second, and it gives $|A|\le4m_U\epsilon\le
E\epsilon$. For~(2), if $Ax\Lambda=A'x\Lambda$ then $B=A'^{-1}A=
x\lambda x^{-1}$ with $\lambda\in\Lambda$. Suppose $B\ne I$ and let $j$ be
the least gap at which $B-I$ has a nonzero entry. Then $\lambda-I$ also
has least nonzero gap $j$, and in the gap-$j$ positions the entries of
$B$ and $\lambda$ agree, because the gap-$j$ entries of an element of
$U_j$ are its coordinates of gap $j$ and Lemma~\ref{N:lem:coordfacts}(4)
and~(5) apply in $U$; so they are integers, not all zero. Since
$A-A'=A'(B-I)$ and $A'-I$ has only positive gaps, the gap-$j$ entries of
$A-A'$ equal those of $B-I$. Hence $|A-A'|\ge1$, while
$|A-A'|\le|A|+|A'|\le2/E<1$, a contradiction.
For~(3), $\lambda=\iota(h)^{-1}A\iota(g)$ is integral and differs from
$\iota(h^{-1}g)=\iota(h)^{-1}\iota(g)$ by at most $(2DM)^{O_k(1)}|A|$ in
every entry, because the entries of $\iota(h)^{-1}$ and $\iota(g)$ are
bounded. The map $\iota\cR$ is polynomial with Lipschitz constant
$(2DM)^{O_k(1)}$ on the resulting bounded set of matrices and fixes
$\iota(h^{-1}g)$. Hence the integral matrices $\lambda$ and
$\iota\cR(\lambda)$ differ by less than one in every entry when $C_0$ is
large, so they are equal, and $A=\iota(h)\lambda\iota(g)^{-1}=
\iota(h\cR(\lambda)g^{-1})$. Now $h\cR(\lambda)\in h\Gamma$ and
$h\cR(\lambda)g^{-1}=\cR(A)$, whose coordinates are the entries
$A_{0v_i}$, so
$d(g\Gamma,h\Gamma)\le\|\cR(A)\|_\word\le D|A|$.
\end{proof}

\subsection{Dyadic copies}
For a positive integer $b$ the map $\delta_b$ multiplying each entry of
gap $w$ by $b^w$ is conjugation by a diagonal matrix. It is a filtered
automorphism of $U$ carrying $\Lambda$ into $\Lambda$, and
$|\delta_bA|\ge b|A|$, $|\delta_2A|\le2^k|A|$.

\begin{proposition}[Resolution]\label{N:prop:resolution}
Let $G/\Gamma$ be presented of degree at most $k$, dimension $D_0$ and
height $M$, $D=1+D_0$, let $g\in G$ have $g^N\in\Gamma$ and
$g^n\notin\Gamma$ for $0<n<N$, and let $F$ be one-bounded on $G/\Gamma$
with $\Lip_\word F\le R$, $R\ge2$. There are a presented filtered group
$Y$ of degree at most $k$ with height and Lie rationality one, of
dimension $O_k(D^{\max(k,2k-3)}\log(2DMR))$, its integer lattice
$\Lambda_Y$, an element $g_Y\in Y$ with $g_Y^N\in\Lambda_Y$ and
$g_Y^n\notin\Lambda_Y$ for $0<n<N$, and $F_Y:Y/\Lambda_Y\to\C$ with
\[
 F_Y(g_Y^n\Lambda_Y)=\frac{F(g^n\Gamma)}{1+\sqrt2\,2^{k+2}E^2}\quad
 (n\in\Z),\qquad
 \|F_Y\|_\infty+\max(\Lip_\word F_Y,\Lip_\chain F_Y)\le1 .
\]
\end{proposition}

\begin{proof}
Let $j$ be minimal with $2^j\ge E(2DM)^{C_0+2}R$, put $Y=U^{j+1}$ with
the product presentation, and $\Theta=(\delta_{2^i}\iota)_{0\le i\le j}$.
The factor $i=0$ makes the induced map of quotients injective and
gives $\Theta(g)^n\in\Lambda^{j+1}$ exactly when $g^n\in\Gamma$; put
$g_Y=\Theta(g)$. Products of presented groups have the larger of the two
heights and Lie rationalities, here one.

Let $x,y\in G/\Gamma$ with representatives in the unit box, and suppose
$\epsilon=d_\chain(\Theta x,\Theta y)<(2^{k+1}E^2)^{-1}$. Projections
to the factors do not increase distances, so by
Lemma~\ref{N:lem:smalldisp}(1) there are displacements $A_i$ in the factors
with $|A_i|\le E\epsilon$. Applying $\delta_2$ to the relation for $A_i$
shows that $\delta_2A_i$ is a displacement for factor $i+1$, of size at
most $2^kE\epsilon<E^{-1}$; by Lemma~\ref{N:lem:smalldisp}(2),
$A_{i+1}=\delta_2A_i$. Hence $A_j=\delta_{2^j}A_0$ and
$|A_0|\le2^{-j}|A_j|\le2^{-j}E\epsilon\le(2DM)^{-C_0}$, and
Lemma~\ref{N:lem:smalldisp}(3) gives $d_\word(x,y)\le D2^{-j}E\epsilon\le
\epsilon/R$. Therefore on the image $\Theta(G/\Gamma)$ the function
$F\circ\Theta^{-1}$ satisfies $|F(x)-F(y)|\le
d_\chain(\Theta x,\Theta y)$ for close pairs, and
$|F(x)-F(y)|\le2\le2^{k+2}E^2d_\chain(\Theta x,\Theta y)$ otherwise.
Extend its real and imaginary parts from the image to $Y/\Lambda_Y$ by
the McShane formula $\inf_z(\phi(z)+L\,d_\chain(\cdot,z))$ with
$L=2^{k+2}E^2$, and compose with the nearest-point retraction of $\C$
onto the closed unit disc, which is $1$-Lipschitz and does not change
values on the image. The result is one-bounded and chain-Lipschitz with
constant at most $\sqrt2L$, hence word-Lipschitz with the same constant
since $d_\chain\le d_\word$. Divide by $1+\sqrt2L$.
\end{proof}

\subsection{Proof of the main theorem}

\begin{proof}[Proof of Theorem~\ref{N:thm:main}]
Let $s\ge2$, $k=s-1$, and $f$ as in the theorem. By
Proposition~\ref{N:prop:allN} there are $G,\Gamma,g,F$ with
$|\E_nf(n)F(g^n\Gamma)|\ge(\delta/2)^C$, $\dim G$ low, and height and
word-Lipschitz constant moderate. Apply Proposition~\ref{N:prop:resolution}.
Its dimension is low, because $\log(2DMR)$ is low, and the normalization
factor $1+\sqrt2\,2^{k+2}E^2$ is a power of the low dimension, so the
correlation remains at least $(\delta/2)^{C'}$. The filtration of $Y$
is proper of degree at most $k=s-1$, the integer lattice is the lattice
of the presentation, and the elementary matrices form an adapted Mal'cev
basis with all structure constants and all coordinates of commutators of
unit generators in $\{-1,0,1\}$.
\end{proof}

\part{The sparse theorem}\label{N:part:sparse}

\section*{Standing conventions for Part~\ref{N:part:sparse}}
Throughout Part~\ref{N:part:sparse} we fix integers $k\ge1$ (the order),
$\ell\ge1$ (the rank) and $a\ge1$ (the exponent), and write
$H=(\Z/p^a\Z)^\ell$ for a prime $p$. Every nontrivial character of $H$
or of any power $H^m$ has order at least $p$; this is the only
arithmetic property of $H$ we use besides the invertibility modulo $p^a$
of integers of absolute value below $p$. All implied constants may
depend on $k,\ell,a$. We work with a parameter $L\ge2$, which in
Section~\ref{N:sec:sparse} will be $\log_2(2K/\eta)$ for the density
parameter $K$ and a tolerance $\eta$. A quantity is \emph{low} if it is at
most $CL^C$ and \emph{moderate} if it is at most $\exp(CL^C)$, where $C$
depends only on the fixed data and may change a bounded number of times.
Sums, products and fixed powers of low quantities are low; a moderate
quantity raised to a low power is moderate. The prime $p$ is always
chosen last, larger than a moderate threshold: all lower bounds on $p$
below are moderate quantities that do not depend on the functions being
studied or on the readout coefficients of any nil-polynomial.

The lists of Definition~\ref{N:def:lists} will have low length and models
of complexity $(D,M,R)$ with $D$ low and $M,R$ moderate, and the integer
coefficients in $\cN_B[\cL]$ will be moderate. We write simply
$\cN[\cL](z)$, the bound $B$ being a moderate quantity that may increase
a bounded number of times. In particular the constant of
Lemma~\ref{N:lem:hierarchy} is moderate. For a tuple $z$ of low length the
number of possible coefficient arrays in $\cN[\cL](z)$ is moderate.

\section{Propagation}\label{N:sec:propagation}

\emph{What this section proves.} Proposition~\ref{N:prop:propagation}: if
all $k$th differences of a function lie in a lower class, and the
function itself lies in the class on a set of reciprocal-moderate
density, then it lies in the class everywhere. \emph{Why we need it.}
The arguments of Part~\ref{N:part:sparse} produce identities on sets of
small density, typically the set of cubes on which one of moderately
many patterns occurs, while the next step needs the identities at every
argument. \emph{Where it is used.} In Sections~\ref{N:sec:integration}
and~\ref{N:sec:sparse}. The section adapts an argument from the earlier
notes behind \cite{PrivU4}; we give the full proof.

\subsection{The setting}
Fix a closed list $\cL$ of degree at most $d$ and low length.
Variables are tuples of elements of $H$; a tuple of $m$ elements of
$H$ is written in bold, $\mathbf x\in H^m$. For tuples
$\mathbf p,\mathbf x,\ldots$ of low total length we use
$\cN[\cL](\mathbf p,\mathbf x,\ldots)$ as in
Definition~\ref{N:def:lists}, the short forms being taken in all the
coordinates of all the listed tuples. By Lemma~\ref{N:lem:compression},
$\cN[\cL]$ evaluated at moderate integral combinations of the
arguments is contained in $\cN[\cL]$ of the arguments, with a moderate
increase of the coefficient bound. We write $\cL_{<d}$ for the
sublist of constants and members of degree less than $d$.

\begin{lemma}[Differences of list expressions]\label{N:lem:listdiff}
Let $V(\mathbf y)$ be a fixed element of $\cN[\cL](\mathbf p,\mathbf y)$,
that is, a fixed integer combination of members of $\cL$ at fixed short
forms in $(\mathbf p,\mathbf y)$, and let $t$ be fixed. For every
$t\ge d+1$ and all
$\mathbf y,\mathbf h_1,\ldots,\mathbf h_t$,
\[
 \Delta_{\mathbf h_1}\cdots\Delta_{\mathbf h_t}V(\mathbf y)\in
 \cN[\cL_{<d}](\mathbf p,\mathbf y,\mathbf h_1,\ldots,\mathbf h_t),
\]
and for every $t\ge1$ the same holds with $\cL$ in place of $\cL_{<d}$.
\end{lemma}

\begin{proof}
A difference in $\mathbf y$ of $F(\lambda(\mathbf p)+\mu(\mathbf y))$,
with $\lambda,\mu$ linear forms, is a difference of $F$ along
$\mu(\mathbf h)$. A $t$-fold difference of a member of degree $i$ is,
for $t\ge i+1$, in $\cN[\cL_{<i}]$ by Corollary~\ref{N:cor:listhierarchy},
at short forms in all the variables after compression; for $t\le i$ it
is a signed sum of members at forms, compressed by
Lemma~\ref{N:lem:compression}. Constants have zero differences.
\end{proof}

\subsection{The propagation proposition}

\begin{proposition}[Propagation]\label{N:prop:propagation}
Let $d\ge0$ and $t\ge1$ be fixed, let $\cL$ be a closed list of degree at
most $d$ and low length, and let $\mathbf p\in H^n$ and $m\ge1$ with
$n,m$ low. Let $U:H^m\to\R$ satisfy
\[
 \Delta_{\mathbf h_1}\cdots\Delta_{\mathbf h_t}U(\mathbf x)\in
  \cN[\cL](\mathbf p,\mathbf x,\mathbf h_1,\ldots,\mathbf h_t)
 \qquad\text{for all }\mathbf x,\mathbf h_1,\ldots,\mathbf h_t\in H^m .
\]
If $U(\mathbf x)\in\cN[\cL](\mathbf p,\mathbf x)$ for $\mathbf x$ in a set
of density at least $\beta$, where $\beta^{-1}$ is moderate, then
$U(\mathbf x)\in\cN[\cL](\mathbf p,\mathbf x)$ for every $\mathbf x$,
with a moderate coefficient bound that depends only on the fixed data,
the low and moderate input bounds and $\beta$, provided $p$ exceeds a
moderate threshold depending on the same quantities.
\end{proposition}

We first prove an elimination rule, and then the proposition, by
induction on $d$ and, for fixed $d$, on $t$.

\begin{lemma}[Elimination]\label{N:lem:elimination}
Assume Proposition~\ref{N:prop:propagation} for lists of degree at most
$d-1$ when $d\ge1$. Let $z\in\R$ and suppose $z\in\cN[\cL](\mathbf p,
\mathbf y)$ for $\mathbf y$ in a set of density at least $\beta$ in
$H^{m'}$, $m'$ low and $\beta^{-1}$ moderate. Then $z\in\cN[\cL](\mathbf
p)$.
\end{lemma}

\begin{proof}
If $d=0$ the class involves only constants and there is nothing to prove.
Let $d\ge1$. The number of coefficient arrays is moderate, so one array
occurs on a set of density $\beta_1$ with $\beta_1^{-1}$ moderate; let
$V(\mathbf y)$ be the corresponding fixed combination, so that $V=z$ on
that set. By Lemma~\ref{N:lem:listdiff} every $(d+1)$-fold difference of
$V-z$ lies in $\cN[\cL_{<d}](\mathbf p,\mathbf y,\mathbf h_1,\ldots,
\mathbf h_{d+1})$, and $V-z=0\in\cN[\cL_{<d}](\mathbf p,\mathbf y)$ on
a set of density $\beta_1$. The proposition at degree $d-1$ and order
$d+1$ gives $V(\mathbf y)-z\in\cN[\cL_{<d}](\mathbf p,\mathbf y)$ for all
$\mathbf y$, in particular at $\mathbf y=0$, where the forms in
$\mathbf y$ vanish. Since $V(0)\in\cN[\cL](\mathbf p)$, so is $z$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{N:prop:propagation}]
Assume the proposition for degree $d-1$ (for $d\ge1$), so that
Lemma~\ref{N:lem:elimination} is available at degree $d$, and for degree
$d$ and order $t-1$ (for $t\ge2$). Pigeonhole one coefficient array on
the given set and subtract the corresponding fixed combination from $U$;
by Lemma~\ref{N:lem:listdiff} the $t$th differences of the new function
still lie in the class, and it vanishes on a set $D_0$ of density
$\beta_1$, $\beta_1^{-1}$ moderate. It suffices to prove the claim for
it, so assume $U=0$ on $D_0$.

If $t=1$, for every $\mathbf x$ and every $\mathbf y\in D_0$ we have
$U(\mathbf x)=U(\mathbf y)+\Delta_{\mathbf x-\mathbf y}U(\mathbf y)\in
\cN[\cL](\mathbf p,\mathbf y,\mathbf x-\mathbf y)\subseteq
\cN[\cL](\mathbf p,\mathbf x,\mathbf y)$, and
Lemma~\ref{N:lem:elimination} with parameters $(\mathbf p,\mathbf x)$
removes $\mathbf y$.

Let $t\ge2$. The set $E$ of $\mathbf a\in H^m$ with
$|D_0\cap(D_0-\mathbf a)|\ge\beta_1^2|H|^m/2$ has density at least
$\beta_1^2/2$, since the mean of $|D_0\cap(D_0-\mathbf a)|/|H|^m$ is
$\beta_1^2$. For $\mathbf a\in E$, the function $\Delta_{\mathbf a}U$
vanishes on a set of density $\beta_1^2/2$, and its $(t-1)$th
differences are $t$th differences of $U$. The proposition at order $t-1$
with the parameter tuple $(\mathbf p,\mathbf a)$ gives, uniformly in
$\mathbf a\in E$,
\begin{equation}\label{N:eq:goodshift}
 \Delta_{\mathbf a}U(\mathbf y)\in\cN[\cL](\mathbf p,\mathbf a,\mathbf y)
 \qquad(\mathbf a\in E,\ \mathbf y\in H^m).
\end{equation}
Let $\mathbf x\in H^m$. Lemma~\ref{N:lem:fourierrep} in the group $H^m$
with the set $E$, valid once $p\,\beta_1^2/2\ge16$, gives integers
$1=q_1,\ldots,q_{m'}$ of moderate size, $m'$ low, such that
$\mathbf x=\sum_iq_i(\mathbf d_i-\mathbf e_i)$ with probability at least
$1/(2|H|^m)$ for independent uniform $\mathbf d_i,\mathbf e_i\in E$.
For such a representation telescope $U(\mathbf x)-U(0)$ along the path
from $0$ which adds $\mathbf d_1$, subtracts $\mathbf e_1$, and so on,
each $q_i$ times. Each step is $\pm\Delta_{\mathbf a}U$ at a point, with
$\mathbf a\in E$, by~\eqref{N:eq:goodshift} (for a subtraction write
$U(\mathbf z-\mathbf a)-U(\mathbf z)=-\Delta_{\mathbf a}U(\mathbf
z-\mathbf a)$). There are moderately many steps and every point on the
path is a moderate integer combination of the sampled tuples, so
compression gives $U(\mathbf x)-U(0)\in\cN[\cL](\mathbf p,\mathbf d_1,
\mathbf e_1,\ldots,\mathbf d_{m'},\mathbf e_{m'})$. Substitute
$\mathbf d_1=\mathbf x+\mathbf e_1-\sum_{i\ge2}q_i(\mathbf d_i-\mathbf
e_i)$ and compress again: $U(\mathbf x)-U(0)\in\cN[\cL](\mathbf p,
\mathbf x,\mathbf e_1,\mathbf d_2,\ldots,\mathbf e_{m'})$ for a set of
the remaining $2m'-1$ tuples of density at least $(\beta_1^2/2)^{2m'}/2$
in $(H^m)^{2m'-1}$, which is reciprocal-moderate. Apply
Lemma~\ref{N:lem:elimination} once, with parameters $(\mathbf p,\mathbf
x)$, to all these variables together: $U(\mathbf x)-U(0)\in\cN[\cL]
(\mathbf p,\mathbf x)$ for every $\mathbf x$. For $\mathbf x\in D_0$ this
says $-U(0)\in\cN[\cL](\mathbf p,\mathbf x)$, and one more elimination
gives $U(0)\in\cN[\cL](\mathbf p)$.

Each of the boundedly many steps of the double induction increases the
coefficient bound by a moderate factor and the parameter tuple by a low
number of entries, and the thresholds on $p$ are moderate. This
completes the proof.
\end{proof}

The proposition is applied to functions that are fixed signed
combinations, with moderate integer coefficients, of members of lists at
integral linear forms whose coefficients are moderate, and with $t$
fixed. For such functions the hypothesis on $t$th differences follows
from Lemma~\ref{N:lem:listdiff} whenever $t\ge d+1$ and the function is
built from members of degree at most $d$, with a moderate coefficient
bound given by Lemma~\ref{N:lem:compression} and
Corollary~\ref{N:cor:listhierarchy}. Moderate coefficients in the forms are
needed: for unbounded coefficients the compressed expression need not have
bounded integer coefficients.

\section{Cochains, correction rules and integer primitives}\label{N:sec:cochains}

\emph{What this section proves.} Three elementary facts about functions
on cubes of $H$, each with a loss linear in the exceptional proportion:
a function whose $m$th differences vanish on most cubes is corrected on
few points to one whose $m$th differences vanish everywhere
(Lemma~\ref{N:lem:correction}); an integer-valued cochain that is additive
under most splits agrees on most cubes with the $m$th difference of a
bounded real function whose $m$th differences are all integral
(Lemma~\ref{N:lem:intprimitive}); and a
function whose $m$th differences lie in a finite set on most cubes is
corrected on few points to one whose $m$th differences lie in a bounded
sumset on every cube (Lemma~\ref{N:lem:repair}). \emph{Why we need it.}
These are the arithmetic steps of the integration in
Section~\ref{N:sec:integration}, and the last one starts the end of the
forward pass in Section~\ref{N:sec:sparse}. \emph{Where it is used.} In
Sections~\ref{N:sec:integration}, \ref{N:sec:metric} and~\ref{N:sec:sparse}.
The arguments follow Manners' treatment of cocycles \cite[\S3.3]{M} in
spirit; the linear dependence on the exceptional proportion comes from a
fixed threshold for good base points.

The results of this section hold on every finite abelian group $H$.

\subsection{Cubes, splits and cochains}
An $m$-cube is $C=(x;h)\in H^{m+1}$, with vertices
$L_U(C)=x+\sum_{i\in U}h_i$ for $U\subseteq[m]=\{1,\ldots,m\}$; we also
write $C(\omega)=x+\omega\cdot h$ for $\omega\in\{0,1\}^m$. For a function
$g$ on $H$ with values in an abelian group,
\[
 \partial^mg(C)=\sum_{U\subseteq[m]}(-1)^{|U|}g(L_U(C)),
 \qquad \Delta_{h_1}\cdots\Delta_{h_m}g(x)=(-1)^m\partial^mg(x;h).
\]
The sign convention for $\partial^m$ is positive at the base. For
$m\ge1$ a \emph{split} of $C=(x;h)$ in direction $i$ with $h_i=a+b$
relates the \emph{parent} $C$ to the \emph{first child}
$C'=(x;h_{i\gets a})$ and the \emph{second child}
$C''=(x+a;h_{i\gets b})$, where $h_{i\gets a}$ replaces $h_i$ by $a$.
For every $g$,
\begin{equation}\label{N:eq:splitid}
                   \partial^mg(C)=\partial^mg(C')+\partial^mg(C'').
\end{equation}
A \emph{cochain} of order $m$ is a function on all $m$-cubes. It is
\emph{additive at a split} if its value on the parent is the sum of its
values on the children. A \emph{split test} in direction $i$ draws $x$,
$a$, $b$ and the steps $h_j$, $j\ne i$, independently and uniformly.

For a cube $C=(x;h)$ and $t\in H^m$ write $t-\omega h$ for the tuple with
entries $t_i-\omega_ih_i$. The \emph{tricube identity}
\begin{equation}\label{N:eq:tricube}
 \partial^mg(x;h)=\sum_{\omega\in\{0,1\}^m}(-1)^{|\omega|}
          \partial^mg(x+\omega\cdot h;\,t-\omega h)
\end{equation}
holds for every function $g$ and all $x,h,t$. Indeed, with $T_y$ the
translation by $y$, $\partial^mg(x;h)=\prod_i(1-T_{h_i})g(x)$, and
$1-T_{h_i}=(1-T_{t_i})-T_{h_i}(1-T_{t_i-h_i})$; expanding the product of
these commuting operators gives~\eqref{N:eq:tricube}. Equivalently,
\eqref{N:eq:tricube} is obtained from~\eqref{N:eq:splitid} by splitting each
step $t_i$ as $h_i+(t_i-h_i)$, one direction at a time; this second
description shows that a cochain additive at all the splits involved
satisfies the same identity.

For fixed $x$ and independent uniform $h,t$, every cube on the right
of~\eqref{N:eq:tricube} with $\omega\ne0$ is uniformly distributed in
$H^{m+1}$: its base $x+\omega\cdot h$ is uniform because some
$\omega_i=1$, and given the base its steps $t_j-\omega_jh_j$ are uniform
and independent, since $t$ is.

\subsection{The first correction rule}

\begin{lemma}[Correction]\label{N:lem:correction}
Let $A$ be an abelian group and $v:H\to A$ with $\partial^mv=0$ on all
but a proportion $\eta\le4^{-m-1}$ of $m$-cubes. There is $v':H\to A$
with $\partial^mv'=0$ on every cube and $v'=v$ off at most $2\eta|H|$
points. If $A$ is a real vector space, $v'$ is constant.
\end{lemma}

\begin{proof}
For $x\in H$ and $t\in H^m$ let $\pi_x(t)=v(x)-\partial^mv(x;t)$, the
value at $x$ predicted from the other vertices. For independent uniform
$t,t'$, the identity~\eqref{N:eq:tricube} with $h=t'$ gives
$\pi_x(t)-\pi_x(t')=\sum_{\omega\ne0}(-1)^{|\omega|}\partial^m
v(x+\omega\cdot t';t-\omega t')$, and the $2^m-1$ cubes on the right are
uniform, so two independent predictions agree with probability at least
$1-(2^m-1)\eta$. Hence the most frequent prediction $v'(x)$ has
probability at least $1-(2^m-1)\eta>1/2$. If $v'(x)\ne v(x)$, then
$\partial^mv(x;t)=0$, which means $\pi_x(t)=v(x)$, has probability less
than $1/2$; by Markov's inequality there are at most $2\eta|H|$ such
$x$. Given a cube $(x;h)$, choose $t$ so that for every $\omega$ the
prediction $\pi_{x+\omega\cdot h}(t-\omega h)$ equals
$v'(x+\omega\cdot h)$; each fails with probability at most $(2^m-1)\eta$
since $t-\omega h$ is uniform, so such $t$ exists. Then
\[
 \partial^mv'(x;h)=\sum_\omega(-1)^{|\omega|}\bigl(v(x+\omega\cdot h)-
 \partial^mv(x+\omega\cdot h;t-\omega h)\bigr)=0
\]
by~\eqref{N:eq:tricube} applied to $v$. For the last statement, if all
$m$th differences of a real-valued $v'$ vanish, then by induction on $m$
each $\Delta_hv'$ is a constant $c(h)$, $c$ is additive, and
$c(|H|h)=|H|c(h)=0$ forces $c=0$.
\end{proof}

\subsection{Integer primitives}

\begin{lemma}[Integer primitive]\label{N:lem:intprimitive}
Let $m\ge1$ and let $r$ be a cochain of order $m$ with values in
$\Z^n$, with all coordinates bounded by $B$. Suppose that in each
direction the split tests at which $r$ is not additive have probability
at most $\theta$, with one exceptional event for the whole vector. If
$\theta\le\theta_0(m)$, there is $\lambda:H\to\R^n$ with coordinates
bounded by $2^{m+1}B+1$ such that $\partial^m\lambda(C)\in\Z^n$ for every
cube $C$ and $\partial^m\lambda(C)=r(C)$ for all but $O_m(\theta)$ of
the cubes.
\end{lemma}

\begin{proof}
Let $c_m=(100m2^m)^{-1}$. For a base $x$ and a direction $i$ let
$f_i(x)$ be the conditional probability that the split test with base
$x$ in direction $i$ fails, and let $S$ be the set of $x$ with
$f_i(x)\le c_m$ for all $i$. Then $|H\setminus S|\le m\theta|H|/c_m$.
Call a cube an $S$-cube if all its vertices lie in $S$.

\parhead{A joint mode}
For an $S$-cube $C=(x;h)$ and $t\in H^m$ put
\[
 Q_C(t)=\sum_\omega(-1)^{|\omega|}\,r(x+\omega\cdot h;\,t-\omega h).
\]
Replace $t_i$ by an independent uniform $t'_i$. At the vertex $\omega$
split the step $t'_i-\omega_ih_i$ as $(t_i-\omega_ih_i)+(t'_i-t_i)$; this
is a split test with the base $x+\omega\cdot h\in S$ and with independent
uniform split steps and other steps, so it fails with probability at most
$c_m$. If all $2^m$ of these splits succeed, the change of $Q_C$ is
$\sum_\omega(-1)^{|\omega|}r(x+\sum_{j\ne i}\omega_jh_j+t_i;\ldots)$,
with the step $t'_i-t_i$ in position $i$ and the steps $t_j-\omega_jh_j$
elsewhere. This summand does not depend on $\omega_i$, so the terms
cancel in pairs. Replacing all coordinates of $t$ in turn,
$Q_C(t)=Q_C(t')$ for independent uniform $t,t'$ with probability at
least $1-m2^mc_m\ge0.99$. So $Q_C$ has a value $r_*(C)\in\Z^n$ of
probability at least $0.99$. Put $r_*=0$ on the other cubes.

\parhead{Exact additivity on $S$}
For a split whose parent $P$ and children $C',C''$ are $S$-cubes, a
direct comparison of the terms shows the identity
$Q_P(t)=Q_{C'}(t)+Q_{C''}(t-ae_i)$ for every $t$: the terms of $Q_{C'}$
with $\omega_i=1$ and the terms of $Q_{C''}$ with $\omega_i=0$ cancel,
and the remaining terms are those of $Q_P$. Choosing $t$ at which all
three take their modal values, which happens with probability at least
$0.97$, gives $r_*(P)=r_*(C')+r_*(C'')$.

\parhead{Agreement}
For a uniform cube $C$ and independent uniform $t$, splitting each step
$t_i$ as $h_i+(t_i-h_i)$ in turn uses $2^m-1$ split tests, each of which
is a uniform test, so $r(C)=Q_C(t)$ except with probability at most
$(2^m-1)\theta$. For an $S$-cube with $r_*(C)\ne r(C)$, the event
$r(C)=Q_C(t)$ has probability at most $0.01$. So $r_*=r$ except on a
proportion $O_m(\theta)$ of the $S$-cubes, and the other cubes have
proportion at most $2^m|H\setminus S|/|H|$.

\parhead{A real primitive on $S$}
Let $w$ be a real vector array on cubes, vanishing off $S$-cubes and
additive at every split whose three cubes are $S$-cubes, and put
$u(x)=\E_tw(x;t)$. For an $S$-cube $(x;h)$, the vertices
$x+\sum_i\epsilon_i$ with $\epsilon_i\in\{0,h_i,t_i\}$ all lie in $S$
with probability at least $1-3^m|H\setminus S|/|H|$ over $t$, since
those using some $t_i$ are uniform; when they do, all splits in the
second description of~\eqref{N:eq:tricube} are among $S$-cubes and
$w(x;h)=\sum_\omega(-1)^{|\omega|}w(x+\omega\cdot h;t-\omega h)$.
Since $\E_tw(y;t-\omega h)=u(y)$, averaging over $t$ gives
\[
 \sup_{S\text{-cubes}}|w-\partial^mu|\le(2^m+1)3^m
 \frac{|H\setminus S|}{|H|}\|w\|_\infty\le\frac12\|w\|_\infty
\]
for $\theta$ small. The residual $w-\partial^mu$, restricted to
$S$-cubes, has the same additivity. The mode $r_*$ is a signed sum of
$2^m$ values of $r$, so $\|r_*\|_\infty\le2^mB$. Starting from $w_0=r_*$
and iterating, the sum $\lambda_S$ of the averages is bounded by
$2^{m+1}B$ and satisfies $\partial^m\lambda_S=r_*$ on every $S$-cube.

\parhead{Integrality}
The reduction of $\lambda_S$ modulo $\Z^n$ has vanishing $m$th
differences on every $S$-cube, hence on all but $O_m(\theta)$ of the
cubes. Lemma~\ref{N:lem:correction} with $A=\R^n/\Z^n$ changes it on
$O_m(\theta)$ of the points to a function with all $m$th differences
zero. Let $\lambda=\lambda_S$ at unchanged points and the lift in
$[0,1)^n$ of the corrected value at changed points. Then
$\partial^m\lambda$ is integral everywhere, and it equals
$\partial^m\lambda_S=r_*=r$ on all cubes that are $S$-cubes with
$r_*=r$ and avoid the changed points, since each vertex of a uniform
cube is uniform.
\end{proof}

All estimates are for the vector as a whole, so the number $n$ of
coordinates does not enter the exceptional proportion.

\subsection{Repair of a finite alphabet}
For a set $D$ of reals and an integer $c\ge1$ let $c\star D$ be the set
of sums $\sum_{i\le c}\epsilon_id_i$ with $\epsilon_i\in\{-1,0,1\}$ and
$d_i\in D$.

\begin{lemma}[Repair]\label{N:lem:repair}
Let $g:H\to\R$ and let $D\subseteq\R$ be finite. If
$\partial^mg(C)\in D$ for all but a proportion $\eta\le2^{-3m-6}$ of
the $m$-cubes, there is $g'$ with $g'=g$ off at most $2^{m+3}\eta|H|$
points and $\partial^mg'(C)\in c_m\star D$ for every cube $C$, where
$c_m$ depends only on $m$.
\end{lemma}

\begin{proof}
Let $S$ be the set of $x$ at which the conditional proportion of steps
$t$ with $\partial^mg(x;t)\notin D$ is at most $2^{-m-3}$; then
$|H\setminus S|\le2^{m+3}\eta|H|$. Call $t$ good at $x$ if all nonbase
vertices $x+\omega\cdot t$, $\omega\ne0$, lie in $S$; this has
probability at least $1-2^{-m-2}$. For two good $t,u$ at $x$ use
\eqref{N:eq:tricube} for both with the same uniform intermediate $v$: the
terms with $\omega=0$ agree, and the other $2(2^m-1)$ cubes have bases in
$S$ and uniform steps, so with positive probability all lie in $D$.
Hence $\partial^mg(x;t)-\partial^mg(x;u)\in2^{m+1}\star D$. Define
$d(x)=0$ for $x\in S$, and for $x\notin S$ fix one good $t_x$ and put
$d(x)=\partial^mg(x;t_x)$. Let $g'=g-d$. For any base $y$ and good $t$ at
$y$, the nonbase vertices lie in $S$, where $g'=g$, so
$\partial^mg'(y;t)=\partial^mg(y;t)-d(y)$. If $y\notin S$ this lies in
$2^{m+1}\star D$. If $y\in S$, compare $t$ with a good $u$ at $y$ with
$\partial^mg(y;u)\in D$, which exists, to get
$\partial^mg'(y;t)\in(2^{m+1}+1)\star D$. Finally, for an arbitrary
cube $(x;h)$ choose $v$ in~\eqref{N:eq:tricube} such that $v-\omega h$ is
good at $x+\omega\cdot h$ for every $\omega$, which is possible since
each of the $2^m$ events has probability at least $1-2^{-m-2}$. Then
$\partial^mg'(x;h)\in c_m\star D$ with $c_m=2^m(2^{m+1}+1)$.
\end{proof}

\section{Integration of a common top list}\label{N:sec:integration}

\emph{What this section proves.} Proposition~\ref{N:prop:cte} (common-top
elimination): if the $k$th differences of a function are, on most cubes,
integer combinations of one fixed list $P$ of degree-$e$ nil-polynomials
evaluated at the vertices, with integer coefficients whose ``moments''
obey the identities forced by splitting, we remove these top terms up
to lower degree. For $e\le k-2$ this uses one nil-polynomial of degree
at most $k-1$ on a fixed $p$-power cover of $H$. For $e\ge k-1$ we
obtain integer coefficient functions multiplying the retained list. Theorem~\ref{N:thm:Rek} then integrates arbitrary
expressions at short forms with a fixed list, and its
Corollary~\ref{N:cor:exactlower} is an exact statement used repeatedly.
\emph{Why we need it.} This is how a nil-polynomial of degree $k-1$ is
assembled from information about $k$th differences, one degree at a time.
The key difficulty is that the natural coefficients are real numbers
$\lambda$ with integral higher differences, which cannot simply multiply
lower-degree errors. \emph{Where it is used.} In
Section~\ref{N:sec:sparse}, in the forward and reverse passes.

Throughout, $k\ge1$ and $e\ge1$ are fixed, $H=(\Z/p^a\Z)^\ell$, and we use
the conventions of Part~\ref{N:part:sparse}.

\subsection{Vertex expressions and moments}
For a $k$-cube $C$ and $S\subseteq[k]$, the \emph{upper face} of $C$ for
$S$ is the $(k-|S|)$-cube
\[
 \up_S(C)=\Bigl(x+\sum_{i\in S}h_i;\,(h_j)_{j\notin S}\Bigr),
\]
whose vertices are the vertices $L_U(C)$ with $U\supseteq S$. For a
function $\lambda$ on $H$,
\begin{equation}\label{N:eq:upperface}
 \sum_{U\supseteq S}(-1)^{|U|}\lambda(L_U(C))
 =(-1)^{|S|}\partial^{k-|S|}\lambda(\up_S(C)).
\end{equation}
Given vectors $a(U)$, $U\subseteq[k]$, their \emph{moments} are
$c(S)=\sum_{U\supseteq S}a(U)$; by M\"obius inversion
$a(U)=\sum_{S\supseteq U}(-1)^{|S|-|U|}c(S)$. For any function $\phi$ on
$H$ (or vector of functions) and any $C$,
\begin{equation}\label{N:eq:momentexp}
 \sum_Ua(U)\,\phi(L_U(C))=\sum_{S\subseteq[k]}\Bigl(\prod_{i\in S}
 \Delta_{h_i}\Bigr)\bigl(c(S)\phi\bigr)(x),
\end{equation}
as one sees by writing each translation as $1+\Delta$ and collecting.

Let $(P',C',C'')$ be a split in direction $i$ with $h_i=a+b$. For the
\emph{moment relations} at this split we mean, for every
$S\subseteq[k]$ with $|S|\le e$,
\begin{equation}\label{N:eq:momentrel}
\begin{aligned}
 c_{P'}(S)&=c_{C'}(S)+c_{C''}(S)&&(i\notin S),\\
 c_{P'}(S)&=c_{C''}(S),\qquad c_{P'}(S)=c_{C'}(S)+c_{C''}(S\setminus\{i\})
 &&(i\in S).
\end{aligned}
\end{equation}
They are the relations satisfied by the moments of the expansions of
$\partial^k$ of a degree-$e$ function, as Lemma~\ref{N:lem:vertextest}
below shows; note that the upper face of $C''$ for $S\ni i$ coincides
with that of $P'$.

\begin{definition}[Integer vertex data]\label{N:def:vertexdata}
Let $P$ be a list of $d$ nil-polynomials. \emph{Integer vertex data of
degree $e$ and tolerance $\eta$} for $P$ consist of a set $\cG$ of
$k$-cubes of proportion at least $1-\eta$ and integer vectors
$a_C(U)\in\Z^d$, $C\in\cG$, $U\subseteq[k]$, of moderate size, together
with, for each direction $i$, a set of splits of proportion at least
$1-\eta$ among all split tests, each with its three cubes in $\cG$, at
which the moment relations~\eqref{N:eq:momentrel} hold.
\end{definition}

\subsection{Weak rows}

\begin{lemma}[Weak rows]\label{N:lem:weakrows}
Let $d$ be low, let $\cW\subseteq\Q^d$ be spanned by integer vectors of
moderate size, and let $v_1,\ldots,v_r$ be a basis of $\cW$ consisting of
such vectors. There are indices $l_1<\cdots<l_{d-r}$ in $[d]$ such that
the integer matrix $T$ with rows $T_i=v_i$ for $i\le r$ and
$T_{r+t}=e_{l_t}$ for $t\le d-r$ is nonsingular, $\Delta_T=\det T$ has
moderate size, and for every integer row $n\in\Z^d$
\[
  n\cdot P=\sum_{i\le r}\frac{(n\operatorname{adj}T)_i}{\Delta_T}\,
  v_i\cdot P+\sum_{t\le d-r}(n\operatorname{adj}T)_{r+t}\,
  \frac{P_{l_t}}{\Delta_T}.
\]
The coefficients $(n\operatorname{adj}T)_j$ are integers, of moderate
size when $n$ has moderate size, and $(n\operatorname{adj}T)_{r+t}=0$ for
all $t\le d-r$ whenever $n\in\cW$.
\end{lemma}

\begin{proof}
By the exchange lemma, standard vectors $e_{l_1},\ldots,e_{l_{d-r}}$
complete the basis to a basis of $\Q^d$, so $T$ is nonsingular. Since $d$
is low and the entries are moderate, Hadamard's inequality bounds
$\Delta_T$ and the cofactors by moderate quantities. Since
$\operatorname{adj}(T)\,T=\Delta_T\,\mathrm I$, we have $n\cdot P=n\,
\operatorname{adj}(T)\,(TP)/\Delta_T$, and the $j$th entry of $TP$ is
$T_j\cdot P$; positions $j\le r$ give $v_j\cdot P$ and positions $j=r+t$
give $P_{l_t}$. If $n\in\cW$ then $n=\sum_{i\le r}c_iv_i$, so
$nT^{-1}=(c_1,\ldots,c_r,0,\ldots,0)$ and
$n\operatorname{adj}T=\Delta_TnT^{-1}$ vanishes in the positions $r+t$.
\end{proof}

Coefficients are indexed by row positions of $T$: the coefficient of the
retained generator $P_{l_t}/\Delta_T$ is the entry in position $r+t$, not
in position $l_t$. We write $(n\operatorname{adj}T)_{\le r}$ and
$(n\operatorname{adj}T)_{>r}$ for the vectors of entries in positions
$1,\ldots,r$ and $r+1,\ldots,d$. In applications each $v_i\cdot P$ will be known to lie
in a lower class, so the first sum is lower and the second involves only
the \emph{retained generators} $P_{l_t}/\Delta_T$, $t\le d-r$, which are
scaled members of $P$. Relations whose rows lie in $\cW$ then hold exactly
for the new integer coefficients $(n\operatorname{adj}T)_{r+t}$.

\subsection{The primitive of the moments}

\begin{lemma}[Moment primitive]\label{N:lem:momentprim}
Let integer vertex data of degree $e$ and tolerance $\eta$ be given for a
list of length $d$, with $\eta\le\eta_0(k)$, and put $m=\min(e,k)$. There
is $\lambda:H\to\R^d$ with moderate entries such that
\begin{enumerate}
\item $\partial^{k-m}\lambda(C)\in\Z^d$ for every $(k-m)$-cube $C$;
\item $\lambda(0)=0$ if $m<k$, and $\lambda$ is integer valued if
$m\ge k-1$;
\item for all $k$-cubes $C$ in a set $\cG'\subseteq\cG$ of proportion at
least $1-O_k(\eta)$ and all $S$ with $|S|\le m$,
$c_C(S)=(-1)^{|S|}\partial^{k-|S|}\lambda(\up_S(C))$;
\item consequently, for $C\in\cG'$ and every real-valued multilinear
polynomial $R$ on $\{0,1\}^k$ of degree at most $e$,
\begin{equation}\label{N:eq:star}
 \sum_Ua_C(U)R(U)=\sum_U(-1)^{|U|}\lambda(L_U(C))R(U)
\end{equation}
coordinatewise, where $U$ is identified with its indicator vector.
\end{enumerate}
\end{lemma}

\begin{proof}
Extend the vertex data by $a_C(U)=0$ for $C\notin\cG$, so that moments
are defined for every cube; the cubes outside $\cG$, and the splits
outside the given sets, have proportion at most $\eta$ and are counted
among the exceptions below. Fix $S_0$ with $|S_0|=m$. For a uniform
$k$-cube $C$ and $i\in S_0$, the
cube $C$ and the second child $C''$ of a uniform split of $C$ in
direction $i$ have the same upper face for $S_0$, and given that upper
face and the other lower steps, the $i$th steps of $C$ and $C''$ are
independent and uniform. By~\eqref{N:eq:momentrel},
$c_C(S_0)=c_{C''}(S_0)$ except with probability $O(\eta)$. Changing the
$m$ lower steps one at a time shows that two independent cubes with the
same uniform upper face have equal $S_0$-moments except with probability
$O_k(\eta)$. Let $r(F)$ be the most frequent value of $c_C(S_0)$ among
cubes with upper face $F$; then $c_C(S_0)=r(\up_{S_0}(C))$ except for
$O_k(\eta)$ of the cubes, since the mass outside the largest atom is at
most the probability of a disagreement of two independent samples. The
same argument applied to the split relations of~\eqref{N:eq:momentrel}
with $i\notin S_0$, whose three cubes have as upper faces for $S_0$ the
parent and children of a split of a uniform $(k-m)$-cube, shows that $r$
is additive except at $O_k(\eta)$ of the split tests in each direction.

If $m=k$ the upper face is a point and we put $\lambda=(-1)^kr$, an integer
vector. If $m<k$, apply Lemma~\ref{N:lem:intprimitive} of order $k-m$ to
$(-1)^mr$: this gives $\lambda_{S_0}$ with integral differences of order
$k-m$ everywhere and $(-1)^m\partial^{k-m}\lambda_{S_0}=r$ off
$O_k(\eta)$ of the $(k-m)$-cubes. Since $\up_{S_0}$ maps uniform
$k$-cubes to uniform $(k-m)$-cubes, the claim of~(3) holds for $S=S_0$.

For $T\subseteq S_0$ we descend by removing one index $i\in S_0\setminus
T$ at a time. In a split of a uniform parent in direction $i$, the third
relation of~\eqref{N:eq:momentrel} with $S=T\cup\{i\}$ gives
$c_{C''}(T)=c_{P'}(T\cup\{i\})-c_{C'}(T\cup\{i\})$. The upper faces of
$P'$ and $C'$ for $T\cup\{i\}$ have bases $y+b$ and $y$, where
$y=x+a+\sum_{j\in T}h_j$, and the same other steps, while the upper face
of $C''$ for $T$ is the $(k-|T|)$-cube with base $y$ and step $b$ in
direction $i$. Splitting it in direction $i$ shows
\[
 (-1)^{|T|+1}\bigl(\partial^{k-|T|-1}\lambda(\up_{T\cup i}(P'))-
 \partial^{k-|T|-1}\lambda(\up_{T\cup i}(C'))\bigr)
 =(-1)^{|T|}\partial^{k-|T|}\lambda(\up_T(C'')),
\]
and $C''$ is a uniform cube. By induction on $m-|T|$, (3) holds for all
$T\subseteq S_0$ off $O_k(\eta)$ cubes.

For $T=\emptyset$ this says $c_C(\emptyset)=\partial^k\lambda_{S_0}(C)$.
Doing the construction for every $S_0$ of size $m$, the differences
$\lambda_{S_0}-\lambda_{S_1}$ have vanishing $k$th differences off
$O_k(\eta)$ cubes, so by Lemma~\ref{N:lem:correction} they are constant
off $O_k(\eta)$ points. Hence one $\lambda=\lambda_{S_0}$ satisfies~(3)
for every $S$ with $|S|\le m$, off $O_k(\eta)$ cubes, since adding a
constant does not change differences of positive order and the vertices
of a uniform cube are uniform. If $m<k$, replace $\lambda$ by
$\lambda-\lambda(0)$. If $m=k-1$, all first differences of $\lambda$ are
integral, so $\lambda-\lambda(0)$ is integer valued. This proves
(1)--(3).

For~(4), test $R(U)=\prod_{i\in S}U_i$ with $|S|\le e$. The left side of
\eqref{N:eq:star} is $c_C(S)$, and by~\eqref{N:eq:upperface} the right side
is $(-1)^{|S|}\partial^{k-|S|}\lambda(\up_S(C))$. If $|S|\le m$ these
agree by~(3). If $|S|>m$ then $m=k<|S|$, which is impossible. Every $R$
of degree at most $e$ is a combination of such monomials.
\end{proof}

\subsection{Coherent lifts against designated lifts}

\begin{lemma}[Lattice corrections]\label{N:lem:latticecorr}
Let $F=P\circ\sigma\circ r$ be a nil-polynomial of degree at most $e$
with a model of complexity $(D,M,R)$ where $D$ is low and $M,R$ are
moderate. Let $C$ be a $k$-cube, let
$(g_\omega)$ be a group cube lifting $(\psi(C(\omega)))_\omega$ with
coordinates bounded by $2^k$, and write $r(C(\omega))=g_\omega\gamma_\omega$
with $\gamma_\omega\in\Gamma$. Then $\omega\mapsto P(\sigma(g_\omega))$ is
a multilinear polynomial of degree at most $e$, and
$P(\sigma(r(C(\omega))))-P(\sigma(g_\omega))$ is an integer combination,
with moderate coefficients depending on the cube, of the members of the
list $\cL_F$ of Lemma~\ref{N:lem:hierarchy} evaluated at $C(\omega)$.
\end{lemma}

\begin{proof}
This is the computation in the proof of Lemma~\ref{N:lem:hierarchy}, which
did not use the dimension of the cube.
\end{proof}

\begin{lemma}[Integer coefficients]\label{N:lem:intcoeff}
In the situation of Lemma~\ref{N:lem:momentprim} with $e\ge k-1$, suppose
each member $P_t$ of the list has degree at most $e$. Then for $C\in\cG'$,
\[
 \sum_Ua_C(U)\cdot P(L_U(C))-\partial^k(\lambda\cdot P)(C)
 \in\cN[\cL_P](L_U(C):U\subseteq[k]),
\]
where $\cL_P$ is the union of the lists $\cL_{P_t}$ of
Lemma~\ref{N:lem:hierarchy}.
\end{lemma}

\begin{proof}
For each $t$ apply Lemma~\ref{N:lem:latticecorr} to $P_t$ on $C$. By
\eqref{N:eq:star} with the multilinear polynomial
$R(U)=P_t(\sigma(g_U))$, $\sum_Ua_{C,t}(U)P_t(\sigma(g_U))=
\sum_U(-1)^{|U|}\lambda_t(L_U(C))P_t(\sigma(g_U))$. Replace $g_U$ by the
designated lifts on both sides: the errors are integer combinations of
members of $\cL_{P_t}$ at the vertices, multiplied by the integers
$a_{C,t}(U)$ on the left and $\lambda_t(L_U(C))$ on the right; the latter
are integers by Lemma~\ref{N:lem:momentprim}(2).
\end{proof}

The order of the two steps in this proof matters, and it matters more in
the next subsection. Identity~\eqref{N:eq:star} may be applied to the
coherent values $P(\sigma(g_U))$, which form a multilinear polynomial;
the designated values $P(\sigma(r(L_U)))$ do not. If $\lambda$ were not
integral, multiplying the lattice corrections by $\lambda$ would leave
the lower class, which is defined with integer coefficients.

\subsection{Vertical periods}
From now on assume $e\le k-2$ and write $d=k-1$. By
Lemma~\ref{N:lem:momentprim}, the coordinates of $\lambda$ reduced modulo
one have vanishing differences of order $k-e=d-e+1$, so they are
polynomial maps $H\to\T$ of degree at most $d-e$ vanishing at $0$. Let
$\pi:\Z^\ell\to H$ be the reduction.

\begin{lemma}[Lifting $\lambda$]\label{N:lem:lambda0}
Let $\phi:H\to\T$ have vanishing differences of order $s+1$ and
$\phi(0)=0$, and let $p>s$. There is a polynomial $\lambda_0$ on $\Z^\ell$,
of degree at most $s$, with coefficients in $p^{-a}\Z$ in the monomial
basis and zero constant term, such that $\lambda_0(n)\equiv\phi(\pi n)
\pmod1$. In particular $\lambda_0(n+p^be_j)-\lambda_0(n)\in p^{b-a}\Z$ for
all $b\ge a$, $n$ and $j$.
\end{lemma}

\begin{proof}
Induct on $s$; for $s=0$ take $\lambda_0=0$. For $s\ge1$ the form
$\beta(h_1,\ldots,h_s)=\Delta_{h_1}\cdots\Delta_{h_s}\phi(x)$ does not
depend on $x$, is symmetric and multiadditive, and takes values in
$p^{-a}\Z/\Z$, since $p^a\beta(h_1,\ldots)=\beta(p^ah_1,\ldots)=0$. Choose
a symmetric array $\tilde b_{j_1\cdots j_s}\in p^{-a}\Z$ lifting
$\beta(e_{j_1},\ldots,e_{j_s})$ and an integer $u$ with $us!\equiv1\pmod
{p^a}$. Then $\mu(n)=u\sum_{j_1,\ldots,j_s}\tilde b_{j_1\cdots j_s}
n_{j_1}\cdots n_{j_s}$ has coefficients in $p^{-a}\Z$, its reduction
modulo one is $p^a$-periodic in each coordinate, and its $s$th
differences are $us!$ times a lift of $\beta$, hence congruent to
$\beta$ modulo one. So $\phi\circ\pi-\mu$ reduced modulo one descends to
$H$, vanishes at $0$ and has degree at most $s-1$; apply induction. The
last claim follows by expanding $(n+p^be_j)^\nu-n^\nu$.
\end{proof}

Fix one retained member $F=P\circ\sigma\circ r$ of degree at most $e$,
with model $(G,\Gamma,\psi,r)$ of complexity $(D,M,R)$. Replace $\psi$ by
$r(0)^{-1}\psi$, $r$ by $r(0)^{-1}r$ and $P$ by $P(\sigma(r(0)\,\cdot\,))$;
this changes neither $F$ nor the weighted degree of $P$, keeps the
complexity moderate, and gives $r(0)=1$. Lift $\psi\circ\pi$ by
Lemma~\ref{N:lem:cubes}(3) to a polynomial map $g:\Z^\ell\to G$ with
$g(0)=1$, after a constant right lattice correction. Then
$g(n)^{-1}g(n+p^ae_j)\in\Gamma$ for all $n,j$.

\begin{lemma}[Denominators]\label{N:lem:denominators}
Let $p>k$. Every coordinate of $g$ of weight $w$ has binomial
coefficients in $p^{-aw}\Z$ and values in $p^{-aw}\Z$. For every
binomial monomial $Q$ of weight at most $e$ in the ordered coordinates,
$z\mapsto Q(\sigma(zg(n)^{-1}))$ takes values in $p^{-ae}\Z$ on $\Gamma$.
\end{lemma}

\begin{proof}
First, if $y\in p^{-c}\Z$ and $j\le k<p$, then $\binom yj\in p^{-cj}\Z$:
indeed $p^{cj}\binom yj=\prod_{i<j}(u-ip^c)/j!$ with $u=p^cy\in\Z$, and
for every prime $q\le j$ the step $p^c$ is a unit modulo powers of $q$,
so $j$ consecutive terms of this progression are divisible by the
$q$-part of $j!$. Hence a polynomial with integer binomial coefficients
and weighted degree at most $w$, evaluated at points whose coordinates of
weight $w'$ lie in $p^{-aw'}\Z$, takes values in $p^{-aw}\Z$.

Induct on the weight $w$ of a coordinate $j$ of $g$. Write
$g(n+p^ae_l)=g(n)\gamma_l(n)$ with $\gamma_l(n)\in\Gamma$. By
Lemma~\ref{N:lem:coordfacts}(1),
$\sigma_j(g(n+p^ae_l))-\sigma_j(g(n))=\sigma_j(\gamma_l(n))+
\Phi_j(\sigma(g(n)),\sigma(\gamma_l(n)))$, where $\Phi_j$ is integer
valued on integer points, hence has integer binomial coefficients, and
every term involves a coordinate of $\gamma_l(n)$, so the coordinates of
$g(n)$ occurring have total weight at most $w-1$. By induction and the
first paragraph, the step difference $\Delta_{p^ae_l}\sigma_j(g)$ takes
values in $p^{-a(w-1)}\Z$ on $\Z^\ell$, and so has binomial coefficients
there. Write $\sigma_j(g(n))=\sum_\nu\beta_\nu\binom n\nu$ with
$|\nu|\le w$. By Vandermonde's identity the coefficient of $\binom n\mu$
in $\Delta_{p^ae_l}\sigma_j(g)$ is $\sum_{h\ge1}\binom{p^a}h
\beta_{\mu+he_l}$. Recover the $\beta_\nu$ in decreasing order of $|\nu|$:
for $\nu\ne0$ choose $l$ with $\nu_l>0$ and $\mu=\nu-e_l$; the terms with
$h\ge2$ involve coefficients of larger degree, already in $p^{-aw}\Z$, and
multipliers $\binom{p^a}h$ divisible by $p^a$ for $h\le w<p$. So
$p^a\beta_\nu\in p^{-a(w-1)}\Z$. Finally $\beta_0=\sigma_j(g(0))=0$. The
values then lie in $p^{-aw}\Z$.

For the last claim, $Q(\sigma(zy^{-1}))$ is integer valued for integer
coordinates of $z$ and $y$, so it is an integer combination of products
$\binom{\sigma(z)}\mu\binom{\sigma(y)}\kappa$ with weights summing to at
most $e$. At $z\in\Gamma$ and $y=g(n)$ the first paragraph gives values
in $p^{-ae}\Z$.
\end{proof}

\subsection{The translation module and the carry identity}
Let $Q$ be a binomial monomial of weight exactly $e$ in the ordered
coordinates of $G$, and let $\cM$ be the space spanned by $Q$ and the
binomial monomials of weight at most $e-1$, regarded as functions on $G$,
with $\cM_\Z$ the integral span of these monomials, which is the set of
members of $\cM$ taking integer values on $\Gamma$. For $g\in G$ put
$(\tau_gV)(z)=V(zg)$. Then $\tau_g\tau_h=\tau_{gh}$, $\tau_g\cM=\cM$,
and $\tau_g$ preserves $\cM_\Z$ when $g\in\Gamma$. By
Lemma~\ref{N:lem:coordfacts}(1), for $g\in G_i$ the difference
$(\tau_g-I)V$ has weighted degree at most $\deg V-i$; in particular
$\tau_gQ-Q$ has weighted degree at most $e-1$.

Give $Q$ the group weight $d-e\ge1$ and a monomial of weight $w\le e-1$
the group weight $d-w$. Form
\begin{gather*}
 \cU=G\ltimes\cM,\qquad(g,T)(h,V)=(gh,T+\tau_gV),\\
 \cU_i=G_i\ltimes\{V\in\cM:\text{group weights of its terms}\ge i\},
\end{gather*}
with lattice $\Delta_\cU=\Gamma\ltimes\cM_\Z$. The commutator of
$(g,0)$ and $(1,V)$ is $(1,(I-\tau_{g^{-1}})V)$, which lowers polynomial
weight by at least the filtration level of $g$, so $\cU_\bullet$ is a
filtration of degree at most $d$. Ordering the generators of $G$ and the
module monomials by group weight, a module generator inserted after a
base prefix $h$ contributes $\tau_h$ of the monomial, which is the
monomial plus terms of larger group weight, with integral coefficients
when $h\in\Gamma$. As in Section~\ref{N:subsec:fibre}, $\cU$ is a presented
filtered group of degree at most $d$ with lattice $\Delta_\cU$, low
dimension and moderate height, and raw and ordered coordinates differ by a
polynomial triangular change with moderate coefficients in both
directions.

Let $b=a(e+1)$, $J=(\Z/p^b\Z)^\ell$ and $\rho:J\to H$ the reduction. Let
$\lambda$ also denote the coordinate of the vector of
Lemma~\ref{N:lem:momentprim} belonging to the member $F$, and $\lambda_0$
the lift of Lemma~\ref{N:lem:lambda0} with $s=d-e$.

\begin{lemma}[A module orbit]\label{N:lem:moduleorbit}
The map $u(n)=(g(n),\lambda_0(n)Q)$ on $\Z^\ell$ is polynomial into
$\cU$, and $u(n)^{-1}u(n+p^be_j)\in\Delta_\cU$ for all $n,j$. Hence
$u(n)\Delta_\cU$ depends only on $n$ modulo $p^b$ and defines a
polynomial map $\psi_\cU:J\to\cU/\Delta_\cU$. For each $y\in J$ there is a
representative $(r(\rho y),T(y))$ of $\psi_\cU(y)$ whose base is the
designated lift $r(\rho y)$, whose $Q$-coefficient is exactly
$\lambda(\rho y)$, and whose other coefficients lie in $[0,1)$; its
ordered coordinates are moderate.
\end{lemma}

\begin{proof}
Since $u(n)=(1,\lambda_0(n)Q)(g(n),0)$, $\lambda_0$ has degree at most
$d-e$, which is the group weight of $Q$, and $g$ is polynomial, $u$ is
polynomial. Its right lattice difference is
\[
 u(n)^{-1}u(n+p^be_j)=\Bigl(g(n)^{-1}g(n+p^be_j),\
 \bigl(\lambda_0(n+p^be_j)-\lambda_0(n)\bigr)\tau_{g(n)^{-1}}Q\Bigr).
\]
The base component lies in $\Gamma$. By Lemmas~\ref{N:lem:lambda0}
and~\ref{N:lem:denominators} the module component takes values in
$p^{ae}\Z\cdot p^{-ae}\Z\subseteq\Z$ on $\Gamma$ and lies in $\cM$, so it
lies in $\cM_\Z$. A cube of $J$ lifts to an affine cube of $\Z^\ell$, so
$\psi_\cU$ is polynomial.

Given $y$, take $n\in\Z^\ell$ reducing to $y$ modulo $p^b$, so that
$u(n)\Delta_\cU=\psi_\cU(y)$ and $\pi(n)=\rho(y)$, and start from $u(n)$.
(Agreement modulo $p^a$ alone would not determine the coset.) Right
multiplication by $(\gamma,0)$ with $\gamma=g(n)^{-1}r(\rho y)\in\Gamma$
changes the base to $r(\rho y)$ without changing the module part. Right
multiplication by $(1,-m'Q)$ with the integer
$m'=\lambda_0(n)-\lambda(\rho y)$ adds $-m'\tau_{r(\rho y)}Q$, which
changes the $Q$-coefficient by $-m'$ and only lower coefficients
otherwise. Finally reduce the coefficients of weight $e-1,e-2,\ldots,0$
in turn to $[0,1)$ by right multiplication by integral monomials; each
step changes only coefficients of lower weight. The base and the
$Q$-coefficient are moderate and the others are bounded, so the raw
coordinates, hence the ordered coordinates, are moderate.
\end{proof}

Put $Z(y)=T(y)(1_G)$, the value of the module part at the identity of
$G$. In ordered coordinates of $\cU$ this is the constant coefficient,
whose group weight is $d$, plus triangular corrections of total weight at
most $d$; so $Z$ is a nil-polynomial of degree at most $d$ on $J$ with
designated lifts $(r(\rho y),T(y))$ and low dimension and moderate
complexity.

\begin{lemma}[Carry identity]\label{N:lem:carry}
Let $\tilde C$ be a $k$-cube of $J$ with $\rho\tilde C\in\cG'$, and write
$r_\omega=r(\rho\tilde C(\omega))$. Then
\[
 \partial^kZ(\tilde C)-\sum_\omega a_{\rho\tilde C}(\omega)\,
 Q(\sigma(r_\omega))\in\cN[\cL_Q](\rho\tilde C(\omega):\omega\in
 \{0,1\}^k),
\]
where $a$ is the coordinate of the vertex data belonging to $F$ and
$\cL_Q$ consists of the functions $\binom{\sigma(r(\cdot))}\mu$ of weight
at most $e-1$ together with the list $\cL$ of
Lemma~\ref{N:lem:hierarchy} for $Q\circ\sigma\circ r$.
\end{lemma}

\begin{proof}
Take a group cube $(g_\omega,V_\omega)$ in $\cU$ lifting
$\psi_\cU(\tilde C(\omega))$ with coordinates bounded by $2^k$
(Lemma~\ref{N:lem:cubes}(2)), and write the designated representatives as
$(r_\omega,T_\omega)=(g_\omega,V_\omega)(\gamma_\omega,W_\omega)$ with
$(\gamma_\omega,W_\omega)\in\Delta_\cU$ moderate. Then $r_\omega=
g_\omega\gamma_\omega$ and $T_\omega=V_\omega+\tau_{g_\omega}W_\omega$, so
\[
 T_\omega(1)=V_\omega(1)+\bigl(\lambda_\omega-(V_\omega)_Q\bigr)
 Q(\sigma(g_\omega))+(W_\omega)_{<e}(g_\omega),
\]
where $\lambda_\omega=\lambda(\rho\tilde C(\omega))$, the subscript $Q$
denotes the $Q$-coefficient, $(W_\omega)_{<e}$ is the part of
$W_\omega$ of weight below $e$, and we used that the $Q$-coefficient of
$T_\omega$ is $\lambda_\omega$ and that $\tau_g$ does not change
$Q$-coefficients. In the group cube, the ordered coordinates are
multilinear in $\omega$ of degree at most their group weights, and the raw
coordinates are polynomials in them of no larger weighted degree; so
$V_\omega(1)$ has degree at most $d$, $(V_\omega)_Q$ at most $d-e$, and
$Q(\sigma(g_\omega))$ at most $e$ by Lemma~\ref{N:lem:cubes}(1). Their
alternating sums over the $(d+1)$-cube vanish. The term
$(W_\omega)_{<e}(g_\omega)=(W_\omega)_{<e}(r_\omega\gamma_\omega^{-1})$
expands, by the triangular law, into integer combinations of the
monomials $\binom{\sigma(r_\omega)}\mu$ of weight at most $e-1$, with
moderate integer coefficients since $W_\omega$ and $\gamma_\omega$ are
moderate and integral. Hence
$\partial^kZ(\tilde C)\equiv\sum_\omega(-1)^{|\omega|}\lambda_\omega
Q(\sigma(g_\omega))$. Now apply~\eqref{N:eq:star} with
$R(\omega)=Q(\sigma(g_\omega))$, a multilinear polynomial of degree at most
$e$ by Lemma~\ref{N:lem:cubes}(1): the sum equals $\sum_\omega
a_{\rho\tilde C}(\omega)Q(\sigma(g_\omega))$. Only now replace
$g_\omega$ by $r_\omega$, using Lemma~\ref{N:lem:latticecorr} for
$Q\circ\sigma\circ r$ and the integrality of $a$.
\end{proof}

We may now state and prove the main result of this section.

\begin{proposition}[Common-top elimination]\label{N:prop:cte}
Let $1\le e$ and $k\ge1$, let $P=(P_1,\ldots,P_d)$ be a list of low length
of nil-polynomials of degree at most $e$ with $P_t(0)=0$, of low
dimension and moderate complexity, and let integer vertex data of degree
$e$ and tolerance $\eta\le\eta_0(k)$ be given for $P$. Let $\cL_P$ be the
closed list generated by the members of degree less than $e$ of the
weight truncations of the $P_t$ (Lemma~\ref{N:lem:nilops}(3)) and the
lists $\cL_{P_t}$ of Lemma~\ref{N:lem:hierarchy}.
\begin{enumerate}
\item If $e\ge k-1$, there is an integer-valued moderate
$\lambda:H\to\Z^d$ such that for all $C$ in a set of proportion
$1-O_k(\eta)$,
$\sum_Ua_C(U)\cdot P(L_U(C))-\partial^k(\lambda\cdot P)(C)\in
\cN[\cL_P](L_U(C):U\subseteq[k])$.
\item If $e\le k-2$, then with $b=a(e+1)$, $J=(\Z/p^b\Z)^\ell$ and
$\rho:J\to H$ the reduction, there are a nil-polynomial $Z$ on $J$ of
degree at most $k-1$, of low dimension and moderate complexity, and a
closed list $\cL_Z$ on $J$ of degree at most $e-1$, of low length and
moderate complexity, containing the pullbacks of the members of $\cL_P$,
such that for all $k$-cubes $\tilde C$ of $J$ with $\rho\tilde C$ in a set
of proportion $1-O_k(\eta)$,
\[
 \partial^kZ(\tilde C)-\sum_Ua_{\rho\tilde C}(U)\cdot P(L_U(\rho\tilde
 C))\in\cN[\cL_Z]\bigl(L_U(\tilde C):U\subseteq[k]\bigr),
\]
an integer combination, with moderate coefficients, of members of
$\cL_Z$ evaluated at the vertices of $\tilde C$.
\end{enumerate}
In part~(1) the difference likewise lies in $\cN[\cL_P]$ evaluated at
the vertices of $C$.
The lower bound on $p$ is moderate and the bounds do not depend on the
readout coefficients of the $P_t$.
\end{proposition}

\begin{proof}
Lemma~\ref{N:lem:momentprim} gives $\lambda$. If $e\ge k-1$ apply
Lemma~\ref{N:lem:intcoeff}. If $e\le k-2$, normalize the model of each $P_t$
as above, so that its lift $r_t$ satisfies $r_t(0)=1$, and write the
normalized readout $P'_t$ in the binomial basis,
\[
 P'_t(\sigma)=\sum_Q\alpha_{t,Q}Q(\sigma)+V_t(\sigma),
\]
with real scalars $\alpha_{t,Q}$, the sum over the binomial monomials of
weight exactly $e$, and $V_t$ of weight at most $e-1$. Let $\cV_t$ be the
nil-polynomial $x\mapsto V_t(\sigma(r_t(x)))$ of degree at most $e-1$
with the normalized model. It need not lie in the closure of $\cL_P$,
since normalization can create lower terms that the original readout does
not have, so we adjoin it explicitly. With the integer coefficients
$a_C(U)$, the terms $\cV_t$ contribute integer combinations of the
$\cV_t$ at the vertices. For each $t$ and each weight-$e$ monomial $Q$
construct $Z_{t,Q}$ by Lemma~\ref{N:lem:moduleorbit} from the normalized
model of $P_t$ and the coordinate $\lambda_t$, and put
$Z=\sum_{t,Q}\alpha_{t,Q}Z_{t,Q}$, a nil-polynomial on the product of the
models, of low dimension since $d$ and the number of monomials are low.
Lemma~\ref{N:lem:carry}, multiplied by the real scalars $\alpha_{t,Q}$,
which are placed in the readouts of the lower members and not in their
integer coefficients, gives the claim with $\cL_Z$ the closure of all the
lists $\alpha_{t,Q}\cL_Q$, of the pullbacks of the $\cV_t$, and of the
pullbacks of $\cL_P$; it has low length, as one lower member is adjoined
for each $t$. Since $\rho$ maps uniform cubes of $J$ to uniform
cubes of $H$, the exceptional proportion is preserved. The lower bounds
on $p$ are those of Lemmas~\ref{N:lem:intprimitive}, \ref{N:lem:lambda0}
and~\ref{N:lem:denominators}.
\end{proof}

\subsection{Descent through a section}\label{N:subsec:descent}
The cover $J$ in Proposition~\ref{N:prop:cte} is temporary: after the
remaining integrations we return to $H$ along one section.

\begin{lemma}[Descent]\label{N:lem:descent}
Let $b\ge a$, $J=(\Z/p^b\Z)^\ell$, $\rho:J\to H$ the reduction, and for
$x\in H$ let $[x]\in\{0,\ldots,p^a-1\}^\ell$ be its least nonnegative
representative. For $l\in\Z^\ell$ let $\varsigma_l(x)=([x]+p^al)\bmod p^b$,
a section of $\rho$. If $F_J$ is a nil-polynomial of degree at most
$d'\le k$ on $J$ with a model of complexity $(D,M,R)$, then $F_J\circ\varsigma_l$ is
a nil-polynomial of degree at most $d'$ on $H$, with a model of dimension
at most $\ell+\sum_i\binom{\ell+w_i-1}{\ell}$ and complexity bounded by
$(2DM(1+R))^{O_{k,\ell}(1)}$, independently of $p$ and of the
coefficients of the orbit.
\end{lemma}

\begin{proof}
Let $g:\Z^\ell\to G$ be a polynomial lift of $\psi_J$ composed with the
reduction $\Z^\ell\to J$ (Lemma~\ref{N:lem:cubes}(3)), and put
$q(t)=g(p^at+p^al)$ for $t\in\R^\ell$, using the polynomial coordinates.
Apply the suspension construction of Lemma~\ref{S:lem:suspension} with
$\ell$ variables: it provides the curve groups, the presented group
$H_s=\cP_1\rtimes\R^\ell$ with lattice $\Delta_s$, of the stated dimension
and, by Lemma~\ref{N:lem:heightrat}, moderate height, a factorization
$q=q_0\gamma$ with $\gamma$ lattice valued on $\Z^\ell$ and the binomial
coefficients of $q_0$ in $[0,1)$, and the homomorphism
$h(t)=(\gamma T_{-t}\gamma^{-1},t)$ with $h(\Z^\ell)\subseteq\Delta_s$,
where $T_tc(x)=c(x+t)$ and an element of $H_s$ is a pair $(c,t)$ of a curve
and a time. The map $x\mapsto[x]/p^a\bmod\Z^\ell$ is a homomorphism
$H\to\T^\ell$, and $t\mapsto h(t)\Delta_s$ is well defined on
$\T^\ell$ and polynomial, so $\psi_H(x)=h([x]/p^a)\Delta_s$ is a
polynomial map on $H$.

For $t=[x]/p^a$ choose a representative $(c,t)$ of $\psi_H(x)$ with time
exactly $t$ by reducing the curve coordinates on the right with lattice
curves, which keeps $t$; it is moderate. Writing $c=\gamma T_{-t}
\gamma^{-1}T_{-t}\delta$ with a lattice curve $\delta$ and evaluating at
the time $t$ gives $c(t)=\gamma(t)\gamma(0)^{-1}\delta(0)$, so
$q_0(t)c(t)=q(t)\gamma(0)^{-1}\delta(0)$ lies in the coset
$g([x]+p^al)\Gamma=\psi_J(\varsigma_l(x))$. It differs from the designated
lift $r_J(\varsigma_l(x))$ by a moderate lattice element $\lambda_x$, by
Lemma~\ref{N:lem:coordfacts}(1), since both are moderate. Right
multiplication by the constant lattice curve $(\lambda_x,0)\in\Delta_s$
gives a moderate representative $r_H(x)$ of $\psi_H(x)$ with
$q_0(t)c(t)=r_J(\varsigma_l(x))$. Define the readout
$P_H((c,t))=P_J(\sigma(q_0(t)c(t)))$. Then
$P_H(r_H(x))=F_J(\varsigma_l(x))$.

It remains to see that $P_H$ is a polynomial of weighted degree at most
$d'$ in the ordered coordinates of $H_s$, in which a curve coefficient
attached to $X_i\binom{\cdot}\nu$ has weight $w_i-|\nu|$ and the times
have weight one. Evaluating a curve with these coefficients at the time
$t$ gives, in the coordinate $i$, a polynomial in which a coefficient of
weight $w_i-|\nu|$ is multiplied by a polynomial of degree $|\nu|$ in $t$,
together with products from the triangular law that respect weights; the
coordinates of $q_0(t)$ are polynomials of degree at most $w_i$ in $t$.
So every coordinate of $q_0(t)c(t)$ has weighted degree at most $w_i$, and
$P_J$ has weighted degree at most $d'$. No continuity of
$x\mapsto r_J(\varsigma_l(x))$ is needed.
\end{proof}

A member $F(jx)$ of a lower expression on $J$, with $j$ a fixed integer,
is the nil-polynomial $F\circ(x\mapsto jx)$ evaluated at $x$
(Lemma~\ref{N:lem:nilops}(2)), and so descends in the same way. Since
$\varsigma_l(x)$ is uniformly distributed in $\rho^{-1}(x)$ when $l$ is
uniform modulo $p^{b-a}$, a set of proportion $\epsilon$ of $J$ meets the
image of $\varsigma_l$ in a proportion $\epsilon$ of $H$ on average over
$l$; so one section can be chosen that loses no more than the average.

\subsection{Integration with a fixed list at short forms}
The hypothesis of Proposition~\ref{N:prop:cte} is an expression at the
vertices with moment relations. When the $k$th differences are known
only to lie in a lower class at arbitrary short forms, the vertex form
and the moment relations have to be derived. This uses homogeneous
polarization of the top members.

\begin{theorem}[Integration with a common list]\label{N:thm:Rek}
Let $k\ge1$ and $e\ge0$. Let $\cL$ be a closed list of degree at most $e$
on $H=(\Z/p^a\Z)^\ell$, of low length and moderate complexity, and let
$g:H\to\R$. Suppose that $\partial^kg(C)\in\cN[\cL](C)$ for all $k$-cubes
$C$ outside a set of proportion at most $\eta$, where $\eta\le\eta_0(k,e)$
and $\eta^{-1}$ is moderate. If $p$ exceeds a moderate threshold, there
are a nil-polynomial $F$ of degree at most $k-1$ on $H$, of low dimension
and moderate complexity, and a closed list $\cL'\supseteq\cL$ of degree
at most $e$, of low length and moderate complexity, such that
\[
            g(x)-F(x)\in\cN[\cL'](x)
\]
for all $x$ outside a set of at most $O_{k,e}(\eta)|H|$ points. For $k=1$
the function $F$ is constant. If $e\le k-2$, then moreover $g(x)=F(x)$
for all $x$ outside that set; the list $\cL'$ is then irrelevant and may
be taken equal to $\cL$.
\end{theorem}

Here $\cN[\cL'](x)$ is the class at the single point $x$, so its short
forms are the multiples $jx$, $|j|\le\deg$. The statement is
\emph{tag-free}: no exceptional finite set of values is allowed in the
hypothesis, and none appears in the conclusion.

\begin{corollary}[Exact lower corollary]\label{N:cor:exactlower}
Let $j\ge1$, let $\cL$ be a closed list of degree at most $j-1$, of low
length and moderate complexity, and let $V:H\to\R$ satisfy
$\Delta_{h_1}\cdots\Delta_{h_j}V(x)\in\cN[\cL](x,h_1,\ldots,h_j)$ for
\emph{all} $x,h_1,\ldots,h_j$. Then $V(y)\in\cN[\cL'](y)$ for all $y$,
for a closed list $\cL'\supseteq\cL$ of degree at most $j-1$, of low
length and moderate complexity.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{N:cor:exactlower} from Theorem~\ref{N:thm:Rek} for $(e,k)=(j-1,j)$]
The hypothesis holds on every cube, so Theorem~\ref{N:thm:Rek} applies with
a fixed tolerance $\eta_*=\eta_*(j)$ small enough that the exceptional set
has at most $|H|/2$ points. It gives a nil-polynomial $F$ of degree at
most $j-1$ and a list $\cL''$ with $V-F\in\cN[\cL''](x)$ on at least half
of the points. The $j$th differences of $V-F$ lie in
$\cN[\cL\cup\cL_F](x,h)$ everywhere, by hypothesis and by
Corollary~\ref{N:cor:listhierarchy}, since $F$ has degree at most $j-1$.
Proposition~\ref{N:prop:propagation} with $t=j$, applied with the closure
of $\cL\cup\cL''\cup\cL_F$, gives $V-F\in\cN[\,\cdot\,](y)$ for all $y$;
add $F$ to the list.
\end{proof}

Since $\eta_*$ is a constant, the parameter $L$ of the corollary is the
parameter of the input list; in particular no quantity depending on the
current tolerance of a surrounding argument enters its bounds. The proof
of Theorem~\ref{N:thm:Rek} is by induction on $e$, simultaneously for all
$k$, all ranks $\ell$ and all exponents $a$. At level $e\ge1$ it uses
Corollary~\ref{N:cor:exactlower} for $j=e$, which rests on
Theorem~\ref{N:thm:Rek} at the level $e-1<e$, and Theorem~\ref{N:thm:Rek} at
level $e-1$ for the same $k$ on a cover. The depth of the induction is
fixed.

\subsection{Proof of Theorem~\ref{N:thm:Rek}: the case \texorpdfstring{$e=0$}{e=0}}
A closed list of degree zero consists of constants $c=(c_1,\ldots,c_d)$.
For each cube $C$ outside the exceptional set fix integers $n_C\in\Z^d$
of moderate size with $\partial^kg(C)=n_C\cdot c$, and put $n_C=0$ on the
other cubes. At every split whose three cubes are not exceptional,
\eqref{N:eq:splitid} gives $(n_{P'}-n_{C'}-n_{C''})\cdot c=0$; the other
split tests have probability at most $3\eta$ per direction. Let $\cW$ be
the span of these discrepancy rows and apply Lemma~\ref{N:lem:weakrows}
with a basis of actual rows: each $v_i\cdot c=0$, so
$n_C\cdot c=n'_C\cdot c'$ with $n'_C=(n_C\operatorname{adj}T)_{>r}$ and
$c'=(c_{l_1},\ldots,c_{l_{d-r}})/\Delta_T$, and the integer rows $n'$ are
exactly additive at every split whose three cubes are not exceptional.
Lemma~\ref{N:lem:intprimitive} of order $k$ gives $\lambda:H\to\R^{d-r}$
with integral $k$th differences
everywhere and $\partial^k\lambda=n'$ off $O_k(\eta)$ cubes. Hence
$\partial^k(g-\lambda\cdot c')=0$ off $O_k(\eta)$ cubes, and by
Lemma~\ref{N:lem:correction}, $g-\lambda\cdot c'$ is a constant $\kappa$
off $O_k(\eta)$ points. If $k\ge2$, each coordinate of $\lambda$ reduced
modulo one is a polynomial map $H\to\T$ for the filtration of degree
$k-1$ with one generator of weight $k-1$, so $\lambda\cdot c'+\kappa$ is
a nil-polynomial of degree at most $k-1$ on a product of $d-r$ circles
plus a constant, with lifts bounded by Lemma~\ref{N:lem:intprimitive}. If
$k=1$, each coordinate of $\lambda$ is a constant plus an integer-valued
function, so $\lambda\cdot c'\in\text{constant}+\cN[c'](x)$.

\subsection{Proof of Theorem~\ref{N:thm:Rek}: homogeneous polarization}
Let $e\ge1$ and assume the theorem at level $e-1$ for all $k$, ranks and
exponents, hence Corollary~\ref{N:cor:exactlower} for $j=e$. Let $\cP$ be
the members of $\cL$ of degree exactly $e$ and $\cL_{<e}$ the rest.
Replacing each $F\in\cP$ by $F-F(0)$ and adjoining the constant $F(0)$,
assume $F(0)=0$. For $F\in\cP$ put
\[
 B_F(y_1,\ldots,y_e)=\frac1{e!}\Delta_{y_1}\cdots\Delta_{y_e}F(0).
\]
It is symmetric, vanishes when an argument is zero, and, since
$\Delta_{u+v}=\Delta_u+\Delta_v+\Delta_u\Delta_v$, each partial additive
defect $B_F(\ldots,u+v,\ldots)-B_F(\ldots,u,\ldots)-B_F(\ldots,v,\ldots)$
is $1/e!$ times an $(e+1)$-fold difference of $F$, hence lies in
$\cN[\cL_{<e}/e!]$ of the arguments by Corollary~\ref{N:cor:listhierarchy};
here $\cL/c$ denotes the list with readouts divided by $c$.

\begin{lemma}[Polarization]\label{N:lem:polarization}
Put $R=\max(2e,k+1)$. There is a closed list $\cL^{(1)}$ of degree at most
$e-1$, of low length and moderate complexity, containing $\cL_{<e}$ and
the closure of $\cL_{<e}/e!$, such that for every $F\in\cP$, every
integral form $\lambda(z)=\sum_q\alpha_qz_q$ with $\sum_q|\alpha_q|\le R$
in a tuple $z$ of low length, and every $z$,
\[
 F(\lambda(z))-\sum_{q_1,\ldots,q_e}\alpha_{q_1}\cdots\alpha_{q_e}
 B_F(z_{q_1},\ldots,z_{q_e})\in\cN[\cL^{(1)}](z).
\]
For a rational multiple $cF$, $F\in\cP$, the same holds with $B_{cF}=cB_F$
and the closed list $c\cL^{(1)}$.
\end{lemma}

\begin{proof}
Let $V_F(y)=F(y)-B_F(y,\ldots,y)$. Then
\[
 \Delta_{h_1}\cdots\Delta_{h_e}F(x)=e!B_F(h)+\Delta_x\Delta_{h_1}\cdots
 \Delta_{h_e}F(0),
\]
the second term an $(e+1)$-fold difference, which lies in
$\cN[\cL_{<e}](x,h)$ by Corollary~\ref{N:cor:listhierarchy}. Expanding
$B_F$ at the vertices $x+\sum_{i\in U}h_i$ by its partial defects, the
alternating sum over $U$ cancels every term that does not use all the
$h_i$, and the $e!$ terms that use each $h_i$ once equal $B_F(h)$ by
symmetry; so $\Delta_{h_1}\cdots\Delta_{h_e}B_F(x,\ldots,x)=e!B_F(h)$
modulo a bounded number of partial defects. Each partial defect of $B_F$
is $1/e!$ times an $(e+1)$-fold difference of $F$ at $0$ whose steps are
forms of bounded norm, so by Corollary~\ref{N:cor:listhierarchy} and
Lemma~\ref{N:lem:compression} it lies in the class, at the variables, of
the closure of the list $\cL_{<e}/e!$. Hence the $e$-fold differences of $V_F$ lie
everywhere in a lower class at short forms, and
Corollary~\ref{N:cor:exactlower} with $j=e$ gives a closed list $\cL'_F$ of
degree at most $e-1$ with $V_F(y)\in\cN[\cL'_F](y)$ for all $y$. Let
$\cL^{(1)}$ be the closure of $\cL_{<e}$, of $\cL_{<e}/e!$ and of the lists
$\cL'_F$ for the low many $F\in\cP$.

Now let $\lambda$ have norm at most $R$. By the second statement of
Lemma~\ref{N:lem:compression}, $V_F(\lambda(z))\in\cN[\cL'_F](\lambda(z))
\subseteq\cN[\cL^{(1)}](z)$. Expand $B_F(\lambda(z),\ldots,\lambda(z))$
one slot at a time: write the form in that slot as a sum of at most $R$
terms $\pm z_q$ and add one term at a time, using the partial defect $D$
of $B_F$ in that slot, and handle a negative term by
$B_F(\ldots,-u,\ldots)=-B_F(\ldots,u,\ldots)-D(u,-u)$, which holds because
$B_F$ vanishes when an argument is zero. This uses $O_e((1+R)^e)$ partial
defects, each an $(e+1)$-fold difference of $F/e!$ at $0$ with steps that
are forms of norm at most $R$, hence in $\cN[\cL^{(1)}](z)$ as before. The
main terms are $\sum\alpha_{q_1}\cdots\alpha_{q_e}B_F(z_{q_1},\ldots,
z_{q_e})$, and $F=V_F+B_F(y,\ldots,y)$. The statement for $cF$ follows
by linearity, since $\cL_{cF}=c\cL_F$.
\end{proof}

For formal variables $Z=(Z_q)$ and a monomial $Z^\mu$ with $|\mu|=e$, let
$z^{[\mu]}$ be the $e$-tuple in which $z_q$ occurs $\mu_q$ times, and for a
homogeneous polynomial $A=\sum_\mu A_\mu Z^\mu$ of degree $e$ with
rational coefficients put
\[
              I_F(A)(z)=\sum_\mu A_\mu B_F(z^{[\mu]}).
\]
Lemma~\ref{N:lem:polarization} says
$F(\lambda(z))\equiv I_F(\lambda(Z)^e)(z)$ modulo $\cN[\cL^{(1)}](z)$. For
a row $n$ of integers and a vector $A$ of polynomials indexed by $\cP$
we write $I(A)=\sum_FI_F(A_F)$; note $\sum_Fn_FB_F=B_{n\cdot F}$.

\subsection{Proof of Theorem~\ref{N:thm:Rek}: formal arrays and weak rows}
For each cube $C=(x;h)$ outside the exceptional set fix a representation
of $\partial^kg(C)$ in $\cN[\cL](C)$, and let $A_C$ be the vector, indexed
by $\cP$, of the homogeneous polynomials
$A_{C,F}(X,H_1,\ldots,H_k)=\sum_\lambda n_{C,F,\lambda}\lambda(X,H)^e$,
where $n_{C,F,\lambda}$ is the coefficient of $F$ at the short form
$\lambda$ in the chosen representation. The coefficients of $A_C$ are
integers of moderate size, and
\begin{equation}\label{N:eq:formalcube}
          \partial^kg(C)\equiv I(A_C)(x,h)\pmod{\cN[\cL^{(1)}](C)} .
\end{equation}
For a split $(P',C',C'')$ in direction $i$, with variables
$z=(x,a,b,(h_j)_{j\ne i})$ and formal variables $(X,A,B,(H_j)_{j\ne i})$,
the \emph{formal discrepancy} is
\[
 \mathrm{Disc}=A_{P'}(X,\ldots,A+B,\ldots)-A_{C'}(X,\ldots,A,\ldots)
               -A_{C''}(X+A,\ldots,B,\ldots),
\]
where the dots hold the other formal steps. By linearity of $I$ and
Lemma~\ref{N:lem:polarization}, substituting a linear change of variables
inside $I$ agrees with substituting it in the arguments, modulo the lower
class, because the substituted forms have norm at most $2e\le R$; together with~\eqref{N:eq:splitid} and~\eqref{N:eq:formalcube},
\begin{equation}\label{N:eq:discpattern}
                     I(\mathrm{Disc})(z)\in\cN[\cL^{(1)}](z)
\end{equation}
whenever the three cubes are not exceptional. The \emph{pattern} of the
split is the triple $(A_{P'},A_{C'},A_{C''})$. There are at most $M$
patterns, with $M$ moderate. Call a split \emph{retained} if its three
cubes are not exceptional and its pattern occurs with probability at
least $\eta/M$ among the split tests in its direction; the other split
tests have probability at most $4\eta$ per direction.

Fix a retained pattern $\pi$ and let $\Psi_\pi(z)=I(\mathrm{Disc}_\pi)(z)$,
a fixed function on $H^{k+2}$. The function $e!\Psi_\pi$ is a fixed
integer combination of members of $\cP$ at forms with bounded
coefficients, so its $(e+1)$-fold differences lie in the lower class by
Lemma~\ref{N:lem:listdiff}, and by~\eqref{N:eq:discpattern} it lies in the
lower class on a set of density at least $\eta/M$. By
Proposition~\ref{N:prop:propagation} with $t=e+1$, there is a closed list
$\cL^{(2)}$ of degree at most $e-1$, independent of $\pi$, with
$e!\Psi_\pi(z)\in\cN[\cL^{(2)}](z)$ for \emph{all} $z$.

\begin{lemma}[Weak formal rows]\label{N:lem:weakformal}
Let $\pi$ be a retained pattern and $Z^\mu$ a monomial of degree $e$ in
the formal variables of the split, with coefficient row
$v=v_{\pi,\mu}\in\Z^\cP$ in $\mathrm{Disc}_\pi$. Then
$\Delta_{s_1}\cdots\Delta_{s_e}(v\cdot F)(y)$ lies in a lower class at
short forms in $(y,s)$ for all $y,s$, with a list independent of $\pi$
and $\mu$. Consequently, by Corollary~\ref{N:cor:exactlower}, $v\cdot F$
lies in a lower class at $y$ for all $y$.
\end{lemma}

\begin{proof}
Assign $\mu_q$ of the increments $s_1,\ldots,s_e$ to the formal variable
$z_q$, take one difference in $z_q$ with each assigned increment, and
evaluate at $z=0$. Applied to $e!\Psi_\pi$, which lies in the lower class
everywhere, the result lies in the lower class at short forms in $s$, by
compression. On the other hand, for each $F$ and each monomial
$Z^{\mu'}$, the function $z\mapsto B_F(z^{[\mu']})$ is, modulo the lower
class, multiadditive in the slots; the $\mu_q$-fold difference in $z_q$ at
$z_q=0$ of a function using $z_q$ in $\mu'_q$ slots is the sum over the
surjections from those slots onto the $\mu_q$ increments, which is empty
if $\mu'_q<\mu_q$ and consists of $\mu_q!$ equal terms if
$\mu'_q=\mu_q$. Since $|\mu'|=|\mu|$, only $\mu'=\mu$ survives, and the
result is $e!\prod_q\mu_q!\,B_{v\cdot F}(s_1,\ldots,s_e)=
\prod_q\mu_q!\,\Delta_{s_1}\cdots\Delta_{s_e}(v\cdot F)(0)$ modulo the
lower class. The factor $\prod_q\mu_q!$ is bounded and is absorbed by
scaling the lower list. A change of base point costs one $(e+1)$-fold
difference, which is lower by Corollary~\ref{N:cor:listhierarchy}.
\end{proof}

Let $\cW\subseteq\Q^\cP$ be the span of all the rows $v_{\pi,\mu}$ over
all directions, retained patterns and monomials, and choose a basis
$v_1,\ldots,v_r$ of actual such rows, each with one witness pattern.
Since $r\le|\cP|$ is low, Lemma~\ref{N:lem:weakformal} for these $r$ rows
produces one closed list $\cL^{(3)}$ of degree at most $e-1$ and low
length with $v_i\cdot F\in\cN[\cL^{(3)}](y)$ for all $y$ and $i$; we
never apply Corollary~\ref{N:cor:exactlower} to more than these $r$ rows.
Apply Lemma~\ref{N:lem:weakrows}, with $\cP=(F_1,\ldots,F_d)$ and
retained indices $l_1,\ldots,l_{d-r}$. For each cube put
$\tilde A_C=(A_C\operatorname{adj}T)_{>r}$, the entries in the row
positions $r+1,\ldots,d$, computed coefficientwise: a vector of
polynomials with integer coefficients of moderate size indexed by the
retained generators $\tilde F_t=F_{l_t}/\Delta_T$, $t\le d-r$. Since $I$ is linear in the list and
$B_{v_i\cdot F}$ is a combination of values of $v_i\cdot F$, which lie in
the lower class,
\[
 I(A_C)\equiv\sum_{t\le d-r}I_{\tilde F_t}(\tilde A_{C,t})
 \pmod{\cN[\cL^{(4)}]}
\]
with a closed list $\cL^{(4)}$ of degree at most $e-1$. Every coefficient
row of every retained discrepancy lies in $\cW$, so by
Lemma~\ref{N:lem:weakrows} the arrays $\tilde A$ satisfy the formal split
identity
\begin{equation}\label{N:eq:formalsplit}
 \tilde A_{P'}(X,\ldots,A+B,\ldots)=\tilde A_{C'}(X,\ldots,A,\ldots)
 +\tilde A_{C''}(X+A,\ldots,B,\ldots)
\end{equation}
\emph{exactly}, as polynomials, at every retained split.

\subsection{Proof of Theorem~\ref{N:thm:Rek}: vertex form}
Let $\cG_0$ be the set of non-exceptional cubes $C$ such that for every
direction $i$ some split with parent $C$ in direction $i$ is retained.
For a uniform cube $C$ and uniform $a$, the split of $C$ with first step
$a$ is a uniform split test, so by Markov's inequality $\cG_0$ has
proportion at least $1-\eta-8k\eta$.

\begin{lemma}[Vertex form]\label{N:lem:vertexform}
For $C\in\cG_0$ there are integers $c_C(S)\in\Z^{d-r}$, $S\subseteq[k]$,
$|S|\le e$, such that, with $a_C(U)=\sum_{S\supseteq U,|S|\le e}
(-1)^{|S|-|U|}c_C(S)$,
\[
 e!\,\tilde A_C(X,H)=\sum_{U\subseteq[k]}a_C(U)\Bigl(X+\sum_{i\in U}H_i
 \Bigr)^e .
\]
At every retained split whose three cubes lie in $\cG_0$, the moment
relations~\eqref{N:eq:momentrel} hold.
\end{lemma}

\begin{proof}
Fix $C\in\cG_0$, a direction $i$ and a retained split with parent $C$.
In~\eqref{N:eq:formalsplit} substitute $U'=X+A$ and $V'=X+A+B$: the left
side becomes $\tilde A_C$ with $V'-X$ in place of $H_i$, and the right
side is a polynomial not involving $V'$ plus one not involving $X$. So
$\partial_{V'}\partial_X$ of the left side vanishes; in the variables
$(X,H_i)$ this reads
$\partial_{H_i}(\partial_X-\partial_{H_i})\tilde A_C=0$. Writing
$\tilde A_C=\sum A_{b,\alpha}X^bH^\alpha$ with $b+|\alpha|=e$, comparing
coefficients gives $\alpha_iA_{b,\alpha}=(b+1)A_{b+1,\alpha-e_i}$
whenever $\alpha_i\ge2$, that is, the normalized coefficient
$\bar A_{b,\alpha}=A_{b,\alpha}b!\,\alpha!/e!$, with
$\alpha!=\prod_j\alpha_j!$, is unchanged when an exponent $\alpha_i\ge2$ is
lowered by one and $b$ raised by one. Doing this for every $i$,
$\bar A_{b,\alpha}$ depends only on the support $S$ of $\alpha$; put
$c_C(S)=e!\,\bar A_{e-|S|,\ind_S}=(e-|S|)!\,A_{e-|S|,\ind_S}\in\Z^{d-r}$.
The
coefficient of $X^bH^\alpha$ in $(X+\sum_{i\in U}H_i)^e$ is
$e!/(b!\,\alpha!)$ if the support of $\alpha$ lies in $U$ and zero
otherwise, so by M\"obius inversion the right side of the display has
coefficient $(e!/(b!\,\alpha!))\sum_{U\supseteq S}a_C(U)=
(e!/(b!\,\alpha!))c_C(S)$ at $X^bH^\alpha$, which is $e!A_{b,\alpha}$.

For the moment relations at a retained split with all three cubes in
$\cG_0$, compare normalized coefficients in~\eqref{N:eq:formalsplit},
multiplied by $e!$ and written in the vertex form. For $S\not\ni i$ set
$A=B=0$; the normalized coefficient at support $S$ of
$\sum_Ua(U)(X+\sum_{U\setminus i}H)^e$ is $\sum_{U\supseteq S}a(U)=c(S)$,
giving $c_{P'}(S)=c_{C'}(S)+c_{C''}(S)$. For $S\ni i$, setting $A=0$ and
reading the coefficient with $B$ in place of $H_i$ gives
$c_{P'}(S)=c_{C''}(S)$, since $C'$ then contributes no $H_i$. Setting
$B=0$ and reading the coefficient of $X^{e-|S|}A\prod_{j\in S\setminus i}
H_j$, the parent contributes $c_{P'}(S)$, the first child $c_{C'}(S)$, and
the second child $\sum_Ua_{C''}(U)(X+A+\sum_{U\setminus i}H)^e$
contributes $\sum_{U\supseteq S\setminus i}a_{C''}(U)=c_{C''}(S\setminus
i)$.
\end{proof}

Put $\hat F_t=\tilde F_t/e!=F_{l_t}/(e!\,\Delta_T)$. By
Lemma~\ref{N:lem:polarization} for these rational multiples, with the lower
lists scaled by $1/(e!\,\Delta_T)$ alongside the generators, and since the
forms $X+\sum_{i\in U}H_i$ have norm at most $k+1\le R$,
$I_{\hat F}((X+\sum_{i\in U}H_i)^e)(x,h)\equiv\hat F(L_U(C))$ modulo the
lower class, so for $C\in\cG_0$,
\begin{equation}\label{N:eq:vertexcube}
 \partial^kg(C)\equiv\sum_{U\subseteq[k]}a_C(U)\cdot\hat F(L_U(C))
 \pmod{\cN[\cL^{(5)}](C)}
\end{equation}
with a closed list $\cL^{(5)}$ of degree at most $e-1$, low length and
moderate complexity. The data $(\cG_0,a_C)$ with the retained splits whose
three cubes lie in $\cG_0$ are integer vertex data of degree $e$ and
tolerance $O_k(\eta)$ for the list $\hat F$.

\subsection{Proof of Theorem~\ref{N:thm:Rek}: conclusion}
Apply Proposition~\ref{N:prop:cte} to the list $\hat F$, whose members
vanish at $0$.

If $e\ge k-1$, part~(1) gives an integer-valued moderate $\lambda$ with
$\partial^k(g-\lambda\cdot\hat F)(C)$ in a lower class at $C$ for all
cubes off a proportion $O_k(\eta)$. Theorem~\ref{N:thm:Rek} at level $e-1$
gives $g-\lambda\cdot\hat F=F+E$ off $O_{k,e}(\eta)|H|$ points, with $F$ of
degree at most $k-1$ and $E(x)$ lower at $x$. Since $\lambda$ is a
moderate integer vector, $\lambda(x)\cdot\hat F(x)\in\cN[\hat F](x)$.

If $e\le k-2$, part~(2) gives $J=(\Z/p^b\Z)^\ell$ with $b=a(e+1)$, the
reduction $\rho$ and $Z$ such that $\partial^k(g\circ\rho-Z)(\tilde C)$
lies in a lower class at $\tilde C$ for all cubes of $J$ off a proportion
$O_k(\eta)$, with lists consisting of pullbacks under $\rho$ and new
members on $J$. Theorem~\ref{N:thm:Rek} at level $e-1$ on $J$ gives
$g\circ\rho-Z=F_J+E_J$ off $O_{k,e}(\eta)|J|$ points. Choose a section
$\varsigma_l$ as in Lemma~\ref{N:lem:descent} meeting this exceptional set
in at most $O_{k,e}(\eta)|H|$ points. Off those points
$g=(Z+F_J)\circ\varsigma_l+E_J\circ\varsigma_l$; by Lemma~\ref{N:lem:descent}
and the remark after it, $(Z+F_J)\circ\varsigma_l$ is a nil-polynomial of
degree at most $k-1$ and $E_J\circ\varsigma_l$ lies in a lower class at
$x$ whose members are descended nil-polynomials of degree at most $e-1$,
with the same integer coefficients. Every term $n(x)F'(jx)$ of this
lower expression at $x$, with $F'$ of degree at most $e-1$ or a constant
and $n(x)$ a bounded integer, is by Remark~\ref{N:rem:zerocircle} and
Lemma~\ref{N:lem:nilops} a nil-polynomial of degree at most $e\le k-2$, and
there are low many such terms; so the lower part is absorbed into the
nil-polynomial, which gives the exact agreement $g=F$ claimed for
$e\le k-2$, off $O_{k,e}(\eta)|H|$ points.

All bounds are compositions of a number of steps depending only on
$(k,e)$, and every threshold on $p$ is moderate. This completes the
induction.
\qed

\section{Metric compression of cochains}\label{N:sec:metric}

\emph{What this section proves.} Theorem~\ref{N:thm:global}: if all $r$th
differences of a map $f$ into a vector space with a scalar-invariant
cost lie near a finite set $D$, then after subtracting a map $T$ with few
values, the $r$th differences of $f-T$ lie in one integral box of low
rank, up to a low multiple of the cost. Proposition~\ref{N:prop:approxint}
applies this to integrate an approximately additive cochain.
\emph{Why we need it.} In the forward pass of Section~\ref{N:sec:sparse}
the coefficients of the top terms are themselves functions, known only
up to a small number of lower-degree terms, and they vary with the cube.
To find one common list for all of them we integrate a cochain whose
values are these coefficient functions. \emph{Where it is used.} In
Section~\ref{N:sec:sparse}.

\parhead{Conventions}
In this section $H=(\Z/p^a\Z)^\ell$ unless stated otherwise, $V\subseteq
E$ are rational vector spaces, and $\cost$ is a cost on $E$
(Definition~\ref{N:def:cost}). A parameter $Q\ge2$ bounds the sizes of
finite alphabets. We say \emph{$Q$-low} for quantities at most
$C(\log_2(2Q))^C$ and \emph{$Q$-moderate} for $\exp$ of $Q$-low
quantities, with $C$ depending on the fixed data and the order. A
\emph{short combination} of a set $S$ is an element of
$\operatorname{sh}_{n,W}(S)$ with $n$ $Q$-low and $\log W$ $Q$-low. In the
applications $Q$ will be moderate in the parameter $L$ of
Part~\ref{N:part:sparse}, so $Q$-low quantities are low and $Q$-moderate
ones are moderate. For $F:H\to E$ write $\delta F(a,b)=F(a)+F(b)-F(a+b)$.

\subsection{Binary expansion and atoms}

\begin{lemma}[Binary expansion]\label{N:lem:binary}
Let $F:H\to E$ be any map. For an integer $n$ with $1\le|n|\le2^J$ and
$y\in H$, $nF(y)-F(ny)$ is an integer combination of at most $4J+4$
additive defects $\delta F(u,v)$ with coefficients of absolute value at
most $2^J$. For integers $c_i$ with $|c_i|<2^J$ and points
$x_i,y_i$ with $\sum_ic_i(x_i-y_i)=0$, the sum
$\sum_{i\le s}c_i(F(x_i)-F(y_i))$ is an integer combination of at most
$s(8J+12)$ additive defects with coefficients at most $2^J$.
\end{lemma}

\begin{proof}
$F(2y)=2F(y)-\delta F(y,y)$ and $F(y+y')=F(y)+F(y')-\delta F(y,y')$
give $nF(y)-F(ny)$ for $n>0$ by binary expansion, each step multiplying
the earlier defects by at most two. For negative $n$ use
$F(-y)=-F(y)+F(0)+\delta F(y,-y)$ and $F(0)=\delta F(0,0)$. For the
second statement write $\sum_ic_iF(x_i)=F(\sum_ic_ix_i)+$ defects and
likewise for the $y_i$; the main terms cancel.
\end{proof}

Since $\cost(mv)=\cost(v)$ for $m\ne0$, replacing each defect in such an
expression by a vector within cost $\rho$ of it changes the expression by
cost at most the number of defects times $\rho$, however large the
integer coefficients are. This is the use of scalar invariance throughout
this section.

\begin{lemma}[Extension from an atom]\label{N:lem:atom}
Let $\mathcal A:H\to E$, let $P$ be a list in $E$ of length $d$, and suppose
$\delta\mathcal A(a,b)\in[P]^\Z_W+\mathbb B_\rho$ for all $a,b$, and
$\mathcal A(y)\in s_0+\mathbb B_\rho$ for all $y$ in a set $Y_0$ of density
$\alpha$. Let $D_0$ be the product of the first $k_0$ primes, where
$2^{k_0}\ge10/\alpha^2$, and $p>D_0$. Then for all $t\in H$,
\[
 \mathcal A(t)\in[P/D_0]^\Z_{W'}+\mathbb B_{\rho'},\qquad
 W'=O(W D_0^2\log_2(2D_0)),\quad\rho'=O(\log_2(2D_0))\rho,
\]
where $P/D_0$ is the list with entries divided by $D_0$.
\end{lemma}

\begin{proof}
For $y,y'\in Y_0$,
$\mathcal A(y-y')=\mathcal A(y)-\mathcal A(y')+\delta\mathcal A(y-y',y')\in
[P]^\Z_W+\mathbb B_{3\rho}$. By Lemma~\ref{N:lem:divisor},
$D_0t=(D_0/d)(a-b)-(D_0/d')(c-e)$ with $a,b,c,e\in Y_0$, $d,d'\mid D_0$.
By Lemma~\ref{N:lem:binary} and the defect hypothesis,
$\mathcal A(nw)\in n\mathcal A(w)+[P]^\Z_{O(WD_0\log D_0)}+
\mathbb B_{O(\log D_0)\rho}$ for $1\le n\le D_0$, so
$\mathcal A(D_0t)\in[P]^\Z_{O(WD_0\log D_0)}+\mathbb B_{O(\log D_0)\rho}$, and
likewise $D_0\mathcal A(t)$ differs from $\mathcal A(D_0t)$ by such a
term. Divide by $D_0$, which does not change costs.
\end{proof}

\subsection{A one-variable lift}

\begin{lemma}[One-variable lift]\label{N:lem:onevar}
Let $D\subseteq V$ with $|D|\le Q$, $\rho\ge0$, and let $F:H\to E$ satisfy
$\delta F(a,b)\in D+\mathbb B_\rho$ for all $a,b$. If $p$ exceeds a
$Q$-moderate threshold, then
\[
                    F=W+A z+t,
\]
where $A=(A_1,\ldots,A_n)$ is a list in $V$ of $Q$-low length whose
entries are short combinations of $D$; $z:H\to(p^{-a}\Z)^n$ has
coordinates that are character lifts, that is $\delta z$ is integral,
bounded by a $Q$-moderate constant; $t:H\to V$ takes at most $Q^{C_1}$
values, each a short combination of $D$, with $C_1$ absolute; and
$\cost(\delta W(a,b))$ is at most a $Q$-low multiple of $\rho$ for all
$a,b$.
\end{lemma}

\begin{proof}
\emph{Step 1: compression of balanced words.} For all $x,y$,
$F(x)-F(y)=F(x-y)-\delta F(x-y,y)$, so above each difference the values
are covered by $|D|$ balls of radius $\rho$ for the pseudometric
$\cost(u-v)$, which satisfies $\cost(2v)=\cost(v)$. Let $C_1'$ be the
absolute exponent of Input~\ref{N:inp:metric}(2), let $k_0=\lceil2C_1'\log_2
Q\rceil+4$, let $D_0$ be the product of the first $k_0$ primes, so that
$\log_2D_0\le k_0^2$, and put $J=1+\lceil\log_2D_0\rceil$. Apply
Input~\ref{N:inp:metric}(2) with $K=Q$, $A=H$, $s=9$ and this $J$: there is
$S\subseteq H$ of density $\alpha\ge Q^{-C_1'}$ such that every balanced
word of nine differences on $S$ with weights below $2^J$ lies within
$Q'\rho$ of the signed span of $Q'$ such words $w_1,\ldots,w_{Q'}$, where
$Q'$ is $Q$-low. Since $D_0$ has $2^{k_0}\ge10/\alpha^2$ divisors,
Lemma~\ref{N:lem:divisor} applies to $S$ once $p>D_0$.

\emph{Step 2: a corrected map.} Take a maximal family $\cT$ of points $t$
with disjoint translates $t+S$; then $|\cT|\le Q^{C_1'}$ and
$H=\bigcup_{t\in\cT}(t+S-S)$. For $t\in\cT$ fix
$t=(a_t-b_t)/d_t-(c_t-e_t)/d'_t$ as in Lemma~\ref{N:lem:divisor}, put
$T_t=(F(a_t)-F(b_t))/d_t-(F(c_t)-F(e_t))/d'_t$, and for each $h$ fix
$t(h)\in\cT$ and $u_h,v_h\in S$ with $h=t(h)+u_h-v_h$ and set
$\bar F(h)=T_{t(h)}+F(u_h)-F(v_h)$. Then $D_0\delta\bar F(a,b)$ is a
balanced word of nine differences on $S$ with weights at most $D_0$:
its horizontal sum is $D_0(a+b-(a+b))=0$.

\emph{Step 3: sourcing.} By Lemma~\ref{N:lem:binary} each $w_l$ is an
integer combination of $O(J)$ defects of $F$; replacing each by an
element of $D$ within $\rho$ gives $w'_l\in\operatorname{sh}(D)$ with
$\cost(w_l-w'_l)=O(J)\rho$. Let $P=(w'_l/D_0)_l$. Then
$\delta\bar F(a,b)=n_{ab}\cdot P+E_{ab}$ with $n_{ab}\in\{-1,0,1\}^{Q'}$
and $\cost(E_{ab})$ a $Q$-low multiple of $\rho$.

\emph{Step 4: a cocycle.} Since $\delta\bar F$ satisfies the cocycle
identity exactly, every row $n_{ab}+n_{a+b,c}-n_{a,b+c}-n_{bc}$ has
$\cost(\cdot\,P)$ a $Q$-low multiple of $\rho$. Let $\cL_0$ be their
rational span and choose a basis of actual rows; by scalar invariance
every $v\in\cL_0$ has $\cost(v\cdot P)$ at most the basis length times
the largest basis cost. Choose a nonsingular pivot minor of the basis
matrix, of absolute determinant $m_0$, which is $Q$-moderate by
Hadamard's inequality. Subtracting from $n_{ab}$ the vector of $\cL_0$
agreeing with it in the pivot positions and multiplying the remaining
coordinates by $m_0$ gives integer rows $\omega(a,b)$ of $Q$-moderate size
with $n_{ab}\cdot P=\omega(a,b)\cdot P''+\lambda_{ab}\cdot P$, where
$\lambda_{ab}\in\cL_0$ and $P''$ is the corresponding sublist of $P$
divided by $m_0$. Thus $\delta\bar F(a,b)=\omega(a,b)\cdot P''+E''_{ab}$
with $\cost(E''_{ab})$ a $Q$-low multiple of $\rho$, and $\omega$ is an
exact cocycle, since the map $n\mapsto\omega$ kills $\cL_0$.

\emph{Step 5: a primitive.} Averaging the cocycle identity over the last
argument, $\psi(a)=\E_c\omega(a,c)$ satisfies $\delta\psi=\omega$. So the
coordinates of $\psi$ are character lifts, bounded by $\max|\omega|$, with
values in $p^{-a}\Z$ because $p^a$ kills $H$. Then $W'=\bar F-\psi\cdot
P''$ has $\delta W'=E''$.

\emph{Step 6: the tag.} For $h=t+u-v$ as in Step~2, the relation
$h+v=t+u$ gives $F(h)-\bar F(h)=F(t)-T_t-\delta F(t,u)+\delta F(h,v)$.
Here $D_0(F(t)-F(0)-T_t)$ is a balanced word of three differences with
weights at most $D_0$, since its horizontal sum is $D_0t-D_0t=0$; by
Lemma~\ref{N:lem:binary} it is within a $Q$-low multiple of $\rho$ of a short
combination of $D$. Separately, $D_0F(0)=D_0\,\delta F(0,0)$ is within
$\rho$ of $D_0$ times an element of $D$, and dividing by $D_0$ does not
change costs. The two defects are within $\rho$ of elements of $D$. So
$F-\bar F=t+e$ with $t$ taking at most $|\cT|Q^2\le Q^{C_1'+2}$ values in
$\operatorname{sh}(D)$ and $\cost(e(h))$ a $Q$-low multiple of $\rho$.
Put $A=P''$, $z=\psi$ and $W=W'+e$.
\end{proof}

No dimension reduction of $z$ is needed: its length is $Q$-low.

\subsection{An approximate network}

\begin{lemma}[Approximate network]\label{N:lem:mnetwork}
In Input~\ref{N:inp:network}, suppose instead that each specified relation
satisfies $\cost(U_xu+U_yv+U_{x+y}w)\le\rho$ for a cost on $V$. Then the
conclusion holds with every term of every specified relation, off the
exceptional pairs, lying in the integral box on the list plus
$\mathbb B_{\Lambda\rho}$, where $\Lambda\le(2+d+\log_2(2BT))^{C}$.
\end{lemma}

\begin{proof}
We follow the proof of Lemma~\ref{A:lem:network} and indicate the changes.
Its Steps~1--4 and~6 concern the integer lattices generated by the
coefficient vectors at each vertex, the pruning, and the sampling of base
points and directions; they use only the coefficient vectors and the
finite set of individual term values, not the equality of the relations,
and they are unchanged. In Step~5, after the sampled lattice at a sampled
vertex $z$ is complete, select at most $A$ of the sampled relations at $z$
whose coefficients at $z$ generate the lattice, adding one relation at a
time while the generated lattice grows; by Step~1 this stops after at most
$A$ additions. Every coefficient vector at $z$ in the box is a signed sum
of at most $T_0$ of these generators by Step~2. Each selected relation
writes $U_zg$ as minus a term at a vertex with one direction fewer and a
term on a retained list, plus an error vector of cost at most $\rho$.
Expanding recursively as in Step~5 writes a covered term as an element of
the integral box on the retained lists, with the same coefficient bounds,
plus an integer combination of error vectors. All the vertices used for a
given target lie on the single decreasing chain of index sets $I\supsetneq
I\setminus\{\max I\}\supsetneq\cdots$, with at most $m$ vertices at each of
the at most $\ell+1$ depths and at most $A$ selected relations at each
vertex. So at most $(\ell+1)mA$ distinct error vectors occur. Collect
repeated error vectors before estimating: by subadditivity and scalar
invariance the combination has cost at most $(\ell+1)mA\rho$, whatever the
integer multiplicities. Step~6 transfers the representation to every
occurrence of each individual term value by exact equality of term
values. The quantities $\ell,m,A$ are polynomial in $2+d+\log(2BT)$.
\end{proof}

\subsection{Tables with partial defects}

\begin{proposition}[Bounded tables]\label{N:prop:tables}
Fix $m\ge1$. Let $H_1,\ldots,H_m$ be finite abelian groups, $V$ a
rational vector space with a cost, $P_0$ a list of length $d_0$ in $V$,
$W_0\ge1$, $D\subseteq V$ with $|D|\le K$, $K\ge2$, and $\rho\ge0$. Let
$F:H_1\times\cdots\times H_m\to V$ take at most $M$ values, and suppose
every partial additive defect of $F$ in any one variable, with the others
fixed, lies in $D+[P_0]^\Z_{W_0}+\mathbb B_\rho$. Put
$Q_0=2+\log_2(KMW_0)+d_0$. There are a list $P$ of length at most
$Q_0^{C_m}$, each entry of which is an entry of $P_0$ or a difference of
two values of $F$, a set
$\cT\subseteq V$ with $|\cT|\le K^{C'_m}$, whose elements are sums of at
most $C_m$ elements of $\pm(\im F\cup D)$, and $W\le2^{Q_0^{C_m}}$, such
that
\[
     F(z)\in\cT+[P]^\Z_W+\mathbb B_{Q_0^{C_m}\rho}\qquad\text{for every }z .
\]
The exponent $C'_m$ depends only on $m$.
\end{proposition}

\begin{proof}
\emph{The case $m=1$.} Each pair $(a,b)$ has a defect choice in $D$; fix
$d\in D$ shared by at least $|H_1|^2/K$ pairs. Use the translation-invariant
pseudometric whose distance from $0$ is the least $n$ such that the vector
is a sum of $n$ elements of $\{\pm2^jp:p\in P_0,\ 0\le j\le\log_2W_0\}\cup
\mathbb B_\rho$. Every element of $[P_0]^\Z_{W_0}$ has length at most
$d_0(1+\log_2W_0)$ by binary digits. With $G=F$, $J(c)=-F(-c)-d$ and
$s=0$, Input~\ref{N:inp:metric}(1) gives a set $S$ of density $K^{-O(1)}$,
a point $x_0\in S$ and at most $Q''=Q_0^{O(1)}$ differences
$F(x_l)-F(x_0)$ such that every $F(x)-F(x_0)$, $x\in S$, lies within
$Q_0^{O(1)}$ of their signed span in this pseudometric. Unwinding,
$F(x)\in F(x_0)+[P_1]^\Z_{W_1}+\mathbb B_{\rho_1}$ for $x\in S$, with
$P_1=P_0\cup(F(x_l)-F(x_0))_l$, $\log_2W_1\le Q_0^{O(1)}$ and
$\rho_1\le Q_0^{O(1)}\rho$. (Here $Q_0$ already counts bits, so these
bounds are polynomial in $Q_0$, not in $\log Q_0$.) Take a maximal family $\cT_0$ of disjoint translates $t+S$,
so $|\cT_0|=K^{O(1)}$. For $x=t+a-b$ with $a,b\in S$,
$F(x)=F(t)+F(a)-F(b)-\delta F(t,a)+\delta F(x,b)$, so
$F(x)\in\{F(t)-d_1+d_2\}+[P_1]^\Z_{2W_1+2W_0}+\mathbb B_{2\rho_1+2\rho}$
with $t\in\cT_0$ and $d_1,d_2\in D$: the difference $F(a)-F(b)$ lies in
$[P_1]^\Z_{2W_1}+\mathbb B_{2\rho_1}$, the two defects contribute
$[P_0]^\Z_{2W_0}$, and $P_0\subseteq P_1$. Differences of integral boxes
double the side, not the generators.

\emph{Induction on $m$.} Let $m\ge2$ and write $z=(h,y)$ with $h\in H_1$.
By induction each slice satisfies
$F(h,y)=U_hb_h(y)+t_h(y)+e_h(y)$ with a list $U_h$ containing $P_0$,
integer coefficient vectors $b_h(y)$, tags $t_h(y)$ from a set of size at
most $K^{C'_{m-1}}$ and $\cost(e_h(y))\le Q_0^{O_m(1)}\rho$, with bounds
uniform in $h$; every entry of $U_h$ is an entry of $P_0$ or a difference
of two values of $F$. For a pair $(h,k)$ group the $y$ by the triple of
tags at $h$, $k$, $h+k$ and by the defect choice in $D$ of
$\delta_1F(h,k;y)$, and choose a representative $y_\kappa$ in each class
$\kappa$. Subtracting the defect relations at $y$ and $y_\kappa$, the
tags and the $D$ choice cancel, and putting the difference of the two
$[P_0]$ terms on the $k$-occurrence,
\[
 U_hu+U_kv+U_{h+k}w\in\mathbb B_{\rho'},\qquad
 u=b_h(y)-b_h(y_\kappa),\ \ldots,
\]
with integer vectors of size at most $2^{Q_0^{O_m(1)}}$ and
$\rho'\le Q_0^{O_m(1)}\rho$. These are the specified relations at $(h,k)$,
one for each $y$. Every individual term is $U_hu$ with an integer vector
$u$ of size at most $B=2^{Q_0^{O_m(1)}}$ and a list $U_h$ of length $d\le
Q_0^{O_m(1)}$ whose entries take at most $M^2+d_0$ values, so the number
$T$ of distinct terms satisfies $\log_2T\le d\log_2((2B+1)(M^2+d_0))\le
Q_0^{O_m(1)}$. Lemma~\ref{N:lem:mnetwork} gives a common list $\tilde U$,
a concatenation of lists $U_h$, such that off
$|H_1|^2/20$ pairs every term lies in $[\tilde U]^\Z+\mathbb B_{\Lambda\rho'}$.
For at least $9/10$ of the $h$ some partner $k$ is non-exceptional, and
then $F(h,y)\in F(h,y_\kappa)+[\tilde U]^\Z+\mathbb B$ for all $y$, with
$K^{O(1)}$ tags $F(h,y_\kappa)$. Every $h$ is a sum of two such good
values, and the defect identity in the first variable covers all $h$
with a common list $B_1=\tilde U\cup P_0$ and tag sets $\cT^1_h$ of size
$K^{O(1)}$. The same argument with the second variable distinguished
gives a common list $B_2$ and tag sets $\cS^1_{z_2}$.

\emph{Frequent tags.} Let $J$ bound all $|\cT^1_h|,|\cS^1_{z_2}|$, and for
$n\ge1$ let $\cB_n=[B_1\cup B_2]^\Z_{nW_1}+\mathbb B_{n\rho_1}$, with
$W_1,\rho_1$ the current bounds, so that every $F(z)$ lies in
$\cT^1_{z_1}+\cB_1$ and in $\cS^1_{z_2}+\cB_1$. Call a tag
$t\in\bigcup_h\cT^1_h$ frequent if $t\in\cS^1_{z_2}+\cB_2$ for at least
$|H_2|/(4J)$ values $z_2$, and choose a maximal family $\cF$ of frequent
tags with pairwise differences outside $\cB_4$. A fixed $z_2$ witnesses at
most $J$ members of $\cF$, since two members within $\cB_2$ of one element
of $\cS^1_{z_2}$ differ by an element of $\cB_4$; counting incidences,
$|\cF|\le4J^2$, and every frequent tag lies in $\cF+\cB_4$. Fix $h$. The
infrequent tags of $\cT^1_h$ are witnessed together by fewer than
$|H_2|/4$ values $z_2$, so for more than $3/4$ of the $z_2$, every tag of
$\cT^1_h$ used at some $z=(h,z_2,\ldots)$ is frequent, and then
$F(z)\in\cF+\cB_5$. Writing an arbitrary $z_2$ as a sum of two such values
and using the defect identity in the second variable gives
$F(z)\in\cF+\cF-D+\cB_{10}+[P_0]^\Z_{W_0}+\mathbb B_\rho$ for every $z$.
Take $\cT=\cF+\cF-D$, of size at most $16J^4K$.

At each of the $m$ levels the list lengths, the logarithms of the sides
and the radius factors remain bounded by $Q_0^{O_m(1)}$, the network
only concatenates lists, so every entry stays an entry of $P_0$ or a
difference of two values of $F$, and the tag exponents grow by factors
depending only on $m$.
\end{proof}

\subsection{Global compression}

\begin{theorem}[Global compression]\label{N:thm:global}
Fix $r\ge1$. Let $D\subseteq V$ with $|D|\le Q$, $\rho\ge0$, and let
$f:H\to E$ satisfy $\partial^rf(C)\in D+\mathbb B_\rho$ for every $r$-cube
$C$. If $p$ exceeds a $Q$-moderate threshold, there are a list $P$ in $V$
of $Q$-low length and a map $T:H\to V$ with $Q$-moderately many values,
all entries of $P$ and values of $T$ being short combinations of $D$, such
that for every $r$-cube $C$,
\[
  \partial^r(f-T)(C)\in[P]^\Z_W+\mathbb B_{\Lambda\rho},
\]
with $\log_2W$ and $\Lambda$ $Q$-low.
\end{theorem}

\begin{proof}
In this proof $[P]^\Z$ denotes an integral box on the displayed list whose
side has $Q$-low logarithm, and $\mathbb B$ denotes $\mathbb B_{\Lambda'
\rho}$ for a $Q$-low factor $\Lambda'$, both changing from line to line;
throughout this proof, low cost means cost at most a $Q$-low multiple
of $\rho$. In particular when $\rho=0$ every such ball is $\mathbb B_0$.
Induct on $r$. For $r=1$,
choose $d(x)\in D$ within $\rho$ of
$f(0)-f(x)=\partial^1f(0;x)$ and put $T=-d$; then $(f-T)(x)$ is within
$\rho$ of $f(0)$ for all $x$, and $P$ is empty.

Let $r\ge2$, $m=r-1$, and $B(y_1,\ldots,y_m)=\Delta_{y_1}\cdots
\Delta_{y_m}f(0)$. It is symmetric, and its partial additive defect in any
slot is $\pm$ an $r$th difference of $f$ at $0$, so lies in
$D_\pm+\mathbb B_\rho$ with $D_\pm=D\cup(-D)$. Write $B(h,y)$ with
$h\in H^{m-1}$.

\emph{Rows.} For each $h$, Lemma~\ref{N:lem:onevar} applied to
$y\mapsto B(h,y)$ gives $B(h,y)=W_h(y)+A_hz_h(y)+t_h(y)$ with uniform
bounds, the tags $t_h$ taking at most $(2Q)^{C_1}$ values.

\emph{A dilation.} For an integer $M\ge2$ let
$\mathcal C(h,y)=MB(h,y)-B(h,My)$. By Lemma~\ref{N:lem:binary},
$\mathcal C(h,y)$ is an integer combination of at most $4\log_2(2M)+4$
defects of $B$ in $y$, so it lies within $O(\log M)\rho$ of a short
combination $\mathcal C'(h,y)$ of $D_\pm$, and $\mathcal C'$ takes at most
$Q$-moderately many values when $M$ is polynomial in $Q$. Every partial
defect of $\mathcal C$, in $y$ or in a slot of $h$, is $M$ times a defect
of $B$ minus a defect of $B$, so it lies in $D'+\mathbb B_{2\rho}$ with
$D'=MD_\pm-D_\pm$, a set of at most $4Q^2$ elements whatever $M$ is; the
same holds for $\mathcal C'$ with radius $O(\log M)\rho$.
Proposition~\ref{N:prop:tables}, applied to $\mathcal C'$ with $K=4Q^2$,
empty $P_0$ and radius $O(\log M)\rho$, has $Q_0$ $Q$-low when $M$ is
polynomial in $Q$, because $\mathcal C'$ takes $Q$-moderately many values;
it gives $\mathcal C(h,y)\in\cT'+[P]^\Z_{W}+\mathbb B$ for all $(h,y)$,
with a $Q$-low list $P$ of short combinations of $D$, $\log_2W$ $Q$-low
and $|\cT'|\le(4Q^2)^{C'_m}$, where $C'_m$ does not depend on $M$.

\emph{Bounded projections.} Fix $h$. Since $z_h$ reduced modulo one is a
character, $u_y=Mz_h(y)-z_h(My)$ is an integer vector, and
$MW_h(y)-W_h(My)$ has $Q$-low cost by Lemma~\ref{N:lem:binary}. So
$A_hu_y\in\mathcal C(h,y)-(Mt_h(y)-t_h(My))+\mathbb B$. Partition $H$ by the
class $\kappa(y)=(t_h(y),t_h(My),\text{tag of }\mathcal C(h,y))$; there are
at most $J=(2Q)^{2C_1}(4Q^2)^{C'_m}$ classes, and $J$ does not depend on
$M$. Choose $M=2J+2$. Within a class, $A_h(u_y-u_{y'})\in[P]^\Z_{2W}+
\mathbb B$.
Let $\Lambda_h$ be the span of these within-class differences, choose a
basis of actual differences and a nonsingular minor, and let $Q_h$ be the
rational projection with kernel $\Lambda_h$ that vanishes on the basis and
is the identity on the coordinate complement of the minor. Solving on the
basis gives $A_h(1-Q_h)=PG_h+E_h$ with $G_h$ rational of $Q$-moderate
height and every column of $E_h$ of $Q$-low cost. Let $d_h$ be the
denominator of $Q_h$ and $Y=d_hQ_hz_h(H)$. For $y$ in class $\kappa$,
$Q_hu_y=Q_hu_{y_\kappa}$, so $MY\subseteq Y+U'$ with $|U'|\le J$. Each
coordinate of $d_hQ_hz_h$ reduced modulo one is a character of $H$. If one
were nontrivial, its values would fill a subgroup of $\T$ of order at least
$p$; but iterating, every point of $Y$ lies in one of $J^n$ intervals of
length $2R_Y/M^n$ in that coordinate, where $R_Y$ bounds $Y$, and taking
$n$ minimal with $2^n>8(R_Y+1)$ the total length is below $1/4$, so these
intervals meet at most $J^n+N/4$ residues of a subgroup of order $N$, which
is less than $N$ once $p>4J^n$. Hence $Q_hz_h$ has denominator dividing
$d_h$. Let $q_h$ be a common denominator of $G_h$, take $p>q_h$, and let
$\beta_h$ be the character tuple obtained by applying the inverse of $q_h$
on $p^a$-torsion to $q_hG_hz_h$ modulo one. Then $G_hz_h-\{\beta_h\}$ has
denominator dividing $q_h$ and $Q$-moderate size, where $\{\cdot\}$ is the
lift to $[0,1)$.

\emph{Splitting $B$.} Put
\begin{align*}
 V_0(h,y)&=W_h(y)+P\{\beta_h(y)\}+E_hz_h(y),\\
 U(h,y)&=A_hQ_hz_h(y)+P\bigl(G_hz_h(y)-\{\beta_h(y)\}\bigr)+t_h(y).
\end{align*}
Then $B=V_0+U$, the values of $U$ lie in a $Q$-moderate set of short
combinations of $D$ independent of $h$, and every defect of $V_0$ in $y$
lies in $[P]^\Z_1+\mathbb B$: the defects of $W_h$ have low cost, those of
$\{\beta_h\}$ are integer vectors with entries in $\{0,1\}$, and
$E_h\delta z_h$ is an integer combination of the low-cost columns of
$E_h$. Note that $E_hz_h(y)$ itself has low cost, by scalar invariance.

\emph{Other slots.} Fix a slot of $h$, two arguments in it and all other
arguments, and let $\mathcal A(y)$ be the corresponding partial defect of
$V_0$. Its defects in $y$ lie in $[P]^\Z_3+\mathbb B$, and
$\mathcal A(y)=\delta B-\delta U$ lies within $\rho$ of a $Q$-moderate set,
since the defect of $B$ is near $D_\pm$ and $U$ takes $Q$-moderately many
values. So some value is taken up to cost $\rho$ on a set of density
$\alpha$, with $\alpha^{-1}$ $Q$-moderate and uniform over all choices.
Lemma~\ref{N:lem:atom} with one divisor product $D_0$ for this uniform
$\alpha$ puts $\mathcal A$ into $[P/D_0]^\Z+\mathbb B$ everywhere. Replacing
$P$ by $P/D_0$ once, all partial defects of $V_0$ in all slots lie in
$[P]^\Z+\mathbb B$.

\emph{The diagonal.} Expanding $V_0(x+\sum_{i\in U}h_i,\ldots)$ in each of
its $m$ slots by partial defects, the alternating sum over
$U\subseteq[r]$ of the main terms vanishes, because each main term uses at
most $m<r$ of the steps; so $\partial^r[V_0(x,\ldots,x)]\in[P]^\Z+\mathbb B$
for every cube. Let $f_1(x)=m!f(x)-B(x,\ldots,x)$. Its $m$th difference at
$x$ is $m!$ times the $m$th difference of $f$ at $x$, which is $B(h)$
plus one $r$th difference of $f$ at $0$, minus the $m$th difference of the
diagonal of $B$, which is $m!B(h)$ plus a bounded number of partial
defects of $B$. So the $m$th differences of $f_1$ lie within $O(\rho)$ of a
set $D_1$ of bounded signed sums of $D_\pm$, with $|D_1|\le Q^{O_r(1)}$. By
induction there are $P_1$ and $T_1$ with $\partial^m(f_1-T_1)$, hence
$\partial^r(f_1-T_1)$, in $[P_1]^\Z+\mathbb B$ everywhere. Since
$m!f-T_1-U(x,\ldots,x)=(f_1-T_1)+V_0(x,\ldots,x)$, the claim holds with
$T=(T_1+U(x,\ldots,x))/m!$ and the list $(P\cup P_1)/m!$.
\end{proof}

\subsection{Repair of approximate cochains}
Let $V$ carry a cost. A cochain $R$ of order $r$ with values in $V$ has
\emph{split error} at most $\tau$ at a split if
$\cost(R(P')-R(C')-R(C''))\le\tau$, and \emph{permutation error} at most
$\tau$ at a cube $(x;h)$ and a transposition $\pi$ of two steps if
$\cost(R(x;h)-R(x;\pi h))\le\tau$. A \emph{permutation test} draws $x,h$
uniformly.

\begin{lemma}[Repair]\label{N:lem:crepair}
Let $H$ be a finite abelian group, $r\ge1$, $\tau\ge0$, and let $R$ be a
cochain of order $r$ whose split tests in each direction and whose
permutation tests for each transposition have error more than $\tau$ with
probability at most $\eta\le\eta_0(r)$. There is a cochain $R^*$ on all
$r$-cubes such that
\begin{enumerate}
\item $R^*(x;\pi h)=R^*(x;h)$ for every cube and every permutation $\pi$;
\item $R^*$ has split error $O_r(\tau)$ at \emph{every} split;
\item $\cost(R^*(C)-R(C))=O_r(\tau)$ for all but $O_r(\eta)$ of the cubes;
\item every value of $R^*$ is $1/r!$ times a signed sum of a number of
values of $R$ bounded in terms of $r$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $c_r=(100r2^r)^{-1}$ and let $S$ be the set of bases $x$ at which, for
every direction and every transposition, the test anchored at $x$ (with
the other parameters uniform) has error more than $\tau$ with conditional
probability at most $c_r$. Then $|H\setminus S|=O_r(\eta)|H|$.

\emph{Modes on $S$-cubes.} For a cube $c=(x;h)$ with all vertices in $S$
put $Q_c(t)=\sum_\omega(-1)^{|\omega|}R(x+\omega\cdot h;t-\omega h)$. As in
the proof of Lemma~\ref{N:lem:intprimitive}, replacing $t_i$ by an
independent $t'_i$ uses at each vertex a split test anchored at a point of
$S$ with uniform steps, and the second-child terms do not depend on
$\omega_i$ and cancel in pairs. So $\cost(Q_c(t)-Q_c(t'))\le r2^r\tau$ for
independent uniform $t,t'$ with probability at least $0.99$. By averaging
choose $t_0$ such that $Q_c(t)$ lies within $r2^r\tau$ of
$r_*(c)=Q_c(t_0)$ with probability at least $0.99$ over $t$. The identity
$Q_{P'}(t)=Q_{C'}(t)+Q_{C''}(t-ae_i)$ holds for every $t$, so $r_*$ has
split error at most $3r2^r\tau$ at splits whose three cubes are
$S$-cubes. For a permutation $\pi$, $Q_{\pi c}(\pi t)$ and $Q_c(t)$ differ
by the permutation errors at the $2^r$ cubes $(x+\omega\cdot h;
t-\omega h)$, which are anchored at points of $S$ with uniform steps, so
$r_*(\pi c)$ is within $O_r(\tau)$ of $r_*(c)$. For a uniform cube $c$ and
uniform $t$, splitting each $t_i$ as $h_i+(t_i-h_i)$ uses $2^r-1$ uniform
split tests, so $R(c)$ is within $(2^r-1)\tau$ of $Q_c(t)$ except with
probability $(2^r-1)\eta$; hence $r_*$ is within $O_r(\tau)$ of $R$ off
$O_r(\eta)$ of the $S$-cubes.

\emph{All bases.} For $x\in S$ and $t$ with $(x;t)$ an $S$-cube put
$W_x(t)=r_*(x;t)$. For $x\notin S$ fix $v=v(x)$ such that $x+\omega\cdot v\in S$ for every
$\omega\ne0$, and for $t$ such that $x+\sum_i\epsilon_i\in S$ for every
choice $\epsilon_i\in\{0,t_i,v_i\}$ other than the choice $\epsilon=0$
(a nonempty choice whose point happens to equal $x$ is not exempt), put
\[
       W_x(t)=\sum_{\omega\ne0}(-1)^{|\omega|}\,r_*(x+\omega\cdot t;
       v-\omega t).
\]
Put $W_x(t)=0$ for the remaining $t$. We claim that for every $x$ and
independent uniform $t$ and $t'_i$,
\begin{equation}\label{N:eq:Wcomparison}
 \cost\Bigl(W_x(t_{i\gets t'_i})-W_x(t)-r_*\bigl(x+t_i;\,
 (t_{i\gets t'_i-t_i})\bigr)\Bigr)=O_r(\tau)
\end{equation}
except with probability $O_r(\eta)$, the increment $t'_i-t_i$ being in
position $i$. For $x\in S$ this is a split of $(x;t_{i\gets t'_i})$
whose three cubes are $S$-cubes except with probability $O_r(\eta)$. For
$x\notin S$, only the terms with $\omega_i=1$ change; for such $\omega$
the old and new cubes have bases differing by $t'_i-t_i$ in the direction
$i$, and splitting the old $i$th step $v_i-t_i$ as
$(t'_i-t_i)+(v_i-t'_i)$ shows that the change of the term is minus
$r_*$ of the cube with base $x+t_i+\sum_{j\ne i}\omega_jt_j$, step
$t'_i-t_i$ in position $i$ and steps $v_j-\omega_jt_j$ elsewhere. The
minus sign cancels the sign of the active bit, and the sum over the other
bits is the tricube expansion, with intermediates $v_j$, of
$r_*(x+t_i;t_{i\gets t'_i-t_i})$. Every point involved other than $x$ is
either a point $x+\omega\cdot v$ chosen in $S$ or has an independent
uniform summand, which proves the claim.

\emph{The repaired cochain.} For every cube $c=(x;h)$ put
$Q^*_c(t)=\sum_\omega(-1)^{|\omega|}W_{x+\omega\cdot h}(t-\omega h)$.
By~\eqref{N:eq:Wcomparison} at each vertex, replacing $t_i$ changes $Q^*_c$
by terms whose bases $x+\sum_{j\ne i}\omega_jh_j+t_i$ do not depend on
$\omega_i$, which cancel in pairs; so $Q^*_c$ concentrates within
$O_r(\tau)$ with probability $0.99$, and we let $R^\circ(c)$ be an attained
centre. The identity $Q^*_{P'}(t)=Q^*_{C'}(t)+Q^*_{C''}(t-ae_i)$ gives
split error $O_r(\tau)$ at every split. On an $S$-cube, for most $t$ all
the bases $x+\omega\cdot h$ lie in $S$ and $W$ coincides with $r_*$, so
$R^\circ$ is within $O_r(\tau)$ of $r_*$, hence of $R$, off $O_r(\eta)$
cubes. Finally put $R^*(x;h)=\frac1{r!}\sum_\pi R^\circ(x;\pi h)$. This is
exactly symmetric, still has split error $O_r(\tau)$ at every split, and
agrees with $R$ up to $O_r(\tau)$ off $O_r(\eta)$ cubes by the permutation
tests. Every value used is a bounded signed sum of values of $R$, divided
by $r!$.
\end{proof}

At a bad base $x$ the values $W_x(t)$ need not be close to $R(x;t)$
for any choice of constants. The construction uses $W_x$ only through the
differences in~\eqref{N:eq:Wcomparison}.

\subsection{Sparse filling}

\begin{lemma}[Local primitive]\label{N:lem:localprim}
Let $r\ge1$, let $\Lambda=\Z^b$, and let $R$ be a cochain of order $r$ on
$\Lambda$ with values in $V$, exactly symmetric, with split error at most
$\tau$ at every split. For every $N\ge1$ there is $f:\Lambda\to V$ with
$\cost(\partial^rf(C)-R(C))\le(2+b+N)^{C_r}\tau$ for every $r$-cube $C$ of
$\Lambda$ whose base and steps have coordinates of absolute value at most
$2^N$.
\end{lemma}

\begin{proof}
Write $\simeq$ for equality up to cost $(2+b+N')^{C}\tau$, where $N'$ is
the current bit size, $N\le N'\le N+O_r(1+\log(2b))$, and $C$ may increase
a bounded number of times. Splitting a zero step shows $\cost(R(x;h))\le
\tau$ when some $h_i=0$.

\emph{Tables.} Put $\Phi_r(a_1,\ldots,a_r)=(-1)^rR(0;a_1,\ldots,a_r)$,
set to $0$ when an argument is zero, which changes it by at most $\tau$.
Splitting in two different slots gives, for slots $i\ne l$ and the other
arguments fixed, the \emph{interchange law}
\[
 \Phi_r(a+b\,|_i,c\,|_l)-\Phi_r(a\,|_i,c\,|_l)-\Phi_r(b\,|_i,c\,|_l)\simeq
 \Phi_r(b\,|_i,a+c\,|_l)-\Phi_r(b\,|_i,a\,|_l)-\Phi_r(b\,|_i,c\,|_l),
\]
because both sides are, up to the sign $(-1)^r$, $R(a;\ldots)-R(0;\ldots)$
with $b$ in slot $i$ and $c$ in slot $l$. With the other slots frozen,
$\rho(x,y)=\Phi_r(x\,|_i,y\,|_l)$ is symmetric, and the interchange law
says that $\rho(a,b)+\rho(a+b,c)$ is invariant, up to $\simeq$, under
exchanging $b$ and $c$; it is exactly invariant under exchanging $a$ and
$b$, so it is approximately symmetric in $a,b,c$, which gives the cocycle
identity $\rho(a,b)+\rho(a+b,c)\simeq\rho(b,c)+\rho(a,b+c)$. Applying the
interchange law twice also gives the \emph{disjoint interchange}
\[
 \Delta_{c,d}\Phi(a,b,\cdot)\simeq\Delta_{c,a}\Phi(\cdot,b,d)\simeq
 \Delta_{a,b}\Phi(c,\cdot,d)\simeq\Delta_{a,b}\Phi(\cdot,c,d),
\]
in three slots, where $\Delta_{u,v}$ in the blank slot means the value at
$u+v$ minus the values at $u$ and at $v$.

\emph{Formal trees.} Let $\mathcal Z$ be the free abelian group on
symbols $[x]$, $x\in\Z^b$, modulo the relation $[0]=0$, and put
$D(u,v)=[u+v]-[u]-[v]$. For every $x$ whose coordinates have absolute value
at most $2^{N'}$ fix a signed binary tree, which builds $|x_c|$ copies of
$\operatorname{sgn}(x_c)e_c$ by binary doubling and then adds the $b$
coordinate blocks in order. Expanding $[\cdot]$ at every join of the
tree, and using $[-e_c]=-[e_c]-D(e_c,-e_c)$ at every negative leaf, gives
an identity
\begin{equation}\label{N:eq:treeid}
 [x]=\sum_cx_c[e_c]+\sum_{u,v}m_x(u,v)\,D(u,v)
\end{equation}
in $\mathcal Z$, with integers $m_x(u,v)$ that vanish except at
$O(b(1+N'))$ pairs $(u,v)$. If $\phi$ is a function on $\Z^b$ with
$\phi(0)=0$, the homomorphism $[z]\mapsto\phi(z)$ turns~\eqref{N:eq:treeid}
into the exact identity
\begin{equation}\label{N:eq:treeexp}
 \phi(x)=\sum_cx_c\phi(e_c)+\sum_{u,v}m_x(u,v)\,\Delta_{u,v}\phi .
\end{equation}

\emph{Descending one slot.} Suppose $\Phi_{j+1}$, $1\le j<r$, is symmetric,
vanishes when an argument is zero and satisfies the interchange law. We
construct $\Phi_j$, symmetric and vanishing when an argument is zero,
satisfying in every slot the \emph{addition law}
\[
 \Phi_j(\ldots,a+b,\ldots)-\Phi_j(\ldots,a,\ldots)-\Phi_j(\ldots,b,\ldots)
 \simeq\Phi_{j+1}(\ldots,a,b,\ldots).
\]
Since $\Phi_{j+1}$ is symmetric we write $\Phi(u,v,\ldots)$ for its value
with the displayed arguments in the displayed slots of $\Phi_j$ and one
further slot, the other slots being fixed.

We extend in the slots one at a time, in a fixed order, starting from the
value $0$ at every tuple of positive unit vectors. When slot $i$ is
extended, $\Phi_j$ is already defined at the tuples whose earlier slots
are arbitrary and whose remaining slots, slot $i$ included, are positive
unit vectors. With the other slots fixed in this way, let $u_c$ be the
value with $e_c$ in slot $i$, and define the value with $x$ in slot $i$ as
\begin{equation}\label{N:eq:slotext}
 \sum_cx_cu_c+\sum_{u,v}m_x(u,v)\,\Phi_{j+1}(\ldots,u,v,\ldots),
\end{equation}
with $u,v$ in slot $i$ and its further slot. At $x=e_c$ this is the
inherited value $u_c$, at $x=0$ it is $0$, and at $x=-e_c$ it is
$-u_c-\Phi_{j+1}(\ldots,e_c,-e_c,\ldots)$. Values defined by earlier
extensions are kept, not reset. If an earlier slot is $0$, all $u_c$ and
all values of $\Phi_{j+1}$ involved vanish, so $\Phi_j$ vanishes when an
argument is zero.

\emph{The last slot.} For the slot extended last, with the other slots
fixed, put $\rho(a,b)=\Phi_{j+1}(\ldots,a,b,\ldots)$ and consider the
operation $(a,\alpha)\ast(b,\beta)=(a+b,\alpha+\beta+\rho(a,b))$ on
$\Z^b\times V$. It is commutative, as $\rho$ is symmetric, and associative
up to $\simeq$ by the cocycle identity. By~\eqref{N:eq:slotext} the value at
$x$ is the vertical part of the product, along the tree of $x$, of the
elements $X_c=(e_c,u_c)$ and $X_c^-=(-e_c,-u_c-\rho(e_c,-e_c))$, and
$X_c\ast X_c^-=(0,0)$ exactly. The binary powers $P_n(X)$, with
$P_{2l+\beta}=P_l\ast P_l\ast X^\beta$, satisfy $P_n(X\ast Y)\simeq
P_n(X)\ast P_n(Y)$ and $P_{n+m}(X)\simeq P_n(X)\ast P_m(X)$ at cost
$O(\log^2(2+n+m))$ times the operation error: in the recursion the same
vertical error occurs twice and is doubled as one vector, which by scalar
invariance costs no more. In particular $P_n(X_c)\ast P_n(X_c^-)\simeq
P_n((0,0))=(0,0)$, which handles coordinates of opposite signs.
Regrouping the $O(b)$ coordinate blocks costs $O(b^2)$ operation errors.
Hence the product along the tree of $a+b$ is $\simeq$ the product of the
products along the trees of $a$ and of $b$, whose vertical part is
$\Phi_j(\ldots,a,\ldots)+\Phi_j(\ldots,b,\ldots)+\rho(a,b)$. This is the
addition law in the last slot.

\emph{Order of extension.} Compare two orders of extension that differ by
exchanging two slots $i$ and $i'$ adjacent in the order, $i$ first in the
first order. Both orders produce the same values $\beta_{cd}$ with $e_c$ in
slot $i$, $e_d$ in slot $i'$, the earlier slots arbitrary and the later
slots positive unit vectors. With $x$ in slot $i$ and $y$ in slot $i'$,
two applications of~\eqref{N:eq:slotext} give in the first order
\[
 \sum_{c,d}x_cy_d\beta_{cd}+\sum_dy_d\sum_{u,v}m_x(u,v)\Phi(u,v,e_d)
 +\sum_{w,t}m_y(w,t)\Phi(x,w,t),
\]
where in $\Phi(u,v,w)$ the pair $u,v$ is in slot $i$ and its further slot
and $w$ is in slot $i'$, and in $\Phi(x,w,t)$ the pair $w,t$ is in slot
$i'$ and its further slot. The second order gives
\[
 \sum_{c,d}x_cy_d\beta_{cd}+\sum_cx_c\sum_{w,t}m_y(w,t)\Phi(e_c,w,t)
 +\sum_{u,v}m_x(u,v)\Phi(u,v,y).
\]
Applying~\eqref{N:eq:treeexp} to $\Phi(u,v,\cdot)$ at $y$ and to
$\Phi(\cdot,w,t)$ at $x$, the first minus the second is exactly
\[
 \sum_{u,v}\sum_{w,t}m_x(u,v)\,m_y(w,t)\bigl(\Delta_{u,v}\Phi(\cdot,w,t)
 -\Delta_{w,t}\Phi(u,v,\cdot)\bigr),
\]
a sum of disjoint interchange errors with integer multiplicities over
$O(b^2(1+N')^2)$ distinct pairs of joins. Collecting repeated errors
before estimating and using scalar invariance, the two orders agree up to
$\simeq$ once slots $i$ and $i'$ are extended. Each later extension uses
these values only through the unit part $\sum_cx_cu_c$
of~\eqref{N:eq:slotext}, which multiplies the bound by at most $b$ by scalar
invariance, and its tree part is the same in both orders. Since $j<r$, a
bounded number of adjacent exchanges moves any slot to the end, so
$\Phi_j$ agrees up to $\simeq$ with the function obtained by extending that
slot last. Hence the addition law holds in every slot.

\emph{Symmetry.} Since $\Phi_{j+1}$ is symmetric and the initial values
are zero at every tuple of positive unit vectors, permuting the arguments
of the function produced by one order of extension gives the function
produced by the correspondingly permuted order. By the comparison of
orders, $\Phi_j$ is symmetric up to $\simeq$; replace it by its average
over the permutations of its slots. The average is exactly symmetric,
vanishes when an argument is zero, and still satisfies the addition law
in every slot, because $\Phi_{j+1}$ is symmetric. The addition laws imply
the interchange law for $\Phi_j$, since both sides become values of the
symmetric $\Phi_{j+1}$ at the same arguments.

\emph{The primitive.} Descend to $\Phi_1$ and put $f=\Phi_1$, so $f(0)=0$.
Let $G_j(a_1,\ldots,a_j)=\Delta_{a_1}\cdots\Delta_{a_j}f(0)$. Then
$G_j(\ldots,a+b,\ldots)-G_j(\ldots,a,\ldots)-G_j(\ldots,b,\ldots)=
G_{j+1}(\ldots,a,b,\ldots)$ exactly, by
$\Delta_{a+b}=\Delta_a+\Delta_b+\Delta_a\Delta_b$, and $G_1=\Phi_1$, so by
induction on $j$ and the addition laws $G_j\simeq\Phi_j$ for all $j\le r$.
At a general base, $\Delta_{a_1}\cdots\Delta_{a_r}f(x)=G_r(x+a_1,a_2,
\ldots)-G_r(x,a_2,\ldots)$, which is $\simeq(-1)^r(R(0;x+a_1,\ldots)-
R(0;x,\ldots))\simeq(-1)^rR(x;a_1,\ldots)$ by a split of the first step.
Since $\partial^rf=(-1)^r\Delta_{a_1}\cdots\Delta_{a_r}f$, this is the
claim. The fixed number of levels gives the stated polynomial bound.
\end{proof}

For a cube $C$ of $H$ write $\partial^re(C)=\sum_U(-1)^{|U|}e_{L_U(C)}$
in the rational vector space $\Q^H$ with basis $(e_x)_{x\in H}$.

\begin{lemma}[Sparse filling]\label{N:lem:filling}
Let $H=(\Z/p^a\Z)^\ell$ and let $R$ be a cochain of order $r$ on $H$ with
values in $V$, exactly symmetric, with split error at most $\tau$ at every
split. Let $C_1,\ldots,C_t$ be $r$-cubes and $\lambda_1,\ldots,\lambda_t$
rationals with $\sum_j\lambda_j\partial^re(C_j)=0$. If $p>4^{2^rt}$, then
$\cost(\sum_j\lambda_jR(C_j))\le(2+t)^{C_r}\tau$.
\end{lemma}

\begin{proof}
Let $v_1,\ldots,v_n$, $n\le2^rt$, be the distinct vertices of the cubes,
and let $\mathsf A$ be the integer matrix of all square relations
$X_{\omega}+X_{\omega+e_i+e_l}-X_{\omega+e_i}-X_{\omega+e_l}=0$ of all the
cubes, in the variables $X_1,\ldots,X_n$, with equal vertices identified.
Its rows have at most four nonzero entries of absolute value at most two.
Choose a nonsingular minor $\mathsf B$ of maximal size, on pivot rows and
columns, and let $\Delta=\det\mathsf B$, the signed determinant, so that
$0<|\Delta|\le4^n$ by Hadamard's inequality. Let $\mathsf N$ be the integer matrix whose columns, indexed by the
non-pivot columns $f$, have entries $\Delta$ at $f$, zero at the other
non-pivot columns, and $-\operatorname{adj}(\mathsf B)$ times column $f$
of $\mathsf A$, restricted to the pivot rows, on the pivot columns. Then
$\mathsf A\mathsf N=0$ over $\Z$: on the pivot rows the column of
$\mathsf N$ indexed by $f$ gives $-\mathsf B\operatorname{adj}(\mathsf B)
\mathsf A_{\cdot f}+\Delta\mathsf A_{\cdot f}=0$ because
$\mathsf B\operatorname{adj}(\mathsf B)=(\det\mathsf B)\,\mathrm{I}$, and
every other row is a rational combination of the pivot rows. Let $\tilde v_i\in\Z^{b}$, $b\le n$, be the
$i$th row of $\mathsf N$; its entries have $O_r(t\log(2t))$ bits. Define
$\phi:\Z^b\to H$ by sending the basis vector of a non-pivot column $f$ to
$\Delta^{-1}v_f$, using that $\Delta$ is invertible modulo $p^a$ since
$0<|\Delta|<p$. Since the
actual vertices satisfy the square relations in $H$, multiplying the pivot
equations by $\operatorname{adj}(\mathsf B)$ shows $\phi(\tilde v_i)=v_i$
for all $i$. The lifted vertices of each $C_j$ satisfy all square
relations over $\Z$, so they form an affine cube $\tilde C_j$ of $\Z^b$
with $\phi(\tilde C_j)=C_j$, and distinct vertices have distinct lifts.

The pullback $\tilde R(c)=R(\phi(c))$ is a symmetric cochain on $\Z^b$
with split error at most $\tau$ at every split, since $\phi$ maps splits
to splits. Lemma~\ref{N:lem:localprim} with $N=O_r(t\log(2t))$ gives $f$ with
$\cost(\partial^rf(\tilde C_j)-R(C_j))\le(2+t)^{C}\tau$ for all $j$. Now
$\sum_j\lambda_j\partial^rf(\tilde C_j)=0$, because the coefficient of
$f(\tilde v_i)$ in it is the coefficient of $e_{v_i}$ in
$\sum_j\lambda_j\partial^re(C_j)$. Hence $\sum_j\lambda_jR(C_j)$ is a sum
of $t$ terms $\lambda_j(R(C_j)-\partial^rf(\tilde C_j))$, each of cost at
most $(2+t)^C\tau$ by scalar invariance.
\end{proof}

The proof is local to the $t$ given cubes; it does not assert a global
primitive of $R$ with bounded cost.

\subsection{Approximate integration}

\begin{proposition}[Approximate integration]\label{N:prop:approxint}
Let $r\ge1$, $\tau\ge1$, $Q\ge2$, let $V$ carry a cost, and let $R$ be a
cochain of order $r$ on $H=(\Z/p^a\Z)^\ell$ with values in $V$, taking at
most $Q$ values, whose split tests in each direction and permutation tests
have error more than $\tau$ with probability at most $\eta\le\eta_0(r)$.
If $p$ exceeds a $Q$-moderate threshold, there are a list $P$ in $V$ of
$Q$-low length, a map $T:H\to V$ with $Q$-moderately many values, all
entries of $P$ and values of $T$ being short combinations of values of
$R$, and for each cube an integer vector $n_C$ of $Q$-moderate size, such
that
\[
     \cost\bigl(R(C)-\partial^rT(C)-n_C\cdot P\bigr)\le\Lambda\tau,
     \qquad\Lambda\ Q\text{-low},
\]
for all cubes $C$ outside a set of proportion $O_r(\eta)$. One may choose
$n_C$ as a function of $R(C)$ and the values of $T$ at the vertices of
$C$.
\end{proposition}

\begin{proof}
Let $R^*$ be given by Lemma~\ref{N:lem:crepair}, with split error
$\tau'=O_r(\tau)$ everywhere and at most $Q^{O_r(1)}$ values. Let
$E=\Q^H\oplus V$, and give $w\in E$ the cost
\[
 \cost_E(w)=\inf\Bigl\{n+\cost(v)/\tau':\ w=(0,v)+\sum_{j=1}^n
 t_j\bigl(\partial^re(C_j),-R^*(C_j)\bigr),\ t_j\in\Q\Bigr\},
\]
which is a cost on $E$ (an infimum over representations, closed under
sums and rational rescaling). Let $f(x)=(e_x,0)$. For every cube,
$\partial^rf(C)-(0,R^*(C))$ is a rational multiple of a defining move, so
$\partial^rf(C)\in D+\mathbb B_1$ for the set $D=\{(0,R^*(C))\}$ of size at
most $Q^{O_r(1)}$ in $V'=\{0\}\oplus V$. Theorem~\ref{N:thm:global} gives
$P'=(0,P)$ and $T'=(0,T)$ with $\partial^r(f-T')(C)\in[P']^\Z+
\mathbb B_{\Lambda_1}$ for every cube. Subtracting the defining move of
$C$, the purely vertical vector $(0,R^*(C)-\partial^rT(C)-n_C\cdot P)$ has
$\cost_E\le\Lambda_1+1$ for a suitable integer vector $n_C$.

If a vertical vector $(0,v)$ has $\cost_E\le L$, take a representation
with $n\le L+1$ moves and $\cost(v')\le(L+1)\tau'$. Its horizontal part
vanishes, $\sum_jt_j\partial^re(C_j)=0$, so Lemma~\ref{N:lem:filling}
bounds $\cost(\sum_jt_jR^*(C_j))$ by $(L+3)^{C_r}\tau'$, provided
$p>4^{2^r(L+1)}$; hence $\cost(v)\le(L+1+(L+3)^{C_r})\tau'$. Applied with
$L=\Lambda_1+1$, this bounds $\cost(R^*(C)-\partial^rT(C)-n_C\cdot P)$ by a
$Q$-low multiple of $\tau$ for every cube, and Lemma~\ref{N:lem:crepair}(3)
transfers this to $R$ off $O_r(\eta)$ of the cubes. The provenance follows
from Theorem~\ref{N:thm:global} and Lemma~\ref{N:lem:crepair}(4). Whether
a given integer vector $n$ satisfies the displayed estimate for $R(C)$
depends only on $R(C)$ and the values of $T$ at the vertices of $C$, so
$n_C$ may be fixed as a function of these data on the cubes where some
$n$ works.
\end{proof}

\section{Proof of the sparse theorem}\label{N:sec:sparse}

\emph{What this section proves.} Theorem~\ref{N:thm:sparse}, by induction on
the order $k$ with the rank $\ell$ and the exponent $a$ fixed.
\emph{How the pieces fit.} In many directions the derivative of the
labelling has many exact $(k-1)$-cubes. The theorem at order $k-1$
models these derivatives. Translating whole cubes assembles the models into an
expansion of $\partial^kg$ at the vertices of a cube, for a total
function $g$ agreeing with the labelling on a large set
(Section~\ref{N:subsec:initial}). The \emph{forward pass} then removes the
top degree $k-2,k-3,\ldots,1$ of this expansion one at a time: the
coefficient functions are integrated as an approximate cochain
(Proposition~\ref{N:prop:approxint}), which leaves one common list, and the
common list is integrated exactly (Proposition~\ref{N:prop:cte}). What
remains has $k$th differences in a finite set of numbers, and is handled
by Lemma~\ref{N:lem:repair}, Theorem~\ref{N:thm:global} with the discrete cost
and Theorem~\ref{N:thm:Rek}. The result is a description
$q=N+\sum_jT_j(x)(x)+m(x)$ in which the functions $T_j(x)$ and the numbers
$m(x)$ may still vary with $x$ among moderately many values. The
\emph{reverse pass} returns to the exact cubes of the original labelling
and absorbs these variable terms, from the top down, into $N$, using the
Theorem~\ref{R:thm:metric} at the positive-radius orders $2,\ldots,k-1$
and its exact form at order $k$. Every density loss is a power of $K$
with an exponent depending only on $(k,\ell,a)$; the moderate sizes of
the alphabets never enter a density exponent.

\subsection{The induction and the base case}
Fix $(\ell,a)$ and argue by induction on $k$. For $k=1$ the hypothesis
gives at least $|H|^2/K$ pairs $(x,x+h)$ in $A^2$ with $q(x)=q(x+h)$, that
is $\sum_v|q^{-1}(v)|^2\ge|H|^2/K$, and since $\sum_v|q^{-1}(v)|\le|H|$
some value is taken on at least $|H|/K$ points. A constant is a
nil-polynomial of degree zero. Let $k\ge2$ and assume
Theorem~\ref{N:thm:sparse} for $(k-1,\ell,a)$.

\parhead{Parameters}
Let $\alpha=1/K$, $\mu=\alpha^2/8$, $\rho_0=\alpha^2/4$,
$\lambda=\rho_0^{2^k}$, $\theta=\lambda/2^{k+1}$ and $\tau_0=\rho_0\theta$.
Let $\eta=\varepsilon_k\lambda$ with a constant $\varepsilon_k>0$ fixed
at the end of Section~\ref{N:subsec:forwardend}, and $L=\log_2(2K/\eta)=O_k(\log(2K))$; low
and moderate refer to this $L$. All these choices are made before any
alphabet size is known.

\subsection{Initial data}\label{N:subsec:initial}

\begin{proposition}[Initial data]\label{N:prop:initial}
There are a set $V_0\subseteq A$ such that at least $\lambda|H|^{k+1}$
exact $k$-cubes of $q$ have all their vertices in $V_0$, a function
$g:H\to\R$ with $g=q$ on $V_0$, a family $\fA$ of at most $(K/\eta)^{O(1)}$
nil-polynomials of degree at most $k-2$ on $H$, of low dimension and
moderate complexity, and a set of $k$-cubes of proportion at least
$1-\eta$ on which
\begin{equation}\label{N:eq:initialvertex}
  \partial^kg(C)=\sum_{U\subseteq[k]}A_C(U)\bigl(L_U(C)\bigr),\qquad
  A_C(U)\in\fA .
\end{equation}
\end{proposition}

\begin{proof}
Extend $q$ by zero to $f:H\to\R$, and write $d_hf(x)=f(x+h)-f(x)$. For
every cube, $\partial^kf(x;h)=-\partial^{k-1}(d_{h_1}f)(x;h_2,\ldots,h_k)$.

\emph{Step 1: models of the derivatives.} For $h\in H$ mark $x$ if at
least $\mu|H|^{k-1}$ of the $(k-1)$-cubes of $d_hf$ based at $x$ are
exact. While the set $R$ of marked points not yet covered has at least
$\mu|H|$ elements, at least $\mu^2|H|^k$ exact $(k-1)$-cubes of $d_hf$ have
their base in $R$, so by Lemma~\ref{N:lem:reflection} at least
$\mu^{2^k}|H|^k$ exact $(k-1)$-cubes of $d_hf$ have all vertices in $R$.
Theorem~\ref{N:thm:sparse} at order $k-1$, applied to $d_hf$ restricted to
$R$ with parameter $K'=\lceil\mu^{-2^k}\rceil$, gives a set of density at
least $K'^{-C}$ in $R$ on which $d_hf$ equals a nil-polynomial of degree at
most $k-2$, of low dimension and moderate complexity. Mark these points
covered and repeat. After at most $K'^{C}$ rounds fewer than $\mu|H|$
marked points remain uncovered. Let $\cM_h$ be the list of models
obtained for $h$; it has $K^{O(1)}$ members. The prime threshold is that
of the theorem at order $k-1$ and parameter $K'$, uniformly in $h$.

\emph{Step 2: a directed graph.} Draw an edge $x\to y$ if $x$ is covered
for $h=y-x$, so that $f(y)-f(x)=F(x)$ for the covering model
$F\in\cM_{y-x}$. Let $p(x)$ be the proportion of exact $k$-cubes of $q$
internal to $A$ with base $x$, and $\ell(x)$ the out-degree of $x$
divided by $|H|$. Every such cube gives an exact $(k-1)$-cube of
$d_{h_1}f$ at $x$, so the proportion of marked directions at $x$ is at
least $p(x)-\mu$; the marked but uncovered pairs have total proportion at
most $\mu$. Since $\E p\ge\alpha$ and $p\le1$,
$\E_xp(x)\ell(x)\ge\E p^2-2\mu\ge3\alpha^2/4=3\rho_0$.

\emph{Step 3: a well-connected set.} Call two points bad if they have
fewer than $\tau_0|H|$ common out-neighbours. For a uniform $z$, the
expected number of ordered bad pairs in the in-neighbourhood of $z$ is at
most $\tau_0|H|^2$. Remove from it the points with more than $\theta|H|$
bad partners in it; the expected number removed is at most
$\tau_0|H|/\theta=\rho_0|H|$. Since $\E_z\E_x\ind[x\to z]p(x)=
\E_xp(x)\ell(x)\ge3\rho_0$ and $p\le1$, some $z$ leaves a set whose
intersection $V_0$ with $A$ satisfies $\E_x\ind_{V_0}(x)p(x)\ge\rho_0$.
Every point of $V_0$ has at most $\theta|H|$ bad partners in $V_0$, and
$|V_0|\ge\rho_0|H|$. By Lemma~\ref{N:lem:reflection}, at least
$\rho_0^{2^k}|H|^{k+1}=\lambda|H|^{k+1}$ exact cubes of $q$ have all
vertices in $V_0$.

\emph{Step 4: shifts and translated cubes.} Let $\eta_1=\eta/(2^{k+1}+1)$.
Every $x$ accepts the shifts $b$ with $x+b\in V_0$, a proportion at least
$\rho_0$; by Lemma~\ref{N:lem:covering} choose a list $\cB$ of shifts,
beginning with $0$, of size $O(\rho_0^{-1}\log(1/\eta_1))$, missing at
most $\eta_1|H|$ points, and put $g(x)=f(x+b(x))$ with $b(x)$ the first
working shift, and $g(x)=f(x)$ if none works. Then $g=f=q$ on $V_0$.
For a cube $C$ all of whose vertices $z_\omega=C(\omega)$ have a working
shift $b_\omega$, and a uniform cube $c$, the vertexwise sum $C+c$ is a
uniform cube, so it is an exact cube of $q$ with all vertices in $V_0$
with probability at least $\lambda$. For each $\omega$, the uniform point
$z_\omega+c(\omega)$ lies in $V_0$ and is a bad partner of
$z_\omega+b_\omega\in V_0$ with probability at most $\theta$, since every
point of $V_0$ has at most $\theta|H|$ bad partners in $V_0$; bad partners
outside $V_0$ are not controlled, and need not be, because on the event
that $C+c$ is exact with all vertices in $V_0$ every $z_\omega+c(\omega)$
lies in $V_0$. So a uniform translation makes $C+c$ exact with all
vertices in $V_0$ and no $z_\omega+c(\omega)$ a bad partner of
$z_\omega+b_\omega$ with probability at least $\lambda-2^k\theta=
\lambda/2$; call such a translation working. Choose a list of
$O(\lambda^{-1}\log(1/\eta_1))$ translations covering all but $\eta_1$ of
these cubes, and fix a working translation $c=c(C)$ on each covered cube.
For each position $\omega$, the pair $z_\omega+b_\omega$,
$z_\omega+c(\omega)$ has at least $\tau_0|H|$ common out-neighbours
$z_\omega+u$; choose a list of $O(\tau_0^{-1}\log(1/\eta_1))$ offsets $u$
missing at most $\eta_1$ of the cubes at that position. The cubes not
handled have proportion at most $(2^{k+1}+1)\eta_1=\eta$.

\emph{Step 5: the expansion.} For a handled cube $C$, exactness of $C+c$
gives $\partial^kg(C)=\sum_\omega(-1)^{|\omega|}(g(z_\omega)-
f(z_\omega+c(\omega)))$. With $w=z_\omega+u$, the two edges into $w$ give
$g(z_\omega)-f(z_\omega+c(\omega))=F_2(z_\omega+c(\omega))-
F_1(z_\omega+b_\omega)$ with $F_1\in\cM_{u-b_\omega}$ and
$F_2\in\cM_{u-c(\omega)}$. So~\eqref{N:eq:initialvertex} holds with
$A_C(\omega)(y)=(-1)^{|\omega|}(F_2(y+c(\omega))-F_1(y+b_\omega))$, a
nil-polynomial of degree at most $k-2$ by Lemma~\ref{N:lem:nilops}, whose
designated lifts are those of $F_1,F_2$ at the translated points. The
shifts, translations, positions, offsets and models range over sets of
size $(K/\eta)^{O(1)}$.
\end{proof}

The set $V_0$ and the number $\lambda$ are fixed before $\eta$ and before
any list; the shift $0$ comes first, so that $g$ agrees with $q$ on all
of $V_0$.

\subsection{Vertex tests}
The following lemma is the basic device of both passes: an identity
between nil-polynomials at the vertices of cubes, known on a set of
reciprocal-moderate density, yields identities for sums of the
nil-polynomials at a single point.

\begin{lemma}[Vertex test]\label{N:lem:vertextest}
Let $1\le h$, let $\cL$ be a closed list of degree at most $h-1$, and let
$\Phi_1,\ldots,\Phi_n$, $n\le2^{k+2}$, be nil-polynomials of degree at
most $h$, all of low length or dimension and moderate complexity. Let
$\ell_\nu(z)=\sum_{q\in Q_\nu}z_q$, $Q_\nu\subseteq\{1,\ldots,m\}$,
$m\le k+2$, and signs $\epsilon_\nu$ be given, and let
$\Psi(z)=\sum_\nu\epsilon_\nu\Phi_\nu(\ell_\nu(z))$ for $z\in H^m$. If
$\Psi(z)\in\cN[\cL](z)$ for $z$ in a set of density $\beta$ with
$\beta^{-1}$ moderate, then for every sequence $q_1,\ldots,q_h$ of indices
in $\{1,\ldots,m\}$, with repetitions allowed, the function
\[
         \Phi_{\mathbf q}=\sum_{\nu:\ \{q_1,\ldots,q_h\}\subseteq Q_\nu}
         \epsilon_\nu\Phi_\nu
\]
satisfies $\Phi_{\mathbf q}(y)\in\cN[\cL'](y)$ for all $y\in H$, for one
closed list $\cL'$ of degree at most $h-1$, low length and moderate
complexity, which serves for all of the at most $m^h$ sequences
$\mathbf q$ (the closure of the union of the lists obtained for each).
\end{lemma}

\begin{proof}
The forms $\ell_\nu$ may be longer than the degree of $\Phi_\nu$, so we do
not treat $\Psi$ as an expression at short forms. Let $\cL_+$ be the
closure of $\cL$ and of the lists $\cL_{\Phi_\nu}$ of
Lemma~\ref{N:lem:hierarchy}; it has degree at most $h-1$. An $(h+1)$-fold
difference of $z\mapsto\Phi_\nu(\ell_\nu(z))$, with increments
$s_1,\ldots,s_{h+1}\in H^m$, is the $(h+1)$-fold difference of $\Phi_\nu$
at $\ell_\nu(z)$ along $\ell_\nu(s_1),\ldots,\ell_\nu(s_{h+1})$; by
Corollary~\ref{N:cor:listhierarchy} it lies in the lower class at these
arguments, which are forms of norm at most $m$ in $(z,s)$, and
Lemma~\ref{N:lem:compression} moves it to short forms in $(z,s)$. So the
$(h+1)$-fold differences of $\Psi$ lie in $\cN[\cL_+](z,s)$ everywhere,
and Proposition~\ref{N:prop:propagation} with $t=h+1$ puts $\Psi(z)$ in
$\cN[\cL_+](z)$ for all $z$. Take increments $s_1,\ldots,s_h$, apply in turn the difference
in the variable $z_{q_i}$ with increment $s_i$, and evaluate at $z=0$. A
term $\Phi_\nu(\ell_\nu(z))$ contributes zero unless every $q_i\in Q_\nu$,
and then contributes $\Delta_{s_1}\cdots\Delta_{s_h}\Phi_\nu(0)$, since the
argument depends on each $z_{q_i}$ with coefficient one. So
$\Delta_{s_1}\cdots\Delta_{s_h}\Phi_{\mathbf q}(0)$ lies in a lower class at
short forms in $s$. A change of base point costs one $(h+1)$-fold
difference, which is lower by Corollary~\ref{N:cor:listhierarchy}.
Corollary~\ref{N:cor:exactlower} with $j=h$ finishes the proof.
\end{proof}

In one variable, a member $F$ of a lower class at the point $y$ appears as
$F(jy)$ with $|j|\le h-1$; replacing $F$ by $F\circ(y\mapsto jy)$ we may
regard it as a nil-polynomial evaluated at $y$.

\parhead{Costs on functions}
For $1\le j\le k-2$ and each application below, let $\cost_j$ be the cost
of Example~\ref{N:ex:termcost} on the space of real functions on the current
group, with $\cF$ the nil-polynomials of degree at most $j-1$ whose
models have complexity below low and moderate ceilings, arbitrary
readouts, and a moderate integer bound $B_*$. The ceilings and $B_*$ are
chosen separately at each application, after the family of slot functions
of that application is known and after the bounds of
Lemma~\ref{N:lem:vertextest} for the identities formed from it, and before
Proposition~\ref{N:prop:approxint} or Input~\ref{N:inp:metricH} is applied; a
single ceiling chosen in advance for families not yet constructed would be
circular. Since there are boundedly many applications, all ceilings are
low and moderate. Then every function of the form $\Phi_{\mathbf q}$ in
that lemma has cost at most a low number $\tau_*$, since it is a sum of
low many terms $n(y)G(y)$ with $G$ of degree at most $j-1$ or constant.

\subsection{The forward pass}

\begin{definition}[Vertex expansion]\label{N:def:vertexexp}
Let $H'$ be a group $(\Z/p^{a'}\Z)^\ell$ and $0\le j\le k-2$. A function
$g:H'\to\R$ has a \emph{vertex expansion of degree $j$ and tolerance
$\eta'$} if there are a moderate family $\fA$ of nil-polynomials of degree
at most $j$ on $H'$, of low dimension and moderate complexity, and a set of
$k$-cubes of proportion at least $1-\eta'$ on which
$\partial^kg(C)=\sum_UA_C(U)(L_U(C))$ with $A_C(U)\in\fA$. For degree $0$
the members of $\fA$ are constants.
\end{definition}

\begin{proposition}[One forward step]\label{N:prop:forward}
Let $1\le j\le k-2$ and let $g$ have a vertex expansion of degree $j$ and
tolerance $\eta'$ on $H'=(\Z/p^{a'}\Z)^\ell$, with $\eta'\le\eta_0(k)$ and
$\eta'^{-1}$ moderate. Let $J'=(\Z/p^{a'(j+1)}\Z)^\ell$ with reduction
$\rho:J'\to H'$. There are a map $T:H'\to\fT$, where $\fT$ is a moderate
family of nil-polynomials of degree at most $j$ on $H'$ whose members
are short rational combinations of members of $\fA$, and a nil-polynomial
$Z$ of degree at most $k-1$ on $J'$, such that
\[
     g'(x)=g(\rho x)-T(\rho x)(\rho x)-Z(x)
\]
has a vertex expansion of degree $j-1$ and tolerance $O_k(\eta')$ on $J'$.
\end{proposition}

\begin{proof}
Write $c_C(S)=\sum_{U\supseteq S}A_C(U)$ for the moments, functions on
$H'$. All costs are $\cost_j$.

\emph{Step 1: relations up to cost.} Consider a split test in direction
$i$, with variables $z=(x,a,b,(h_l)_{l\ne i})$, whose three cubes have
expansions. Its \emph{pattern} is the triple of tuples of slot functions,
at most $|\fA|^{3\cdot2^k}$ possibilities. Discard patterns of probability
below $\eta'$ divided by this number; the discarded and unexpanded tests
have probability $O(\eta')$ per direction. For a retained pattern,
$\partial^kg(P')-\partial^kg(C')-\partial^kg(C'')=0$ is an identity
$\Psi(z)=0$ as in Lemma~\ref{N:lem:vertextest}, with $h=j$, the empty lower
list, and Boolean forms equal to the vertices; the forms of the vertices
may be longer than $j$, which Lemma~\ref{N:lem:vertextest} allows. Select,
for $S\subseteq[k]$ with $|S|\le j$: the steps $h_l$, $l\in S\setminus
\{i\}$, and the base $x$ repeated exactly $j-|S|$ times, together with
\begin{enumerate}
\item neither $a$ nor $b$ if $i\notin S$: this gives
$\cost(c_{P'}(S)-c_{C'}(S)-c_{C''}(S))\le\tau_*$;
\item $b$ (once) if $i\in S$: only the parent's vertices with $i\in U$ and
the second child's vertices with $i\in U$ depend on $b$, which gives
$\cost(c_{P'}(S)-c_{C''}(S))\le\tau_*$;
\item $a$ (once) if $i\in S$: the parent's vertices with $i\in U$, the
first child's with $i\in U$, and all vertices of the second child depend on
$a$, which gives $\cost(c_{P'}(S)-c_{C'}(S)-c_{C''}(S\setminus i))\le
\tau_*$.
\end{enumerate}
In each case the selection has exactly $j$ entries: $|S|$ steps and $j-|S|$
copies of $x$ if $i\notin S$, and $|S|-1$ steps, $j-|S|$ copies of $x$ and
one of $a,b$ if $i\in S$.
In the same way, for a transposition $\pi$ of two steps, the identity
$\partial^kg(x;\pi h)=\partial^kg(x;h)$ at a retained permutation pattern
gives $\cost(c_{(x;\pi h)}(\pi S)-c_{(x;h)}(S))\le\tau_*$. These are the
moment relations~\eqref{N:eq:momentrel} up to cost $\tau_*$.

\emph{Step 2: a cochain on upper faces.} On the cubes without an
expansion fix a provisional tuple of slot functions from the nonempty
family $\fA$, so that $c_C(S)$ is defined for every cube; these cubes are
among the $O(\eta')$ exceptions, and an entire fibre of upper faces may
consist of them. Fix $S_0=\{1,\ldots,j\}$. For
$i\in S_0$ the second relation compares $C$ with a cube having the same
upper face for $S_0$ and an independent $i$th step; changing the $j$ lower
steps one at a time, two independent cubes with the same uniform upper
face have $S_0$-moments within $j\tau_*$ except with probability
$O_k(\eta')$. For each $(k-j)$-cube $F$ choose an attained value $r(F)$
of $c_C(S_0)$, $\up_{S_0}(C)=F$, whose mean disagreement is at most that
of two independent samples. Then $c_C(S_0)$ is within $j\tau_*$ of
$r(\up_{S_0}(C))$ off $O_k(\eta')$ cubes. By the first relation $r$ has
split error $O(\tau_*)$ off $O_k(\eta')$ of the tests in each remaining
direction, and by the permutation relations it has permutation error
$O(\tau_*)$ off $O_k(\eta')$; the permutation relations also give
$c_C(S)\approx r(\up_S(C))$ for every $|S|=j$, with the steps of the upper
face in increasing order. The values of $r$ are sums of at most $2^k$
members of $\fA$, so $r$ takes moderately many values.

\emph{Step 3: integration.} Apply Proposition~\ref{N:prop:approxint} of
order $k-j\ge2$ to $(-1)^jr$, with $\tau=\max(1,O(\tau_*))$ and $Q$
moderate. It gives a low list $P$ and a map $T$ with moderately many
values, whose entries and values are short rational combinations of
values of $r$, hence nil-polynomials of degree at most $j$ on products of
low many models; the rational coefficients go into the readouts. For
$(k-j)$-cubes $F$ off $O_k(\eta')$, $(-1)^jr(F)$ is within a low multiple
of $\tau_*$ of $\partial^{k-j}T(F)+n_F\cdot P$.

\emph{Step 4: descending through the supports.} By induction on $j-|S|$,
using the third relation in a split of a uniform parent and the split of
the upper face in direction $i$ exactly as in the proof of
Lemma~\ref{N:lem:momentprim}, for all $S$ with $|S|\le j$ and all cubes off
$O_k(\eta')$,
\[
 c_C(S)=(-1)^{|S|}\partial^{k-|S|}T(\up_S(C))+n_C(S)\cdot P+E_C(S),
\]
with integer vectors $n_C(S)$ that are signed sums of boundedly many
$n_F$, and $\cost(E_C(S))$ low. Each $E_C(S)$ is determined by $c_C(S)$,
the values of $T$ at the vertices of $C$ and $n_C(S)$, so it ranges over a
moderate family; fix one decomposition of each such function into low
many terms $m(y)G(y)$, $|m|\le B_*$.

\emph{Step 5: subtracting $T$.} Let $g_1(x)=g(x)-T(x)(x)$. On an expanded
cube, $\partial^kg_1(C)=\sum_UA'_C(U)(L_U(C))$ with
$A'_C(U)=A_C(U)-(-1)^{|U|}T(L_U(C))$, whose moments are
$c'_C(S)=c_C(S)-(-1)^{|S|}\partial^{k-|S|}T(\up_S(C))$
by~\eqref{N:eq:upperface}, that is $c'_C(S)=n_C(S)\cdot P+E_C(S)$ for
$|S|\le j$. By~\eqref{N:eq:momentexp},
\[
 \partial^kg_1(C)=\sum_{S}\Bigl(\prod_{i\in S}\Delta_{h_i}\Bigr)
 c'_C(S)(x).
\]
For $|S|\ge j+1$, $c'_C(S)$ is a fixed combination of nil-polynomials of
degree at most $j$, and Lemma~\ref{N:lem:hierarchy} writes its
$|S|$-fold difference as an integer combination of lower nil-polynomials
at the vertices of $C$. For $|S|\le j$ expand the differences at the
vertices: $n_C(S)\cdot P$ contributes integer rows on the common list $P$,
and $E_C(S)$ contributes, at each vertex $y$, the function
$\sum m(y)G$ with the integers $m(y)$ frozen, which is a nil-polynomial of
degree at most $j-1$ from a moderate family. Altogether, off
$O_k(\eta')$ cubes,
\[
 \partial^kg_1(C)=\sum_Ua_C(U)\cdot P(L_U(C))+\sum_U\Lambda_C(U)(L_U(C)),
\]
with $a_C(U)=\sum_{S\supseteq U,|S|\le j}(-1)^{|S|-|U|}n_C(S)$, so that the
moments of $a_C$ are the $n_C(S)$, and lower slot functions $\Lambda_C(U)$
of degree at most $j-1$ from a moderate family.

\emph{Step 6: weak rows.} The moments $(-1)^{|S|}\partial^{k-|S|}
T(\up_S(C))$ satisfy~\eqref{N:eq:momentrel} exactly, by the split identity
for $\partial^{k-|S|}T$ and by~\eqref{N:eq:upperface}, so the rows
$v=n_{P'}(S)-n_{C'}(S)-n_{C''}(S)$, and the analogous rows of the other two
relations, satisfy $\cost(v\cdot P)\le$ low at every retained split whose
three cubes are expanded and satisfy the decompositions of Step~4; from
now on only these splits are retained, which discards $O_k(\eta')$ of the
split tests in each direction. Choose a basis $v_1,\ldots,v_r$ of the span
of their rows among actual rows. Each $v_i\cdot P$, having low cost, is a
sum of low many terms $m(y)G(y)$ with $G$ of degree at most $j-1$. Apply
Lemma~\ref{N:lem:weakrows}, with $P=(P_1,\ldots,P_d)$, $d$ low, retained
indices $l_1,\ldots,l_{d-r}$, and the moderate rows $a_C(U)$: on the
retained generators $\tilde P_t=P_{l_t}/\Delta_T$ the integer rows
$\tilde a_C(U)=(a_C(U)\operatorname{adj}T)_{>r}$, of moderate size, have
moments satisfying~\eqref{N:eq:momentrel} exactly at every retained split,
and the remaining part
$\sum_U(a_C(U)\operatorname{adj}T)_{\le r}\cdot(v\cdot P/\Delta_T)(L_U(C))$
is a sum of lower slot functions from a moderate family. Subtracting the
constants $\tilde P_t(0)$, which only adds constant slot functions, the
data $\tilde a$ are integer vertex data of degree $j$ and tolerance
$O_k(\eta')$ for $\tilde P$.

\emph{Step 7: common-top elimination.} Proposition~\ref{N:prop:cte}(2) gives
$J'$, $\rho$ and $Z$ with
$\partial^kZ(\tilde C)-\sum_U\tilde a_{\rho\tilde C}(U)\cdot\tilde
P(L_U(\rho\tilde C))$ an integer combination of members of a low list
$\cL_Z$ at the vertices of $\tilde C$, off $O_k(\eta')$ cubes. Freezing
the integer coefficients at each vertex, these are lower slot functions
from a moderate family. Pulling back the slot functions of Steps~5
and~6 under $\rho$ (Lemma~\ref{N:lem:nilops}(2)), $g'=g_1\circ\rho-Z$ has a
vertex expansion of degree $j-1$ and tolerance $O_k(\eta')$ on $J'$.
\end{proof}

\subsection{The end of the forward pass}\label{N:subsec:forwardend}

\begin{proposition}[Forward pass]\label{N:prop:forwardpass}
Let $H^\sharp=(\Z/p^{a^\sharp}\Z)^\ell$ with
$a^\sharp=a\prod_{j=1}^{k-2}(j+1)=a(k-1)!$ and
$\rho^\sharp:H^\sharp\to H$ the reduction. There are a nil-polynomial $N$
of degree at most $k-1$ on $H^\sharp$, a map $x\mapsto\Theta_x$ from
$H^\sharp$ into a moderate family of nil-polynomials of degree at most
$k-2$ on $H^\sharp$ (for $k=2$, of constants), of low dimension and
moderate complexity, and a set $X$ of at most $O_k(\eta)|H^\sharp|$
points such that
\begin{equation}\label{N:eq:forwardid}
       g(\rho^\sharp x)=N(x)+\Theta_x(x)\qquad(x\notin X).
\end{equation}
\end{proposition}

\begin{proof}
Start from Proposition~\ref{N:prop:initial}, a vertex expansion of degree
$k-2$ and tolerance $\eta$ on $H$. Apply Proposition~\ref{N:prop:forward} for
$j=k-2,k-3,\ldots,1$; for $k=2$ there is nothing to do. The result is a
function $g_0$ on $H^\sharp$ with a vertex expansion of degree $0$ and
tolerance $O_k(\eta)$, where
\[
 g_0=g\circ\rho^\sharp-\sum_{j=1}^{k-2}\mathcal T_j-\sum_{j=1}^{k-2}Z_j,
\]
with $\mathcal T_j(x)=T_j(\rho x)(\rho x)$ for the appropriate reduction
$\rho$ from $H^\sharp$ to the group of step $j$, and $Z_j$ pulled back to
$H^\sharp$. Each $\mathcal T_j(x)$ is the value at $x$ of the pullback of
the nil-polynomial $T_j(\rho x)$, of degree at most $j$.

The $k$th differences of $g_0$ lie, off $O_k(\eta)$ cubes, in the
moderate set $D_0$ of sums of $2^k$ constants from the final family. By
Lemma~\ref{N:lem:repair}, $g_0$ agrees off $O_k(\eta)$ points with $g'_0$ whose
$k$th differences lie in $c_k\star D_0$ for every cube, where $c_k$ is the
integer constant of that lemma (not the tolerance constant
$\varepsilon_k$). By
Theorem~\ref{N:thm:global} with $E=V=\R$, the discrete cost and $\rho=0$,
there are a low list $P_0$ of reals and $T_0:H^\sharp\to\R$ with
moderately many values such that $\partial^k(g'_0-T_0)(C)$ is an integer
combination of $P_0$ with moderate coefficients for every cube.
Theorem~\ref{N:thm:Rek} with $e=0\le k-2$ gives a nil-polynomial $N_0$ of
degree at most $k-1$ with $g'_0-T_0=N_0$ off $O_k(\eta)$ points. Put
$N=N_0+\sum_jZ_j$ and $\Theta_x=T_0(x)+\sum_jT_j(\rho x)\circ\rho$, a sum of
a constant and $k-2$ nil-polynomials from moderate families.
\end{proof}

This avoids any separate argument for multiadditive comparison: only a
finite alphabet of constants has to be integrated at the end, and the
tag $T_0$ it leaves is absorbed in the reverse pass.

\parhead{Choice of $\eta$}
Let $C_\sharp$ be the constant in $|X|\le C_\sharp\eta|H^\sharp|$, which
depends only on $(k,\ell,a)$. Every intermediate tolerance in the forward
pass is at most $C'\eta$ with $C'$ depending only on $(k,\ell,a)$. Choose
$\varepsilon_k>0$, depending only on $(k,\ell,a)$, so that
$2^kC_\sharp\eta\le\lambda/2$ and so that $C'\eta$ satisfies every
smallness hypothesis used on the way ($\eta'\le\eta_0(k)$ in
Proposition~\ref{N:prop:forward}, $\eta\le\eta_0(r)$ in
Lemma~\ref{N:lem:crepair} and Proposition~\ref{N:prop:approxint},
$\eta\le\eta_0(k)$ in Lemma~\ref{N:lem:momentprim} and
Proposition~\ref{N:prop:cte}, the hypothesis of Lemma~\ref{N:lem:repair}, and
$\eta\le\eta_0(k,0)$ in Theorem~\ref{N:thm:Rek}); this is possible because
$\eta\le\varepsilon_k$. Let $A^\sharp=(\rho^\sharp)^{-1}(V_0)\setminus X$. Since
$\rho^\sharp$ maps uniform cubes to uniform cubes and each vertex of a
uniform cube is uniform, at least $(\lambda/2)|H^\sharp|^{k+1}$ cubes of
$q^\sharp=q\circ\rho^\sharp$ are exact with all vertices in $A^\sharp$, and
on $A^\sharp$,
\begin{equation}\label{N:eq:reversestart}
                  q^\sharp(x)=N(x)+\Theta_x(x).
\end{equation}

\subsection{The reverse pass}
The reverse pass works on $H^\sharp$ with the exact cubes of $q^\sharp$.
Its invariant at degree $j$, $0\le j\le k-2$, is: a set $A_j\subseteq
A^\sharp$ such that at least $\beta_j|H^\sharp|^{k+1}$ exact cubes of
$q^\sharp$ have all vertices in $A_j$, with $\beta_j$ popular; a
nil-polynomial $N$ of degree at most $k-1$, of low dimension and moderate
complexity; and a map $x\mapsto\Theta_x$ into a moderate family of
nil-polynomials of degree at most $j$ with $q^\sharp(x)=N(x)+\Theta_x(x)$
on $A_j$. Every $\Theta_x$ has a model of low dimension and moderate
height and lift bound. These bounds are uniform over the family. By~\eqref{N:eq:reversestart} the invariant holds at $j=k-2$ with
$\beta_{k-2}=\lambda/2$.

For an exact cube $C$ internal to $A_j$,
\begin{equation}\label{N:eq:zeroidentity}
 0=\partial^kq^\sharp(C)=\partial^kN(C)+\sum_U(-1)^{|U|}
 \Theta_{L_U(C)}(L_U(C)).
\end{equation}
By Lemma~\ref{N:lem:latticecorr} applied to $N$ and a coherent lift of $C$,
$\partial^kN(C)=\sum_Ua_C(U)\cdot\cF(L_U(C))$ for the closure
$\cF$ of $\cL_N$, of degree at most $k-2$, low length and moderate complexity,
with integer rows $a_C(U)$ of moderate size, because the coherent values
of $N$ form a multilinear polynomial of degree at most $k-1$, whose
alternating sum vanishes.

\begin{lemma}[Eliminating a common weight]\label{N:lem:elimweight}
Let $h\ge1$, let $\beta>0$ with $\beta^{-1}$ moderate, and let $\cE$ be a
set of at least $\beta|H^\sharp|^{k+1}$ cubes on which an identity
\[
 0=\sum_Ua_C(U)\cdot\cF(L_U(C))+\sum_U\Lambda_C(U)(L_U(C))+d_C
\]
holds, with a closed list $\cF$ of degree at most $h$, low length and
moderate complexity, integer rows $a_C(U)$ of moderate size, slot
functions $\Lambda_C(U)$ of degree at most $h-1$ from a moderate family,
and numbers $d_C$ from a moderate set. Every member of the slot family
has a model of low dimension and moderate height and lift bound, uniformly
over the family. There are $\cE'\subseteq\cE$ with
$|\cE'|\ge|\cE|/2$, a closed list $\cF'$ of degree at most $h-1$, low
length and moderate complexity, and integer rows $a'_C(U)$ of moderate size
such that for every $C\in\cE'$
\[
 \sum_Ua_C(U)\cdot\cF(L_U(C))=\sum_Ua'_C(U)\cdot\cF'(L_U(C)).
\]
In particular the identity holds on $\cE'$ with $\cF'$ and the rows
$a'_C$, and with the original slot functions $\Lambda_C(U)$ and numbers
$d_C$ unchanged.
\end{lemma}

Keeping $\Lambda_C(U)$ and $d_C$ unchanged matters: the lemma is applied
repeatedly, for decreasing $h$, to identities whose slot functions have a
fixed degree, and at the end of the proof the common part must become
one list of constants.

\begin{proof}
Let $\cF_h$ be the members of degree $h$ and $\cF_{<h}$ the others. The
\emph{pattern} of $C\in\cE$ consists of the rows $a_C(U)$, the slot
functions $\Lambda_C(U)$ and $d_C$; there are at most $M$ patterns, $M$
moderate. Let $\cE'$ consist of the cubes whose pattern occurs on at least
$\beta|H^\sharp|^{k+1}/(2M)$ cubes of $\cE$; then $|\cE'|\ge|\cE|/2$.

Fix a retained pattern $(a_U,\Lambda_U,d)$, put
$z=(x,h_1,\ldots,h_k)$ and $V(z)=\sum_Ua_U\cdot\cF_h(L_U(z))$. On the
cubes with this pattern, $V(z)=-\sum_Ua_U\cdot\cF_{<h}(L_U(z))-
\sum_U\Lambda_U(L_U(z))-d$, a fixed integer combination of nil-polynomials
of degree at most $h-1$ and of a constant at the vertex forms; by
Lemma~\ref{N:lem:compression} it lies in $\cN[\cL_\pi](z)$ for the closure
$\cL_\pi$ of $\cF_{<h}$, of the $\Lambda_U$ and of the constant $d$, a
closed list of degree at most $h-1$, low length and moderate complexity.
This holds on a set of density at least $\beta/(2M)$, whose reciprocal is
moderate. Lemma~\ref{N:lem:vertextest}, applied to $V$ with
$\Phi_U=a_U\cdot\cF_h$ and the lower list $\cL_\pi$, with the selection
consisting of $h_i$ for $i\in S$ and $x$ repeated $h-|S|$ times, gives
that $c(S)\cdot\cF_h$, with $c(S)=\sum_{U\supseteq S}a_U$, lies in a lower
class at every point, for every $|S|\le h$.

Choose a basis of the actual rows $c(S)$ over all retained patterns and
all $|S|\le h$, with one witness pattern for each; there are low many,
since the rows lie in $\Q^{|\cF_h|}$. Choose a nonsingular pivot minor of
the basis matrix, of determinant $\Delta$, which is moderate. Every row
$c(S)$ is $\Delta^{-1}$ times an integer combination, with moderate
coefficients, of the basis rows, so every $c(S)\cdot\cF_h$ lies, at every
point $y$, in the class $\cN[\cL_\star](y)$ of one list $\cL_\star$: the
union of the witness lists with readouts divided by $\Delta$.

Now let $C\in\cE'$. By~\eqref{N:eq:momentexp}, the top part
$\sum_Ua_C(U)\cdot\cF_h(L_U(C))$ equals
$\sum_S(\prod_{i\in S}\Delta_{h_i})(c_C(S)\cdot\cF_h)(x)$. For $|S|\le h$
expand the differences at the vertices $y$ of the face; each value
$(c_C(S)\cdot\cF_h)(y)$ is an integer combination, with moderate
coefficients, of values $G(jy)$ with $G\in\cL_\star$ and $|j|\le\deg G$,
and we replace $G(jy)$ by the nil-polynomial $G\circ[j]$ evaluated at $y$
(Lemma~\ref{N:lem:nilops}(2)), where $[j]$ is multiplication by $j$. For
$|S|>h$ use Lemma~\ref{N:lem:hierarchy} with the integer rows $c_C(S)$,
which writes the $|S|$-fold difference as an integer combination of
members of the lists $\cL_F$, $F\in\cF_h$, at the vertices of the face.
Let $\cF'$ be the closure of $\cF_{<h}$, of the lists $\cL_F$, $F\in
\cF_h$, and of the functions $G\circ[j]$, $G\in\cL_\star$, $|j|\le\deg G$.
Collecting terms at each vertex $L_U(C)$ gives the rows $a'_C(U)$, which
are moderate, and the displayed equality.
\end{proof}

\begin{proposition}[One reverse step]\label{N:prop:reverse}
If the invariant holds at degree $j\ge1$, it holds at degree $j-1$, with
$\beta_{j-1}\ge(\beta_j/2)^{C}$, $C=C(k,\ell,a)$.
\end{proposition}

\begin{proof}
\emph{Marking.} Let $A^*\subseteq A_j$ be the points at which the exact
cubes internal to $A_j$ based there have density at least $\beta_j/2$.
They carry at least half of these cubes, so by Lemma~\ref{N:lem:reflection}
at least $\beta^*|H^\sharp|^{k+1}$ exact cubes have all vertices in $A^*$,
$\beta^*=(\beta_j/2)^{2^k}$.

\emph{Common weights above $j$.} In~\eqref{N:eq:zeroidentity} take the
slot functions $(-1)^{|U|}\Theta_{L_U(C)}$ and $d_C=0$. Apply
Lemma~\ref{N:lem:elimweight} successively as $h$ decreases from $k-2$
to $j+1$. Each application retains at least half the cubes and changes
only the common list and its rows. The slots have degree at most $j$,
so the hypothesis $j\le h-1$ holds throughout. The final common list
has degree at most $j$.

\emph{Weight $j$.} Apply the pattern argument of Lemma~\ref{N:lem:elimweight}
once more at $h=j$, now including the slot functions
$(-1)^{|U|}\Theta_{L_U(C)}$ of degree $j$ in the function to which
Lemma~\ref{N:lem:vertextest} is applied, and only one selection, with
$S=\{1,\ldots,j\}$. It gives, for every retained cube $C$, that
\[
 c_C(S)\cdot\cF_j+(-1)^{|S|}\partial^{k-j}\Theta(\up_S(C))
\]
has low cost $\cost_j$, where $\Theta$ is regarded as a map into the space
of functions and~\eqref{N:eq:upperface} was used; the ceilings of
$\cost_j$ are chosen after this uniform bound. Hence
$\partial^{k-j}\Theta(F)\in[\cF_j]^\Z_W+\mathbb B_{D}$ with $W$ moderate
and $D$ low, for every $(k-j)$-cube $F$ that is the upper face for $S$ of
a retained cube. The map $C\mapsto\up_S(C)$ has fibres of equal size
$|H^\sharp|^j$, so these upper faces have density at least
$\beta^*2^{-(k-1-j)}$ among the $(k-j)$-cubes, and all their vertices lie
in $A^*$.

\emph{Capture.} Apply Input~\ref{N:inp:metricH} with $r=k-j\in[2,k-1]$ to
$x\mapsto\Theta_x$ on $A^*$, with values in the space of functions with
the cost $\cost_j$, at most moderately many values, and the integral box
on $\cF_j$. It gives $A'\subseteq A^*$ of density
$\sigma\ge(\beta^*2^{j+1-k})^{C_r}$ and functions $u_1,\ldots,u_s$, $s$
low, each a short rational combination of values of $\Theta$ and members
of $\cF_j$, hence a nil-polynomial of degree at most $j$ of low dimension
and moderate complexity, such that for $x\in A'$, $\Theta_x=\sum_in_i(x)u_i
+E_x$ with integers $|n_i(x)|$ moderate and $\cost_j(E_x)$ low. The
density exponent $C_r$ does not depend on the number of values of
$\Theta$.

\emph{Absorption.} Extend the $n_i$ by $0$ off $A'$. By
Lemma~\ref{N:lem:nilops}(4), $x\mapsto\sum_in_i(x)u_i(x)$ is a nil-polynomial
of degree at most $j+1\le k-1$; add it to $N$. Each $E_x$ is determined by
$\Theta_x$ and the integers $n_i(x)$, so it ranges over a moderate family;
fix one decomposition $E_x=\sum m(y)G(y)$ into low many terms with $G$ of
degree at most $j-1$, and let $\Theta'_x$ be the nil-polynomial obtained
by freezing the integers at $y=x$. Then
$q^\sharp(x)=N'(x)+\Theta'_x(x)$ on $A'$, with $\Theta'$ of degree at most
$j-1$ from a moderate family.

\emph{Exact cubes.} Every point of $A'$ has conditional exact density at
least $\beta_j/2$ in $A_j$, so at least $\sigma(\beta_j/2)|H^\sharp|^{k+1}$
exact cubes internal to $A_j$ have their base in $A'$; by
Lemma~\ref{N:lem:reflection} at least $(\sigma\beta_j/2)^{2^k}
|H^\sharp|^{k+1}$ exact cubes have all vertices in $A'$. Put
$A_{j-1}=A'$.
\end{proof}

Only exactness of the original labels is reflected, so the cubes obtained
need not have retained patterns; the patterns are chosen afresh at the
next step.

\subsection{Conclusion of the proof}

\begin{proof}[Proof of Theorem~\ref{N:thm:sparse}]
After the steps $j=k-2,\ldots,1$ of Proposition~\ref{N:prop:reverse}, the
invariant holds at degree $0$: $q^\sharp(x)=N(x)+m(x)$ on $A_0$, where
$m(x)=\Theta_x(x)$ takes moderately many real values. Mark and reflect as
before to get $A^*$ with $\beta^*|H^\sharp|^{k+1}$ exact internal cubes.
On them, $0=\partial^kN(C)+\partial^km(C)$. Apply
Lemma~\ref{N:lem:elimweight} for $h=k-2,\ldots,1$ with $d_C=\partial^km(C)$,
which is fixed by the pattern, and no slot functions; in each test the
constant disappears from every difference of positive order. Since each
application replaces only the common part, afterwards
$\partial^kN(C)=\sum_Ua'_C(U)\cdot c$ is an integer combination with
moderate coefficients of one low list of constants $c$, on at least
$\beta^*2^{2-k}|H^\sharp|^{k+1}$ cubes, and so
$\partial^km(C)=-\partial^kN(C)\in[c]^\Z_W$ there. Input~\ref{N:inp:exact} with $r=k$ gives
$A''\subseteq A^*$ of popular density, points $x_1,\ldots,x_s$ with $s$
low and an integer $\Delta$ of moderate size such that
$m(x)=\sum_in_i(x)m(x_i)/\Delta$ on $A''$ with moderate integers
$n_i(x)$. By Lemma~\ref{N:lem:nilops}(4) this is a nil-polynomial of degree
at most one, which we add to $N$; so $q^\sharp=N$ on $A''$.

Finally choose $l$ such that the section $\varsigma_l:H\to H^\sharp$ of
Lemma~\ref{N:lem:descent} meets $A''$ in at least $(|A''|/|H^\sharp|)|H|$
points, which is possible because $\varsigma_l(x)$ is uniform in
$(\rho^\sharp)^{-1}(x)$ for uniform $l$. For such $x$ we have
$\varsigma_l(x)\in A''\subseteq(\rho^\sharp)^{-1}(V_0)$, so $x\in V_0
\subseteq A$, and $q(x)=q^\sharp(\varsigma_l(x))=(N\circ\varsigma_l)(x)$.
By Lemma~\ref{N:lem:descent}, $N\circ\varsigma_l$ is a nil-polynomial of
degree at most $k-1$ on $H$ of low dimension and moderate complexity.

\parhead{Bookkeeping}
The density of the final agreement set is obtained from $\lambda=
(2K)^{-2^{k+1}}$ by a number of operations depending only on
$(k,\ell,a)$, each of which raises the current density to a power
depending only on $(k,\ell,a)$, or multiplies it by such a power of $1/2$:
reflections, the density exponents of Inputs~\ref{N:inp:exact}
and~\ref{N:inp:metricH}, and the halving in each use of
Lemma~\ref{N:lem:elimweight}. In particular no moderate quantity enters a
density exponent: moderate quantities only bound numbers of patterns that
are discarded at a fixed fraction of the mass, sizes of alphabets used as
parameters of results whose density exponents do not depend on them, and
reciprocal densities inside propagation, whose conclusions hold at every
point. The dimension is a sum of low many low dimensions, and the heights
and lift bounds are moderate, because each of the boundedly many
constructions raises them by moderate factors. The thresholds on $p$ are
those of Theorem~\ref{N:thm:sparse} at order $k-1$ with parameter
$K'=\lceil\mu^{-2^k}\rceil$ and the moderate thresholds of
Sections~\ref{N:sec:propagation}--\ref{N:sec:metric}, applied to quantities
that are fixed before $p$ is chosen. Since all low and moderate
quantities are $C\log^C(2K)$ and $\exp(C\log^C(2K))$, this proves
Theorem~\ref{N:thm:sparse}.
\end{proof}

\begin{corollary}[All primes]\label{N:cor:smallprimes}
The conclusion of Theorem~\ref{N:thm:sparse} holds for every prime $p$,
with $C$ enlarged as a function of $k,\ell,a$.
\end{corollary}
\begin{proof}
The case $k=1$ was proved for every group. For $k\ge2$ the proof above
gives a threshold with $\log(2p_0)\le C\log(2K)^C$. Indeed, $K'$ is
polynomial in $K$ and at each induction step all additional thresholds
are moderate. Below this threshold $\log(2|H|)$ is low. Apply
Input~\ref{N:inp:exact} with $r=k$, $d=0$, $W=1$ and $M=|H|$, regarding
$\R$ as a rational vector space. On a set of density at least
$K^{-C_k}$ we obtain
\[
 q(x)=\sum_{i=1}^t n_i(x)q(x_i)/\Delta
\]
with $t$ low and the integers $n_i(x)$ moderate. Extend the coefficients
by zero elsewhere. On the weight-one torus $\R^t/\Z^t$ they are
designated lifts of the zero orbit, with a linear readout of coefficients
$q(x_i)/\Delta$. This is allowed by Definition~\ref{N:def:nilpoly} since
$1\le k-1$. The empty sum gives the zero function.
\end{proof}

\papertitle{The dimension obstruction}
\section{The dimension question}\label{D:sec:dimension}
In this part $s$ denotes the degree and the Gowers norm has order $s+1$.

Write $e(t)=\exp(2\pi i t)$, $C_N=\Z/N\Z$, and
$\Delta_h f(x)=f(x)\overline{f(x+h)}$. We use normalized counting
measure and the convention
\[
  \|f\|_{U^1}=|\E f|,\qquad
  \|f\|_{U^{k+1}}^{2^{k+1}}=\E_h\|\Delta_h f\|_{U^k}^{2^k}.
\]
The inverse theorem seeks a structured function correlating with a
$1$-bounded $f$ when $\|f\|_{U^{s+1}}\ge\delta$. How many dimensions
must the underlying nilmanifold have?

In discussing the quantitative inverse theorem for prime cyclic groups,
Manners \cite[\S1.4, p.~6]{M} writes that it
\emph{should presumably be possible to take the dimensions $D$ to be
logarithmic in $1/\delta$ and the remaining parameters
quasi-polynomial}. The lower bound below rules out this dimension
prediction for the nilsequence inverse theorem for $s\ge3$.
It is consistent with the proved results of Manners and with the
polylogarithmic dimension bound of Leng, Sah and Sawhney
\cite[Theorem 1.2]{LSS}. The power of the logarithm matters here.

A competing nilsequence is $F(g(n)\Gamma)$ on the representatives
$0\le n<N$ of $C_N$. We use connected simply connected nilpotent
Lie groups with a cocompact lattice, a filtration of degree at most
$k$, an adapted Mal'cev basis of rationality at most $M$, a polynomial
sequence $g$ adapted to the filtration, and a $1$-bounded function $F$
of Lipschitz norm at most $L$. The conventions are those of
\cite[\S\S2--3]{LSS}. We also allow the explicitly presented groups
and word metric of \cite[Appendix C]{M}. We count the total real
dimension of the group. No periodicity or coefficient bound on the
competing polynomial sequence is needed.

\begin{theorem}\label{D:thm:dim}
Fix integers $s\ge2$ and $r\ge1$. Put
\[
   D_s(r)=r+\binom{r+s-1}{s-1}.
\]
There is a sequence of functions $f_N:C_N\to\C$ of modulus one
satisfying $\|f_N\|_{U^{s+1}}\ge4^{-r}$ with the following properties.
\begin{enumerate}
\item For every fixed $k,M,L$, as $N\to\infty$,
\[
 \sup_{\dim(G/\Gamma)<D_s(r)}
       \abs{\E_{n\in C_N}f_N(n)\overline{F(g(n)\Gamma)}}=o(1)
\]
over the competitors just defined.
\item There is a degree-$s$ nilsequence on a fixed manifold of
dimension $D_s(r)$, with $N$-periodic linear orbit and a fixed
Lipschitz test function, having correlation at least $4^{-r}$.
The linear orbit may depend on $N$.
\end{enumerate}
\end{theorem}

Taking $r=\lfloor\log_4(1/\delta)\rfloor$ proves the lower bound
in the abstract, even after restricting to primes. The limit in
the theorem is taken after the parameters have been fixed. Thus for
each $\delta$ a larger allowed height or Lipschitz bound only changes
how large $N$ must be. The same argument excludes fixed finite sums
of lower-dimensional competitors with bounded coefficients. Theorem~\ref{S:thm:main}(1) gives polynomial correlation at the matching order of dimension with a threshold-dependent Lipschitz bound.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.54cm,y=.027cm,font=\small]
\foreach \y in {0,30,60,90,120,150}{
 \draw[ink!14] (0,\y)--(15,\y);
 \node[left,ink!85] at (0,\y) {\scriptsize \y};}
\draw[ink!65] (0,0)--(15,0);
\foreach \x in {2,4,6,8,10,12,14}{
 \node[below,ink] at (\x,0){\scriptsize\x};
 \fill[deep] (\x,{2*\x+1}) circle[radius=1.4pt];
 \fill[clay] (\x,{\x+(\x+1)*(\x+2)/2}) circle[radius=1.4pt];}
\draw[deep,thick] plot[domain=1:14,samples=15](\x,{2*\x+1});
\draw[clay,thick] plot[domain=1:14,samples=60](\x,{\x+(\x+1)*(\x+2)/2});
\node[right,clay] at (14.1,134){$U^4$};
\node[right,deep] at (14.1,28){$U^3$};
\node[anchor=west,ink] at (0,168){\scriptsize Required dimension};
\node[anchor=north,ink] at (7,-21){\scriptsize Number $r$ of fractional parts, at norm threshold $4^{-r}$};
\end{tikzpicture}
\caption{Exact dimension for the constructed families. The two curves
are $2r+1$ and $(r^2+5r+2)/2$. The theorem gives lower bounds
for general inverse theorems.}
\end{figure}

\subsection{Idea of the example}
A small interval in each of $r$ circle coordinates makes those
coordinates affine along every cube that stays in the window.
There are, however, $\binom{r+s-2}{s-1}$ different monomials of
degree $s-1$ in $r$ variables. Under translation, a single integral
degree-$s$ polynomial can make their coefficients move independently
in the horizontal torus. Lower-degree coefficients record the
successive commutators. We put the phase in the one-dimensional centre.
A lower-dimensional competitor cannot remove that central oscillation.

The construction uses polynomial-translation groups, as in
\cite[\S4.2]{M}. For the group of translations acting on
polynomials of degree at most two compare \cite[Definition~1.9]{JTor},
with different lattice and filtration conventions. The equidistribution input is the one-parameter
quantitative Leibman theorem of Green and Tao \cite{GT}. The
product-orbit strategy is related to Green, Tao and Ziegler
\cite[Lemma 7.3, equations (7.13)--(7.14)]{GTZ4}.
For the local polynomial behaviour of bracket phases compare
Tointon \cite[Theorem 2.8 and Proposition 3.3]{Tointon}. The
window below gives an explicit lower bound on the cyclic norm.

\section{A dimension test for nilsequences}\label{D:sec:rigidity}

Let $G/\Gamma$ be a fixed connected simply connected nilpotent
model with horizontal torus $G/[G,G]\Gamma\simeq\T^a$ and quotient
map $\pi$. Write $Z$ for the connected centre of $G$.

\begin{lemma}\label{D:lem:rigid}
Suppose $\dim Z=1$ and $F:G/\Gamma\to\C$ is Lipschitz with
$F(zx)=\chi(z)F(x)$ for a nontrivial character of
$Z/(Z\cap\Gamma)$. Suppose polynomial orbits $g_N$ of uniformly
bounded degree on a fixed rational filtration satisfy
\[
 \pi(g_N(n))=\beta_N+n\omega_N,\qquad
 \omega_N\longrightarrow\omega\in\T^a,
 \qquad m\cdot\omega\ne0\text{ in }\T\quad(0\ne m\in\Z^a).
\]
Then the correlations of $F(g_N(n)\Gamma)$ with competitors
of dimension strictly less than $\dim G$ tend uniformly to zero
for fixed $k,M,L$.
\end{lemma}

\begin{proof}
First fix the competitor group $H$, lattice $\Lambda$ and filtration.
Let $P=G\times H$. Consider a connected rational subgroup $S$ of $P$.
There are two possibilities.

If the projection of $S$ to $G$ is proper, some nontrivial integral
horizontal character of $G$ annihilates that projection. Indeed the
image of its Lie algebra is rational in the horizontal quotient.
A subalgebra $\mathfrak a$ of a nilpotent Lie algebra $\mathfrak g$
that surjects to the abelianisation equals $\mathfrak g$. To see this,
write $\mathfrak g=\mathfrak a+\mathfrak g_2$ and expand iterated
brackets. Each $\mathfrak g_j$ lies in $\mathfrak a+\mathfrak g_{j+1}$
for the lower central series. The claim follows by termination.
Thus in the proper case the projected horizontal space is proper
and rational, giving the character.

If the projection is onto, then
$\mathfrak i=\operatorname{Lie}(S)\cap(\mathfrak g\times0)$
has positive dimension because $\dim H<\dim G\le\dim S$.
It is an ideal in $\mathfrak g$ by surjectivity. Bracketing a
nonzero ideal repeatedly with $\mathfrak g$ gives a last nonzero
space contained in the centre. Since that centre is one-dimensional,
$Z\times\{1\}\subset S$. On every left translate of the resulting
subnilmanifold the integral of
\[
 (x,y)\longmapsto F(x)\overline{F'(y)}
\]
vanishes for any continuous $F'$ on $H/\Lambda$, by the central
translation law and invariance of the probability measure.

Here is a direct use of the one-parameter quantitative Leibman
theorem \cite[Theorem 2.9]{GT} to handle varying competitors.
Suppose the correlations stay bounded below in modulus by some
$\epsilon>0$ along a sequence of lengths tending to infinity. Start
with the product orbit in $S=P$ and product filtration, extending
the shorter filtration by trivial groups and interleaving the two
bases. Reindex intervals to start at $1$.

We maintain the following properties, passing to subsequences as
needed. There is a fixed connected rational subgroup $S$ of $P$,
its lattice $\Lambda_S=S\cap(\Gamma\times\Lambda)$, and polynomial
sequences $u_j$ in $S$ of uniformly bounded coordinate degree on
intervals $[M_j]$ with $M_j\to\infty$. There are uniformly bounded
Lipschitz tests on $S/\Lambda_S$ with averages bounded away from
zero in modulus. Whenever $Z\times\{1\}\subset S$ the tests transform
under this centre by $\chi$. Finally the first horizontal projection,
denoted by $\pi_1$, satisfies
\begin{equation}\label{D:eq:velocity}
 \pi_1(u_j(n+1))-\pi_1(u_j(n))\longrightarrow q\omega
 \quad\text{uniformly for }1\le n<M_j
\end{equation}
for a fixed positive integer $q$. Initially $q=1$.

The first case of the dichotomy is impossible in view of
\eqref{D:eq:velocity}, since the annihilating character would vanish
on $q\omega$. Thus $S$ contains $Z\times\{1\}$ and the tests have
zero Haar mean. The orbits fail equidistribution at a fixed positive
tolerance. We may equip $S$ with a fixed rational filtration of bounded
degree adapted to all $u_j$. In fact, if coordinates have ordinary
degree at most $b\ge1$, repeat each lower central layer $b$ times,
using layer $\lceil i/b\rceil$ at index $i\ge1$. Apply
\cite[Lemma 6.7]{GT} in a Mal'cev basis adapted to the lower
central series. Changes between fixed such coordinate systems are
polynomial and can be accounted for before choosing $b$.

By \cite[Theorem 2.9]{GT}, taking the tolerance sufficiently small
also for the fixed basis rationality, some nonzero horizontal
character of bounded modulus has bounded smoothness norm on $u_j$.
By finiteness pass to a common character. Write its real lift as
$m\theta:S\to\R$, where $m\ge1$ is integral and
$\theta(\Lambda_S)=\Z$. By the binomial-coefficient definition
of the smoothness norm \cite[Definition 2.7]{GT}, write
\[
 m\theta(u_j(n))=p_j(n)+a_j(n).
\]
Here $p_j$ is an integral combination of $\binom n i$ and
$a_j$ has coefficients $O(M_j^{-i})$ in that basis, including a
bounded constant. Both degrees are at most a fixed $b'$.
On each residue class modulo $m b'!$, $p_j$ is constant modulo
$m$, by polynomial expansion after clearing denominators. Thus
on each such class $\theta(u_j(n))=s_j(n)+k_j(n)$ with $k_j$
integer-valued there and $s_j$ bounded with increments $O(1/M_j)$.
Both are real polynomials of bounded degree.

Choose $\gamma\in\Lambda_S$ with $\theta(\gamma)=1$ and put
$v(t)=\exp(t\log\gamma)$. On this progression the sequence
\[
      u'_j(n)=v(-s_j(n))u_j(n)\gamma^{-k_j(n)}
\]
takes values in the fixed proper connected rational subgroup
$S'=\ker\theta$. Indeed the real character is linear in exponential
coordinates and primitive on the lattice. After reindexing the
progression the coordinates of $u'_j$ in $S'$ have bounded ordinary
degree by the finite Baker--Campbell--Hausdorff formula. The last
factor disappears on passage to the ambient quotient.
Partition each residue class into a fixed sufficiently large number
of nearly equal intervals. On one such piece the modulus of the old
average is at least the original lower bound. There $v(s_j(n))$ may
be replaced in the test by its value at the start of the piece, with
loss at most half the lower bound. This follows from the bounded
variation per step and right invariance of the metric. The restricted,
left-translated tests on $S'/\Lambda_{S'}$ still have uniformly bounded
Lipschitz norms since the translating elements stay in a compact
set. Central covariance is preserved. Equation~\eqref{D:eq:velocity}
persists with $q$ multiplied by the progression step, since the
left correction varies by $o(1)$ per step and the lattice factor
projects to zero. This strictly decreases the dimension, which
is impossible indefinitely.

Finally, bounded dimension, degree and rationality leave only finitely
many models in adapted Mal'cev coordinates. The structure constants
range over a finite set, the lattice has integer second-kind coordinates,
and the filtration is specified by the dimensions of final coordinate
segments. We justify the same conclusion in the presentation of
\cite[Definition C.5]{M}. Its generators give a basis by the
coordinate presentation and the filtration. Their integral
commutator words have bounded coefficients. Compute the Lie brackets
of pairs of generators by descending induction on the sum $j$ of their
weights. The leading term in the logarithm of their commutator is
their bracket. Higher terms bracket this unknown vector, of weight
at least $j$, with generators of positive weight, whose action on
layer $j$ is already known by induction. Modulo layer $j+1$ one thus
knows the bracket, then modulo layer $j+2$, and so on, since each
additional bracket raises the weight. The logarithm of the prescribed
word is known by the same induction since its factors have weight at
least $j$. This gives finiteness. Metrics for a fixed model are
Lipschitz equivalent on the compact quotient by \cite[Proposition C.19]{M}. Finally a polynomial
map on $C_N$ in that convention lifts after composition with
$\Z\to C_N$ by \cite[Proposition C.17]{M}. The cube and derivative descriptions agree by \cite[Proposition 6.5]{GT}. This proves uniformity.
\end{proof}
\section{One phase with a large horizontal torus}\label{D:sec:phase}

Let $\mathcal P_{s-1}$ be the real polynomials of degree at most
$s-1$ in $r$ variables. Set
\[
 G_{r,s}=\R^r\ltimes\mathcal P_{s-1},\qquad
 (x,T)(a,U)=\big(x+a,T+U(\,\cdot-x)\big).
\]
The lattice $\Gamma_{r,s}$ consists of the pairs with integer
translation and integer monomial coefficients. In fact, one may
reduce $x$ modulo $\Z^r$ by right multiplication, then reduce the
coefficients in decreasing order of monomial degree. This gives
a bounded fundamental domain. The group is connected and simply
connected. For $j=2,\dots,s$ the $j$th lower central group consists
of the pairs $(0,T)$ with $\deg T\le s-j$. Indeed the Lie brackets of
translations with polynomials are signed partial derivatives. Brackets
within each of the two summands vanish. The centre consists precisely
of constants, and the horizontal coordinates are $x$ and the
homogeneous part of degree $s-1$ of $T$. The dimension is $D_s(r)$.

Take the translation generators first, then the monomials in
descending degree. These give an adapted Mal'cev basis with bracket
heights at most $s-1$. The second-kind parametrisation sends
$(x,U)$ to $(x,U(\cdot-x))$, a triangular substitution preserving
integrality at integral $x$ in both directions. The commutator
coordinates of the unit generators are bounded by a function of
$s$ in the convention of \cite[Definition C.5]{M} as well.

For a real number $t$ denote its representative modulo one in
$[-1/2,1/2)$ by $\langle t\rangle$, using the same notation
coordinatewise. The measurable function
\[
   F_*(x,T)=e\big(T(\langle x\rangle)\big)
\]
is invariant under right lattice multiplication. Indeed $x$ changes
by integers and the extra polynomial is evaluated at
$\langle x\rangle-x\in\Z^r$. It transforms by $e(t)$ under adding
a constant $t$ to $T$. Multiplying by a Lipschitz function of
$\langle x\rangle$ that vanishes near the faces of the fundamental
cube gives a Lipschitz function on the nilmanifold.

\begin{lemma}[Choosing the horizontal velocity]\label{D:lem:velocity}
For every sufficiently large $N$ one can choose $a_N\in\Z^r$ with
first coordinate coprime to $N$ and an integral homogeneous polynomial
$J_N$ of degree $s$ so that, with $\alpha_N=a_N/N$,
the vector
\[
    \big(\alpha_N,\ \partial_{\alpha_N}J_N\big)
\]
modulo one in the horizontal coordinates tends to a totally irrational
velocity. Here $\partial_v$ is the directional derivative and the
second entry denotes the list of monomial coefficients.
\end{lemma}
\begin{proof}
Choose a vector $\alpha$ and a homogeneous form $P$ of degree $s-1$
whose entries and coefficients together with $1$ are linearly
independent over $\mathbb Q$. One can use successive
powers of a transcendental number. Approximate $N\alpha$ by an
integer vector $a_N$ with error $o(N)$ and with first coordinate
a unit modulo $N$. Indeed the number of units in an interval
of length $T$ is $T\varphi(N)/N+O(2^{\omega(N)})$ by
inclusion--exclusion, with $\omega(N)$ the number of distinct
prime divisors. The ratio $2^{\omega(N)}/\varphi(N)$ tends to zero
by its product formula. This gives the approximation even for
composite orders.

Let $B_N$ be a homogeneous polynomial of degree $s-1$ obtained
by rounding the coefficients of $NP$ to multiples of $s!$.
Choose an integral matrix $R$ with first column $a_N$ and invertible
modulo $N$, taking its other columns from the standard basis.
Let $M$ be an integral representative of its inverse modulo $N$.
The polynomial $B_N(Rx)$ has an integral homogeneous primitive $Q$
in $x_1$, by the divisibility of the coefficients. Set $J_N(x)=Q(Mx)$.
Then
\[
 \partial_{a_N}J_N(x)\equiv
 (\partial_{e_1}Q)(Mx)=B_N(RMx)\equiv B_N(x)\pmod N
\]
coefficientwise. This gives the required limit $(\alpha,P)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D:thm:dim}]
For any integral $J$ of degree $s$ the mapping
\[
    x\longmapsto \big(x,J(\cdot)-J(\cdot-x)\big)
\]
is a homomorphism by telescoping, and maps $\Z^r$ into
$\Gamma_{r,s}$. Use $J=J_N$ and $x=n\alpha_N$ to obtain $g_N(n)$.
The orbit is linear and exactly $N$-periodic modulo $\Gamma_{r,s}$.
Its horizontal velocity is the one in Lemma~\ref{D:lem:velocity},
because the top term of the difference is the directional derivative.
Put
\[
    f_N(n)=e\big(J_N(\langle n\alpha_N\rangle)\big)
           =F_*(g_N(n)).
\]
The second equality uses integrality at integer vectors.

For $t\in\T$ let $w(t)=(1-4|\langle t\rangle|)_+$ and put
$W_N(n)=\prod_{i=1}^r w(n\alpha_{N,i})$.
The tent is four times the circle convolution of the indicator
of $[-1/8,1/8]$ with itself. Its Fourier coefficients are
nonnegative and sum to one, and its constant coefficient is $1/4$.
The corresponding finite character expansion of $W_N$ therefore
also has nonnegative coefficients of total mass one and mean at
least $4^{-r}$. By the norm triangle inequality and invariance
under linear modulation,
\[
    \|f_N\|_{U^{s+1}}\ge \|W_N f_N\|_{U^{s+1}}.
\]

On any additive cube in $C_N$ on which all window values are
nonzero, the centred coordinates are affine functions of the
cube bits over the reals. On each two-face the discrepancy is
integral and its absolute value is strictly below one. Consequently
$J_N$ on this cube is a polynomial of degree at most $s$ in the
bits. Its alternating sum on an $(s+1)$-cube vanishes. Cubes not
wholly in the window contribute zero, so
\[
   \|W_N f_N\|_{U^{s+1}}=\|W_N\|_{U^{s+1}}
   \ge \E W_N\ge4^{-r}.
\]
The function $W_N f_N$ itself comes from a fixed Lipschitz test
on $G_{r,s}/\Gamma_{r,s}$ and has correlation $\E W_N$ with $f_N$.

To handle the discontinuities of $F_*$, cut it off within distance
$\tau$ of each face, leaving it unchanged at distance at least
$2\tau$. For fixed $\tau$ apply Lemma~\ref{D:lem:rigid}. The mean
error is $O(r\tau)+o(1)$, since the first $r$ horizontal coordinates
are equidistributed in the limit by the geometric sum test. First
let $N\to\infty$, then $\tau\downarrow0$. This proves the first
claim. For the finitely many small orders for which no choice was
specified, take $J_N=0$ and $\alpha_N=0$.
\end{proof}

\begin{remark}
The obstruction also holds for signs with a change of the constant
in the norm threshold. Use
$\operatorname{sgn}\Re(e(t)f_N(n))$, $t\in\T$. Integrating these
against $e(-t)$ yields $(2/\pi) f_N(n)$. Some $t$ therefore
gives norm at least $(2/\pi)4^{-r}$. Uniform decorrelation follows
by approximating the square wave by a finite sum of nonzero
harmonics in $L^1(\T)$. For each nonzero integer $j$ the preceding
argument for $F_*^j$ applies, since its central frequency is $j$.
In particular the phase of $f_N$ is equidistributed on $\T$ in
the limit. The approximation error for translated square waves is
uniform in $t$ by uniform convergence of interval frequencies,
or by bracketing intervals by a fixed finite mesh.
\end{remark}

\papertitle{The sharp dimension bound}
\section{Compression and dimension}\label{S:sec:intro}

The $2^s$-th power of the Gowers norm $U^s$ is an average over
$s$-dimensional cubes. On each cube we multiply the values of the function
at the even vertices and their complex conjugates at the odd vertices.
The inverse theorem explains one way this average can be large. It forces
correlation with a nilsequence of degree at most $s-1$. For $s=2$ characters suffice. For $s\ge3$ the nilsequences are
orbits on nilmanifolds read through a continuous function. The quantitative
question is how strong the correlation is and how complicated the
nilsequence must be. Complexity has several separate components:
the dimension of the nilmanifold, the arithmetic size of its
structure constants, and the Lipschitz constant of the function
that reads the orbit. This part concerns the first two components
and the correlation. It leaves the third one finite but
unquantified. For the dimension, Theorem~\ref{S:thm:main} and the preceding
lower bound identify the optimal power of $\log(1/\delta)$.

Write $C_N=\Z/N\Z$, $\T=\R/\Z$ and $e(t)=\exp(2\pi i t)$, and use
normalized counting measure on finite groups. For a function $f$ on
an abelian group put $\Delta_hf(x)=f(x)\cj{f(x+h)}$. On a compact
abelian group $X$ with Haar probability, the Gowers norms are
\[
 \norm{f}_{U^s(X)}^{2^s}
 =\E_{x,h_1,\ldots,h_s\in X}\prod_{\omega\in\{0,1\}^s}
       \mathcal C^{\abs{\omega}}f(x+\omega\cdot h),
\]
where $\mathcal C$ is complex conjugation and
$\abs{\omega}=\omega_1+\cdots+\omega_s$. Logarithms are to base two
unless we say otherwise, and throughout
\[
                  L=\log_2(2/\delta).
\]
Quotients of nilpotent Lie groups are by right multiplication by the
lattice. The relevant notions of Mal'cev bases, their rationality and
the chain metric are recalled in Section~\ref{S:sec:prelim}.

For $s\ge2$ and $e\ge0$ we say that the \emph{cyclic inverse theorem holds
with exponent $e$} if there are a constant $C\ge1$ and a function
$B:(0,1]\to[1,\infty)$ with the following property. For every $N\ge1$,
$0<\delta\le1$, and $f:C_N\to\C$ with $\abs{f}\le1$ and $\norm{f}_{U^s}\ge\delta$,
there are a connected and simply connected nilpotent Lie group $G$ with a
proper filtration of degree at most $s-1$, a lattice $\Gamma\le G$, an element
$g\in G$ with $g^N\in\Gamma$ and $g^i\notin\Gamma$ for $0<i<N$, and a
continuous function $F:G/\Gamma\to\C$ such that
\[
 \dim G\le CL^{e},\qquad \abs{F}\le1,\qquad
 \Lip(F)\le B(\delta),\qquad
 \Bigl|\E_{n\in C_N}f(n)\,\cj{F(g^n\Gamma)}\Bigr|\ge(\delta/2)^{C},
\]
and $G/\Gamma$ has an adapted Mal'cev basis for which every Lie structure
constant lies in $\{-1,0,1\}$ and every commutator of two basic one-parameter
subgroups at time one has all of its ordered coordinates in $\{-1,0,1\}$.

\begin{theorem}[Main theorem]\label{S:thm:main}
Let $s\ge2$.
\begin{enumerate}
\item The cyclic inverse theorem holds with exponent $s-2$.
Here we use Theorem~\ref{R:thm:main}, restated in the form of
Input~\ref{S:inp:sharp-rank}.
\item Without the sharp rank estimate, the cyclic inverse theorem
holds with exponent
$s-2+\eps$ for every $\eps>0$, with $C$ and $B$ depending on $s$ and $\eps$, and
with exponent $s-2$ if $s\le3$.
\end{enumerate}
\end{theorem}

For $s=4$ the exponent $2$ also follows from a single finite rank estimate
of the companion draft \cite{PrivU4} (Input~\ref{S:inp:rank3} and
Corollary~\ref{S:cor:low-order}). The Lipschitz constant refers to the
right-invariant chain metric of the basis (Definition~\ref{S:def:metric}). For
fixed $s$, $\eps$ and $\delta$ the proof produces only finitely many
nilmanifolds. One may use any other fixed compatible metrics. Indeed, on
each of the finitely many models the class of $1$-bounded $B(\delta)$-Lipschitz
functions is compact in the uniform norm by Arzel\`a--Ascoli. Functions
Lipschitz for the new metric are uniformly dense among continuous functions,
and radial projection preserves the unit bound. A finite net of such
approximants with error at most $(\delta/2)^C/2$ gives a new bound $B$ and
leaves correlation at least $(\delta/2)^{C+1}$. Even for the chain metric
the argument gives no explicit upper bound on $B$.

The linear orbit has least period $N$. Its scalar readout may have
a shorter period. The constants are uniform over all positive $N$. When $s=2$ or $N$ is small, a single character on a circle gives
the correlation. An additional circle coordinate can enforce least orbit
period $N$ (Section~\ref{S:sec:cyclic}).

The exponent $s-2$ cannot be lowered, even if the required correlation
is an arbitrarily small positive function of $\delta$, uniform in $N$ and
$f$, and all other complexity bounds may depend arbitrarily on $\delta$. This is Theorem~\ref{D:thm:dim}. Together with
Theorem~\ref{S:thm:main} it determines the optimal exponent. We use the
conventions of Section~\ref{D:sec:dimension} for competing nilsequences: a connected and
simply connected nilpotent Lie group with a lattice, a filtration of degree
at most $K_*$, an adapted Mal'cev basis of rationality at most $M_*$, a
polynomial sequence adapted to the filtration, and a $1$-bounded function of
Lipschitz norm at most $B_*$.

\begin{corollary}\label{S:cor:optimal}
Let $s\ge3$, and let $e_s$ be the infimum of the exponents $e\ge0$ for which
there are $C\ge1$ and functions $c:(0,1]\to(0,1]$ and
$K_*,M_*,B_*:(0,1]\to[1,\infty)$ such that every $f:C_N\to\C$ with $\abs f\le1$
and $\norm f_{U^s}\ge\delta$, for every $N\ge1$ and $0<\delta\le1$, has correlation at
least $c(\delta)$ with a competing nilsequence of dimension at most $CL^e$ and
parameters $K_*(\delta)$, $M_*(\delta)$, $B_*(\delta)$. Then $e_s=s-2$. The infimum is attained for every $s\ge3$, with polynomial correlation,
unit structure constants and a periodic linear orbit.
\end{corollary}

\begin{proof}
By Theorem~\ref{S:thm:main}(2) every $e>s-2$ is admissible, with $c(\delta)=(\delta/2)^C$,
$K_*=s-1$, $M_*=1$ and $B_*(\delta)$ bounded in terms of $B(\delta)$, since for fixed
$\delta$ only finitely many models occur. Suppose $e<s-2$ were admissible. Apply
Theorem~\ref{D:thm:dim} with its parameter $s$ replaced by $s-1\ge2$: for
every $r\ge1$ there are functions $f_N$ on $C_N$ of modulus one with
$\norm{f_N}_{U^s}\ge4^{-r}$ such that, for fixed bounds on the degree, the
rationality and the Lipschitz norm, the correlation of $f_N$ with competing
nilsequences of dimension less than $D(r)=r+\binom{r+s-2}{s-2}$ tends to zero as
$N\to\infty$. Take $\delta=4^{-r}$, so that $L=2r+1$, and $r$ so large that
$C(2r+1)^e<(r/(s-2))^{s-2}\le D(r)$. The admissibility of $e$ gives correlation
at least $c(\delta)>0$ for every $N$ with nilsequences of dimension less than $D(r)$
and fixed parameters $K_*(\delta)$, $M_*(\delta)$, $B_*(\delta)$, a contradiction. Attainment follows from Theorem~\ref{S:thm:main}(1) and Theorem~\ref{R:thm:main}.
\end{proof}

\subsection{The cost of normalizing the readout}

The three parameters in Theorem~\ref{S:thm:main} interact. Suppose $F$
is $1$-bounded with Lipschitz constant $B$. Then $F/(1+B)$ satisfies
$\norm{F/(1+B)}_\infty+\Lip(F/(1+B))\le1$, and it correlates with $f$ at
strength reduced by the factor $1+B$. So the usual normalized form of an
inverse theorem, in which the test has $\norm F_\infty+\Lip(F)\le1$,
follows from Theorem~\ref{S:thm:main} only with correlation
$(\delta/2)^{C}/(1+B(\delta))$. This gives no explicit lower bound.
A separate argument in Theorem~\ref{N:thm:main} yields polynomial
correlation with a normalized test in dimension $O_s(L^{C_s})$.
The two witnesses may differ. Whether the same witness can attain
both the optimal exponent and this normalization remains open in
general for $s\ge5$. For the joint result through order four see
Section~\ref{scope}.

The Lipschitz constant cannot simply be ignored. Every $1$-bounded function $f$
on $C_N$ has the form $f(n)=F(n/N\bmod 1)$ for a function $F$ on the
circle that interpolates linearly between the points $j/N$. This $F$ is
$1$-bounded, has Lipschitz constant at most $2N$, and recovers $f$ exactly. Its
pairing with $f$ is $\norm f_2^2$. What
Theorem~\ref{S:thm:main} asserts is that the Lipschitz constant can be
bounded in terms of $s$ and $\delta$ alone, uniformly in $N$. The
qualitative inverse theorem asserts this as well. Polynomial
correlation by itself is also available already, with the better
exponent $2^s$, from the work of Candela and Szegedy and of Candela,
Gonz\'alez-S\'anchez and Szegedy; there the dimension, the structure
constants and the Lipschitz constant are bounded in terms of $s$ and
$\delta$ but not quantified (Section~\ref{S:subsec:earlier}). The
quantitative question addressed here is therefore one of simultaneous
control of polynomial correlation, the optimal dimension exponent
and unit structure constants. The
Lipschitz constant remains unquantified.

The Lipschitz constant measures how finely the readout distinguishes
nearby points of the nilmanifold, which is information of a different
kind from the geometry of the nilmanifold itself. In our argument the
dimension and structure constants are produced by explicit finite
arguments on compact groups, while the readout passes through a
regularity theorem proved by compactness. The regularity argument and the subsequent choice of quotient and
coordinates give no effective control over $B$ (Section~\ref{S:sec:cyclic}). We do not
know whether the methods of this paper can be combined with an
effective regularity statement.

For $s=3$ and $s=4$, the two earlier manuscripts
\cite{PrivU3,PrivU4} give normalized versions with polynomial
correlation and logarithmic, respectively polylogarithmic, dimension.
Those arguments are specific to these orders and are not used for
Theorem~\ref{S:thm:main}. One finite rank estimate from \cite{PrivU4}
also enters Section~\ref{S:subsec:low-order}.

\subsection{Relation to earlier work}\label{S:subsec:earlier}

Green, Tao and Ziegler \cite{GTZ,GTZerr} proved the inverse theorem for
intervals in every order, without bounds. Szegedy \cite{Sz} developed the
nilspace approach. Candela and Szegedy \cite{CS} proved regularity and
inverse theorems on compact nilspaces that are inverse limits of
finite-rank coset nilspaces, including second-countable compact
abelian groups. By \cite[Theorem 1.6]{CS}, a $1$-bounded $f$ with
$\norm{f}_{U^s}\ge\delta$ has correlation at least $\delta^{2^s}/2$ with a
$1$-bounded nilspace polynomial of degree $s-1$ whose complexity is
bounded in terms of $s$ and $\delta$; on cyclic groups of prime order
\cite[Theorem 1.7]{CS} gives the same correlation with a periodic
nilsequence from a finite family of nilmanifolds depending on $s$ and
$\delta$. Candela, Gonz\'alez-S\'anchez and Szegedy proved the conjecture
of Jamneshan and Tao, first for finite abelian groups of bounded rank
\cite{JTk} and then for all second-countable compact abelian groups
\cite[Theorem 1.2]{CGS}, with nilsequences on a finite family of
nilmanifolds depending on $s$ and $\delta$.

The correlation in \cite[Theorem 1.2]{CGS} is stated as an unspecified
$\eps(s,\delta)>0$, but the argument of \cite[\S5]{CGS} keeps half of
the correlation of \cite[Theorem 1.6]{CS}. Their Theorem~5.1 replaces the
test functions of \cite[Theorem 1.6]{CS} by finitely many uniform
approximants, within $\delta^{2^s}/4$, that are Lipschitz for an arbitrary
prescribed compatible metric. In the proof of their Theorem~1.2 that
metric is pulled back from a nilmanifold along an embedding, which is
therefore isometric onto its image, and the McShane--Whitney extension,
followed by projection to the unit disc, does not change the composed
test function. Consequently every $1$-bounded $f$ on $C_N$ with
$\norm{f}_{U^s}\ge\delta$ has correlation at least $\delta^{2^s}/4$ with
a nilsequence of degree $s-1$ given by a polynomial map into a
nilmanifold from a finite family depending only on $s$ and $\delta$,
uniformly in $N$. Polynomial correlation alone is therefore not new
here, and it is available with a better exponent than ours. In that
statement the dimension, the structure constants and the Lipschitz
constant are bounded in terms of $s$ and $\delta$ but not quantified,
since the family comes from a compactness argument. What
Theorem~\ref{S:thm:main} adds is simultaneous control: polynomial
correlation, dimension at most $C_{s,\eps}L^{s-2+\eps}$, or $C_sL^{s-2}$ under
Input~\ref{S:inp:sharp-rank}, and unit structure constants in a single
statement, still with an unquantified Lipschitz constant.

The first quantitative bounds in all orders were obtained by Manners
\cite{M} on cyclic groups of prime order, with double exponential
dependence in the worst parameters. Leng, Sah and Sawhney \cite{LSS} proved quasipolynomial
bounds on intervals in every fixed order: dimension at most
$\log(1/\delta)^{O_s(1)}$, and correlation, complexity and Lipschitz
constant all controlled by $\exp(\log(1/\delta)^{O_s(1)})$. Their
argument builds on the efficient equidistribution theorems of
Leng \cite{LengGeneral,Leng}. In particular, \cite[Theorem 5.2]{LSS}
uses the general equidistribution result of
\cite[Theorem 4 in version 5]{LengGeneral}, numbered Theorem~3 in
the version cited there.
The interval form of Theorem~\ref{S:thm:main}(1) gives polynomial
correlation and unit structure constants in dimension $O_s(L^{s-2})$.
Its Lipschitz bound is unquantified. Leng, Sah and Sawhney control
all the parameters with quasipolynomial bounds. The separate normalized
estimate of Theorem~\ref{N:thm:main} gives the stronger correlation
and regularity bounds in the \hyperref[N:sec:interval]{interval corollary},
allowing a larger exponent in the dimension.

Manners remarked that it should presumably be possible to take the
dimension logarithmic in $1/\delta$ \cite[\S1.4]{M}. The lower bound
Theorem~\ref{D:thm:dim} shows that dimension $\Omega_s(L^{s-2})$ is needed for
$U^s$, even when the prescribed correlation can be any positive function of
$\delta$ uniform in $N,f$ and all other bounds may depend arbitrarily on
$\delta$. In particular logarithmic dimension does not suffice for $U^4$. Corollary~\ref{S:cor:optimal} combines this with
Theorem~\ref{S:thm:main}.

Over finite fields the picture is different. Green and Peluse
\cite{GP} prove a polynomial inverse theorem for $U^4(\mathbf F_p^n)$
with exponents depending on $p$. Mili\'cevi\'c proved quasipolynomial
bounds for $U^k(\mathbf F_p^n)$ when $p\ge k$ \cite{AlPol}, and developed
an inverse theory for $U^4$ on general finite abelian groups
\cite{MilGen}, with quasipolynomial inverse theorems when the order of the
group is coprime to $6$, where the obstructions are almost-cubic
polynomials on Bohr sets, and when the group is $(\Z/2^d\Z)^n$. Arisan \cite{Arisan} proposes polynomial inverse
bounds over $\mathbf F_p^n$ for every fixed prime and order. An anonymous
research manuscript \cite{HexPrime} proposes polynomial inverse bounds
for $U^s(\mathbf F_p^n)$ for every $s\ge3$ and every prime $p>s-1$, with
classical polynomial phases, by an induction on $s$ that starts from the
polynomial $U^3$ inverse theorem for odd $p$ of Gowers, Green, Manners and
Tao \cite[Corollary 1.2]{GGMTodd}. Schwarzmaier \cite{ZenSch}
presents an AI-generated argument, with a Lean formalization, for a
polynomial inverse theorem for $U^5(\mathbf F_p^n)$ for each fixed $p$,
with circle polynomial phases.

A particularly useful precedent for the rank problem is the covering
argument of Green and Peluse \cite[\S3]{GP}. For independent random
subspaces $V,V'$ of $\mathbf F_p^n$ and an event of probability
$\gamma>0$ on which both dimensions are at most $r$, $r\ge1$, their
Proposition~3.1 puts $V\cap V'$ inside a fixed subspace of dimension
$O_p(r+\log(2/\gamma))$ on a subevent of probability at least
$\gamma^{O_p(1)}p^{-O_p(r)}$. Their Lemma~3.3 bounds the dimension needed
to contain a random subspace with positive probability in terms of the
entropy of a uniformly chosen element of that subspace.
There is a second idea in the same work. Lemma~6.2 assigns small spaces
to the individual arguments of a matrix-valued additive defect.
Lemma~7.1 compares representations using different partners, and
Lemma~7.2 controls the resulting intersections at once under permutations.
The use of independence before restriction in this comparison is
especially relevant to the ordered argument in Section~\ref{R:sec:sharpreturn}.

Proposition~6 of \cite{ZenSch} imposes a further upper subspace constraint
in the intersection problem. For another approach by sampling and
quotienting see \cite[Lemma A.2]{Arisan}. Our proof in
Section~\ref{S:sec:rank} uses an entropy law on completed cubes with
rational vector labels, allowing any finite abelian input group. None
of the finite-field inverse theorems is an input. We use the
Balog--Szemer\'edi--Gowers lemma and, for the low-order endpoints and the
ordered rank argument, the weak polynomial Freiman--Ruzsa theorem
over $\Z$ of Gowers, Green, Manners and Tao \cite[Theorem 1.3]{GGMT}.

For the passage from prime to general cyclic groups we use the
suspension construction of Manners \cite[Theorem 1.5]{Per}, in a
quantitative form taken from \cite{PrivU4}. For unit structure
constants we use the classical right-translation representation of
a nilpotent group on polynomials in its Mal'cev coordinates, going back
to Jennings and to Nickel; see the discussion by Gul and Wei\ss\
\cite{GW}. In fixed degree it has polynomial dimension. In the main cyclic
proof we apply it only to groups of bounded dimension. The reduction to such groups uses rank
decompositions of the bracket maps and the identity of Dynkin, Specht and
Wever for the right-nested brackets of a Lie polynomial.

\subsection{Theorems on compact groups}

The proof goes through three theorems about compact groups. Each
has bounds that depend only on the order, on $\eps$ and on the threshold, and on
nothing else: not on the dimension of the group, the lattice, the size
of the frequencies, or the number of values of a function. Each holds with
$\eps=0$ under Input~\ref{S:inp:sharp-rank}.

The first is the statement on nilmanifolds from which
Theorem~\ref{S:thm:main} follows. Informally, \emph{a bounded function of
large Gowers norm on any nilmanifold already lives, in mean square, on a
quotient whose dimension is a near-optimal power of $\log(1/\delta)$}.

\begin{theorem}[Haar compression]\label{S:thm:haar}
For every integer $k\ge1$ and $\eps>0$ there is $C_{k,\eps}$ with the following
property. Let $G$ be a connected and simply connected nilpotent Lie group
with a filtration $G=G_0=G_1\supseteq G_2\supseteq\cdots\supseteq
G_{k+1}=\{1\}$ by closed connected subgroups, and let $\Gamma\le G$
be a lattice such that $\Gamma\cap G_i$ is cocompact in $G_i$ for each
$i$. Let $f:G/\Gamma\to\C$ be measurable with $\abs{f}\le1$ and
$\norm{f}_{U^{k+1}(G/\Gamma)}\ge\delta$. Then there is a connected
closed normal subgroup $N\trianglelefteq G$ with $\Gamma\cap N$ cocompact
in $N$ such that
\[
      \dim(G/N)\le C_{k,\eps}L^{k-1+\eps},\qquad
      \norm{\E(f\mid G/N\Gamma)}_2^2\ge(\delta/2)^{C_{k,\eps}}.
\]
The same holds with $\eps=0$ for $k\le2$, and for every $k$ under
Input~\ref{S:inp:sharp-rank}.
\end{theorem}

Here the norm uses the Haar measure on Host--Kra cubes, and
$\E(f\mid G/N\Gamma)$ is the average of $f$ over the compact orbits of
$N$ (Section~\ref{S:sec:prelim}). The quotient $G/N$ carries the induced
filtration. Put $\alpha=1+\eps/(k-1)$ for $k\ge2$ and $\alpha=1$ for $k=1$.
Theorem~\ref{S:thm:profile} gives a more precise conclusion. The
$i$-th group of the induced filtration has dimension at most
$CL^{\alpha(k-i)}$, and a joint tensor rank of the brackets of $\Lie(G/N)$ is at
most $CL^{\alpha(k-1)}$; the latter controls unit structure constants later. We do
not assert any bound on the arithmetic complexity of $N$, or a Lipschitz
bound for the conditional expectation.

The second theorem is the case of tori, which is used inside the
proof of the first. Informally, \emph{a bounded function on a torus
with large $U^s$ norm has polynomially large Fourier mass on a subgroup
of the dual of near-optimal polylogarithmic rank}, though possibly no
single Fourier coefficient is large.

\begin{theorem}[Tori]\label{S:thm:torus}
For every integer $s\ge2$ and $\eps>0$ there is $C_{s,\eps}$ with the following
property. Let $X=\T^d\times B$ with $B$ a finite abelian group, and let
$f:X\to\C$ be measurable with $\abs{f}\le1$ and
$\norm{f}_{U^s(X)}\ge\delta$. There is a closed connected subgroup
$K\le\T^d$ of codimension at most $C_{s,\eps}L^{s-2+\eps}$ such that
\[
          \norm{\E(f\mid X/(K\times\{0\}))}_2^2\ge(\delta/2)^{C_{s,\eps}}.
\]
Equivalently, the subgroup $K^\perp\times\dual B$ of $\dual X$, whose
torus part $K^\perp\le\Z^d$ has rank at most $C_{s,\eps}L^{s-2+\eps}$, carries
squared Fourier mass at least $(\delta/2)^{C_{s,\eps}}$. The same holds with
$\eps=0$ for $s\le3$, and for every $s$ under Input~\ref{S:inp:sharp-rank}.
\end{theorem}

By approximation, the same holds on every connected compact abelian
group (Corollary~\ref{S:cor:connected}).

The third theorem is combinatorial. It concerns a labelling of part of
a finite abelian group by vectors in a rational vector space. Informally,
\emph{if the labels have vanishing alternating sums on a positive
fraction of all $k$-dimensional cubes, then on a polynomially large part
of the group they span a space of dimension about $\log^{k-1}$}, with no
dependence on how many labels there are.

\begin{theorem}[Sparse rational rank]\label{S:thm:rank}
For every integer $k\ge1$ and $\eps>0$ there is $C_{k,\eps}$ with the following
property. Let $H$ be a finite abelian group, $A\subseteq H$, and $q:A\to V$ a
map into a vector space $V$ over $\Q$. Let $K\ge2$ and write
$L=\log_2(2K)$ in this theorem. Suppose that a set $\mathcal E$ of at
least $\abs H^{k+1}/K$ tuples $(x,h_1,\ldots,h_k)\in H^{k+1}$ has all
the points $x+\omega\cdot h$ in $A$, and
\[
   \sum_{\omega\in\{0,1\}^k}(-1)^{\abs\omega}q(x+\omega\cdot h)=0
   \qquad\text{for every }(x,h)\in\mathcal E.
\]
Then there is $A'\subseteq A$ with $\abs{A'}\ge K^{-C_{k,\eps}}\abs H$ such that
$q(A')$ spans a subspace of $V$ of dimension at most $C_{k,\eps}L^{k-1+\eps}$.
\end{theorem}

The constants do not depend on $\abs H$, on the exponent of $H$, on the
number of values of $q$, or on $\dim V$. In particular $H$ may have
even order. Proposition~\ref{S:prop:rank-sharp} shows that the exponent $k-1$
cannot be lowered, even for polynomial labels. The endpoint $\eps=0$ is
Theorem~\ref{R:thm:main}, proved there by a different method; we use it
only as Input~\ref{S:inp:sharp-rank}. Two variants are recorded in
Remark~\ref{S:rem:rank-variants}.

\subsection{How the proof goes}

The logical order is shown in Figure~\ref{S:fig:plan}. We describe the
ideas in that order, and indicate where each idea is made precise.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,
 box/.style={rounded corners=2pt,draw=ink!60,thick,inner sep=4pt,
   align=center,text width=4.6cm,minimum height=1.05cm},
 arr/.style={-{Latex[length=1.8mm]},ink!80,thick}]
\node[box] (rank) at (0,0) {Sparse rational rank\\ on finite abelian groups\\
  (Thm~\ref{S:thm:rank}, \S\ref{S:sec:rank})};
\node[box] (graph) at (6.2,0) {Selection, Freiman pieces\\ and exact cubes
  (\S\ref{S:sec:graphs})};
\node[box] (torus) at (6.2,-1.8) {Projection induction\\ on tori
  (Thm~\ref{S:thm:torus}, \S\ref{S:sec:torus})};
\node[box] (pure) at (0,-1.8) {Two-step pure modes:\\ matrix coefficients
  (\S\ref{S:sec:pure})};
\node[box,fill=deep!7] (haar) at (3.1,-3.75) {Haar compression on nilmanifolds,
  induction on the degree (Thm~\ref{S:thm:haar}, \S\ref{S:sec:haar})};
\node[box,fill=clay!8] (cyc) at (0,-5.7) {Cyclic groups: regularity,
  large primes, all $N$\\ (Thm~\ref{S:thm:main}, \S\ref{S:sec:cyclic})};
\draw[arr] (rank)--(graph);
\draw[arr] (graph)--(torus);
\draw[arr] (graph)--(pure);
\draw[arr] (torus)--(haar);
\draw[arr] (pure)--(haar);
\draw[arr] (haar)--(cyc);

\end{tikzpicture}
\caption{The logical structure. The unquantified Lipschitz constant
arises only in the box on the lower left, through a regularity theorem.
Other limiting arguments in the paper only choose auxiliary parameters,
such as grid sizes, and do not enter any bound.}\label{S:fig:plan}
\end{figure}

\emph{Sparse rational rank.} Theorem~\ref{S:thm:rank} is proved without
induction on $k$. A completion argument first upgrades the given cubes to a
positive proportion of $n$-dimensional cubes, for a large $n$ depending on $k$
and $\eps$, on which the labelling is a polynomial of degree less than $k$ in
the bits. On these completed cubes we choose a probability law by
minimizing its divergence from the uniform law minus $(n+1)/2$ times the
average divergence of a single vertex. Subadditivity of entropy over the
stars of the cube makes this functional coercive, and its first variation
shows that conditioning on any event costs at least $(n+1)/2$ times the
average cost seen at one vertex. A polynomial of degree $d=k-1$ on the
discrete cube has maximum modulus at most $O_d(n^{d/2})$ times its root
mean square, and by
hypercontractivity a fixed proportion of the vertices sees a fixed fraction
of the root mean square. Comparing the two costs gives tail bounds of order
$(1+t)^b$ for every normalized linear functional of the labels, with
$b\le(d+\eps)/2$ once $n$ is large. The vanishing alternating sum over a
$k$-face through one vertex, together with the near independence of two
vertices, then bounds the rank by $L^{2b}$. A polynomial example shows that
the exponent $k-1$ is necessary.

\emph{Tori.} For a torus $X$, a subtorus $K$ and a function $G$, write
$p_\lambda(G)$ for the mean square of the $\lambda$-th partial Fourier
coefficient of $G$ along $K$. The key identity is
\[
      \E_{u\in X}\norm{\E(\Delta_uG\mid X/K)}_2^2=\sum_\lambda p_\lambda(G)^2,
\]
see Lemma~\ref{S:lem:square}. Applied to $G=\Delta_{z_1}\cdots
\Delta_{z_{m-1}}f$, it lets us pick a single partial frequency
$\lambda(z_1,\ldots,z_{m-1})$ of large mass for many shifts. The mass
of a partial Fourier coefficient is an average of autocorrelations
against characters, and each autocorrelation has nonnegative Fourier
coefficients; this forces many additive quadruples in the graph of
$\lambda$ in each variable. Freiman pieces, and then exact cubes, follow by standard
arguments. Theorem~\ref{S:thm:rank} then puts $\lambda$ into a
polylogarithmic rational subspace on a polynomially large set, and we
pass to its annihilator. After $s-1$ such steps we reach the
conclusion. This form of the induction avoids expanding cube integrals
in partial frequencies altogether.

\emph{Two-step pure modes.} Let $f$ live on a two-step nilmanifold and
transform by a character $\chi$ of the vertical torus. The commutator
form $\langle\chi,[\cdot,\cdot]\rangle$ on the horizontal Lie algebra
must then have polylogarithmic rank if $f$ has a large norm. Splitting
off one cube direction $a$ turns $f$ into functions $f_a$ on the
horizontal torus. Derivatives in $a$ and in the other directions commute
up to explicit phases. The torus induction, stopped one step early,
produces partial Fourier coefficients that are matrix coefficients of a
projective representation of a locally compact group $E$ with a factor
$\R^r$, where $r$ is the rank of the alternating form on the subspace
retained by the torus argument. A four-walk argument gives a
compact set $C\subseteq E$ of large measure with $\abs{C-C}$ comparable to
$\abs C$. The Brunn--Minkowski inequality gives $\abs{C-C}\ge2^r\abs C$, so
$r$ is logarithmic. Returning to the full space adds at most twice the
codimension of this subspace to the rank.

\emph{Nilmanifolds.} Theorem~\ref{S:thm:haar} is proved by induction on the
degree $k$, in a form that bounds every layer of the quotient and a joint
tensor rank of its brackets. We first select a character of the central
group $G_k$. The dual function $D$ of $f$ is paired with $f$ on a fibre
product $H$ of two copies of $G/\Gamma$ over the horizontal torus; the
induction hypothesis on $H$ yields a kernel $L_0$, and a contraction $T$
built from it has $g=Tf$ of large norm. The map $T$ intertwines averages
over a subgroup $K$, so every quotient found for $g$ transfers back to $f$.
Passing to the invariance group of $g$ already makes the layers $i\ge2$ as
small as required, and the image of $K$ centralizes the second layer. The
horizontal layer remains. For $j=3,\ldots,k$ we single out the directions of the
$(j-1)$-th layer killed by every rational functional whose brackets have
small tensor rank. A face estimate, proved by splitting cubes along free
directions and using the induction hypothesis in degree $j-1$, shows that
translating a face of codimension $j$ by such a direction barely changes
cube integrals. These directions may therefore be promoted to weight $j$,
and a second application of the operator, quotienting only inside them,
shrinks the new $j$-th layer. After the last stage the recorded functionals
cut out the top layer, so their common radical inside the centralizer
consists of horizontal directions whose brackets land in the top. A
pure-mode bound then gives central horizontal directions of the right
codimension. A product with a flat torus is finally handled by replacing
the nilmanifold with an equidistributed polynomial orbit along a long
cyclic group, which reduces it to the torus theorem with a finite factor.

\emph{Cyclic groups.} For large primes we apply a weakened form of the
regularity theorem of Candela and Szegedy, whose proof is theirs. Their
balance criterion forces a toral target, which is a connected
nilmanifold. Theorem~\ref{S:thm:profile} then gives a test on a quotient whose
dimension and joint tensor rank of brackets are at most $CL^{s-2+\eps}$. Because the regularity theorem bounds the
complexity only by an unspecified function, we choose finite nets of
readouts and their tests before applying it. Corner completion and the
Stone--Weierstrass theorem control the residual. A Lipschitz cutoff
and a long prime transfer the result to every $N$. We realize the quotient
as the image of a subgroup of a product of unitriangular blocks of size at
most $s$, one block for each term of rank decompositions of the bracket
maps; Manners' suspension of this product makes the orbit linear and
$N$-periodic, it embeds in the product of the suspended blocks, and the
unitriangular representation of each suspended block, of bounded dimension,
makes the structure constants and commutator coordinates units without
changing the exponent.

\subsection{Conventions}\label{S:subsec:conv}

Throughout, the order ($s$ or $k$) and, where present, $\eps$ or $\alpha$ are
fixed, and all implied constants may depend on them. We call a quantity \emph{popular} if it is at least
$(\delta/2)^{C}$, \emph{low} if it is at most $CL^{C}$, and \emph{small} if
it is at most $(2/\delta)^{C}$. Here $C$ depends only on the order and
the fixed $\eps$ or $\alpha$ where present. Each proof uses only boundedly many changes of $C$.
Logarithms are to base two except where marked in the entropy arguments.

\begin{center}
\small
\begin{tabular}{@{}p{0.27\linewidth}p{0.66\linewidth}@{}}
\toprule
Symbol & Meaning \\
\midrule
$\Delta_hf$ & $f(x)\cj{f(x+h)}$ on abelian groups; $f(x)\cj{f(hx)}$
  on nilmanifolds\\
$\HK^n(G_\bullet)$ & Host--Kra cube group of a filtration
  (Definition~\ref{S:def:hk})\\
$\E(f\mid X/K)$, $P_Kf$ & average of $f$ over orbits of a subgroup $K$\\
$p_\lambda(G)$ & squared $L^2$ mass of the $\lambda$-th partial Fourier
  coefficient along $K$ (Section~\ref{S:sec:torus})\\
$f_a$ & $f(u)\cj{f(e^au)}$ on a two-step nilmanifold
  (Section~\ref{S:sec:pure})\\
$B(x,y)$ & $\langle\chi,[x,y]\rangle$, commutator form of a pure mode\\
$H=G\times_AG$ & fibre product over the horizontal torus
  (Section~\ref{S:sec:haar})\\
$\KL(\mu\|\nu)$, $\ent$ & relative entropy and entropy in nats\\
$L$ & $\log_2(2/\delta)$, or $\log_2(2K)$ in Section~\ref{S:sec:rank}\\
$\mathsf C(\g)$ & joint tensor cost of the brackets (Section~\ref{S:sec:haar})\\
\bottomrule
\end{tabular}
\end{center}

\section{Preliminaries}\label{S:sec:prelim}

This section collects standard facts in the form in which we use
them. Proofs are given when they are short or when we need a precise
variant; otherwise we give references.

\subsection{Gowers norms on compact abelian groups}
Let $X$ be a compact abelian group with Haar probability. For
$h=(h_1,\ldots,h_j)$ write $\Delta_h=\Delta_{h_j}\cdots\Delta_{h_1}$.
The operators $\Delta_a$ and $\Delta_b$ commute, and
$\Delta_hf(x)=\prod_{\omega\in\{0,1\}^j}\mathcal
C^{\abs\omega}f(x+\omega\cdot h)$. Since $\E_{x,u}G(x)\cj{G(x+u)}=
\abs{\E G}^2$ for every bounded $G$, we have for $s\ge1$
\begin{equation}\label{S:eq:us-mean}
  \norm{f}_{U^s}^{2^s}=\E_{h\in X^{s-1}}\Bigl|\E_x\Delta_hf(x)\Bigr|^2 .
\end{equation}
For functions $f_\omega$ indexed by $\omega\in\{0,1\}^s$, the
Gowers--Cauchy--Schwarz inequality states
\begin{equation}\label{S:eq:gcs-abelian}
 \Bigl|\E_{x,h}\prod_\omega\mathcal C^{\abs\omega}f_\omega(x+\omega\cdot h)\Bigr|
 \le\prod_\omega\norm{f_\omega}_{U^s},
\end{equation}
and $\norm{\cdot}_{U^s}$ is a seminorm, a norm for $s\ge2$. These are
due to Gowers; see \cite[Lemma A.4]{CS} and the references there. On
$X$ we also use the elementary bounds $\norm{f}_{U^2}^4=
\sum_\xi\abs{\dual f(\xi)}^4\le\max_\xi\abs{\dual f(\xi)}^2\norm f_2^2$
and, for $s\ge2$, $\norm{e(\xi\cdot)}_{U^s}=1$ for every character $\xi$.

\subsection{Nilmanifolds and rational subgroups}
We follow Green and Tao \cite[Definitions 1.1, 1.10, 2.1, 2.4]{GT}.
A \emph{filtration} of degree $k$ on a connected and simply connected
nilpotent Lie group $G$ is a sequence
$G=G_0=G_1\supseteq G_2\supseteq\cdots\supseteq G_{k+1}=\{1\}$ of closed
connected subgroups with $[G_i,G_j]\subseteq G_{i+j}$. Here
$[g,h]=ghg^{-1}h^{-1}$. A central commutator agrees with $g^{-1}h^{-1}gh$. A lattice
$\Gamma\le G$ is a discrete cocompact subgroup, and a closed connected
subgroup $H$ is \emph{rational} if $H\cap\Gamma$ is cocompact in $H$. We
always assume that each $G_i$ is rational; we then call $G/\Gamma$ a
\emph{filtered nilmanifold}. Its Lie algebra is $\g$, with
$\g_i=\Lie G_i$, and $\exp:\g\to G$ is a diffeomorphism.

We use the following facts from the classical theory of Mal'cev; see
\cite[\S2 and Appendix A]{GT} and the references given there. Let
$\g_\Q$ be the $\Q$-span of $\log\Gamma$.
\begin{enumerate}
\item Since $\exp$ is a bijection, every closed connected subgroup is
$\exp\h$ for a Lie subalgebra $\h$, and the intersection of two closed
connected subgroups is $\exp$ of the intersection of their Lie algebras,
hence connected.
\item $\g_\Q$ is a Lie algebra over $\Q$ with $\g=\g_\Q\otimes\R$, and
an element $g$ satisfies $g^r\in\Gamma$ for some integer $r\ge1$ if and only if
$\log g\in\g_\Q$.
\item A closed connected subgroup $H$ is rational if and only if
$\Lie H$ is spanned by elements of $\g_\Q$. Hence the intersection of two
rational subgroups is rational, and
$\exp\h$ is rational for every Lie subalgebra $\h$ spanned by elements
of $\g_\Q$.
\item If $N$ is a rational normal subgroup, then $\Gamma N/N$ is a
lattice in $G/N$, the images of rational subgroups are rational, and
preimages of rational subgroups of $G/N$ are rational.
\item If every $G_i$ is rational there is a Mal'cev basis adapted to
$G_\bullet$ \cite[Proposition A.9]{GT}.
\end{enumerate}

\begin{definition}[Bases, rationality and metric]\label{S:def:metric}
A \emph{Mal'cev basis} $X_1,\ldots,X_D$ of $\g$ adapted to $G_\bullet$
is as in \cite[Definition 2.1]{GT}: terminal segments span ideals, each
$\g_i$ is a terminal segment, every $g\in G$ is uniquely
$\exp(t_1X_1)\cdots\exp(t_DX_D)$, and $\Gamma$ is the set of points with
integral coordinates $t_i$. The basis has \emph{Lie rationality} $Q$ if
the structure constants $c_{ijl}$ in $[X_i,X_j]=\sum_lc_{ijl}X_l$ are
rationals of height at most $Q$ \cite[Definition 2.4]{GT}. It has
\emph{commutator height} $M$ if the ordered coordinates of every
commutator $[\exp X_i,\exp X_j]$ are integers bounded by $M$ in absolute
value. We compare conventions with Manners
\cite[Definition C.5]{M} below. The right-invariant chain metric $d$ on $G$
and $G/\Gamma$ is the one of \cite[Definition 2.2]{GT}.
\end{definition}

Thus \emph{unit Lie rationality} means that every structure constant
lies in $\{-1,0,1\}$, and \emph{unit commutator height} means that every
basic commutator has ordered coordinates in $\{-1,0,1\}$.

Manners uses $g^{-1}h^{-1}gh$. To transfer either existential bound,
replace every basis vector by its negative. The new basic elements are
the inverses of the old ones, so their commutators in his convention are
the old commutators in ours. Ordered coordinates change sign and the
lattice is unchanged. Both the chain and word metrics agree before and
after this change, and the Lie structure constants change sign. Thus the
two height bounds transfer together. The group heights need not agree
if one keeps the same basis while switching conventions.

\subsection{Host--Kra cubes}
A face of $\{0,1\}^{n}$ is a set obtained by fixing some coordinates; its
codimension is the number of fixed coordinates. The \emph{upper face}
$F_U$, for $U\subseteq[n]$, fixes the coordinates in $U$ to be $1$.

\begin{definition}[Host--Kra cubes]\label{S:def:hk}
For a filtration $G_\bullet$ and $n\ge0$, the group $\HK^n(G_\bullet)$
is the subgroup of $G^{\{0,1\}^{n}}$ generated by the
elements $g^F$, where $F$ is a face, $g\in G_{\codim F}$, and $g^F$
equals $g$ on $F$ and $1$ off $F$ \cite[Definition C.3]{M},
\cite[Definition B.2]{GTZ}. Write $G^{+1}_\bullet=(G_{j+1})_{j\ge0}$
for the shifted filtration.
\end{definition}

\begin{lemma}\label{S:lem:hk}
Let $G_\bullet$ be a filtration of degree $k$ on $G$.
\begin{enumerate}
\item $\HK^n(G_\bullet)=\exp\h$, where $\h$ is the span of the vectors
$X^{F}$ with $F$ a face and $X\in\g_{\codim F}$. The upper faces alone
already span $\h$.
\item $(c_0,c_1)\in\HK^{n+1}(G_\bullet)$ if and only if
$c_0\in\HK^n(G_\bullet)$ and $c_1c_0^{-1}\in\HK^n(G^{+1}_\bullet)$, and
$\HK^n(G^{+1}_\bullet)$ is normal in $\HK^n(G_\bullet)$. Here $c_0$ and
$c_1$ are the restrictions to $\omega_{n+1}=0$ and $\omega_{n+1}=1$.
\item Let $\Gamma$ be a lattice for which each $G_i$ is rational, and
put $\HK^n(\Gamma_\bullet)=\HK^n(G_\bullet)\cap\Gamma^{\{0,1\}^{n}}$. This group is cocompact in $\HK^n(G_\bullet)$, and the
same holds for every filtration by rational subgroups indexed from any
level, in particular for $G^{+1}_\bullet$. The natural map identifies
$\HK^n(G_\bullet)/\HK^n(\Gamma_\bullet)$ with the closed set
$\HK^n(G/\Gamma)$ of cubes of $G/\Gamma$, the images of
$\HK^n(G_\bullet)$ in $(G/\Gamma)^{\{0,1\}^{n}}$.
\item $\HK^n(G_\bullet)$ is invariant under the maps of
$G^{\{0,1\}^{n}}$ induced by permutations and reflections of
the coordinates of $\{0,1\}^{n}$.
\item If $Q\le G$ is a rational normal subgroup and $Q_i=Q\cap G_i$, then
$\HK^n(Q_\bullet)=\HK^n(G_\bullet)\cap Q^{\{0,1\}^{n}}$, a rational normal
subgroup of $\HK^n(G_\bullet)$. If $G'_\bullet$ is a second filtration with
$G_i\le G'_i$ for all $i$, then $\HK^n(G_\bullet)\le\HK^n(G'_\bullet)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), $[X^F,Y^{F'}]=[X,Y]^{F\cap F'}$, which vanishes if $F\cap
F'=\emptyset$ and otherwise lies in $\h$ because
$\codim(F\cap F')\le\codim F+\codim F'$. Thus $\h$ is a Lie subalgebra
and $\exp\h$ is a closed connected subgroup containing every generator
$\exp(X)^F=\exp(X^F)$. Conversely $\exp\h$ is generated by the
one-parameter groups $t\mapsto\exp(tX^F)$, which lie in
$\HK^n(G_\bullet)$. For the second claim, if $F$ fixes the coordinates
in $S$ to $\eps_i$ then
$\ind_F(\omega)=\prod_{i\in S}(\eps_i\omega_i+(1-\eps_i)(1-\omega_i))$ is
a signed sum of $\ind_{F_T}$ with $T\subseteq S$, and
$\g_{\abs S}\subseteq\g_{\abs T}$. Part (2) is the observation in the proof
of \cite[Theorem B.3]{GTZ}: the generators of $\HK^{n+1}$ supported on
faces $F\times\{0,1\}$ give the diagonal copy of $\HK^n(G_\bullet)$,
those on $F\times\{1\}$ give $\{1\}\times\HK^n(G^{+1}_\bullet)$, and
the latter is normalized by the former. For (3), the Lie algebra $\h$
of part (1) is spanned by the vectors $X^F$ with $X$ in the rational
subspaces $\g_{\codim F}$, so $\HK^n(G_\bullet)$ is a rational subgroup of
$G^{\{0,1\}^{n}}$ with respect to the lattice
$\Gamma^{\{0,1\}^{n}}$ by fact (3). Hence its intersection with
$\Gamma^{\{0,1\}^{n}}$ is cocompact, and the injective
continuous map from the compact quotient onto $\HK^n(G/\Gamma)$ is a
homeomorphism. The same argument applies to $G^{+1}_\bullet$. That
$\HK^n(\Gamma_\bullet)$ is generated by the elements $\gamma^F$ with
$\gamma\in\Gamma\cap G_{\codim F}$ is \cite[Proposition C.9]{M} (see also
\cite[(E.1)]{GTZ}), but we shall not need it. Part (4) holds because
these maps permute the faces and preserve their codimensions. For (5),
write an element $Y$ of the Lie algebra in (1) as $\sum_UX_U^{F_U}$ over upper
faces with $X_U\in\g_{\abs U}$; the $X_U$ are recovered from the values of
$Y$ by M\"obius inversion, $X_U=\sum_{T\subseteq U}(-1)^{\abs{U\setminus
T}}Y(\ind_T)$. If all values lie in $\Lie Q$, then $X_U\in\Lie Q\cap\g_{\abs
U}=\Lie Q_{\abs U}$. Hence the Lie algebra of $\HK^n(G_\bullet)\cap
Q^{\{0,1\}^{n}}$, which is connected because $\exp$ is bijective, is that
of $\HK^n(Q_\bullet)$. Normality follows from normality of $Q$, and
rationality from (3). The last claim is clear from the definition.
\end{proof}

The cube space $\HK^n(G/\Gamma)$ carries the Haar probability
$\mu^{[n]}$ of the homogeneous space
$\HK^n(G_\bullet)/\HK^n(\Gamma_\bullet)$. The Gowers norm of
$f:G/\Gamma\to\C$ is
\[
 \norm f_{U^n(G/\Gamma)}^{2^n}=\int\prod_{\omega\in\{0,1\}^{n}}
     \mathcal C^{\abs\omega}f(c(\omega))\,d\mu^{[n]}(c).
\]
For an abelian group with the filtration $X=X_0=X_1$, $X_2=0$ this is
the norm above, since $\HK^n$ then consists of the affine cubes.

\subsection{Disintegration along normal subgroups}
Every homogeneous space $\cG/\Lambda$ of a connected nilpotent Lie group
by a lattice carries a unique $\cG$-invariant probability measure. We use
this through the following lemma, which replaces all conditioning
arguments below.

\begin{lemma}[Fibration]\label{S:lem:fibration}
Let $\cG$ be a connected and simply connected nilpotent Lie group,
$\Lambda$ a lattice, and $\cS\trianglelefteq\cG$ a closed connected normal
subgroup such that $\cS\cap\Lambda$ is cocompact in $\cS$. Then:
\begin{enumerate}
\item each orbit $O=\cS c\Lambda=c\cS\Lambda$ is compact, and the map
$s\mapsto cs\Lambda$ carries the Haar probability of $\cS/(\cS\cap\Lambda)$
to the unique $\cS$-invariant probability $m_O$ on $O$, for every
representative $c$ of $O$;
\item the Haar probability $\mu$ of $\cG/\Lambda$ satisfies
$\mu=\int m_O\,d\bar\mu(O)$, where $\bar\mu$ is the Haar probability
of $\cG/\cS\Lambda$.
\end{enumerate}
In particular, for bounded Borel $\Phi$ on $\cG/\Lambda$,
\[
 \int\Phi\,d\mu=\int\Bigl(\int_{\cS/(\cS\cap\Lambda)}
   \Phi(c_Os\Lambda)\,ds\Bigr)d\bar\mu(O),
\]
where $c_O$ is any representative of $O$. The inner integral equals
$\int\Phi\,dm_O$, so it does not depend on the choice, and it is a Borel
function of $O$: for continuous $\Phi$ it is continuous, and the bounded
Borel $\Phi$ for which it is Borel form a monotone class. If $\Phi$ is
changed on a $\mu$-null set, the inner integral is unchanged for
$\bar\mu$-almost every $O$, by (2) for the indicator of the null set. Thus for an element of
$L^\infty(\mu)$ the formula holds with the inner integrals defined
$\bar\mu$-almost everywhere.
\end{lemma}

\begin{proof}
Since $\cS$ is normal, $\cS c=c\cS$ and $O\cong\cS/(\cS\cap
c\Lambda c^{-1})=\cS/c(\cS\cap\Lambda)c^{-1}$ is compact. The image of
the Haar probability of $\cS/(\cS\cap\Lambda)$ under $s\mapsto cs\Lambda$
is well defined, since $s$ and $s\lambda$ with $\lambda\in\cS\cap\Lambda$ have the
same image. Left multiplication by $s'\in\cS$ on $O$ corresponds to left
multiplication by $c^{-1}s'c\in\cS$ on the parameter, which preserves the
Haar probability of $\cS/(\cS\cap\Lambda)$. Uniqueness of the invariant
probability on the compact homogeneous space $O$ gives (1). The orbit space $\cG/\cS\Lambda$ is the quotient of
$\cG/\cS$ by the image of $\Lambda$, which is a lattice by fact (4)
above. The measure $\nu=\int m_O\,d\bar\mu(O)$ is a probability on
$\cG/\Lambda$, and for $g\in\cG$ we have $g_*m_O=m_{gO}$, because $g_*m_O$
is a probability on $gO$ invariant under $g\cS g^{-1}=\cS$. Since
$\bar\mu$ is invariant, so is $\nu$, and uniqueness gives $\nu=\mu$.
\end{proof}

\subsection{Consequences for cubes}
We record the facts about cube measures that we use.

\begin{lemma}\label{S:lem:cube-facts}
Let $G/\Gamma$ be a filtered nilmanifold of degree $k$ and $n\ge1$.
\begin{enumerate}
\item\emph{(Vertices.)} Under $\mu^{[n]}$ the vertex $c(0)$ and its
neighbours $c(e_1),\ldots,c(e_n)$ are independent and Haar distributed.
In particular each vertex is Haar distributed.
\item\emph{(Splitting.)} Write $S=\HK^n(G^{+1}_\bullet)$. Then
$\mu^{[n+1]}=\int m_\Omega\otimes m_\Omega\,d\nu(\Omega)$, where $\Omega$
runs over the orbits of $S$ on $\HK^n(G/\Gamma)$ with the image $\nu$ of
$\mu^{[n]}$, and the two factors are the lower and upper faces.
\item\emph{(Gowers--Cauchy--Schwarz.)} For bounded measurable
$f_\omega$, $\bigl|\int\prod_\omega\mathcal C^{\abs\omega}
f_\omega(c(\omega))\,d\mu^{[n]}\bigr|\le\prod_\omega\norm{f_\omega}_{U^n}$,
and $\norm\cdot_{U^n}$ is a seminorm.
\item\emph{(Four vertices.)} If $n\ge3$ and $\abs f\le1$ then
$\norm f_{U^n}^{2^n}\le\norm f_1^4\le\norm f_2^4$.
\item\emph{(Quotients and covers.)} If $N$ is a rational normal
subgroup, the map $\HK^n(G/\Gamma)\to\HK^n(G/N\Gamma)$ carries
$\mu^{[n]}$ to $\mu^{[n]}$, so pulled-back functions have the same
norms. The same holds for the covering map $G/\Gamma'\to G/\Gamma$ for
a sublattice $\Gamma'$ of finite index.
\item\emph{(Telescoping.)} If $\abs{f_\omega},\abs{f'_\omega}\le1$ then
the cube integrals of $(f_\omega)$ and $(f'_\omega)$ differ by at most
$\sum_\omega\norm{f_\omega-f'_\omega}_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The vertex map $c\mapsto(c(0),c(e_1),\ldots,c(e_n))$ is a
homomorphism from $\HK^n(G_\bullet)$ to $G^{n+1}$. It is onto, and maps
$\HK^n(\Gamma_\bullet)$ onto $\Gamma^{n+1}$, because
$\prod_i(g_ig_0^{-1})^{F_{\{i\}}}\cdot g_0^{\{0,1\}^{n}}$
has these vertices and uses only $G_1=G$ on faces of codimension one. The
image of $\mu^{[n]}$ is therefore an invariant probability on
$(G/\Gamma)^{n+1}$, hence Haar.

(2) Apply Lemma~\ref{S:lem:fibration} to $\cG=\HK^{n+1}(G_\bullet)$, the
lattice $\HK^{n+1}(\Gamma_\bullet)$ and $\cS=\{1\}\times S$, which is
normal by Lemma~\ref{S:lem:hk}(2) and meets the lattice in
$\{1\}\times(S\cap\Gamma^{\{0,1\}^{n}})$, which is cocompact by
Lemma~\ref{S:lem:hk}(3). Two cubes lie in the same $\cS$-orbit exactly when
their lower faces agree modulo $\HK^n(\Gamma_\bullet)$, since diagonal
lattice cubes belong to the lattice. Hence the orbit space is
$\HK^n(G/\Gamma)$ with its Haar measure $\mu^{[n]}$. An $\cS$-orbit fixes the
lower face and moves the upper face through the $S$-orbit of the lower
face, so by Lemma~\ref{S:lem:fibration}(1) the upper face is distributed by
$m_\Omega$ given the lower face in $\Omega$. Disintegrating $\mu^{[n]}$
itself over $S$-orbits, by Lemma~\ref{S:lem:fibration} again, gives the
formula.

(3) By (2) and the Cauchy--Schwarz inequality,
$\abs{\int\Phi_0(c_0)\Phi_1(c_1)}^2\le\int\Phi_0(c_0)\cj{\Phi_0(c_1)}
\cdot\int\Phi_1(c_0)\cj{\Phi_1(c_1)}$ for bounded $\Phi_0,\Phi_1$ on
$\HK^n(G/\Gamma)$. The cube measure is invariant under the permutations of
the coordinates of $\{0,1\}^{n}$, by Lemma~\ref{S:lem:hk}(4). Applying the inequality once in each direction gives
the Gowers--Cauchy--Schwarz inequality in the usual way \cite[Lemma
3.8]{GT3}, \cite[Lemma A.4]{CS}. The seminorm property follows as for
abelian groups; see \cite[Lemma A.4]{CS}.

(4) By (1), $\abs{\int\prod\mathcal C^{\abs\omega}f(c(\omega))}\le\int
\abs{f(c(0))}\abs{f(c(e_1))}\abs{f(c(e_2))}\abs{f(c(e_3))}=\norm f_1^4$.

(5) Both maps are equivariant for surjective homomorphisms of cube groups
that carry lattices into lattices, so the image measure is invariant and
therefore Haar.

(6) Change one vertex function at a time and use (1).
\end{proof}

\subsection{Averages over subgroups}
For a rational normal subgroup $N$ of $G$, every $N$-orbit $Nx$ in
$G/\Gamma$ is compact, and we put
\[
          P_Nf(x)=\E(f\mid G/N\Gamma)(x)=\int f\,dm_{Nx},
\]
using the orbit measures of Lemma~\ref{S:lem:fibration} with $\cS=N$. By
that lemma, $P_N$ is the orthogonal projection of $L^2(G/\Gamma)$ onto
the $N$-invariant functions. It commutes with left translation by every
element of $G$, and $\norm{P_Jf}_2\le\norm{P_Nf}_2$ when $N\le J$ are both
rational normal. On a compact abelian group $X$ and a closed subgroup
$K$ we use the same notation $P_K$ for the average over $K$-cosets.

\begin{lemma}[Central characters]\label{S:lem:top}
Let $G/\Gamma$ have degree $k\ge2$, let $Z\le G_k$ be a central rational
subgroup, and for a character $\chi$ of the torus $Z/(Z\cap\Gamma)$ and a
bounded measurable $f$ let $f_\chi(x)=\int_{Z/(Z\cap\Gamma)}f(zx)\cj{\chi(z)}\,dz$.
\begin{enumerate}
\item For bounded measurable $f_\omega$, $\omega\in\{0,1\}^{k+1}$,
\[
 \int\prod_\omega\mathcal C^{\abs\omega}f_\omega(c(\omega))\,d\mu^{[k+1]}(c)=
 \sum_\chi\int\prod_\omega\mathcal C^{\abs\omega}f_{\omega,\chi}(c(\omega))\,d\mu^{[k+1]}(c),
\]
where the series converges absolutely.
\item $\norm f_{U^{k+1}}^{2^{k+1}}=\sum_\chi\norm{f_\chi}_{U^{k+1}}^{2^{k+1}}$.
If $\abs f\le1$ and $\norm f_{U^{k+1}}\ge\delta$, some $\chi$ has
$\norm{f_\chi}_{U^{k+1}}\ge\delta^2$. Each $f_\chi$ of a $1$-bounded $f$ is
$1$-bounded, and $P_Nf_\chi=(P_Nf)_\chi$ for every rational normal $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On $(k+1)$-cubes the elements of $Z^{\{0,1\}^{k+1}}$ lying in
$\HK^{k+1}(G_\bullet)$ are exactly the configurations spanned by faces of
codimension at most $k$, that is, the configurations $(z_\omega)$ with
$\prod_\omega z_\omega^{(-1)^{\abs\omega}}=1$. Multiplying a cube by such a
configuration preserves $\mu^{[k+1]}$. Suppose first that each $f_\omega$ has
finitely many nonzero components $f_{\omega,\chi}$. The cube integral then
expands into a finite sum over tuples $(\chi_\omega)$, and averaging over the
configurations multiplies the term of a tuple by the average of the
character $(z_\omega)\mapsto\prod_\omega\chi_\omega(z_\omega)^{(-1)^{\abs\omega}}$, which
vanishes unless all $\chi_\omega$ are equal. In general, for a vertex $\omega_0$ and
two of its neighbours, which are independent and Haar distributed under
$\mu^{[k+1]}$ by Lemma~\ref{S:lem:cube-facts}(1),
\[
 \Bigl|\int\prod_\omega\mathcal C^{\abs\omega}f_{\omega,\chi}\,d\mu^{[k+1]}\Bigr|\le
 \prod_{\omega\ne\omega_0,\omega_1,\omega_2}\norm{f_\omega}_\infty
 \prod_{l=0}^2\norm{f_{\omega_l,\chi}}_2 ,
\]
and by H\"older's inequality and Parseval along $Z$,
$\sum_\chi\prod_{l\le2}\norm{f_{\omega_l,\chi}}_2\le\prod_{l\le2}\norm{f_{\omega_l}}_2$.
So the series converges absolutely. Replace each $f_\omega$ by its Fej\'er means
$f_\omega^{(M)}$ along $Z$, whose components are $w_M(\chi)f_{\omega,\chi}$ with
weights $0\le w_M\le1$ tending to one. The identity holds for the means; as
$M\to\infty$ the left side converges by Lemma~\ref{S:lem:cube-facts}(6), and
the right side by dominated convergence.

(2) The identity is (1) with all $f_\omega=f$. For the second claim, by
Lemma~\ref{S:lem:cube-facts}(4)
$\norm{f_\chi}_{U^{k+1}}^{2^{k}}\le\norm{f_\chi}_2^2$, so
$\delta^{2^{k+1}}\le\max_\chi\norm{f_\chi}_{U^{k+1}}^{2^k}\sum_\chi
\norm{f_\chi}_2^2\le\max_\chi\norm{f_\chi}_{U^{k+1}}^{2^k}$. The last
claims hold because $P_N$ commutes with central translations.
\end{proof}

\subsection{Polynomial maps}
A map $g$ from a filtered group $H_\bullet$ to $G_\bullet$ is
\emph{polynomial} if it maps $\HK^n(H_\bullet)$ into $\HK^n(G_\bullet)$ for
every $n$; for $H=\Z^t$ with the standard filtration this agrees with
the definition through iterated derivatives \cite[Theorem B.3]{GTZ}.
Polynomial maps form a group under pointwise multiplication (the
Lazard--Leibman theorem, \cite[Corollary B.4]{GTZ}), translates and
compositions with filtration-preserving homomorphisms are polynomial, and
every $g\in\mathrm{poly}(\Z,G_\bullet)$ has a unique Taylor expansion
$g(n)=g_0g_1^{\binom n1}\cdots g_k^{\binom nk}$ with $g_i\in G_i$
\cite[Lemma A.5]{CS}. We extend $g$ to real arguments by
$g(t)=g_0g_1^{\binom t1}\cdots g_k^{\binom tk}$, with real powers
$h^x=\exp(x\log h)$ and $\binom tj=t(t-1)\cdots(t-j+1)/j!$. Fix an adapted
Mal'cev basis and say that its $i$-th vector has weight $w_i$ if it lies in
$\g_{w_i}$ but not in $\g_{w_i+1}$. The coordinates of the second kind of
$g(t)$ are polynomials in $t$, because the passage between coordinates of the
first and second kind and the group law are polynomial in coordinates
\cite[Lemmas A.2 and A.3]{GT}. At integers they are the coordinates of $g(n)$,
and by \cite[Lemma 6.7]{GT} the $i$-th coordinate of $g(n)$ is a polynomial in
$n$ of degree at most $w_i$. A polynomial in $t$ is determined by its values on
$\Z$, so the $i$-th coordinate of $g(t)$ is a polynomial of degree at most
$w_i$. A polynomial map $\Z\to G/\Gamma$ means a map that
sends cubes of $\Z$ to cubes of $G/\Gamma$. Every such map lifts to a
polynomial map $\Z\to G$ \cite[Proposition C.17]{M},
\cite[Proposition 6.3]{CS}.

\section{Sparse rational rank on finite abelian groups}\label{S:sec:rank}

This section proves Theorem~\ref{S:thm:rank} and shows that its exponent
$k-1$ cannot be lowered. Throughout, $k\ge1$ is fixed, $H$ is a finite
abelian group, $A\subseteq H$, and $q:A\to V$ takes values in a vector
space over $\Q$. A \emph{$k$-cube} is a tuple $(x,h_1,\ldots,h_k)\in
H^{k+1}$, its vertices are the points $x+\omega\cdot h$, and it is
\emph{internal} if all vertices lie in $A$. Probabilities refer to uniform
choices of the tuple unless stated otherwise, and $L=\log_2(2K)$. In this
section natural logarithms are written $\ln$ and are used for all
entropies. The proof does not proceed by induction on $k$. One law on
completed cubes of a large fixed dimension, chosen by minimizing an
entropy functional, makes the labels on its support satisfy sharp tail
bounds, and the vanishing alternating sums then bound their rank.

\subsection{Boolean degree}
Every function $\ell:\{0,1\}^{m}\to V$ is uniquely a
multilinear polynomial $\ell(\omega)=\sum_{S\subseteq[m]}c_S\prod_{i\in
S}\omega_i$, with $c_S=\sum_{T\subseteq S}(-1)^{\abs{S\setminus
T}}\ell(\ind_T)$ by M\"obius inversion. We say that $\ell$ has
\emph{Boolean degree less than $k$} if $c_S=0$ whenever $\abs S\ge k$. The
alternating sum of $\ell$ over a face is, up to sign, the iterated
difference of $\ell$ in the free directions of the face.

\begin{lemma}\label{S:lem:boolean}
Let $m\ge k$. Then $\ell$ has Boolean degree less than $k$ if and only if
its alternating sum vanishes on every $k$-dimensional face of
$\{0,1\}^{m}$. In that case it vanishes on every face of
dimension at least $k$.
\end{lemma}

\begin{proof}
The difference of $\ell$ in the directions of a set $S$, taken at a
point $\eps$ with $\eps_i=0$ for $i\in S$, equals
$\sum_{U\supseteq S}c_U\prod_{i\in U\setminus S}\eps_i$. If $c_U=0$ for
$\abs U\ge k$, this vanishes whenever $\abs S\ge k$. Conversely, the
difference over an $l$-face with $l\ge k$ is an alternating sum of
differences over $k$-faces, and at $\eps=0$ it equals $c_S$, so
vanishing on $k$-faces forces $c_S=0$ for all $\abs S\ge k$.
\end{proof}

\subsection{Completion}
For $m\ge k$ let $\alpha_m$ denote the probability that a uniform
$m$-cube is internal and its labelling $\omega\mapsto q(x+\omega\cdot h)$
has Boolean degree less than $k$; we call such cubes \emph{completed}.

\begin{lemma}[Completion]\label{S:lem:completion}
Let $m\ge k$, let $\mathcal E_m\subseteq H^{m+1}$ be a set of completed
$m$-cubes of probability $\alpha>0$, and put
$R=\binom{m}{k-1}2^{m-k+1}$, the number of $(k-1)$-faces of
$\{0,1\}^{m}$. Then the set of completed $(m+1)$-cubes whose
two $m$-dimensional faces $\omega_{m+1}=0$ and $\omega_{m+1}=1$ lie in
$\mathcal E_m$ has probability at least
$(\alpha/2R)^R(\alpha/2)^2$.
\end{lemma}

\begin{proof}
For a $(k-1)$-face $\Phi$ of $\{0,1\}^{m}$ with free directions
$S$, and steps $h_S$, let $p(\sigma\mid h_S)$ be the probability over a
uniform base $y\in H$ that the $(k-1)$-cube $(y;h_S)$ is internal with
alternating sum $\sigma$. Call $\sigma$ \emph{rare} for $h_S$ if
$p(\sigma\mid h_S)<\beta:=\alpha/(2R)$. Since $m\ge k$, there is a direction
$j\notin S$, and the face $\Phi$ has a parallel mate $\Phi'$ along $j$.
In a completed cube the alternating sum over the $k$-face spanned by
$\Phi$ and $\Phi'$ vanishes, so $\Phi$ and $\Phi'$ have the same
alternating sum. Given $h_S$, the bases of $\Phi$ and $\Phi'$ are
independent and uniform, because they differ by $\pm h_j$ and $x$ is
uniform. Hence the probability that a cube of $\mathcal E_m$ has a rare
sum on $\Phi$ is at most $\E_{h_S}\sum_{\sigma\text{ rare}}p(\sigma\mid
h_S)^2\le\beta$. Discarding the cubes with a rare face leaves a set
$\mathcal E'\subseteq\mathcal E_m$ of probability at least $\alpha-R\beta=\alpha/2$.

Fix the steps $h=(h_1,\ldots,h_m)$, and let $a(h)$ be the probability over
$x$ that $(x;h)\in\mathcal E'$. Group these $x$ by the list of their $R$
face sums. Each sum is non-rare for its steps, so it takes at most
$1/\beta$ values, and there are at most $\beta^{-R}$ lists. By
Cauchy--Schwarz, two independent bases $x,x'$ lie in $\mathcal E'$ with the
same list with probability at least $\beta^Ra(h)^2$. Averaging over $h$
and using $\E a(h)^2\ge(\E a(h))^2$ gives probability at least
$\beta^R(\alpha/2)^2$. Join such a pair into the $(m+1)$-cube
$(x;h_1,\ldots,h_m,x'-x)$; for independent uniform $x,x',h$ this is a
uniform $(m+1)$-cube. Its two $m$-faces lie in $\mathcal E'$, and each new
$k$-face consists of a $(k-1)$-face of the lower cube and the corresponding
face of the upper cube, which have equal sums. By
Lemma~\ref{S:lem:boolean} the joined cube is completed.
\end{proof}

\begin{corollary}\label{S:cor:completion}
Let $n\ge k$ and let $\mathcal E$ be as in Theorem~\ref{S:thm:rank}.
The completed $n$-cubes have probability at least $K^{-C(n,k)}$.
\end{corollary}

\begin{proof}
A $k$-cube of $\mathcal E$ is completed, since on $\{0,1\}^{k}$
Boolean degree less than $k$ means that the single top alternating sum
vanishes. Start with $\mathcal E_k=\mathcal E$, of probability at least
$1/K$, and apply Lemma~\ref{S:lem:completion} $n-k$ times.
\end{proof}

\subsection{An entropy law on completed cubes}
Fix $n\ge k$. A point $y=(x,h_1,\ldots,h_n)$ of $H^{n+1}$ has the vertices
$X_\omega(y)=x+\omega\cdot h$, $\omega\in\{0,1\}^n$. Let $U$ be the uniform law
on $H^{n+1}$ and $U_H$ the uniform law on $H$. For a law $\lambda$ on
$H^{n+1}$ write $X_\omega\lambda$ for the law of the vertex $X_\omega$, and
\[
 \KL(\lambda)=\KL(\lambda\|U),\qquad
 \KL_\omega(\lambda)=\KL(X_\omega\lambda\|U_H)=\ln\abs H-\ent(X_\omega).
\]
Averages over $\omega$ are uniform averages over $\{0,1\}^n$.

\begin{lemma}[Stars]\label{S:lem:stars}
For every law $\lambda$ on $H^{n+1}$,
$\KL(\lambda)\ge(n+1)\E_\omega\KL_\omega(\lambda)$.
\end{lemma}

\begin{proof}
Fix $\omega$ and let $S(\omega)$ consist of $\omega$ and its $n$ neighbours
$\omega\oplus e_i$. The map $y\mapsto(X_v(y))_{v\in S(\omega)}$ is a bijection
of $H^{n+1}$, since $X_{\omega\oplus e_i}-X_\omega=\pm h_i$ and $x=X_\omega-\omega\cdot
h$. Relative entropy is invariant under bijections, and $U$ is carried to
the uniform law. By subadditivity of entropy,
\[
 \KL(\lambda)=(n+1)\ln\abs H-\ent\bigl((X_v)_{v\in S(\omega)}\bigr)\ge
 \sum_{v\in S(\omega)}\KL_v(\lambda).
\]
Average over $\omega$. Each vertex lies in exactly $n+1$ of the sets
$S(\omega)$.
\end{proof}

\begin{lemma}[Minimizer]\label{S:lem:minimizer}
Let $E\subseteq H^{n+1}$ have $U(E)=\rho>0$, and let $\nu$ minimize
\[
 \Phi(\lambda)=\KL(\lambda)-\frac{n+1}2\,\E_\omega\KL_\omega(\lambda)
\]
among laws $\lambda$ supported in $E$. Then $\KL(\nu)\le2\ln(1/\rho)$, and every
law $\mu$ with $\supp\mu\subseteq\supp\nu$ satisfies
\begin{equation}\label{S:eq:variational}
 \KL(\mu\|\nu)\ge\frac{n+1}2\,\E_\omega\KL(X_\omega\mu\|X_\omega\nu).
\end{equation}
\end{lemma}

\begin{proof}
A minimizer exists by continuity on a compact simplex. By
Lemma~\ref{S:lem:stars}, $\Phi(\lambda)\ge\KL(\lambda)/2$. The uniform law $U_E$ on
$E$ has $\KL(U_E)=\ln(1/\rho)$, so $\KL(\nu)\le2\Phi(\nu)\le2\Phi(U_E)\le
2\ln(1/\rho)$. For a map $T$ equal to the identity or to a vertex $X_\omega$,
and laws with $\supp T\mu\subseteq\supp T\nu$,
\[
 \ent(T\mu)-\ent(T\nu)=-\KL(T\mu\|T\nu)-\sum_y(T\mu-T\nu)(y)\ln T\nu(y),
\]
and the last sum is linear in $\mu-\nu$. Hence
$\Phi(\mu)-\Phi(\nu)=\KL(\mu\|\nu)-\frac{n+1}2\E_\omega\KL(X_\omega\mu\|X_\omega\nu)
+\mathcal L(\mu-\nu)$ for a linear functional $\mathcal L$. Put
$\nu_t=\nu+t(\mu-\nu)$. Since $\supp\mu\subseteq\supp\nu$, $\nu_t$ is a law
supported in $E$ for all $t$ in an interval around $0$, the divergence
terms for $\nu_t$ are $O(t^2)$, and
$\Phi(\nu_t)-\Phi(\nu)=t\mathcal L(\mu-\nu)+O(t^2)$. Minimality at an interior
point forces $\mathcal L(\mu-\nu)=0$, and then $\Phi(\mu)\ge\Phi(\nu)$ is
\eqref{S:eq:variational}.
\end{proof}

We also use the binary form of the data processing inequality: for laws
$P,Q$ on a finite set and an event $G$ with $Q(G)>0$,
\begin{equation}\label{S:eq:binary}
 P(G)\ln\frac1{Q(G)}\le\KL(P\|Q)+\ln2 ,
\end{equation}
because $\KL(P\|Q)$ is at least the divergence of the two Bernoulli laws of
$\ind_G$, which is at least $P(G)\ln(1/Q(G))-\ln2$. When $Q(G)=0$ and the
divergence is finite, $P(G)=0$ and the corresponding upper bounds on
$P(G)$ hold directly.

\subsection{Boolean polynomials}
For $f:\{0,1\}^n\to\R$ write $\norm f_p=(\E_\omega\abs{f(\omega)}^p)^{1/p}$.

\begin{lemma}\label{S:lem:walsh}
Let $0\le d<n$ and let $f:\{0,1\}^n\to\R$ have Boolean degree at most $d$.
\begin{enumerate}
\item $\max_\omega\abs{f(\omega)}\le(d+1)^{1/2}n^{d/2}\norm f_2$.
\item $\norm f_4\le3^{d/2}\norm f_2$.
\item At least a proportion $\kappa_d=1/(4\cdot9^d)$ of the points $\omega$
satisfy $\abs{f(\omega)}\ge\norm f_2/\sqrt2$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the variables $\sigma_i=1-2\omega_i\in\{\pm1\}$, a polynomial of degree at
most $d$ in the $\omega_i$ is a polynomial of degree at most $d$ in the
$\sigma_i$, so $f=\sum_{\abs S\le d}\hat f(S)\prod_{i\in S}\sigma_i$, and these
characters are orthonormal for the uniform measure. (1) By
Cauchy--Schwarz, $\abs{f(\omega)}\le\sum_{\abs S\le d}\abs{\hat f(S)}\le
(\sum_{j\le d}\binom nj)^{1/2}\norm f_2$, and $\sum_{j\le d}\binom nj\le
(d+1)n^d$. (2) Induct on the number of variables, proving the fourth moment
estimate for all $d\ge0$ at once. It holds for constants. Write $f=g+\sigma h$ with
one variable $\sigma$, where $g$ and $h$ do not involve $\sigma$, $g$ has degree
at most $d$ and $h$ at most $d-1$; if $d=0$ then $h=0$. The odd terms vanish,
so
\[
 \E f^4=\E g^4+6\E g^2h^2+\E h^4\le\bigl(\norm g_4^2+3\norm h_4^2\bigr)^2,
\]
using $\E g^2h^2\le\norm g_4^2\norm h_4^2$. By induction
$\norm f_4^2\le3^d\norm g_2^2+3\cdot3^{d-1}\norm h_2^2=3^d\norm f_2^2$. (3) This is immediate if $f=0$. Otherwise,
by the Paley--Zygmund inequality, the proportion of $\omega$ with $f(\omega)^2\ge\norm
f_2^2/2$ is at least $\frac14\norm f_2^4/\norm f_4^4\ge1/(4\cdot9^d)$.
\end{proof}

\subsection{Tails}
Let $k\ge2$ and $\eps>0$, and put $d=k-1$ and $\kappa=\kappa_d$. For $n\ge k$
put
\[
 \theta_n=\frac2{(n+1)\kappa},\qquad B_n=\bigl(2(d+1)\bigr)^{1/2}n^{d/2}.
\]
Since $\ln B_n/\ln(1/\theta_n)\to d/2$ as $n\to\infty$, we fix once and for
all $n=n(k,\eps)\ge k$ with
\begin{equation}\label{S:eq:n-choice}
 \theta_n\le\tfrac12\qquad\text{and}\qquad
 b:=\frac{\ln B_n}{\ln(1/\theta_n)}\le\frac{d+\eps}2 .
\end{equation}
A completed $n$-cube is an internal $n$-cube whose labelling
$\omega\mapsto q(X_\omega)$ has Boolean degree less than $k$. Let $E_n$ be the
set of completed $n$-cubes, $\rho=U(E_n)$, which is at least $K^{-C(n,k)}$ by
Corollary~\ref{S:cor:completion}, and let $\nu$ be a minimizer as in
Lemma~\ref{S:lem:minimizer} with $E=E_n$.

Let $V_0=\spn_\Q q(A)$, a finite-dimensional subspace of $V$ because $A$
is finite. All vertices of points of $\supp\nu$ lie in $A$. Let $W_0$ be
the real span in $V_0\otimes\R$ of the labels $q(X_\omega(y))$ with
$y\in\supp\nu$ and $\omega\in\{0,1\}^n$, and $R=\dim W_0$. If $R\ge1$, the
quadratic form $\xi\mapsto\E_\omega\E_\nu\xi(q(X_\omega))^2$ on the dual of $W_0$
is positive definite, since a functional vanishing on all these labels
vanishes on $W_0$. So there is a linear isomorphism $T:W_0\to\R^R$ such
that the vectors $Z_\omega=T(q(X_\omega))$, defined on $\supp\nu$, satisfy
\begin{equation}\label{S:eq:normalized}
 \E_\omega\E_\nu Z_\omega Z_\omega^{\mathsf T}=I_R .
\end{equation}
For $y\in\supp\nu$ and a unit vector $v\in\R^R$, the function
$\omega\mapsto v\cdot Z_\omega(y)$ is a linear image of the labelling of a
completed cube, so it has Boolean degree at most $d$.

\begin{lemma}[Tails]\label{S:lem:tails}
There is $C_1=C_1(k,\eps)$ such that for every unit vector $v\in\R^R$ and
every $t\ge0$,
\[
 \nu\Bigl(\max_\omega\abs{v\cdot Z_\omega}>C_1(1+t)^b\Bigr)\le e^{-t}.
\]
\end{lemma}

\begin{proof}
Fix $v$, write $f_y(\omega)=v\cdot Z_\omega(y)$, and put
$F(u)=\nu(\max_\omega\abs{f_y}\ge u)$. Let $u>0$ with $F(u)>0$, and let $\mu$
be $\nu$ conditioned on the event $\{\max_\omega\abs{f_y}\ge u\}$, so that
$\KL(\mu\|\nu)=\ln(1/F(u))$. On this event Lemma~\ref{S:lem:walsh}(1) gives
$\norm{f_y}_2\ge u(d+1)^{-1/2}n^{-d/2}$, so by Lemma~\ref{S:lem:walsh}(3) at
least a proportion $\kappa$ of the $\omega$ have $\abs{f_y(\omega)}\ge u/B_n$.
Hence the probabilities $p_\omega=\mu(\abs{v\cdot Z_\omega}\ge u/B_n)$ satisfy
$\E_\omega p_\omega\ge\kappa$, while
$\nu(\abs{v\cdot Z_\omega}\ge u/B_n)\le F(u/B_n)$, which is positive. The event
$\{\abs{v\cdot Z_\omega}\ge u/B_n\}$ depends only on the vertex $X_\omega$, so
\eqref{S:eq:binary} gives $\KL(X_\omega\mu\|X_\omega\nu)\ge p_\omega\ln(1/F(u/B_n))-\ln2$.
Averaging over $\omega$ and inserting this in \eqref{S:eq:variational},
\[
 \ln\frac1{F(u/B_n)}\le\theta_n\ln\frac1{F(u)}+\frac{\ln2}\kappa .
\]
Now suppose $F(u)>e^{-t}$. Iterating $j=\lceil\ln(1+t)/\ln(1/\theta_n)\rceil$
times, and using $\theta_n^j\le1/(1+t)$ and $\theta_n\le1/2$, we get
$\ln(1/F(u/B_n^j))\le1+2\ln2/\kappa=:x_*$. On the other hand, by
Chebyshev's inequality and \eqref{S:eq:normalized},
\[
 F(w)\le w^{-2}\E_\nu\max_\omega(v\cdot Z_\omega)^2\le w^{-2}\sum_\omega\E_\nu
 (v\cdot Z_\omega)^2=2^nw^{-2} .
\]
With $w=u/B_n^j$ this gives $u\le2^{n/2}e^{x_*/2}B_n^j\le2^{n/2}e^{x_*/2}B_n
(1+t)^b$, since $B_n^{\ln(1+t)/\ln(1/\theta_n)}=(1+t)^b$. Take
$C_1=2^{n/2}e^{x_*/2}B_n$. If the inequality failed, some $u>C_1(1+t)^b$ would
have $F(u)>e^{-t}$, a contradiction.
\end{proof}

\subsection{Proof of Theorem~\ref{S:thm:rank}}
For $k=1$ the hypothesis says that at least $\abs H^2/K$ pairs $(x,x+h)$ of
points of $A$ have equal labels. Thus $\abs H^2/K\le\sum_v\abs{q^{-1}(v)}^2
\le\abs H\max_v\abs{q^{-1}(v)}$, and a fibre of size at least $\abs H/K$ is a
set on which $q$ is constant.

Let $k\ge2$ and $\eps>0$, and keep the notation of the previous
subsection. Let $A'$ be the support of the law of the vertex $X_0$ under
$\nu$. Since $\ln(\abs H/\abs{A'})\le\KL_0(\nu)\le\KL(\nu)\le2\ln(1/\rho)$,
\[
 \abs{A'}\ge\rho^2\abs H\ge K^{-2C(n,k)}\abs H .
\]
Every label $q(w)$ with $w\in A'$ lies in $W_0$, so $q(A')$ spans a
rational subspace of dimension at most $R$, because the real and rational
ranks of rational vectors agree. It remains to show $R\le CL^{k-1+\eps}$,
and we may assume $R\ge1$.

By Lemma~\ref{S:lem:tails}, $\E_\nu(e\cdot Z_\omega)^4\le C_2$ for every vertex $\omega$
and every unit vector $e$, with $C_2$ depending only on $k$ and $\eps$. By
\eqref{S:eq:normalized} we may choose a vertex $i$ with
$\E_\nu\norm{Z_i}^2\ge R$. In an orthonormal basis $(e_a)$ of $\R^R$,
$\E_\nu\norm{Z_i}^4\le R\sum_a\E_\nu(e_a\cdot Z_i)^4\le C_2R^2$, so the
Paley--Zygmund inequality gives
\[
 \nu\bigl(\norm{Z_i}^2\ge R/2\bigr)\ge\frac{(\E\norm{Z_i}^2)^2}{4\E\norm{Z_i}^4}
 \ge\frac1{4C_2}=:c_3 .
\]
Fix a $k$-dimensional face $\Psi$ of $\{0,1\}^n$ containing $i$, which
exists because $n\ge k$. On $\supp\nu$ the alternating sum of the labels
over $\Psi$ vanishes by Lemma~\ref{S:lem:boolean}, and $T$ is linear, so $Z_i$
is a signed sum of the $2^k-1$ vectors $Z_j$, $j\in\Psi\setminus\{i\}$. Let
$v_i=Z_i/\norm{Z_i}$, a function of the vertex $X_i$, with a fixed unit
vector in place of $v_i$ when $Z_i=0$. Then
\[
 \norm{Z_i}=v_i\cdot Z_i\le(2^k-1)\max_{j\in\Psi\setminus\{i\}}\abs{v_i\cdot Z_j}.
\]
For $j\in\Psi\setminus\{i\}$ let $G_j$ be the event
$\abs{v_i\cdot Z_j}>C_1(1+AL)^b$, with $A$ chosen below. The event depends
only on $(X_i,X_j)$. Under the product $\nu_i\otimes\nu_j$ of the laws of $X_i$
and $X_j$, conditioning on $X_i$ and applying Lemma~\ref{S:lem:tails} to the
fixed unit vector $v_i$ shows that its probability is at most $e^{-AL}$.
Under $U$ the pair $(X_i,X_j)$ is uniform on $H^2$, because $X_j-X_i$ is a
signed sum of the steps in which $i$ and $j$ differ. So the mutual
information of $X_i$ and $X_j$ under $\nu$, which is the divergence of their
joint law from $\nu_i\otimes\nu_j$, is at most
$\KL(\nu)\le2\ln(1/\rho)\le2C(n,k)L$ by data processing. By
\eqref{S:eq:binary},
\[
 \nu(G_j)\le\frac{2C(n,k)L+\ln2}{AL}\le\frac{2C(n,k)+1}A .
\]
Choose $A=2^{k+1}(2C(n,k)+1)/c_3$. Then $\sum_j\nu(G_j)\le c_3/2$, and there is
a point of $\supp\nu$ with $\norm{Z_i}^2\ge R/2$ outside every $G_j$. There
\[
 (R/2)^{1/2}\le(2^k-1)C_1(1+AL)^b,
\]
so $R\le CL^{2b}\le CL^{k-1+\eps}$, as $L\ge1$ and $2b\le k-1+\eps$. This
proves the theorem with $K^{-2C(n,k)}$ in place of $K^{-C_{k,\eps}}$. \qed

\subsection{Variants and sharpness}

\begin{remark}\label{S:rem:rank-variants}
(1) The set $A'$ can be chosen to work for all labellings at once. Let
$V_{\mathrm{u}}$ be the rational vector space with one basis vector $[a]$
for each $a\in A$, modulo the alternating sums of the cubes in $\mathcal
E$, and let $q_{\mathrm u}(a)$ be the class of $[a]$. Apply the theorem to
$q_{\mathrm u}$. Every labelling $q$ satisfying the hypothesis for the same
$\mathcal E$ factors as $\Psi\circ q_{\mathrm u}$ with $\Psi$ linear, so
$q(A')$ spans a subspace of at most the same dimension.

(2) If the alternating sums are only required to lie in a fixed subspace
$V_1\le V$ of dimension $d_1$, apply the theorem to $q$ modulo $V_1$. This
adds $d_1$ to the dimension bound.
\end{remark}

Theorem~\ref{R:thm:main} treats the endpoint by a different method. We give the
precise assertion used here so that the dependence on it is explicit.

\begin{assumption}\label{S:inp:sharp-rank}
By Theorem~\ref{R:thm:main} with $E=0$, Theorem~\ref{S:thm:rank} holds with $\eps=0$: for
every $k\ge1$ there is $C_k$ such that, under the hypothesis of
Theorem~\ref{S:thm:rank}, there is $A'\subseteq A$ with $\abs{A'}\ge K^{-C_k}\abs H$,
depending only on $H$, $A$, $\mathcal E$ and $K$, such that $q(A')$ spans a
subspace of $V$ of dimension at most $C_kL^{k-1}$ for every $q$ satisfying the
hypothesis.
\end{assumption}

The exponent $k-1$ in Theorem~\ref{S:thm:rank}, and hence in
Input~\ref{S:inp:sharp-rank}, cannot be lowered, even for labels given by
polynomials.

\begin{proposition}\label{S:prop:rank-sharp}
Let $k\ge2$ and $C\ge1$, and put $d=k-1$. For every integer $m\ge1$ there
are a finite abelian group $H$, a set $A\subseteq H$ and a map
$q:A\to\Q^D$ with $D=\binom{m+d-1}d$ satisfying the hypothesis of
Theorem~\ref{S:thm:rank} with $K=4^{m2^k}$, such that for every $A'\subseteq A$
with $\abs{A'}\ge K^{-C}\abs H$ the affine span of $q(A')$ is all of $\Q^D$.
Here $L=\log_2(2K)=1+2^{k+1}m$ and $D\ge(m/d)^d=((L-1)/(2^{k+1}d))^{d}$.
\end{proposition}

\begin{proof}
Let $b$ be a multiple of $4$ with $b\ge4dK^C$, let $H=(\Z/b\Z)^m$, and let
$A$ be the set of points whose coordinates have representatives in
$S=\{0,1,\ldots,b/4-1\}$; write $\tilde x\in S^m$ for these representatives. Let
$q(x)=(\tilde x^{\,\beta})_{\abs\beta=d}$ be the vector of all monomials of degree
$d$. If four points of $A$ satisfy $a+a'=a''+a'''$ in $H$, the same holds for
their representatives in $\Z^m$, since each coordinate of the difference
lies in $(-b/2,b/2)$ and is divisible by $b$. So on an internal $k$-cube all
two-dimensional faces of the representatives are additive, and the
representatives form an affine cube $\omega\mapsto\tilde c+\omega\cdot\tilde h$ in
$\Z^m$. Then $\omega\mapsto q(c(\omega))$ is a polynomial of degree $d$ in $\omega$,
so its Boolean degree is less than $k$ and its alternating sum over
$\{0,1\}^k$ vanishes. The proportion of internal $k$-cubes is
$\norm{\ind_A}_{U^k}^{2^k}\ge(\E\ind_A)^{2^k}=4^{-m2^k}=1/K$, by the
inequality $\norm g_{U^k}\ge\E g$ for $g\ge0$ recorded after
Lemma~\ref{S:lem:exact}. This is the hypothesis of Theorem~\ref{S:thm:rank}.

If the affine span of $q(A')$ were smaller, a nonzero polynomial
$P(x)=c_0+\sum_{\abs\beta=d}c_\beta x^\beta$ of degree at most $d$ would vanish at
the representatives of all points of $A'$. A nonzero polynomial of degree at
most $d$ vanishes on at most $d\abs S^{m-1}$ points of $S^m$, so
$\abs{A'}\le d(b/4)^{m-1}=4d\,b^{-1}4^{-m}\abs H<K^{-C}\abs H$ by the choice of $b$, a
contradiction. Finally $D=\prod_{i=1}^d(m+i-1)/i\ge(m/d)^d$.
\end{proof}

\section{Selection, Freiman pieces and exact cubes}\label{S:sec:graphs}

This section contains the combinatorial tools that turn a selection of
large partial Fourier coefficients into input for
Theorem~\ref{S:thm:rank}. Some of them are used again, with Haar measure on a
locally compact group, in Section~\ref{S:sec:pure}, so we state the first
lemma for measure spaces.

\subsection{Four-walks}
Let $(S,\mu)$ be a measure space with $0<\mu(S)<\infty$, and let
$\Pi\subseteq S\times S$ be measurable. For $x\in S$ put $N(x)=\{r:
(x,r)\in\Pi\}$. A \emph{four-walk} from $c$ to $c'$ is a triple
$(r_1,e,r_2)\in S^3$ with $r_1\in N(c)\cap N(e)$ and $r_2\in N(e)\cap N(c')$.

\begin{lemma}[Four-walks]\label{S:lem:fourwalk}
If $(\mu\times\mu)(\Pi)\ge\alpha\mu(S)^2$ with $0<\alpha\le1$, there is a
measurable set $C\subseteq S$ with $\mu(C)\ge\alpha\mu(S)/2$ such that any
two points of $C$ are joined by a set of four-walks of measure at least
$2^{-14}\alpha^5\mu(S)^3$.
\end{lemma}

\begin{proof}
This is dependent random choice. Normalize $\mu$ to have total mass one
for the random choice of a point $r\in S$, and let $X_r=\{x:r\in N(x)\}$.
Then $\E_r\mu(X_r)=(\mu\times\mu)(\Pi)/\mu(S)\ge\alpha\mu(S)$. Let $\mathcal
B$ be the set of pairs $(x,y)$ with $\mu(N(x)\cap N(y))<\alpha^2\mu(S)/64$.
Then $\E_r(\mu\times\mu)(\mathcal B\cap X_r^2)=\int_{\mathcal B}\mu(N(x)\cap
N(y))/\mu(S)\le\alpha^2\mu(S)^2/64$. Hence
\[
 \E_r\bigl[\mu(X_r)^2-32(\mu\times\mu)(\mathcal B\cap X_r^2)\bigr]\ge
 \alpha^2\mu(S)^2-\alpha^2\mu(S)^2/2,
\]
and some $X=X_r$ has $\mu(X)\ge\alpha\mu(S)/\sqrt2$ and
$(\mu\times\mu)(\mathcal B\cap X^2)\le\mu(X)^2/32$. The set of $x\in X$ having
more than $\mu(X)/4$ partners $y\in X$ with $(x,y)\in\mathcal B$ has measure
at most $\mu(X)/8$; let $C$ be its complement in $X$. Then $\mu(C)\ge
7\mu(X)/8\ge\alpha\mu(S)/2$. For $c,c'\in C$, the points $e\in X$ with
$(c,e)\notin\mathcal B$ and $(e,c')\notin\mathcal B$ have measure at least
$\mu(X)/2$, and each gives four-walks of measure at least
$(\alpha^2\mu(S)/64)^2$. The product is at least $2^{-14}\alpha^5\mu(S)^3$.
\end{proof}

\begin{corollary}[Balog--Szemer\'edi--Gowers]\label{S:cor:bsg}
Let $A$ be a finite subset of an abelian group with at least
$\abs A^3/K$ additive quadruples $a_1+a_2=a_3+a_4$. There is $A'\subseteq A$
with $\abs{A'}\ge\abs A/(4K)$ and $\abs{A'-A'}\le2^{25}K^{10}\abs{A'}$.
\end{corollary}

\begin{proof}
Let $\varrho(d)$ count the pairs $(x,y)\in A^2$ with $x-y=d$, so that the
number of quadruples is $\sum_d\varrho(d)^2=\sum_{(a,b)\in A^2}\varrho(a-b)$.
Let $\Pi$ be the set of $(a,b)$ with $\varrho(a-b)\ge\abs A/(2K)$, and $P$
the set of such differences. Then $\abs P\le2K\abs A$, and since
$\varrho\le\abs A$ the pairs outside $\Pi$ contribute less than
$\abs A^3/(2K)$, so $\abs\Pi\ge\abs A^2/(2K)$. Apply
Lemma~\ref{S:lem:fourwalk} with counting measure and $\alpha=1/(2K)$. A
four-walk from $c$ to $c'$ gives a representation
$c-c'=d_1-d_2+d_3-d_4$ with $d_i\in P$, and it is determined by $c$ and
$(d_1,d_2,d_3)$. Hence each element of $C-C$ has at least
$2^{-14}\alpha^5\abs A^3$ such representations, while there are only
$\abs P^4$ representations in all. So $\abs{C-C}\le2^{14}(2K)^5\abs
P^4/\abs A^3\le2^{23}K^9\abs A\le2^{25}K^{10}\abs C$.
\end{proof}

We also use the Pl\"unnecke--Ruzsa inequality: if $\abs{A-A}\le K\abs A$
then $\abs{mA-nA}\le K^{m+n}\abs A$ for all $m,n\ge0$; see Petridis
\cite{Petridis}.

\subsection{Freiman pieces}
A map $\lambda:D\to\Lambda$ from a subset of an abelian group is
\emph{Freiman} if $\lambda(z_1)+\lambda(z_2)=\lambda(z_3)+\lambda(z_4)$
whenever $z_1+z_2=z_3+z_4$ with all $z_i\in D$.

\begin{lemma}[Freiman pieces]\label{S:lem:freiman}
Let $Z$ be a finite abelian group, $\Lambda$ a torsion-free abelian group,
$D\subseteq Z$ and $\lambda:D\to\Lambda$. If the graph
$\{(z,\lambda(z)):z\in D\}\subseteq Z\times\Lambda$ contains at least
$\rho\abs Z^3$ additive quadruples, then there is $D'\subseteq D$ with
$\abs{D'}\ge(\rho/2)^{C}\abs Z$ on which $\lambda$ is Freiman. The
constant $C$ is absolute.
\end{lemma}

\begin{proof}
Let $\Gamma_\lambda$ be the graph. Since it has at most
$\abs{\Gamma_\lambda}^3$ quadruples, $\abs{\Gamma_\lambda}\ge
\rho^{1/3}\abs Z\ge\rho\abs Z$, and it has at least $\rho\abs{\Gamma_\lambda}^3$
quadruples. By Corollary~\ref{S:cor:bsg} there is $\Gamma'\subseteq
\Gamma_\lambda$ with $\abs{\Gamma'}\ge\rho\abs{\Gamma_\lambda}/4$ and
$\abs{\Gamma'-\Gamma'}\le K'\abs{\Gamma'}$, where $K'=2^{25}\rho^{-10}$.
Let $V_0$ be the set of $\mu\in\Lambda$ with $(0,\mu)\in2\Gamma'-2\Gamma'$.
The translates $\Gamma'+(0,\mu)$, $\mu\in V_0$, are disjoint subsets of
$3\Gamma'-2\Gamma'$, because $\Gamma'$ is a graph. By the
Pl\"unnecke--Ruzsa inequality $\abs{V_0}\le K'^5$.

The labels generate a finitely generated torsion-free group, isomorphic
to $\Z^t$, whose characters form the torus $\T^t$. For $\mu\ne0$ and a
Haar-random character $\theta$, the value $\theta\cdot\mu$ is uniform on
$\T$, so $\norm{\theta\cdot\mu}_{\R/\Z}<1/8$ with probability $1/4$. For $J$
independent characters, the union bound over $V_0\setminus\{0\}$ shows that
some choice $\theta_1,\ldots,\theta_J$ with $J=\lceil1+5\log_4K'\rceil$ has
the property that every nonzero $\mu\in V_0$ has
$\norm{\theta_j\cdot\mu}\ge1/8$ for some $j$. Partition $\T^J$ into $64^J$
boxes of side $1/64$, and let $D'$ be the set of $z$ with
$(z,\lambda(z))\in\Gamma'$ for which $(\theta_j\cdot\lambda(z))_j$ lies in a
most popular box. If $z_1+z_2=z_3+z_4$ in $D'$ then
$\mu=\lambda(z_1)+\lambda(z_2)-\lambda(z_3)-\lambda(z_4)$ lies in $V_0$ and
$\norm{\theta_j\cdot\mu}<4/64$ for all $j$, so $\mu=0$. Finally
$\abs{D'}\ge\abs{\Gamma'}/64^J\ge(\rho/2)^C\abs Z$.
\end{proof}

\begin{corollary}\label{S:cor:freiman-cover}
Let $D\subseteq Z$ and $\lambda$ be as in Lemma~\ref{S:lem:freiman}, and
suppose that for some $\tau,\kappa\in(0,1]$ the restriction of the graph to
every $D''\subseteq D$ with $\abs{D''}\ge\tau\abs Z$ has at least
$(\tau\kappa)^4\abs Z^3$ additive quadruples. Then all of $D$ except fewer
than $\tau\abs Z$ points is covered by at most $(\tau\kappa/2)^{-C}$ disjoint
sets on each of which $\lambda$ is Freiman.
\end{corollary}

\begin{proof}
Remove Freiman pieces given by Lemma~\ref{S:lem:freiman}, one at a time,
while the remainder has at least $\tau\abs Z$ points. Each piece has at
least $(\tau\kappa/2)^{C}\abs Z$ points.
\end{proof}

\subsection{Selection from partial spectra}
Let $X=\T^d\times B$ with $B$ finite abelian, let $K\le\T^d$ be a subtorus,
and identify $K$ with $K\times\{0\}$. Choose a complementary subtorus, so
that $X=Y\times K$ as compact groups, and write a function on $X$ as
$G(y,w)=\sum_{\lambda\in\dual K}G_\lambda(y)e(\lambda\cdot w)$, with
\[
     G_\lambda(y)=\int_KG(y,w)e(-\lambda\cdot w)\,dw,\qquad
     p_\lambda(G)=\int_Y\abs{G_\lambda(y)}^2dy .
\]
Changing the complement multiplies each $G_\lambda$, viewed as a function
on $X/K$, by a character, so only $\abs{G_\lambda}$ and $p_\lambda(G)$ are
independent of the choice. By Parseval,
$\sum_\lambda p_\lambda(G)=\norm G_2^2$, and
\begin{equation}\label{S:eq:p-autocorr}
    p_\lambda(G)=\int_Ke(\lambda\cdot v)\Bigl(\int_X\Delta_vG\Bigr)dv .
\end{equation}
Indeed, $\int_X\Delta_vG=\sum_\lambda p_\lambda(G)e(-\lambda\cdot v)$.
Unit scalars do not change $p_\lambda$: $p_\lambda(cG)=p_\lambda(G)$ for $\abs
c=1$.

\begin{lemma}[Quadruples from a partial spectrum]\label{S:lem:select}
Let $Z\le X$ be a finite subgroup, $u$ a $1$-bounded function on $X$, and
for each $z\in Z$ let $c(z)$ be a unit scalar. Let $D\subseteq Z$, and for
$z\in D$ let $\lambda(z)\in\dual K$ satisfy $p_{\lambda(z)}(c(z)\Delta_zu)\ge
\kappa$. Then for every $D''\subseteq D$ with $\abs{D''}\ge\tau\abs Z$, the
graph of $\lambda$ on $D''$ contains at least $(\tau\kappa)^4\abs Z^3$
additive quadruples in $Z\times\dual K$.
\end{lemma}

\begin{proof}
By \eqref{S:eq:p-autocorr} and the symmetry $\Delta_v\Delta_z=\Delta_z\Delta_v$,
\[
 \tau\kappa\le\E_{z\in Z}\ind_{D''}(z)\,p_{\lambda(z)}(\Delta_zu)
 =\int_K\E_{z\in Z}\ind_{D''}(z)e(\lambda(z)\cdot v)\,\mathcal A_v(z)\,dv,
\]
where $\mathcal A_v(z)=\int_X\Delta_z(\Delta_vu)$ is the autocorrelation of
$\Delta_vu$. As a function on $X$, $\mathcal A_v(z)=\sum_\xi
\abs{\widehat{\Delta_vu}(\xi)}^2e(-\xi\cdot z)$, with nonnegative
coefficients of sum $\norm{\Delta_vu}_2^2\le1$. Collecting the characters of
$X$ with equal restrictions to $Z$ shows that the restriction of $\mathcal
A_v$ to $Z$ has Fourier coefficients on $Z$ of total absolute value at most
one. Hence, for each $v$, the inner average is at most the largest Fourier
coefficient on $Z$ of $\Phi_v(z)=\ind_{D''}(z)e(\lambda(z)\cdot v)$, which is
at most $\norm{\Phi_v}_{U^2(Z)}$. By H\"older,
\[
 (\tau\kappa)^4\le\int_K\norm{\Phi_v}_{U^2(Z)}^4dv
 =\E_{z_1+z_2=z_3+z_4}\prod_{i}\ind_{D''}(z_i)\,
 \ind\bigl[\lambda(z_1)+\lambda(z_2)=\lambda(z_3)+\lambda(z_4)\bigr],
\]
since $\int_Ke(\mu\cdot v)\,dv=\ind[\mu=0]$ for $\mu\in\dual K$. The average is
over $(z_1,z_2,z_3)\in Z^3$, which gives the claim.
\end{proof}

The additive relation among the frequencies is exact in the lattice
$\dual K\cong\Z^{\dim K}$; no lifting of frequencies from a finite group is
needed. Only the shifts are restricted to the finite group $Z$.

\subsection{Exact cubes from separately Freiman maps}
Let $Z$ be a finite abelian group and $J\ge1$. A map $\lambda$ from a set
$S\subseteq Z^J$ to a torsion-free group is \emph{separately Freiman} if
for each $i$ and each fixed value of the other coordinates, the map
$z_i\mapsto\lambda(z)$ is Freiman on the corresponding fibre of $S$.

\begin{lemma}[Exact cubes]\label{S:lem:exact}
If $\abs S\ge\sigma\abs Z^J$ and $\lambda$ is separately Freiman on $S$, then
at least $\sigma^{2^{J(J+1)}}\abs Z^{J(J+2)}$ tuples
$(x,h_1,\ldots,h_{J+1})\in(Z^J)^{J+2}$ have all their vertices in $S$ and
satisfy $\sum_{\tau\in\{0,1\}^{J+1}}(-1)^{\abs\tau}\lambda(x+\tau\cdot h)=0$.
\end{lemma}

\begin{proof}
Choose independent uniform $(J+1)$-cubes $(x_i;h_{i,1},\ldots,h_{i,J+1})$ in
$Z$, one for each coordinate $i\le J$, and consider the grid of points
$(x_1+\tau^1\cdot h_1,\ldots,x_J+\tau^J\cdot h_J)$ with
$\tau^1,\ldots,\tau^J\in\{0,1\}^{J+1}$. The probability that the whole grid
lies in $S$ is at least $\sigma^{2^{J(J+1)}}$. This follows by applying, one
coordinate at a time, the inequality $\E\prod_\tau g(x+\tau\cdot h)\ge(\E
g)^{2^{J+1}}$ for nonnegative $g$, together with Jensen's inequality. If the
grid lies in $S$, then for each $i$ and fixed $\tau^j$, $j\ne i$, every
two-dimensional face in the block $\tau^i$ is an additive quadruple in the
fibre, so $\lambda$ has Boolean degree at most one in each block. Its
restriction to the diagonal $\tau^1=\cdots=\tau^J=\tau$ therefore has Boolean
degree at most $J$ in $\tau\in\{0,1\}^{J+1}$, and its top alternating sum
vanishes. The diagonal is the cube of $Z^J$ with base $(x_i)_i$ and steps
$(h_{i,a})_i$, $a\le J+1$, and these parameters are uniform in
$(Z^J)^{J+2}$.
\end{proof}

The inequality $\E\prod_\tau g(x+\tau\cdot h)\ge(\E g)^{2^{J+1}}$ for
$g\ge0$ is $\norm g_{U^{J+1}}\ge\norm g_{U^1}$, which follows from
\eqref{S:eq:us-mean} and the Cauchy--Schwarz inequality.

\section{Tori}\label{S:sec:torus}

This section proves Theorem~\ref{S:thm:torus}. We keep the notation of
Section~\ref{S:sec:graphs}: $X=\T^d\times B$ with $B$ finite, $K\le\T^d$ is a
subtorus identified with $K\times\{0\}$, $X=Y\times K$ for a complementary
closed subgroup $Y$, and $p_\lambda(G)$ is the mass of the partial Fourier
coefficient of $G$ at $\lambda\in\dual K$. We fix an identification
$\dual K\cong\Z^{\dim K}$ and write $\abs\lambda$ for the maximum norm.
For a subtorus $K'\le K$,
\begin{equation}\label{S:eq:pk-mass}
 \norm{P_{K'}G}_2^2=\sum_{\lambda\in\dual K:\ \lambda|_{K'}=0}p_\lambda(G).
\end{equation}

\subsection{The square identity}
The proof is driven by one identity. It says that averaging over a
subtorus after one more derivative measures exactly the sum of squares of
the partial masses.

\begin{lemma}[Square identity]\label{S:lem:square}
For every bounded measurable $G$ on $X$,
\[
 \int_X\norm{P_K\Delta_uG}_2^2\,du=\sum_{\lambda\in\dual K}p_\lambda(G)^2 .
\]
\end{lemma}

\begin{proof}
Write $u=(a,v)$ with $a\in Y$ and $v\in K$. By Parseval in $K$,
\[
 P_K(\Delta_uG)(y)=\int_KG(y,w)\cj{G(y+a,w+v)}\,dw
 =\sum_\lambda G_\lambda(y)\cj{G_\lambda(y+a)}e(-\lambda\cdot v).
\]
Parseval in $v$ gives $\int_K\abs{P_K(\Delta_uG)(y)}^2dv=\sum_\lambda
\abs{G_\lambda(y)}^2\abs{G_\lambda(y+a)}^2$. Integrating over $y$ and $a$,
which are independent, gives $\sum_\lambda p_\lambda(G)^2$. All terms are
nonnegative, so the interchanges are justified by Tonelli's theorem.
\end{proof}

It is essential that $a$ ranges over all of $Y$; at $a=0$ alone one would
get $\sum_\lambda\int\abs{G_\lambda}^4$, which is not the square of a mean.

\subsection{The projection step}
The following proposition is used for tori here and for two-step
nilmanifolds in Section~\ref{S:sec:pure}. A family $(G_\theta)$ is defined up
to unit scalars, which do not affect the quantities $p_\lambda$.

\begin{proposition}[Projection step]\label{S:prop:step}
For every $J\ge0$ and $\eps>0$ there is $C_{J,\eps}$ with the following
property. Let
$0<\eta\le1$, and let $(G_\theta)_{\theta\in X^J}$ be $1$-bounded
measurable functions on $X$, each determined up to a unit scalar, such that:
\begin{enumerate}
\item each $\theta\mapsto p_\lambda(G_\theta)$ is continuous, and
$\sup_\theta\sum_{\abs\lambda>M}p_\lambda(G_\theta)\to0$ as $M\to\infty$;
\item for each $i\le J$ and each $\theta$ there is a $1$-bounded $u$ on $X$
such that every $\theta'$ that agrees with $\theta$ outside coordinate $i$
has $G_{\theta'}=c\,\Delta_{\theta'_i}u$ for a unit scalar $c$;
\item $\int_{X^J}\sum_\lambda p_\lambda(G_\theta)^2\,d\theta\ge\eta$.
\end{enumerate}
Then there is a subtorus $K'\le K$ with
$\codim_KK'\le C_{J,\eps}\log_2(2/\eta)^{J+\eps}$, and $\codim_KK'\le1$ if
$J=0$, such that
\[
       \int_{X^J}\norm{P_{K'}G_\theta}_2^2\,d\theta\ge(\eta/2)^{C_{J,\eps}}.
\]
\end{proposition}

\begin{proof}
If $J=0$ there is a single function $G$. Since $\sum_\lambda p_\lambda(G)\le1$,
we have $\max_\lambda p_\lambda(G)\ge\sum_\lambda p_\lambda(G)^2\ge\eta$. Let
$\lambda_0$ attain the maximum and let $K'$ be the identity component of
$\ker\lambda_0\cap K$. Then $\codim_KK'\le1$, and \eqref{S:eq:pk-mass} gives
$\norm{P_{K'}G}_2^2\ge p_{\lambda_0}(G)\ge\eta$.

Let $J\ge1$. We first fix in advance a lower bound $\kappa_0=\kappa_0(\eta,J,\eps)$
for the final mass. Use the product of the bounds in steps 2--4 below,
which depend only on $\eta,J$ and the fixed exponent tolerance $\eps$.

\emph{Step 1: truncation and the grid.} Choose $M$ such that the tails in
(1) are at most $\eta/4$, and let $\Lambda_M$ be the finite set of
$\lambda\in\dual K$ with $\abs\lambda\le M$. For each of the finitely many
subsets $Q\subseteq\Lambda_M$, the function $\Psi_Q(\theta)=\sum_{\lambda\in
Q}p_\lambda(G_\theta)$ is continuous, and so is
$\Phi(\theta)=\sum_\lambda p_\lambda(G_\theta)^2$, because its tails are bounded
by those in (1). For an integer $P$ let $Y_P=\T^d[P]\times B$, where
$\T^d[P]$ is the $P$-torsion subgroup of $\T^d$. The uniform measures on
$Y_P^J$ converge weakly to Haar measure on $X^J$ as $P\to\infty$. Fix $P$
so large that the average over $Y_P^J$ of $\Phi$ and of every $\Psi_Q$ differs
from its integral by at most $\min(\eta/4,\kappa_0/2)$.

\emph{Step 2: one frequency for each grid point.} The average of $\Phi$ over
$Y_P^J$ is at least $3\eta/4$. Since $\sum_\lambda p_\lambda^2\le
\max_\lambda p_\lambda\le1$, the set $S_0$ of $\theta\in Y_P^J$ with
$\max_\lambda p_\lambda(G_\theta)\ge\eta/2$ has density at least $\eta/4$. For
$\theta\in S_0$ let $\lambda(\theta)$ attain the maximum. Then
$\lambda(\theta)\in\Lambda_M$, because the tail beyond $M$ is at most $\eta/4$.

\emph{Step 3: separately Freiman.} We construct $S_0\supseteq
S_1\supseteq\cdots\supseteq S_J$ of densities $\sigma_i\ge(\eta/2)^{C}$ such
that $\lambda$ is Freiman on every fibre of $S_i$ in each of the coordinates
$1,\ldots,i$. Given $S_{i-1}$, consider its fibres in coordinate $i$. Those
of density at least $\sigma_{i-1}/2$ in $Y_P$ carry at least half of the mass
of $S_{i-1}$. On such a fibre, hypothesis (2) and
Lemma~\ref{S:lem:select}, with $Z=Y_P$ and $\kappa=\eta/2$, show that every
subset of density at least $\tau=\sigma_{i-1}/8$ carries at least
$(\tau\eta/2)^4\abs{Y_P}^3$ additive quadruples. By
Corollary~\ref{S:cor:freiman-cover}, the fibre minus fewer than
$\tau\abs{Y_P}$ points is covered by at most $T=(\tau\eta/4)^{-C}$ Freiman
pieces. Number the pieces of each fibre from $1$ to $T$, and let $S_i$ be
the union over the popular fibres of the pieces with a fixed number $t$,
choosing $t$ to maximize the size. Then $S_i$ has density at least
$3\sigma_{i-1}/(8T)$, its fibres in coordinate $i$ are single Freiman
pieces, and it inherits the Freiman property in the earlier coordinates
because that property passes to subsets of fibres.

\emph{Step 4: rank.} By Lemma~\ref{S:lem:exact} applied to $S_J\subseteq
Y_P^J$, a proportion at least $\sigma_J^{2^{J(J+1)}}$ of the
$(J+1)$-cubes of the finite group $Y_P^J$ have all vertices in $S_J$ and
zero alternating sum of $\lambda$. The values of $\lambda$ lie in $\dual
K\subseteq\dual K\otimes\Q$. Theorem~\ref{S:thm:rank} at order $J+1$, with
parameter $K_0=\max(2,\sigma_J^{-2^{J(J+1)}})$ and the given $\eps$, gives $S'\subseteq S_J$ of
density at least $(\eta/2)^{C}$ on which $\lambda$ takes values in a rational
subspace of dimension at most $C\log_2(2/\eta)^{J+\eps}$, because
$\log_2(2K_0)\le C\log_2(2/\eta)$. Let $W$ be the saturation in
$\dual K$ of the rational span of $\lambda(S')$, of the same rank, and let $K'$
be the annihilator of $W$ in $K$.
Since $\dual K/W$ is torsion-free, $K'$ is connected, and
$\codim_KK'=\rank W$.

\emph{Step 5: back to Haar measure.} Let $Q=\Lambda_M\cap W$. Then $Q$ is the
set of $\lambda\in\Lambda_M$ vanishing on $K'$, and $\lambda(\theta)\in Q$ for
$\theta\in S'$. Hence $\Psi_Q\ge\eta/2$ on $S'$, so the average of $\Psi_Q$
over $Y_P^J$ is at least $\kappa_0$. Here $\kappa_0$ is $\eta/2$ times the
density bound for $S'$, which was fixed in advance. By the choice of $P$,
$\int\Psi_Q\ge\kappa_0/2$, and by \eqref{S:eq:pk-mass},
$\norm{P_{K'}G_\theta}_2^2\ge\Psi_Q(\theta)$ for every $\theta$.
\end{proof}

The order of quantifiers in Step 1 matters: the grid is chosen after the
truncation level $M$ and before the selection, and it works simultaneously
for all subsets of the finite set $\Lambda_M$. Since the selected subtorus is
not known in advance, comparing only finitely many fixed subsets of the
truncated spectrum is what makes the return to Haar measure legitimate.
Positivity of the masses lets us enlarge the selected frequencies to their
whole saturated rational span.

\subsection{Proof of Theorem~\ref{S:thm:torus}}
Let $f$ be $1$-bounded with $\norm f_{U^s}\ge\delta$. For $0\le m\le s-1$
consider the statement
\[
 (\mathrm I_m)\qquad
 \int_{X^m}\norm{P_{K_m}\Delta_zf}_2^2\,dz\ge\eta_m
\]
for a subtorus $K_m\le\T^d$ of codimension at most $c_m$. For $m=s-1$ take
$K_{s-1}=\T^d$. Since $\T^d\times\{0\}\le X$, averaging over $\T^d$
dominates averaging over $X$ in $L^2$, and by \eqref{S:eq:us-mean}
\[
 \int_{X^{s-1}}\norm{P_{\T^d}\Delta_zf}_2^2dz\ge
 \int_{X^{s-1}}\Bigl|\int_X\Delta_zf\Bigr|^2dz=\norm f_{U^s}^{2^s}\ge\delta^{2^s}.
\]
So $(\mathrm I_{s-1})$ holds with $\eta_{s-1}=\delta^{2^s}$ and $c_{s-1}=0$.

Suppose $(\mathrm I_m)$ holds with $m\ge1$. Write $z=(\theta,u)$ with
$\theta\in X^{m-1}$, and put $G_\theta=\Delta_\theta f$, so that
$\Delta_zf=\Delta_uG_\theta$. By Lemma~\ref{S:lem:square},
\[
 \int_{X^{m-1}}\sum_\lambda p_\lambda(G_\theta)^2d\theta=
 \int_{X^m}\norm{P_{K_m}\Delta_zf}_2^2dz\ge\eta_m .
\]
The family $G_\theta$ satisfies the hypotheses of
Proposition~\ref{S:prop:step} with $J=m-1$ and $K=K_m$. Hypothesis (2) holds
with $c=1$ because $\Delta_\theta f=\Delta_{\theta_i}(\Delta_{\theta'}f)$, where
$\theta'$ omits $\theta_i$. For (1), translation is continuous in $L^2$, so
$\theta\mapsto G_\theta$ is a continuous map into $L^2(X)$ with compact image.
The function $G\mapsto\sum_{\abs\lambda>M}p_\lambda(G)$ is the squared norm of a
projection, so it is continuous; it decreases to zero as $M\to\infty$, and
Dini's theorem makes the convergence uniform on the image. The proposition
gives $K_{m-1}\le K_m$ with $(\mathrm I_{m-1})$, where
$c_{m-1}\le c_m+C\log_2(2/\eta_m)^{m-1+\eps}$, with $c_{m-1}\le c_m+1$ if $m=1$,
and $\eta_{m-1}\ge(\eta_m/2)^C$.

After $s-1$ steps we reach $(\mathrm I_0)$: $\norm{P_{K_0}f}_2^2\ge\eta_0$ with
$\eta_0\ge(\delta/2)^{C_{s,\eps}}$ and $\codim K_0\le C_{s,\eps}L^{s-2+\eps}$, since
every $\eta_m$ is at least a power of $\delta/2$ depending only on $s$ and $\eps$
and the largest exponent occurs for $m=s-1$. The equivalent
statement about Fourier mass is \eqref{S:eq:pk-mass} with $K=\T^d$. \qed

\begin{corollary}\label{S:cor:connected}
Let $X$ be a connected compact abelian group and $f:X\to\C$ measurable with
$\abs f\le1$ and $\norm f_{U^s}\ge\delta$. Then for every $\eps>0$ a subgroup
of $\dual X$ of rank at most $C_{s,\eps}L^{s-2+\eps}$ carries squared Fourier
mass at least $(\delta/2)^{C_{s,\eps}}$.
\end{corollary}

\begin{proof}
Put $\tau=2^{-s-1}\delta^{2^s}$. By Parseval there is a finitely generated
subgroup $\Xi_0\le\dual X$ with $\norm{f-f'}_2\le\tau$, where $f'$ is the projection of $f$ onto the span of
$\Xi_0$, that is, the conditional expectation onto the quotient
$X/\Xi_0^\perp$. Since $X$ is connected, $\dual X$ is torsion-free and
$\Xi_0\cong\Z^d$, so this quotient is a torus $\T^d$. Also $f'$ is
$1$-bounded, and by Lemma~\ref{S:lem:cube-facts}(6) for the abelian group $X$,
$\norm{f'}_{U^s}^{2^s}\ge\delta^{2^s}-2^s\tau=\delta^{2^s}/2$.
Apply Theorem~\ref{S:thm:torus} with the original $\eps$ and pull back. The Fourier
coefficients of $f$ and $f'$ agree on $\Xi_0$.
\end{proof}

\subsection{Joint labels}
The torus theorem also describes labellings on connected groups jointly
with their dual variable. This is not used later, but it shows what the
argument gives in the setting of Theorem~\ref{S:thm:rank} on a connected
group.

\begin{corollary}\label{S:cor:joint}
Let $X$ be a connected compact abelian group, $A\subseteq X$ measurable, and
$q:A\to\Z^t$ measurable with finitely many values. Suppose the $k$-cubes
$(x,h)\in X^{k+1}$ with all vertices in $A$ and vanishing alternating sum of
$q$ have Haar measure at least $\alpha$. Then for every $\eps>0$ there is a
subgroup $\Xi\le\dual X$ of rank at most $C_{k,\eps}\log_2(2/\alpha)^{k-1+\eps}$
such that a set of $\chi\in\T^t$ of Haar measure at least
$(\alpha/2)^{C_{k,\eps}}$ has
\[
   \sum_{\xi\in\Xi}\abs{\widehat{\ind_Ae(\chi\cdot q)}(\xi)}^2\ge(\alpha/2)^{C_{k,\eps}}.
\]
\end{corollary}

\begin{proof}
The proof of Lemma~\ref{S:lem:completion} with $m=k$ works verbatim with Haar
measure, since only finitely many alternating sums occur. It produces
$(k+1)$-cubes of Haar measure at least $(\alpha/2R)^R(\alpha/2)^2\ge
(\alpha/2)^{C}$, where $R=2k$ is the number of $(k-1)$-faces of
$\{0,1\}^k$, whose labelling has Boolean degree less than $k$. Let $F(x,\chi)=\ind_A(x)e(\chi\cdot q(x))$
on $X\times\T^t$. Integrating over the base and steps in $\T^t$ shows that
$\norm F_{U^{k+1}}^{2^{k+1}}$ is the measure of the internal
$(k+1)$-cubes for which the full alternating sum and the alternating sums
over the $k+1$ upper faces of dimension $k$ all vanish. Completed cubes
have this property, so $\norm F_{U^{k+1}}\ge(\alpha/2)^{C}$. By
Corollary~\ref{S:cor:connected} on $X\times\T^t$ there is a subgroup
$\Xi'\le\dual X\times\Z^t$ of low rank carrying mass at least
$(\alpha/2)^C$. Let $\Xi$ be its projection to $\dual X$. By Parseval in
$\chi$, $\sum_{\Xi'}\abs{\dual F}^2\le\int_{\T^t}\sum_{\xi\in\Xi}
\abs{\widehat{F(\cdot,\chi)}(\xi)}^2d\chi$, and each integrand is at most one.
\end{proof}

\begin{remark}\label{S:rem:posterior}
Let $\pi:X\to X/\Xi^\perp$, and let $p_v(y)$ be the conditional probability
that $x\in A$ and $q(x)=v$ given $\pi(x)=y$. These form a subprobability;
let the remaining mass $1-\sum_vp_v(y)$ be that of a missing label, the
event $x\notin A$. The sum in the corollary is
$\norm{\E(\ind_Ae(\chi\cdot q)\mid\pi)}_2^2$, and integrating over $\chi$
gives $\E_y\sum_vp_v(y)^2$. Draw $x$ from Haar measure and, independently
given $y=\pi(x)$, a label or the missing outcome from the same conditional
law, and count a success when $x\in A$ and the drawn label is $q(x)$; a
missing outcome counts as a failure. The success probability is exactly
$\E_y\sum_vp_v(y)^2$, so the corollary says that it is at least
$(\alpha/2)^{C}$. The corollary bounds the rank of $\Xi$, not the sizes of
the individual frequencies that carry the mass. These can be arbitrarily
large even on the circle, where one may always take $\Xi=\Z$.
\end{remark}

\section{Two-step pure modes}\label{S:sec:pure}

This section proves the following proposition, which is the only place
where a commutator form is bounded directly.

\subsection{Setting and statement}
Let $k\ge2$ and let $G$ be a connected and simply connected two-step
nilpotent Lie group with a central rational subgroup $V\supseteq[G,G]$,
filtered by $G_1=G$, $G_2=\cdots=G_k=V$ and $G_{k+1}=\{1\}$. This is a
filtration because $V$ is central. Choose a rational complement $\aaa$ of
$\vv=\Lie V$ in $\g$. Then $[\aaa,\aaa]\subseteq\vv$, every element of $G$
is uniquely $\exp(x+w)$ with $x\in\aaa$ and $w\in\vv$, and by the
Baker--Campbell--Hausdorff formula
\begin{equation}\label{S:eq:bch2}
 \exp(x+w)\exp(x'+w')=\exp\bigl(x+x'+w+w'+\tfrac12[x,x']\bigr),
 \qquad[\exp x,\exp x']=\exp[x,x'] .
\end{equation}
Let $\Lambda_A\subseteq\aaa$ be the projection of $\Gamma$ along $\vv$, a
lattice, and $A=\aaa/\Lambda_A$ the horizontal torus. For each $n\in\Lambda_A$
fix $w_n\in\vv$ with $\gamma_n=\exp(n+w_n)\in\Gamma$. A function $f$ on
$G/\Gamma$ is a \emph{pure mode} with frequency $\chi\in\vv^*$ if
$f(\exp(w)g)=e(\langle\chi,w\rangle)f(g)$ for all $w\in\vv$. Then $\chi$ is
integral on $\log(V\cap\Gamma)$. Put
\[
                  B(x,y)=\langle\chi,[x,y]\rangle\qquad(x,y\in\aaa).
\]
This alternating form is integral on $\Lambda_A\times\Lambda_A$, because
$[\gamma_n,\gamma_m]=\exp[n,m]\in V\cap\Gamma$.

\begin{proposition}[Pure modes]\label{S:prop:pure}
For every $k\ge2$ and $\eps>0$ there is $C_{k,\eps}$ such that, in this
setting, if $f$ is a $1$-bounded measurable pure mode with
$\norm f_{U^{k+1}(G/\Gamma)}\ge\delta$, then $\rank B\le C_{k,\eps}L^{k-1+\eps}$.
For $k=2$ the bound $\rank B\le CL$ holds.
\end{proposition}

The bound depends neither on $\dim G$ nor on $\Gamma$. We may assume $f$
continuous: approximate $f$ in $L^2$ by a continuous $1$-bounded function and
project it onto the frequency $\chi$ along the torus $V/(V\cap\Gamma)$. This
keeps it continuous, $1$-bounded and pure, and does not increase the
distance to $f$. By Lemma~\ref{S:lem:cube-facts}(6) the norm drops by at most a
factor two if the distance is small enough.

\subsection{Slices}
For $a,t\in\aaa$ put
\[
                  f_a(t)=f(e^t)\,\cj{f(e^ae^t)} .
\]
For a function $h$ on $A$ and $z\in\aaa$ write $\Delta_zh(t)=h(t)\cj{h(t+z)}$.

\begin{lemma}\label{S:lem:slices}
Let $f$ be a continuous pure mode with frequency $\chi$.
\begin{enumerate}
\item $f_a(t+n)=f_a(t)$ for $n\in\Lambda_A$, so $f_a$ is a function on
$A$, continuous in $(a,t)$.
\item For $n\in\Lambda_A$ there is a unit scalar $c$, depending on $a$ and
$n$, with $f_{a+n}(t)=c\,e(-B(n,t))f_a(t)$.
\item $\Delta_zf_a=e(B(a,z))\,\Delta_af_z$ for all $a,z\in\aaa$.
\item $\norm f_{U^{k+1}}^{2^{k+1}}=\int_A\norm{f_a}_{U^k(A)}^{2^k}da$, where
the integrand is a well defined function of $a\in A$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use \eqref{S:eq:bch2} repeatedly; central factors are pulled out with the
frequency $\chi$, and the commutator identity $gh=[g,h]hg$.

(1) $e^{t+n}=\exp(-w_n-\tfrac12[t,n])\,e^t\gamma_n$, so
$f(e^{t+n})=e(-\langle\chi,w_n\rangle-\tfrac12B(t,n))f(e^t)$. The same
factor appears for $f(e^ae^{t+n})$, and the two cancel in $f_a$.

(2) $e^{a+n}e^t=\exp(-\tfrac12[a,n]-w_n)\,e^a\gamma_ne^t$ and
$\gamma_ne^t=\exp([n,t])e^t\gamma_n$. Hence
$f(e^{a+n}e^t)=e(-\tfrac12B(a,n)-\langle\chi,w_n\rangle+B(n,t))f(e^ae^t)$,
and $c=e(\tfrac12B(a,n)+\langle\chi,w_n\rangle)$.

(3) Since $e^ze^t=\exp(\tfrac12[z,t])e^{t+z}$, we have
$f(e^ze^t)=e(\tfrac12B(z,t))f(e^{t+z})$, and similarly with $a$. Writing
both sides of (3) through values of $f$ at the points $e^t$, $e^{t+a}$,
$e^{t+z}$ and $e^{a+t+z}$, the left side carries the phase
$e(\tfrac12B(a,z))$ and the right side $e(\tfrac12B(z,a))$, so their ratio
is $e(B(a,z))$.

(4) By Lemma~\ref{S:lem:hk}(1), the Lie algebra of $\HK^{k+1}(G_\bullet)$
consists of the configurations $\omega\mapsto x+\omega\cdot h+w_\omega$ with
$x,h_i\in\aaa$ and $(w_\omega)$ a $\vv$-valued function of Boolean degree at
most $k$. So every cube has the form
$c(\omega)=\exp(x+\omega\cdot h)\exp(w_\omega)$. The phases from $w_\omega$
cancel in $\prod_\omega\mathcal C^{\abs\omega}f(c(\omega))$, because the top
alternating sum of $(w_\omega)$ vanishes. The integrand is therefore a
function of the horizontal cube, which is uniform on the affine cubes of $A$
by Lemma~\ref{S:lem:cube-facts}(5). Put $h_{k+1}=a$. Since
$e^{y+a}=e^ae^y\exp(-\tfrac12[a,y])$, we get
$f(e^{x+\omega\cdot h+a})=e(-\tfrac12B(a,x+\omega\cdot h))f(e^ae^{x+\omega\cdot
h})$. This phase is affine in $\omega$ and cancels over $\{0,1\}^k$ because
$k\ge2$. Hence the integrand equals
$\prod_{\omega\in\{0,1\}^k}\mathcal C^{\abs\omega}f_a(x+\omega\cdot h)$. By (2),
changing the lift of $a$ multiplies $f_a$ by a character and a unit
scalar, which does not change $\norm{f_a}_{U^k(A)}$ for $k\ge2$.
\end{proof}

By (2), when $j\ge1$ the function $\Delta_{z_1}\cdots\Delta_{z_j}f_a$ depends
on the lift of $a$ only through a unit scalar, since $\Delta_z$ kills
characters up to a constant and kills unit scalars. So
$p_\lambda(\Delta_{z_1}\cdots\Delta_{z_j}f_a)$ is a well defined continuous
function of $(a,z_1,\ldots,z_j)\in A^{j+1}$. This is why the induction below
stops one step before selecting a partial frequency of $f_a$ itself.

\subsection{Projection with the slice direction}

\begin{lemma}\label{S:lem:pure-proj}
There are a subtorus $K\le A$ of codimension at most $C_{k,\eps}L^{k-1+\eps}$
and $\eta\ge(\delta/2)^{C_{k,\eps}}$ such that
$\int_A\sum_{\lambda\in\dual K}p_\lambda(f_a)^2\,da\ge\eta$.
\end{lemma}

\begin{proof}
For $2\le m\le k$ consider the statement
\[
 (\mathrm I'_m)\qquad\int_{A\times A^{m-1}}\norm{P_{K_m}\Delta_zf_a}_2^2\,
 d(a,z)\ge\eta_m .
\]
By Lemma~\ref{S:lem:slices}(4) and \eqref{S:eq:us-mean} on $A$,
$(\mathrm I'_k)$ holds with $K_k=A$ and $\eta_k=\delta^{2^{k+1}}$. Suppose
$(\mathrm I'_m)$ holds with $m\ge3$. Let
$\theta=(a,z_1,\ldots,z_{m-2})$, $u=z_{m-1}$ and
$G_\theta=\Delta_{z_1}\cdots\Delta_{z_{m-2}}f_a$. By Lemma~\ref{S:lem:square},
$\int\sum_\lambda p_\lambda(G_\theta)^2d\theta\ge\eta_m$. We check the hypotheses
of Proposition~\ref{S:prop:step} with $J=m-1$ on the torus $A$. Hypothesis (1)
holds because $\theta\mapsto G_\theta$ is continuous on a closed fundamental
cell times $A^{m-2}$, with values determined up to unit scalars, so the
image is compact in $L^2$. For the coordinates $z_i$, hypothesis (2) holds
because derivatives on $A$ commute. For the coordinate $a$, by
Lemma~\ref{S:lem:slices}(3),
\[
 G_\theta=\Delta_{z_{m-2}}\cdots\Delta_{z_2}\bigl(e(B(a,z_1))\Delta_af_{z_1}\bigr)
 =c\,\Delta_a\bigl(\Delta_{z_{m-2}}\cdots\Delta_{z_2}f_{z_1}\bigr),
\]
with $c=e(B(a,z_1))$ if $m=3$ and $c=1$ otherwise. Here we used $m-2\ge1$.
The proposition gives $K_{m-1}\le K_m$ with $(\mathrm I'_{m-1})$. After
reaching $m=2$, apply Lemma~\ref{S:lem:square} to $G=f_a$ and $u=z_1$.
\end{proof}

\subsection{Matrix coefficients}
Let $K$ be as in Lemma~\ref{S:lem:pure-proj}, with Lie algebra $\kk\subseteq\aaa$
and lattice $\Lambda_K=\kk\cap\Lambda_A$, and choose a rational complement
$\mathfrak y$ with $\Lambda_A=(\mathfrak y\cap\Lambda_A)\oplus\Lambda_K$. Let
$\cK=\exp(\kk\oplus\vv)$, a rational normal subgroup, and let $\pi:\cK\to\kk$ be
the horizontal projection, a homomorphism with $\pi(\cK\cap\Gamma)\subseteq
\Lambda_K$. Let $\cH$ be the space of $\phi\in L^2(\cK/(\cK\cap\Gamma))$
with $\phi(\exp(w)\kappa)=e(\langle\chi,w\rangle)\phi(\kappa)$ for $w\in\vv$. For
$w\in\kk$ and $\lambda\in\dual K$ (a linear form on $\kk$ integral on
$\Lambda_K$) define unitary operators on $\cH$ by
\[
 (L_w\phi)(\kappa)=\phi(e^w\kappa),\qquad
 (M_\lambda\phi)(\kappa)=e(-\lambda\cdot\pi(\kappa))\phi(\kappa),\qquad
 T_{w,\lambda}=M_\lambda L_w .
\]

\begin{lemma}\label{S:lem:projective}
\begin{enumerate}
\item $L_wM_\lambda=e(-\lambda\cdot w)M_\lambda L_w$,
$L_wL_{w'}=e(\tfrac12B(w',w))L_{w+w'}$, and $L_n=e(-\langle\chi,w_n\rangle)
M_{-B(n,\cdot)}$ for $n\in\Lambda_K$.
\item Consequently $T_{w,\lambda}T_{w',\lambda'}$ and $T_{w+w',\lambda+\lambda'}$
differ by a unit scalar, $T_{w,\lambda}^*$ and $T_{-w,-\lambda}$ differ by a
unit scalar, and $T_{w+n,\lambda}$ and $T_{w,\lambda-B(n,\cdot)}$ differ by a
unit scalar.
\item For $g,h\in\cH$ with $\abs g,\abs h\le1$ the function
$\varpi(w,\lambda)=\abs{\langle T_{w,\lambda}g,h\rangle}^2$ satisfies
$\varpi\le1$ and is invariant under $(w,\lambda)\mapsto(w+n,\lambda+B(n,\cdot))$,
$n\in\Lambda_K$. On the quotient
\[
 E=(\kk\times\dual K)/\{(n,B(n,\cdot)):n\in\Lambda_K\},
\]
with Haar measure $m_E$ normalized so that a fundamental cell of $\Lambda_K$
times counting measure has mass one per frequency,
$\int_E\varpi\,dm_E\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first identity is immediate since $\pi(e^w\kappa)=w+\pi(\kappa)$. The
second follows from $e^{w'}e^w=\exp(\tfrac12[w',w])e^{w+w'}$. For the third,
$e^n=\gamma_n\exp(-w_n)$ and $\gamma_n\kappa=\exp([n,\pi(\kappa)])\kappa\gamma_n$,
so $\phi(e^n\kappa)=e(-\langle\chi,w_n\rangle+B(n,\pi(\kappa)))\phi(\kappa)$ by
right invariance under $\cK\cap\Gamma$. (2) follows from (1), using
$L_w^{-1}=L_{-w}$. (3) The bound $\varpi\le\norm g_2^2\norm h_2^2\le1$ is
clear, and the invariance follows from (2). For fixed $w$, the function
$\Theta_w=(L_wg)\cj h$ is invariant under $V$, hence a function on the torus
$K$, and $\langle T_{w,\lambda}g,h\rangle=\widehat{\Theta_w}(\lambda)$. Parseval
gives $\sum_\lambda\varpi(w,\lambda)=\norm{\Theta_w}_2^2\le1$, and integrating
over a fundamental cell of $\Lambda_K$ gives the last claim.
\end{proof}

\begin{lemma}\label{S:lem:E-structure}
Let $r$ be the rank of $B$ restricted to $\kk$. Then $E\cong\R^r\times E'$ as
topological groups, where $E'\cong F\times\T^{n-r}\times\Z^{n-r}$ with $F$
finite and $n=\dim\kk$.
\end{lemma}

\begin{proof}
The map $n\mapsto B(n,\cdot)$ is an integer matrix $\Lambda_K\to\dual K$ of rank
$r$. By the Smith normal form there are bases $n_1,\ldots,n_n$ of $\Lambda_K$
and $\lambda_1,\ldots,\lambda_n$ of $\dual K$ with $B(n_i,\cdot)=d_i\lambda_i$ for
$i\le r$ and $B(n_i,\cdot)=0$ for $i>r$, where $d_i\ge1$. In these coordinates
$E$ is the product of the groups $(\R\times\Z)/\Z(1,d_i)$, $i\le r$, and
$(\R\times\Z)/(\Z\times\{0\})\cong\T\times\Z$, $i>r$. The homomorphism
$(x,\lambda)\mapsto(\lambda/d_i-x,\lambda\bmod d_i)$ from $\R\times\Z$ onto
$\R\times\Z/d_i\Z$ is continuous and open, and its kernel is precisely
$\Z(1,d_i)$; so it identifies $(\R\times\Z)/\Z(1,d_i)$ with
$\R\times\Z/d_i\Z$.
\end{proof}

\subsection{Proof of Proposition~\ref{S:prop:pure}}
Let $K$ and $\eta$ be as in Lemma~\ref{S:lem:pure-proj}. Since
$\sum_\lambda p_\lambda(f_a)\le1$ and $p_\lambda(f_a)\le\int_Y\sup_\lambda
\abs{(f_a)_\lambda(y)}^2dy$, there are $a_0,y_0\in\mathfrak y$ such that
\begin{equation}\label{S:eq:sup-coef}
 \int_{\mathrm{cell}}\sup_\lambda\abs{(f_{a_0+w})_\lambda(y_0)}^2\,dw\ge\eta ,
\end{equation}
where $w$ runs over a fundamental cell of $\Lambda_K$; by
Lemma~\ref{S:lem:slices}(2) the integrand does not depend on the lift. Let
$x_0=e^{y_0}$, $x_1=e^{a_0}x_0$, $g(\kappa)=f(x_0\kappa)$ and
$h(\kappa)=f(x_1\kappa)$. These are continuous $1$-bounded elements of $\cH$.

\emph{Matrix coefficients.} For $k\in\kk$ put
$\kappa_k=\exp(k-\tfrac12[y_0,k])$, so that $e^{y_0+k}=x_0\kappa_k$ and
$\pi(\kappa_k)=k$. Using \eqref{S:eq:bch2} and $e^wx_1=\exp([w,a_0+y_0])x_1e^w$,
one finds $f(e^{a_0+w}e^{y_0+k})=\zeta(w)\,(L_wh)(\kappa_k)$ with a unit scalar
$\zeta(w)$. Therefore
\[
 (f_{a_0+w})_\lambda(y_0)=\cj{\zeta(w)}\,\langle M_\lambda g,L_wh\rangle,\qquad
 \abs{(f_{a_0+w})_\lambda(y_0)}=\abs{\langle T_{-w,\lambda}g,h\rangle},
\]
since the integrand is $V$-invariant and $L_w^*=L_{-w}$. By
\eqref{S:eq:sup-coef} and Jensen's inequality on the cell,
$\int_E\varpi^2\,dm_E\ge\int_{\mathrm{cell}}\sup_\lambda\varpi(w,\lambda)^2dw\ge
\eta^2$.

\emph{A set of small doubling.} Let $S=\{\varpi\ge\eta^2/2\}\subseteq E$.
Since $\varpi\le1$ and $\int\varpi\le1$, we have $\eta^2/2\le m_E(S)\le2/\eta^2$.
For $e\in S$ choose a representative of $e$ and a unit scalar so that
$\psi_e=c_eT_eg$ has $\langle\psi_e,h\rangle=\varpi(e)^{1/2}\ge\eta/\sqrt2$. The
Bochner integral $\Psi=\int_S\psi_e\,dm_E(e)$ has $\langle\Psi,h\rangle\ge
m_E(S)\eta/\sqrt2$, and $\norm h_2\le1$, so
\[
 \frac{m_E(S)^2\eta^2}2\le\norm\Psi_2^2\le\iint_{S\times S}
 \abs{\langle T_eg,T_{e'}g\rangle}=\iint_{S\times S}\varpi_1(e-e'),
\]
where $\varpi_1(d)=\abs{\langle T_dg,g\rangle}\le1$, by
Lemma~\ref{S:lem:projective}(2). Let $\Pi$ be the set of $(e,e')\in S^2$ with
$\varpi_1(e-e')\ge\eta^2/4$; then $m_E^2(\Pi)\ge\eta^2m_E(S)^2/4$. Let
$S_1=\{\varpi_1\ge\eta^2/4\}$. By Lemma~\ref{S:lem:projective}(3) with $h=g$,
$m_E(S_1)\le16/\eta^4$.

Apply Lemma~\ref{S:lem:fourwalk} to $S$ with $\alpha=\eta^2/4$. It gives
$C\subseteq S$ with $m_E(C)\ge\eta^4/16$ such that any $c,c'\in C$ are joined
by four-walks of measure at least $W_0=2^{-14}\alpha^5m_E(S)^3$. For a
four-walk $(r_1,e,r_2)$ from $c$ to $c'$, the differences
$d_1=c-r_1$, $d_2=e-r_1$, $d_3=e-r_2$ and $c'-r_2=d_1-d_2+d_3-(c-c')$ lie in
$S_1$. The map $(r_1,e,r_2)\mapsto(d_1,d_2,d_3)$ is a composition of shears,
negations and permutations of $E^3$, so it preserves Haar measure by Fubini.
Hence
\[
 W_0\le\mathrm{Conv}(c-c'),\qquad\mathrm{Conv}(x)=m_E^3\{(d_1,d_2,d_3)\in S_1^3:
 d_1-d_2+d_3-x\in S_1\},
\]
and $\int_E\mathrm{Conv}\,dm_E=m_E(S_1)^4$. By inner regularity choose a
compact $C'\subseteq C$ with $m_E(C')\ge m_E(C)/2$. Then $C'-C'$ is compact and
\[
 m_E(C'-C')\le\frac{m_E(S_1)^4}{W_0}\le\Bigl(\frac2\eta\Bigr)^{O(1)}m_E(C').
\]

\emph{Brunn--Minkowski.} Write $E=\R^r\times E'$ as in
Lemma~\ref{S:lem:E-structure}; Haar measure is Lebesgue measure times a Haar
measure $m'$ of $E'$, up to a constant factor that does not affect ratios. For a
compact $C\subseteq E$ we claim $m_E(C-C)\ge2^rm_E(C)$. If $r=0$ this follows by taking a translate of $C$ inside $C-C$ for nonempty $C$. Assume $r>0$, and let $C_{e'}\subseteq\R^r$
be the fibres and $U_t=\{e':\abs{C_{e'}}>t\}$. For $e',e'_0\in U_t$ the fibre
of $C-C$ over $e'-e'_0$ contains $C_{e'}-C_{e'_0}$, whose measure exceeds
$2^rt$ by the Brunn--Minkowski inequality
$\abs{X+Y}^{1/r}\ge\abs X^{1/r}+\abs Y^{1/r}$. So the set of $d'$ whose fibre has
measure greater than $2^rt$ contains a translate of $U_t$, and integrating
over $t$ gives the claim. Applied to $C'$, it gives $2^r\le(2/\eta)^{O(1)}$, so
$r=O(L)$.

\emph{Conclusion.} Restricting an alternating form to a subspace of
codimension $c$ lowers its rank by at most $2c$. Hence
$\rank B\le r+2\codim\kk\le C_{k,\eps}L^{k-1+\eps}$. For $k=2$ the proof of
Lemma~\ref{S:lem:pure-proj} makes no projection, so $K=A$ and $\rank B=r\le
CL$. \qed

\section{Haar compression on nilmanifolds}\label{S:sec:haar}

We prove Theorem~\ref{S:thm:haar} in a stronger form, which also records the
dimension of every layer of the quotient and a bound on its brackets. The
latter is what Section~\ref{S:sec:cyclic} needs for unit structure constants
at the same exponent.

\subsection{Joint tensor cost}
Let $\g$ be a nilpotent Lie algebra with a rational structure $\g_\Q$, for
instance $\g=\Lie G$ with $\g_\Q$ the $\Q$-span of $\log\Gamma$. Put
$D_1(x)=x$ and $D_r(x_1,\ldots,x_r)=[x_1,D_{r-1}(x_2,\ldots,x_r)]$ for
$r\ge2$, the right-nested brackets. For a multilinear map
$\Phi:\g^r\to W$ into a vector space with a rational structure, defined
over $\Q$, its \emph{rational tensor rank} $\rk_\Q\Phi$ is the least number
of terms $v\,\mu_1(x_1)\cdots\mu_r(x_r)$, with $v\in W_\Q$ and rational
covectors $\mu_l$ on $\g$, whose sum is $\Phi$. The \emph{joint tensor cost}
of $\g$ is
\[
 \mathsf C(\g)=\sum_{r\ge1}\rk_\Q D_r ,
\]
a finite sum because $D_r=0$ for large $r$. The term $r=1$ is $\dim\g$.

\begin{lemma}\label{S:lem:tensor}
Let $\g$, $\g'$ be rational nilpotent Lie algebras.
\begin{enumerate}
\item $\mathsf C(\g\times\g')\le\mathsf C(\g)+\mathsf C(\g')$.
\item If $\h\le\g$ is a rational subalgebra and $\mathfrak i\le\g$ a rational
ideal, then $\mathsf C(\h)\le\mathsf C(\g)$ and $\mathsf C(\g/\mathfrak
i)\le\mathsf C(\g)$.
\item Let $\pi:\g\to\mathfrak q$ be a surjective homomorphism of rational Lie
algebras, defined over $\Q$, let $W\le\g$ and $W'=\pi(W)$, and let $c$ be a
rational linear form on $W'$. If $D_r$ takes values in $W$ on $\g^r$, then
$\rk_\Q((c\circ\pi)\circ D_r^{\g})\le\rk_\Q(c\circ D_r^{\mathfrak q})$. If $b$ is a
rational linear form on $W$ vanishing on $W\cap\ker\pi$ and $\bar b$ is the
induced form on $W'$, then $\rk_\Q(\bar b\circ D_r^{\mathfrak q})\le
\rk_\Q(b\circ D_r^{\g})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $D_r$ on the product is the pair of the two maps $D_r$, and a term on
one factor becomes a term on the product after composing its covectors
with the projection. (2) For $\h$ choose a rational linear retraction
$P:\g\to\h$; then $D_r^{\h}=P\circ D_r^{\g}$ on $\h^r$, and restricting a
decomposition gives one for $D_r^{\h}$. For $\g/\mathfrak i$ choose a rational
linear section $\sigma$ of the quotient map $\pi$; then
$D_r^{\g/\mathfrak i}(x_1,\ldots,x_r)=\pi D_r^{\g}(\sigma x_1,\ldots,\sigma x_r)$. (3)
The first claim holds because $c\pi D_r^{\g}(x)=cD_r^{\mathfrak q}(\pi x_1,\ldots,\pi
x_r)$, and composing the covectors of a decomposition with $\pi$ gives a
decomposition. For the second use a rational linear section $\sigma$ of $\pi$:
$\bar bD_r^{\mathfrak q}(y)=b D_r^{\g}(\sigma y_1,\ldots,\sigma y_r)$, because both
sides depend only on the image of $D_r^{\g}(\sigma y)$ in $W'$.
\end{proof}

The bounds for pure modes and tori enter only through their exponents. For
$\alpha\ge1$ and $k\ge2$ we say that the \emph{bounds with exponent $\alpha$ hold up
to degree $k$} if there is a constant $C$ such that, for every $2\le m\le k$,
Proposition~\ref{S:prop:pure} holds in degree $m$ with $\rank B\le
CL^{\alpha(m-1)}$, and Theorem~\ref{S:thm:torus} holds at order $m+1$ with
codimension at most $CL^{\alpha(m-1)}$. For $\alpha>1$ this holds for every $k$, by
Proposition~\ref{S:prop:pure} and Theorem~\ref{S:thm:torus} with $\eps=\alpha-1$,
since $m-1+\alpha-1\le\alpha(m-1)$ for $m\ge2$. For $\alpha=1$ it holds for $k=2$, for
$k=3$ under Input~\ref{S:inp:rank3}, and for every $k$ under
Input~\ref{S:inp:sharp-rank}, by Section~\ref{S:subsec:low-order}.

\begin{theorem}\label{S:thm:profile}
Let $k\ge1$ and $\alpha\ge1$, and if $k\ge2$ assume the bounds with exponent $\alpha$
up to degree $k$. There is $C$ with the following property. Let $G/\Gamma$ be
a filtered nilmanifold of degree at most $k$, and $f$ measurable with
$\abs f\le1$ and $\norm f_{U^{k+1}}\ge\delta$. There is a connected rational
normal subgroup $N\trianglelefteq G$ such that the quotient $Q=G/N$, with the
filtration $Q_i=G_iN/N$, satisfies
\begin{enumerate}
\item $\dim Q_i\le CL^{\alpha(k-i)}$ for $1\le i\le k$;
\item $\mathsf C(\Lie Q)\le CL^{\alpha(k-1)}$;
\item $\norm{\E(f\mid G/N\Gamma)}_2^2\ge(\delta/2)^{C}$.
\end{enumerate}
\end{theorem}

Theorem~\ref{S:thm:haar} is the case $\alpha=1+\eps/(k-1)$ of part (1) with $i=1$,
for $k\ge2$, and its statements with $\eps=0$ are the case $\alpha=1$, by
Corollary~\ref{S:cor:low-order}; for $k=1$ it is the bound $\dim Q_1\le1$ proved
next. The proof is by induction on $k$. For $k=1$ the group $G$ is abelian and
$G/\Gamma$ is a torus. Then $\delta^4\le\norm f_{U^2}^4\le\max_\xi\abs{\dual
f(\xi)}^2$, the identity component $N$ of the kernel of a maximizing
character has codimension at most one, $\norm{P_Nf}_2^2\ge\delta^4$, and
$\mathsf C(\Lie Q)=\dim Q\le1$.

From now on $k\ge2$, the bounds with exponent $\alpha$ hold up to degree $k$,
and Theorem~\ref{S:thm:profile} holds in all degrees less than $k$ with the same
$\alpha$. All constants depend only on $k$ and $\alpha$, a threshold is
\emph{popular} if it is at least $(\delta/2)^C$, and we write $L_\eta=
\log_2(2/\eta)$, which is $O(L)$ at popular thresholds. Let
$V=G_2$, choose a rational complement $\aaa$ of $\vv$ in $\g$, and identify
$G/V$ with the vector group $\aaa$ through $a\mapsto e^aV$. Let
$\Lambda_A\subseteq\aaa$ be the image of $\Gamma$ and $A_\Gamma=\aaa/\Lambda_A$
the horizontal torus. For $a\in A_\Gamma$ we write $\tilde a$ for its lift to
a fixed fundamental cell, and $s(\tilde a)=e^{\tilde a}$.

\subsection{The paired group}

\begin{lemma}\label{S:lem:paired}
Let
\[
 H=\{(x,y)\in G^2:x^{-1}y\in V\},\qquad
 H_i=\{(x,y)\in G_i^2:x^{-1}y\in G_{i+1}\}\ (i\ge1),\quad H_0=H_1,
\]
and $\Gamma_H=H\cap\Gamma^2$.
\begin{enumerate}
\item $H_\bullet$ is a filtration of degree $k$ on $H$ by rational
subgroups, $\Lie H_i=\Delta(\g_i)+(0\oplus\g_{i+1})$, and $H_k=\Delta(G_k)$
is central in $H$.
\item The map $(x,y)\Gamma_H\mapsto(x\Gamma,y\Gamma)$ identifies $H/\Gamma_H$
with the set of pairs in $(G/\Gamma)^2$ with the same image in $A_\Gamma$.
Under Haar measure the first point is Haar distributed, and given it the
second is distributed by the orbit measure of $V$ through the first.
\item For bounded measurable $\Phi$ on $\HK^{k+1}(G/\Gamma)$,
\[
 \int\Phi\,d\mu^{[k+1]}=\int_{A_\Gamma}\int\Phi\bigl((x_\omega)_{\omega},
 (s(\tilde a)y_\omega)_\omega\bigr)\,d\mu_H^{[k]}\bigl((x_\omega,y_\omega)_\omega\bigr)\,da,
\]
where the first and second families are the faces $\omega_{k+1}=0$ and
$\omega_{k+1}=1$, and $\mu_H^{[k]}$ is the Haar measure on
$\HK^k(H/\Gamma_H)$.
\item Let $\bar H=H/\Delta(G_k)$ with the filtration $H_i/\Delta(G_k)$. It
has degree $k-1$, and a $\Delta(G_k)$-invariant function on $H/\Gamma_H$
has the same $U^k$ norm on $H/\Gamma_H$ and on $\bar H/\bar\Gamma_H$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $H_i=\Delta(G_i)\cdot(\{1\}\times G_{i+1})$ is a closed connected
subgroup because $G_{i+1}$ is normal, and its Lie algebra is as stated. The
brackets $[(X,X),(Y,Y)]$, $[(X,X),(0,Y)]$ and $[(0,X),(0,Y)]$ lie in the
required spaces because $[\g_i,\g_j]\subseteq\g_{i+j}$. Since every term of
the Baker--Campbell--Hausdorff expansion of a group commutator
$[e^X,e^Y]$ is an iterated bracket containing both $X$ and $Y$, this gives
$[H_i,H_j]\subseteq H_{i+j}$. The Lie algebras are spanned by rational
vectors, so the subgroups are rational with respect to $\Gamma^2$. Finally
$H_k=\Delta(G_k)\cdot(\{1\}\times G_{k+1})=\Delta(G_k)$, which is central.

(2) If $x\Gamma$ and $y\Gamma$ have the same image in $A_\Gamma$ then
$y=vx\gamma$ with $v\in V$ and $\gamma\in\Gamma$, and $(x,y\gamma^{-1})\in H$.
If $(x,y)$ and $(x\gamma_1,y\gamma_2)$ lie in $H$ with $\gamma_i\in\Gamma$,
then $\gamma_1^{-1}\gamma_2\in V$, so $(\gamma_1,\gamma_2)\in\Gamma_H$. The map
is therefore a continuous bijection from a compact space, hence a
homeomorphism onto its closed image. The description of Haar measure is
Lemma~\ref{S:lem:fibration} for the normal subgroup $\{1\}\times V$ of $H$,
whose orbits are $\{x\Gamma\}\times Vx\Gamma$.

(3) Define $\Phi_{\mathrm h}:\HK^{k+1}(G_\bullet)\to\aaa$ by sending $(c_0,c_1)$ to
the image of $c_1(0)c_0(0)^{-1}$ in $G/V=\aaa$. It is a homomorphism because
$G/V$ is abelian, it is onto, and it maps the lattice
$\HK^{k+1}(\Gamma_\bullet)$ onto $\Lambda_A$; for the last point use the
cubes $(1,\gamma^{\{0,1\}^k})$, which carry $\gamma\in\Gamma$ on a face of
codimension one. We claim that its kernel is $\HK^k(H_\bullet)$, where a pair
of $k$-cubes is read as an $H$-valued configuration. Both are connected, so
it suffices to compare Lie algebras. Write an element of the Lie algebra of
Lemma~\ref{S:lem:hk}(1) as $Y=\sum_UX_U^{F_U}$ over upper faces of
$\{0,1\}^{k+1}$, with $X_U\in\g_{\abs U}$. The differential of
$\Phi_{\mathrm h}$ sends $Y$ to the image of $X_{\{k+1\}}$ in $\aaa$. A term
with $k+1\notin U$ is the diagonal element $(X_U,X_U)$ on a face of
codimension $\abs U$ of $\{0,1\}^k$, which lies in $\Lie H_{\abs U}$. A term
with $U=U'\cup\{k+1\}$ is $(0,X_U)$ on a face of codimension $\abs{U'}$, and
$X_U\in\g_{\abs{U'}+1}$. This lies in $\Lie H_{\abs{U'}}$ when $U'\ne\emptyset$.
For $U'=\emptyset$ it lies in $\Lie H_0=\Delta(\g)+(0\oplus\vv)$ exactly when
$X_{\{k+1\}}\in\vv$. This proves the claim; the reverse inclusion holds
because the generators of $\Lie\HK^k(H_\bullet)$ are of these forms. Now
apply Lemma~\ref{S:lem:fibration} with $\cS=\ker\Phi_{\mathrm h}$, which is
normal and rational. The orbit space is $\aaa/\Lambda_A=A_\Gamma$ with Haar
measure, and the orbit over $a$ contains the representative
$(1,s(\tilde a)^{\{0,1\}^k})$. Lemma~\ref{S:lem:fibration}(1) gives the formula.
(4) is Lemma~\ref{S:lem:cube-facts}(5).
\end{proof}

\subsection{An intertwining operator}
The next proposition replaces the iterated use of Fourier masks by a single
contraction. Its output $g$ is invariant under a subgroup $N$ of $V=G_2$
whose quotient layers are as small as the induction allows, and every
quotient found for $g$ transfers back to $f$ at the cost of intersecting
with a second subgroup $K$.

\begin{proposition}\label{S:prop:operator}
Let $k\ge2$ and $\alpha\ge1$, and assume Theorem~\ref{S:thm:profile} in degree
$k-1$ with exponent $\alpha$. Let $G/\Gamma$ have degree $k$, let $\chi$ be a
character of the torus $G_k/(G_k\cap\Gamma)$, and let $f$ be measurable and
$1$-bounded with $f(zx)=\chi(z)f(x)$ for $z\in G_k$ and
$\norm f_{U^{k+1}}\ge\delta$. There are connected rational normal subgroups
$N\le V$ and $K\le G$, and a measurable $1$-bounded function $g$ on
$G/\Gamma$, such that
\begin{enumerate}
\item $[K,V]\subseteq N$, $\g_k\subseteq\Lie K$, and
\[
 \dim\frac{\g_i}{\g_i\cap\nn}\le CL^{\alpha(k-i)}\ (2\le i\le k),\qquad
 \dim\frac{\g_i}{\g_i\cap\Lie K}\le CL^{\alpha(k-1-i)}\ (1\le i\le k-1),
\]
where $\nn=\Lie N$, and $\mathsf C(\g/\Lie K)\le CL^{\alpha(k-2)}$;
\item $g$ is $N$-invariant, $g(zx)=\chi(z)g(x)$ for $z\in G_k$, and
$\norm g_{U^{k+1}}\ge(\delta/2)^{C}$;
\item $\norm{P_Jg}_2\le\norm{P_{J\cap K}f}_2$ for every rational normal
subgroup $J\le G$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The dual function.} The evaluation $c\mapsto c(0)$ is a homomorphism
on $\HK^{k+1}(G_\bullet)$ with rational kernel, so by
Lemma~\ref{S:lem:fibration} the cube measure disintegrates over the base
vertex. Let
\[
 \cj{D(x)}=\int\prod_{\omega\ne0}\mathcal C^{\abs\omega}f(c(\omega))\,
 d\mu^{[k+1]}(c\mid c(0)=x).
\]
Then $\abs D\le1$, $\int f\cj D=\norm f_{U^{k+1}}^{2^{k+1}}$, and the cube
integral with $D$ at the base vertex and $f$ elsewhere equals
$\norm D_2^2$. By Cauchy--Schwarz, $\norm D_2\ge\norm f_{U^{k+1}}^{2^{k+1}}$.
Translating a cube by the diagonal element $z^{\{0,1\}^{k+1}}$, $z\in G_k$,
preserves $\mu^{[k+1]}$, which gives $D(zx)=\chi(z)D(x)$ because
$\sum_{\omega\ne0}(-1)^{\abs\omega+1}=1$.

\emph{Splitting.} By Lemma~\ref{S:lem:paired}(3),
$\norm D_2^2=\int_{A_\Gamma}I(a)\,da$, where $I(a)$ is the integral over
$\HK^k(H/\Gamma_H)$ of $\prod_\omega\mathcal C^{\abs\omega}\Psi^a_\omega$ with
\[
 \Psi^a_\omega(x,y)=F_\omega(x)\,\cj{f(s(\tilde a)y)},\qquad
 F_0=D,\quad F_\omega=f\ (\omega\ne0).
\]
Fix $a$ with $\abs{I(a)}\ge\norm D_2^2\ge\delta^{2^{k+2}}$. All $\Psi^a_\omega$ are
$1$-bounded and invariant under $\Delta(G_k)$, because $f$ and $D$ have the
same central character. By the Gowers--Cauchy--Schwarz inequality on
$H/\Gamma_H$ and Lemma~\ref{S:lem:paired}(4), $\Psi^a_0$ has $U^k$ norm at
least $\delta^{2^{k+2}}$ on $\bar H/\bar\Gamma_H$. Theorem~\ref{S:thm:profile} in
degree $k-1$ gives a connected rational normal subgroup of $\bar H$; let
$L_0\le H$ be its preimage. Then $L_0\supseteq\Delta(G_k)$,
\begin{equation}\label{S:eq:L0-layers}
 \dim\frac{H_i}{H_i\cap L_0}\le CL^{\alpha(k-1-i)}\ (1\le i\le k-1),\qquad
 \mathsf C(\Lie H/\Lie L_0)\le CL^{\alpha(k-2)},
\end{equation}
since $H_i/(H_i\cap L_0)$ and $\Lie H/\Lie L_0$ are the corresponding objects
for $\bar H$, and $\Psi=P_{L_0}\Psi^a_0$ satisfies $\norm\Psi_2^2\ge\eta_1:=
(\delta^{2^{k+2}}/2)^{C}$. Moreover $\Psi$ is $1$-bounded and
$\Psi(\ell h)=\Psi(h)$ for $\ell\in L_0$.

\emph{The operator.} For a function $u$ on $G/\Gamma$ put
\[
          Tu(x)=\int\Psi(x,y)\,u(s(\tilde a)y)\,dm_{Vx}(y),
\]
the integral over the orbit $Vx\Gamma$ of $V$. By Jensen's inequality and
Lemma~\ref{S:lem:paired}(2), $T$ contracts $L^\infty$ and $L^2$, since the
second coordinate of $H/\Gamma_H$ is Haar distributed and $L_{s(\tilde a)}$
preserves Haar measure. By Lemma~\ref{S:lem:paired}(2),
\[
 \int D\,\cj{Tf}=\int_{H/\Gamma_H}\Psi^a_0\,\cj\Psi=\norm\Psi_2^2\ge\eta_1 .
\]
Let $g=Tf$. Then $\norm g_{U^{k+1}}\ge\abs{\int g\cj D}\ge\eta_1$, by the
Gowers--Cauchy--Schwarz inequality for the cube integral with $g$ at the
base and $f$ elsewhere. For $z\in G_k$, $\Psi(zx,y)=\Psi((z,z)(x,z^{-1}y))=
\Psi(x,z^{-1}y)$, and substituting $y\mapsto zy$ gives $g(zx)=\chi(z)g(x)$.

\emph{The subgroups.} Let $N$ be the connected group with Lie algebra
$\nn=\{X\in\vv:(X,0)\in\Lie L_0\}$ and $K$ the one with Lie algebra
$\{X\in\g:(X,X)\in\Lie L_0\}$. They are rational, and they are normal in $G$
because conjugation by $(t,t)\in H$ preserves $L_0$ and maps $(n,1)$ to
$(tnt^{-1},1)$. For $2\le i\le k$ the injective linear map $X\mapsto(X,0)$
sends $\g_i$ into $\Lie H_{i-1}=\Delta(\g_{i-1})+(0\oplus\g_i)$, because
$(X,0)=(X,X)-(0,X)$, and the preimage of $\Lie L_0$ is $\g_i\cap\nn$. For
$1\le i\le k$ the map $X\mapsto(X,X)$ sends $\g_i$ into $\Lie H_i$ with
preimage $\g_i\cap\Lie K$, and $\Delta(\g_k)\subseteq\Lie L_0$. Hence
\eqref{S:eq:L0-layers} gives the layer bounds in (1) and $\g_k\subseteq\Lie
K$. The diagonal map induces an injective homomorphism of rational Lie
algebras $\g/\Lie K\to\Lie H/\Lie L_0$, so $\mathsf C(\g/\Lie K)\le
CL^{\alpha(k-2)}$ by Lemma~\ref{S:lem:tensor}.
For $t\in K$ and $v\in V$, normality of $L_0$ in $H$ gives
$[(t,t),(v,1)]=([t,v],1)\in L_0$. So $[K,V]$ lies in
$\{n\in V:(n,1)\in L_0\}$, which is the connected group $N$ by fact (1) of
Section~\ref{S:sec:prelim}.

\emph{Invariance and intertwining.} If $n\in N$ then $V(nx)=Vx$ and
$\Psi(nx,y)=\Psi((n,1)(x,y))=\Psi(x,y)$, so $g(nx)=g(x)$. For $t\in K$, the
orbit $V(tx)=tVx$ carries the image of $m_{Vx}$ under left translation by
$t$, and $\Psi(tx,ty)=\Psi(x,y)$. Substituting $y\mapsto ty$ gives
\begin{equation}\label{S:eq:intertwine}
 (Tu)(tx)=T\bigl(u\circ L_{s(\tilde a)ts(\tilde a)^{-1}}\bigr)(x).
\end{equation}
Let $J$ be rational normal, put $J_0=J\cap K$, and let $\mathcal I$ be the
space of $J_0$-invariant functions. By \eqref{S:eq:intertwine} and normality
of $J_0$, $T\mathcal I\subseteq\mathcal I$. Using Lemma~\ref{S:lem:paired}(2)
with the two coordinates exchanged, which is legitimate because
$(x,y)\mapsto(y,x)$ preserves $H$ and $\Gamma_H$, the adjoint is
$T^*w(z)=\int\cj{\Psi(x,s(\tilde a)^{-1}z)}w(x)\,dm_{Vs(\tilde a)^{-1}z}(x)$.
The same substitution with $t'=s(\tilde a)^{-1}ts(\tilde a)\in J_0$ shows
$T^*\mathcal I\subseteq\mathcal I$. Hence $T$ maps $\mathcal I$ and its
orthogonal complement into themselves, so $T$ commutes with $P_{J_0}$.
Therefore
\[
 \norm{P_Jg}_2\le\norm{P_{J_0}g}_2=\norm{TP_{J_0}f}_2\le\norm{P_{J_0}f}_2 .
\]
\end{proof}

\subsection{A face estimate}
Fix $j\ge3$ and $B\ge0$. Let $G/\Gamma$ be a filtered nilmanifold, with bracket
maps $D_r:\g^r\to\g_2$ for $r\ge2$. A rational linear form $b$ on $\g_2$ is
\emph{$(j,B)$-admissible} if $b(\g_j)=0$ and $\sum_{r\ge2}\rk_\Q(b\circ
D_r)\le B$. Put
\[
 E_j(G;B)=\{v\in\g_{j-1}:\ b(v)=0\text{ for every $(j,B)$-admissible }b\}.
\]
Admissible forms have bracket forms $(x,y)\mapsto b([x,y])$ of rank at most
$B$. The space $E_j(G;B)$ consists of the directions of the $(j-1)$-th layer
that no cheap bracket functional detects; the face estimate below shows that
a function of large norm cannot detect them either.

\begin{lemma}\label{S:lem:E}
\begin{enumerate}
\item $E_j(G;B)$ is a rational ideal of $\g$ with $\g_j\subseteq
E_j(G;B)\subseteq\g_{j-1}$.
\item Let $u:G\to P$ be a homomorphism of filtered groups into a filtered
nilmanifold which is a pointwise limit of homomorphisms of filtered groups
with rational differentials. Then $du(E_j(G;B))\subseteq E_j(P;B)$.
\item If $G$ has degree at most $j-1$ and $N'\trianglelefteq G$ is a connected
rational normal subgroup with $\mathsf C(\Lie(G/N'))\le B$, then
$E_j(G;B)\subseteq\Lie N'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The admissible forms are rational and vanish on $\g_j$, and
$[\g,E_j(G;B)]\subseteq[\g,\g_{j-1}]\subseteq\g_j$. (2) Let $u_m\to u$ with
rational differentials, and let $b$ be $(j,B)$-admissible for $P$. Then
$b\circ du_m$ is a rational form on $\g_2$ vanishing on $\g_j$, and
$b\circ du_m\circ D_r^{\g}=b\circ D_r^{\mathfrak p}\circ(du_m)^{\times r}$ has rank at
most $\rk_\Q(b\circ D_r^{\mathfrak p})$. So $b\circ du_m$ is admissible for $G$,
and $du_m(E_j(G;B))\subseteq\ker b$. Also $du_m(\g_{j-1})\subseteq\mathfrak
p_{j-1}$, so $du_m(E_j(G;B))\subseteq E_j(P;B)$, a closed subspace; let
$m\to\infty$. (3) Let $\pi:\g\to\mathfrak q=\Lie(G/N')$ be the quotient map. For a
rational form $c$ on $\mathfrak q$ the form $b=c\circ\pi$ on $\g_2$ vanishes on
$\g_j=0$, and by Lemma~\ref{S:lem:tensor}(3)
$\sum_{r\ge2}\rk_\Q(b\circ D_r^{\g})\le\sum_{r\ge2}\rk_\Q D_r^{\mathfrak q}\le
\mathsf C(\mathfrak q)\le B$. So $b$ is admissible, and $c(\pi v)=0$ for
$v\in E_j(G;B)$. Rational forms separate the points of $\mathfrak q$, so
$\pi v=0$.
\end{proof}

For a face $F\subseteq\{0,1\}^n$, an element $e\in G$ and a cube $c$, let
$e^Fc$ denote the configuration obtained by replacing $c(\omega)$ by
$ec(\omega)$ for $\omega\in F$. We evaluate products of vertex functions
on it. It need not be a cube for the original filtration.

\begin{proposition}[Face estimate]\label{S:prop:face}
Let $j\ge3$ and $\alpha\ge1$, and assume Theorem~\ref{S:thm:profile} in degree
$j-1$, with constant $C_{j-1}$. Let $0<\eps_0\le1$ and
$B\ge C_{j-1}\log_2(4/\eps_0)^{\alpha(j-2)}$. Let $n\ge j$, let $G/\Gamma$ have
degree at most $n-1$, let $F\subseteq\{0,1\}^n$ be a face of codimension $j$,
$e\in\exp E_j(G;B)$, and let $f_\omega$, $\omega\in\{0,1\}^n$, be measurable and
$1$-bounded. Then
\[
 \Bigl|\int\prod_\omega\mathcal C^{\abs\omega}f_\omega\bigl((e^Fc)(\omega)\bigr)
 d\mu^{[n]}(c)-\int\prod_\omega\mathcal C^{\abs\omega}f_\omega(c(\omega))\,d\mu^{[n]}(c)\Bigr|
 \le2\eps_0^{2^{j-n}} .
\]
\end{proposition}

\begin{proof}
Induction on $n$. For $n=j$ the face is a vertex $\omega_0$. The difference is
the cube integral with $\phi=f_{\omega_0}\circ L_e-f_{\omega_0}$ at $\omega_0$ and $f_\omega$
elsewhere, so by the Gowers--Cauchy--Schwarz inequality its modulus is at
most $\norm\phi_{U^j}$. Suppose that $\norm{\phi/2}_{U^j}>\eps_0/2$. The group
has degree at most $j-1$, so Theorem~\ref{S:thm:profile} in degree $j-1$ gives
a connected rational normal $N'$ with $\mathsf C(\Lie(G/N'))\le
C_{j-1}\log_2(4/\eps_0)^{\alpha(j-2)}\le B$ and $P_{N'}\phi\ne0$. By
Lemma~\ref{S:lem:E}(3), $e\in N'$. Since $P_{N'}$ commutes with left translations
and $P_{N'}f_{\omega_0}$ is $N'$-invariant, $P_{N'}(f_{\omega_0}\circ L_e)=
(P_{N'}f_{\omega_0})\circ L_e=P_{N'}f_{\omega_0}$, so $P_{N'}\phi=0$, a contradiction.
Hence the difference is at most $\eps_0$.

Let $n>j$, and put $\eps_{n-1}=2\eps_0^{2^{j-n+1}}$. Since $F$ has codimension
$j<n$, it has a free direction; by the symmetry of $\mu^{[n]}$
(Lemma~\ref{S:lem:hk}(4)) we may take it to be the last one, so that
$F=F'\times\{0,1\}$ with $F'$ of codimension $j$ in $\{0,1\}^{n-1}$. Let
$Z=G_{n-1}$, which is central; if it is trivial, only the trivial character
occurs below. Taking components commutes with translation by $e$, because $Z$
is central, so by Lemma~\ref{S:lem:top}(1) both integrals are absolutely
convergent sums over the characters $\chi$ of $Z/(Z\cap\Gamma)$ of the integrals
$I^e_\chi$ and $I_\chi$ of the components $f_{\omega,\chi}$. Fix $\chi$. By
Lemma~\ref{S:lem:paired}(3) in degree $n-1$, $I_\chi=\int_{A_\Gamma}I_\chi(a)\,da$,
where $I_\chi(a)$ is the integral over $\HK^{n-1}(H/\Gamma_H)$ of the product of
the functions
\[
 \Psi_{\omega'}(x,y)=f_{(\omega',0),\chi}(x)\,\cj{f_{(\omega',1),\chi}(s(\tilde a)y)},
 \qquad\omega'\in\{0,1\}^{n-1},
\]
with the signs $\mathcal C^{\abs{\omega'}}$. They are $1$-bounded and invariant
under $\Delta(Z)$, because both factors have the central character $\chi$, so
they are functions on $\bar H/\bar\Gamma_H$, which has degree at most $n-2$
(Lemma~\ref{S:lem:paired}(4)). Translating by $e$ at the vertices of $F$ replaces
$\Psi_{\omega'}$, $\omega'\in F'$, by $\Psi_{\omega'}\circ L_{u(e)}$, where
\[
 u(g)=(g,s^{-1}gs)\bmod\Delta(Z),\qquad s=s(\tilde a).
\]
The map $u:G\to\bar H$ is a homomorphism of filtered groups: for $g\in G_i$
both coordinates lie in $G_i$, and $g^{-1}s^{-1}gs\in[G_i,G]\subseteq
G_{i+1}$. It is the limit of the maps obtained by replacing $s$ with
elements of rational logarithm, whose differentials are rational because
$\mathrm{Ad}$ of such an element is a polynomial in $\mathrm{ad}$ of a
rational vector with rational coefficients. By Lemma~\ref{S:lem:E}(2),
$u(e)\in\exp E_j(\bar H;B)$. The induction hypothesis for $n-1$, applied on
$\bar H/\bar\Gamma_H$ for each $a$, gives $\abs{I^e_\chi-I_\chi}\le\eps_{n-1}$.

Fix a vertex $\omega_0$ and three of its neighbours $\omega_1,\omega_2,\omega_3$,
which exist since $n\ge4$, and put $p_{l,\chi}=\norm{f_{\omega_l,\chi}}_2$. These
four vertices are independent and Haar distributed under $\mu^{[n]}$, and
translation does not change the $L^2$ norms, so $\abs{I^e_\chi}$ and
$\abs{I_\chi}$ are at most $\prod_{l\le3}p_{l,\chi}$. Hence
\[
 \abs{I^e_\chi-I_\chi}\le\min\Bigl(\eps_{n-1},2\prod_{l\le3}p_{l,\chi}\Bigr)
 \le(2\eps_{n-1})^{1/2}\prod_{l\le3}p_{l,\chi}^{1/2},
\]
and by H\"older's inequality and Parseval along $Z$,
$\sum_\chi\prod_{l\le3}p_{l,\chi}^{1/2}\le\prod_{l\le3}(\sum_\chi p_{l,\chi}^2)^{1/4}\le1$.
The total error is at most $(2\eps_{n-1})^{1/2}=2\eps_0^{2^{j-n}}$.
\end{proof}

\subsection{Enlarging the filtration}
Let $G/\Gamma$ have degree $k\ge3$, put $n=k+1$, let $3\le j\le k$, and let
$E\subseteq\g_{j-1}$ be a rational ideal containing $\g_j$. Give every element of
$\g_a$ the weight $a$, for $a\ge1$, and every element of $E$ the weight $j$.
For $i\ge1$ let $\h_i$ be the span of the Lie monomials, including single
letters, whose letters have total weight at least $i$.

\begin{lemma}\label{S:lem:enlarge}
\begin{enumerate}
\item $(\h_i)_{i\ge1}$ is a decreasing sequence of rational ideals with
$[\h_i,\h_{i'}]\subseteq\h_{i+i'}$, $\h_1=\g$, $\h_i=\g_i$ for $i<j$, $\h_j=E$, and
$\h_i=0$ for $i>jk$.
\item $\HK^n(\h_\bullet)$ is generated by $\HK^n(G_\bullet)$ and the elements
$e^F$ with $e\in\exp E$ and $F$ a face of codimension $j$.
\item Every element of $\HK^n(\h_\bullet)$ is a product of elements of
$\HK^n(G_\bullet)$ and of at most $2^{k+n+1}\dim\g_2$ elements $e^F$ as in (2).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Concatenating monomials adds weights, and bracketing with a single
letter of weight at least one raises the weight, so the $\h_i$ are ideals
with the stated bracket property; they are rational because the $\g_a$ and
$E$ are. A nonzero monomial has length at most $k$. If its assigned
weight is $w$ and it contains $\ell$ new letters then its old weight is at
least $w-\ell$, since $E\subseteq\g_{j-1}$. Hence $w\le k+\ell\le2k\le jk$.
This proves $\h_i=0$ for $i>jk$. For $i<j$, single letters give $\g_i\subseteq\h_i$; conversely a
monomial of weight at least $i$ in old letters lies in $\g_i$, and a monomial
containing a new letter lies in the ideal $E\subseteq\g_{j-1}\subseteq\g_i$. For
$i=j$, a single new letter lies in $E$, a monomial in old letters of weight at
least $j$ lies in $\g_j\subseteq E$, and a monomial containing a new letter and at
least one other letter lies in $[\g,E]\subseteq[\g,\g_{j-1}]\subseteq\g_j\subseteq E$.

(2) The elements $e^F$ lie in $\HK^n(\h_\bullet)$ because $E=\h_j$, and
$\HK^n(G_\bullet)\subseteq\HK^n(\h_\bullet)$ because $\g_i\subseteq\h_i$. By
Lemma~\ref{S:lem:hk}(1), the Lie algebra of $\HK^n(\h_\bullet)$ is spanned by the
vectors $X^{F_U}$ with $\abs U=i$ and $X$ a monomial of weight at least $i$ in
letters $X_1,\ldots,X_t$ of weights $a_1,\ldots,a_t$. Choose $U_l\subseteq U$ with
$\abs{U_l}\le a_l$ and $\bigcup_lU_l=U$. If $X_l$ is an old letter, or a new
letter with $\abs{U_l}<j$, then $X_l\in\g_{\abs{U_l}}$ and $X_l^{F_{U_l}}$ lies in the
Lie algebra of $\HK^n(G_\bullet)$; if $X_l$ is a new letter and $\abs{U_l}=j$, then
$X_l^{F_{U_l}}$ generates the one-parameter group $t\mapsto(\exp tX_l)^{F_{U_l}}$.
Since $[Y^{F},Y'^{F'}]=[Y,Y']^{F\cap F'}$, the monomial $X$ evaluated at the
vectors $X_l^{F_{U_l}}$ equals $X^{F_U}$. So the Lie algebra of
$\HK^n(\h_\bullet)$ is generated by that of $\HK^n(G_\bullet)$ and the vectors
$e^F$, which gives (2).

(3) Let $\mathfrak c$ be the Lie algebra of $\mathcal C=\HK^n(G_\bullet)$, let
$\mathcal N$ be the set of vectors $e^F$ with $e\in E$ and $\codim F=j$, and
let $I_r$ be the span of the Lie monomials of length at least $r$ in letters
from $\mathfrak c\cup\mathcal N$ that contain a letter from $\mathcal N$. By (2) the
Lie algebra of $\HK^n(\h_\bullet)$ is $\mathfrak c+I_1$; moreover $I_1$ is an ideal,
$[\mathfrak c+I_1,I_r]\subseteq I_{r+1}$, $I_{k+1}=0$, and
$I_1\subseteq\g_2^{\{0,1\}^n}$ because $E\subseteq\g_2$ is an ideal, so $\dim
I_1\le2^n\dim\g_2$. Hence $\HK^n(\h_\bullet)=\mathcal C\exp(I_1)$, and each
$\exp(I_r)/\exp(I_{r+1})$ is central in $\HK^n(\h_\bullet)/\exp(I_{r+1})$ and
isomorphic to the vector group $I_r/I_{r+1}$. Choose a basis of $I_r/I_{r+1}$
consisting of monomials $w=[Y_1,[Y_2,\ldots,Y_r]]$ of length $r$. Such
monomials span by Jacobi, which preserves the list of letters. For $t\in\R$
the group commutator $[\exp(tY_1),[\exp Y_2,\ldots,\exp Y_r]]$ is congruent
to $\exp(tw)$ modulo $\exp(I_{r+1})$, because the remaining terms of its
Baker--Campbell--Hausdorff expansion are brackets of length greater than $r$
in which every $Y_l$ occurs. The word in the factors
$\exp(\pm tY_1)$ and $\exp(\pm Y_l)$ has unreduced length $a_1=1$,
$a_{r+1}=2+2a_r$, so $a_r=3\cdot2^{r-1}-2\le2^{r+1}$. Each factor lies in
$\mathcal C$ or is of the form $e^F$.
Correcting an element of $\exp(I_1)$ successively for $r=1,\ldots,k$ uses at
most $\sum_r2^{r+1}\dim(I_r/I_{r+1})\le2^{k+1}\dim I_1$ such factors.
\end{proof}

\begin{proposition}\label{S:prop:enlarge}
In this setting, let $\mu_{\h}^{[n]}$ be the Haar probability of the cube
space of $\h_\bullet$, and suppose that for every face $F$ of codimension $j$,
every $e\in\exp E$ and all measurable $1$-bounded $f_\omega$, replacing $c$ by
$e^Fc$ changes the cube integral of $(f_\omega)$ for $\mu^{[n]}$ by at most
$\eps'$.
\begin{enumerate}
\item For all measurable $1$-bounded $f_\omega$,
\[
 \Bigl|\int\prod_\omega\mathcal C^{\abs\omega}f_\omega\,d\mu_{\h}^{[n]}-\int
 \prod_\omega\mathcal C^{\abs\omega}f_\omega\,d\mu^{[n]}\Bigr|\le2^{k+n+1}(\dim\g_2)\,\eps'.
\]
\item $M=\exp\h_n$ is a connected rational normal subgroup of $G$, the
filtration $(\h_i+\h_n)/\h_n$ of $G/M$ has degree at most $k$, and for measurable
$1$-bounded $f$ the $U^{k+1}$ norm of $P_Mf$ on $G/M\Gamma$ for that filtration
satisfies
\[
 \norm{P_Mf}_{U^{k+1}}^{2^{k+1}}=\int\prod_\omega\mathcal C^{\abs\omega}f\,d\mu_{\h}^{[n]} .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The group $\mathcal G=\HK^n(\h_\bullet)$ is a rational subgroup of
$G^{\{0,1\}^n}$ by Lemma~\ref{S:lem:hk}(3), so its cube space $X_{\h}$ is compact,
and it contains the old cube space, which carries $\mu^{[n]}$. Write $\Phi_f$
for the integrand. Let $g\in\mathcal G$ and write it as in
Lemma~\ref{S:lem:enlarge}(3). Translating by one factor at a time, the factors in
$\HK^n(G_\bullet)$ preserve $\mu^{[n]}$, and each factor $e^F$ changes the
integral by at most $\eps'$, applied to the translated functions, which are
again measurable and $1$-bounded. So $\abs{\int\Phi_f\,d(g_*\mu^{[n]})-\int\Phi_f\,
d\mu^{[n]}}\le2^{k+n+1}(\dim\g_2)\eps'$ for every $g\in\mathcal G$. The group
$\mathcal G$ is amenable; average $g_*\mu^{[n]}$ over a left F\o lner sequence.
Every weak limit is a $\mathcal G$-invariant probability on $X_{\h}$, hence equal to
$\mu_{\h}^{[n]}$, which proves (1) for continuous $f_\omega$. In general
approximate the $f_\omega$ in $L^1$ by continuous $1$-bounded functions; both
measures have Haar vertex marginals by Lemma~\ref{S:lem:cube-facts}(1), so
Lemma~\ref{S:lem:cube-facts}(6) applies to both integrals.

(2) By Lemma~\ref{S:lem:enlarge}(1), $\h_n$ is a rational ideal, and
$(\h_i+\h_n)/\h_n$ vanishes at $i=n=k+1$. The vertices are the faces of
codimension $n$, so $M^{\{0,1\}^n}\subseteq\mathcal G$, a normal subgroup. By
Lemma~\ref{S:lem:fibration}, $\mu_{\h}^{[n]}$ is an average of orbit measures of
$M^{\{0,1\}^n}$, which are products of $M$-orbit measures at the vertices; so
$f$ may be replaced by $P_Mf$ at every vertex. The image of $X_{\h}$ in
$(G/M\Gamma)^{\{0,1\}^n}$ is the cube space of the quotient filtration, and
$\mu^{[n]}_{\h}$ maps to its Haar measure by equivariance.
\end{proof}

\subsection{Product with a flat torus}
It remains to treat a function on a product of a nilmanifold and a
torus. We replace the nilmanifold by a polynomial orbit along a long cyclic
group, which reduces the problem to Theorem~\ref{S:thm:torus} with a finite
factor. Equidistribution is needed in the cube spaces, along boxes of every
proportion.

\begin{lemma}[Equidistributed cube sequences]\label{S:lem:equi}
Let $B/\Gamma_B$ be a filtered nilmanifold of degree at most $k$, with Lie
algebras $\mathfrak b_j$. For almost every $(X_1,\ldots,X_k)\in\mathfrak
b_1\times\cdots\times\mathfrak b_k$ the polynomial sequence
$p(n)=\exp(nX_1)\exp(n^2X_2)\cdots\exp(n^kX_k)$ has the following property for
$t\in\{1,k+2\}$. Let $Q_1(n)=p(n)\Gamma_B$ and
$Q_{k+2}(n,d)=(p(n+\omega\cdot d)\Gamma_B)_\omega\in\HK^{k+1}(B/\Gamma_B)$. For all
continuous $\Phi$ on the target and continuous compactly supported $\Psi$ on
$\R^t$,
\[
 P^{-t}\sum_{m\in\Z^t}\Psi(m/P)\,\Phi(Q_t(m))\longrightarrow\int_{\R^t}\Psi
 \cdot\int\Phi\qquad(P\to\infty),
\]
where the last integral is against Haar measure on $B/\Gamma_B$, respectively
on $\HK^{k+1}(B/\Gamma_B)$.
\end{lemma}

\begin{proof}
\emph{Polynomiality.} The map $n\mapsto(\exp X_j)^{n^j}$ is polynomial for the
filtration, and products of polynomial maps are polynomial. Let
$\cC=\HK^{k+1}(B_\bullet)$ with the filtration
$\cC_j=\cC\cap B_j^{\{0,1\}^{k+1}}$, which consists of rational subgroups by
Lemma~\ref{S:lem:hk}(5). The proof of \cite[Lemma 6.5]{CS} shows that
$Q_{k+2}$ is a polynomial map from $\Z^{k+2}$ to $\cC_\bullet$.

\emph{Horizontal characters.} A horizontal character $\eta$ of $\cC$ has the
form $\eta(e^Y)=\ell(Y)\bmod1$ for a linear form $\ell$ on $\Lie\cC$ vanishing
on brackets. We have $Q_{k+2}(n,d)=\prod_j\exp\bigl(((n+\omega\cdot
d)^jX_j)_\omega\bigr)$, and expanding $(n+\omega\cdot d)^j$ with
$\omega_i^2=\omega_i$ shows that the configuration
$((n+\omega\cdot d)^jX_j)_\omega$ is a sum of terms
$\frac{j!}{a_0!a_1!\cdots a_{k+1}!}\,n^{a_0}\prod_{i\in S}d_i^{a_i}\,X_j^{F_S}$
over $a$ with $a_0+\cdots+a_{k+1}=j$, where $S=\{i\ge1:a_i\ge1\}$ and $F_S$ is
the corresponding upper face. Hence $\eta\circ Q_{k+2}$ is
a real polynomial in which the monomial $\prod_{i\in S}d_i$, for
$S\ne\emptyset$, has coefficient $\abs S!\,\ell(X_{\abs S}^{F_S})$, and the
monomial $n$ has coefficient $\ell(X_1^{F_\emptyset})$. If $\eta\ne0$ then
$\ell\ne0$, and since $\Lie\cC$ is spanned by the $X^{F_S}$ with
$X\in\mathfrak b_{\abs S}$ (Lemma~\ref{S:lem:hk}(1)), some $S$ makes $X\mapsto
\ell(X^{F_S})$ a nonzero linear form on $\mathfrak b_{j_S}$, where
$j_S=\max(\abs S,1)$. For $t=1$ the coefficient of $n$ in $\eta\circ p$ is
$\ell(X_1)$ with $\ell\ne0$ on $\mathfrak b$. Since $\ell$ is integral on the
lattice, every coefficient of $\eta\circ Q_t$, in the monomial or in the
binomial basis, is a linear form in $(X_1,\ldots,X_k)$ with rational
coefficients in rational bases, and the coefficient just found is a nonzero
form. There are countably many horizontal characters and coefficients, and
for each nonzero form the set where it takes a rational value is a countable
union of hyperplanes. Outside this null set, every coefficient of every
$\eta\circ Q_t$ is either identically zero or irrational, and for $\eta\ne0$
some coefficient of a nonconstant monomial is irrational. In particular
$\eta\circ Q_t$ is not constant modulo one on $\Z^t$, since a polynomial whose
nonconstant part is integer valued on $\Z^t$ has rational coefficients.

\emph{Uniform equidistribution on translated cubes.} We use the quantitative
Leibman theorem only on cubes $m_0+[M]^t$ with equal sides, uniformly in the
base point $m_0\in\Z^t$; the Riemann sums below reduce the weights $\Psi$,
and hence boxes of every proportion, to such cubes. Fix an adapted rational
Mal'cev basis of the target, a Lipschitz $\Phi$, and $\delta'>0$ so small that
the basis is $1/\delta'$-rational. Suppose that for arbitrarily large $M$ some
$m_0\in\Z^t$ makes $(Q_t(m_0+m))_{m\in[M]^t}$ fail to be
$\delta'$-equidistributed. The corrected multiparameter quantitative Leibman
theorem with equal sides \cite[Theorem 8.6]{GT}, as corrected in \cite[\S3]{GTe}, applied to the
polynomial sequence $m\mapsto Q_t(m_0+m)$, gives a nonzero horizontal
character $\eta$ with $\abs\eta\ll\delta'^{-O(1)}$ and
$\norm{\eta\circ Q_t(m_0+\cdot)}_{C^\infty[M]}\ll\delta'^{-O(1)}$, with implied
constants independent of $m_0$ and $M$. Passing to a subsequence, $\eta$ is
fixed. Write $\eta\circ Q_t(m)=\sum_i\alpha_i\binom mi$ and let $D\ge1$ be the
largest $\abs i$ with $i\ne0$ and $\alpha_i\ne0$; by the previous paragraph
such $i$ exist and every such $\alpha_i$ with $\abs i=D$ is irrational. By the
Vandermonde identity $\binom{m_0+m}i=\sum_{j\le i}\binom{m_0}{i-j}\binom mj$,
the coefficient of $\binom mj$ in $\eta\circ Q_t(m_0+m)$ is
$\sum_{i\ge j}\alpha_i\binom{m_0}{i-j}$, which equals $\alpha_j$ when
$\abs j=D$. Thus the highest coefficients are irrational and invariant under
translation of the base point, so the smoothness norm is at least
$M^D\norm{\alpha_j}_{\R/\Z}\to\infty$, a contradiction. Hence for $M$ large
the averages over all translated cubes $m_0+[M]^t$ are within
$\delta'\norm\Phi_{\mathrm{Lip}}$ of $\int\Phi$, uniformly in $m_0$.

\emph{Riemann sums.} Partition $\Z^t$ into the translates $m_0+[M]^t$,
$m_0\in M\Z^t$, of one cube of side $M=\lfloor\eps_1P\rfloor$. Whatever the
shape and proportions of the support of $\Psi$, only $O(\eps_1^{-t})$ of these
cubes meet the support of $\Psi(\cdot/P)$, on each of them $\Psi(m/P)$ varies
by at most the modulus of continuity of $\Psi$ at scale $\eps_1\sqrt t$, and
the previous paragraph applies to each of them. Letting $P\to\infty$ and then
$\eps_1\to0$ gives the limit for Lipschitz $\Phi$, and uniform approximation
gives it for continuous $\Phi$. So the equal-sides statement of \cite{GTe}
suffices.
\end{proof}

\begin{proposition}[Product with a torus]\label{S:prop:product}
For every $k\ge1$ there is $c_k>0$ with the following property. Let
$B/\Gamma_B$ be a filtered nilmanifold of degree at most $k$, let $U$ be a
torus with the degree-one filtration, and let $F$ be measurable and
$1$-bounded on $B/\Gamma_B\times U$ with $\norm F_{U^{k+1}}\ge\eps$ for the
product filtration. Let $\eps'=c_k\eps$, and let $\kappa'$ and $T'$ be the
mass and codimension bounds of Theorem~\ref{S:thm:torus} at order $k+1$ and
threshold $\eps'$. There is a subtorus $U'\le U$ of codimension at most $T'$
with $\norm{P_{U'}F}_2^2\ge\kappa'/4$.
\end{proposition}

\begin{proof}
\emph{Approximation.} Approximate $F$ in $L^2$ by a continuous function and
then take Fej\'er means in $U$. This gives a continuous $1$-bounded $F'$ with
finite $U$-spectrum $S_U$ and $\norm{F-F'}_2\le\eps_2$, where $\eps_2$ is fixed
below. If $\eps_2$ is small, $\norm{F'}_{U^{k+1}}\ge\eps/2$.

\emph{A cyclic model.} Fix a continuous $\rho:\R\to[0,1]$ supported in
$(0,1/4)$ and positive on an interval, and put
$c_\rho=\int_{\R^{k+2}}\prod_\omega\rho(x+\omega\cdot y)\,dx\,dy>0$. Let $p$ be
as in Lemma~\ref{S:lem:equi} and, for an integer $P$, define on $C_P\times U$
\[
           F_P(n,u)=\rho(n/P)\,F'(p(n)\Gamma_B,u),\qquad n\in\{0,\ldots,P-1\}.
\]
A cube $(n;d)$ of $C_P$ contributes to $\norm{F_P}_{U^{k+1}}^{2^{k+1}}$ only if all
representatives $[n+\omega\cdot d]_P$ lie in $[0,P/4)$. Then every
two-dimensional face satisfies its additive relation in $\Z$, since both sides
lie in $[0,P/2)$, and an array all of whose two-dimensional faces are additive
is an affine cube. So the contributing cubes correspond bijectively to integer
cubes $(\tilde n,\tilde d)\in\Z^{k+2}$ with all vertices in $[0,P/4)$, and
\[
 \norm{F_P}_{U^{k+1}}^{2^{k+1}}=P^{-(k+2)}\sum_{m\in\Z^{k+2}}\Psi(m/P)\,
 \Phi_U(Q_{k+2}(m)),
\]
with $\Psi(x,y)=\prod_\omega\rho(x+\omega\cdot y)$ and
$\Phi_U(c)=\E_{u,h\in U}\prod_\omega\mathcal C^{\abs\omega}F'(c(\omega),u+\omega\cdot
h)$, a continuous function on $\HK^{k+1}(B/\Gamma_B)$. By
Lemma~\ref{S:lem:equi} the right side tends to
$c_\rho\norm{F'}_{U^{k+1}}^{2^{k+1}}$.

\emph{Torus theorem with a finite factor.} For large $P$, Theorem~\ref{S:thm:torus}
on $U\times C_P$ applies to $F_P$ with threshold $\eps'=(c_\rho/2)^{2^{-k-1}}\eps/2$,
which defines $c_k$. It gives a subtorus $U'_P\le U$ of codimension at most $T'$
with $\norm{P_{U'_P}F_P}_2^2\ge\eta_*=\kappa'$. The whole finite factor is
retained. Let $Q=S_U\cap(U'_P)^\perp$. Then
\[
 \norm{P_{U'_P}F_P}_2^2=\E_{n\in C_P}\rho(n/P)^2\,G_Q(p(n)\Gamma_B),\qquad
 G_Q(b)=\sum_{\xi\in Q}\Bigl|\int_UF'(b,u)e(-\xi\cdot u)\,du\Bigr|^2 .
\]
There are finitely many subsets $Q\subseteq S_U$, and each $G_Q$ is continuous.
By Lemma~\ref{S:lem:equi} with $t=1$, for $P$ large enough the right side is
within $\eta_*/2$ of $(\int\rho^2)\int G_Q=(\int\rho^2)\norm{P_{U'_P}F'}_2^2$
for every $Q$ simultaneously. Since $\int\rho^2\le1$, we get
$\norm{P_{U'_P}F'}_2^2\ge\eta_*/2$. Choosing $\eps_2\le(\eta_*/2)^{1/2}/4$, so that
$\norm{P_{U'_P}F}_2\ge(\eta_*/2)^{1/2}-\eps_2$, gives the claim for $F$ with
$U'=U'_P$.
\end{proof}

\subsection{Proof of Theorem~\ref{S:thm:profile}}
Let $f$ be as in the theorem, of degree $k\ge2$. We keep track of a current
filtered nilmanifold, a current function on it, and a list of recorded
forms. All filtrations below are proper and consist of rational subgroups;
quotients carry the image filtrations. Every quotient map is by a connected
rational normal subgroup, and every new filtration contains the image of the
previous one levelwise; this is what makes the bookkeeping at the end
additive.

\emph{Stage $2$: the first operator.} By Lemma~\ref{S:lem:top} choose $\chi$ with
$\norm{f_\chi}_{U^{k+1}}\ge\delta^2$, and apply Proposition~\ref{S:prop:operator}
to $f_\chi$. This gives $N_2$, $K_2$ and $g_2$. Let $G^{(2)}=G/N_2$ with the
image filtration, on which $g_2$ lives. By Proposition~\ref{S:prop:operator}(1),
$\dim G^{(2)}_i\le CL^{\alpha(k-i)}$ for $2\le i\le k$, and the image $\bar K$ of
$K_2$ centralizes $G^{(2)}_2$ and has codimension at most $CL^{\alpha(k-2)}$.
No forms are recorded at this stage.

\emph{Stages $j=3,\ldots,k$.} Suppose that after stage $j-1$ we have a filtered
nilmanifold $G^{(j-1)}$ of degree $k$, whose filtration we write
$\g_\bullet$, and a measurable $1$-bounded function $g_{j-1}$ with popular norm
$\eta_{j-1}=\norm{g_{j-1}}_{U^{k+1}}$, such that:
\begin{itemize}
\item[(i)] $\dim\g_i\le CL^{\alpha(k-i)}$ for $2\le i\le k$;
\item[(ii)] the image of $\bar K$ centralizes $\g_2$ and has codimension at
most $CL^{\alpha(k-2)}$;
\item[(iii)] the recorded forms are rational forms on $\g_2$, those of stage
$j'$ have $\sum_{r\ge2}\rk_\Q(b\circ D_r)\le B_{j'}$ and number at most
$CL^{\alpha(k-j'+1)}$, and their common zero set in $\g_2$ is $\g_{j-1}$.
\end{itemize}
For $j=3$ these hold with $G^{(2)}$ and $g_2$; in (iii) there are no forms
and $\g_2$ is the whole space. Choose a popular $\eps_0$ with
$2^{k+n+1}(\dim\g_2)\cdot2\eps_0^{2^{j-k-1}}\le\eta_{j-1}^{2^{k+1}}/2$, where
$n=k+1$, which is possible by (i), and put
$B_j=C_{j-1}\log_2(4/\eps_0)^{\alpha(j-2)}$, where $C_{j-1}$ is the constant of
Theorem~\ref{S:thm:profile} in degree $j-1$. Then $B_j\le CL^{\alpha(j-2)}$. Let
$E_j=E_j(G^{(j-1)};B_j)$, and record a basis of the restrictions to $\g_{j-1}$
of all $(j,B_j)$-admissible forms, chosen among these forms. There are at
most $\dim\g_{j-1}\le CL^{\alpha(k-j+1)}$ of them, and by (iii) their common zero
set in $\g_{j-1}$, which is $E_j$, is the common zero set in $\g_2$ of all forms
recorded so far.

By Proposition~\ref{S:prop:face} with $n=k+1$, translation by $e^F$ with
$e\in\exp E_j$ and $\codim F=j$ changes cube integrals of $1$-bounded
functions by at most $2\eps_0^{2^{j-k-1}}$. Let $\h_\bullet$ be the filtration of
Lemma~\ref{S:lem:enlarge} for $E=E_j$, and $M_j=\exp\h_{k+1}\subseteq\exp E_j$. By
Proposition~\ref{S:prop:enlarge}, $g'=P_{M_j}g_{j-1}$ on $G'=G^{(j-1)}/M_j$, with
the image of $\h_\bullet$, has $\norm{g'}_{U^{k+1}}^{2^{k+1}}\ge\eta_{j-1}^{2^{k+1}}/2$.
Apply Lemma~\ref{S:lem:top} to the top group of this filtration and
Proposition~\ref{S:prop:operator} to the resulting component of $g'$. This gives
$N_j$, $K_j$ and a function $g_j$ of popular norm. Let $N'_j$ be the
intersection of $N_j$ with the image of $\exp E_j$ in $G'$, which is connected,
rational and normal, and let
$G^{(j)}=G'/N'_j$ with the image of $\h_\bullet$; $g_j$ lives on it because it
is $N_j$-invariant.

We check (i)--(iii) for $G^{(j)}$. Every level $i\ge j$ of $\h_\bullet$ lies in
$\h_j=E_j$, so $\h_i\cap\Lie N'_j=\h_i\cap\Lie N_j$, and the new count of
Proposition~\ref{S:prop:operator}(1) at stage $j$ gives $\dim\le CL^{\alpha(k-i)}$
for all $i\ge j$ at once. For $2\le i<j$ the level $\h_i=\g_i$ only loses
dimensions. This proves (i), and in particular the new level $j$ has
dimension at most $CL^{\alpha(k-j)}$. The kernels $M_j$ and $N'_j$ lie in $\exp
E_j\subseteq G^{(j-1)}_2$, which gives (ii). They also lie in the common zero set of
all recorded forms, so the forms descend to $G^{(j)}$ with
$\sum_{r\ge2}\rk_\Q(b\circ D_r)$ not increased, by Lemma~\ref{S:lem:tensor}(3). The
common zero set of the descended forms is the image of $E_j=\h_j$, which is the
new level $j$. This is (iii) for $j+1$.

\emph{The top.} Let $G^*=G^{(k)}$ and $\phi=g_k$, or $G^*=G^{(2)}$ and $\phi=g_2$ if
$k=2$, with filtration $\g^*_\bullet$. By Proposition~\ref{S:prop:operator}(2),
$\phi$ has a central character $\chi^*$ on $G^*_k$. If $\chi^*$ is trivial,
$\phi$ is $G^*_k$-invariant and we pass to $G^*/G^*_k$. Otherwise we pass to the
quotient by the connected kernel $\exp(\ker\chi^*)$, viewing $\chi^*$ as a linear
form on $\g^*_k$. In both cases the kernel lies in the top level, hence in the
common zero set of all recorded forms, and we keep the notation $G^*$,
$\g^*_\bullet$, $\phi$ for the quotient. Now $\dim\g^*_k\le1$, $\chi^*$ is
injective on $\g^*_k$, the recorded forms descend as before, and their common
zero set in $\g^*_2$ is $\g^*_k$. When $k=2$ there are no forms and $\g^*_2=\g^*_k$.

\emph{Central directions.} Choose a rational subspace $\ttt$ of the Lie
algebra of the image of $\bar K$ with $\ttt\cap\g^*_2=0$ and $\ttt+\g^*_2$
equal to the sum of that Lie algebra and $\g^*_2$; by (ii) it centralizes
$\g^*_2$, and $\ttt+\g^*_2$ has codimension at most $CL^{\alpha(k-2)}$ in $\g^*$. Let
\[
 T=\{Y\in\ttt:\ b([Y,X])=0\text{ for all }X\in\g^*\text{ and all recorded }b\}.
\]
Each form $(x,y)\mapsto b([x,y])$ has rank at most $\rk_\Q(b\circ D_2)$, so the
codimension of $T$ in $\ttt$ is at most
\[
 \sum_b\rk_\Q(b\circ D_2)\le\sum_{j=3}^kCL^{\alpha(k-j+1)}\cdot B_j\le CL^{\alpha(k-1)} .
\]
For $Y\in T$ the vectors $[Y,X]$ lie in $\g^*_2$ and are killed by all recorded
forms, so $[T,\g^*]\subseteq\g^*_k$. Hence $\Pi=\exp(T+\g^*_k)$ is a rational
normal subgroup with $\Pi\cap G^*_i=G^*_k$ for $2\le i\le k$; it is two-step,
with $[\Pi,\Pi]\subseteq G^*_k$ central. Since $\Pi$ is normal,
$\HK^{k+1}(\Pi_\bullet)$, for $\Pi_i=\Pi\cap G^*_i$, is a rational normal subgroup of
$\HK^{k+1}(G^*_\bullet)$ by Lemma~\ref{S:lem:hk}(5), so by Lemma~\ref{S:lem:fibration}
the cube integral of
$\phi$ is an average of integrals over $\Pi$-cubes, one of which has modulus at
least $\norm\phi_{U^{k+1}}^{2^{k+1}}$, and by the Gowers--Cauchy--Schwarz
inequality a function $p\mapsto\phi(cp\Gamma^*)$ on $\Pi/(\Pi\cap\Gamma^*)$ has
$U^{k+1}$ norm at least $\norm\phi_{U^{k+1}}^{2^{k+1}}$. It is a pure mode with
frequency $\chi^*$, so by the pure-mode bound with exponent $\alpha$, the form
$\chi^*([\cdot,\cdot])$ on $T$ has rank at most $CL^{\alpha(k-1)}$. Let $T_1$ be its
radical, let $\mathfrak c$ be a rational complement of $T+\g^*_2$ in $\g^*$, of
dimension at most $CL^{\alpha(k-1)}$, and let $\mathfrak u=\{Y\in T_1:\chi^*([Y,X])=0
\text{ for all }X\in\mathfrak c\}$. Then $\codim_T\mathfrak u\le CL^{\alpha(k-1)}$. For
$Y\in\mathfrak u$ we have $[Y,\g^*]\subseteq\g^*_k$, and $\chi^*$ kills $[Y,T]$, $[Y,\mathfrak
c]$ and $[Y,\g^*_2]=0$, so $[Y,\g^*]=0$ because $\chi^*$ is injective on
$\g^*_k$, or $\g^*_k=0$. So $\mathfrak u$ is a rational central subalgebra with
$\mathfrak u\cap\g^*_2=0$, and $\mathfrak u+\g^*_2$ has codimension at most
$CL^{\alpha(k-1)}$ in $\g^*$.

\emph{The flat factor.} Choose a rational complement $\mathfrak b$ of $\mathfrak u$
containing $\g^*_2$. It contains $[\g^*,\g^*]$, so it is an ideal, and
$\g^*=\mathfrak b\oplus\mathfrak u$ as Lie algebras. Hence $G^*=B\times U$ with
$B=\exp\mathfrak b$ and $U=\exp\mathfrak u$ rational, the filtration is the product of
the induced filtration on $B$ and the degree-one filtration on $U$, and
$\Gamma'=(\Gamma^*\cap B)\times(\Gamma^*\cap U)$ has finite index in $\Gamma^*$. By
Lemma~\ref{S:lem:cube-facts}(5), $\phi$ has the same norm on the cover
$B/\Gamma_B\times U/\Gamma_U$. Proposition~\ref{S:prop:product}, with the torus bound
with exponent $\alpha$, gives a subtorus of $U/\Gamma_U$ of codimension at most
$CL^{\alpha(k-1)}$ onto which $\phi$ has popular projection. Let $\mathfrak u'\subseteq\mathfrak
u$ be its Lie algebra and $U'=\exp\mathfrak u'$, a connected central rational
subgroup meeting $G^*_2$ trivially. Since $\Gamma^*$ and $\Gamma'$ meet $U$ in the
same group, averaging over the orbits of $U'$ commutes with the covering map,
so $\norm{P_{U'}\phi}_2^2$ is popular. The final live group $G^{**}=G^*/U'$
has levels $G^{**}_i=G^*_i$ for $i\ge2$, because $U'$ is horizontal, and
\[
 \dim G^{**}\le\dim\g^*_2+\codim_{\g^*}(\mathfrak u+\g^*_2)+\codim_{\mathfrak u}\mathfrak u'\le
 CL^{\alpha(k-1)} .
\]

\emph{Tensor cost of the final live algebra.} Let $\g^{**}=\Lie G^{**}$. The
quotient by $\mathfrak u'$ is injective on $\g^*_2$, so the recorded forms descend
to $\g^{**}_2\cong\g^*_2$ with no increase in cost, and they span the annihilator
of $\g^{**}_k$. Choose among them a basis $(b)$ of that annihilator and, if
$\g^{**}_k\ne0$, add one form $\beta$ with $\beta(\g^{**}_k)\ne0$. For $r\ge2$ the map
$D_r$ takes values in $\g^{**}_2$, so $\rk_\Q D_r\le\sum_b\rk_\Q(b\circ
D_r)+\rk_\Q(\beta\circ D_r)$. Here $\rk_\Q(\beta\circ D_2)\le\dim\g^{**}$. For $r\ge3$
the bilinear map $(x,w)\mapsto\beta([x,w])$ on $\g^{**}\times\g^{**}_2$ vanishes for
$w\in\g^{**}_k$, which is central, so $\beta([x,w])=\sum_bm_b(x)\,b(w)$ with
rational linear $m_b$, and
\[
 \beta\bigl(D_r(x_1,\ldots,x_r)\bigr)=\sum_bm_b(x_1)\,b\bigl(D_{r-1}(x_2,\ldots,x_r)\bigr)
\]
has rank at most $\sum_b\rk_\Q(b\circ D_{r-1})$. Summing over $r$, and adding the
identity cost $\dim\g^{**}$, both evaluated after the flat projection,
\[
 \mathsf C(\g^{**})\le2\dim\g^{**}+2\sum_b\sum_{r\ge2}\rk_\Q(b\circ D_r)
 \le CL^{\alpha(k-1)}+2\sum_{j=3}^kCL^{\alpha(k-j+1)}B_j\le CL^{\alpha(k-1)} .
\]

\emph{Transfer back.} We now pull the subgroup $U'\le G^*$ back to $G$,
running through the construction in reverse. At a quotient map
$\psi:G_{\mathrm{prev}}\to G_{\mathrm{next}}$ with kernel $M$, where the function on
$G_{\mathrm{next}}$ is the descent of $P_M$ of the function on $G_{\mathrm{prev}}$,
replace $J$ by $\psi^{-1}(J)$; then $\norm{P_{\psi^{-1}J}u}_2=\norm{P_J(P_Mu)}_2$
because $\psi^{-1}J\supseteq M$. This covers the quotients by $N_2$, $M_j$, $N'_j$ and
the top kernel; for $N_2$ and $N'_j$ the function is already invariant. At an
operator, Proposition~\ref{S:prop:operator}(3) and Lemma~\ref{S:lem:top}(2) give
$\norm{P_{J\cap K_j}u}_2\ge\norm{P_{J\cap K_j}u_\chi}_2\ge\norm{P_Jg_j}_2$, where $u$
is the function to which the top projection and the operator were applied.
Doing this $k-1$ times yields a connected rational normal $N\le G$ with
$\norm{\E(f\mid G/N\Gamma)}_2^2\ge(\delta/2)^C$.

For the dimensions, let $F^{\mathrm{prev}}_\bullet$ and $F^{\mathrm{next}}_\bullet$ be the
filtrations at a step. At a quotient map $\psi(F^{\mathrm{prev}}_i)\subseteq
F^{\mathrm{next}}_i$, because each new filtration contains the image of the old
one levelwise, so $\dim F^{\mathrm{prev}}_i/(F^{\mathrm{prev}}_i\cap\psi^{-1}J)\le
\dim F^{\mathrm{next}}_i/(F^{\mathrm{next}}_i\cap J)$. At an operator,
$\dim F_i/(F_i\cap J\cap K_j)\le\dim F_i/(F_i\cap J)+CL^{\alpha(k-1-i)}$ for $i\le k-1$ by
Proposition~\ref{S:prop:operator}(1), with no cost at $i=k$. The levels of
$G^{**}$ are at most $CL^{\alpha(k-i)}$ for $i\ge2$, by (i) and since $\dim\g^*_k\le1$,
and $\dim G^{**}\le CL^{\alpha(k-1)}$. Adding at most $k-1$ operator costs gives
$\dim G_i/(G_i\cap N)\le CL^{\alpha(k-i)}$ for every $i$, which is (1). For (2),
quotient maps do not change the abstract Lie algebra of the final quotient,
and at an operator $\g/(\Lie J\cap\Lie K_j)$ embeds as a rational subalgebra of
$(\g/\Lie J)\times(\g/\Lie K_j)$; by Lemma~\ref{S:lem:tensor} and
Proposition~\ref{S:prop:operator}(1) each operator adds at most
$CL^{\alpha(k-2)}$ to the cost of $\g^{**}$. This completes the induction. \qed

\subsection{Exact exponents}\label{S:subsec:low-order}
The loss $\eps$ in the exponents enters only through the projection steps of
Proposition~\ref{S:prop:step}, that is, through Theorem~\ref{S:thm:rank}. It
disappears whenever these steps hold with the exact exponent $J$: for $J=1$
unconditionally, by the weak polynomial Freiman--Ruzsa theorem over $\Z$; for
$J=2$ under the following input from the earlier manuscript
\cite{PrivU4}; and for all $J$ under Input~\ref{S:inp:sharp-rank}. The
conclusion of Input~\ref{S:inp:rank3} has a separate Lean proof in the companion
project as \texttt{Cyclic.theorem\_8\_4} at initial box rank zero. It also follows from Theorem~\ref{R:thm:main} with $k=3$ and $E=0$.

\begin{assumption}\label{S:inp:rank3}
\cite[Theorem 8.4]{PrivU4}, for exact cubes. There is an absolute constant
$C_*$ with the following property. Let $H$ be a finite abelian group,
$A\subseteq H$, $q:A\to V$ a map into a vector space over $\Q$, and $K\ge2$. If
at least $\abs H^4/K$ tuples $(x,h_1,h_2,h_3)\in H^4$ have all eight points
$x+\omega\cdot h$ in $A$ and
$\sum_{\omega\in\{0,1\}^3}(-1)^{\abs\omega}q(x+\omega\cdot h)=0$, then there is
$A'\subseteq A$ with $\abs{A'}\ge K^{-C_*}\abs H$ such that $q(A')$ spans a
subspace of $V$ of dimension at most $C_*\log_2(2K)^2$.
\end{assumption}

The cited theorem allows the alternating sums to lie in an integral box of
rank $d$ and gives values in an integral box of rank at most
$d+C\log^2(2K)$ on a subset of size at least $\abs H/K^C$. An integral box of
rank $d'$ is the image of $[-B,B]^{d'}\cap\Z^{d'}$ under a list of $d'$
vectors, so it lies in a subspace of dimension at most $d'$. Input~\ref{S:inp:rank3}
is the case $d=0$, in which the box is $\{0\}$; the bound on the side of the
box and the hypothesis that $q$ takes finitely many values, which holds since
$A$ is finite, play no role in the rank bound.

\begin{corollary}\label{S:cor:low-order}
The bounds with exponent $1$ hold up to degree $2$. Under
Input~\ref{S:inp:rank3} they hold up to degree $3$, and under
Input~\ref{S:inp:sharp-rank} up to every degree. In these cases
Theorem~\ref{S:thm:profile} holds with $\alpha=1$; in particular
Theorem~\ref{S:thm:haar} holds with $\dim(G/N)\le C_kL^{k-1}$.
\end{corollary}

\begin{lemma}\label{S:lem:low-step}
Proposition~\ref{S:prop:step} holds with the same lower bound and with the
following codimension bounds, where $C$ depends only on $J$:
\begin{enumerate}
\item if $J=1$, $\codim_KK'\le C\log_2(2/\eta)$;
\item if $J=2$ and Input~\ref{S:inp:rank3} holds, $\codim_KK'\le
C\log_2(2/\eta)^2$;
\item for every $J\ge1$, if Input~\ref{S:inp:sharp-rank} holds,
$\codim_KK'\le C\log_2(2/\eta)^J$.
\end{enumerate}
\end{lemma}

\begin{proof}
We keep Steps 1--3 and 5 of the proof of Proposition~\ref{S:prop:step} and
replace Step 4. It suffices to find $S'\subseteq S_J$ of density at least
$(\eta/2)^{C}$, an explicit bound depending only on $\eta$ so that $\kappa_0$
can still be fixed in advance, on which $\lambda$ takes values in an affine
subspace of dimension at most $C\log_2(2/\eta)$ in case (1), and in a linear
subspace of dimension at most $C\log_2(2/\eta)^J$ in cases (2) and (3). In case
(3) this is Step 4 with Input~\ref{S:inp:sharp-rank} in place of
Theorem~\ref{S:thm:rank}. The saturation
$W$ of the rational span of $\lambda(S')$ then has rank at most one more, and
Step 5 applies verbatim with $\codim_KK'=\rank W$.

(1) For $J=1$ the set $S_1\subseteq Y_P$ has density $\sigma_1\ge(\eta/2)^C$, and
$\lambda$ is Freiman on $S_1$, since $S_1$ is its own fibre in the only
coordinate. Let $\Gamma'=\{(z,\lambda(z)):z\in S_1\}\subseteq Y_P\times\dual K$ and
$\Lambda'=\lambda(S_1)$. If $z_1-z_2=z_3-z_4$ with $z_i\in S_1$, then
$z_1+z_4=z_3+z_2$, so $\lambda(z_1)-\lambda(z_2)=\lambda(z_3)-\lambda(z_4)$.
Hence projection to the first coordinate is a bijection from $\Gamma'-\Gamma'$
onto $S_1-S_1$, and $\abs{\Gamma'-\Gamma'}=\abs{S_1-S_1}\le\abs{Y_P}=
\sigma_1^{-1}\abs{\Gamma'}$. By the Pl\"unnecke--Ruzsa inequality,
$\abs{3\Gamma'}\le\sigma_1^{-3}\abs{\Gamma'}$. Let $\mu_*$ be a most popular value
of $\lambda$ on $S_1$ and $F_*=\{z\in S_1:\lambda(z)=\mu_*\}$, so that
$\abs{\Gamma'}\le\abs{F_*}\abs{\Lambda'}$. For each $\nu\in2\Lambda'$ choose one
element $(x_\nu,\nu)$ of $2\Gamma'$ with second coordinate $\nu$, one
representative for each distinct projected sum. The sets
$(x_\nu,\nu)+F_*\times\{\mu_*\}$ lie in $3\Gamma'$, have $\abs{F_*}$ elements, and
are pairwise disjoint because their second coordinates $\nu+\mu_*$ differ.
Hence
\[
 \abs{2\Lambda'}\,\abs{F_*}\le\abs{3\Gamma'}\le\sigma_1^{-3}\abs{F_*}\abs{\Lambda'},
 \qquad\text{so}\qquad\abs{\Lambda'+\Lambda'}\le\sigma_1^{-3}\abs{\Lambda'} .
\]
Since $\dual K\cong\Z^{\dim K}$, the weak polynomial Freiman--Ruzsa theorem
\cite[Theorem 1.3]{GGMT} gives $A_1\subseteq\Lambda'$ with $\abs{A_1}\ge
\sigma_1^{3C_1/2}\abs{\Lambda'}$ whose affine span has dimension at most
$3C_2\log(1/\sigma_1)$, where $C_1,C_2$ are the absolute constants there. Let
$W_1$ be the linear subspace parallel to that affine span, so that
$A_1-A_1\subseteq W_1$. Next we use Ruzsa's covering argument: let $T\subseteq
\Lambda'$ be maximal such that the translates $t+A_1$, $t\in T$, are pairwise
disjoint. They lie in $\Lambda'+A_1\subseteq2\Lambda'$, so
$\abs T\le\abs{2\Lambda'}/\abs{A_1}\le\sigma_1^{-3-3C_1/2}$, and by
maximality every $\mu\in\Lambda'$ has $(\mu+A_1)\cap(t+A_1)\ne\emptyset$ for some
$t\in T$, that is, $\mu\in t+A_1-A_1\subseteq t+W_1$. Choose $t\in T$ for which
$S'=\{z\in S_1:\lambda(z)\in t+W_1\}$ is largest. Then $\abs{S'}\ge\abs{S_1}/\abs
T\ge\sigma_1^{4+3C_1/2}\abs{Y_P}$, and $\lambda(S')$ lies in the affine subspace
$t+W_1$, of dimension at most $3C_2\log(1/\sigma_1)\le C\log_2(2/\eta)$.

(2) For $J=2$, Lemma~\ref{S:lem:exact} applied to $S_2\subseteq Y_P^2$ gives at
least $\sigma_2^{64}\abs{Y_P^2}^4$ tuples $(x,h_1,h_2,h_3)$ of the finite group
$H=Y_P^2$ with all vertices in $S_2$ and vanishing alternating sum of
$\lambda$. Input~\ref{S:inp:rank3}, with $A=S_2$, $q=\lambda$ and
$K=\max(2,\sigma_2^{-64})$, gives $S'\subseteq S_2$ with $\abs{S'}\ge
K^{-C_*}\abs H$ on which $\lambda$ takes values in a subspace of dimension at
most $C_*\log_2(2K)^2\le C\log_2(2/\eta)^2$, since $\sigma_2\ge(\eta/2)^C$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{S:cor:low-order}]
All thresholds below are at least $(\delta/2)^C$, so their logarithms are
$O(L)$. By Lemma~\ref{S:lem:low-step}, in each of the three cases every
projection step with $1\le J\le k-1$ that occurs costs codimension at most
$CL^J$, and the step with $J=0$ costs at most one.

\emph{Tori.} The proof of Theorem~\ref{S:thm:torus} at order $s=m+1$ uses the
projection steps with $J=m-1,\ldots,0$, so the codimension is at most
$C\sum_{J<m}L^J\le CL^{m-1}$. For instance at $s=3$, $(\mathrm I_2)$ holds with
$K_2=\T^d$ and $\eta_2=\delta^8$, the step to $(\mathrm I_1)$ costs at most
$C\log_2(2/\delta^8)\le CL$, and the step to $(\mathrm I_0)$ costs at most one.

\emph{Pure modes.} For $m=2$ the proof of Lemma~\ref{S:lem:pure-proj} performs no
projection: $(\mathrm I'_2)$ holds with $K_2=A$ and $\eta_2=\delta^8$, and
Lemma~\ref{S:lem:square} gives the conclusion with $K=A$. The Brunn--Minkowski
step of Section~\ref{S:sec:pure} gives $2^r\le(2/\eta)^{O(1)}$, so $\rank B=r\le
CL$. For $m\ge3$ the projections are steps with $J=m-1,\ldots,2$, so
$\codim\kk\le CL^{m-1}$, and $\rank B\le r+2\codim\kk\le CL^{m-1}$.

These are the bounds with exponent $1$ up to the stated degrees, and
Theorem~\ref{S:thm:profile} applies with $\alpha=1$.
\end{proof}

\section{Cyclic groups}\label{S:sec:cyclic}

We deduce Theorem~\ref{S:thm:main} from Theorem~\ref{S:thm:profile}. Throughout
$s\ge3$ is fixed, $k=s-1$ and $q=2^s$; the case $s=2$ is treated by characters
at the start of Section~\ref{S:subsec:main-proof}. We also fix $\alpha\ge1$ such that
the bounds with exponent $\alpha$ hold up to degree $k$ (Section~\ref{S:sec:haar}):
any $\alpha>1$, or $\alpha=1$ under Input~\ref{S:inp:sharp-rank}. Constants depend on $s$
and $\alpha$. The argument has three parts: large primes, where a regularity
theorem produces a connected nilmanifold to which Theorem~\ref{S:thm:profile}
applies; general $N$, through a long prime and a suspension; and unit
structure constants, through a realization by unitriangular blocks of
bounded size.

\subsection{The regularity input}
We use the nilspace framework of Candela and Szegedy \cite{CS} only through
the statements below, and refer there for the definitions of compact
finite-rank (cfr) nilspaces, their morphisms and cube measures, of a
complexity notion (an enumeration of the isomorphism classes of cfr
nilspaces), and of the Riemannian metric fixed on each cfr nilspace. A
continuous morphism $\phi:X\to Y$ is \emph{$b$-balanced} if for every $n\le1/b$
the image under $\phi$ of the Haar measure on the cube set $C^n(X)$ is within
distance $b$ of the Haar measure on $C^n(Y)$, for fixed metrics $d_n$ on the
spaces of probability measures \cite[Definition 5.1]{CS}. We fix a
\emph{factor-consistent} choice of these metrics in the sense of \cite[\S6]{CS}.

\begin{theorem}[Regularity, weakened form]\label{S:thm:regularity}
Let $D:\R_{>0}\times\N\to\R_{>0}$ be arbitrary. For every $\eps>0$ there is
$N_{\mathrm{reg}}(\eps,D)$ such that for every finite abelian group $X$ and
every $f:X\to\C$ with $\abs f\le1$ there are $m\le N_{\mathrm{reg}}$ and a
decomposition $f=F\circ\phi+f_e+f_r$ with the following properties.
$\phi:X\to Y$ is a $D(\eps,m)$-balanced morphism into a $k$-step cfr nilspace
of complexity at most $m$, $F$ is continuous with Lipschitz constant at most
$m$ and $\abs{F\circ\phi}\le1$; $\norm{f_e}_1\le\eps$; and
$\norm{f_r}_{U^{k+1}}\le D(\eps,m)$ with $\abs{f_r}\le2$.
\end{theorem}

\begin{proof}
This is \cite[Theorem 1.5]{CS} with the bound $\abs{f_r}\le1$ replaced by
$\abs{f_r}\le2$, and the proof is the one given in \cite[\S5]{CS}, with one
modification. In that proof, after the Loeb space has been identified with a
cubic coupling, the residual is defined as $f-\E(f\mid\mathcal F_k)$, where
$\mathcal F_k$ is the $k$-th Fourier $\sigma$-algebra, so it has modulus at most
two. In the last paragraph of the proof it is represented as an ultralimit of
Borel functions $f_{r,i}$ on the finite groups. We replace each $f_{r,i}$ by its
radial projection onto the closed disc of radius two. Since the projection
is continuous and fixes the values of the residual, the ultralimit is
unchanged, and the family becomes uniformly bounded, as the concluding
limits of that paragraph require.

For the separable factor in this argument one needs only an identification
of measure algebras. Map the underlying space to $\{0,1\}^{\mathbb N}$ by the
indicators of a countable generating family modulo null sets, and push forward
the law and each cube law. The pullback identifies the factor measure algebras
on every finite array of coordinates, since each marginal has the original
law. Hence the cubic coupling identities pass to this standard probability
space. The function factors through the map almost everywhere and the
subsequent functions pull back. This avoids a pointwise inverse of the map.
We do not use the bound $\abs{f_r}\le1$ asserted in the printed statement of
\cite[Theorem 1.5]{CS}, and below we use only $\norm{f_r}_1\le2+\eps$.
\end{proof}

\begin{theorem}[{\cite[Theorem 6.1]{CS}}]\label{S:thm:toral}
For every $M$ there are $b(M)>0$ and $p_0(M)$ such that if $Y$ is a $k$-step
cfr nilspace of complexity at most $M$ and $\phi:\Z/p\Z\to Y$ is a
$b(M)$-balanced morphism with $p>p_0(M)$ prime, then $Y$ is toral.
\end{theorem}

A toral nilspace is isomorphic, as a compact nilspace with its cube sets
and cube measures, to a filtered nilmanifold $G/\Gamma$ with Host--Kra cubes,
where $G$ and all $G_i$ are connected and simply connected and $\Gamma\cap G_i$ is
cocompact in $G_i$ \cite[Remark 2.10 and Definition 2.8]{JTk}. An
isomorphism of compact nilspaces carries the Haar measures of cube sets to
each other, and on a filtered nilmanifold the Haar measure of the cube set
$C^n$ is the invariant probability of $\HK^n(G_\bullet)/\HK^n(\Gamma_\bullet)$,
since $\HK^n(G_\bullet)$ acts transitively on $C^n$ by cube-preserving
translations. So the Gowers norms of \cite[Definition 1.4]{CS} are those of
Section~\ref{S:sec:prelim}. Morphisms from $\Z/p\Z$ into $G/\Gamma$ lift to
polynomial maps $\Z\to G$ \cite[Proposition 6.3]{CS}.

\subsection{The corner lemma}

\begin{lemma}[Corners]\label{S:lem:corner}
Let $Y=G/\Gamma$ be a filtered nilmanifold of degree at most $k=s-1$, let
$\Psi$ be continuous on $Y$, and let $\eps>0$. There is $C_\Psi<\infty$ such
that for every finite abelian group $X$, every morphism $\phi:X\to Y$ and
every $v:X\to\C$,
\[
 \Bigl|\E_xv(x)\,\cj{\Psi(\phi(x))}\Bigr|\le\eps\norm v_1+C_\Psi\norm v_{U^s(X)} .
\]
\end{lemma}

\begin{proof}
In degree $s-1$ the base vertex of an $s$-cube is determined by the other
$2^s-1$ vertices: a filtered nilmanifold of degree $s-1$ is a compact
$(s-1)$-step nilspace \cite[\S2]{JTk}, which means that every corner of
dimension $s$ has a unique completion. The projection $\mathcal K$ of
$\HK^s(Y)$ to the vertices $\omega\ne0$ is compact, and the completion map
$\mathcal K\to Y$ has compact graph, so it is continuous. Thus
$\Psi(c(0))=\tilde\Psi((c(\omega))_{\omega\ne0})$ with $\tilde\Psi$ continuous
on $\mathcal K$. By the Stone--Weierstrass theorem there are continuous
$\psi_{t,\omega}$ on $Y$ with
$\bigl|\tilde\Psi-\sum_{t\le T}\prod_{\omega\ne0}\psi_{t,\omega}\bigr|\le\eps$ on
$\mathcal K$. Put $C_\Psi=\sum_t\prod_\omega\norm{\psi_{t,\omega}}_\infty$. For a
uniform affine $s$-cube $c$ of $X$, the base is uniform and $\phi\circ c$ is a
cube of $Y$, so
\[
 \E_xv(x)\cj{\Psi(\phi(x))}=\E_cv(c(0))\cj{\tilde\Psi((\phi(c(\omega)))_{\omega\ne0})}.
\]
Replacing $\tilde\Psi$ by the approximation costs at most $\eps\norm v_1$, and
each product term is bounded by $\norm v_{U^s}\prod_\omega\norm{\psi_{t,\omega}}
_\infty$ by \eqref{S:eq:gcs-abelian}.
\end{proof}

\subsection{Large primes}

\begin{proposition}\label{S:prop:prime}
For $0<\delta\le1$ there are $p_0(s,\delta)$, $\kappa=(\delta/8)^{C}$ and a
finite list $\mathcal L(s,\delta)$ of pairs $(\bar G/\bar\Gamma,\bar\Psi)$, with
$\bar G/\bar\Gamma$ a filtered nilmanifold of degree at most $k$ such that
$\dim\bar G\le CL^{\alpha(k-1)}$ and $\mathsf C(\Lie\bar G)\le CL^{\alpha(k-1)}$, and
$\bar\Psi$ a $1$-bounded Lipschitz function on it, such that the following
holds. For every prime $p\ge p_0$ and every
$1$-bounded $f$ on $\Z/p\Z$ with $\norm f_{U^s}\ge\delta$ there are a pair in
$\mathcal L(s,\delta)$ and a polynomial map $\bar g:\Z\to\bar G$ with
$\bar g(n+p)\bar\Gamma=\bar g(n)\bar\Gamma$ and
\[
          \Bigl|\E_{n\in\Z/p\Z}f(n)\,\cj{\bar\Psi(\bar g(n)\bar\Gamma)}\Bigr|\ge\kappa .
\]
\end{proposition}

\begin{proof}
Let $\eta_B=(\delta/8)^{C}$ be the lower bound of Theorem~\ref{S:thm:profile}(3) at
threshold $\delta/4$, and choose $\eps\le\min(\delta^q,\eta_B)/100$ and
$\eps'=\eps/2^{q+2}$. All choices below are made in this order.

\emph{Before regularity.} For each $m\in\N$ let $\mathcal Y_m$ be the finite
set of toral cfr nilspaces of complexity at most $m$, each presented as a
filtered nilmanifold as above. For $Y\in\mathcal Y_m$ the $1$-bounded
$m$-Lipschitz functions on $Y$ form a compact set in the supremum norm; fix a
finite $\eps'$-net $\mathcal N_{Y,m}$ of it. For each $F'\in\mathcal N_{Y,m}$ with
$\norm{F'}_{U^s(Y)}\ge\delta/4$, Theorem~\ref{S:thm:profile} gives a quotient
$\bar G/\bar\Gamma$ with $\dim\bar G\le CL^{\alpha(k-1)}$ and $\mathsf C(\Lie\bar
G)\le CL^{\alpha(k-1)}$ and $\norm{P_NF'}_2^2\ge\eta_B$. Approximate $P_NF'$ in $L^2$ by a Lipschitz
function on the quotient and project it radially to the unit disc; this
gives a $1$-bounded Lipschitz $\bar\Psi_{F'}$ with $\Psi_{F'}=\bar\Psi_{F'}\circ\pi$
satisfying $\abs{\langle F',\Psi_{F'}\rangle}\ge\frac34\eta_B$. Let
$C_{F'}$ be the constant of Lemma~\ref{S:lem:corner} for $\Psi_{F'}$ and $\eps$.
Now choose $D(\eps,m)>0$ so small that
\begin{enumerate}
\item $D(\eps,m)\le\min(\delta/8,1/s,b(m))$ with $b(m)$ from
Theorem~\ref{S:thm:toral};
\item $D(\eps,m)\,C_{F'}\le\eps$ for every chosen $F'$;
\item if $\phi:X\to Y\in\mathcal Y_m$ is $D(\eps,m)$-balanced, then for every
$F'\in\mathcal N_{Y,m}$ the cube integral of $F'$ over the image of the cube
measure of $C^s(X)$ is within $(\delta/2)^q-(\delta/4)^q$ of
$\norm{F'}_{U^s(Y)}^q$, and for every chosen $F'$, that is, every
$F'\in\mathcal N_{Y,m}$ with $\norm{F'}_{U^s(Y)}\ge\delta/4$, the integral of
$c\mapsto F'(c(0))\cj{\Psi_{F'}(c(0))}$ over the image of the cube measure of
$C^1(X)$ is within $\eps$ of $\langle F',\Psi_{F'}\rangle$.
\end{enumerate}
Condition (3) is possible because the metrics $d_n$ induce the weak
topology on compact spaces, and only finitely many continuous functions
are involved for each $m$.

\emph{After regularity.} In what follows let $N_{\mathrm{reg}}=N_{\mathrm{reg}}(\eps,D)$ be given
by Theorem~\ref{S:thm:regularity}, let $p_0=1+\max_{m\le N_{\mathrm{reg}}}p_0(m)$,
with $p_0(m)$ from Theorem~\ref{S:thm:toral}, so that every $p\ge p_0$ exceeds
each $p_0(m)$, and let
$\mathcal L(s,\delta)$ consist of all the pairs $(\bar G/\bar\Gamma,\bar\Psi_{F'})$
chosen for $m\le N_{\mathrm{reg}}$. This list is finite.

\emph{The argument.} Let $p\ge p_0$ and $f$ be given. Write
$f=F\circ\phi+f_e+f_r$ as in Theorem~\ref{S:thm:regularity}, and replace $F$ by its
radial projection onto the unit disc, which does not change $F\circ\phi$ or
increase the Lipschitz constant. By Theorem~\ref{S:thm:toral}, $Y$ is toral, so
$Y\in\mathcal Y_m$. Let $u=\norm f_{U^s}$. Opening only the base vertex of the
cube integral and using the Gowers--Cauchy--Schwarz inequality,
\[
 u^q\le\bigl(\norm{F\circ\phi}_{U^s}+\norm{f_r}_{U^s}\bigr)u^{q-1}+\norm{f_e}_1,
\]
since the other vertices carry the $1$-bounded $f$. Hence
$\norm{F\circ\phi}_{U^s}\ge\delta-D-\eps/\delta^{q-1}\ge\frac34\delta$. No bound on
$\sup\abs{f_r}$ is used. Choose $F'\in\mathcal N_{Y,m}$ with
$\norm{F-F'}_\infty\le\eps'$. Then $\norm{F'\circ\phi}_{U^s}\ge\delta/2$, and by
(3) $\norm{F'}_{U^s(Y)}\ge\delta/4$, so $\Psi=\Psi_{F'}$ was chosen. By (3) again,
$\abs{\E F\circ\phi\,\cj{\Psi\circ\phi}}\ge\frac34\eta_B-\eps-\eps'$. Finally,
\[
 \abs{\E f_e\,\cj{\Psi\circ\phi}}\le\eps,\qquad
 \abs{\E f_r\,\cj{\Psi\circ\phi}}\le\eps\norm{f_r}_1+C_{F'}\norm{f_r}_{U^s}
 \le\eps(2+\eps)+\eps,
\]
by Lemma~\ref{S:lem:corner} and (2), with $\norm{f_r}_1\le\norm f_1+\norm{F\circ
\phi}_1+\norm{f_e}_1\le2+\eps$. Therefore $\abs{\E f\cj{\Psi\circ\phi}}\ge\eta_B/2$.
The map $\pi\circ\phi$ is a morphism into $\bar G/\bar\Gamma$, and lifts to a
polynomial $\bar g$ with $\bar g(n)\bar\Gamma=\pi\phi(n\bmod p)$.
\end{proof}

The constant $\kappa$ and the bounds for $\bar G$ depend only on $s$, $\alpha$ and
$\delta$. The Lipschitz constants of the finitely many $\bar\Psi$ are finite but
not controlled: they depend on the regularity bound $N_{\mathrm{reg}}$, which is
given by a compactness argument. The later constructions multiply them by
factors that are finite for each of the finitely many models but are not
quantified either. Together these give the unquantified function $B$ of
Theorem~\ref{S:thm:main}.

\subsection{Suspension}
To pass from a polynomial orbit read through a cutoff to a periodic linear
orbit, we use the suspension of Manners \cite[Theorem 1.5]{Per} in the
quantitative form of \cite[Lemma 16.1]{PrivU4}, which we reprove here in
several variables. For Theorem~\ref{S:thm:main} only $a=1$ is used. Compare
also the semidirect product in the proof of \cite[Lemma 4.1.5]{M}, and the
group of quadratic polynomials with translations of Jamneshan and Tao
\cite[Definition 1.9]{JTor}, which is the scalar quadratic case of the
construction below; Remark~\ref{S:rem:jt-group} compares the filtrations and the
lattices.

Let $G/\Gamma$ be a filtered nilmanifold of degree at most $k$ with an adapted
Mal'cev basis $X_1,\ldots,X_d$, of Lie rationality $M$, where $X_i$ has weight
$w_i$ and the weights are nondecreasing. For $\alpha\in\N^a$ write
$\binom v\alpha=\prod_l\binom{v_l}{\alpha_l}$. Call a map $Q:\R^a\to G$ a
\emph{polynomial map of filtration degree} if its coordinate in $X_i$ is a
polynomial of total degree at most $w_i$.

\begin{lemma}[Suspension]\label{S:lem:suspension}
Let $Q:\R^a\to G$ be a polynomial map of filtration degree, $F$ a
$1$-bounded $B$-Lipschitz function on $G/\Gamma$, and $b_*$ a function on
$\R^a/\Z^a$ with values in $[0,1]$, Lipschitz constant $D$, vanishing whenever
some coordinate is $0$ modulo one. There are a filtered nilmanifold
$H/\Delta$ of degree at most $k$, depending only on $G$, its basis and $a$, a
continuous homomorphism $h:\R^a\to H$ with $h(\Z^a)\subseteq\Delta$, and a
continuous $1$-bounded $\tilde F$ on $H/\Delta$ such that
\[
 \tilde F(h(v)\Delta)=b_*(v)\,F\bigl(Q(\fr v)\Gamma\bigr)\qquad(v\in\R^a),
\]
where $\fr v\in[0,1)^a$ is the fractional part. Moreover
\[
 \dim H=a+\sum_{i=1}^d\binom{a+w_i-1}{w_i-1},
\]
$H/\Delta$ has an adapted Mal'cev basis of Lie rationality $O_k(M)$, and
$\Lip(\tilde F)\le(1+B)(1+D)(2+d+a+M)^{O_k(1)}$. These bounds do not depend on
the coefficients of $Q$.
\end{lemma}

\begin{proof}
\emph{Curve groups.} For $j\ge0$ let $\cP_j$ be the set of maps
$r:\R^a\to G$ whose coordinate in $X_i$ is a polynomial of total degree at
most $w_i-j$, a negative degree meaning the zero polynomial, with pointwise
multiplication. In second-kind coordinates the product is triangular: the
$i$-th coordinate of a product is the sum of the $i$-th coordinates plus a
polynomial in coordinates of lower weight, of total weight at most $w_i$, in
which every monomial has at least two factors. A monomial of weight at most
$w_i$ in coordinates of degrees at most $w_{i'}-j$ has degree at most $w_i-j$,
so $\cP_j$ is closed under products and, similarly, inverses. Its Lie algebra
is spanned by the maps $X_i\binom v\alpha$ with $\abs\alpha\le w_i-j$; we call
$w_i-\abs\alpha$ the shifted weight of this vector. The bracket of two such
vectors is a combination of vectors whose shifted weights are at least the
sum, because $[X_i,X_{i'}]$ lies in weights at least $w_i+w_{i'}$ and
$\binom v\alpha\binom v{\alpha'}$ is an integer combination of $\binom v\gamma$
with $\abs\gamma\le\abs\alpha+\abs{\alpha'}$. Write $\cP=\cP_0$ and let $\cP_\Gamma$ be
the set of $r\in\cP$ with $r(\Z^a)\subseteq\Gamma$, that is, with integer
binomial coefficients in every coordinate.

\emph{The suspended group.} Let $T_ur(x)=r(x+u)$ and give $\cP\rtimes\R^a$ the
law $(r,v)(r',u)=(r\,T_{-v}r',v+u)$. Let $H=H_0=H_1=\cP_1\rtimes\R^a$,
$H_j=\cP_j\times\{0\}$ for $j\ge2$, and $\Delta=H\cap(\cP_\Gamma\rtimes\Z^a)$. The
infinitesimal translation in direction $e_l$ acts on curves by
$-\partial_l$, which raises the shifted weight by at least one, and
$\partial_l\binom{v_l}{\alpha_l}=\sum_{j=1}^{\alpha_l}\frac{(-1)^{j-1}}j
\binom{v_l}{\alpha_l-j}$. With the translations given weight one, this makes
$H_\bullet$ a filtration of degree at most $k$. Order a basis by taking the $a$
translations first and then the vectors $X_i\binom v\alpha$,
$\abs\alpha\le w_i-1$, in nondecreasing shifted weight. Terminal segments are
ideals, and the structure constants are products of those of $G$ with integers
bounded in terms of $k$, or rationals with denominators at most $k$; so the
Lie rationality is $O_k(M)$. The dimension count is the number of $\alpha$ with
$\abs\alpha\le w_i-1$, plus $a$.

\emph{The lattice.} An element with ordered coordinates $(t,c)$ is
$(T_{-t}r,t)$, where $r$ is the ordered product
$\prod\exp(c_{i,\alpha}X_i\binom\cdot\alpha)$. We claim
$r\in\cP_\Gamma$ if and only if all $c_{i,\alpha}\in\Z$. Work modulo $G_{w+1}$ for
a weight $w$. Factors of weight $w$ are central there and contribute linearly
to the coordinates of weight $w$, and factors of larger weight vanish. If all
parameters of lower weight are integers, the product of the factors of lower
weight is $\Gamma$-valued at integer points, so it has integer coordinates there.
Hence at integer points the coordinate $i$ of weight $w$ is congruent to
$\sum_\alpha c_{i,\alpha}\binom v\alpha$ modulo one, and this is integer valued on
$\Z^a$ if and only if all $c_{i,\alpha}$ are integers. Induction on $w$ proves
the claim. Since integer translations preserve $\cP_\Gamma$, $\Delta$ consists
exactly of the elements with integral coordinates. The same triangular
argument gives global coordinates and cocompactness. So the basis is an
adapted Mal'cev basis.

\emph{Reduction and the orbit.} Write $Q=Q_0\gamma$ with $\gamma\in\cP_\Gamma$ and
all binomial coefficients of all coordinates of $Q_0$ in $[0,1)$. To do this,
right multiply by integer binomial curves along the basis directions of each
weight, in increasing order of weight; a correction of weight $w$ is central
modulo $G_{w+1}$ and does not disturb lower weights. No bound on $\gamma$ is
needed. Put
\[
 h(v)=(\gamma,0)(1,v)(\gamma,0)^{-1}=(\gamma\,T_{-v}\gamma^{-1},v).
\]
This is a homomorphism. It takes values in $H$ because $\Lie\cP_1$ is an ideal
of $\Lie\cP$ and translation induces the identity on $\cP/\cP_1$, as it fixes
binomial coefficients of top degree. For $m\in\Z^a$, $h(m)\in\Delta$.

\emph{The readout.} Define
\[
            \tilde F(r,v)=b_*(v)\,F\bigl(Q_0(\fr v)\,r(\fr v)\,\Gamma\bigr).
\]
Right multiplication by $(\delta,m)\in\Delta$ replaces $(r,v)$ by $(rT_{-v}\delta,
v+m)$, and $(T_{-v}\delta)(\fr v)=\delta(-\lfloor v\rfloor)\in\Gamma$, so $\tilde F$
descends to $H/\Delta$. It is continuous because $b_*$ vanishes where the
fractional part jumps. At $h(v)$ the curve is $\gamma\,T_{-v}\gamma^{-1}$, whose
value at $\fr v$ is $\gamma(\fr v)\gamma(-\lfloor v\rfloor)^{-1}$, and
$Q_0(\fr v)\gamma(\fr v)=Q(\fr v)$, which gives the identity.

\emph{The Lipschitz bound.} Let $(r',v')$ be a left step of ordered coordinate
size $\eta\le1/4$, and $w=\fr v$. If no coordinate of $v$ crosses an integer,
the point of $G$ changes by left multiplication by
\[
       m=Q_0(w+v')\,r'(w+v')\,Q_0(w)^{-1}.
\]
The coordinates of $Q_0$ and of their first derivatives on $[-2,2]^a$ are
bounded by $(2+a)^{O_k(1)}$, since the coefficients lie in $[0,1)$ and there
are at most $(1+a)^k$ monomials. Those of $r'(w+v')$ are at most
$(2+d+a+M)^{O_k(1)}\eta$: the factors of the ordered product defining $r'$
have coordinates at most $(2+a)^{O_k(1)}\eta$ at $w+v'$, and collecting them
into coordinates of the second kind of $G$ introduces the structure constants.
For instance, with weights $2,2,4$, $[X,Y]=MZ$ and ordered basis $X,Y,Z$, the
shifted ordering produces $\exp(\eta tY)\exp(\eta X)$, whose central
coordinate is $-M\eta^2t$, of size $M\eta^2/2$ at $t=1/2$. Products, inverses and conversion between coordinates of
the first and second kind are polynomials with $(2+d+M)^{O_k(1)}$ terms and
coefficients, as only brackets of length at most $k$ occur. Hence $m$ has
coordinates at most $(2+d+a+M)^{O_k(1)}\eta$, and the right-invariant chain
metric gives $d(mx\Gamma,x\Gamma)\le\abs{m}$. The cutoff changes by at most
$D\eta$. If a cut is crossed, both values of $b_*$ are at most $D\eta$. Large steps
cost at most two. Summing along chains gives the bound.
\end{proof}

\begin{remark}\label{S:rem:jt-group}
Take $G=\R$ with one basis vector of weight two, and $a=N$. Then $\cP$ is the
space $\mathrm{Poly}_{\le2}(\R^N\to\R)$ of real quadratic polynomials, and
$(r,v)\mapsto(v,T_vr)$ is an isomorphism of $\cP\rtimes\R^N$ onto the group
$H(\R^N)=\R^N\ltimes\mathrm{Poly}_{\le2}(\R^N\to\R)$ of Jamneshan and Tao
\cite[Definition 1.9]{JTor}, whose law is
$(x,\varphi)(y,\psi)=(x+y,T_y\varphi+\psi)$. It maps $\cP_\Gamma\rtimes\Z^N$
onto their lattice $H(\Z^N)=\Z^N\ltimes\mathrm{Poly}_{\le2}(\Z^N\to\Z)$ of
integer valued quadratic polynomials. The filtrations and the lattices
differ. Theirs is a prefiltration of degree two with
$H(\R^N)_0=H(\R^N)$, which contains the quadratic polynomials,
$H(\R^N)_1=\R^N\ltimes\mathrm{Poly}_{\le1}(\R^N\to\R)$ and
$H(\R^N)_2=0\ltimes\mathrm{Poly}_{\le0}(\R^N\to\R)$, so its groups of
levels $0$ and $1$ are different. Our $H$ is the image of $\cP_1\rtimes\R^N$,
which is their $H(\R^N)_1$, filtered by $H_0=H_1=H$ and $H_2$ the constants;
this is a filtration in the usual sense. Our lattice $\Delta$ is the
intersection of their lattice with $H$. The passage from $H(\R^N)$ to
$H(\R^N)_1$ corresponds to the reduction from prefiltered to filtered
nilmanifolds that Jamneshan and Tao describe just before
\cite[Definition 1.9]{JTor}; in the proof above it is effected by the
conjugation by $\gamma$, which uses that translations fix the binomial
coefficients of top degree. The lemma extends the construction from scalar
quadratic polynomials to curves of filtration degree with values in a
filtered nilpotent group, the degree of each coordinate being fixed by its
weight.
\end{remark}

A constant offset in the parameter costs only a conjugation. If
$h(v_0)=b_0\delta_0$ with $\delta_0\in\Delta$ and $b_0$ in the standard
unit box of ordered coordinates, then $h(v+v_0)\Delta=b_0\,(\delta_0h(v)\delta_0^{-1})\Delta$, and
$v\mapsto\delta_0h(v)\delta_0^{-1}$ is again a homomorphism taking $\Z^a$ into
$\Delta$. The readout $\tilde F\circ L_{b_0}$ is Lipschitz with a constant larger
by a factor $(2+\dim H+M)^{O_k(1)}$.

\subsection{Unit structure constants}
We use the right-translation representation of a nilpotent group on
polynomials in its Mal'cev coordinates; see Gul and Wei\ss\ \cite{GW} for its
history, going back to Jennings, and for the fact that without a bound on
the degree such representations can have exponential dimension. In fixed
degree the dimension is polynomial. For the main cyclic theorem we need
it only for the bounded-dimensional suspended blocks of Section~\ref{S:subsec:blocks}.

\begin{lemma}[Unitriangular embedding]\label{S:lem:unitri}
Let $G/\Gamma$ be a filtered nilmanifold of degree at most $k$ with an adapted
Mal'cev basis of dimension $d$ and weights $w_i$, and put $D=d+2$. There are
a connected and simply connected group $U$ of real unipotent upper triangular
matrices, with a proper filtration of degree at most $k$ and
$\dim U\le C_kD^k$, its subgroup $\Delta_U$ of integer matrices, and an
injective filtered homomorphism $\varrho:G\to U$, such that:
\begin{enumerate}
\item the elementary matrices form an adapted Mal'cev basis of $U/\Delta_U$
with all Lie structure constants and all coordinates of basic commutators in
$\{-1,0,1\}$;
\item $\varrho(\Gamma)\subseteq\Delta_U$ and $\varrho^{-1}(\Delta_U)=\Gamma$;
\item the induced map $\bar\varrho:G/\Gamma\to U/\Delta_U$ is an injective smooth
embedding, so its inverse is Lipschitz on the image for the chain metrics.
\end{enumerate}
\end{lemma}

\begin{proof}
Identify $h\in G$ with its coordinates $x\in\R^d$. Give a multi-index
$\alpha\in\N^d$ the weight $w(\alpha)=\sum_iw_i\alpha_i$, and let $\mathcal P$ be
the space of polynomials of weighted degree at most $k$, with basis
$b_\alpha(x)=\prod_i\binom{x_i}{\alpha_i}$, $w(\alpha)\le k$. Define
$\varrho(g)p(h)=p(hg)$, so that $\varrho(g)\varrho(g')=\varrho(gg')$. The
coordinates of $hg$ are $x_i+y_i+P_i(x,y)$, where $y$ are the coordinates of $g$
and every monomial of $P_i$ involves both $x$ and $y$ and has weight at most
$w_i$; so in $x$ it has weighted degree at most $w_i-1$, and at most $w_i-j$ if
$g\in G_j$. Hence $\varrho(g)$ preserves $\mathcal P$.

View $\alpha$ as a multiset of indices, with $\alpha_i$ slots of index $i$.
Expanding $\varrho(g)b_\alpha$ shows that its coefficient at $b_\beta$ can be
nonzero only if $\beta$ arises from $\alpha$ by keeping some slots and replacing
each other slot, of index $i$ say, by a multiset of total weight at most
$w_i-1$, possibly empty. We call the pairs $(\beta,\alpha)$ obtained
by at least one replacement admissible. Thus $\beta\ne\alpha$. The relation is transitive, since a replaced
multiset can only lose weight under a further replacement, and $w(\beta)<w(\alpha)$
for admissible pairs. The union of the supports of $\alpha$ and $\beta$ has at
most $k$ indices, since a slot of index $i$ contributes at most $w_i$ indices.
So there are $O_k(D^k)$ admissible pairs.

Let $U$ be the group of matrices $I+\sum u_pE_p$ over admissible positions
$p$, in a basis ordered by weight. Transitivity gives closure under products
and inverses. Give $E_{\beta\alpha}$ the gap $w(\alpha)-w(\beta)\ge1$; gaps add under
products, which defines a proper filtration of degree at most $k$, and
$\varrho(G_j)\subseteq U_j$ by the sharper degree bound. Ordered products of the
$I+t_pE_p$ in nondecreasing gap give global coordinates whose changes to the
matrix entries are triangular with integer polynomial coefficients. So
$\Delta_U$ is the set of points with integral coordinates. Brackets
$[E_{\beta\alpha},E_{\delta\gamma}]=\delta_{\alpha\delta}E_{\beta\gamma}-
\delta_{\gamma\beta}E_{\delta\alpha}$ have at most one nonzero term, and
$[I+E_p,I+E_q]$ equals $I\pm E_r$ or $I$, because two strictly upper
triangular matrix units have at most one nonzero product and all words of
length three in them vanish. This proves (1).

For $\gamma\in\Gamma$ the polynomial $x\mapsto b_\alpha(\text{coordinates of }h\gamma)$ is
integer valued on $\Z^d$, so its coefficients in the basis $b_\beta$ are
integers, and $\varrho(\gamma)\in\Delta_U$. The coefficient of $b_0=1$ in
$\varrho(g)b_{e_i}$ is the $i$-th coordinate of $g$, by evaluation at $h=1$. So if
$\varrho(g)\in\Delta_U$ then $g\in\Gamma$; in particular $\varrho$ is injective. This
proves (2), and shows that $\bar\varrho$ is injective. A homomorphism of Lie
groups with trivial kernel is an immersion, and an injective immersion of a
compact manifold is a smooth embedding, hence bi-Lipschitz onto its image for
Riemannian metrics. The chain metrics are comparable to Riemannian metrics on
compact nilmanifolds \cite[\S2 and Lemma A.4]{GT}.
\end{proof}

\begin{remark}\label{S:rem:unitri-quant}
The inverse in (3) has Lipschitz constant at most $(DM)^{O_k(1)}$ when the
original basis has Lie rationality $M$. Briefly: near the identity, the
chain distance in $U$ and the largest entry of $u-I$ agree up to factors
$D^{O_k(1)}$; two cosets at small distance differ by a unique small left
displacement, because a nontrivial conjugate of an integral unitriangular
matrix has a nonzero integer entry in its lowest gap; and if
$a\varrho(g)\Delta_U=\varrho(h)\Delta_U$ with $g,h$ in a bounded fundamental domain, the
integral matrix $u=\varrho(h)^{-1}a\varrho(g)$ and $\varrho(Au)$, where $A$ reads the
coordinates from the first row, differ by at most $(DM)^{O_k(1)}\abs a$, hence
coincide for small $\abs a$. Then $a=\varrho(h(Au)g^{-1})$, and reading
coordinates bounds the distance in $G/\Gamma$. 
\end{remark}

\subsection{Bounded blocks}\label{S:subsec:blocks}
Lemma~\ref{S:lem:unitri} costs a power of the dimension. To keep the
exponent of Theorem~\ref{S:thm:profile}, we apply it only to groups of bounded
dimension, after realizing the quotient as an image of a subgroup of a
product of small unitriangular groups. The number of factors is controlled
by the joint tensor cost of Section~\ref{S:sec:haar}. The construction rests on
the following classical identity of Dynkin, Specht and Wever.

\begin{lemma}[Dynkin--Specht--Wever]\label{S:lem:dsw}
Let $T$ be the free associative algebra over $\Q$ on a set of letters, and
$\mathcal F\subseteq T$ the Lie subalgebra generated by the letters. Let
$D$ be the linear map on the span of the nonempty monomials with
$D(y_1\cdots y_t)=[y_1,[y_2,\ldots,[y_{t-1},y_t]\ldots]]$ and $D(y)=y$. Then
$D(P)=tP$ for every $P\in\mathcal F$ homogeneous of degree $t$.
\end{lemma}

\begin{proof}
Let $\mathrm{ad}:T\to\mathrm{End}(\mathcal F)$ be the algebra homomorphism with
$\mathrm{ad}(y)=[y,\cdot]$ for letters $y$. For $P\in\mathcal F$ we have
$\mathrm{ad}(P)=[P,\cdot]$: this holds for letters, and if it holds for $P$
and $P'$, then $\mathrm{ad}([P,P'])=[\mathrm{ad}(P),\mathrm{ad}(P')]$ is
$[[P,P'],\cdot]$ by the Jacobi identity. By definition $D(uv)=\mathrm{ad}(u)D(v)$
for monomials $u$ and nonempty monomials $v$, hence by linearity $D(Pv)=
[P,D(v)]$ for $P\in\mathcal F$. Degree one is clear. For $t\ge2$, $\mathcal F_t$ is
spanned by brackets $[P,P']$ with $P\in\mathcal F_a$, $P'\in\mathcal F_b$,
$a,b\ge1$, $a+b=t$, and by induction
$D([P,P'])=D(PP')-D(P'P)=[P,D(P')]-[P',D(P)]=b[P,P']-a[P',P]=t[P,P']$.
\end{proof}

A \emph{block} of size $r+1$ is the group of real upper unitriangular
$(r+1)\times(r+1)$ matrices with positive integer weights $i_1,\ldots,i_r$ on
the consecutive edges $(l,l+1)$, of total at most $k$. The position $(l,l')$,
$l<l'$, has weight $i_l+\cdots+i_{l'-1}$. In a product $U$ of blocks, let
$U_i$ be the subgroup whose matrices vanish off the diagonal at all positions
of weight less than $i$. Weights add under products of elementary matrices,
so $(U_i)$ is a filtration of degree at most $k$, and the elementary matrices
ordered by nondecreasing weight form an adapted Mal'cev basis for the lattice
$\Delta$ of integer matrices, as in the proof of Lemma~\ref{S:lem:unitri}; all its
Lie structure constants and all coordinates of its basic commutators lie in
$\{-1,0,1\}$.

\begin{lemma}[Realization by blocks]\label{S:lem:blocks}
Let $\g$ be a nilpotent Lie algebra with a rational structure and a
filtration $\g=\g_1\supseteq\cdots\supseteq\g_{k+1}=0$ by rational ideals with
$[\g_i,\g_{i'}]\subseteq\g_{i+i'}$. There are a product $U$ of at most
$2^k\mathsf C(\g)+1$ blocks, a rational graded Lie subalgebra $\mathfrak s$ of
$\Lie U$, and a homomorphism of Lie algebras $q:\mathfrak s\to\g$, defined over
$\Q$, with $q(\mathfrak s\cap\Lie U_i)=\g_i$ for every $i\ge1$.
\end{lemma}

\begin{proof}
For a tuple $\mathbf i=(i_1,\ldots,i_r)$ of positive integers with $\sum
i_l\le k$, let $D_{\mathbf i}$ be the restriction of $D_r$ to
$\g_{i_1}\times\cdots\times\g_{i_r}$, and fix a rational decomposition
$D_{\mathbf i}(x_1,\ldots,x_r)=\sum_\tau v_\tau\,\mu_{\tau,1}(x_1)\cdots\mu_{\tau,r}(x_r)$
with at most $\rk_\Q D_r$ terms. Take one block $U_{\mathbf i,\tau}$ of size
$r+1$ with edge weights $\mathbf i$ for each term. There are fewer than $2^k$
tuples, so there are at most $2^k\mathsf C(\g)$ blocks; if there are none, take
one block of size two with weight one and set both $A$ and $q$ below to
zero. Let $W=\bigoplus_{i=1}^k\g_i$ be the
external direct sum, with the summand $\g_i$ in weight $i$, and let
$p:W\to\g$ add the components. Let $A:W\to\Lie U$ be the linear map whose
component in $U_{\mathbf i,\tau}$ is the matrix with $\mu_{\tau,l}(x_{i_l})$ at the
edge $(l,l+1)$ and zeros elsewhere, where $x_i$ is the component of $x$ in
$\g_i$. It preserves weights. Let $\mathfrak s$ be the Lie subalgebra generated
by $A(W)$; it is rational and graded by weight. Define the linear map
$q:\Lie U\to\g$ by summing, over all blocks of size $r+1$, the corner entry
at $(1,r+1)$ times $v_\tau/r$.

We claim that $q(P(A(x^{(1)}),\ldots,A(x^{(t)})))=P(p(x^{(1)}),\ldots,p(x^{(t)}))$ for
every Lie monomial $P$ of degree $t$ and all $x^{(l)}\in W$, each in one
summand $\g_{w_l}$. Expand $P$ as an associative polynomial
$\sum_\sigma c_\sigma y_{\sigma(1)}\cdots y_{\sigma(t)}$. In a block of size $r+1$ the
product $A(x^{(\sigma(1))})\cdots A(x^{(\sigma(t))})$ has zero corner unless $t=r$,
since each factor lives on the first superdiagonal, and for $t=r$ its corner
is $\prod_l\mu_{\tau,l}(x^{(\sigma(l))})$ if the edge weights are
$(w_{\sigma(1)},\ldots,w_{\sigma(t)})$ and zero otherwise. If $\sum w_l>k$ both
sides of the claim vanish. Otherwise summing over the terms gives
$q(A(x^{(\sigma(1))})\cdots A(x^{(\sigma(t))}))=t^{-1}D_t(p(x^{(\sigma(1))}),\ldots,
p(x^{(\sigma(t))}))$, so $q(P(A(x)))$ is $t^{-1}$ times the image of $D(P)$ under
the homomorphism sending $y_l$ to $p(x^{(l)})$. By Lemma~\ref{S:lem:dsw} this is
$P(p(x^{(1)}),\ldots,p(x^{(t)}))$.

The algebra $\mathfrak s$ is spanned by Lie monomials in homogeneous elements
$A(x)$, and the claim shows that $q$ maps the bracket of two such monomials
to the bracket of their images; so $q$ is a Lie homomorphism on $\mathfrak s$. A
monomial of total weight $w$ is mapped into $\g_w$, so
$q(\mathfrak s\cap\Lie U_i)\subseteq\g_i$; and $q(A(x))=x$ for $x\in\g_i$, from the
blocks of size two, with $A(x)\in\mathfrak s\cap\Lie U_i$.
\end{proof}

No freeness of $\mathfrak s$ is needed: the generators of $\mathfrak s$ may satisfy
fewer relations than their images in $\g$.

\begin{lemma}[Integral lift]\label{S:lem:lift}
Let $G/\Gamma$ be a filtered nilmanifold, and apply Lemma~\ref{S:lem:blocks} to
$\g=\Lie G$ with the rational structure of $\Gamma$ and $\g_i=\Lie G_i$. Let
$S=\exp\mathfrak s\le U$. Then $S\cap\Delta$ is a lattice in $S$, and there is an
integer $M\ge1$ such that, with $\delta_M$ the automorphism of $\Lie U$
multiplying entries of weight $w$ by $M^w$, the homomorphism $q\circ\delta_M$
integrates to a surjective homomorphism $\pi:S\to G$ with
$\pi(S\cap\Delta)\subseteq\Gamma$ and $d\pi(\mathfrak s\cap\Lie U_i)=\g_i$ for all $i$.
Moreover, for every polynomial map $Q:\R\to G$ of filtration degree, for an
adapted Mal'cev basis of $G/\Gamma$, there is a polynomial map $\tilde Q:\R\to S$
of filtration degree for $U$ with $\pi\circ\tilde Q=Q$.
\end{lemma}

\begin{proof}
The algebra $\mathfrak s$ is spanned by rational matrices, so $S$ is rational and
$S\cap\Delta$ is a lattice in $S$. The map $\delta_M$ is conjugation by a diagonal
matrix, it preserves the graded algebra $\mathfrak s$, and $q\circ\delta_M$ is a
rational Lie homomorphism onto $\g$ with the same filtered images. For
$\lambda\in S\cap\Delta$, $\log\lambda$ is a strictly upper triangular matrix whose
entries have denominators dividing $k!$, and $\delta_M$ multiplies every entry by
a positive power of $M$. The coordinates of $q(\delta_M\log\lambda)$ of the first
kind, in the adapted basis, are fixed rational combinations of these entries.
The coordinates of the second kind are polynomials without constant term and
with rational coefficients in those of the first kind \cite[Lemma A.2]{GT}.
Compose these maps first. Using the rational linear extension of $q$,
the ordered coordinates of $\exp q(\delta_T\log\lambda)$ are polynomials
in $T$ and the strictly upper triangular entries of $\lambda$, with rational
coefficients. Every monomial contains a positive power of $T$. Take $M$ a
multiple of the denominators of the coefficients of these \emph{composite}
polynomials. All the ordered coordinates are then integral, so
$\pi(\lambda)=\exp q(\delta_M\log\lambda)\in\Gamma$.

For the lift write $Q(t)=\prod_i\exp(Q_i(t)X_i)$ in the adapted basis, with
$X_i$ of weight $w_i$ and $\deg Q_i\le w_i$. Choose $\tilde X_i\in\mathfrak s\cap\Lie
U_{w_i}$ with $d\pi(\tilde X_i)=X_i$ and put $\tilde Q(t)=\prod_i\exp(Q_i(t)\tilde
X_i)$, so that $\pi\circ\tilde Q=Q$. Writing $Q_i(n)=\sum_{l\le w_i}c_l\binom nl$, the
sequence $n\mapsto\exp(Q_i(n)\tilde X_i)=\prod_l\exp(c_l\tilde X_i)^{\binom nl}$ is
polynomial for $U_\bullet$, because $\exp(c_l\tilde X_i)\in U_{w_i}\subseteq U_l$, and
so is the product. The coordinates of $\tilde Q(t)$ are polynomials in $t$, and
at integers they have degree at most the weights by \cite[Lemma 6.7]{GT}, as
in Section~\ref{S:sec:prelim}.
\end{proof}

\subsection{Proof of Theorem~\ref{S:thm:main}}\label{S:subsec:main-proof}
\emph{The case $s=2$.} By the elementary bound of Section~\ref{S:sec:prelim},
$\delta^4\le\norm f_{U^2}^4\le\max_\xi\abs{\dual f(\xi)}^2$, so some character has
$\abs{\dual f(\xi)}\ge\delta^2$. Take $G=\R$ and $\Gamma=\Z$ with the degree-one
filtration, $g=\xi/N$ and $F(x)=e(x)$; then $g^N\in\Gamma$ and
$\E f(n)\cj{F(g^n\Gamma)}=\dual f(\xi)$. From now on $s\ge3$. We take $\alpha=1$ in
part (1), and in part (2) when $s=3$; this is allowed by
Corollary~\ref{S:cor:low-order}. In part (2) for $s\ge4$ we take
$\alpha=1+\eps/(s-2)$. Then $\alpha(k-1)$ is $s-2$, respectively $s-2+\eps$. With
$\alpha=1$ and Input~\ref{S:inp:rank3} the same argument gives exponent $2$ for
$s=4$.

\emph{Small $N$.} If $N<128$, write $f=\sum_\xi\dual f(\xi)e(\xi\cdot/N)$. Since
$\norm{e(\xi\cdot/N)}_{U^s}=1$, the triangle inequality gives
$\max_\xi\abs{\dual f(\xi)}\ge\delta/N\ge\delta/128$. Take $G=\R$, $\Gamma=\Z$ with
the degree-one filtration, $g=\xi/N$, so that $g^N=\xi\in\Gamma$, and $F(x)=e(x)$.
Then $\E f(n)\cj{F(g^n\Gamma)}=\dual f(\xi)$.

\emph{Cutoff.} Let $N\ge128$ and $\rho(t)=(1-8\abs{t-1/4})_+$ on $[0,1)$, which is
supported in $(1/8,3/8)$, takes values in $[0,1]$, is $8$-Lipschitz and has
integral $1/8$. Its mean $m_\rho$ over the points $n/N$ is at least $1/16$. For
$a\in\Z/N\Z$ let $\rho_a(n)=\rho([n-a]_N/N)$, where $[\cdot]_N$ is the
representative in $\{0,\ldots,N-1\}$. Then $\E_a\rho_a\equiv m_\rho$, so
$f=m_\rho^{-1}\E_af\rho_a$ and the triangle inequality gives some $a$ with
$\norm{f\rho_a}_{U^s}\ge\delta/16$. Put $f_0(n)=f(n+a)$ and
$f_1(n)=\rho([n]_N/N)f_0(n)$. Then $\norm{f_1}_{U^s(\Z/N\Z)}\ge\delta/16$.

\emph{A long prime.} For a prime $p$ define $f_p$ on $\Z/p\Z$ by
$f_p(x)=f_1([x]_p\bmod N)$ if $[x]_p<p/4$ and $f_p(x)=0$ otherwise. A cube of
$\Z/p\Z$ contributes to $\norm{f_p}_{U^s}^q$ only if all representatives of its
vertices lie in $[0,p/4)$; as in the proof of Proposition~\ref{S:prop:product}
it then lifts uniquely to an integer cube $(X,Y)\in\Z^{s+1}$ with all vertices
in $[0,p/4)$, and conversely. Let $\mathcal D_s=\{(x,y)\in\R^{s+1}:0\le
x+\omega\cdot y<1/4\text{ for all }\omega\}$, a convex polytope of positive
volume. The summand depends only on $(X,Y)$ modulo $N$, and for each residue
vector the number of $(X,Y)\in p\mathcal D_s$ in that class is
$(p/N)^{s+1}\vol(\mathcal D_s)+O_s((1+p/N)^s)$, by counting the unit cells of
$N\Z^{s+1}$ that meet the boundary. Hence, for fixed $N$,
\[
   \norm{f_p}_{U^s(\Z/p\Z)}^q\longrightarrow\vol(\mathcal D_s)\,
   \norm{f_1}_{U^s(\Z/N\Z)}^q\qquad(p\to\infty).
\]
The rate depends on $N$, but we only need some large $p$. Fix
$\delta_1=(\vol(\mathcal D_s)/2)^{1/q}\delta/16$, which depends only on $s$ and
$\delta$. Take a prime $p\ge\max(p_0(s,\delta_1),4N/\kappa_1)$ with
$\norm{f_p}_{U^s}\ge\delta_1$, where $\kappa_1$ is the constant of
Proposition~\ref{S:prop:prime} at threshold $\delta_1$. The proposition gives a
pair $(\bar G/\bar\Gamma,\bar\Psi)\in\mathcal L(s,\delta_1)$ and a $p$-periodic
polynomial orbit $\bar g$ with $\abs{\E_xf_p(x)\cj{\bar\Psi(\bar g(x)\bar\Gamma)}}\ge
\kappa_1$.

\emph{One complete block.} The integers in $[0,p/4)$ consist of
$b\le p/(4N)+1$ complete blocks $I_j=\{jN,\ldots,jN+N-1\}$ and fewer than $N$
other points, whose contribution to the normalized correlation is at most
$N/p\le\kappa_1/4$. Averaging over the blocks, some $j_0$ has
\[
 \Bigl|\frac1N\sum_{n=0}^{N-1}f_1(n)\,\cj{\bar\Psi(\bar g(j_0N+n)\bar\Gamma)}\Bigr|
 \ge\frac{3\kappa_1}4\cdot\frac{p}{Nb}\ge\frac{\kappa_1}2,
\]
since $f_p(j_0N+n)=f_1(n)$ on the block.

\emph{Blocks and lift.} Apply Lemmas~\ref{S:lem:blocks} and~\ref{S:lem:lift} to
$\bar G/\bar\Gamma$. This gives a product $U$ of $\beta\le2^k\mathsf C(\Lie\bar G)+1$
blocks with its integer lattice $\Delta$, a rational subgroup $S\le U$ and a
surjective homomorphism $\pi:S\to\bar G$ with $\pi(S\cap\Delta)\subseteq\bar\Gamma$. The
compact manifold $S/(S\cap\Delta)$ is embedded in $U/\Delta$; let $F_U$ be a
$1$-bounded Lipschitz extension of $\bar\Psi\circ\bar\pi$ from it to $U/\Delta$,
obtained from McShane extensions of the real and imaginary parts and a
radial projection. Extend $\bar g$ to real arguments by real powers in its
Taylor expansion, as in Section~\ref{S:sec:prelim}; its $i$-th coordinate is then
a polynomial of degree at most the weight $w_i$, so $Q(v)=\bar g(j_0N+Nv)$ is a
polynomial map $\R\to\bar G$ of filtration degree with $Q(n/N)=\bar g(j_0N+n)$
for integers $n$. By Lemma~\ref{S:lem:lift} it has a lift $\tilde Q:\R\to S$ of
filtration degree for $U$, and $F_U(\tilde Q(v)\Delta)=\bar\Psi(Q(v)\bar\Gamma)$.

\emph{Suspension and translation.} Apply Lemma~\ref{S:lem:suspension} with $a=1$ to
$U/\Delta$ with its basis of elementary matrices, which has Lie rationality
one, to $\tilde Q$, $F=F_U$ and $b_*(v)=\rho(\fr v)$, which vanishes at the cut.
This gives $H/\Delta_H$, a homomorphism $h:\R\to H$ with $h(1)\in\Delta_H$, and
$\tilde F$ with $\tilde F(h(n/N)\Delta_H)=\rho([n]_N/N)\bar\Psi(\bar
g(j_0N+[n]_N)\bar\Gamma)$. Hence
\[
 \Bigl|\E_{n\in\Z/N\Z}f(n+a)\,\cj{\tilde F(h(1/N)^n\Delta_H)}\Bigr|\ge\frac{\kappa_1}2,
\]
and the orbit $n\mapsto h(1/N)^n\Delta_H$ is $N$-periodic. Undo the translation on
this common clock by writing $h(-a/N)=b_0\delta_0$ as after
Lemma~\ref{S:lem:suspension}: with $g_1=\delta_0h(1/N)\delta_0^{-1}$, which satisfies
$g_1^N\in\Delta_H$, and $F_1=\tilde F\circ L_{b_0}$, we get
$\abs{\E_nf(n)\cj{F_1(g_1^n\Delta_H)}}\ge\kappa_1/2$.

\emph{Separating the blocks.} Write $U=\prod_bU_b$, and let $H_b$ and $\Delta_b$ be
the group and the lattice of Lemma~\ref{S:lem:suspension} for $U_b$ with $a=1$. A
curve into $U$ is the tuple of its components $r_b$, of the same filtration
degrees, so $\iota(r,v)=((r_b,v))_b$ is an injective homomorphism of filtered
groups $H\to\prod_bH_b$, with closed image, the tuples with equal clocks.
Directly from the definition of the lattices, $\iota^{-1}(\prod_b\Delta_b)=\Delta_H$:
a curve takes integer points to $\Delta$ exactly when each component takes them
to the corresponding $\Delta_b$. So $\bar\iota:H/\Delta_H\to\prod_bH_b/\Delta_b$ is a
smooth embedding of compact manifolds. Let $F_2$ be a $1$-bounded Lipschitz
extension of $F_1\circ\bar\iota^{-1}$ from its image, and $g_2=\iota(g_1)$. Then
$g_2^N\in\prod_b\Delta_b$ and $F_2(g_2^n\textstyle\prod_b\Delta_b)=F_1(g_1^n\Delta_H)$.

\emph{Unit heights.} Each block has size at most $k+1$, so each $H_b$ has
dimension at most $C_k$ and, by Lemma~\ref{S:lem:suspension}, an adapted basis of
Lie rationality $O_k(1)$. Apply Lemma~\ref{S:lem:unitri} to each $H_b/\Delta_b$,
obtaining $\varrho_b:H_b\to U'_b$ with $\dim U'_b\le C_k$. Put $G=\prod_bU'_b$ with
the product filtration, $\Gamma=\prod_b\Delta_{U'_b}$, $\varrho=\prod_b\varrho_b$ and
$g=\varrho(g_2)$, so that $g^N=\varrho(g_2^N)\in\Gamma$, and let $F$ be a $1$-bounded
Lipschitz extension of $F_2\circ\bar\varrho^{-1}$ from the compact image. The
union of the bases of elementary matrices, ordered by weight, is an adapted
Mal'cev basis of $G/\Gamma$; its structure constants and the coordinates of its
basic commutators lie in $\{-1,0,1\}$ by Lemma~\ref{S:lem:unitri}(1), since
different factors commute. Then $\abs{\E_nf(n)\cj{F(g^n\Gamma)}}\ge\kappa_1/2$.

\emph{Bounds.} The correlation is at least $\kappa_1/2$, and
$\kappa_1/2\ge(\delta/2)^{C}$ after increasing $C$, since $\kappa_1$ is a power of
$\delta_1/8$ and $\delta_1$ is a constant multiple of $\delta$; in the case of small
$N$ the correlation is at least $\delta/128\ge(\delta/2)^7$, and for $s=2$ it is at
least $\delta^2$. The dimension is
\[
 \dim G\le C_k\beta\le C_k\bigl(2^k\mathsf C(\Lie\bar G)+1\bigr)\le CL^{\alpha(k-1)},
\]
by Proposition~\ref{S:prop:prime}, which is $CL^{s-2}$ when $\alpha=1$ and
$CL^{s-2+\eps}$ when $\alpha=1+\eps/(s-2)$. All groups and embeddings depend only on the pair in
$\mathcal L(s,\delta_1)$, and $b_0$ ranges over a fixed compact set. So for fixed $s$,
$\eps$ and $\delta$ only finitely many models occur, and the Lipschitz constant of
$F$ is bounded by a finite quantity $B(\delta)$, independent of $N$ and of $f$, by
Lemmas~\ref{S:lem:suspension} and~\ref{S:lem:unitri} and the compactness of the
embeddings.

To ensure least period, take the direct product with a weight-one
circle, use the extra increment $1/N$ and let the readout ignore that
coordinate. The projection has Lipschitz constant at most one since it
projects each step of a chain. The basis is the product basis sorted by
weight. Its mixed brackets and commutators vanish. The extra dimension
is absorbed since $L\ge1$, including for $s=2$. This also covers $N=1$.
\qed

\begin{remark}
The linear orbit starts at the identity coset. The constant offsets
in the construction have been absorbed into the readout.
\end{remark}

\addtocontents{toc}{\protect\newpage}
\papertitle{Sharp rank and bounded coefficients for sparse cubes}
\renewcommand{\cost}{\operatorname{cost}}
\section{Rank and height in finite abelian groups}\label{R:sec:intro}

\subsection{The question}\label{R:sec:question}
A polynomial of degree less than $k$ is killed by every $k$-fold difference.
This paper is about the converse question in a sparse and approximate
setting. A function is defined only on part of a finite abelian group, and
its $k$-fold differences are known to vanish only on a small but
non-negligible fraction of the $k$-dimensional cubes inside that part. How
much linear structure does such a function have, and how does the answer
depend on the fraction?

To fix notation, let $H$ be a finite abelian group. A \emph{$k$-cube} of $H$
is a tuple $(x;h)=(x;h_1,\ldots,h_k)\in H^{k+1}$. Its vertices are the
$2^k$ points
\[
            x+\omega\cdot h=x+\omega_1h_1+\cdots+\omega_kh_k,
            \qquad \omega\in\{0,1\}^k,
\]
listed with multiplicity. The cube is \emph{internal} to $A\subseteq H$ when
all its vertices lie in $A$. For a map $q:A\to V$ into an abelian group and an
internal cube we write
\begin{equation}\label{R:eq:alt}
     \partial q(x;h)=\sum_{\omega\in\{0,1\}^k}(-1)^{k-|\omega|}q(x+\omega\cdot h)
       =\Delta_{h_1}\cdots\Delta_{h_k}q(x),
\end{equation}
where $\Delta_tf(y)=f(y+t)-f(y)$ and $|\omega|=\omega_1+\cdots+\omega_k$.
The parameters of a uniformly random cube are independent and uniform on
$H$, so a family $\cC$ of cubes has density $|\cC|/|H|^{k+1}$.

For $k=1$ the question is trivial: if $q(x)=q(x+h)$ on a fraction $1/K$ of all
pairs, then one value of $q$ is taken on at least $|H|/K$ points. For $k=2$ it
is the problem of Freiman homomorphisms. The internal squares with
$\partial q=0$ are the additive quadruples preserved by $q$, and the
Balog--Szemer\'edi--Gowers and Freiman--Ruzsa theory, together with the weak
polynomial Freiman--Ruzsa theorem over the integers of Gowers, Green, Manners
and Tao \cite[Theorem 1.3]{GGMT}, show that $q$ has linear rank $O(\log K)$ on
a subset of density $K^{-O(1)}$. The case $k=3$, with the bound $O(\log^2K)$,
is a step in the cyclic $U^4$ inverse theorem of the companion paper
\cite{PrivU4}. Here we treat every fixed order $k$.

Throughout, $\log$ is to base two, $L=\log(2K)$ and $K\ge2$, so that
$L\ge2$. The \emph{linear rank} of a set of vectors is the dimension of its
linear span. Constants $C_k$ depend only on $k$.

\subsection{Main results}\label{R:sec:results}
\emph{In words.} A family of internal cubes of density $1/K$ singles out a set
of density $K^{-C_k}$ on which every labelling that is exact on the family has
rank $O_k(L^{k-1})$.

\begin{theorem}[Sharp rank]\label{R:thm:main}
For every integer $k\ge1$ there is a constant $C_k\ge1$ with the following
property. Let $H$ be a finite abelian group, $A\subseteq H$, $K\ge2$, and let
$\cC\subseteq H^{k+1}$ be a set of at least $|H|^{k+1}/K$ cubes internal to
$A$. There is a set $A'\subseteq A$ with $|A'|\ge K^{-C_k}|H|$ such that the
following holds for every rational vector space $V$, every subspace $E\le V$
of finite dimension and every map $q:A\to V$ with $\partial q(c)\in E$ for all
$c\in\cC$:
\begin{equation}\label{R:eq:mainbound}
          \dim\spn q(A')\le\dim E+C_k\log(2K)^{k-1}.
\end{equation}
\end{theorem}

The set $A'$ is chosen once for the family $\cC$, before $V$, $E$ and $q$.
This is obtained by passing through the \emph{formal labelling}, the map that
sends each point of $A$ to its own basis vector modulo the alternating sums
over $\cC$ (Section~\ref{R:sec:proofmain}). The bound does not depend on the
order or the exponent of $H$, on the dimension of $V$ or on the number of
values of $q$. By restriction of scalars it holds for vector spaces over any
field of characteristic zero.

\emph{In words.} If the labels take at most $M$ values and the alternating
sums lie in a prescribed integral progression, then on a dense set the labels
lie in one integral progression whose number of generators has the sharp order
and whose side has polynomially many bits.

\begin{theorem}[Sharp rank with bounded coefficients]\label{R:thm:height}
For every integer $k\ge1$ there is a constant $C_k\ge1$ with the following
property. Let $H$, $A$, $K$ and $\cC$ be as in Theorem~\ref{R:thm:main}, let $V$
be a rational vector space, let $M,B\ge1$ and $d\ge0$ be integers, and let
$p_1,\ldots,p_d\in V$. Put
\[
 P=\Big\{\sum_{i=1}^dn_ip_i:\ n_i\in\Z,\ |n_i|\le B\Big\},\qquad
 Q=2+d+\log(2BMK).
\]
Let $q:A\to V$ take at most $M$ values, with $\partial q(c)\in P$ for every
$c\in\cC$. Then there are a set $A'\subseteq A$ with $|A'|\ge K^{-C_k}|H|$,
points $x_1,\ldots,x_r\in A'$ and an integer $\Delta\ge1$ with
\[
 r\le d+C_k\log(2K)^{k-1},\qquad \log\Delta\le Q^{C_k},
\]
such that every $q(x)$, $x\in A'$, is a combination
$\sum_{j=1}^rn_j\,q(x_j)/\Delta$ with integers $|n_j|\le2^{Q^{C_k}}$.
\end{theorem}

The density exponent $C_k$ is independent of $M$, $d$ and $B$. Both the
number of generators and the logarithm of the side are controlled at once,
and the generators are actual values divided by one integer.

The third result is a metric version. Let $V$ be a rational vector space and
let $\cost:V\to[0,\infty]$ satisfy
\begin{equation}\label{R:eq:cost}
\begin{gathered}
 \cost(0)=0,\qquad \cost(-v)=\cost(v),\qquad
 \cost(u+v)\le\cost(u)+\cost(v),\\
 \cost(\lambda v)=\cost(v)\quad(\lambda\in\Q\setminus\{0\}).
\end{gathered}
\end{equation}
Write $\Ball_D=\{v:\cost(v)\le D\}$. Examples are the number of nonzero
coordinates of a vector, the rank of a matrix, and the cost that is $0$ on a
fixed subspace and $\infty$ elsewhere. The last example shows that the
infinite value is allowed.

\begin{theorem}[Metric version]\label{R:thm:metric}
For every integer $k\ge1$ there is a constant $C_k\ge1$ with the following
property. Let $H,A,K,\cC,V,M,B,d,p_1,\ldots,p_d,P$ and $Q$ be as in
Theorem~\ref{R:thm:height}, let $\cost$ satisfy \eqref{R:eq:cost} and let
$D\ge0$. Let $q:A\to V$ take at most $M$ values, with
$\partial q(c)\in P+\Ball_D$ for every $c\in\cC$. Then there are a set
$A'\subseteq A$ with $|A'|\ge K^{-C_k}|H|$ and vectors $u_1,\ldots,u_r\in V$
with $r\le Q^{C_k}$ such that for every $x\in A'$ there are integers
$|n_j|\le2^{Q^{C_k}}$ with
\[
          \cost\Big(q(x)-\sum_{j=1}^rn_ju_j\Big)\le Q^{C_k}D .
\]
Each $u_j$ is a rational combination of at most $Q^{C_k}$ elements of
$q(A)\cup\{p_1,\ldots,p_d\}$ whose coefficients have numerators and
denominators of absolute value at most $2^{Q^{C_k}}$.
\end{theorem}

No sharp rank is claimed in Theorem~\ref{R:thm:metric}. The losses in the
radius and in the provenance of the generators are polynomial in $Q$, and the
density exponent is again independent of $M$, $d$, $B$ and $D$. A version with
a rational rather than integral input box is Theorem~\ref{R:thm:rationalmetric}.

The exponent in Theorems~\ref{R:thm:main} and~\ref{R:thm:height} cannot be
lowered, even on groups of prime order and even for integer labels.

\begin{theorem}[Sharpness]\label{R:thm:sharp}
Let $k\ge2$ and put $c_k=(2^{k+3}k)^{1-k}$. For every $C\ge1$ there are
arbitrarily large values of $K$ with the following property, both in groups
$H=(\Z/b\Z)^m$ and in groups $H=\Z/p\Z$ of prime order. There are $A\subseteq
H$ and integer vector labels $q:A\to\Z^r$ such that at least $|H|^{k+1}/K$ cubes are internal to $A$,
$\partial q$ vanishes on every internal cube, and every $A'\subseteq A$ with
$|A'|\ge K^{-C}|H|$ satisfies $\dim\spn q(A')\ge c_k\log(2K)^{k-1}$. In the
prime order case there is also a scalar integer label $q_\Z:A\to\Z$ with
$\partial q_\Z=0$ on every internal cube such that every integral progression
containing $q_\Z(A')$ with side at most $2^{(\log(2MK))^C}$ has at least
$c_k\log(2K)^{k-1}$ generators, where $M=|q_\Z(A)|$.
\end{theorem}

A scalar label has linear rank at most one, so for $q_\Z$ the content of the last
statement is about the number of generators of an integral progression with a
short side. The polynomial dependence of the logarithm of the side on $\log M$
in Theorem~\ref{R:thm:height} cannot be removed either. Take $H=\Z/4N\Z$, $A=\{0,\ldots,N-1\}$ and $q$ the
identity on these integers. Every internal square has $\partial q=0$, because
a relation $a+b=c+d$ between elements of $A$ in $H$ holds in $\Z$, and at
least $|H|^3/256$ squares are internal by \eqref{R:eq:cubeineq} below. A
progression with $r$ generators and side $S$ has at most $(2S+1)^r$ elements,
so if it contains $q(A')$ with $|A'|\ge K^{-C}|H|$ then
$r\log(2S+1)\ge\log N-O(C)$, while $M=N$.

\subsection{Context}\label{R:sec:context}
Over a fixed prime field the analogous linear-algebraic problems appear in the
polynomial inverse theorems for Gowers norms. Green and Peluse
\cite[Proposition 3.1]{GP} prove the following covering statement. Let $r\ge1$,
let $V$ and $V'$ be independent random subspaces of $\mathbf F_p^n$, and let $\cE$ be
an event of probability $\eps>0$ on which $\dim V,\dim V'\le r$. Then there is a
deterministic subspace $W$ of dimension $O_p(r+\log(2/\eps))$ such that, with
probability at least $\eps^{O_p(1)}p^{-O_p(r)}$, the event $\cE$ holds and $V\cap
V'\subseteq W$. Their Lemma 3.3 covers a single random subspace by a deterministic
one in terms of the entropy of a uniform element, and their Lemmas 6.2, 7.1 and
7.2 compare representations of a matrix-valued defect and remove the dependence
on partner variables through such intersections. Arisan \cite[Lemma A.1]{Arisan}
approximates, in mean matrix rank, tables of matrices indexed by a finite
$\mathbf F_p$-space and multilinear in auxiliary blocks, with a constant depending
only on the number of blocks. The next lemma there, \cite[Lemma A.2]{Arisan}, concerns
independent random
subspaces $A,B$ of a finite-dimensional vector space with finitely supported laws:
with $R=\E\dim A+\E\dim B$ and $0<\lambda<1$, it gives a deterministic subspace $D$ of
dimension $O(R/\lambda)$ such that the images of $A$ and $B$ modulo $D$ have expected
intersection dimension $O(\lambda R)$. It is stated over a field containing
$\mathbf F_p$, the setting of that appendix, and its proof by sampling and
telescoping uses no property of the field. Schwarzmaier \cite[Proposition 6]{ZenSch}
treats three independent random subspaces $P,Q,R$ of an $\mathbf F_p$-vector space:
on an event where $P,Q\le R$ and $\dim P,\dim Q\le r$, a fixed subspace $H$ of
controlled dimension satisfies $P\cap Q\le H\le R$ on a large subevent, so $R$
supplies an upper constraint, and Corollary~3 of the same work \cite{ZenSch} shows that
a map on
a subset of density $\delta$ of a product $A\times B\times C$ of $\mathbf F_p$-vector
spaces, preserving all additive quadruples in every one-variable fibre, agrees
with a map affine in each variable at no fewer than $\delta^{C_p}|A||B||C|$ points
of its domain. In the results of Green--Peluse and of Schwarzmaier the constants
depend on $p$, and in all these results subspaces are measured by dimension.

In the present setting there is no field to measure dimension in the input
group, the outputs are rational vectors of unrestricted height, and the
group may have any order and torsion. The linear rank of the values replaces
dimension, and three inputs replace the finite-field structure. The first is
the weak polynomial Freiman--Ruzsa theorem over the integers
\cite[Theorem 1.3]{GGMT}, used for regular maps of one variable. The second
is an intersection theorem for linear observations of a set of small doubling,
proved in Section~\ref{R:sec:projection} by coupling random subgroups in the
presence of noise (Section~\ref{R:sec:noise}). The third is a radial position
estimate (Lemma~\ref{R:lem:radial}), which lowers the dimension of the relevant
spaces by a factor $L$ at a cost of $O(dL)$ per step. The variational entropy
method of Raghavan \cite[Definition 2.8 and Proposition 2.11]{Rag} is adapted
in Section~\ref{R:sec:metric}. These tools, and the case $k=3$ of
Theorems~\ref{R:thm:main} and~\ref{R:thm:height}, are developed in the companion
paper \cite{PrivU4}. Its Theorem~8.4 gives a bounded box. To use
actual values as generators, take a nonsingular minor on a basis of the
bounded integral coordinate vectors and clear that determinant, as in
Section~\ref{R:sec:proofheight}. We prove the statements needed here in full.
Theorem~\ref{R:thm:main} gives Input~\ref{S:inp:sharp-rank}.
Theorems~\ref{R:thm:height} and~\ref{R:thm:metric} supply
Inputs~\ref{N:inp:exact} and~\ref{N:inp:metricH}.
Section~\ref{scope} describes the formal statements.

\subsection{Three examples}\label{R:sec:examples}
\parhead{Polynomials on a box}
Let $b$ be a multiple of $4$, $H=(\Z/b\Z)^m$ and $A=\{0,\ldots,b/4-1\}^m$, with
$b$ large compared with $K^C$ for the exponent $C$ in question.
Reading coordinates as integers, the inclusion $A\to\Z^m$ preserves every
relation $a+a'=a''+a'''$ between points of $A$, because the coordinates of
both sides are below $b/2$. Every square face of an internal cube is such a
relation, so the integer vertices of an internal cube form a genuine cube in
$\Z^m$. Hence every polynomial of degree at most $k-1$ in the coordinates has
$\partial q=0$ on every internal $k$-cube. Taking for $q$ the vector of all
$\binom{m+k-2}{k-1}$ monomials of degree $k-1$ gives rank of order $m^{k-1}$
on every set of density at least $K^{-C}$, because a nonzero polynomial of degree
$k-1$ vanishes on at most a fraction $4(k-1)/b$ of $A$, while $\log K$ is of order
$m$ (Section~\ref{R:sec:sharp}). The size of $b$ matters: a single point has
density $b^{-m}$, which is at least $K^{-C}$ for the value $K=2^{(2m+1)2^k}$ used in
Section~\ref{R:sec:sharp} as soon as $b\le4^{C2^k}$, for instance for $b=4$; bounded
$b$ alone does not suffice for the lower bound.
This is the example behind Theorem~\ref{R:thm:sharp}, and it shows where the
exponent $k-1$ comes from: a $(k-1)$-fold difference is a multilinear form in
$k-1$ steps, and each step only carries $O(L)$ dimensions.

\parhead{The formal labelling}
Let $V_\cC$ be the quotient of the rational vector space with basis
$(e_a)_{a\in A}$ by the span of all alternating sums
$\sum_\omega(-1)^{k-|\omega|}e_{x+\omega\cdot h}$ over $(x;h)\in\cC$, and let
$q_\cC(a)$ be the class of $e_a$. Every map $q:A\to V$ with $\partial q=0$ on
$\cC$ factors as $q=\phi\circ q_\cC$ for the linear map $\phi$ sending
$q_\cC(a)$ to $q(a)$. A set on which $q_\cC$ has small rank therefore serves
all such $q$ at once. The same factorization modulo $E$ gives the error
space. This is why Theorem~\ref{R:thm:main} is stated for a family of cubes
rather than for one labelling.

\parhead{Tags}
Even for $k=2$, a regular map is only linear up to a function with few values.
If $u:(\Z/b\Z)^m\to\Z^m$ lifts each coordinate to $\{0,\ldots,b-1\}$, then
$u(x)+u(y)-u(x+y)$ takes only $2^m$ values, a vector of carries, yet $u$ takes
$b^m$ values. In two variables, the function
$(x,y)\mapsto u(x)\otimes u(y)$ has additive defects in $x$ that are one of
$2^m$ fixed functions of $y$, and the same in $y$. The defects are therefore
not errors of bounded rank but errors with few \emph{tags}. Our error classes
(Section~\ref{R:sec:calculus}) record a small tag for each variable, which may
depend on all earlier variables, and the main technical statements say that
every table that is regular in this ordered sense is a tag error modulo a fixed
subspace of dimension $O(L^s)$ for $s$ variables. For $u\otimes u$, with tag
bounds $J=2^m$ so that $L\asymp m$, the subspace must be all of $\Q^{m^2}$ once
$b>J^2$, and for the $s$-fold tensor power it must be all of $(\Q^m)^{\otimes s}$
once $b>J^{2^{s-1}}$ (Example~\ref{R:ex:tags}), so the exponent $s$ is again sharp; for
$b=2$ the first tag can record $x$ itself and no subspace is needed.

\subsection{How the proof works}\label{R:sec:ideas}
Let us describe the argument for Theorem~\ref{R:thm:main}. Fix a family of cubes
and a labelling $q$. Pairing two parallel faces of a cube shows that for many
step tuples $t=(h_1,\ldots,h_{k-1})$ the $(k-1)$-fold difference
$\partial q(x;t)$ takes one popular value $\eta(t)$ for many bases $x$. Fixing
all steps but one, $\eta$ is a popular increment of a lower difference, and
counting closed four-edge walks shows that every dense subset of every line
carries many exact additive quadruples of $\eta$. We call this the
\emph{hereditary line condition} (Definition~\ref{R:def:line}). If we could show
that $\eta$ has rank $O(L^{k-1})$ on a dense set of steps, the faces with
$\partial q=\eta$ would give the order-$(k-1)$ problem with an error space of
that dimension, and induction on $k$ would finish.

The heart of the paper is the following principle. Extend $\eta$, by
fixed-length graph arguments, to a total \emph{ordered regular table}: in each
variable, for each value of the earlier variables, the additive defect is one
of few functions of the later variables up to an ordered tag error
(Definition~\ref{R:def:classes}). The sharp return theorem
(Theorem~\ref{R:thm:return}) states that such a table in $s$ variables is an
ordered tag error modulo a fixed space of dimension $O(L^s)$. Tags are then
removed by evaluating $\eta$ at the corners of a combinatorial box whose
coordinate pairs share their tags, which expresses $\eta$ through labels on
lower-dimensional slices (Proposition~\ref{R:prop:corners}).

The return theorem is proved by induction on the total number of variables,
and for a fixed total by induction on the length of a \emph{prefix}. The
variables of a table are a prefix $p_1,\ldots,p_n$, one distinguished free
variable $x$ and a chain $z_1,\ldots,z_r$. The tags of the $z_i$ may not depend
on $x$; this independence of the two axes is what makes the induction run.
The step from prefix length $n$ to $n-1$ has five parts.
\begin{enumerate}
\item \emph{A common input.} Each slice in the first prefix variable has rank
$O(L^{s-1})$ modulo tags by the induction on the total. A radial position
argument (Lemmas~\ref{R:lem:radial} and~\ref{R:lem:drop}) makes the slices share
one input table $T$ after quotienting by $O(L^s)$ dimensions. Each round
divides the residual rank by $\Lambda=c_sL$ at cost $O(d\Lambda)$, and with $c_s$
large $s$ rounds reach rank zero even for small $L$.
\item \emph{Unary controls.} Three slices with a fixed total are compared
through a subspace maximizing intersections with independent images
(Lemma~\ref{R:lem:replicas}). This costs $O(L^s)$ and splits each comparison
into three pieces, each controlled by a cheap row space depending on one
label.
\item \emph{One projection on $x$.} Rectangles of triples express the change
of a piece through two row spaces with independent indices. The intersection
theorem (Theorem~\ref{R:thm:intersection}) captures their intersections in one
fixed cheap space on the small-doubling image of the input in $x$. Projecting
the $x$-input off this space kills every $x$-tag at once.
\item \emph{Transposition.} The first prefix variable $a$ now enters only
through an equation that is exact modulo chain errors whose tags do not depend
on $x$. Evaluated at a basis of the $x$-input, it can be extended in $a$, and
$a$ moves behind $x$ into the chain. The number of variables is unchanged but
the prefix is shorter.
\item \emph{Gluing and return.} Partial fits at different prefixes are glued
into one table by promoting tag errors through arbitrary linear maps
(Lemmas~\ref{R:lem:promotion} and~\ref{R:lem:glue}), the inner induction applies,
and one collision of the moved tag brings the conclusion back to the original
table.
\end{enumerate}
Every quotient in this scheme has dimension $O(L^s)$, and only a bounded
number of them is taken. No step pays for the number of distinct tables, the
size of $H$ or the size of the outputs.

The same scheme proves Theorems~\ref{R:thm:height} and~\ref{R:thm:metric} when
subspaces are replaced by rational boxes, with three changes. Inputs to
arbitrary linear maps are kept exact by a coordinate lift
(Lemma~\ref{R:lem:exactlift}); the common input comes from a rational network
lemma (Lemma~\ref{R:lem:network}); and comparisons at a fixed total use
independent anchors (Lemma~\ref{R:lem:anchors}). No linear system is ever
solved with the output vectors as unknowns, so their heights never enter. The
passage from rational to integral boxes uses a denominator estimate whose only
input is the pairwise independence of the base of a cube and any other vertex
(Lemma~\ref{R:lem:denominators}). For Theorem~\ref{R:thm:height} we do not combine
two independently obtained dense sets, which need not overlap. Instead,
vertices of low incidence are pruned before compression, the original cubes
based at the compressed set are reflected into cubes internal to it with errors
in $2^kP$, these coordinate relations are imposed in a formal quotient, and
Theorem~\ref{R:thm:main} is applied to the integral coordinates on that family of
cubes. A basis is then chosen among coordinate vectors with one fixed minor;
choosing it among output vectors could introduce uncontrolled heights.

\subsection{Organization}\label{R:sec:roadmap}
Figure~\ref{R:fig:roadmap} shows the logical structure.
Section~\ref{R:sec:tools} collects the counting tools and the graph extension
principle, and Sections~\ref{R:sec:noise}--\ref{R:sec:denominators} prove the
intersection theorem, metric compression, the network lemma and the
denominator lemma. Section~\ref{R:sec:calculus} sets up the ordered calculus
shared by all variants, and Section~\ref{R:sec:transfer} proves the transfer and
gluing lemmas. Section~\ref{R:sec:sharpreturn} proves the sharp return theorem,
and Section~\ref{R:sec:cubes} deduces Theorems~\ref{R:thm:main}
and~\ref{R:thm:sharp}. Section~\ref{R:sec:heightreturn} proves the return theorem
with bounded coefficients, and Section~\ref{R:sec:metriccubes} deduces
Theorems~\ref{R:thm:metric} and~\ref{R:thm:height}. Section~\ref{scope}
records the status of the work.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,
              inner sep=3pt,minimum height=7mm},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[box] (noise) at (0,0) {noise\\ \S\ref{R:sec:noise}};
\node[box] (tools) at (0,-1.8) {walks,\\ extension,\\ radial \S\ref{R:sec:tools}};
\node[box] (net) at (0,-3.6) {compression,\\ network\\ \S\S\ref{R:sec:metric}--\ref{R:sec:network}};
\node[box] (proj) at (3.0,0) {intersection\\ \S\ref{R:sec:projection}};
\node[box] (calc) at (3.0,-1.8) {ordered\\ calculus\\ \S\S\ref{R:sec:calculus}--\ref{R:sec:transfer}};
\node[box] (den) at (3.0,-3.6) {denominators\\ \S\ref{R:sec:denominators}};
\node[box] (rret) at (6.0,0) {sharp return\\ Thm \ref{R:thm:return}};
\node[box] (hret) at (6.0,-1.8) {height return\\ Thm \ref{R:thm:hreturn}};
\node[box] (rcube) at (9.0,0) {Thm \ref{R:thm:main}\\ \S\ref{R:sec:cubes}};
\node[box] (hcube) at (9.0,-1.8) {Thm \ref{R:thm:metric}\\ \S\ref{R:sec:metriccubes}};
\node[box] (fin) at (9.0,-3.6) {Thm \ref{R:thm:height}\\ \S\ref{R:sec:proofheight}};
\draw[arr] (noise)--(proj);
\draw[arr] (tools)--(calc);
\draw[arr] (proj)--(rret);
\draw[arr] (proj)--(hret);
\draw[arr] (calc)--(rret);
\draw[arr] (calc)--(hret);
\draw[arr] (net)--(hret);
\draw[arr] (rret)--(rcube);
\draw[arr] (hret)--(hcube);
\draw[arr] (den)--(hcube);
\draw[arr] (den)--(fin);
\draw[arr] (hcube)--(fin);
\draw[arr] (rcube.east)--++(0.6,0)|-(fin.east);
\end{tikzpicture}
\caption{Dependence between the parts of the paper: each arrow points to a part that uses its source. The lower bounds of Theorem~\ref{R:thm:sharp}, in Section~\ref{R:sec:sharp}, use only \eqref{R:eq:cubeineq} and Lemma~\ref{R:lem:sz}.}\label{R:fig:roadmap}
\end{figure}

\subsection{Conventions}\label{R:sec:conventions}
All groups are finite abelian unless stated otherwise. Probabilities and
densities refer to the uniform measure, and the density of a subset of a
product is relative to the full product. Logarithms are to base two, except
that $\ln$ is natural. For a finite set $S$ and a function $f$ we write $\E_{x\in
S}f(x)$ for the average. A \emph{$J$-valued} function takes at most $J$
values. Vector spaces are over $\Q$ unless stated otherwise. In
Sections~\ref{R:sec:sharpreturn} and~\ref{R:sec:cubes} they are over $\R$, which is
harmless because a set of rational vectors has the same rank over $\Q$ and
over $\R$; Sections~\ref{R:sec:calculus} and~\ref{R:sec:transfer} allow either field.

Quantitative statements in Sections~\ref{R:sec:calculus}--\ref{R:sec:metriccubes}
have the following form. Some structural integers (the number of variables, or
the order $k$) are fixed, and the hypotheses involve bounds of the form $K^c$ on
cardinalities and $K^{-c}$ on densities. Then the conclusions hold with $K^C$
and $K^{-C}$, where $C$ depends only on the structural integers and on $c$. We
call a quantity \emph{small} if it is at most $K^C$ and \emph{popular} if it is
at least $K^{-C}$ in this sense. When heights enter we put $Q=2+\log(2MK)$,
increased by $d+\log(2B)$ when an initial box is present, and call a quantity
\emph{short} if it is at most $Q^C$ and \emph{moderate} if it is at most
$2^{Q^C}$. Crucially, the exponents in \emph{small} and \emph{popular} never
depend on $Q$.

\section{Counting tools, graph extension and radial position}\label{R:sec:tools}

\emph{What this section proves.} Elementary counting lemmas, an extension
principle that turns many approximate additive quadruples of a partial map
into a total map with few defects, and three linear-algebra lemmas: a radial
position estimate, a dimension drop for dependent triples, and two ways of
comparing independent random linear maps. \emph{Why we need it.} These are the
only tools used in the ordered calculus besides the intersection theorem of
Section~\ref{R:sec:projection}. \emph{Status.} Everything here is proved in
full; the only results quoted are the Pl\"unnecke--Ruzsa inequality and, in
Section~\ref{R:sec:sharpreturn}, the weak polynomial Freiman--Ruzsa theorem.

\subsection{Counting}\label{R:sec:counting}
We use the following facts repeatedly, usually without comment.

\begin{lemma}[Pruning]\label{R:lem:prune}
Let $E\subseteq X\times Y$ with $|E|\ge\alpha|X||Y|$. The set $X_0$ of $x$ with
$|\{y:(x,y)\in E\}|\ge\alpha|Y|/2$ satisfies $|X_0|\ge\alpha|X|/2$ and
$|E\cap(X_0\times Y)|\ge\alpha|X||Y|/2$.
\end{lemma}

\begin{proof}
The pairs of $E$ outside $X_0\times Y$ number fewer than $|X|\alpha|Y|/2$, and
$|E\cap(X_0\times Y)|\le|X_0||Y|$.
\end{proof}

\begin{lemma}[Collisions, quadruples and rectangles]\label{R:lem:counts}
The following counts hold.
\begin{enumerate}
\item If $f$ is a $J$-valued function on a finite set $S$, then at least
$|S|^2/J$ ordered pairs $(s,s')\in S^2$ satisfy $f(s)=f(s')$.
\item If $S$ is a subset of a finite abelian group $X$ and $\lambda$ is a
$J$-valued function on $S^2$, then at least $|S|^4/(J|X|)$ quadruples
$(t,u,v,w)\in S^4$ satisfy $t+u=v+w$ and $\lambda(t,u)=\lambda(v,w)$.
\item If $E\subseteq X\times Y$, then the number of tuples $(x,x',y,y')$ with
$(x,y)$, $(x,y')$, $(x',y)$ and $(x',y')$ all in $E$ is at least
$|E|^4/(|X|^2|Y|^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Grouping $S$ into at most $J$ fibres $S_j$, the number of pairs is
$\sum_j|S_j|^2\ge(\sum_j|S_j|)^2/J$ by Cauchy--Schwarz. (2) Apply (1) to the
function $(t,u)\mapsto(t+u,\lambda(t,u))$ on $S^2$, which takes at most $J|X|$
values. (3) The number is $\sum_{y,y'}|E^y\cap E^{y'}|^2$, where $E^y$ is the
fibre over $y$. By Cauchy--Schwarz it is at least
$(\sum_{y,y'}|E^y\cap E^{y'}|)^2/|Y|^2=(\sum_x|E_x|^2)^2/|Y|^2$, and
$\sum_x|E_x|^2\ge|E|^2/|X|$.
\end{proof}

\begin{lemma}[Ruzsa covering]\label{R:lem:covering}
Let $X$ be a finite abelian group, $S\subseteq X$ with $|S|\ge\sigma|X|$, and
$t_0\in X$. There is $T\subseteq X$ with $t_0\in T$, $|T|\le1/\sigma$ and
$X=T+S-S$.
\end{lemma}

\begin{proof}
Choose a maximal set $T\ni t_0$ such that the translates $t+S$, $t\in T$, are
disjoint. Then $|T||S|\le|X|$. If $x\in X$, maximality gives $t\in T$ with
$(x+S)\cap(t+S)\ne\emptyset$, so $x\in t+S-S$.
\end{proof}

We quote the Pl\"unnecke--Ruzsa inequality in the form
\cite[Theorem 1.2]{Petridis}: if $A,B$ are finite subsets of an abelian group
and $|A+B|\le\alpha|A|$, then $|kB-lB|\le\alpha^{k+l}|A|$ whenever $k+l\ge2$.
With $A=\Gamma$ and $B=-\Gamma$ it gives
\begin{equation}\label{R:eq:plunnecke}
 |\Gamma-\Gamma|\le\alpha|\Gamma|\ \Longrightarrow\
 |k\Gamma-l\Gamma|\le\alpha^{k+l}|\Gamma|\qquad(k+l\ge2).
\end{equation}

Finally, if $A\subseteq H$ has density $\sigma$, then
\begin{equation}\label{R:eq:cubeineq}
 \PP_{(x;h)\in H^{k+1}}\big((x;h)\text{ is internal to }A\big)\ge\sigma^{2^k}.
\end{equation}
Indeed $(x;h_1,\ldots,h_k)$ is internal to $A$ exactly when
$(x;h_1,\ldots,h_{k-1})$ is internal to $A\cap(A-h_k)$, whose density has
mean $\sigma^2$ over $h_k$. Induction on $k$ and Jensen's inequality for
$t\mapsto t^{2^{k-1}}$ prove \eqref{R:eq:cubeineq}.

\subsection{Four-edge walks}\label{R:sec:fourwalk}
The next two lemmas compress a partial map with many approximate additive
quadruples. Let $X$ be a finite abelian group of order $N$ and let $\cW$ be an
abelian group with a translation-invariant pseudometric $\rho$ that may take
the value $+\infty$. Write $\norm v=\rho(v,0)$. A \emph{ball} of radius $u$ is
a set $\{v:\norm{v-w}\le u\}$; its centre is $w$.

The main example is a \emph{word metric}. If $\cD\subseteq\cW$ is symmetric
and contains $0$, write $j\cD$ for the set of sums of $j$ elements of $\cD$,
and put $\norm v=\min\{j:v\in j\cD\}$, or $+\infty$ if there is no such $j$.
A ball of radius $u$ is then a translate of $\lfloor u\rfloor\cD$.

\begin{lemma}[Four-edge walks]\label{R:lem:fourwalk}
Let $G\subseteq L\times R$ be a bipartite graph with $|L|=|R|=N$ and at least
$\beta N^2$ edges. There is a set $S\subseteq L$ with $|S|\ge\beta N/4$ such
that every ordered pair $(x,x')\in S^2$ is joined by at least
$2^{-14}\beta^5N^3$ walks $x,y,z,y',x'$ with $y,y'\in R$ and $z\in L$.
\end{lemma}

\begin{proof}
Call an ordered pair of left vertices bad if it has fewer than $\beta^2N/64$
common neighbours. Let $C$ be the set of left neighbours of a uniformly
random right vertex. Then $\E|C|^2\ge(\E|C|)^2\ge\beta^2N^2$, while a fixed bad
pair lies in $C$ with probability below $\beta^2/64$. Hence
$\E(|C|^2-32\cdot\#\{\text{bad pairs in }C\})\ge\beta^2N^2/2$, and we fix $C$
with $|C|^2\ge\beta^2N^2/2$ and at most $|C|^2/32$ bad ordered pairs in $C^2$.
Fewer than $|C|/8$ vertices of $C$ have more than $|C|/4$ bad partners in $C$.
Let $S$ be the remaining vertices of $C$, so $|S|\ge7|C|/8\ge\beta N/4$.
Badness is symmetric, so for $x,x'\in S$ at least $|C|/2$ vertices $z\in C$
make both $(x,z)$ and $(z,x')$ good, and each such $z$ lies on at least
$(\beta^2N/64)^2$ walks of the required kind. The number of walks is at least
$\frac{\beta N}{2\sqrt2}\cdot\frac{\beta^4N^2}{4096}\ge2^{-14}\beta^5N^3$.
\end{proof}

\begin{lemma}[Compression at bounded radius]\label{R:lem:compress}
Let $\Omega\subseteq X$ and $F:\Omega\to\cW$, $K\ge2$ and $r\ge0$. Suppose at
least $N^3/K$ quadruples $(x,y,x',y')\in\Omega^4$ satisfy $x-y=x'-y'$ and
$\norm{F(x)-F(y)-F(x')+F(y')}\le r$. There is $S\subseteq\Omega$ with
$|S|\ge N/(8K)$ such that, for every $h\in X$, the set
$\{F(x)-F(y):x,y\in S,\ x-y=h\}$ is covered by at most $2^{14}(2K)^9$ balls of
radius $16r$ whose centres belong to this set.
\end{lemma}

\begin{proof}
A \emph{match} of an ordered pair $(x,y)\in\Omega^2$ is a pair $(x',y')$ with
$x'-y'=x-y$ and $\norm{F(x)-F(y)-F(x')+F(y')}\le r$. Call $(x,y)$ an \emph{edge}
if it has at least $N/(2K)$ matches. Non-edges account for fewer than
$N^3/(2K)$ of the given quadruples, and every pair has at most $N$ matches, so
there are at least $N^2/(2K)$ edges. If $(x,y)$ is an edge so is $(y,x)$.

Fix $h\in X$. Take a maximal family of edges $(x,y)$ with $x-y=h$ whose values
$F(x)-F(y)$ are pairwise more than $2r$ apart. Their sets of matches are
disjoint, since a common match puts both values within $r$ of one vector, and
each has at least $N/(2K)$ elements among the $N$ pairs of difference $h$. So
the family has at most $2K$ members, and by maximality every edge value over
$h$ lies within $2r$ of one of them. Index these \emph{edge centres} by
$h$ and a number in $\{1,\ldots,2K\}$.

Apply Lemma~\ref{R:lem:fourwalk} to the bipartite graph on two copies of $X$
whose edges are the edges just defined, with $\beta=1/(2K)$. It gives
$S\subseteq\Omega$ with $|S|\ge N/(8K)$; the inclusion in $\Omega$ holds because
$S$ consists of vertices with an edge. A walk $x_0,y_1,x_1,y_2,x_2$ uses the
edges $(x_0,y_1),(x_1,y_1),(x_1,y_2),(x_2,y_2)$, and
\[
 F(x_0)-F(x_2)=(F(x_0)-F(y_1))-(F(x_1)-F(y_1))+(F(x_1)-F(y_2))-(F(x_2)-F(y_2)).
\]
Record the three differences $x_0-y_1$, $x_1-y_1$, $x_1-y_2$ and the indices of
the edge centres of the four brackets. Given $h=x_0-x_2$, the fourth
difference is determined, so there are at most $N^3(2K)^4$ records, and the
record determines the signed sum of the four centres, which lies within $8r$
of $F(x_0)-F(x_2)$. Given $x_0$ and $h$, the record determines the walk.

Now fix $h$ and take pairs $(x_0,x_2)\in S^2$ with $x_0-x_2=h$ whose vertical
differences $F(x_0)-F(x_2)$ are pairwise more than $16r$ apart. Two of them
cannot share a record, since both differences would lie within $8r$ of one
vector. Each pair has at least $2^{-14}(2K)^{-5}N^3$ walks with distinct records.
Hence there are at most $2^{14}(2K)^9$ such pairs, and a maximal family gives
the required cover.
\end{proof}

\subsection{Fixed-length sumsets}\label{R:sec:sumsets}
In the product $X\times\cW$ we use the extended pseudometric that is $\rho$ on
each fibre $\{x\}\times\cW$ and $+\infty$ between different fibres. A
\emph{graph} is a subset meeting each fibre at most once; the first
coordinate of a point is its \emph{horizontal} coordinate.

\begin{lemma}[Fixed-length sumsets]\label{R:lem:sumsets}
Let $Z\subseteq X\times\cW$ be a graph with $n\ge1$ points, and suppose the
differences $z-z'$, $z,z'\in Z$, are covered by at most $Jn$ balls of radius
$u$. There is $Y\subseteq Z$ with $|Y|\ge9n/10$ such that for every $h\in X$
the sums $y_1+y_2+y_3-y_4-y_5-y_6$ with $y_i\in Y$ and horizontal coordinate $h$
are covered by at most $3(100J^2)^8$ balls of radius $48u$ centred at such
sums.
\end{lemma}

\begin{proof}
Assign every ordered pair $(z,z')\in Z^2$ to one of the covering balls
containing $z-z'$; call the sets of pairs with a common ball \emph{cells}. A
cell is \emph{popular} if it has at least $n/(100J)$ pairs. Unpopular cells
contain fewer than $n^2/100$ pairs in total. Let $\cS$ be the set of all
$\pm(z-z')$ with $(z,z')$ in a popular cell. For every $s\in\cS$ at least
$n/(100J)$ ordered pairs $(a,b)\in Z^2$ satisfy $\norm{(a-b)-s}\le2u$; for
$-s$ use the reversed pairs.

\emph{Claim.} For every $k\ge1$, a set $\Sigma$ of sums of $k$ elements of $\cS$
whose members are pairwise more than $6ku$ apart has $|\Sigma|\le
n(100J^2)^k$. To see this, write each $\sigma\in\Sigma$ as $s_1+\cdots+s_k$
with $s_i\in\cS$, and consider tuples $((a_1,b_1),\ldots,(a_k,b_k))$ of pairs
in $Z^2$ with $\norm{(a_i-b_i)-s_i}\le2u$; there are at least
$(n/(100J))^k$ of them. Report the cells of the $k$ pairs $(a_i,b_{i+1})$,
with indices modulo $k$. Since $\sum_i(a_i-b_{i+1})=\sum_i(a_i-b_i)$, the
signed sum of the reported centres lies within $3ku$ of $\sigma$, so a report
determines $\sigma$. Given $\sigma$, its expression and the report, the tuple
is determined by the horizontal coordinate of $a_1$: this fixes $b_1$ through
$s_1$, then $a_k$ through the cell of $(a_k,b_1)$, then $b_k$ through $s_k$,
and so on, because points of a graph are determined by their horizontal
coordinates. Hence $|\Sigma|(n/(100J))^k\le n(Jn)^k$, which is the claim.

Let $Y$ consist of the points $z\in Z$ having at most $n/10$ partners $z'$
with $(z,z')$ in an unpopular cell. Then $|Y|\ge9n/10$, and for $y,y'\in Y$ there is
$z\in Z$ with $(y,z)$ and $(y',z)$ in popular cells, so $y-y'\in\cS+\cS$.
Consequently every sum $y_1+y_2+y_3-y_4-y_5-y_6$ lies in $6\cS$.

Fix $h$, $y_0\in Y$, and a maximal set $\Sigma_h$ of such sums over $h$ that are
pairwise more than $48u$ apart. The sums $\sigma+y-y_0$ with $\sigma\in
\Sigma_h$ and $y\in Y$ lie in $8\cS$ and are pairwise more than $48u$ apart:
different $y$ give different horizontal coordinates. The claim with $k=8$
gives $|\Sigma_h||Y|\le n(100J^2)^8$, so $|\Sigma_h|\le3(100J^2)^8$, and
maximality gives the cover.
\end{proof}

\subsection{The extension principle}\label{R:sec:extension}
\emph{In words.} If a partial map has many additive quadruples whose
alternating sums are errors, then on a dense part of its domain it agrees
exactly with a total map whose values are signed sums of three old values and
whose additive defects are one of few signed sums of seven old values, up to
a bounded sum of errors. The radius never grows with $K$.

\begin{lemma}[Extension principle]\label{R:lem:extension}
There is an absolute constant $C_0$ with the following property. Let $X$ be a
finite abelian group of order $N$, $\cW$ an abelian group, $\cD\subseteq\cW$
symmetric with $0\in\cD$, $\Omega\subseteq X$ and $F:\Omega\to\cW$. Suppose at
least $N^3/K$ quadruples $(t,u,v,w)\in\Omega^4$ satisfy $t+u=v+w$ and
$F(t)+F(u)-F(v)-F(w)\in\cD$. Then there are $\Omega'\subseteq\Omega$ with
$|\Omega'|\ge N/(9K)$, a point $t_0\in\Omega'$, a set $\cL\subseteq\cW$ with
$|\cL|\le(2K)^{C_0}$, and a map $F':X\to\cW$ such that:
\begin{enumerate}
\item $F'=F$ on $\Omega'$;
\item every value $F'(t)$ has the form $F(p)-F(p')+F(t_0)$ with
$p,p'\in\Omega'$;
\item every element of $\cL$ has the form
$F(t_0)+\sum_{i=1}^3(F(p_i)-F(p'_i))$ with $p_i,p'_i\in\Omega'$;
\item $F'(t)+F'(u)-F'(t+u)\in\cL+768\,\cD$ for all $t,u\in X$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the word metric of $\cD$. The quadruples $(x,y,x',y')=(t,v,w,u)$ satisfy
the hypothesis of Lemma~\ref{R:lem:compress} with $r=1$, so there is
$S\subseteq\Omega$ with $|S|\ge N/(8K)$ whose difference graph is covered,
over each horizontal difference, by $2^{14}(2K)^9$ balls of radius $16$. The
graph $Z=\{(x,F(x)):x\in S\}$ has $n=|S|$ points, and its differences are
covered by at most $N2^{14}(2K)^9\le Jn$ balls, $J=2^{17}K(2K)^9$. Let $Y$ be
given by Lemma~\ref{R:lem:sumsets} with $u=16$, and let $\Omega'$ be the
horizontal projection of $Y$, so $|\Omega'|\ge9n/10\ge N/(9K)$. Fix
$t_0\in\Omega'$ and apply Lemma~\ref{R:lem:covering} to $\Omega'$, obtaining
$T\ni t_0$ with $|T|<9K$ and $X=T+\Omega'-\Omega'$. For each $t\in X$ choose
$t=v+p-p'$ with $v\in T$ and $p,p'\in\Omega'$, taking $(v,p,p')=(t_0,t,t_0)$
when $t\in\Omega'$, and set $F'(t)=F(p)-F(p')+F(t_0)$. Then (1) and (2) hold.

For $t,u\in X$ with chosen triples $(v_i,p_i,p'_i)$, $i=1,2,3$, for $t$, $u$
and $t+u$,
\[
 F'(t)+F'(u)-F'(t+u)=F(t_0)+\big(F(p_1)+F(p_2)+F(p'_3)-F(p'_1)-F(p'_2)-F(p_3)\big).
\]
The bracket is the vertical part of a sum $y_1+y_2+y_3-y_4-y_5-y_6$ of points of
$Y$ whose horizontal coordinate is $v_3-v_1-v_2\in T-T-T$. For each of these at
most $(9K)^3$ horizontal values, Lemma~\ref{R:lem:sumsets} covers such sums by
at most $3(100J^2)^8$ balls of radius $48\cdot16=768$ centred at sums of this
kind. Let $\cL$ consist of $F(t_0)$ plus the vertical parts of all these
centres. This proves (3) and (4), and $|\cL|\le(9K)^33(100J^2)^8\le(2K)^{C_0}$.
\end{proof}

The next form is used whenever a map enters a three-term relation with
two auxiliary maps.

\begin{lemma}[Mixed extension]\label{R:lem:mixed}
Let $s\in X$ and let $F,G,J$ be partial maps into $\cW$. Suppose at least
$N^2/K$ pairs $(a,b)$ have $a,b,s-a-b$ in the respective domains and
$F(a)+G(b)+J(s-a-b)\in\cD$. Then the conclusion of
Lemma~\ref{R:lem:extension} holds for $F$, with $\Omega$ the set of first
coordinates of these pairs, $K$ replaced by $K^4$ and $\cD$ by $4\cD$.
\end{lemma}

\begin{proof}
Let $E'$ be the set of $(b,c)$ such that $(s-b-c,b)$ is one of the given
pairs. By Lemma~\ref{R:lem:counts}(3) there are at least $N^4/K^4$ tuples
$(b,b',c,c')$ with $(b,c),(b,c'),(b',c),(b',c')\in E'$. With $a_{bc}=s-b-c$,
we have $a_{bc}+a_{b'c'}=a_{bc'}+a_{b'c}$, and the alternating sum of the four
relations shows $F(a_{bc})+F(a_{b'c'})-F(a_{bc'})-F(a_{b'c})\in4\cD$, because
the terms in $G$ and $J$ cancel. Given the four values $a$ and $b$, the tuple
is determined, so these tuples give at least $N^3/K^4$ quadruples in $\Omega$.
\end{proof}

The following translation identity is used to pass from a dense set of good
arguments to all arguments.

\begin{lemma}[Translation]\label{R:lem:translation}
Let $F:X\to\cW$ satisfy $F(t)+F(u)-F(t+u)\in\cL+\cD$ for all $t,u\in X$, where
$|\cL|\le J$. Suppose $F(t)\in c+\cD$ for all $t$ in a set of density at least
$\sigma$. Then there is a list $\cL'$ with $|\cL'|\le J^2/\sigma$ such that
$F(t)\in\cL'+4\cD$ for every $t\in X$. The elements of $\cL'$ have the form
$F(v)-l+l'$ with $l,l'\in\cL$.
\end{lemma}

\begin{proof}
Let $S$ be the given set and $T$ as in Lemma~\ref{R:lem:covering}, so every $t$
is $v+p-p'$ with $v\in T$ and $p,p'\in S$. Writing
$\delta(a,b)=F(a)+F(b)-F(a+b)$, the relation $t+p'=v+p$ gives
\[
 F(t)=F(v)-\delta(v,p)+\delta(t,p')+F(p)-F(p'),
\]
and $F(p)-F(p')\in2\cD$ since $\cD$ is symmetric.
\end{proof}

\subsection{Radial position}\label{R:sec:radial}
This subsection works with real vector spaces with an inner product. Dvir and Hu
\cite[Theorem 1.4]{DH} show that if subspaces $V_1,\ldots,V_n$ span $\R^\ell$ and the
weight vector lies in the convex hull of the indicator vectors of their admissible
basis sets, then for every $\eps>0$ some invertible linear map moves them so that
the weighted sum of their orthogonal projections is within $\eps$ of the identity;
compare the geometric Brascamp--Lieb data of Chindris and Ismaeel
\cite[Definition 5 and Theorem 14]{CI}. We need only a one-sided bound under a
hypothesis on intersections, and include a direct proof. For a
subspace $W$ write $P_W$ for the orthogonal projection onto $W$, and
$\preceq$ for the order of symmetric matrices.

\begin{lemma}[Radial position]\label{R:lem:radial}
Let $V_1,\ldots,V_N\subseteq\R^n$ be subspaces, let $p_i\ge0$ with
$\sum_ip_i=1$, and let $\alpha>0$ satisfy
\begin{equation}\label{R:eq:radialhyp}
 \sum_ip_i\dim(V_i\cap U)\le\alpha\dim U
 \qquad\text{for every subspace }U\subseteq\R^n.
\end{equation}
For every $\beta>\alpha$ there is an invertible linear map $\Theta$ with
$\sum_ip_iP_{\Theta V_i}\preceq\beta I_n$.
\end{lemma}

\begin{proof}
For $n=0$ there is nothing to prove. Let $Q_i$ be an $n\times k_i$ matrix whose
columns form an orthonormal basis of $V_i$, and for positive definite $A$ put
\[
 \cF(A)=\sum_ip_i\ln\det(Q_i^{\top}AQ_i)-\beta\ln\det A,
\]
with empty determinants equal to one. We claim that $\cF$ has a minimizer on
$\{A:0\prec A\preceq I\}$. As $\cF$ is continuous there, it suffices to show
$\cF(A_t)\to+\infty$ along any sequence in this set whose smallest
eigenvalue tends to zero. Write $A_t=O_t\Lambda_tO_t^\top$ with $O_t$
orthogonal and $\Lambda_t=\mathrm{diag}(\lambda_1(t),\ldots,\lambda_n(t))$,
$\lambda_1(t)\le\cdots\le\lambda_n(t)\le1$. It suffices to prove the claim
along a subsequence on which $O_t\to O$; let $e_1,\ldots,e_n$ be the columns of
$O$ and $E_k=\spn(e_1,\ldots,e_k)$. By the Cauchy--Binet formula, for any set
$J_i$ of $k_i$ rows,
\[
 \det(Q_i^\top A_tQ_i)\ge\Big(\prod_{j\in J_i}\lambda_j(t)\Big)
 \det\big((O_t^\top Q_i)_{J_i}\big)^2 .
\]
Choose $J_i$ greedily among the rows of $O^\top Q_i$ in the order
$n,n-1,\ldots,1$, keeping a row when it is independent of those kept. The rows
$k+1,\ldots,n$ of $O^\top Q_i$ have rank $\dim V_i-\dim(V_i\cap E_k)$, so
$|J_i\cap\{1,\ldots,k\}|=\dim(V_i\cap E_k)$, and the minor of $O^\top Q_i$ on $J_i$
is nonzero. Hence $\ln\det(Q_i^\top A_tQ_i)\ge\sum_{j\in J_i}\ln\lambda_j(t)-O(1)$
along the subsequence. With $\lambda_{n+1}=1$ and
$c_k=\ln\lambda_k(t)-\ln\lambda_{k+1}(t)\le0$, summation by parts and
\eqref{R:eq:radialhyp} for $U=E_k$ give
\[
 \sum_ip_i\sum_{j\in J_i}\ln\lambda_j(t)
 =\sum_{k=1}^nc_k\sum_ip_i\dim(V_i\cap E_k)\ge\alpha\sum_{k=1}^nkc_k
 =\alpha\sum_{j=1}^n\ln\lambda_j(t).
\]
Therefore $\cF(A_t)\ge(\alpha-\beta)\sum_j\ln\lambda_j(t)-O(1)\to+\infty$.

Let $A$ be a minimizer, $v$ a unit vector and $0<\eps<1$. The matrix
$A_\eps=A^{1/2}(I-\eps vv^\top)A^{1/2}$ again satisfies $0\prec A_\eps\preceq
I$. With $R_i=A^{1/2}Q_i$ and $w_i=R_i^\top v$, the matrix determinant lemma
gives
\[
 \cF(A_\eps)-\cF(A)=\sum_ip_i\ln\big(1-\eps\,w_i^\top(R_i^\top R_i)^{-1}w_i\big)
 -\beta\ln(1-\eps),
\]
and $w_i^\top(R_i^\top R_i)^{-1}w_i=\norm{P_iv}^2$, where $P_i$ is the orthogonal
projection onto $A^{1/2}V_i$. The right derivative at $\eps=0$ is
$\beta-\sum_ip_i\norm{P_iv}^2$, and it is nonnegative by minimality. Thus
$\Theta=A^{1/2}$ works.
\end{proof}

\begin{lemma}[Traces control dependence]\label{R:lem:traces}
Let $W_1,W_2,W_3\subseteq\R^n$ with orthogonal projections $P_1,P_2,P_3$. Then
\[
 \dim\big(W_1\cap(W_2+W_3)\big)\le2\big(\tr(P_1P_2)+\tr(P_1P_3)+\tr(P_2P_3)\big).
\]
\end{lemma}

\begin{proof}
Let $\Sigma:W_1\oplus W_2\oplus W_3\to\R^n$ be the sum map, where the direct
sum carries the orthogonal sum of the inner products. The operator
$\Sigma^*\Sigma-I$ has zero diagonal blocks and off-diagonal blocks
$P_i|_{W_j}:W_j\to W_i$, so
$\norm{\Sigma^*\Sigma-I}_{HS}^2=\sum_{i\ne j}\tr(P_jP_iP_iP_j)=2\sum_{i<j}\tr(P_iP_j)$.
Every vector in $\ker\Sigma$ is an eigenvector of $\Sigma^*\Sigma$ with eigenvalue
$0$, so $\dim\ker\Sigma\le\norm{\Sigma^*\Sigma-I}_{HS}^2$. Finally
$(w_1,w_2,w_3)\mapsto w_1$ maps $\ker\Sigma$ onto $W_1\cap(W_2+W_3)$.
\end{proof}

\begin{lemma}[Dimension drop for dependent triples]\label{R:lem:drop}
Let $H$ be a finite abelian group, $V$ a real vector space, $(U_h)_{h\in H}$
subspaces of dimension at most $d$, $\Lambda\ge1$ and $0<\eps\le1$. There is a
subspace $W\subseteq\sum_hU_h$ with $\dim W\le24d\Lambda/\eps$ such that, writing
bars for images in $V/W$,
\[
 \PP_{a,b\in H}\Big(\dim\big(\bar U_a\cap(\bar U_b+\bar U_{a+b})\big)>d/\Lambda\Big)
 \le\eps/2 .
\]
\end{lemma}

\begin{proof}
We may assume $d\ge1$ and $V=\sum_hU_h$. Put $\alpha=\eps/(24\Lambda)$ and let
$W$ maximize $\Phi(W)=\E_h\dim(U_h\cap W)-\alpha\dim W$. Since $\Phi(0)=0$ and
$\E_h\dim(U_h\cap W)\le d$, we have $\dim W\le d/\alpha$. For a subspace $U'$ of
$V/W$ with preimage $\tilde U\supseteq W$, the map $U_h\cap\tilde U\to\bar
U_h\cap U'$ is onto with kernel $U_h\cap W$, so
$\Phi(\tilde U)-\Phi(W)=\E_h\dim(\bar U_h\cap U')-\alpha\dim U'\le0$. Thus the
family $(\bar U_h)$ satisfies \eqref{R:eq:radialhyp} with weights $1/|H|$.
Lemma~\ref{R:lem:radial} with $\beta=2\alpha$ gives $\Theta$ with $\bar P\defeq\E_hP_h
\preceq2\alpha I$, where $P_h$ projects onto $\Theta\bar U_h$. For independent
uniform $a,b$, also $a$ and $a+b$, and $b$ and $a+b$, are independent and
uniform, so each of the three traces in Lemma~\ref{R:lem:traces} has mean
$\tr(\bar P^2)\le2\alpha\tr\bar P\le2\alpha d$. As $\Theta$ preserves the
dimension in question, its mean is at most $12\alpha d=d\eps/(2\Lambda)$, and
Markov's inequality finishes the proof.
\end{proof}

\subsection{Comparing independent linear maps}\label{R:sec:replicas}
\emph{In words.} Let a random linear map be sampled several times
independently. One fixed subspace, of dimension $d/\alpha$, contains the common
part of the images of $b_0+1$ samples with probability $1-d\alpha^{b_0}$. This
is used at slope $\alpha=c/L$, so the cost is $O(dL)$.

\begin{lemma}[Replicas]\label{R:lem:replicas}
Let $V$ be a real vector space, $d\ge0$, and let $(M_\tau)$ be a random linear
map $\R^d\to V$ with a finitely supported law $\mu$. Let $\alpha>0$ and $b_0\ge1$.
There is a subspace $W\subseteq V$ with $\dim W\le d/\alpha$ such that, for
$\tau_0,\ldots,\tau_{b_0}$ independent with law $\mu$, with probability at
least $1-d\alpha^{b_0}$ the following holds: every $v\in\R^d$ with
$M_{\tau_0}v=M_{\tau_i}v$ for $1\le i\le b_0$ has $M_{\tau_0}v\in W$.
\end{lemma}

\begin{proof}
Let $W$ maximize $\E_\tau\dim(\im M_\tau\cap W)-\alpha\dim W$ over subspaces of the
span of the images. As in the proof of Lemma~\ref{R:lem:drop}, $\dim W\le
d/\alpha$ and, writing $\pi$ for the quotient map by $W$, $\E_\tau\dim(\pi\im
M_\tau\cap U')\le\alpha\dim U'$ for every subspace $U'$ of the quotient. Let
$B_j=\bigcap_{i\le j}\pi\im M_{\tau_i}$. Conditioning on $\tau_0,\ldots,\tau_{j-1}$
gives $\E\dim B_j\le\alpha\E\dim B_{j-1}$, so $\PP(B_{b_0}\ne0)\le\E\dim B_{b_0}\le
d\alpha^{b_0}$. If $B_{b_0}=0$ and $M_{\tau_0}v=M_{\tau_i}v$ for all $i$, then
$\pi M_{\tau_0}v\in B_{b_0}$, so $M_{\tau_0}v\in W$.
\end{proof}

\emph{In words.} The next lemma is the bounded-height substitute. Instead of a
subspace of unrestricted height, it produces a short list of actual columns of
anchor maps. The price is a list of length $O(d^2)$, which is harmless when
only heights matter.

\begin{lemma}[Independent anchors]\label{R:lem:anchors}
Let $V$ be a rational vector space, $\cP\subseteq V$ any subset, $\cZ\subseteq\Q^d$
any subset, and let $(M_\tau)$ be a random linear map $\Q^d\to V$ with a finitely
supported law $\mu$. For maps $M,M'$ let $S(M,M')$ be the span of all $z\in\cZ$
with $(M-M')z\in\cP$. Let $m\ge1$. There are $\tau_1,\ldots,\tau_m$ in the support
of $\mu$ such that, for $\tau,\tau'$ independent with law $\mu$,
\[
 \PP\Big(S(M_\tau,M_{\tau'})\not\subseteq\sum_{i=1}^mS(M_\tau,M_{\tau_i})\Big)\le\frac d{m+1}.
\]
\end{lemma}

\begin{proof}
Let $\tau,\tau_0,\ldots,\tau_m$ be independent with law $\mu$ and $S_i=S(M_\tau,M_{\tau_i})$.
If $i_1,\ldots,i_j$ are distinct indices with $S_{i_l}\not\subseteq\sum_{i\ne
i_l}S_i$, choose $z_l\in S_{i_l}$ outside $\sum_{i\ne i_l}S_i$. These vectors
are linearly independent, for a relation with a nonzero coefficient of $z_1$ would put
$z_1$ in $\sum_{i\ne i_1}S_i$. Hence at most $d$ indices have this property. Given
$\tau$, the spaces $S_0,\ldots,S_m$ are exchangeable, so the probability that $0$
is such an index is at most $d/(m+1)$. Averaging over $\tau_1,\ldots,\tau_m$, some
choice satisfies the bound with $\tau'=\tau_0$.
\end{proof}

\section{Covering random subgroups in the presence of noise}\label{R:sec:noise}

\emph{What this section proves.} Theorem~\ref{R:thm:noisy}: if a uniform element
of a random subgroup can be observed through additive noise at small
information cost, then one fixed subgroup, still cheap to observe through the
same noise, contains the random subgroup with probability $2^{-O(L)}$. The
constants do not depend on the group. \emph{Why we need it.} It is the engine
of the intersection theorem of Section~\ref{R:sec:projection}, which is used in
the projection on the free variable in Sections~\ref{R:sec:sharpreturn}
and~\ref{R:sec:heightreturn}. \emph{Source.} The statement and proof are those
of the companion paper \cite{PrivU4}, reproduced here so that the present
paper is self-contained; the argument uses the variational and chain-rule
method of Gowers, Green, Manners and Tao \cite{GGMT}.

\subsection*{Notation}
In this section $G$ is a finite abelian group and $m_U$ is the uniform
probability measure on a subgroup $U\le G$. We write $\HH$ for Shannon
entropy (in bits), $\MI$ for mutual information and $\KL$ for relative entropy.
We use random variables and their laws interchangeably. In
\[
 d(P,Q)=\HH(P-Q)-\tfrac12\HH(P)-\tfrac12\HH(Q),
 \qquad h_P(V)=\HH(P+V)-\HH(P)
\]
the draws from the laws are independent, also at repeated arguments; $d$ is
the entropic Ruzsa distance. Since $V+P$ has entropy $\HH(P)$ given $V$, we have
$h_P(V)=\MI(V;V+P)$: it is the information about $V$ revealed by its sum with
independent noise of law $P$. If $P$ is a point mass, $h_P(V)=\HH(V)$; if
$P=m_\Lambda$ and $V=m_U$, then $h_P(V)=\log|U/(U\cap\Lambda)|$, so the noise
hides the part of $U$ inside $\Lambda$. When an argument is a random
conditional law, $\E$ denotes the average over that law.

\begin{theorem}\label{R:thm:noisy}
Let $e$ have a finite law $p$ and specify a subgroup $U_e\le G$. Let
$\mu=\sum_ep(e)m_{U_e}$. For a law $\lambda$ on $G$ put
\[
                   L_\lambda=1+d(\lambda,\lambda)+h_\lambda(\mu).
\]
For an absolute constant $C$ there is a subgroup $W\le G$ with
\[
 h_\lambda(m_W)\le CL_\lambda,\qquad
 \PP_{e\sim p}(U_e\subseteq W)\ge 2^{-CL_\lambda}.
\]
\end{theorem}

For point noise this is a group-independent version of the random subspace
lemma of Green and Peluse \cite[Lemma 3.3]{GP}, which for a random subspace
$V$ of $\mathbf F_p^n$ and $X$ uniform on $V$ gives a subspace $W$ with $\dim
W\le C_p\HH[X]$ and $\PP(V\subseteq W)\ge\frac12p^{-C_p\HH[X]}$, entropy taken to
base $p$ and $C_p=O(p^6)$. Here the measure of a subgroup is its cost through
the noise, and no field enters.

\emph{Plan.} The main difficulty is that $\HH(\lambda)$ may be very large.
Lemma~\ref{R:lem:noises} constructs a symmetric background noise and a sequence
of noises and masks whose addition barely changes it. The proof of the theorem
then couples random sums of $2^s$ random subgroups. At each stage $s$ increases
by one, so the number of summands doubles, while the information between two
coupled points and the cost of their difference stay $O(L_\lambda)$; this
continues until most added subgroups are redundant.

\subsection{Entropy estimates}\label{R:sec:entropy}
For independent $P,Q,R$ we have
$\HH(P-Q)+\HH(Q-R)\ge\HH(P-Q,Q-R)\ge\HH(P-R)+\HH(Q)$, because the pair determines
$P-R$ and has conditional entropy at least $\HH(Q)$ given $(P,R)$. This is the
Ruzsa triangle inequality $d(P,R)\le d(P,Q)+d(Q,R)$. Also
$\HH(P-Q)\ge\HH(P-Q\mid Q)=\HH(P)$, so $d(P,Q)\ge|\HH(P)-\HH(Q)|/2\ge0$.

We repeatedly use
\begin{equation}\label{R:eq:noisecompare}
 h_{P+Q}(V)\le h_P(V),\qquad h_P(V)\le h_Q(V)+2d(P,Q).
\end{equation}
The first is data processing: $V+P+Q$ is obtained from $V+P$ by adding an
independent variable. For the second, $h_P(V)=d(P,-V)+\frac12(\HH(V)-\HH(P))$,
and likewise for $Q$, so
$h_P(V)-h_Q(V)=d(P,-V)-d(Q,-V)+\frac12(\HH(Q)-\HH(P))\le2d(P,Q)$.

If $(V,V')$ is any coupling and $P$ is independent noise, then
\begin{equation}\label{R:eq:coupling}
                 h_P(V)\le \MI(V;V')+h_P(V-V').
\end{equation}
Indeed $\HH(P+V)=\MI(P+V;V')+\HH(P+V\mid V')\le\MI(V;V')+\HH(P+V-V')$. If the
coupling depends on an auxiliary variable $T$, apply this for each value of
$T$ and average; since conditioning does not increase entropy, the last term
may be taken for the unconditional difference.

If $D,R$ are jointly distributed and $Z,M$ are independent of them and of
each other, then
\begin{equation}\label{R:eq:addmask}
            h_Z(D+R)\le h_Z(D)+h_Z(M)+h_M(-R).
\end{equation}
Indeed $\HH(Z+D+M)+\HH(R-M)\ge\HH(Z+D+M,R-M)\ge\HH(Z+D+R)+\HH(M)$, since the pair
determines $Z+D+R$ and has conditional entropy at least $\HH(M)$ given
$(Z,D,R)$. Subtract $\HH(Z)+\HH(M)$ and use
$\HH(Z+D+M)-\HH(Z)=h_{Z+D}(M)+h_Z(D)\le h_Z(M)+h_Z(D)$, by
\eqref{R:eq:noisecompare}. Thus the cost of adding $R$ is paid by its marginal
law alone, through a mask $M$.

\begin{lemma}\label{R:lem:noises}
Put $L=L_\lambda$. There are a symmetric law $Z$ with $d(Z,\lambda)\ll L$ and
laws $N_s,M_s$, $s\ge0$, with
\[
       d(N_s,Z)\ll(s+2)L,\qquad
       h_Z(M_s)+h_{M_s}(-N_s)\ll L/(s+2)^2 .
\]
\end{lemma}

\begin{proof}
\emph{Step 1.} Put $\epsilon=1/100$ and choose laws $X,Y$ on $G$ minimizing
$d(X,Y)+\epsilon(d(X,\lambda)+d(Y,\lambda))$; a minimizer exists by
continuity on a product of compact simplices. Put $k=d(X,Y)$. Comparison
with $X=Y=\lambda$ gives $k\le(1+2\epsilon)L$ and
$d(X,\lambda),d(Y,\lambda)\le(1+2\epsilon)L/\epsilon$, and $d(X,X)\le2k$.

\emph{Step 2.} Let $Z$ be the law of $X-X'$, $X'$ an independent copy. With a
third copy $X''$, \eqref{R:eq:noisecompare} gives
$\HH(X-X'-X'')-\HH(X-X')\le\HH(X-X'')-\HH(X)=d(X,X)$, so
$d(Z,X)=\HH(X-X'-X'')-\HH(X)-\frac12(\HH(Z)-\HH(X))\le2d(X,X)$, using
$\HH(Z)\ge\HH(X)$. Hence $Z$ is symmetric and $d(Z,\lambda)\ll L$.

\emph{Step 3.} For independent $X_1,\ldots,X_n$ with law $X$ put
$T_n=(X_i-X_1)_{2\le i\le n}$, $B_n=\mathcal L(X_1\mid T_n)$ and
$t_n(X)=\MI(X_1;T_n)=\HH(T_n)-(n-1)\HH(X)$; define $T^Y_n,C_n,t_n(Y)$ in the same
way for independent copies of $Y$. Here $B_n$ is a random law, obtained by
drawing $T_n$ first, and $t_1=0$.

\emph{Step 4.} We claim
\begin{equation}\label{R:eq:leader}
 \E d(B_n,C_n)\le k+\tfrac{\epsilon}{2}(t_n(X)+t_n(Y)).
\end{equation}
The vectors $(X_1,\ldots,X_n)$ and $(Y_1,\ldots,Y_n)$ have independent
coordinates, so their Ruzsa distance is $nk$. The automorphism
$(x_1,\ldots,x_n)\mapsto(x_1,x_2-x_1,\ldots,x_n-x_1)$ of $G^n$ preserves Ruzsa
distance and maps them to $(X_1,T_n)$ and $(Y_1,T^Y_n)$. Splitting entropies by
the chain rule and conditioning the difference of first coordinates on
$(T_n,T^Y_n)$, given which $X_1$ and $Y_1$ are independent with laws $B_n,C_n$,
\[
 nk\ge d(T_n,T^Y_n)+\E d(B_n,C_n).
\]
The same argument applied coordinate by coordinate shows that $d(T_n,T^Y_n)$
is at least the sum over $2\le i\le n$ of the expected distances between the
conditional law of $X_i-X_1$ given $(X_j-X_1)_{j<i}$ and the corresponding law
for $Y$. The first is the law of $X_i-P$ with $P$ drawn from
$B_{i-1}$ and $X_i$ fresh. By \eqref{R:eq:noisecompare},
$\HH(X_i-P-\lambda)-\HH(X_i-P)\le\HH(X_i-\lambda)-\HH(X_i)$, whence
$d(X_i-P,\lambda)-d(X,\lambda)\le\frac12(\HH(X_i-P)-\HH(X))$, and likewise for
$Y$. By minimality each pair of conditional laws $(X^*,Y^*)$ satisfies
$d(X^*,Y^*)\ge k-\epsilon(d(X^*,\lambda)-d(X,\lambda)+d(Y^*,\lambda)-d(Y,\lambda))$.
The expected entropy increases $\HH(X_i-P)-\HH(X)$ add up to
$\HH(T_n)-(n-1)\HH(X)=t_n(X)$. Summing over $i$,
$d(T_n,T^Y_n)\ge(n-1)k-\frac\epsilon2(t_n(X)+t_n(Y))$, which proves
\eqref{R:eq:leader}.

\emph{Step 5.} Two independent blocks of $n$ samples, with their internal
differences and the difference of their first entries, determine all the
differences in the combined block and conversely. Given both blocks of
differences, the first entries are independent with laws $B_n$ and an
independent copy $\tilde B_n$, and $\E\HH(B_n)=\HH(X)-t_n(X)$. Hence
$t_{2n}(X)=t_n(X)+\E d(B_n,\tilde B_n)\le t_n(X)+2\E d(B_n,C_n)$, by the triangle
inequality through an independent $C_n$. Thus $u_n=t_n(X)+t_n(Y)$ satisfies
$u_{2n}\le(1+2\epsilon)u_n+4k$ by \eqref{R:eq:leader}, and $u_1=0$. For
$n=2^j$ this gives $u_n\le200k(1.02)^j\le200kn^{1/10}$, and $t_n$ increases with
$n$ because $T_n$ is a function of $T_{n+1}$; so $u_n\ll kn^{1/10}$ for all
$n$.

The observations are exchangeable given $X_1$, so the increments
$t_{j+1}-t_j=\HH(X_{j+1}-X_1\mid T_j)-\HH(X)$ do not increase with $j$. For
$n\ge2$ the $\lfloor n/2\rfloor$ increments before $n$ are each at least
$t_{n+1}-t_n$, so $t_{n+1}-t_n\le t_n/\lfloor n/2\rfloor$; for $n=1$ the
increment is $t_2\le u_2$. We obtain
\begin{align}
 \E h_X(-B_n)&=t_{n+1}(X)-t_n(X)\ll n^{-9/10}k,\label{R:eq:finet}\\
 \E d(B_n,Z)&\ll n^{1/10}L.\label{R:eq:finet2}
\end{align}
The equality in \eqref{R:eq:finet} holds because $X_{n+1}-X_1$ has conditional
entropy $\HH(X-B_n)$ given $T_n$. For \eqref{R:eq:finet2}, write out both sides to
get $\E d(B_n,X)=\E h_X(-B_n)+t_n(X)/2$ and use $d(B_n,Z)\le d(B_n,X)+d(X,Z)$.
Both quantities are nonnegative, so by Markov's inequality some value $F_n$ of
$B_n$ satisfies both bounds with the implied constants tripled.

\emph{Step 6.} For any law $D$ and an independent draw $\bar D$, the vector
$(X_1-\bar D,\ldots,X_m-\bar D)$ has the same differences as $(X_1,\ldots,X_m)$, so
its entropy exceeds that of $(X_1,\ldots,X_m)$ by $\E h_{B_m}(-D)$. By
subadditivity its entropy is at most $m\HH(X-D)$. Hence
\begin{equation}\label{R:eq:mask}
                         \E h_{B_m}(-D)\le m\,h_X(-D).
\end{equation}

\emph{Step 7.} Put $m=(s+2)^3$, $n=(s+2)^8$ and $N_s=F_n$. Then $d(N_s,Z)\ll
n^{1/10}L\le(s+2)L$. Since $Z=X-X'$, \eqref{R:eq:noisecompare} gives
$h_Z(B)\le h_{-X'}(B)=h_X(-B)$ for every law $B$. By \eqref{R:eq:finet} and
\eqref{R:eq:mask} with $D=N_s$,
\[
 \E\big(h_Z(B_m)+h_{B_m}(-N_s)\big)\ll L(m^{-9/10}+mn^{-9/10})\ll L/(s+2)^2,
\]
because $m^{-9/10}=(s+2)^{-27/10}$ and $mn^{-9/10}=(s+2)^{-21/5}$. Let $M_s$ be a
value of $B_m$ at most the mean.
\end{proof}

\subsection{A coupling for successive sums of subgroups}\label{R:sec:doubling}
\begin{proof}[Proof of Theorem~\ref{R:thm:noisy}]
Write $L=L_\lambda$ and let $Z,N_s,M_s$ be as in Lemma~\ref{R:lem:noises}.

\emph{Step 1: the data.} At stage $s$ we have a random transcript $T$ and,
conditional on it, a tuple $E$ of $2^s$ labels specifying the subgroup
$H_E=\sum_{i=1}^{2^s}U_{E_i}$. Put $\mu_T=\E(m_{H_E}\mid T)$. We keep a pair
$(S,S')$ such that, given $T$, both $S$ and $S'$ have law $\mu_T$; they need not
lie in the same realized sum. Set
\[
 J_s=\MI(S;S'\mid T),\qquad
 D_s=\E_T\KL(\mathcal L(E\mid T)\Vert p^{\otimes 2^s}),\qquad
 a_s=h_Z(S-S'),
\]
the last for the unconditional difference.

\emph{Step 2: the start.} Let $T$ be trivial and $E$ have law $p$. Draw $S$ of
law $\mu$, put $O=S+N$ with independent $N\sim\lambda$, and draw $S'$ from the
conditional law of $S$ given $O$, independently of $S$ given $O$. Then
$J_0\le\MI(S;O)=h_\lambda(\mu)$ and $D_0=0$. The pair $(S',O)$ has the law of
$(S,O)$, so $N'=O-S'$ has law $\lambda$ and $S-S'=N'-N$. By
\eqref{R:eq:addmask} with $D=N'$, $R=-N$ and $M$ of law $-\lambda$,
$a_0\le h_Z(\lambda)+h_Z(-\lambda)+h_{-\lambda}(N)=2h_Z(\lambda)+d(\lambda,\lambda)$,
using symmetry of $Z$. Finally
$h_Z(\lambda)=d(Z,-\lambda)+\frac12(\HH(\lambda)-\HH(Z))\le2d(Z,\lambda)\ll L$, since
$d(Z,-\lambda)=d(Z,\lambda)$ for symmetric $Z$. So $a_0\ll L$.

\emph{Step 3: costs of the mixture.} At every stage
\begin{equation}\label{R:eq:fineinformation}
 \E_Th_Z(\mu_T)\le J_s+a_s,\qquad
 b_s\defeq\E_Th_{N_s}(\mu_T)\le J_s+a_s+C(s+2)L .
\end{equation}
The first is \eqref{R:eq:coupling} for each value of $T$, averaged; the second
follows from \eqref{R:eq:noisecompare} and $d(N_s,Z)\ll(s+2)L$.

\emph{Step 4: the experiment.} Given $(T,S)$, draw $E$ from its posterior in
the mixture defining $\mu_T$, so that $S$ is uniform on $H_E$ given $(T,E)$.
Choose $X_1$ uniform on $H_E$ and put $X_2=S-X_1$; given $(T,E)$ these are
independent and uniform on $H_E$. Make the two noisy observations
\[
                    O_1=X_1+N_1,\qquad O_2=X_2+N_2
\]
with independent noises $N_1,N_2$ of law $N_s$, and let $U=(U_1,\ldots,U_t)$
consist of $t$ further observations of fresh uniform elements of $H_E$, each
with an independent noise of law $N_s$. Perform the same experiment,
independently given $(T,S,S')$, on $S'$, denoting the results with primes. Given
$(T,E)$ the variables $O_1,O_2$ and the entries of $U$ are independent and
identically distributed, so given $T$ they are exchangeable.

We may take a deterministic $t<(s+2)^4$ with
\begin{equation}\label{R:eq:observations}
 \MI(O_1;O_2\mid T,U)\le b_s/(s+2)^4,\qquad \MI(E;U\mid T)\le t b_s .
\end{equation}
Indeed the numbers $\HH(O_1\mid T,U_1,\ldots,U_j)-\HH(N_s)$ start at $b_s$ for
$j=0$, are nonnegative, and decrease by
$\MI(O_1;U_{j+1}\mid T,U_1,\ldots,U_j)=\MI(O_1;O_2\mid T,U_1,\ldots,U_j)$ at step $j$,
by exchangeability. The first $(s+2)^4$ decreases sum to at most $b_s$, so one
of them, at some $j=t$, is at most $b_s/(s+2)^4$. Moreover
$\MI(E;U\mid T)\le\sum_{i\le t}(\HH(U_i\mid T)-\HH(U_i\mid T,E))$ and each term is at
most $\HH(U_i\mid T)-\HH(N_s)=b_s$.

\emph{Step 5: the new coupling.} Set $T^+=(T,U,U')$ and concatenate $E,E'$ into a
tuple of $2^{s+1}$ labels. Given $T^+$, both tuples and both old points, $X_1$ and
$X'_1$ are independent and uniform on $H_E$ and $H_{E'}$. Hence $\Delta_1=X_1-X'_1$
is uniform on $H_E+H_{E'}$, and so is $\Delta_2=X'_2-X_2=\Delta_1+S'-S$. Resample
$\tilde\Delta_1$ from the conditional law of $\Delta_1$ given $(T^+,O_1,O'_1)$ and,
independently, $\tilde\Delta_2$ from the conditional law of $\Delta_2$ given
$(T^+,O_2,O'_2)$. Given $T^+$ each has law $\E(m_{H_E+H_{E'}}\mid T^+)$, the mixture
for the concatenated tuple, so $(\tilde\Delta_1,\tilde\Delta_2)$ is an admissible pair
at stage $s+1$.

\emph{Step 6: the cost of the new difference.} Since $\Delta_1-\Delta_2=S-S'$,
\[
 \tilde\Delta_1-\tilde\Delta_2=(S-S')+(\tilde\Delta_1-\Delta_1)+(\Delta_2-\tilde\Delta_2).
\]
We have $\Delta_1=O_1-O'_1-N_1+N'_1$. If $(\tilde\Delta_1,N_1^*,N_1'^*)$ is drawn from
the conditional law of $(\Delta_1,N_1,N'_1)$ given $(T^+,O_1,O'_1)$, then
$\tilde\Delta_1=O_1-O'_1-N_1^*+N_1'^*$, so
$\tilde\Delta_1-\Delta_1=N_1-N'_1-N_1^*+N_1'^*$ is a signed sum of four terms each
with marginal law $N_s$; the same holds for $\Delta_2-\tilde\Delta_2$. Apply
\eqref{R:eq:addmask} eight times, with mask $M_s$ for a term of law $N_s$ and
$-M_s$ for a term of law $-N_s$; both cost $h_Z(M_s)+h_{M_s}(-N_s)$ by
symmetry of $Z$. Hence $a_{s+1}\le a_s+CL/(s+2)^2$, and $a_s\ll L$ for all $s$.

\emph{Step 7: information between the new points.} Given $T^+$, $\tilde\Delta_1$ is
generated from $(O_1,O'_1)$ and $\tilde\Delta_2$ from $(O_2,O'_2)$ with independent
randomness, so
\begin{align*}
 J_{s+1}&\le\MI(O_1,O'_1;O_2,O'_2\mid T,U,U')\\
   &\le2\MI(O_1;O_2\mid T,U)+\MI(O_1,O_2,U;O'_1,O'_2,U'\mid T)\le2b_s/(s+2)^4+J_s .
\end{align*}
For the middle inequality expand
$\HH(O_1,O'_1,O_2,O'_2\mid T,U,U')=\HH(O_1,O_2\mid T,U)+\HH(O'_1,O'_2\mid T,U')-
\MI(O_1,O_2,U;O'_1,O'_2,U'\mid T)+\MI(U;U'\mid T)$, bound
$\HH(O_1,O'_1\mid T,U,U')\le\HH(O_1\mid T,U)+\HH(O'_1\mid T,U')$ and likewise for
$(O_2,O'_2)$, use that the primed and unprimed experiments have the same law
given $T$, and drop $-\MI(U;U'\mid T)$. The last inequality uses
\eqref{R:eq:observations} and data processing from $(T,S)$ and $(T,S')$.

\emph{Step 8: divergence of the labels.} By the chain rule for relative
entropy,
\begin{align*}
 D_{s+1}-2D_s&=\MI(E;E'\mid T)+\MI(E,E';U,U'\mid T)\\
 &=2\MI(E;U\mid T)+\MI(E,U;E',U'\mid T)-\MI(U;U'\mid T)\le2tb_s+J_s .
\end{align*}

\emph{Step 9: the recursions.} By \eqref{R:eq:fineinformation} and $a_s\ll L$,
$J_{s+1}\le(1+2/(s+2)^4)J_s+CL/(s+2)^3$ with $J_0\le L$, so $J_s\ll L$. Then
$b_s\ll(s+2)L$, and dividing $D_{s+1}\le2D_s+2tb_s+J_s$ by $2^{s+1}$ gives
$D_s\ll2^sL$, since $\sum_s2^{-s}(s+2)^5<\infty$.

\emph{Step 10: the final sum.} Take $s$ with $n=2^s\ge2(1+\log|G|)$. For a
subgroup $W$ write $\mathrm{cov}(W)=\PP_{e\sim p}(U_e\subseteq W)$. Along the
partial sums $W_j=U_{E_1}+\cdots+U_{E_j}$ every strict increase at least doubles
the order, so at least $n/2$ of the $n$ additions are redundant. Under
$p^{\otimes n}$ a redundant addition at step $j+1$ has conditional probability
$\mathrm{cov}(W_j)\le\mathrm{cov}(H_E)$. Hence the event
$\mathrm{cov}(H_E)<\beta$ has probability at most $2^n\beta^{n/2}$, by a union
bound over the sets of redundant positions. The unconditional law of $E$ has
divergence at most $D_s\le C_1nL$ from $p^{\otimes n}$, by convexity. Data
processing for the indicator gives $\KL(P\Vert Q)\ge P(\mathcal E)\log(1/Q(\mathcal E))-1$
for any event $\mathcal E$; with $\beta=2^{-C'L}$ and $C'\ge16(C_1+1)$ this
bounds the probability of $\mathrm{cov}(H_E)<\beta$ under the actual law by
$(C_1nL+1)/(n(C'L/2-1))\le1/4$. On the other hand, by concavity of entropy,
$\E_{T,E}h_Z(m_{H_E})\le\E_Th_Z(\mu_T)\ll L$, so by Markov's inequality the cost
exceeds four times its mean with probability at most $1/4$. Some realized
tuple therefore has $\mathrm{cov}(H_E)\ge2^{-C'L}$ and $h_Z(m_{H_E})\ll L$. Take
$W=H_E$; then $h_\lambda(m_W)\le h_Z(m_W)+2d(\lambda,Z)\ll L$.
\end{proof}

\section{Intersections of linear observations}\label{R:sec:projection}

\emph{What this section proves.} Theorem~\ref{R:thm:intersection}: if two
independent random families of linear forms each separate a set of small
doubling into at most $K$ classes, then on a popular part of any popular event
their intersections lie in one fixed space of forms that separates the set
into $K^{O(1)}$ classes. \emph{Why we need it.} It is applied once per role in
the projection on the free variable (Lemma~\ref{R:lem:xprojection}), where the
row spaces controlling two pieces of a matrix have independent labels.
\emph{Source.} This is the intersection theorem of the companion
\cite{PrivU4}, stated there for rational coordinates; the proof below is the
same, and the encoding step is written for any finite set in a real vector
space. Green and Peluse \cite[Proposition 3.1]{GP} prove the finite-field
analogue for random subspaces measured by dimension, with constants depending
on the field.

If $P$ is a space of real linear forms on $\R^d$ and $S\subseteq\R^d$, write $PS$
for the set of joint evaluations of a basis of $P$ on $S$. Its cardinality is
the number of classes into which the forms of $P$ separate $S$, and does not
depend on the basis. Spaces of equal dimension can see very different amounts:
for $S=\{0,\ldots,n-1\}^2$ the forms $x_1$, $x_1-x_2$ and $x_1+nx_2$ separate $S$
into $n$, $2n-1$ and $n^2$ classes.

\begin{theorem}\label{R:thm:intersection}
There is an absolute constant $C$ with the following property. Let
$S\subseteq\R^d$ be finite and nonempty with $|S+S|\le K|S|$, $K\ge2$. Let $i,j$ be
independent random labels with finitely supported laws, and let $P_i,Q_j$ be
spaces of linear forms with $|P_iS|,|Q_jS|\le K$. For every event $\cE$ of
probability at least $1/K$ in the pair $(i,j)$ there are a subevent
$\cE'\subseteq\cE$ of probability at least $K^{-C}$ and a space of forms $R$ with
$|RS|\le K^C$ such that $P_i\cap Q_j\subseteq R$ for all $(i,j)\in\cE'$.
\end{theorem}

We prove a statement about arbitrary partitions of $S$, by finding a noise for
which the cost of a uniform subgroup measures the number of distinct
observations.

\subsection{A Fourier estimate}\label{R:sec:fourier}
Let $G$ be a finite abelian group of order $D$, and let $A$ be a nonempty set
of characters of $G$, written additively. Suppose $N=|A|$ and $m=|A+A|\le KN$.
For a subgroup $U\le G$ let $q_U$ be the number of distinct restrictions to $U$
of characters in $A$. Put
\[
 f(x)=\sum_{\chi\in A}\chi(x),\qquad a(x)=|f(x)|^2,\qquad B=\sum_{x\in G}a(x)^2,
 \qquad\lambda(x)=a(x)^2/B .
\]
We claim
\begin{equation}\label{R:eq:dualheight}
 d(\lambda,\lambda)\le4\log K,\qquad
 \log q_U-3\log K\le h_\lambda(m_U)\le2\log q_U .
\end{equation}

If $p$ is a probability mass with $p(x)\le c\,b(x)^2$ for some $b\ge0$, then
\begin{equation}\label{R:eq:entropycomparison}
                    \HH(p)\le\log\big(c(\textstyle\sum_xb(x))^2\big).
\end{equation}
Indeed, with $Z_b=\sum_xb(x)$, Gibbs' inequality gives
$\HH(p)\le\sum_{p(x)>0}p(x)\log(Z_b/b(x))\le\log(Z_b\sqrt c)+\frac12\HH(p)$.

A function $g$ on $G$ with at most $m$ nonzero Fourier coefficients satisfies
$|g(x)|^2\le\frac mD\sum_y|g(y)|^2$, by Cauchy--Schwarz and Parseval. For fixed
$t$ the function $g(x)=f(x)f(x-t)$ has frequencies in $A+A$ and
$|g(x)|^2=a(x)a(x-t)$. With $b(t)=\sum_xa(x)a(x-t)$ this gives
\[
            D\,a(x)a(x-t)\le m\,b(t).
\]
Taking $x=t=0$, and using $a(0)=N^2$ and $b(0)=B$, gives $DN^4\le mB$, so
$B\ge DN^3/K$. Orthogonality gives $\sum_xa(x)=DN$, and $a\le N^2$. Hence
$\lambda(x)\le KN/D$, so $\HH(\lambda)\ge\log(D/(KN))$, and
\eqref{R:eq:entropycomparison} with $b=a$, $c=1/B$ gives
$\HH(\lambda)\le\log((DN)^2/B)\le\log(KD/N)$. For the mass $w$ of the difference
of two independent draws,
\[
 w(t)=B^{-2}\sum_xa(x)^2a(x-t)^2\le\frac{m\,b(t)^2}{DB^2},
\]
applying $a(x)a(x-t)\le mb(t)/D$ to one of the two factors. As
$\sum_tb(t)=(DN)^2$, \eqref{R:eq:entropycomparison} gives
$\HH(w)\le\log(mD^3N^4/B^2)\le\log(K^3D/N)$. Therefore
$d(\lambda,\lambda)=\HH(w)-\HH(\lambda)\le4\log K$.

Group $A$ into fibres $\cC$ according to the restriction to $U$. Averaging
$|f(x+u)|^2$ over $u\in U$ keeps exactly the pairs of characters with equal
restrictions, so
\[
 \bar a(x)\defeq\E_{u\in U}a(x+u)=\sum_{C\in\cC}\Big|\sum_{\chi\in C}\chi(x)\Big|^2 .
\]
By Cauchy--Schwarz over the $q_U$ fibres, $a(x)\le q_U\bar a(x)$. Each fibre term
is at most $|C|^2$, and if $C_0$ is a largest fibre and $\psi_C\in C$ for each
fibre, the translates $C_0+\psi_C$ lie in $A+A$ and are disjoint, so
$q_U|C_0|\le m$ and $\bar a(x)\le Nm/q_U$. Put $\lambda_U=\lambda*m_U$, which
is constant on cosets of $U$, so that $h_\lambda(m_U)=\HH(\lambda_U)-\HH(\lambda)
=\KL(\lambda\Vert\lambda_U)$. By Jensen,
$\lambda_U(x)=B^{-1}\E_ua(x+u)^2\ge B^{-1}\bar a(x)^2\ge\lambda(x)/q_U^2$, which gives
the upper bound in \eqref{R:eq:dualheight}. Since $a\le N^2$, also
$\lambda_U(x)\le N^3m/(q_UB)\le K^2N/(Dq_U)$, so
$\HH(\lambda_U)\ge\log(Dq_U/(K^2N))$; with $\HH(\lambda)\le\log(KD/N)$ this gives
the lower bound.

\subsection{Conditioning the labels}\label{R:sec:conditioning}
Let $i,j$ be independent labels, let $L_i,R_j\le G$ be subgroups with
$q_{L_i},q_{R_j}\le K$, and let $U_{ij}\le L_i\cap R_j$. Condition $(i,j)$ on an
event of probability at least $1/K$, and call the conditional law $\nu$. Its
relative entropy from the product law is at most $\log K$, and equals
$\MI_\nu(i;j)$ plus the relative entropies of the two marginals, so
$\MI_\nu(i;j)\le\log K$. Given $(i,j)$, let $X$ be uniform on $U_{ij}$ and put
$O=X+\Lambda$ with independent $\Lambda\sim\lambda$. The identity
$\HH(O)=\HH(O\mid i)+\HH(O\mid j)-\HH(O\mid i,j)+\MI(i;j)-\MI(i;j\mid O)$ holds for any
three random variables. Given $i$, adding an independent uniform element of
$L_i$ to $X$ produces a uniform element of $L_i$, so by data processing
$\HH(O\mid i)\le\HH(\lambda*m_{L_i})\le\HH(\lambda)+2\log K$ by
\eqref{R:eq:dualheight}; likewise for $j$. Also $\HH(O\mid i,j)\ge\HH(\lambda)$.
Hence $h_\lambda(X)=\HH(O)-\HH(\lambda)\le5\log K$, where $X$ has the mixture law
$\mu=\E_\nu m_{U_{ij}}$. Theorem~\ref{R:thm:noisy}, applied to the labels $(i,j)$
with law $\nu$, has $L_\lambda\le1+9\log K$, so it gives a subgroup $U$ with
$h_\lambda(m_U)\ll\log K$ and $\nu(U_{ij}\subseteq U)\ge K^{-O(1)}$. The lower
bound in \eqref{R:eq:dualheight} gives $q_U\le K^{O(1)}$. In the original measure,
the subevent has probability at least $K^{-O(1)}$ times that of the event.

\subsection{Encoding partitions of a set of small doubling}\label{R:sec:encoding}
A \emph{Freiman map} on $S$ is a function $u$ with $u(x)+u(y)=u(z)+u(w)$
whenever $x+y=z+w$ with $x,y,z,w\in S$. A map is \emph{determined} by a
partition of $S$ when it is constant on the classes.

\begin{lemma}\label{R:lem:sharedpartition}
Let $S\subseteq\R^d$ be finite and nonempty with $|S+S|\le K|S|$. Let $i,j$ be
independent random labels and suppose each value of $i$, and each value of $j$,
gives a partition of $S$ into at most $K$ classes. For every event of probability
at least $1/K$ there are a subevent of probability at least $K^{-O(1)}$ and one
partition of $S$ into $K^{O(1)}$ classes that determines every real-valued
Freiman map on $S$ determined separately by both partitions of a pair in the
subevent.
\end{lemma}

\begin{proof}
A real-valued Freiman map $\phi$ on $S$ has the same level sets as an integer
valued one. Indeed $\phi(S)$ generates a finitely generated subgroup $\Gamma$ of
$\R$, which is free abelian, and there is a homomorphism $\psi:\Gamma\to\Z$
nonzero on the finitely many nonzero elements of $\phi(S)-\phi(S)$; then
$\psi\circ\phi$ is a Freiman map with the level sets of $\phi$. Since $S$ has
finitely many partitions, we may choose an integer $M$ such that the level sets
of every real-valued Freiman map on $S$ are the level sets of a Freiman map
$S\to\Z/M\Z$, by reducing integer witnesses modulo an $M$ exceeding all their
diameters.

Let $G$ be the finite abelian group of all Freiman maps $u:S\to\Z/M\Z$ under
pointwise addition, and let $\chi_x(u)=e(u(x)/M)$ for $x\in S$ and
$A=\{\chi_x:x\in S\}$. Two distinct points of $S$ differ in some coordinate
form, and the element of $G$ with the level sets of that form separates them,
so the characters $\chi_x$ are distinct and $|A|=|S|$. If $x+y=z+w$ in $S$,
then $\chi_x\chi_y=\chi_z\chi_w$, so $x+y\mapsto\chi_x\chi_y$ is well defined from
$S+S$ onto $A+A$ and $|A+A|\le K|A|$.

Let $L_i$ and $R_j$ consist of the maps in $G$ determined by the respective
partitions. They are subgroups, and $q_{L_i},q_{R_j}\le K$ because characters of
points in one class agree on these subgroups. Apply
Section~\ref{R:sec:conditioning} with $U_{ij}=L_i\cap R_j$, obtaining a subgroup $U$
with $q_U\le K^{O(1)}$ that contains $U_{ij}$ on a subevent of probability
$K^{-O(1)}$. Partition $S$ according to the restriction of $\chi_x$ to $U$. If
$\phi$ is a real-valued Freiman map determined by both partitions of a pair in
the subevent, its witness $u_\phi\in G$ with the same level sets lies in
$L_i\cap R_j\subseteq U$, so $u_\phi(x)=u_\phi(y)$ whenever $\chi_x$ and $\chi_y$
agree on $U$. Thus $\phi$ is determined by the new partition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{R:thm:intersection}]
Apply Lemma~\ref{R:lem:sharedpartition} to the partitions given by the joint
evaluations of $P_i$ and $Q_j$. A form in $P_i\cap Q_j$ restricts to a Freiman
map on $S$ determined by both partitions, hence by the common partition. Let
$R$ be the span of all $P_i\cap Q_j$ over the subevent. Every form in $R$ is
constant on the classes of the common partition, so $|RS|\le K^{O(1)}$.
\end{proof}

Two remarks are used later. First, suppose all the spaces $P_i,Q_j$ have bases
of rational vectors in $\Q^d$ whose entries have numerators and denominators of
at most $b$ bits. Clearing denominators within each basis vector gives integer
vectors with entries of $O(db)$ bits, since the denominators of different entries
may be distinct primes. A basis of $P_i\cap Q_j$ is then obtained by solving one
linear system with cofactors, so its entries are ratios of minors of integer
matrices of size at most $2d$, with $O(d^2b+d\log(d+1))$ bits; $R$ has a basis
chosen among these vectors. Second, suppose the labels are independent before
restriction but the event also involves further variables $\xi$. If the event
has probability $\eta$, the pairs $(i,j)$ whose conditional probability given
$(i,j)$ is at least $\eta/2$ carry probability at least $\eta/2$
(Lemma~\ref{R:lem:prune}). Apply the theorem to these pairs with
$K_*=\max(K,2/\eta)$ in place of $K$, and restore $\xi$. The resulting subevent
has probability at least $(\eta/2)K_*^{-C}$, and the space $R$ separates $S$ into
at most $K_*^C$ classes.

\section{Metric compression with polylogarithmic lists}\label{R:sec:metric}

\emph{What this section proves.} Proposition~\ref{R:prop:metric}: a partial map
with many approximate additive quadruples is, on a popular set and up to a
radius polynomial in $\log(2KM)$, a signed sum of a polylogarithmic number of
its own differences. Lemma~\ref{R:lem:regular} converts this, for errors in a
rational box plus a cost ball, into an exactly regular coordinate map with
short integer entries. \emph{Why we need it.} Only the bounded-coefficient part
of the paper uses this section (Sections~\ref{R:sec:network},
\ref{R:sec:heightreturn} and~\ref{R:sec:metriccubes}); it is where the number $M$
of values enters, always through $\log M$ and never in a density.
\emph{Source.} This is part~1 of the metric compression of the companion
\cite{PrivU4}, which adapts the variational entropy growth of Raghavan
\cite[Definition 2.8 and Proposition 2.11]{Rag}: there a minimizer of an
entropic functional has, unless $K$ is bounded in terms of the scale parameter,
polynomial growth $\HH(nX)\le\HH(X)+d\log n$ of order $d=O(\log(3K))$ for all $n$ up to
a scale polynomial in $d$. Here the analogue is \eqref{R:eq:slowrecord}.

Throughout, $X$ is a finite abelian group of order $N$, $\cW$ is an abelian group
with a translation-invariant extended pseudometric $\rho$, and $X\times\cW$
carries the extended pseudometric of Section~\ref{R:sec:sumsets}. The signed span
of a list $v_1,\ldots,v_q$ is the set of sums $\sum_i\epsilon_iv_i$ with
$\epsilon_i\in\{-1,0,1\}$.

\begin{proposition}\label{R:prop:metric}
There is an absolute constant $C$ with the following property. Let
$\Omega\subseteq X$, $F:\Omega\to\cW$ with $|F(\Omega)|\le M$, $K\ge2$ and $r\ge0$.
Suppose at least $N^3/K$ quadruples $(x,y,x',y')\in\Omega^4$ satisfy $x-y=x'-y'$
and $\norm{F(x)-F(y)-F(x')+F(y')}\le r$. Then there are $S\subseteq\Omega$ with
$|S|\ge N/K^C$, a point $x_0\in S$ and points $x_1,\ldots,x_q\in S$ with $q\le
Q_0\defeq(\log(2K)+\log(2M))^C$ such that every $F(x)-F(x_0)$, $x\in S$, is within
$Q_0r$ of the signed span of $F(x_1)-F(x_0),\ldots,F(x_q)-F(x_0)$. Moreover the
ordered pairs of $S$ can be partitioned into at most $K^CN$ classes, each
consisting of pairs with one horizontal difference whose vertical differences
lie within $32r$ of each other.
\end{proposition}

The example $F(x)=3[x]$ on $X=\Z/N\Z$, with $[x]\in\{0,\ldots,N-1\}$ and the
discrete metric, shows that $q$ must grow like $\log M$: above each difference
only two values occur, but a signed span of $q$ vectors has $3^q$ elements while
$F(S)$ has $|S|$ elements.

\subsection{Reduction and records}
By Lemma~\ref{R:lem:compress} there is $A\subseteq\Omega$ with $|A|\ge N/(8K)$ on
which, above every horizontal difference, the vertical differences are covered
by at most $K_1=2^{14}(2K)^9$ balls of radius $16r$. Recording the horizontal
difference and a covering ball partitions the ordered pairs of $A$ into at most
$NK_1$ classes of vertical diameter at most $32r$; the partition persists on
subsets. We now work on $A$, in units of $32r$, so that each class has diameter
at most one; when $r=0$ all finite scales below mean distance zero. Let
$\Gamma$ be the graph of $F$ over $A$, and identify laws on $A$ with laws on
$\Gamma$. Write $\pi$ for the horizontal coordinate.

For a finitely supported random variable $U$ in $X\times\cW$ and $t\ge0$ let
$q_t(U)$ be the minimum of $\MI(U;P)$ over random variables $P$, defined on a
common probability space with $U$, such that every conditional support of $U$
given $P$ has diameter at most $t$. We call such $P$ a \emph{record} of $U$ at
scale $t$. Replacing a value of $P$ by the conditional support it defines does
not increase the information, so records may be taken with values in the
finite set of subsets of the support of diameter at most $t$, and the minimum
exists by compactness. A record determines $\pi U$, so $q_t(U)\ge\HH(\pi U)$, and
$q_t(U)$ does not increase with $t$.

Assign to each pair $(x,y)\in A^2$ a report $\Phi(x,y)$ consisting of $x-y$ and
the index of its class; it has at most $NK_1$ values and determines
$F(x)-F(y)$ up to diameter one. Choose independent laws $X,Y$ on $A$ minimizing
\[
 \HH(\Phi(X,Y))-c\big(\HH(X)+\HH(Y)\big),\qquad c=\tfrac12+\lambda,\quad
 \lambda=\tfrac1{1000}.
\]
Put $B_0=\HH(\Phi(X,Y))$, $S_1=\HH(X)+\HH(Y)$ and $D_1=B_0-S_1/2$. The report
determines $\pi X-\pi Y$, whose entropy is at least $\max(\HH(X),\HH(Y))$, so
$D_1\ge0$. Comparison with two uniform laws on $A$ gives
\begin{equation}\label{R:eq:metricmin}
 D_1+\lambda(2\log|A|-S_1)\le\log(NK_1)-\log|A|\le L_1\defeq\log(8KK_1).
\end{equation}
Hence each of $\HH(X),\HH(Y)$ is at least $\log|A|-L_1/\lambda\ge\log N-1001L_1$.

\subsection{Information at two scales}
Take independent copies $X_i$ of $X$ and $Y_i$ of $Y$, signs $\epsilon_i$, and
put $U=\sum_{i\le n}\epsilon_i\hat X_i$ and $V_0=\sum_{i\le n}\epsilon_i\hat Y_i$,
where $\hat x=(x,F(x))$. Write $S_n(t)=q_t(U)+q_t(V_0)$. We claim
\begin{equation}\label{R:eq:block}
 q_{n+4t}(U-V_0)\le B_0+c(S_n(t)-S_1).
\end{equation}
Take optimal records $P$ of $U$ and $P'$ of $V_0$ at scale $t$, obtained from $U$
and from $V_0$ through independent channels; thus $P$ depends on the inputs only
through $U$, and $P'$ only through $V_0$. Let $B_i=\Phi(X_i,Y_i)$ and $B=(B_i)_i$, and resample
$B^*$ from the conditional law of $B$ given $(P,P')$, independently of the rest
given $(P,P')$. For any compatible values, the true sums lie within $t$ of sums
$u,v_0$ consistent with the reports $B^*$, and $u-v_0$ is a signed sum of $n$
differences each confined by its report to a set of diameter one. Hence $B^*$
is a record of $U-V_0$ at scale $n+4t$. Since $B^*$ depends on the inputs only
through $(P,P')$, data processing gives
$q_{n+4t}(U-V_0)\le\MI(U-V_0;B^*)\le\MI(P,P';B^*)=\MI(P,P';B)=nB_0-\HH(B\mid P,P')$,
because $(P,P',B^*)$ has the law of $(P,P',B)$ and the reports are independent.
By the chain rule,
$\HH(B\mid P,P')\ge\sum_{i<n}\HH(B_i\mid P,P',X_{<i},Y_{<i})$. Given $(P,X_{<i})$
and $(P',Y_{<i})$, the inputs $X_i$ and $Y_i$ are independent, so by
minimality each term is at least
$B_0-cS_1+c(\HH(X_i\mid P,X_{<i})+\HH(Y_i\mid P',Y_{<i}))$. Since $P$ and
$X_{<n}$ determine $\pi X_n$ and hence $X_n$, we have
$\sum_{i<n}\HH(X_i\mid P,X_{<i})=\HH(X_1,\ldots,X_n\mid P)=n\HH(X)-q_t(U)$, and
likewise for $Y$. Substituting gives \eqref{R:eq:block}.

If $U'$ is an independent copy of $U$, then
\begin{equation}\label{R:eq:twoscale}
 q_{2v}(U-U')\le2q_v(U-V_0)-q_v(V_0).
\end{equation}
Indeed let $R_1$ and $R_2$ be optimal records of $U-V_0$ and $U'-V_0$ at scale $v$,
generated from these two sums by one optimal kernel with independent randomness.
Thus $R_1$ depends on the inputs only through $U-V_0$, $R_2$ only through $U'-V_0$,
and $R_1,R_2$ are conditionally independent given the inputs, so
$\MI(U,U',V_0;R_1,R_2)\le\MI(U-V_0;R_1)+\MI(U'-V_0;R_2)=2q_v(U-V_0)$; by the
chain rule the left side equals
$\MI(U,U';R_1,R_2)+\MI(V_0;R_1,R_2\mid U,U')$. The pair $(R_1,U)$ localizes
$V_0$ to diameter $v$ and $V_0$ is independent of $(U,U')$, so the last term
is at least $q_v(V_0)$. The pair $(R_1,R_2)$ localizes $U-U'$ to diameter $2v$.

For dyadic $n$ take alternating signs beginning with $+$. For $n=1$ the
alternating sum of two terms is directly a difference $U-U'$ of independent
copies. For even $n$ the sum of $2n$ terms is $U+U''$ with $U''$ an independent
copy of $U$, and $U''$ is a sum of independent symmetric pairs, hence symmetric
in law. In both cases the doubled sums have the laws of $U-U'$ and $V_0-V_0'$. Applying
\eqref{R:eq:twoscale} on both sides (with the roles of the sums exchanged on the
$Y$ side), and then \eqref{R:eq:block} with $v=n+4t$, $4c=2+4\lambda$ and
$4B_0=4D_1+2S_1$,
\[
 S_{2n}(2v)-S_1\le4D_1+(1+4\lambda)(S_n(t)-S_1)+S_n(t)-S_n(v).
\]
Start with $t_1=1$. Given $t_n$, consider the $100$ scales
$t^{(0)}=t_n$, $t^{(j+1)}=n+4t^{(j)}$. Since $S_n$ does not increase and
$S_n(t)\ge\HH(\pi U)+\HH(\pi V_0)\ge S_1$, one step has
$S_n(t^{(j)})-S_n(t^{(j+1)})\le(S_n(t_n)-S_1)/100$; set $t_{2n}=2t^{(j+1)}$ for
that $j$. As $t^{(j)}\le4^j(t_n+n)$, we get $t_n\le n^{O(1)}$. With
$e_n=S_n(t_n)-S_1$ we have $e_1=0$ and $e_{2n}\le4D_1+1.014\,e_n$, and
$1.014<2^{1/10}$, so $e_n\ll L_1n^{1/10}$ for dyadic $n$. Since
$q_{t_n}(V_0)\ge\HH(Y)$,
\begin{equation}\label{R:eq:slowrecord}
           q_{t_n}(U)\le\HH(X)+CL_1n^{1/10}.
\end{equation}

\subsection{Packing}
We use Pinsker's inequality in the form: for laws $P,Q$ on a finite set,
$\max_{\cE}|P(\cE)-Q(\cE)|\le\sqrt{(\ln2/2)\KL(P\Vert Q)}$, with $\KL$ in bits.
To prove it, let $\cE=\{P>Q\}$, $p=P(\cE)$ and $q=Q(\cE)\le p$; by data processing
$\KL(P\Vert Q)\ge k(q)\defeq p\log\frac pq+(1-p)\log\frac{1-p}{1-q}$, and
$g(q)=k(q)-\frac2{\ln2}(p-q)^2$ satisfies $g(p)=0$ and
$g'(q)=\frac{q-p}{\ln2}\big(\frac1{q(1-q)}-4\big)\le0$ for $q\le p$.

\begin{lemma}[Packing]\label{R:lem:packing}
Let $P$ be a record of a random variable $T$ at scale $t$, and let $\pi T$ be a
function of $T$ determined by $P$. If $\MI(T;P\mid\pi T)\le b$, there is a set
$\cB$ of $T$-mass at least $1/2$ such that in each fibre of $\pi$, any points of
$\cB$ pairwise more than $t$ apart number at most $2^{2b}$.
\end{lemma}

\begin{proof}
$\MI(T;P\mid\pi T)$ is the mean of $\KL(\mathcal L(P\mid T)\Vert\mathcal L(P\mid\pi T))$.
Let $\cB$ be the set where this is at most $2b$. Since $\KL(P_1\Vert
P_2)\ge\log(1/P_2(\supp P_1))$, the possible records at a point of $\cB$ have
probability at least $2^{-2b}$ in the law of $P$ given the fibre. Two points
of $\cB$ more than $t$ apart cannot share a record, so their sets of records
are disjoint.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{R:prop:metric}]
For dyadic $n\ge2$ let $P$ be an optimal record of $U$ at scale $t_n$, generated
from $U$ by a kernel, so that $P$ depends on the inputs only through $U$. For
independent inputs $\MI(X_i;P)\le\MI(X_i;P\mid X_{<i})$, these terms sum to
$\MI(U;P)=q_{t_n}(U)$, and the last is $\HH(X)$, so
$\sum_{i<n}\MI(X_i;P)\le CL_1n^{1/10}$ by \eqref{R:eq:slowrecord}. Exactly $n/2$
positions $i<n$ have $\epsilon_i=+1$; choose one with
$\MI(X_i;P)\le2CL_1n^{-9/10}$. By Markov's and Pinsker's inequalities there is
$S\subseteq A$ of $X$-mass at least $1/2$ such that for $x\in S$ the law of $P$
given $X_i=x$ is within total variation $O(\sqrt{L_1}n^{-9/20})$ of the law of
$P$. Since $\HH(X)\le1+\frac12\log|S|+\frac12\log N$ and $\HH(X)\ge\log
N-1001L_1$, we get $|S|\ge N/K^{O(1)}$, uniformly in $n$.

\emph{Couplings.} Let $x,y\in S$. Couple $P$ given $X_i=x$ with $P$ given
$X_i=y$ so that they differ with probability at most $\eps=C\sqrt{L_1}n^{-9/20}$,
and draw the corresponding sums $U^x,U^y$ from their conditional laws. When the
records agree, $\rho(U^x,U^y)\le t_n$. Now $U^x-\hat x$ and $U^y-\hat y$ both
have the law of $U-\hat X_i$, so adding one fresh copy of $\hat X_i$ to both
gives two copies of $U$ whose difference is
$U^x-U^y-(\hat x-\hat y)$. Hence $U+(\hat x-\hat y)$ can be coupled with a copy of
$U$ within distance $t_n$ outside probability $\eps$. Couplings compose by gluing
along the common variable, with distances and failure probabilities adding.

\emph{Selection.} Let $W$ be the vertical coordinate of $U$. The record $P$
determines $\pi U$, so $\MI(W;P)=q_{t_n}(U)-\HH(\pi U\mid W)$. Given all the
vertical inputs, the horizontal inputs are independent, so
$\HH(\pi U\mid W)\ge\HH(\pi X_1\mid F(X_1))\ge\HH(X)-\log M$. Therefore
$\MI(W;P)\le b\defeq\log M+CL_1n^{1/10}$, and Lemma~\ref{R:lem:packing} with trivial
$\pi$ gives a set $\cB$ of $W$-mass at least $1/2$ in which points pairwise
more than $t_n$ apart number at most $2^{2b}$.

Fix $x_0\in S$, let $m=\lceil C_0(1+L_1+\log M)^3\rceil$ with $C_0$ large, and take
$n$ dyadic with $m^5\le n<2m^5$. Select points $x_1,x_2,\ldots\in S$ greedily so
that all subset sums of the selected $v_j=F(x_j)-F(x_0)$ are pairwise more than
$(2m+1)t_n$ apart. Suppose $m$ points were selected. For each subset sum $v$,
composing at most $m$ couplings shows that $W+v$ lies within $mt_n$ of $\cB$ with
probability at least $1/2-m\eps\ge1/4$, as $m\eps\le C\sqrt{L_1}m^{-5/4}$ is small.
Hence for some value $w$ of $W$ at least $2^m/4$ subset sums $v$ have
$w+v$ within $mt_n$ of $\cB$, and the points of $\cB$ so reached are pairwise
more than $t_n$ apart. Thus $m-2\le2b\le2\log M+4CL_1m^{1/2}$, which is false
for $C_0$ large. So the selection stops at some $q<m$. If $x\in S$ and
$v=F(x)-F(x_0)$, then adding $v$ creates two subset sums within $(2m+1)t_n$;
two sums that both contain $v$, or both omit it, are far apart, so $v$ lies
within $(2m+1)t_n$ of $\sum_{j\in J}v_j-\sum_{j\in I}v_j$ for some disjoint
$I,J$. In the original metric the distance is at most $32(2m+1)t_nr$, and
$t_n\le n^{O(1)}\le m^{O(1)}$. The partition is the one fixed at the start,
restricted to $S$.
\end{proof}

\begin{corollary}[Three-term version]\label{R:cor:mixedmetric}
Suppose that for a fixed $s\in X$ at least $\beta N^2$ pairs $(a,b)$ satisfy
$\norm{F(a)+G(b)+J(s-a-b)}\le r$, the arguments lying in the domains of three
partial maps into $\cW$. Then Proposition~\ref{R:prop:metric} applies to $F$ on the
set of first coordinates, with $K=\max(2,\beta^{-4})$ and radius $4r$.
\end{corollary}

\begin{proof}
If $(a,b)$ and $(a',b)$ are successes, then $\norm{F(a)-F(a')+J(c)-J(c')}\le2r$
with $c=s-a-b$, $c'=s-a'-b$ and $c-c'=a'-a$. There are at least $\beta^2N^3$ such
triples $(b,a,a')$, and by Cauchy--Schwarz at least $\beta^4N^4$ pairs of triples
share their pair $(c,c')$. Two such triples give
$\norm{F(a_1)-F(a'_1)-F(a_2)+F(a'_2)}\le4r$ with $a_1-a'_1=a_2-a'_2$, and each
quadruple arises at most $N$ times.
\end{proof}

\subsection{Boxes, costs and an exactly regular lift}\label{R:sec:boxes}
For the rest of the paper we fix the following language for heights. The
\emph{height} of a rational number $a/b$ in lowest terms is $\max(|a|,b)$, and
its \emph{bit length} is the logarithm of its height. For a finite list
$W=(w_1,\ldots,w_\ell)$ in a rational vector space $V$ and $\beta\ge1$, the
\emph{box}
\[
 [W]_\beta=\Big\{\sum_{i=1}^\ell c_iw_i:\ c_i\in\Q\text{ of bit length at most }\beta\Big\}
\]
allows a different denominator at every point. The \emph{integral box} with
side $N$ is $\langle W\rangle_N=\{\sum_in_iw_i:n_i\in\Z,|n_i|\le N\}$. For a cost
$\cost$ as in \eqref{R:eq:cost} we write $\Ball_R=\{\cost\le R\}$ and call
\[
 \cA(W,\beta,R)=[W]_\beta+\Ball_R
\]
an \emph{allowance}. For tuples, $V^d$ carries the cost
$\cost_d(v)=\max_i\cost(v_i)$ and the list $W^{(d)}$ consisting of $W$ placed in
each coordinate; then $\cA_{V^d}(W^{(d)},\beta,R)=\cA(W,\beta,R)^d$. The
following closure property is used constantly.

\begin{lemma}\label{R:lem:closure}
If $v_1,\ldots,v_n\in\cA(W,\beta,R)$ and $\lambda_1,\ldots,\lambda_n$ are rationals
of bit length at most $\gamma$, then
$\sum_i\lambda_iv_i\in\cA(W,n(\beta+\gamma)+\log n,nR)$. Also
$\cA(W,\beta,R)+\cA(W',\beta,R)\subseteq\cA((W,W'),\beta,2R)$.
\end{lemma}

\begin{proof}
Write $v_i=\sum_jc_{ij}w_j+\rho_i$ with $\cost(\rho_i)\le R$. Each $\lambda_ic_{ij}$
has height at most $2^{\beta+\gamma}$, and a sum of $n$ rationals of height at
most $2^h$ has height at most $n2^{nh}$. By subadditivity and scalar invariance,
$\cost(\sum_i\lambda_i\rho_i)\le\sum_{\lambda_i\ne0}\cost(\rho_i)\le nR$.
\end{proof}

Scalar invariance is what makes the cost of a rational combination depend
only on the number of distinct error vectors involved, and not on the sizes of
the coefficients. This is why every argument below collects coefficients of
each distinct error vector before estimating costs.

\begin{lemma}[Exactly regular lift]\label{R:lem:regular}
There is an absolute constant $C$ with the following property. Let $V$ be a
rational vector space with a cost $\cost$, let $\cA=\cA(W,\beta,R)$, and let
$F:\Omega\to V$ with $\Omega\subseteq X$ and $|F(\Omega)|\le M$. Suppose at least
$N^3/K$ quadruples $(t,u,v,w)\in\Omega^4$ satisfy $t+u=v+w$ and
$F(t)+F(u)-F(v)-F(w)\in\cA$. Put $Q_1=2+\log(2MK)$. There are $S\subseteq\Omega$
with $|S|\ge N/K^C$, a list $U$ of $\ell\le Q_1^C$ vectors and a map
$Y:X\to\Z^\ell$ such that:
\begin{enumerate}
\item the entries of $Y$ have absolute value at most $2^{Q_1^C}$;
\item the set $\{Y(t)+Y(u)-Y(t+u):t,u\in X\}$ has at most $K^C$ elements;
\item $F(x)-U\,Y(x)\in\cA(W,Q_1^C\beta,Q_1^CR)$ for every $x\in S$;
\item each vector in $U$ is a rational combination of at most $Q_1^C$ values of
$F$ with coefficients of bit length at most $Q_1^C$.
\end{enumerate}
\end{lemma}

Here $UY(x)$ denotes $\sum_iY_i(x)u_i$. The point is that $Y$ is exactly regular
and short, so arbitrary linear maps may later be applied to it.

\begin{proof}
Apply Proposition~\ref{R:prop:metric} with the word metric of $\cA$ and $r=1$. It
gives $S_1\subseteq\Omega$ with $|S_1|\ge N/K^C$, $x_0\in S_1$ and actual differences
$v_1,\ldots,v_q$, $q\le Q_0\le Q_1^C$, such that for $x\in S_1$ the vector
$F(x)-F(x_0)$ is within $Q_0$ of a signed sum of the $v_i$ in the word metric. Put
$a=\lceil Q_0\rceil$ and $b_0=32+4a$. With $U_0=(F(x_0),v_1,\ldots,v_q)$ and
$z(x)\in\{-1,0,1\}^{q+1}$ with first entry $1$, Lemma~\ref{R:lem:closure} gives
\[
 F(x)-U_0z(x)\in a\cA\subseteq\cA(W,\beta_1,R_1),\qquad
 \beta_1=a\beta+\log a,\quad R_1=aR\qquad(x\in S_1).
\]
For two pairs $(x,y),(x',y')$ in one class of the partition, the vector
$F(x)-F(y)-F(x')+F(y')$ lies in $32\cA$, so
$\delta=z(x)-z(y)-z(x')+z(y')\in\Z^{q+1}$ satisfies
$U_0\delta\in b_0\cA\subseteq\cA(W,\beta_2,R_2)$ with $\beta_2=b_0\beta+\log b_0$ and
$R_2=b_0R$.

Let $\Sigma$ be the rational span of all such $\delta$, of dimension $s$, and choose a
basis $\delta_1,\ldots,\delta_s$ among them. If $s=0$ put $\pi=\id$ and $\sigma=\id$.
Otherwise, after permuting coordinates, write the matrix with columns $\delta_k$ as
$\binom{A_0}{B_0}$ with $A_0$ an invertible $s\times s$ integer matrix, and let
$\Delta=\det A_0$. Its entries are at most $4$ in absolute value, so by Hadamard's
inequality $\Delta$ and the entries of $\mathrm{adj}(A_0)$ have $O(s\log(2s))$
bits. Writing vectors as $(u,v)$ with $u\in\Q^s$, put
\[
 \pi(u,v)=\Delta v-B_0\,\mathrm{adj}(A_0)u,\qquad \sigma(t)=(0,t/\Delta).
\]
Then $\pi$ is an integer matrix with kernel exactly $\Sigma$, $\pi\sigma=\id$, and
$(1-\sigma\pi)(u,v)=\sum_k\mu_k\delta_k$ with $\mu=A_0^{-1}u$. For $u$ with entries in
$\{-1,0,1\}$ the $\mu_k$ have $O(s\log(2s))$ bits, so
$U_0(1-\sigma\pi)z(x)\in\cA(W,s(\beta_2+O(s\log2s))+\log s,sR_2)$ by
Lemma~\ref{R:lem:closure}. Hence, with $U=U_0\sigma$,
\[
 F(x)\in U\,\pi z(x)+\cA\big(W,Q_1^{O(1)}\beta,(a+sb_0)R\big)\qquad(x\in S_1),
\]
and $a+sb_0\le Q_1^{O(1)}$. Each vector of $U$ is a column of $U_0$ divided by
$\Delta$, hence a combination of at most two values of $F$, and $\pi z(x)$ has integer
entries of $O(s\log(2s))$ bits.

Within a class, $\pi z(x)-\pi z(y)=\pi z(x')-\pi z(y')$. So the graph
$\Gamma=\{(x,\pi z(x)):x\in S_1\}$ satisfies $|\Gamma-\Gamma|\le K^CN\le K^{2C}|\Gamma|$,
and by Cauchy--Schwarz it has at least $|\Gamma|^4/|\Gamma-\Gamma|\ge N^3/K^{O(1)}$ exact
additive quadruples. Lemma~\ref{R:lem:extension} with $\cD=\{0\}$ gives $S\subseteq S_1$
with $|S|\ge N/K^{O(1)}$ and a total map $Y$ equal to $\pi z$ on $S$, whose values are
signed sums of three values of $\pi z$ and whose additive defects take at most
$K^{O(1)}$ values.
\end{proof}

\section{A rational network lemma}\label{R:sec:network}

\emph{What this section proves.} Lemma~\ref{R:lem:network}: if at every pair of
points of a group three local lists satisfy linear relations up to an
allowance, then outside a twentieth of the pairs every term of every relation
lies in one box built from a short number of the local lists. \emph{Why we need
it.} It produces the common input in the return theorem with bounded
coefficients (Section~\ref{R:sec:heightreturn}). \emph{Source.} The companion
\cite{PrivU4} proves an integral version with lattices; we need costs that do
not grow with the coefficients, so we use rational spans and charge each
distinct relation only once.

\begin{lemma}[Rational network]\label{R:lem:network}
There is an absolute constant $C$ with the following property. Let $H$ be a
finite abelian group of order $N$, $V$ a rational vector space with a cost
$\cost$, and $\cA=\cA(W,\beta,R)$ an allowance. For each $v\in H$ let $U_v$ be a
list of $d\ge1$ vectors of $V$. For each ordered pair $(x,y)\in H^2$ let
$\cR(x,y)$ be a finite set of triples $(u,v,w)$ of vectors in $\Q^d$ whose
entries have bit length at most $b\ge1$, such that
\[
              U_xu+U_yv+U_{x+y}w\in\cA\qquad((u,v,w)\in\cR(x,y)).
\]
Call $U_xu$, $U_yv$ and $U_{x+y}w$ the terms of the relation, and suppose that
all relations together have at most $T\ge1$ distinct terms. Put
$Q_2=2+d+b+\log T$. There is a list $Z$, the concatenation of $W$ and at most
$Q_2^C$ of the lists $U_v$, such that outside a set of at most $N^2/20$ pairs
$(x,y)$ every term of every relation in $\cR(x,y)$ lies in
$\cA(Z,Q_2^C\beta,Q_2^CR)$.
\end{lemma}

\begin{proof}
\emph{Step 1: occurrences and cleared relations.} An \emph{occurrence} at a vertex
$z$ is a relation at a pair $(x,y)$ together with one of its three slots whose
vertex ($x$, $y$ or $x+y$) is $z$; its coefficient is the corresponding vector, and
its term is the corresponding original vector $U_zu$, $U_zv$ or $U_zw$. Terms are
always these original vectors. For a relation $\varrho$ let $\lambda_\varrho\ge1$ be the
least common denominator of its $3d$ coefficients, which has at most $3db$ bits.
Then $\lambda_\varrho\varrho$ has integer coefficients with entries of at most
$B\defeq4db$ bits, and its error $\lambda_\varrho\eps_\varrho$ lies in
$\cA(W,\beta+3db,R)$, by Lemma~\ref{R:lem:closure} and scalar invariance. Scaling
does not change spans of coefficients.

\emph{Step 2: pruning.} Let $S_z$ be the span of the coefficients of all
occurrences at $z$. Put $\gamma=1/(80(d+1))$. While some vertex $z$ admits a set of
at most $\gamma N$ pairs incident to it whose deletion strictly decreases $S_z$,
delete these pairs with all their relations. Each $S_z$ only decreases, so each
vertex causes at most $d$ deletions, and fewer than $N^2/80$ pairs are deleted.
Afterwards, for every vertex $z$ and every proper subspace $S'\subsetneq S_z$, more
than $\gamma N$ incident pairs carry an occurrence at $z$ with coefficient outside
$S'$. A vertex $z$ has $N$ incident pairs in each of the three slots, namely $(z,y)$,
$(x,z)$ and $(x,z-x)$, so in one slot more than $\gamma N/3$ of them escape $S'$.

\emph{Step 3: sampling.} Let $\ell=\lceil\log(10^5T)\rceil$ and
$m=\lceil10^5\gamma^{-2}(d+\ell+1)^2\rceil$, and choose independent uniform
$a_1,\ldots,a_\ell,b_1,\ldots,b_m\in H$. Retain the lists at the points $b_i$ and
$\pm(a_k+b_i-b_j)$ for all $k,i,j$, and let $Z$ be the concatenation of these
$m+2\ell m^2$ lists and $W$. For $I\subseteq\{1,\ldots,\ell\}$ put $n_I=\sum_{k\in
I}a_k$. A \emph{node} is a pair $\nu=(I,i)$ with $i\le m$; its point is
$z_\nu=n_I+b_i$. Nodes are indexed objects: different nodes may have the same
point, and all choices below are made per node. For a node with $I\ne\emptyset$ let
$k=\max I$, $a=a_k$ and $n=n_I$; for $j\ne i$ put
\[
     x_j=n-a+b_j,\qquad y_j=a+b_i-b_j,\qquad x_j+y_j=z_\nu,
\]
and inspect the three pairs $(x_j,y_j)$, $(z_\nu,-y_j)$ and $(-y_j,z_\nu)$, which
contain $z_\nu$ in the slots $x+y$, $x$ and $y$, and whose other vertices are $x_j$,
the point of the \emph{lower node} $(I\setminus\{k\},j)$, and $\pm y_j$. Given $b_i$
and the directions, these batches are independent over $j$, and in each slot the
partner of $z_\nu$ is uniform. Hence, while the span of the inspected coefficients
at $z_\nu$ is a proper subspace of $S_{z_\nu}$, the next batch enlarges it with
probability greater than $\gamma/3$. The number of enlargements dominates a binomial
variable with parameters $m-1$ and $\gamma/3$ until $S_{z_\nu}$ is reached, and $d$
enlargements suffice. For a binomial variable $X$ with mean $\mu$, $\E2^{-X}\le
e^{-\mu/2}$, so Markov's inequality gives
$\PP(X\le\mu/2)\le e^{-\mu(1-\ln2)/2}\le e^{-\mu/7}$. As $\mu=(m-1)\gamma/3\ge2d$, the
probability that $S_{z_\nu}$ is not reached is at most $\exp(-(m-1)\gamma/21)$, and a
union bound over the $2^\ell m$ nodes shows that all these \emph{propagation tests}
succeed with probability above $0.99$.

\emph{Step 4: propagation.} Suppose the tests succeed. For each node $\nu=(I,i)$ with
$I\ne\emptyset$ choose at most $d$ inspected occurrences at $z_\nu$, the
\emph{witnesses} of $\nu$, whose cleared integer coefficients $c_1,\ldots,c_{d'}$ form
a basis of $S_{z_\nu}$, and a nonsingular $d'\times d'$ minor of $(c_1,\ldots,c_{d'})$
with determinant $\Delta_\nu$. A node with $I=\emptyset$, or with $S_{z_\nu}=0$, has no
witnesses, and we put $\Delta_\nu=1$ (the empty minor). Put $h=d(B+\log(2d))$, so that $|\Delta_\nu|\le2^h$. At a nonterminal node with witnesses,
for an integral $u\in S_{z_\nu}$ with entries of absolute value at most $2^B$
Cramer's rule gives $\Delta_\nu u=\sum_k\nu_kc_k$ with integers $|\nu_k|\le2^h$.
The \emph{chain} of $\nu$ consists of $\nu$ and the nodes
$(I_t,j)$, $t\ge1$, $j\le m$, where $I_t$ is $I$ with its $t$ largest elements removed;
it has at most $1+m\ell$ nodes, and every lower node of a node in the chain is in the
chain. Let $D_\nu$ be the product of the determinants of the nodes of the chain;
it has at most $(1+m\ell)h$ bits.

We claim: for every node $\nu=(I,i)$ and every integral $u\in S_{z_\nu}$ with entries
of absolute value at most $2^B$,
\[
 U_{z_\nu}u=Zg+\sum_\varrho\kappa_\varrho\,\lambda_\varrho\eps_\varrho ,
\]
where $\varrho$ runs over the witnesses of the nodes in the chain of $\nu$, and the
entries of $g$ and the $\kappa_\varrho$ are rationals with denominators dividing
$D_\nu$ and absolute values at most $L_{|I|}$, where
\[
 L_0=2^B,\qquad L_t=d2^h(1+2^B+L_{t-1}).
\]
For $I=\emptyset$ the list at $z_\nu=b_i$ is retained, so $g$ is $u$ placed in its
block. For $I\ne\emptyset$, each cleared witness relation expresses $U_{z_\nu}c_k$ as its
error $\lambda_{\varrho_k}\eps_{\varrho_k}$ minus a term $U_{x}u_k$ at the point of a lower
node and a term $U_yv_k$ at a retained point, with integral $u_k,v_k$ of entries at
most $2^B$ in absolute value, and $u_k\in S_x$. Hence
\[
 U_{z_\nu}u=\frac1{\Delta_\nu}\sum_k\nu_k\big(\lambda_{\varrho_k}\eps_{\varrho_k}-U_xu_k-U_yv_k\big),
\]
and the induction hypothesis applied to $U_xu_k$ gives the claim, with the stated
recursion for the bounds, since $|\Delta_\nu|\ge1$. Thus $\log L_t=O((t+1)h)$, and every
coefficient is an integer over $D_\nu$ of at most $O(m\ell h)$ bits.

Every term at $z_\nu$ is $U_{z_\nu}c$ with $c=\tilde c/\lambda$ for an integral $\tilde c$
with entries of at most $B$ bits and an integer $1\le\lambda\le2^{3db}$. Dividing the
expansion of $U_{z_\nu}\tilde c$ by $\lambda$ adds at most $3db$ bits and no radius. The
expansion involves at most $d(1+m\ell)$ distinct errors, and we collect the
coefficient of each before estimating costs. Lemma~\ref{R:lem:closure} therefore puts
every term at a node in $\cA(Z,O(dm\ell(\beta+m\ell h)),O(dm\ell)R)$. With
$Q_2=2+d+b+\log T$ we have $B,h,\ell,m\le Q_2^{O(1)}$; explicitly the bit bound is
$O(Q_2^{14}\beta)$, the radius $O(Q_2^6R)$ and the number of retained lists
$O(Q_2^9)$.

\emph{Step 5: hitting.} For an original term value $v\in V$ let $D_v$ be the set of
vertices at which $v$ occurs as a term after pruning, and $p_v=|D_v|/N$; there are at
most $T$ such values, and those with $p_v=0$ play no role below. For distinct $I,I'$ the points $z_{(I,1)}$ and $z_{(I',1)}$ are
independent and uniform, since some $a_k$ occurs in exactly one of them. By the
second moment method a set $D_v$ with $p_v>0$ is missed by all $2^\ell$ points
$z_{(I,1)}$ with probability at most $(2^\ell p_v)^{-1}$, so the expected total density
$\sum_{v:\,p_v>0}p_v\PP(D_v\text{ missed})$ of the missed sets is at most
$T2^{-\ell}\le10^{-5}$. With probability above $0.98$ the
propagation tests succeed and the missed sets have total density below $10^{-3}$;
fix such a sample. Delete the at most $3N^2/1000$ pairs having a vertex in a missed
set. Every remaining term $v$ occurs at a vertex of a set $D_v$ that is not missed,
hence also as a term at the point of some node $(I,1)$, where Step~4 applies. In
total fewer than $N^2/80+3N^2/1000<N^2/20$ pairs were deleted.
\end{proof}

\section{Denominators from pairwise independence}\label{R:sec:denominators}

\emph{What this section proves.} If integer alternating sums are known on a
dense family of cubes, then one integer of short bit length clears the
denominators of the labels at a prescribed vertex of a dense subfamily.
\emph{Why we need it.} It converts the rational boxes produced by the return
theorem into integral ones (Section~\ref{R:sec:metriccubes}). The only property of
cubes used is that the base and any other vertex of a uniform cube are
independent and uniform.

\begin{lemma}[Lists at one vertex]\label{R:lem:denominators}
Let $k\ge1$, $m=2^k-1$, and let $\cE$ be a set of $k$-cubes of $H$ of density
$\delta>0$. Fix a vertex position $\omega_0$. Suppose each point $x\in H$
carries a list $\Lambda(x)$ of at most $\ell\ge1$ symbols, and that for every
cube in $\cE$ every symbol in the list at position $\omega_0$ also occurs in the
list at some other position. Then there are a set $\Sigma$ of at most
$\ell(2m\ell)^{2m}$ symbols and a subfamily $\cE'\subseteq\cE$ of density at least
$\delta^{2m+2}/2$ such that the list at position $\omega_0$ of every cube in $\cE'$
is contained in $\Sigma$.
\end{lemma}

\begin{proof}
Write $X_\omega$ for the vertex at position $\omega$ of a uniform cube. For
$\omega\ne\omega_0$ the pair $(X_{\omega_0},X_\omega)$ is uniform on $H^2$, since
$X_\omega-X_{\omega_0}$ is a signed sum of steps with some coefficient $\pm1$. For
nonempty sets $A_\omega\subseteq H$ of densities $p_\omega$ let
$q(A)=\PP(\text{cube}\in\cE,\ X_\omega\in A_\omega\ \forall\omega)$. Then
$q(A)\le p_{\omega_0}p_\omega$ for every $\omega\ne\omega_0$, so
$q(A)\le p_{\omega_0}\prod_{\omega\ne\omega_0}p_\omega^{1/m}$. Put
$\theta=(2m+1)/(2m+2)$ and choose a tuple $A^*$ maximizing
\[
 \Phi(A)=q(A)\Big/\Big(p_{\omega_0}^{\theta}\prod_{\omega\ne\omega_0}p_\omega^{\theta/m}\Big).
\]
Then $\Phi(A^*)\ge\Phi(H,\ldots,H)=\delta$ and $\Phi(A)\le q(A)^{1-\theta}$, so
$q^*=q(A^*)\ge\delta^{1/(1-\theta)}=\delta^{2m+2}$.

For a symbol $v$ let $a_v$ be the relative density in $A^*_{\omega_0}$ of the
points whose list contains $v$, and $b_{\omega v}$ the same in $A^*_\omega$.
Shrinking the two sets to these points and using maximality of $\Phi$, the
probability under the conditioned event that $v$ occurs at both positions
$\omega_0$ and $\omega$ is at most $a_v^\theta b_{\omega v}^{\theta/m}$. Let
$\tau=(2m\ell)^{-2m}$. Since $\theta=(1-\theta/m)+1/(2m)$, H\"older's inequality and
$\sum_va_v,\sum_vb_{\omega v}\le\ell$ give
\[
 \sum_{\omega\ne\omega_0}\sum_{v:\,a_v<\tau}a_v^\theta b_{\omega v}^{\theta/m}
 \le\tau^{1/(2m)}\sum_{\omega\ne\omega_0}\sum_va_v^{1-\theta/m}b_{\omega v}^{\theta/m}
 \le\tau^{1/(2m)}m\ell=\tfrac12 .
\]
By the hypothesis, the left side bounds the conditional probability that the list at
$\omega_0$ contains a symbol with $a_v<\tau$. Let $\Sigma=\{v:a_v\ge\tau\}$, which has at
most $\ell/\tau$ elements, and let $\cE'$ be the conditioned event intersected with
the event that the list at $\omega_0$ lies in $\Sigma$.
\end{proof}

\begin{corollary}[Common denominators]\label{R:cor:denominators}
Let $\cE$ be a set of $k$-cubes of density $\delta$ and let $\zeta$ be a map into
$\Q^n$ defined at all vertices of cubes in $\cE$, with entries of bit length at
most $b$, such that $\partial\zeta(c)\in\Z^n$ for every $c\in\cE$. There are an
integer $D\ge1$ with $\log D\le(2^{k+1}nb)^{2^{k+1}+2}$ and a subfamily
$\cE'\subseteq\cE$ of density at least $(\delta/2)^{(2^{k+1})^{2^k}}$ such that
$D\zeta(x)\in\Z^n$ at every vertex $x$ of every cube in $\cE'$. If this is only
required at one prescribed position, the density bound improves to
$\delta^{2^{k+1}}/2$.
\end{corollary}

\begin{proof}
Let $\Lambda(x)$ be the set of prime powers $p^e$, $e\ge1$, dividing the least
common denominator of the entries of $\zeta(x)$. That denominator is at most
$2^{nb}$, so the list has at most $\ell=\lfloor nb\rfloor$ elements. If $n=0$ or $b<1$, every entry has denominator one, so take $D=1$
and $\cE'=\cE$. Otherwise $\ell\ge1$. If $p^e$ lies in the list at a vertex $x$ of a cube in $\cE$, some
entry of $\zeta(x)$ has $p$-adic valuation at most $-e$. If no other vertex had
$p^e$ in its list, the corresponding entries there would have valuation at least
$1-e$, and the alternating sum would have valuation at most $-e$, contradicting
integrality. So Lemma~\ref{R:lem:denominators} applies at any position. Apply it
successively at all $2^k$ positions, each time to the event produced at the
previous step, and let $D$ be the least common multiple of all symbols in the
resulting sets $\Sigma$. Each symbol is a prime power at most $2^{nb}$, and there
are at most $2^k\ell(2m\ell)^{2m}\le(2^{k+1}nb)^{2^{k+1}+2}/(nb)$ symbols. If all
prime powers $p^e$ dividing the least common denominator of $\zeta(x)$ lie in
these sets, that denominator divides $D$. Points that are not vertices of cubes
in $\cE$ carry the empty list. Each application replaces the density $\delta_i$ by
at least $\delta_i^{2^{k+1}}/2$; by induction $\delta_i\ge(\delta/2)^{(2^{k+1})^i}$,
since $\delta_1\ge(\delta/2)^{2^{k+1}}2^{2^{k+1}-1}$ and the surplus factor stays at
least $2$.
\end{proof}

\section{The ordered calculus}\label{R:sec:calculus}

\emph{What this section does.} It defines the error classes and regular classes
used in every return theorem, and proves the elementary rules for them:
closure, dummy arguments, translation, vanishing and tag collisions.
\emph{Why.} These classes are the right notion of ``linear up to few
values'' for functions of several variables, where the small set of values
in one variable may depend arbitrarily on the earlier variables.

\subsection{Conventions}\label{R:sec:calcconv}
Throughout Sections~\ref{R:sec:calculus}--\ref{R:sec:metriccubes} a bounded number of
\emph{structural integers} is fixed: the number of variables of the tables
under consideration, and later the order $k$. Every lemma has the form
explained in Section~\ref{R:sec:conventions}: hypotheses with tag bounds $J\le K^c$
and densities $\sigma\ge K^{-c}$ give conclusions with $J'\le K^{C}$ and
$\sigma'\ge K^{-C}$, where $C$ depends only on the structural integers and $c$.
In each statement we write the dependence in the form $J'\le(J/\sigma)^{C}$.

The scalars $\Bbbk$ are $\R$ or $\Q$. Values lie in vector spaces over $\Bbbk$,
possibly infinite dimensional; only the finite spans of the values of a table
matter. For a set $X$ and a vector space $V$ we write $V^X$ for the space of
functions $X\to V$.

\begin{convention}[Allowances]\label{R:conv:allow}
An \emph{allowance} for a vector space $V$ is a symmetric set $\cP\subseteq V$
containing $0$ from one of two families.
\begin{enumerate}
\item[(R)] $\cP=\{0\}$. This is the only case used for Theorem~\ref{R:thm:main}.
\item[(H)] $V$ is a rational vector space with a cost as in \eqref{R:eq:cost}, and
$\cP=\cA(W,\beta,R)$ as in Section~\ref{R:sec:boxes}, with $\beta\ge1$.
\end{enumerate}
An \emph{enlargement} of $\cA(W,\beta,R)$ is any $\cA(W,\beta',R')$ with
$\beta'\le(2\beta)^C$ and $R'\le(2\beta)^CR$, where $C$ depends only on the
structural integers; the only enlargement of $\{0\}$ is $\{0\}$. For tuples in $V^d$
the allowance is $\cP^d$, taken coordinatewise, and for functions $X\to V$ it
is $\cP^X$, taken pointwise. In family (H) we require all \emph{bottom inputs}
$Y$ of split tables (Definition~\ref{R:def:split}) to take values in $\Q^a$ with
$a\le\beta$ and entries of bit length at most $\beta$; the values of $Y$ need not span
$\Q^a$. Thus $\beta$ is also the budget for the bottom inputs, and it must be tracked
when inputs are concatenated (Lemma~\ref{R:lem:closurerules}). Accordingly, in family
(H) a multiple $k\cP$ written as the allowance of a class, for an integer $k\ge1$,
stands for $\cA(W,k\beta+k-1,kR)$. It contains all sums of $k$
elements of $\cP$ by Lemma~\ref{R:lem:closure}, since $\log k\le k-1$, and
its budget admits the concatenation of $k$ bottom inputs. This convention
has $l(k\cP)=(lk)\cP$ for class allowances. An enlarged allowance need
not be the actual sumset of $k$ copies. When we need such a sumset
we specify the summands.
\end{convention}

By Lemma~\ref{R:lem:closure}, in family (H) the following sets lie in an
enlargement of $\cP$: sums of a bounded number of elements of $\cP$, and
combinations $\sum_{i\le a}c_iw_i$ with $w_i\in\cP$ and $c$ equal to $Y(x)$,
to $Y(x)-Y(x')$, or to the coordinate vector of $Y(x)$ in a basis of values of
$Y$, for a bottom input $Y$ (the last by Cramer's rule). We use these facts
without further comment, and we write $\cP^+$ for an unspecified enlargement of
$\cP$. A bounded number of enlargements is again an enlargement.

\subsection{Tags and regular chains}\label{R:sec:tags}
Let $Z_1,\ldots,Z_r$ be finite abelian groups, the variables of a \emph{chain};
we write $z=(z_1,\ldots,z_r)$, $z_{<j}=(z_1,\ldots,z_{j-1})$ and $z_{>j}$ similarly.

\begin{definition}[Tag errors]\label{R:def:tags}
Let $J\ge1$ and let $\cP$ be an allowance. A function $e$ on $Z_1\times\cdots\times
Z_r$ with values in $V$ is in $\Dc_r^J[\cP]$ if
\[
              e=e_1+\cdots+e_r+w,
\]
where $w(z)\in\cP$ for all $z$ and, for each $j$ and each fixed $z_{<j}$, the
functions $z_{>j}\mapsto e_j(z_{<j},z_j,z_{>j})$ take at most $J$ distinct values as
$z_j$ ranges over $Z_j$. For $r=0$, $\Dc_0^J[\cP]=\cP$. We write $\Dc_r^J$ for
$\Dc_r^J[\{0\}]$ and call its members \emph{pure}.
\end{definition}

Equivalently, $e\in\Dc_r^J[\cP]$ if there are a $J$-valued \emph{tag}
$\kappa:Z_1\to\{1,\ldots,J\}$, functions $g_1,\ldots,g_J$ of $z_{>1}$, and for each
$z_1$ an error $e_{z_1}\in\Dc_{r-1}^J[\cP]$, such that
$e(z_1,\cdot)=g_{\kappa(z_1)}+e_{z_1}$. The tag in the variable $z_j$ may depend on
all earlier variables, and its values are functions of all later ones. For
vector values the tags are \emph{joint}: one tag serves all coordinates.
This matters when $V$ is a space of functions, for instance $V=V_0^X$, where
the joint condition says that the tags do not depend on the argument $x$ of
the functions.

\begin{definition}[Regular chains]\label{R:def:regular}
$\Ac_0^J[\cP]$ consists of all constants. For $r\ge1$, $F\in\Ac_r^J[\cP]$ if each
slice $F_{z_1}=F(z_1,\cdot)$ lies in $\Ac_{r-1}^J[\cP]$ and there are functions
$G_1,\ldots,G_J$ of $z_{>1}$, the \emph{palette}, such that for all $a,b\in Z_1$
\[
 F_a+F_b-F_{a+b}-G_{i(a,b)}\in\Dc_{r-1}^J[\cP]\qquad\text{for some }i(a,b).
\]
\end{definition}

Thus $\Ac_1^J[\{0\}]$ consists of the maps with at most $J$ additive defect values,
and $\Dc_1^J$ of the maps with at most $J$ values. Replacing each $G_i$ by one
actual defect in its class changes $J$ to $J^2$ and $\cP$ to $2\cP$, so palettes
may be assumed to consist of bounded sums of slices.

\subsection{Split tables}\label{R:sec:split}
The return theorems concern tables with three kinds of variables: an ordered
\emph{prefix} $p=(p_1,\ldots,p_n)\in P_1\times\cdots\times P_n$, a distinguished
\emph{free variable} $x\in X$, and a chain $z\in Z_1\times\cdots\times Z_r$; all
of these are finite abelian groups. We call $(n,r)$ the \emph{type} and
$s=n+r+1$ the \emph{total}.

\begin{definition}[Split tables]\label{R:def:split}\label{R:def:classes}
Let $J\ge1$ and let $\cP$ be an allowance.
\begin{enumerate}
\item $\Ec_{0,r}^J[\cP]$ consists of the functions
\[
 e(x,z)=u_{l(x)}(z)+\delta(z)(x)+w(x,z),
\]
where $l:X\to\{1,\ldots,J\}$, the $u_\lambda$ are arbitrary functions of $z$,
$\delta\in\Dc_r^J(V^X)$ is a pure chain error with values in functions of $x$,
and $w(x,z)\in\cP$ for all $(x,z)$.
\item $\Bc_{0,r}^J[\cP]$ consists of the functions
\[
 F(x,z)=\ip{Y(x),C(z)}=\sum_{i=1}^aY_i(x)C_i(z),
\]
where the \emph{bottom input} $Y:X\to\Bbbk^a$ has at most $J$ additive defect values
$Y(x)+Y(x')-Y(x+x')$, and $C=(C_1,\ldots,C_a)\in\Ac_r^J[\cP^a]$ is a regular chain
with values in $V^a$. For $r=0$, $C$ is a constant vector.
\item For $n\ge1$, $\Ec_{n,r}^J[\cP]$ consists of the functions with
$e(p_1,\cdot)=g_{\kappa(p_1)}+e_{p_1}$, where $\kappa:P_1\to\{1,\ldots,J\}$, the
$g_\lambda$ are arbitrary functions of $(p_{>1},x,z)$, and $e_{p_1}\in\Ec_{n-1,r}^J[\cP]$.
\item For $n\ge1$, $\Bc_{n,r}^J[\cP]$ consists of the functions all of whose slices
$F_{p_1}$ lie in $\Bc_{n-1,r}^J[\cP]$ and for which there is a palette
$G_1,\ldots,G_J$ of functions of $(p_{>1},x,z)$ with
\[
 F_a+F_b-F_{a+b}-G_{i(a,b)}\in\Ec_{n-1,r}^J[\cP]\qquad(a,b\in P_1).
\]
\end{enumerate}
Members of $\Ec$ are \emph{errors}; members of $\Bc$ are \emph{split regular}.
\end{definition}

Unwinding the definition, $e\in\Ec_{n,r}^J[\cP]$ means
\[
 e=\sum_{j=1}^ne_j+e_x+\sum_{i=1}^re_{z_i}+w,
\]
with $w$ pointwise in $\cP$, where for each $p_{<j}$ the term $e_j$ takes at most
$J$ functions of $(p_{>j},x,z)$ as $p_j$ varies; for each $p$ the term $e_x$ takes at
most $J$ functions of $z$ as $x$ varies; and for each $(p,z_{<i})$ the term
$e_{z_i}$ takes at most $J$ functions of $(x,z_{>i})$ as $z_i$ varies. The tag of
$z_i$ may depend on $p$ and $z_{\le i}$ but \emph{not on $x$}, and the tag of $x$
may depend on $p$ and $x$ but not on $z$. We call this the \emph{independence of
the two axes}. The free variable is responsible only for its own tag; the
chain tags are joint over all values of $x$.

In family (R) the case $r=0$ is the ordinary chain case:
$\Bc_{n,0}^J=\Ac_{n+1}^J$ and $\Ec_{n,0}^J=\Dc_{n+1}^J$ in the variables
$(p_1,\ldots,p_n,x)$. Indeed $\Ec_{0,0}^J$ consists of the functions of $x$ with at
most $J$ values, and a function $F(x)=\ip{Y(x),C}$ has defects
$\ip{Y(x)+Y(x')-Y(x+x'),C}$, so $\Bc_{0,0}^J\subseteq\Ac_1^J$; conversely a map in
$\Ac_1^J$ is $\ip{Y,C}$ with $Y$ its coordinates in a basis of the span of its
values, which has the same defects up to an isomorphism. The recursions for
$n\ge1$ then coincide.

\begin{example}\label{R:ex:tags}
Let $u:(\Z/b\Z)^m\to\Z^m$ lift each coordinate to $\{0,\ldots,b-1\}$. The map $u$ is
in $\Ac_1^{2^m}$, since its defects are carry vectors in $\{0,b\}^m$, but not in
$\Dc_1^J$ for $J<b$. For $s\ge1$ the function
\[
 F_s(x_1,\ldots,x_s)=u(x_1)\otimes\cdots\otimes u(x_s),
\]
with values in $(\Q^m)^{\otimes s}\cong\Q^{m^s}$, is in $\Ac_s^{2^m}$: its defects in $x_1$
are the $2^m$ functions $c\otimes F_{s-1}(x_2,\ldots,x_s)$ with $c$ a carry vector, with
error zero, and its slices $u(x_1)\otimes F_{s-1}$ are linear images of $F_{s-1}$. We
claim that if $\phi$ is a nonzero linear form on $(\Q^m)^{\otimes s}$ and
$b>J^{2^{s-1}}$, then $\phi\circ F_s\notin\Dc_s^J$.

For $s=1$, choose $i$ with $\phi_i\ne0$; varying $x_i$ alone, $\phi\circ u$ takes at least
$b>J$ values. Let $s\ge2$ and suppose that $\phi\circ F_s(x_1,\cdot)=g_{\kappa(x_1)}+e_{x_1}$
with $\kappa$ taking at most $J$ values and $e_{x_1}\in\Dc_{s-1}^J$. If
$\kappa(x_1)=\kappa(x'_1)$, then
\[
 \phi\circ F_s(x_1,\cdot)-\phi\circ F_s(x'_1,\cdot)=e_{x_1}-e_{x'_1}\in\Dc_{s-1}^{J^2},
\]
and the left side is $\phi_w\circ F_{s-1}$ for the form $\phi_w(y)=\phi(w\otimes y)$ with
$w=u(x_1)-u(x'_1)$. As $b>(J^2)^{2^{s-2}}$, induction gives $\phi_w=0$. The map $w\mapsto\phi_w$ is
linear and nonzero, since $\phi\ne0$ and pure tensors span, so its kernel $N$ is a proper
subspace of $\Q^m$. Hence the lifts of each tag class of $x_1$ lie in one translate of
$N$, and so in an affine hyperplane, which contains at most $b^{m-1}$ points of
$\{0,\ldots,b-1\}^m$. Some tag class has at least $b^m/J>b^{m-1}$ points, a
contradiction.

Consequently $F_s\bmod W\in\Dc_s^J$ only for $W=(\Q^m)^{\otimes s}$, since a nonzero form
vanishing on $W$ would otherwise give $\phi\circ F_s\in\Dc_s^J$ by
Lemma~\ref{R:lem:closurerules}(1). Take $K=2^m$, so that $F_s\in\Ac_s^K$ and $L=m+1$. For
every $C$, once $b>K^{C2^{s-1}}$, every subspace $W$ with $F_s\bmod W\in\Dc_s^{K^C}$ has
dimension $m^s=(L-1)^s$. So the exponent $s$ in Theorem~\ref{R:thm:return} cannot be
lowered.
\end{example}

\subsection{Elementary rules}\label{R:sec:rules}
\begin{lemma}[Closure]\label{R:lem:closurerules}
Let $\cP,\cP'$ be allowances of the same family. In family (H) write
$\cP=\cA(W,\beta,R)$, $\cP'=\cA(W',\beta',R')$ and
$\cP\oplus\cP'=\cA(W\cup W',\beta+\beta'+1,R+R')$; in family (R) put
$\cP\oplus\cP'=\{0\}$.
\begin{enumerate}
\item If $T:V\to V'$ is linear and $T(\cP)\subseteq\cP'$, and in family (H) also
$\beta\le\beta'$, then $T$ maps each class with parameters $(J,\cP)$ into the
corresponding class with $(J,\cP')$. In family (R) every linear map qualifies.
\item The sum of a member of a class with parameters $(J,\cP)$ and one with
$(J',\cP')$ lies in the class with parameters $(JJ',\cP\oplus\cP')$. The same holds
for the pair of the two functions, with values in $V\oplus V'$, the lists $W$ and
$W'$ being placed in the two summands and the cost being the sum of the two costs.
\item If $F\in\Bc_{n,r}^J[\cP]$ and the first $j$ prefix variables are fixed,
the resulting table lies in $\Bc_{n-j,r}^J[\cP]$, and likewise for $\Ac$. For $\Ec$
and $\Dc$ this fails: a function of the later variables alone is a pure error, with
one first tag, but its slices are arbitrary. What holds for $e\in\Ec_{n,r}^J[\cP]$ is
the defining property that $e(p_1,\cdot)-g_{\kappa(p_1)}\in\Ec_{n-1,r}^J[\cP]$, the
slice after removal of its first-tag term; likewise for $\Dc$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The number of distinct values of a function can only drop under a linear
map, and tags remain tags; the bottom inputs do not change, so in family (H) they
stay within the budget $\beta'$. (2) For tags, pair the two tags. For regular
chains, induct on $r$: slices add, palettes are the sums $G_i+G'_{i'}$, and the
errors add; in family (H), $\cP+\cP'\subseteq\cP\oplus\cP'$ because a sum of two rationals of
bit lengths at most $\beta$ and $\beta'$ has bit length at most $\beta+\beta'+1$. For split
tables at the bottom, $\ip{Y,C}+\ip{Y',C'}=\ip{(Y,Y'),(C,C')}$, where $(Y,Y')$ has at
most $JJ'$ defect values and dimension $a+a'\le\beta+\beta'$, and $(C,C')$ is regular by
the case of chains. For the pair, $(\ip{Y,C},\ip{Y',C'})=\ip{(Y,Y'),(C\oplus0,0\oplus C')}$
in the same way. For prefixes induct on $n$. (3) For $\Bc$ and $\Ac$ the slices
belong to the classes by definition; the rest is the definition of $\Ec$ and $\Dc$.
\end{proof}

\begin{lemma}[Dummy arguments]\label{R:lem:dummy}
Let $F\in\Bc_{n,r}^J[\cP]$, $1\le j\le n$ and $p_j^0\in P_j$, and let $F^{(j)}$ be
the table obtained by substituting $p_j^0$ for $p_j$, regarded as a function of
all variables. Then $F^{(j)}\in\Bc_{n,r}^J[\cP]$. Every function that does not
depend on $p_j$ lies in $\Ec_{n,r}^1$. Consequently, for $p^0\in P$ the
\emph{mixed difference}
\[
 F^*=\prod_{j=1}^n(1-R_j)F=\sum_{S\subseteq\{1,\ldots,n\}}(-1)^{|S|}F^{S},
\]
where $R_j$ substitutes $p_j^0$ for $p_j$ and $F^S$ substitutes $p_S^0$, lies in
$\Bc_{n,r}^{J^{2^n}}[2^n\cP]$, and $F-F^*\in\Ec_{n,r}^1$ is pure.
\end{lemma}

\begin{proof}
At positions $i<j$ the defects of $F^{(j)}$ are those of $F$ with $p_j=p_j^0$, so
they lie in the substituted palette plus the substituted errors, which are
again errors. At position $j$ the slices of $F^{(j)}$ are all equal, so the
defect is the single function $F^{(j)}_{p_j^0}$, and the error is zero. At
positions $i>j$ the slices are slices of $F$. A function independent of $p_j$
is a term $e_j$ with one value for every $p_{<j}$. Each $F^S$ with $S\ne\emptyset$ is
independent of $p_{\min S}$, and $F^\emptyset=F$.
\end{proof}

\begin{lemma}[Bottom changes]\label{R:lem:bottom}
Let $G$ be a function of $(p,x,z)$ such that for every $p$ the bottom table
$G_p$ lies in $\Bc_{0,r}^J[\cP]\cap\Ec_{0,r}^J[\cP]$. Then
$G\in\Bc_{n,r}^{J^3}[3\cP]\cap\Ec_{n,r}^J[\cP]$, however $G_p$ depends on $p$.
\end{lemma}

\begin{proof}
$G$ is an error with no prefix tags. For regularity induct on $n$: the slices
have the same property, and a defect $G_a+G_b-G_{a+b}$ has bottom slices in
$\Ec_{0,r}^{J^3}[3\cP]$, hence is an error, with palette $\{0\}$.
\end{proof}

\begin{lemma}[Translation for tables]\label{R:lem:tabletranslation}
Let $F\in\Bc_{n,r}^J[\cP]$ with $n\ge1$, and suppose that for $p_1$ in a set of
density at least $\sigma$ in $P_1$ the slice $F_{p_1}$ lies in
$c+\Ec_{n-1,r}^J[\cP]$ for one function $c$. Then $F\in\Ec_{n,r}^{J'}[4\cP]$ with
$J'\le J^{4}/\sigma$. The same holds for $\Ac_r$ and $\Dc_r$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{R:lem:translation} in the variable $p_1$ with $\cD=\Ec^J_{n-1,r}[\cP]$.
It gives a list $\cL'$ of at most $J^2/\sigma$ functions with $F_{p_1}\in\cL'+4\cD$
for every $p_1$; the index in $\cL'$ is the first tag, and $4\cD\subseteq
\Ec_{n-1,r}^{J^4}[4\cP]$.
\end{proof}

\begin{lemma}[Vanishing]\label{R:lem:vanishing}
Let $J\ge2$. If $F\in\Ac_r^J[\cP]$ and $F(z)\in\cP$ for all $z$ in a set of
density at least $\sigma$, then $F\in\Dc_r^{J'}[4^r\cP]$ with $J'\le(J/\sigma)^{C_r}$,
where $C_r$ depends only on $r$.
\end{lemma}

\begin{proof}
For $r=0$ the set is nonempty and $F\in\cP$. For $r\ge1$, the set of $z_1$ whose
fibre has density at least $\sigma/2$ has density at least $\sigma/2$, and by
induction those slices lie in $\Dc_{r-1}^{J_{r-1}}[4^{r-1}\cP]$ with
$J_{r-1}\le(2J/\sigma)^{C_{r-1}}$. Lemma~\ref{R:lem:tabletranslation} with $c=0$,
applied to chains with the error class $\Dc_{r-1}^{\max(J,J_{r-1})}[4^{r-1}\cP]$,
gives $J'\le2\max(J,J_{r-1})^4/\sigma$, which is at most $(J/\sigma)^{C_r}$ for a
suitable $C_r$.
\end{proof}

\subsection{Tag collisions}\label{R:sec:collisions}
The next lemma finds combinatorial boxes on which ordered tags cancel. For
$x,x^0$ in a product $X_1\times\cdots\times X_n$ and $S\subseteq\{1,\ldots,n\}$
let $x^S$ be $x$ with the coordinates in $S$ replaced by those of $x^0$.

\begin{lemma}[Collisions]\label{R:lem:collisions}
Let $X_1,\ldots,X_n$ be finite sets, $\Xi$ a finite probability space, and
$\cG\subseteq\Xi\times X_1\times\cdots\times X_n$ an event of probability at least
$\delta$ under the product of the given law and the uniform laws. For each
$\xi\in\Xi$ and $j\le n$ let $\kappa_j^\xi$ be a $J$-valued function on
$X_1\times\cdots\times X_j$. There are $x^0$ and an event $\cG'$ in $(\xi,x)$ of
probability at least $\delta^{2^n}J^{-n2^{n-1}}$ such that for every
$(\xi,x)\in\cG'$:
\begin{enumerate}
\item $(\xi,x^S)\in\cG$ for every $S\subseteq\{1,\ldots,n\}$;
\item $\kappa_j^\xi\big((x^S)_{<j},x_j\big)=\kappa_j^\xi\big((x^S)_{<j},x_j^0\big)$ for every
$j$ and every $S\subseteq\{1,\ldots,j-1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We duplicate the coordinates in order. Let $\cG_0=\cG$ and suppose $\cG_{j-1}$ is an
event in $(\xi,x_{<j},x^0_{<j},x_{\ge j})$, of probability $\delta_{j-1}$, on which
(1) holds for $S\subseteq\{1,\ldots,j-1\}$ with the coordinates $x_{\ge j}$ unchanged,
and (2) holds for indices below $j$. Given
$\omega=(\xi,x_{<j},x^0_{<j},x_{>j})$, let $\theta(\omega)$ be the density of the set
of $x_j$ with $(\omega,x_j)\in\cG_{j-1}$. Draw $x_j,x_j^0$ independently and require
both to lie in this set and to have equal tuples
$(\kappa_j^\xi((x^S)_{<j},\cdot))_{S\subseteq\{1,\ldots,j-1\}}$, which take at most
$J^{2^{j-1}}$ values. By Lemma~\ref{R:lem:counts}(1) the probability is at least
$\theta(\omega)^2J^{-2^{j-1}}$, and conditions already imposed do not involve
$x_j$. Averaging and Jensen give $\delta_j\ge\delta_{j-1}^2J^{-2^{j-1}}$, so
$\delta_n\ge\delta^{2^n}J^{-n2^{n-1}}$. Fix $x^0$ by averaging.
\end{proof}

If $e\in\Dc_n^J$ is pure and its tags are among the $\kappa_j^\xi$, then on $\cG'$
the alternating sum $\sum_S(-1)^{|S|}e(x^S)$ vanishes: in the term $e_j$, the
corners $S$ and $S\triangle\{j\}$ have the same coordinates before and after $j$ and
equal tags at $j$, so they cancel. In the same way, if $e\in\Ec_{n,r}^J$ is pure and
the prefix tags of $e$ are among the $\kappa_j^\xi$, then
$\sum_S(-1)^{|S|}e(p^S,\cdot)$ is a sum of $2^n$ bottom errors and lies in
$\Ec_{0,r}^{J^{2^n}}$. A tuple of boundedly many errors is handled by taking the
tuple of their tags as one tag.

\section{Transfer, gluing and the projection on the free variable}\label{R:sec:transfer}

\emph{What this section proves.} Five lemmas shared by both return theorems:
error promotion through arbitrary linear maps, restricted agreement, gluing
of partial fits along the prefix, rectangles for three roles, and the
projection on the free variable. A sixth lemma moves a variable across the
free variable at a fixed prefix. \emph{Why.} These are the steps of the return
theorems that do not depend on whether ranks or heights are being
controlled. Throughout, arbitrary linear maps are applied only to pure errors
or to tables with exact regularity, never to an allowance.

In this section the prefix is $p=(p_1,\ldots,p_m)\in P=P_1\times\cdots\times P_m$, the
free variable is $x\in X$, the old chain is $z\in Z=Z_1\times\cdots\times Z_r$, and
$A$ is a further finite abelian group. A table of type $(m,r+1)$ with chain
$(a,z)$, $a\in A$, is called a table with \emph{new chain}.

\subsection{Promotion of errors}
\emph{In words.} If a split regular table with new chain agrees, on a dense set
of $(p,a)$, with a pure old error pushed through linear maps $N_a$ that
depend arbitrarily on $a$, then the table is itself an error.

\begin{lemma}[Error promotion]\label{R:lem:promotion}
Let $G\in\Bc_{m,r+1}^J[\cP]$ have new chain, let $D\in\Ec_{m,r}^J$ be a pure old
error with values in a vector space $U$, and let $N_a:U\to V$, $a\in A$, be
linear. Let $\Omega\subseteq P\times A$ have density at least $\sigma$, and suppose
that for every $(p,a)\in\Omega$ there is a pure $\delta_{p,a}\in\Dc_r^J(V^X)$ with
\begin{equation}\label{R:eq:promotionhyp}
 G(p,x,a,z)-N_aD(p,x,z)-\delta_{p,a}(z)(x)\in\cP\qquad\text{for all }x,z.
\end{equation}
Then $G\in\Ec_{m,r+1}^{J'}[\cP^+]$ with $J'\le(J/\sigma)^{C}$, $C=C(m,r)$.
\end{lemma}

\begin{proof}
\emph{The case $m=0$.} Write $G(x,a,z)=\ip{Y(x),\Gamma(a,z)}$ with
$\Gamma\in\Ac_{r+1}^J[\cP^b]$, and $D(x,z)=u_{l(x)}(z)+\theta(z)(x)$ with
$\theta\in\Dc_r^J(U^X)$. Choose a representative $x_\lambda$ of each tag value $\lambda$
of $l$ and put $x_0(x)=x_{l(x)}$. The linear map $\Phi:f\mapsto f-f\circ x_0$ on
functions of $x$ kills every function of $x$ that depends only on $l(x)$. Put
\[
 \cG(a,z)=\Phi\big(G(\cdot,a,z)\big)=\ip{Y(\cdot)-Y(x_0(\cdot)),\Gamma(a,z)}\in V^X .
\]
As a function of $(a,z)$, $\cG$ is the image of $\Gamma$ under a linear map that
sends $\cP^b$ into $(\cP^+)^X$, so $\cG\in\Ac_{r+1}^J[(\cP^+)^X]$; its tags do not
depend on $x$ because $\cG$ is regarded as one function-valued chain. For
$a$ with $(a)\in\Omega$, applying $\Phi$ to \eqref{R:eq:promotionhyp} gives
\[
 \cG(a,z)\in N_a^X\Phi(\theta(z))+\Phi(\delta_a(z))+(2\cP)^X,
\]
where $N_a^X$ applies $N_a$ pointwise. Both $z\mapsto N_a^X\Phi(\theta(z))$ and
$z\mapsto\Phi(\delta_a(z))$ are pure errors in $\Dc_r^J(V^X)$, being linear images
of pure errors. Hence $\cG_a\in\Dc_r^{J^2}[(2\cP)^X]$ on a set of $a$ of density
at least $\sigma$, and Lemma~\ref{R:lem:tabletranslation} in the variable $a$, with
$c=0$, gives $\cG\in\Dc_{r+1}^{J'}[(\cP^+)^X]$. Finally
$G(x,a,z)=G(x_0(x),a,z)+\cG(a,z)(x)$, where the first term depends on $x$ only
through $l(x)$. Thus $G\in\Ec_{0,r+1}^{J'}[\cP^+]$.

\emph{The case $m\ge1$.} Write $p=(p_1,p')$ and $D(p_1,\cdot)=g_{\kappa(p_1)}+D'_{p_1}$
with $D'_{p_1}\in\Ec_{m-1,r}^J$. For each $(p',a)$ let $\Omega^{(p',a)}$ be the set of
$p_1$ with $(p_1,p',a)\in\Omega$. By Lemma~\ref{R:lem:counts}(1) and Jensen's
inequality there are at least $\sigma^2|P_1|^2|P'||A|/J$ triples $(p_1,p_1',(p',a))$
with $p_1,p_1'\in\Omega^{(p',a)}$ and $\kappa(p_1)=\kappa(p_1')$. Fix $p_1'$ so that the
set $\Omega_1$ of $(p_1,p',a)$ completing such a triple has density at least
$\sigma^2/J$. For $(p_1,p',a)\in\Omega_1$ the difference of \eqref{R:eq:promotionhyp}
at $p_1$ and $p_1'$ reads
\[
 (G_{p_1}-G_{p_1'})(p',x,a,z)-N_a(D'_{p_1}-D'_{p_1'})(p',x,z)
 -(\delta_{(p_1,p'),a}-\delta_{(p_1',p'),a})(z)(x)\in2\cP,
\]
because the $g_\kappa$ terms cancel. For $p_1$ in a set of density at least
$\sigma^2/(2J)$ the fibre of $\Omega_1$ has density at least $\sigma^2/(2J)$, and the
case $m-1$ applied to $G_{p_1}-G_{p_1'}\in\Bc_{m-1,r+1}^{J^2}[2\cP]$ and the pure error
$D'_{p_1}-D'_{p_1'}$ shows $G_{p_1}\in G_{p_1'}+\Ec_{m-1,r+1}[\cP^+]$.
Lemma~\ref{R:lem:tabletranslation} in $p_1$ finishes the proof.
\end{proof}

The same proof without $a$ and $N_a$, and with $D$ allowed to carry an
allowance because no linear map is applied to it, gives the following.

\begin{lemma}[Restricted agreement]\label{R:lem:agreement}
Let $F\in\Bc_{m,r}^J[\cP]$ and $D\in\Ec_{m,r}^J[\cP]$, and suppose $F_p-D_p$ is
pointwise in $\cP$ for all $p$ in a set of density at least $\sigma$. Then
$F\in\Ec_{m,r}^{J'}[\cP^+]$ with $J'\le(J/\sigma)^{C(m,r)}$.
\end{lemma}

\begin{proof}
For $m=0$ the hypothesis says $F\in D+\cP$. For $m\ge1$ collide first tags of $D$
as in the previous proof: for one $p_1'$ and $p_1$ in a set of density
$\sigma^2/(2J)$, the table $F_{p_1}-F_{p_1'}$ agrees with the error
$D'_{p_1}-D'_{p_1'}$ up to $2\cP$ on a set of $p'$ of density $\sigma^2/(2J)$. By
induction it is an error, and Lemma~\ref{R:lem:tabletranslation} finishes.
\end{proof}

\subsection{Gluing partial fits}
\emph{In words.} Suppose that at many prefixes $p$ a bottom table $G_p$ with new
chain agrees with $N_aT_p$ for many $a$, where $T$ is pure split regular. Then
the $G_p$ can be replaced by one split regular table of the new type that still
agrees with $N_aT_p$ on a dense set of pairs $(p,a)$ inside the original
agreement sets.

\begin{lemma}[Gluing]\label{R:lem:glue}
Let $T\in\Bc_{m,r}^J$ be pure with values in $U$, and let $N_a:U\to V$ be linear,
$a\in A$. Let $\Pi\subseteq P$ have density at least $\sigma$, and for $p\in\Pi$ let
$G_p\in\Bc_{0,r+1}^J[\cP]$ have new chain and let $\Omega_p\subseteq A$ have density
at least $\sigma$, with
\[
             G_p(x,a,z)=N_aT_p(x,z)\qquad(a\in\Omega_p,\ \text{all }x,z).
\]
Then there are $G\in\Bc_{m,r+1}^{J'}[\cP^+]$ and a set
$\Omega^*\subseteq\{(p,a):p\in\Pi,\ a\in\Omega_p\}$ of density at least $\sigma'$ with
$G(p,x,a,z)=N_aT_p(x,z)$ for $(p,a)\in\Omega^*$ and all $x,z$, where
$J',1/\sigma'\le(J/\sigma)^{C(m,r)}$.
\end{lemma}

\begin{proof}
We package the prefix variables into the regular structure one at a time,
from the last to the first. At stage $j$, $0\le j\le m$, write $p=(v,q)$ with
$v\in P_1\times\cdots\times P_{m-j}$ and $q$ the last $j$ prefix variables. The stage
consists of a set $\Pi_j$ of $v$ of density at least $\sigma_j$ and, for $v\in\Pi_j$,
a table $G^{(v)}\in\Bc_{j,r+1}^{J_j}[\cP_j]$ in $(q,x,(a,z))$ and a set
$\Omega^{(v)}$ of $(q,a)$ of density at least $\sigma_j$, contained in
$\{(q,a):(v,q)\in\Pi,\ a\in\Omega_{(v,q)}\}$, with
$G^{(v)}(q,x,a,z)=N_aT_{(v,q)}(x,z)$ on $\Omega^{(v)}$. Stage $0$ is the
hypothesis, and stage $m$ is the conclusion.

Suppose stage $j<m$ is given and write $v=(v',t)$ with $t\in P_{m-j}$. Keep the
$v'$ for which the set $T_{v'}$ of $t$ with $(v',t)\in\Pi_j$ has density at least
$\sigma_j/2$; these $v'$ have density at least $\sigma_j/2$. Fix such $v'$. As
$T\in\Bc_{m,r}^J$, at the prefix $v'$ the defects in $t$ satisfy
$T_{(v',t)}+T_{(v',u)}-T_{(v',t+u)}\in G'_{i(t,u)}+\Ec_{j,r}^J$ for a palette $G'$ and
indices $i(t,u)$. For each $(q,a)$ let $D_{q,a}$ be the set of $t\in T_{v'}$ with
$(q,a)\in\Omega^{(v',t)}$. By Lemma~\ref{R:lem:counts}(2), $D_{q,a}$ contains at least
$|D_{q,a}|^4/(J|P_{m-j}|)$ quadruples $t+u=v_1+w$ with $i(t,u)=i(v_1,w)$; the
average of $|D_{q,a}|$ is at least $\sigma_j^2|P_{m-j}|/2$, so by Jensen at least a
fraction $\sigma_j^8/(16J)$ of all such tuples $(t,u,v_1,w,q,a)$ qualify. Hence for at
least $\sigma_j^8|P_{m-j}|^3/(32J)$ quadruples $Q=(t,u,v_1,w)$ the common set
$\Omega_Q=\Omega^{(v',t)}\cap\Omega^{(v',u)}\cap\Omega^{(v',v_1)}\cap\Omega^{(v',w)}$ has density at
least $\sigma_j^8/(32J)$.

For such $Q$ put $\Delta T=T_{(v',t)}+T_{(v',u)}-T_{(v',v_1)}-T_{(v',w)}$, which equals
the difference of two errors with the same palette member, hence lies in
$\Ec_{j,r}^{J^2}$ and is pure. Put
$\Delta G=G^{(v',t)}+G^{(v',u)}-G^{(v',v_1)}-G^{(v',w)}\in\Bc_{j,r+1}^{J_j^4}[4\cP_j]$. On
$\Omega_Q$ we have $\Delta G(q,x,a,z)=N_a\Delta T(q,x,z)$ exactly. By
Lemma~\ref{R:lem:promotion}, $\Delta G\in\Ec_{j,r+1}^{J''}[\cP_j^+]$. Now apply
Lemma~\ref{R:lem:extension} to the map $t\mapsto G^{(v',t)}$ on $T_{v'}$, with
$\cD=\Ec_{j,r+1}^{J''}[\cP_j^+]$. It gives a set $S_{v'}\subseteq T_{v'}$ of density at
least a power of $\sigma_j/J$ and a total map $t\mapsto G'_t$ with $G'_t=G^{(v',t)}$ on
$S_{v'}$, whose values are signed sums of three of the $G^{(v',\cdot)}$ and whose
defects lie in a list of signed sums of seven of them plus $768\cD$. Therefore
$G^{(v')}=G'$ lies in $\Bc_{j+1,r+1}[\cP_{j+1}]$. Put
$\Omega^{(v')}=\{(t,q,a):t\in S_{v'},\ (q,a)\in\Omega^{(v',t)}\}$, which lies inside the
original agreement sets and has density at least $\sigma_j$ times the density of
$S_{v'}$. This completes stage $j+1$; the parameters change by fixed powers at
each of the $m$ stages.
\end{proof}

\subsection{Rectangles for three roles}
For a triple $\tau=(\tau_1,\tau_2,\tau_3)\in H^3$ and a role $i$, write
$\tau=(\tau_i,\pi_i)$ with $\pi_i$ the pair of the other two coordinates in their
order. A \emph{replica} for role $i$ is a pair $(\tau_i',\tau_j')\in H^2$, where $j$ is
the first index other than $i$; it determines $\pi_i'$, the pair with $j$-th
coordinate $\tau_j'$ and the same sum as $\pi_i$. The \emph{rectangle} of $\tau$ and
the replica consists of the four triples
\[
 (\tau_i,\pi_i),\quad(\tau_i,\pi_i'),\quad(\tau_i',\pi_i),\quad(\tau_i',\pi_i').
\]

\begin{lemma}[Rectangles]\label{R:lem:rectangles}
Let $\cF\subseteq H^3$ have density $\delta$. Choose $\tau$ uniformly and independent
uniform replicas for the three roles. With probability at least
$(\delta/2)(\delta/6)^{12}$ all twelve triples of the three rectangles lie in $\cF$.
\end{lemma}

\begin{proof}
Fix a role and let $\cB$ be the set of $\tau\in\cF$ whose rectangle for a uniform
replica lies in $\cF$ with probability less than $\theta=(\delta/6)^4$. In each
fibre of the sum of the pair $\pi_i$, consider the bipartite graph between values
of $\tau_i$ and pairs with that sum, with edges the triples of $\cB$. By
Lemma~\ref{R:lem:counts}(3) and Jensen over the sum, the number of rectangles with all
four triples in $\cB$ is at least $\dens(\cB)^4|H|^5$. Each is a completion of a
triple of $\cB$ within $\cF$, so there are fewer than $\theta|H|^5$. Hence
$\dens(\cB)\le\theta^{1/4}=\delta/6$. Removing the three sets $\cB$ leaves density at
least $\delta/2$, and given $\tau$ the three replicas are independent.
\end{proof}

\subsection{The projection on the free variable}\label{R:sec:xprojection}
Fix a prefix and a pure bottom table $T(x,z)=\ip{Y(x),\Gamma(z)}$ with values in
$\Bbbk^d$, where $Y:X\to\Bbbk^a$ is the bottom input. A \emph{control} is a space
$\cC$ of linear forms on $\Bbbk^d$, given with a basis $\gamma$, such that the tuple
$\gamma T$ lies in $\Ec_{0,r}^J$ (pure); we fix a representation
$\gamma T(x,z)=u_{l(x)}(z)+\theta(z)(x)$ and representatives $x_0(x)$ of the classes of
$l$. Its \emph{support} is the space of linear forms on $\Bbbk^a$
\[
 \cR_\cC=\{\phi:\phi(Y(x)-Y(x_0(x)))=0\text{ for all }x\}.
\]
A linear map $M:\Bbbk^d\to V'$ has \emph{rows in} $\cC$ if $\phi\circ M\in\cC$ for every
linear form $\phi$ on $V'$; equivalently $M=N\circ\gamma$ for a linear $N$.

\begin{lemma}[Projection on the free variable]\label{R:lem:xprojection}
Let $T$ be as above.
\begin{enumerate}
\item For every control, the forms in $\cR_\cC$ separate $Y(X)$ into at most $J$
classes, and the map $z\mapsto(y\mapsto\gamma\ip{y,\Gamma(z)})$, with values in linear
maps on $\cR_\cC^\perp$, lies in $\Dc_r^J$.
\item Let $\cC_1$ and $\cC_2^{(1)},\ldots,\cC_2^{(q)}$ be controls, and put
$\cC_2=\sum_i\cC_2^{(i)}$ and $\cR_2=\sum_i\cR_{\cC_2^{(i)}}$. Let
$\cR_*\supseteq\cR_{\cC_1}\cap\cR_2$ be a space of forms separating $Y(X)$ into at most
$J_*$ classes, let $\pi$ be a linear projection of $\Bbbk^a$ with image $\cR_*^\perp$,
and put $T'(x,z)=\ip{\pi Y(x),\Gamma(z)}$. Then $T-T'$ is an $x$-tag term with at most
$J_*$ values, and for every linear map $M$ with rows in $\cC_1\cap\cC_2$,
\[
 z\mapsto\big(x\mapsto MT'(x,z)\big)\ \in\ \Dc_r^{J^{q+1}}(V'^X).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $l(x)=l(x')$, then $Y(x)-Y(x')$ is a difference of two vectors annihilated by
$\cR_\cC$, so the forms of $\cR_\cC$ agree at $x$ and $x'$. The space $\cR_\cC^\perp$ is
spanned by the vectors $Y(x)-Y(x_0(x))$, and for such a vector
$\gamma\ip{Y(x)-Y(x_0(x)),\Gamma(z)}=\theta(z)(x)-\theta(z)(x_0(x))$, because the
$x$-tag terms cancel. Choose a basis of $\cR_\cC^\perp$ among these vectors. The
displayed map is a linear image of the pure error $\theta$, hence pure and with the
same tags.

(2) The vector $(1-\pi)Y(x)$ is determined by $Y(x)$ modulo $\cR_*^\perp$, hence by
the values at $Y(x)$ of the forms in $\cR_*$; so it takes at most $J_*$ values, and
$T-T'=\ip{(1-\pi)Y(x),\Gamma(z)}$ is an $x$-tag term. Next,
$\cR_*^\perp\subseteq(\cR_{\cC_1}\cap\cR_2)^\perp=\cR_{\cC_1}^\perp+\cR_2^\perp$ and
$\cR_2^\perp=\bigcap_i\cR_{\cC_2^{(i)}}^\perp$, so there are linear maps $s_1,s_2$ on
$\cR_*^\perp$ with values in $\cR_{\cC_1}^\perp$ and $\cR_2^\perp$ and $s_1+s_2=\id$. Write
$M=N_1\gamma_1=\sum_iN_2^{(i)}\gamma_2^{(i)}$, where $\gamma_2^{(i)}$ is the basis of
$\cC_2^{(i)}$. For $y\in\cR_*^\perp$,
\[
 M\ip{y,\Gamma(z)}=N_1\gamma_1\ip{s_1y,\Gamma(z)}+\sum_iN_2^{(i)}\gamma_2^{(i)}\ip{s_2y,\Gamma(z)},
\]
and by (1) all terms are pure errors in $z$, jointly in $y$. Composing with the
linear map $\psi\mapsto(x\mapsto\psi(\pi Y(x)))$ gives the claim.
\end{proof}

\subsection{Moving a variable across the free variable}
\begin{lemma}[Transposition at a prefix]\label{R:lem:transpose}
Fix a prefix and a pure bottom table $T(x,z)=\ip{Y(x),\Gamma(z)}$ in
$\Bc_{0,r}^J$ with values in $U$. For family (H) require the input
length and entry bit lengths of $Y$ to be at most the budget $\beta$ of
$\cP$, even though $T$ itself has pure errors. Let
$N_a,N'_a,N''_a:U\to V$ be linear for $a\in A$,
let $s\in A$, and let $E\subseteq A^2$ be a set of at least $|A|^2/K$ pairs $(a,b)$
such that
\[
 z\mapsto\big(x\mapsto(N_a+N'_b+N''_{s-a-b})T(x,z)\big)\in\Dc_r^J[\cP^X]
 \qquad((a,b)\in E).
\]
Then there are $\Omega\subseteq\{a:(a,b)\in E\text{ for some }b\}$ of density at least
$K^{-C}$ and $G\in\Bc_{0,r+1}^{J'}[\cP^+]$ with new chain such that
$G(x,a,z)=N_aT(x,z)$ for all $a\in\Omega$ and all $x,z$, where $J'\le(JK)^C$ and $C$
is absolute.
\end{lemma}

\begin{proof}
Choose $x_1,\ldots,x_{d'}$ such that $Y(x_1),\ldots,Y(x_{d'})$ is a basis of the
span of $Y(X)$, and let $\lambda(x)\in\Bbbk^{d'}$ be the coordinates of $Y(x)$ in
this basis. In family (H), choose pivot coordinates on the span and use
Cramer's rule there. The dimension and bit lengths are bounded by a fixed
power of $2\beta$, absorbed into $\cP^+$. Then $\lambda$ is exactly regular
with at most the defect count of $Y$, and
$T(x,z)=\sum_k\lambda_k(x)T(x_k,z)$. Put
\[
 H_a(z)=\big(N_aT(x_k,z)\big)_{k\le d'}\in V^{d'},
\]
and define $H'_b,H''_c$ in the same way. The tuple $(T(x_k,\cdot))_k$ is a linear
image of the pure regular chain $\Gamma$, so each $H_a$ lies in $\Ac_r^J$ and is
pure. Evaluating the hypothesis at the points $x_1,\ldots,x_{d'}$, a linear operation
that maps $\cP^X$ to $\cP^{d'}$, gives
$H_a+H'_b+H''_{s-a-b}\in\cD\defeq\Dc_r^J[\cP^{d'}]$ for $(a,b)\in E$.
Lemma~\ref{R:lem:mixed} gives $\Omega$ and a total map $a\mapsto G_a$ with $G_a=H_a$ on
$\Omega$, each $G_a$ a signed sum of three $H$'s, and defects in a list of signed
sums of seven $H$'s plus $3072\cD$. Hence the chain $(a,z)\mapsto G_a(z)$ lies in
$\Ac_{r+1}^{J'}[3072\,\cP^{d'}]$. Put $G(x,a,z)=\ip{\lambda(x),G_a(z)}$. For
$a\in\Omega$, linearity of $N_a$ gives $G(x,a,z)=\sum_k\lambda_k(x)N_aT(x_k,z)=N_aT(x,z)$.
\end{proof}

\section{The sharp return theorem}\label{R:sec:sharpreturn}

\emph{What this section proves.} Every pure split regular table in $s$ variables
is a pure error modulo a fixed subspace of dimension $O(L^s)$.
\emph{Why we need it.} Applied with all variables in the prefix, it is the
statement that ordered regular chains have rank $O(L^s)$ modulo tags, which
drives the proof of Theorem~\ref{R:thm:main} in Section~\ref{R:sec:cubes}.
Throughout this section the allowance is $\{0\}$ (family (R)), and all vector
spaces are real; we write $F\bmod W$ for the composition of $F$ with the
quotient map $V\to V/W$.

\begin{theorem}[Sharp return]\label{R:thm:return}
For all integers $n,r\ge0$ and $c\ge1$ there is $C=C(n+r+1,c)$ with the following
property. Let $K\ge2$, $L=\log(2K)$ and $s=n+r+1$. If $F\in\Bc_{n,r}^J$ is pure with
$J\le K^c$ and values in a real vector space $V$, then there is a subspace $W\le V$
with $\dim W\le CL^s$ such that $F\bmod W\in\Ec_{n,r}^{K^C}$.
\end{theorem}

For $r=0$ and $n=s-1$ the theorem says that every $F\in\Ac_s^J$ is a tag error
$\Dc_s^{K^C}$ modulo a subspace of dimension $O(L^s)$. Example~\ref{R:ex:tags} shows
that the exponent $s$ cannot be lowered. The proof is by induction on $s$, and for
fixed $s$ by induction on $n$. Within one inductive step, the parameters $J$ and the
densities change by powers depending only on $s$ and $c$; we suppress these
dependences and write \emph{small} and \emph{popular} as in
Section~\ref{R:sec:conventions}. Every table below is pure.

\subsection{One input variable}
The following is the weak polynomial Freiman--Ruzsa theorem over the integers in
the form we need.

\begin{lemma}\label{R:lem:wpfr}
There are absolute constants $C_1,C_2$ with the following property. If $Y:X\to\R^a$
has at most $J\ge2$ additive defect values, then there are a subspace $W_Y\le\R^a$
with $\dim W_Y\le C_2\log J$ and a set $T$ of at most $J^{C_1}$ vectors with
$Y(X)\subseteq T+W_Y$.
\end{lemma}

\begin{proof}
Put $S=Y(X)$. Since $Y(x)+Y(x')=Y(x+x')+\delta$ with $\delta$ a defect value,
$|S+S|\le J|S|$. The subgroup of $\R^a$ generated by $S$ is finitely generated and
torsion-free, hence isomorphic to some $\Z^D$ by a map $\phi$, and $\phi(S)$ has
doubling at most $J$. By \cite[Theorem 1.3]{GGMT} there is $S_0\subseteq S$ with
$|S_0|\ge J^{-C_1/2}|S|$ such that $\phi(S_0)-\phi(S_0)$ spans a real space of
dimension at most $C_2\log J$; here dimension is the dimension of the span of
differences over the reals, as in \cite[p.~6]{GMT}. As $\phi^{-1}$ extends to a
$\Q$-linear map, the rational span of $S_0-S_0$ has the same dimension, and its
real span $W_Y$ has at most this dimension. Let $T\subseteq S$ be maximal with the
translates $t+S_0$ disjoint. Then $|T||S_0|\le|S+S|\le J|S|$, so $|T|\le J^{1+C_1/2}\le
J^{C_1}$, where we take $C_1\ge2$, as we may. Every $y\in S$ meets some $t+S_0$ after
translation by $S_0$, so $y\in t+S_0-S_0\subseteq T+W_Y$.
\end{proof}

\subsection{The case \texorpdfstring{$n=0$}{n=0}}\label{R:sec:nzero}
Let $F(x,z)=\ip{Y(x),\Gamma(z)}$ with $Y$ having at most $J$ defect values and
$\Gamma\in\Ac_r^J(V^a)$. Take $W_Y$ and $T$ from Lemma~\ref{R:lem:wpfr}, a projection
$\varpi$ of $\R^a$ onto $W_Y$, and a basis $w_1,\ldots,w_\ell$ of $W_Y$, so
$\ell\le C_2cL$. The vector $(1-\varpi)Y(x)$ lies in $(1-\varpi)T$, so
$\ip{(1-\varpi)Y(x),\Gamma(z)}$ is an $x$-tag term with at most $J^{C_1}$ values.
Write $\varpi Y(x)=\sum_i\mu_i(x)w_i$ and $\Gamma_i(z)=\ip{w_i,\Gamma(z)}$. The tuple
$\boldsymbol\Gamma=(\Gamma_1,\ldots,\Gamma_\ell)$ is a linear image of $\Gamma$, so
$\boldsymbol\Gamma\in\Ac_r^J(V^\ell)$.

If $r=0$, $\boldsymbol\Gamma$ is a constant and we put $W=\spn\{\Gamma_1,\ldots,\Gamma_\ell\}$,
of dimension at most $\ell=O(L)$. If $r\ge1$, then
$\boldsymbol\Gamma\in\Ac_r^J=\Bc_{r-1,0}^J$ has total $r<s$, and the induction
hypothesis gives $W'\le V^\ell$ with $\dim W'\le C(r,c)L^r$ and
$\boldsymbol\Gamma\bmod W'\in\Dc_r$. Let $W$ be the sum of the $\ell$ coordinate
projections of $W'$. Then $\dim W\le\ell\dim W'=O(L^{r+1})=O(L^s)$, and
$\boldsymbol\Gamma\bmod W^\ell\in\Dc_r((V/W)^\ell)$ because $W'\subseteq W^\ell$. Modulo
$W$,
\[
 \ip{\varpi Y(x),\Gamma(z)}=\sum_i\mu_i(x)\Gamma_i(z)
\]
is the image of $\boldsymbol\Gamma(z)$ under the linear map
$(v_i)\mapsto(x\mapsto\sum_i\mu_i(x)v_i)$ into functions of $x$, so it is a chain
error in $z$ whose tags do not depend on $x$. Hence $F\bmod W\in\Ec_{0,r}$.

\subsection{The inductive step: setting}
Let $n\ge1$, put $m=n-1$, and assume the theorem for all smaller totals, and for
total $s$ with prefixes shorter than $n$. Write $h\in H=P_1$ for the first prefix
variable and $F_h$ for the slices, so $F_h\in\Bc_{m,r}^J$. Replacing each palette
member by an actual defect in its class costs a factor in the tag bound of the
errors (see the remark after Definition~\ref{R:def:regular}), so after replacing $J$ by
$J^2$ we have
\begin{equation}\label{R:eq:outer}
 F_a+F_b-F_{a+b}=G_{i(a,b)}+e_{ab},\qquad e_{ab}\in\Ec_{m,r}^J\qquad(a,b\in H),
\end{equation}
where the palette $G_1,\ldots,G_J$ consists of actual defects, hence of members of
$\Bc_{m,r}^{J^3}$. We may replace $V$ by the finite-dimensional span of all values of
all $F_h$. Membership in all classes, and \eqref{R:eq:outer}, are preserved when
passing to a quotient of $V$, and at the end a dimension paid in a quotient is added
to the dimensions already paid, by taking preimages. We write $D_0=C(s-1,c_1)L^{s-1}$
for the bound of the induction hypothesis at total $s-1$, with $c_1$ the exponent of
the tag bounds of the slices and palette members.

\subsection{Step A: a common input}\label{R:sec:stepA}
By the induction hypothesis at total $s-1$, each slice $F_h$ has a subspace $W_h$ of
dimension at most $D_0$ with $F_h\bmod W_h\in\Ec_{m,r}$. Let $\varpi_h$ be a projection of
$V$ onto $W_h$. Then $(1-\varpi_h)F_h$ is the image of $F_h\bmod W_h$ under the section
of $V\to V/W_h$ with image $\ker\varpi_h$, hence an error, and
$F_h=H_h+e_h$ with $H_h=\varpi_hF_h$ taking values in $W_h$. In the same way each
palette member is $G_i=M_iT_i^\circ+e'_i$, where $T_i^\circ\in\Bc_{m,r}(\R^{D_0})$ is the
coordinate table of $\varpi'_iG_i$ in a basis of the corresponding space, a linear
image of $G_i$. We call the $T_i^\circ$ the \emph{original palette}.

Put $\Lambda=c_sL$ with $c_s\ge C(s-1,c_1)$, so that $D_0/\Lambda^s<1$, and
$\eps=1/(2\cdot3^{s+1})$. We construct, for $t=0,1,\ldots,s$, a subspace $\cW_t$, a set
$\mathrm{Bad}_t\subseteq H$ of density at most $\tau_t$, a family $\cT_t$ of small size of
tables in $\Bc_{m,r}(\R^{\ell_t})$, each a concatenation of at most $(3^t-1)/2$
original palette members, and for $h\notin\mathrm{Bad}_t$ a representation modulo $\cW_t$
\begin{equation}\label{R:eq:roundrep}
 F_h=H^{(t)}_h+A^{(t)}_hT^{(t)}_{j_t(h)}+e^{(t)}_h,
\end{equation}
where $H^{(t)}_h$ takes values in a subspace $U^{(t)}_h$ of dimension at most
$d_t=D_0/\Lambda^t$, $T^{(t)}_{j_t(h)}\in\cT_t$, $A^{(t)}_h$ is linear and
$e^{(t)}_h\in\Ec_{m,r}$. For $t=0$ take $\cW_0=0$, $\mathrm{Bad}_0=\emptyset$, $\cT_0=\{0\}$
and $H^{(0)}_h=H_h$. No regularity of the $H^{(t)}_h$ is required.

Given round $t$, set $U^{(t)}_h=0$ for $h\in\mathrm{Bad}_t$ and apply
Lemma~\ref{R:lem:drop} in $V/\cW_t$ with parameters $d_t,\Lambda,\eps$. Let $\cW_{t+1}$
be the preimage of the resulting space, so $\dim\cW_{t+1}\le\dim\cW_t+24d_t\Lambda/\eps$.
Write bars for images modulo $\cW_{t+1}$. Call $(a,b)$ \emph{good} if
$a,b,a+b\notin\mathrm{Bad}_t$ and
$\dim(\bar U^{(t)}_a\cap(\bar U^{(t)}_b+\bar U^{(t)}_{a+b}))\le d_t/\Lambda$; at most a
fraction $3\tau_t+\eps/2$ of pairs is not good. For a good pair, substituting
\eqref{R:eq:roundrep} at $a,b,a+b$ and the palette representation into
\eqref{R:eq:outer} gives
\[
 \bar H^{(t)}_a+\bar H^{(t)}_b-\bar H^{(t)}_{a+b}=\mathbf A\mathbf T+\tilde e,
\]
where $\mathbf T=(T_i^\circ,T^{(t)}_{j_t(a)},T^{(t)}_{j_t(b)},T^{(t)}_{j_t(a+b)})$ with
$i=i(a,b)$, $\mathbf A$ is linear and $\tilde e$ is an error. Let $\rho$ be the quotient
map by $\bar U^{(t)}_b+\bar U^{(t)}_{a+b}$, choose a complement $C_a$ of
$\bar U^{(t)}_a\cap(\bar U^{(t)}_b+\bar U^{(t)}_{a+b})$ in $\bar U^{(t)}_a$, and let $\sigma$
be a linear map into $\bar U^{(t)}_a$ inverting $\rho$ on $C_a$. For $u\in\bar U^{(t)}_a$
the vector $u-\sigma\rho u$ lies in $\bar U^{(t)}_a\cap(\bar U^{(t)}_b+\bar U^{(t)}_{a+b})$.
Since $\rho$ kills $\bar H^{(t)}_b$ and $\bar H^{(t)}_{a+b}$,
\[
 F_a=(1-\sigma\rho)\bar H^{(t)}_a+\big(\bar A^{(t)}_aT^{(t)}_{j_t(a)}+\sigma\rho\mathbf A\mathbf T\big)
 +\big(\bar e^{(t)}_a+\sigma\rho\tilde e\big)\qquad\text{modulo }\cW_{t+1}.
\]
The first term takes values in a space of dimension at most $d_{t+1}$, the second
is a linear image of $\mathbf T$ alone, because $\bar A^{(t)}_aT^{(t)}_{j_t(a)}$ is absorbed
into the block of $\mathbf T$ that is already $T^{(t)}_{j_t(a)}$, and the third is an
error. For every $a$ having a good partner choose one and use this
representation; let $\mathrm{Bad}_{t+1}$ be the set of $a$ without good partner. Since
each such $a$ accounts for $|H|$ pairs that are not good,
$\tau_{t+1}\le3\tau_t+\eps/2$. The new family $\cT_{t+1}$ consists of the concatenations
indexed by $(i,j_t(a),j_t(b),j_t(a+b))$, so its size is small and its tables have
length $\ell_{t+1}\le3\ell_t+D_0$; as $\ell_0=0$, this gives $\ell_t\le(3^t-1)D_0/2$.

After $s$ rounds $d_s<1$, so $H^{(s)}_a=0$; moreover $\tau_s<3^s\eps/4=1/24$, and
\[
 \dim\cW_s\le\sum_{t<s}\frac{24d_t\Lambda}{\eps}\le\frac{48\Lambda D_0}{\eps}=O(L^s),
 \qquad \ell_s\le\frac{(3^s-1)D_0}2=O(L^{s-1}).
\]
Pigeonholing the index $j_s$ gives a popular set $A\subseteq H$, one table
$T\in\Bc_{m,r}(\R^d)$ with $d=\ell_s=O(L^{s-1})$, and linear maps $M_a$, such that
modulo $\cW_s$
\begin{equation}\label{R:eq:commoninput}
 F_a=M_aT+e_a,\qquad e_a\in\Ec_{m,r}\qquad(a\in A).
\end{equation}
From now on we work modulo $\cW_s$ and keep writing $V$ for the quotient.

\subsection{Step B: unary controls}\label{R:sec:stepB}
Call a space $\cC$ of linear forms on $\R^d$ \emph{cheap} if $\gamma T$ is a pure error
with small tag bound for a basis $\gamma$ of $\cC$. The sum of a \emph{bounded number}
of cheap spaces is cheap, the tag bounds multiplying; an unbounded sum need not be,
since for the coordinate lift of $(\Z/K\Z)^m$ with $K=2^m$ each coordinate form takes
$K$ values while the joint observation takes $K^m$. Every sum of cheap spaces formed
below has at most $5(b_0+1)$ summands, with $b_0=s$ chosen below. A linear map $M$ on $\R^d$ with $MT$ an error has a cheap row space, and a map
whose rows lie in a cheap space evaluates on $T$ to an error.

Choose $(a,b,c)\in H^3$ uniformly. On the event that $a,b,c\in A$, which has popular
probability, freeze the indices $i(a,b)$ and $i(a+b,c)$ of \eqref{R:eq:outer} by
pigeonholing; call the resulting event $\cE$. For $\tau=(a,b,c)\in\cE$ with total
$u=a+b+c$, \eqref{R:eq:outer} twice gives
$F_a+F_b+F_c\in F_u+G_{i_1}+G_{i_2}+\Ec_{m,r}$, so by \eqref{R:eq:commoninput}
$(M_a+M_b+M_c)T\in F_u+G_{i_1}+G_{i_2}+\Ec_{m,r}$. Fix a reference triple of each
represented total $u$, let $B_u$ be the sum of its three maps, and put
$M_\tau=M_a+M_b+M_c-B_u$. Then $M_\tau T$ is an error for every $\tau\in\cE$.

For each represented total $u$ apply Lemma~\ref{R:lem:replicas} to $M_\tau$ with $\tau$
uniform in $\cE_u=\{\tau\in\cE:\text{total }u\}$, with $\alpha=c_0/L$ and $b_0=s$. The
resulting space $W_u$ has dimension at most $dL/c_0=O(L^s)$, and the failure
probability is at most $d(c_0/L)^s\le1/10$ for $c_0$ small depending on $s$ and $c$.
Now choose $u$ uniformly and $\tau_0,\ldots,\tau_{b_0}$ independently and uniformly among
all triples of total $u$. By Jensen, with probability at least
$\frac9{10}\dens(\cE)^{b_0+1}$ all $\tau_l$ lie in $\cE$ and the conclusion of
Lemma~\ref{R:lem:replicas} holds. The shifts $\tau_l-\tau_0$ have sum zero and, before
restriction, are uniform and independent of $\tau_0$; freeze them by averaging. Then
freeze, by pigeonholing over a popular subevent, the indices $i(a,h_1^{(l)})$,
$i(b,h_2^{(l)})$ and $i(c,h_3^{(l)})$ of \eqref{R:eq:outer} for all $l\le b_0$, where
$h^{(l)}=\tau_l-\tau_0$ and $\tau_0=(a,b,c)$. Fix a reference triple
$\tau^*=(a_*,b_*,c_*)$ in the resulting event $\cF$.

For $\tau_0\in\cF$ the replicas $\tau_l=\tau_0+h^{(l)}$ have the same total, so
\[
 M_{\tau_0}-M_{\tau_l}=\mathfrak M^1_l(a)+\mathfrak M^2_l(b)+\mathfrak M^3_l(c),\qquad
 \mathfrak M^1_l(a)=(M_a-M_{a+h^{(l)}_1})-(M_{a_*}-M_{a_*+h^{(l)}_1})+R_l,
\]
with $R_l=M_{\tau^*}-M_{\tau^*+h^{(l)}}$ and $\mathfrak M^2_l,\mathfrak M^3_l$ defined in the
same way without $R_l$. By \eqref{R:eq:outer} and \eqref{R:eq:commoninput},
$(M_a-M_{a+h_1})T\in G_{i(a,h_1)}-F_{h_1}+\Ec_{m,r}$, and the index is frozen, so
$(M_a-M_{a+h_1})T-(M_{a_*}-M_{a_*+h_1})T$ is an error. Also $R_lT$ is an error, since
$\tau^*$ and $\tau^*+h^{(l)}$ lie in $\cE$ with one total. Hence every $\mathfrak M^j_l$ has a
cheap row space. Let $\cC_1(a)$, $\cC_2(b)$, $\cC_3(c)$ be the sums over $l\le b_0$ of
these row spaces; they are cheap and depend only on their own labels (we put zero on
labels that do not occur). If $v$ is annihilated by $\cC_1(a)+\cC_2(b)+\cC_3(c)$, then
$M_{\tau_0}v=M_{\tau_l}v$ for all $l$, so $M_{\tau_0}v\in W_u$.

Let $\Gamma$ stack bases of the three controls, and let $S$ satisfy $\Gamma S\Gamma=\Gamma$.
The columns of $1-S\Gamma$ are annihilated by $\Gamma$, so $M_{\tau_0}(1-S\Gamma)$ has image
in $W_u$, and splitting $M_{\tau_0}S\Gamma$ along the three blocks of $\Gamma$ gives, for
$\tau=(a,b,c)\in\cF$,
\begin{equation}\label{R:eq:unary}
 M_a+M_b+M_c-B_u=J^1_\tau+J^2_\tau+J^3_\tau+R_\tau,
\end{equation}
where $J^j_\tau$ has rows in $\cC_j(\tau_j)$ and $\im R_\tau\subseteq W_u$. The event $\cF$
is popular in $H^3$.

\subsection{Step C: rectangles}\label{R:sec:stepC}
Apply Lemma~\ref{R:lem:rectangles} to $\cF$. For role one, with $\pi=(b,c)$ and a
replica $(a',b')$, $\pi'=(b',b+c-b')$ and $u'=a'+b+c$, the alternating sum of the left
sides of \eqref{R:eq:unary} over the rectangle vanishes. Hence
$X_1=J^1(a,\pi)-J^1(a,\pi')$ has rows in $\cC_1(a)$, and modulo $W_u+W_{u'}$ it equals a
map with rows in
\begin{equation}\label{R:eq:otherside}
 \cC'_1=\cC_1(a')+\cC_2(b)+\cC_3(c)+\cC_2(b')+\cC_3(b+c-b').
\end{equation}
Composing with the quotient map $\psi$ by $W_u+W_{u'}$, the map $\psi X_1$ has rows in
$\cC_1(a)\cap\cC'_1$, because the rows of a composite lie in the rows of its first
factor. The label $a$ of $\cC_1(a)$ and the labels $(a',b,c,b')$ of $\cC'_1$ are
independent before restriction. Roles two and three are treated in the same way
with their own replicas.

\subsection{Step D: collisions in the prefix}\label{R:sec:stepD}
At most eighteen control labels occur in the three rectangles. For each label fix
once and for all a representation of the cheap table $\gamma T$ as a pure error
$\Ec_{m,r}$. Apply Lemma~\ref{R:lem:collisions} with $\Xi$ the rectangle variables, $\cG$
their event times the whole prefix space, and $\kappa$ the tuple of prefix tags of the
eighteen representations. It gives $p^0$ and a popular event in the rectangle
variables and $p$ on which every occurring control satisfies
$\gamma T^*_p\in\Ec_{0,r}$, where $T^*=\prod_j(1-R_j)T$ is the mixed difference with
respect to $p^0$. By Lemma~\ref{R:lem:dummy}, $T^*\in\Bc_{m,r}$ and $T-T^*\in\Ec_{m,r}$.
For each label and each $p$, call the label \emph{active at $p$} if $\gamma T^*_p$
lies in $\Ec_{0,r}$ with the bound produced here, fix a representation by a fixed
rule, and let $\cR_{\cC,p}$ be its support (Section~\ref{R:sec:xprojection}); for
inactive labels put $\cR_{\cC,p}=0$. These spaces depend only on $p$ and the label.

\subsection{Step E: one projection on the free variable}\label{R:sec:stepE}
Keep the prefixes $p$ at which the event of Step~D has popular conditional
probability. At such $p$ write $T^*_p(x,z)=\ip{Y_p(x),\Gamma_p(z)}$; the set
$Y_p(X)$ has small doubling. For role one apply Theorem~\ref{R:thm:intersection}, in the
form with auxiliary variables, to the labels $a$ and $(a',b,c,b')$, with spaces
$\cR_{\cC_1(a),p}$ and the sum of the five supports of the controls in
\eqref{R:eq:otherside}; the other roles' replicas are auxiliary. It gives a space
$\cR^1_{*,p}$ separating $Y_p(X)$ into small many classes and a popular subevent on
which $\cR_{\cC_1(a),p}\cap\sum\cR_{\cdot,p}\subseteq\cR^1_{*,p}$. Do the same for roles two and
three on the current event, and let $\cR_{*,p}$ be the sum of the three spaces. At
the other prefixes put $\cR_{*,p}=0$.

Let $\pi_p$ be a projection with image $\cR_{*,p}^\perp$ and
$T'_p(x,z)=\ip{\pi_pY_p(x),\Gamma_p(z)}$. By Lemma~\ref{R:lem:xprojection}(2), $T^*-T'$
has bottom slices that are $x$-tag terms, so by Lemma~\ref{R:lem:bottom} $T'\in\Bc_{m,r}$
and $T-T'\in\Ec_{m,r}$. The projection $\pi_p$ depends on $p$ only. On the retained
event, Lemma~\ref{R:lem:xprojection}(2) applied to $\psi X_1$ gives
\begin{equation}\label{R:eq:xkilled}
 z\mapsto\big(x\mapsto\psi X_1T'_p(x,z)\big)\in\Dc_r
\end{equation}
with values in functions of $x$, and likewise for the other two roles.

\subsection{Step F: freezing}\label{R:sec:stepF}
The replica offset $h_1=a'-a$, the partner replica $b'$ and their analogues for the
other roles are, before restriction, uniform and independent of the base triple and
of $p$. Freeze all of them by averaging, and then freeze the total $u$. After this,
$\pi'=(b',u-a-b')$ depends on $a$ alone, and similarly for the other roles. Let $W_*$
be the sum of $W_u$ and the three spaces $W_{u+h_j}$; it has dimension $O(L^s)$. Put
\[
 N_a=M_a-J^1(a,\pi'),\qquad N'_b=M_b-J^2(b,\cdot)-B_u,\qquad N''_c=M_c-J^3(c,\cdot),
\]
using the frozen replicas in the second and third roles. By \eqref{R:eq:unary},
$N_a+N'_b+N''_c=X_1+X_2+X_3+R_\tau$, and $R_\tau$ vanishes modulo $W_*$. By
\eqref{R:eq:xkilled}, on a popular set of $(a,b,p)$, with $c=u-a-b$,
\begin{equation}\label{R:eq:transposable}
 z\mapsto\big(x\mapsto(N_a+N'_b+N''_{u-a-b})T'_p(x,z)\bmod W_*\big)\in\Dc_r .
\end{equation}
Every $a$ occurring here lies in $A$, and $J^1(a,\pi')$ has rows in the cheap space
$\cC_1(a)$, so $N_aT\in F_a+\Ec_{m,r}$ by \eqref{R:eq:commoninput}.

\subsection{Step G: transposition and gluing}\label{R:sec:stepG}
Prune the pairs $(a,p)$ with few $b$, and then the $p$ with few $(a,b)$, keeping a
popular event. At each remaining $p$, Lemma~\ref{R:lem:transpose} applied to
\eqref{R:eq:transposable} gives a popular set $\Omega_p$ of first labels and a bottom table
$G_p\in\Bc_{0,r+1}$ with new chain $(a,z)$ and $G_p(x,a,z)=N_aT'_p(x,z)$ for
$a\in\Omega_p$. Lemma~\ref{R:lem:glue}, applied to $T'$ and the maps $N_a$ into
$V/W_*$, gives $G\in\Bc_{m,r+1}$ and a popular set $\Omega^*$ of pairs $(p,a)$ with
$a\in\Omega_p$ on which $G(p,x,a,z)=N_aT'_p(x,z)$ modulo $W_*$. The table $G$ has
total $m+(r+1)+1=s$ and prefix length $m<n$, so the inner induction hypothesis gives a
subspace $W_G$ of dimension $O(L^s)$ with $G\bmod W_G\in\Ec_{m,r+1}$, all modulo $W_*$.

\subsection{Step H: return}\label{R:sec:stepH}
In the expansion of $G$ modulo $W_*+W_G$ as an error of type $(m,r+1)$, the bottom
error at each $p$ has a tag $\kappa_p(a)$ in the first chain variable $a$. By
Lemma~\ref{R:lem:counts}(1) and averaging, there is $a_0$ such that the set $\Omega^{**}$ of
$(p,a)$ with $(p,a),(p,a_0)\in\Omega^*$ and $\kappa_p(a)=\kappa_p(a_0)$ is popular. For fixed
$a$ let $D^{(a)}$ be the difference $G(\cdot,a,\cdot)-G(\cdot,a_0,\cdot)$ of the glued
slices, taken modulo $W_*+W_G$, with the term of the tag of $a$ omitted from both. The
prefix terms keep their tags, the $x$-tag terms remain $x$-tag terms and the remaining
chain terms keep tags independent of $x$, so $D^{(a)}\in\Ec_{m,r}$ modulo $W_*+W_G$, and
$D^{(a)}_p\equiv G_p(\cdot,a,\cdot)-G_p(\cdot,a_0,\cdot)$ modulo $W_*+W_G$ whenever
$\kappa_p(a)=\kappa_p(a_0)$. The glued slices agree with the local fits only on $\Omega^*$:
$G_p(\cdot,a,\cdot)\equiv N_aT'_p$ modulo $W_*$ for $(p,a)\in\Omega^*$. Both agreements hold
on $\Omega^{**}$, and they are used nowhere else. Let $\bar W=W_*+W_G+\im N_{a_0}$, which has
dimension $O(L^s)$ since $N_{a_0}$ has $d=O(L^{s-1})$ columns. For $(p,a)\in\Omega^{**}$,
\[
 N_aT'_p\equiv N_aT'_p-N_{a_0}T'_p\equiv G_p(\cdot,a,\cdot)-G_p(\cdot,a_0,\cdot)\equiv
 D^{(a)}_p\pmod{\bar W}.
\]
For $a$ in a popular set the fibre of $\Omega^{**}$ is popular, and
Lemma~\ref{R:lem:agreement} gives $N_aT'\bmod\bar W\in\Ec_{m,r}$. Since $T-T'$ is an error,
$N_aT\bmod\bar W$ is an error, hence so is $F_a\bmod\bar W$, for a popular set of $a$.
Lemma~\ref{R:lem:tabletranslation} and \eqref{R:eq:outer} give $F\bmod\bar W\in\Ec_{n,r}$.
The total quotient $\cW_s+\bar W$ has dimension $O(L^s)$, and only a bounded number of
quotients was taken. This completes the induction and proves
Theorem~\ref{R:thm:return}.

\begin{remark}
No density threshold of an earlier step depends on the output of a later
induction: every pruning uses the density already established, and the
constants $c_s$, $\eps$, $c_0$ and $b_0$ are fixed from $s$, $c$ and the constants of
smaller totals before the argument starts. The proof never counts the possible
values of a whole function of many variables, and never uses the size of $H$, of
the other groups, or of the output space.
\end{remark}

\section{From return theorems to cubes}\label{R:sec:cubes}

\emph{What this section proves.} Theorem~\ref{R:thm:main} and the sharpness
Theorem~\ref{R:thm:sharp}. The first three subsections are stated with an
allowance, so that they serve Section~\ref{R:sec:metriccubes} as well.
\emph{The idea.} A popular $(k-1)$-fold difference $\eta$ of $q$, regarded as a
function of the $k-1$ steps, satisfies an additive condition on every dense subset of
every line. This is enough to extend $\eta$ to an ordered regular chain, which the
return theorem reduces to tags modulo a small space, and the tags are removed at
the corners of a combinatorial box.

\subsection{The hereditary line condition}\label{R:sec:line}
Let $Z_1,\ldots,Z_s$ be finite abelian groups, $Z=Z_1\times\cdots\times Z_s$ and
$D\subseteq Z$. A \emph{line} of $D$ in direction $i$ is the set of points of $D$ with
prescribed coordinates other than the $i$-th, identified with a subset of $Z_i$.

\begin{definition}[Hereditary line condition]\label{R:def:line}
Let $\eta:D\to\cW$ be a map into an abelian group, $\cD\subseteq\cW$ symmetric with
$0\in\cD$, and $\kappa>0$, $C_0\ge1$. The map $\eta$ satisfies the \emph{hereditary
line condition} with constants $(\kappa,C_0)$ and errors $\cD$ if for every direction
$i$, every line $\ell$ in direction $i$ and every $U\subseteq\ell$ of density $\beta$ in
$Z_i$, at least $\kappa\beta^{C_0}|Z_i|^3$ quadruples $(t_1,t_2,t_3,t_4)\in U^4$ satisfy
$t_1+t_2=t_3+t_4$ and $\eta(t_1)+\eta(t_2)-\eta(t_3)-\eta(t_4)\in\cD$.
\end{definition}

The condition passes to restrictions of $\eta$ to subsets of $D$, and to the maps
obtained by fixing some coordinates. For $s=0$ it is empty.

\begin{lemma}[Derivative atoms]\label{R:lem:atoms}
Let $k\ge2$, let $q:A\to V$ with $A\subseteq H$, let $\cP_0\subseteq V$ be symmetric
with $0\in\cP_0$, and let $\cC$ be a set of at least $|H|^{k+1}/K$ cubes internal to
$A$ with $\partial q(c)\in\cP_0$ for $c\in\cC$. For $t\in H^{k-1}$ and $x$ with
$(x;t)$ internal put $\phi_t(x)=\partial q(x;t)$. There are a set $T\subseteq
H^{k-1}$ of density at least $1/(2K)$ and, for $t\in T$, an actual value
$\eta(t)=\phi_t(x_t)$ such that
\[
 \PP_y\big((y;t)\text{ internal and }\phi_t(y)-\eta(t)\in\cP_0\big)\ge1/(2K)\qquad(t\in T).
\]
The map $\eta$ satisfies the hereditary line condition on $T$ with constants
$((2K)^{-4},4)$ and errors $4\cP_0$.
\end{lemma}

\begin{proof}
For a cube $(x;t,h)$ we have $\partial q(x;t,h)=\phi_t(x+h)-\phi_t(x)$, and its two
faces are internal when the cube is. For fixed $t$ the points $x$ and $y=x+h$ are
independent and uniform. Let $p_t$ be the probability that both faces are internal
and $\phi_t(y)-\phi_t(x)\in\cP_0$; then $\E_tp_t\ge1/K$, and for each $t$ some $x_t$
gives conditional probability at least $p_t$ over $y$. Let $T$ be the set where
$p_t\ge1/(2K)$; as $p_t\le1$, it has density at least $1/(2K)$.

Fix a direction $i$ and the other coordinates $t_{-i}$, and let $g(x)=\partial
q(x;t_{-i})$ where the $(k-2)$-face is internal, so that $\phi_{(t_{-i},h)}(x)=g(x+h)-g(x)$.
Let $U$ be a subset of density $\beta$ of the line. Join $x$ and $y$ in a bipartite
graph on two copies of $H$ when $h=y-x\in U$, $g$ is defined at $x$ and $y$, and
$g(y)-g(x)-\eta(h)\in\cP_0$, where $\eta(h)$ abbreviates $\eta(t_{-i},h)$. There are at
least $\beta|H|^2/(2K)$ edges, so by Lemma~\ref{R:lem:counts}(3) there are at least
$(\beta/(2K))^4|H|^4$ closed walks $x,y,x',y'$ with edges $(x,y)$, $(x',y)$, $(x',y')$ and
$(x,y')$. Their steps $h_1=y-x$, $h_2=y-x'$, $h_3=y'-x'$, $h_4=y'-x$ satisfy
$h_1+h_3=h_2+h_4$, and the $g$ terms cancel in
$\eta(h_1)-\eta(h_2)+\eta(h_3)-\eta(h_4)$, which therefore lies in $4\cP_0$. Given the
steps, $x$ determines the walk, so at least $(\beta/(2K))^4|H|^3$ quadruples arise.
\end{proof}

\subsection{Extension to an ordered chain}
\begin{lemma}[Chain lift]\label{R:lem:lift}
Let $\cP$ be an allowance, let $\eta:D\to V$ with $|D|\ge\sigma|Z|$ satisfy the
hereditary line condition with constants $(\kappa,C_0)$ and errors $\cP$, where
$\kappa,\sigma\ge K^{-c}$ and $C_0\le c$. There are $F\in\Ac_s^{J}[\cP^+]$ and
$\Omega\subseteq D$ with $|\Omega|\ge K^{-C}|Z|$ such that $F=\eta$ on $\Omega$, where
$J\le K^C$ and $C=C(s,c)$. In family (H), every value of $F$ is a signed sum of a
bounded number of values of $\eta$.
\end{lemma}

\begin{proof}
We extend the variables from the last to the first. At stage $j$ we have a popular
set $\cW_j$ of prefixes $w\in Z_1\times\cdots\times Z_{s-j}$ and, for $w\in\cW_j$, a chain
$F^{(w)}\in\Ac_j[\cP_j]$ in the last $j$ variables, with $\cP_j$ a bounded multiple of
$\cP$, and a popular set $\Omega^{(w)}$ of suffixes, contained in the fibre of $D$
over $w$, on which $F^{(w)}=\eta(w,\cdot)$. Stage $0$ is $\cW_0=D$ with constant chains.

Given stage $j$, write $w=(w',t)$ with $t\in Z_{s-j}$ and keep the $w'$ for which the
set $T_{w'}$ of $t$ with $(w',t)\in\cW_j$ is popular. For a suffix $y$ let $D_y$ be the
set of $t\in T_{w'}$ with $y\in\Omega^{(w',t)}$; it is a subset of a line of $D$ in
direction $s-j$. By the line condition and Jensen's inequality over $y$, a popular
number of quadruples $Q=(t_1,t_2,t_3,t_4)$ with $t_1+t_2=t_3+t_4$ have a popular set
$Y_Q$ of $y$ at which all four $t_i$ lie in $D_y$ and the alternating sum of $\eta$ lies
in $\cP$. On $Y_Q$ the alternating sum of the four chains $F^{(w',t_i)}$ equals that of
$\eta$, so it lies in $\cP$, and Lemma~\ref{R:lem:vanishing} puts it in $\Dc_j[\cP'_j]$.
Lemma~\ref{R:lem:extension}, applied to $t\mapsto F^{(w',t)}$ with $\cD=\Dc_j[\cP'_j]$,
gives a popular $S_{w'}\subseteq T_{w'}$ and a total family agreeing with
$F^{(w',t)}$ on $S_{w'}$, whose members are signed sums of three of the $F^{(w',t)}$
and whose defects are signed sums of seven plus $768\cD$. This family is a chain
$F^{(w')}\in\Ac_{j+1}[\cP_{j+1}]$. Put
$\Omega^{(w')}=\{(t,y):t\in S_{w'},\ y\in\Omega^{(w',t)}\}$. After $s$ stages the chain $F$
and the set $\Omega$ are as required.
\end{proof}

\subsection{Corners}
\begin{lemma}[Corners]\label{R:lem:corners}
Let $\eta:\Omega\to V$ with $|\Omega|\ge\sigma|Z|$, and suppose $\eta=e+w$ on $\Omega$, where
$e\in\Dc_s^J$ is pure and $w(z)\in\cP$. There are $z^0\in Z$ and a set
$\cX\subseteq\Omega$ with $|\cX|\ge\sigma^{2^s}J^{-s2^{s-1}}|Z|$ such that for $x\in\cX$
all corners $x^S$, $S\subseteq\{1,\ldots,s\}$, lie in $\Omega$ and
\[
 \sum_{S}(-1)^{|S|}\eta(x^S)\in2^s\cP .
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{R:lem:collisions} with trivial $\Xi$, $\cG=\Omega$ and the tags of $e$.
The alternating sum of $e$ over the corners vanishes on $\cG'$, as noted after that
lemma, and the alternating sum of $w$ lies in $2^s\cP$.
\end{proof}

For $S\ne\emptyset$ the corner $x^S$ has its coordinates in $S$ fixed, so
$\eta(x^S)=\eta_S(x_{S^c})$ for the \emph{slice map} $\eta_S(y)=\eta(y,z^0_S)$, a map of
$|S^c|<s$ variables. Slice maps inherit the hereditary line condition. The next
proposition is the rank form of capture; Proposition~\ref{R:prop:boxcapture} is the
bounded form.

\begin{proposition}[Rank capture]\label{R:prop:corners}
For all $s\ge0$ and $c\ge1$ there is $C=C(s,c)$ with the following property. Let
$\eta:D\to V$ take values in a real vector space, with $|D|\ge K^{-c}|Z|$, satisfy the
hereditary line condition with constants $(\kappa,C_0)$, $\kappa\ge K^{-c}$, $C_0\le c$,
and errors $\{0\}$. There are $D'\subseteq D$ with $|D'|\ge K^{-C}|Z|$ and a subspace
$E\le V$ with $\dim E\le CL^s$ and $\eta(D')\subseteq E$.
\end{proposition}

\begin{proof}
For $s=0$ the set $D$ is the single point of $Z$ and $E=\spn\{\eta\}$. Let $s\ge1$.
Lemma~\ref{R:lem:lift} gives $F\in\Ac_s$ equal to $\eta$ on a popular $\Omega$, and
Theorem~\ref{R:thm:return} with $n=s-1$, $r=0$ gives $W_1$ with $\dim W_1=O(L^s)$ and
$F\bmod W_1\in\Dc_s$. Lemma~\ref{R:lem:corners} in $V/W_1$, with $\cP=\{0\}$, gives $z^0$
and a popular $\cX$ on which
\[
 \eta(x)\in W_1+\spn\{\eta_S(x_{S^c}):\emptyset\ne S\subseteq\{1,\ldots,s\}\}.
\]
Treat the $2^s-1$ sets $S$ in turn, with a current popular set $\cX_{\rm cur}$,
initially $\cX$. Let $\cY_S$ be the set of $y$ whose fibre $\{x\in\cX_{\rm
cur}:x_{S^c}=y\}$ has at least half the density of $\cX_{\rm cur}$; it is popular by
Lemma~\ref{R:lem:prune}, and $\cY_S$ lies in the domain of $\eta_S$ because the corners lie
in $\Omega$. By induction on $s$, applied to $\eta_S$ on $\cY_S$, there are a popular
$\cY'_S$ and a space $E_S$ of dimension $O(L^{s-1})$ containing $\eta_S(\cY'_S)$. Replace
$\cX_{\rm cur}$ by its points with $x_{S^c}\in\cY'_S$, which keeps it popular. At the
end take $D'=\cX_{\rm cur}$ and $E=W_1+\sum_SE_S$.
\end{proof}

\subsection{Proof of Theorem~\ref{R:thm:main}}\label{R:sec:proofmain}
\begin{proposition}\label{R:prop:single}
For every $k\ge1$ and $c\ge1$ there is $C'_{k,c}$ with the following property. Let
$A\subseteq H$, let $\cC$ be a set of at least $|H|^{k+1}/K^c$ cubes internal to $A$,
let $V$ be a real vector space and $q:A\to V$ with $\partial q=0$ on $\cC$. Then
there is $A'\subseteq A$ with $|A'|\ge K^{-C'_{k,c}}|H|$ and $\dim\spn q(A')\le
C'_{k,c}L^{k-1}$.
\end{proposition}

\begin{proof}
For $k=1$, cubes are pairs $(x,x+h)$ with $q(x)=q(x+h)$. The probability that two
independent uniform points of $H$ both lie in $A$ and have equal values is
$\sum_v\mu(v)^2\le\max_v\mu(v)$, where $\mu(v)=|q^{-1}(v)|/|H|$, and it is at least
$K^{-c}$. So some fibre has density at least $K^{-c}$, and on it the rank is at
most one.

Let $k\ge2$ and assume the proposition for $k-1$ and every exponent. Apply
Lemma~\ref{R:lem:atoms} with $\cP_0=\{0\}$ and with $K^c$ in place of $K$: it gives $T$ of
density at least $1/(2K^c)$ and $\eta$ with the hereditary line condition, constants
$((2K^c)^{-4},4)$ and exact errors. Proposition~\ref{R:prop:corners} with $s=k-1$, whose
hypotheses hold with the exponent $4c+4$ because $(2K^c)^4\le K^{4c+4}$, gives $T'\subseteq T$ with $\dens(T')\ge K^{-a}$, where $a$ depends only on
$k$ and $c$, and a space $E$ of dimension $O(L^{k-1})$ with $\eta(T')\subseteq E$. The
$(k-1)$-cubes $(y;t)$ with $t\in T'$, internal to $A$ and with $\partial q(y;t)=\eta(t)$,
have density at least $\dens(T')/(2K^c)\ge K^{-(a+c+1)}$, and $\partial q\in E$ on them.
Apply the case $k-1$ with exponent $a+c+1$ to $q\bmod E$, which is exact on these
cubes; it gives a popular $A'$ on which $q\bmod E$ has rank $O(L^{k-2})$, so $q$ has
rank at most $\dim E+O(L^{k-2})=O(L^{k-1})$ there. The constants depend only on $k$
and $c$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{R:thm:main}]
Let $V_\cC$ be the rational vector space with basis $(e_a)_{a\in A}$ modulo the
span of the alternating sums $\sum_\omega(-1)^{k-|\omega|}e_{x+\omega\cdot h}$ over
$(x;h)\in\cC$, and let $q_\cC(a)$ be the class of $e_a$. Apply
Proposition~\ref{R:prop:single} with $c=1$ to $q_\cC$, viewed in $V_\cC\otimes\R$, and
let $A'$ be the resulting set; it depends only on $\cC$. Linearly independent
vectors of $V_\cC$ remain independent in $V_\cC\otimes\R$, so
$\dim_\Q\spn q_\cC(A')\le C'_{k,1}L^{k-1}$. Now let $V$, $E$ and $q$ be as in the theorem.
The linear map $V_\cC\to V/E$ sending $q_\cC(a)$ to $q(a)+E$ is well defined, since it
kills every alternating sum over $\cC$, and it maps $\spn q_\cC(A')$ onto the image of
$\spn q(A')$ in $V/E$. Hence $\dim\spn q(A')\le\dim E+C'_{k,1}L^{k-1}$.
\end{proof}

\subsection{Sharpness}\label{R:sec:sharp}
We use the zero bound of Schwartz and Zippel in the following elementary form.

\begin{lemma}\label{R:lem:sz}
A nonzero polynomial $P\in\Q[y_1,\ldots,y_m]$ of degree at most $d$ vanishes at no
more than $dn^{m-1}$ points of $S^m$, for any $S\subseteq\Q$ with $|S|=n$.
\end{lemma}

\begin{proof}
Induct on $m$; the case $m=1$ is the bound on the number of roots. Write
$P=\sum_{j\le d'}P_j(y_1,\ldots,y_{m-1})y_m^j$ with $P_{d'}\ne0$ of degree at most $d-d'$.
At most $(d-d')n^{m-2}\cdot n$ points have $P_{d'}(y')=0$, and for each other $y'$ at
most $d'$ values of $y_m$ are zeros.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{R:thm:sharp}]
Fix $k\ge2$ and $C\ge1$, let $m$ be large, and let $r=\binom{m+k-2}{k-1}$ be the
number of monomials of degree $k-1$ in $m$ variables. Note
$r\ge(m/(k-1))^{k-1}$. In both constructions we take
\[
 b=2^{m^2},\qquad K=2^{(2m+1)2^k},\qquad L=\log(2K)\le m2^{k+2},
\]
so that one value of $K$ serves both families of groups.

\emph{Products of cyclic groups.} Let $H=(\Z/b\Z)^m$, where $4$ divides $b$, and
$A=\{0,\ldots,b/4-1\}^m$, read as integer vectors. If $a+a'=a''+a'''$ in $H$ with all
four in $A$, then the coordinates of $a+a'-a''-a'''$ have absolute value below $b/2$,
so the relation holds in $\Z^m$. Every square face of an internal cube is such a
relation, so the integer vertices of an internal cube form a cube in $\Z^m$, and every
polynomial of degree at most $k-1$ has vanishing $k$-th difference on it. Let $q(x)$ be
the vector of the $r$ monomials of degree $k-1$ in $x$. As $A$ has density $4^{-m}$,
\eqref{R:eq:cubeineq} shows that at least $4^{-m2^k}|H|^{k+1}\ge|H|^{k+1}/K$ cubes are internal. If
$A'\subseteq A$ has $|A'|\ge K^{-C}|H|$ and $\dim\spn q(A')<r$, then a nonzero
homogeneous polynomial of degree $k-1$ vanishes on $A'$, so by Lemma~\ref{R:lem:sz}
$|A'|\le(k-1)(b/4)^{m-1}$. This is smaller than $K^{-C}b^m$ once
$b>(k-1)K^C$, which holds for $b=2^{m^2}$ when $m$ is large. Hence
$\dim\spn q(A')=r\ge(m/(k-1))^{k-1}\ge c_kL^{k-1}$.

\emph{Groups of prime order.} By Bertrand's postulate there is a prime
$b^m<p<2b^m$. Let $H=\Z/p\Z$, and let $A$ consist of the integers in $[0,b^m)$ all of whose
$m$ digits in base $b$ lie in $[0,b/4)$; let $u(x)\in\Z^m$ be the digit vector. Elements of
$A$ are below $b^m/4$, so a relation $x+y=z+w$ in $H$ between elements of $A$ holds in
$\Z$, and since digit sums stay below $b/2$ there are no carries, so
$u(x)+u(y)=u(z)+u(w)$. As before, $q=(\text{monomials of degree }k-1\text{ in }u)$
has $\partial q=0$ on every internal cube. Now $|A|/p>4^{-m}/2$, so by
\eqref{R:eq:cubeineq} at least $(4^{-m}/2)^{2^k}|H|^{k+1}=|H|^{k+1}/K$ cubes are internal.
Since $u$ is injective and $|A'|\ge K^{-C}p>K^{-C}b^m$, the argument with
Lemma~\ref{R:lem:sz} applies verbatim.

\emph{Scalar integer labels.} In the prime order case let $v_0,\ldots,v_{r-1}$ be the
monomials, so $0\le v_j<b^{k-1}$, and put $q_\Z(x)=\sum_{j<r}\Delta_0^jv_j(x)$ with
$\Delta_0=2^{2^m}$. Then $\partial q_\Z=0$ on every internal cube, and
$M=|q_\Z(A)|\le b^m$, so $\log(2MK)=O(m^3)$. Let $A'\subseteq A$ have $|A'|\ge K^{-C}|H|$,
and suppose $q_\Z(A')$ lies in an integral progression with generators
$g_1,\ldots,g_{r'}$, $r'<r$, and side $N\le2^{(\log(2MK))^C}$. Choose $x_1,\ldots,x_r\in A'$
with $v(x_1),\ldots,v(x_r)$ linearly independent, which is possible by the previous
paragraph, and write $q_\Z(x_i)=\sum_ln_{il}g_l$ with $|n_{il}|\le N$. The integer matrix
$(n_{il})$ has rank less than $r$, so by Cramer's rule there is a nonzero $c\in\Z^r$ with
$\sum_ic_in_{il}=0$ for all $l$ and $|c_i|\le(rN)^r$. Then $\sum_ic_iq_\Z(x_i)=0$, that is
$\sum_j\Delta_0^je_j=0$ with $e_j=\sum_ic_iv_j(x_i)$ and $|e_j|\le r(rN)^rb^{k-1}<\Delta_0/2$ for
$m$ large, since $\log((rN)^rb^{k-1})$ is polynomial in $m$. Uniqueness of balanced
base-$\Delta_0$ expansions forces all $e_j=0$, so $\sum_ic_iv(x_i)=0$, a contradiction. Hence
$r'\ge r\ge c_kL^{k-1}$.
\end{proof}

\section{The return theorem with bounded coefficients}\label{R:sec:heightreturn}

\emph{What this section proves.} Theorem~\ref{R:thm:hreturn}: a split regular table
whose errors lie in a box plus a cost ball, and whose values come from a moderate
alphabet, is an error modulo one box on a short list, again up to a cost ball.
\emph{How.} The skeleton is that of Section~\ref{R:sec:sharpreturn}. Subspaces are
replaced by allowances $\cA(W,\beta,R)$, and three steps change: inputs of arbitrary
linear maps are made exact by a coordinate lift, the common input comes from the
rational network lemma, and comparisons at a fixed total use independent anchors.
Every linear system below is solved in a coordinate space of short dimension with
short data; the output vectors are never unknowns.

\subsection{Conventions}\label{R:sec:hconv}
In this section allowances are of family (H). Let $Q\ge2+\log(2K)$ and fix an input
exponent $c\ge1$. A quantity is \emph{short} if it is at most $Q^C$ and \emph{moderate}
if at most $2^{Q^C}$, where $C$ depends only on the structural integers and on $c$; in
hypotheses, short and moderate are meant with the exponent $c$ itself. We fix an
\emph{alphabet} $\Omega\subseteq V$ with $|\Omega|\le2^{Q^c}$. A vector has \emph{short
provenance} if it is a rational combination of a short number of elements of
$\Omega$ with coefficients of short bit length; the set of such vectors is moderate.
For tuples in $V^t$ with $t$ short we use the alphabet of the tuples $e_i\otimes\omega$
with one nonzero entry $\omega\in\Omega$; it is moderate, and a tuple has short provenance
exactly when its entries have. Some bound on the input exponents is necessary: the
chain $f(t)=[t]$ on $\Z/2^{Q^p}\Z$, the lift to $\{0,\ldots,2^{Q^p}-1\}$, has $J=K=2$,
while a tag with $K^C$ values and a box on $Q^C$ vectors with coefficients of $Q^C$
bits account for at most $2^{O(Q^{2C+1})}$ of its $2^{Q^p}$ values.

A \emph{short coordinate table} has values in $\Q^d$ with $d$ short and entries of
short bit length; a \emph{short bottom input} is a short coordinate table. Its values
need not span: differences, concatenations and projections of inputs destroy
spanning, and when spanning is needed we normalize by Lemma~\ref{R:lem:normalize}. A
split regular table is \emph{admissible} if all its values have short provenance and
all its bottom inputs are short. We may take palettes to consist of actual defects,
which squares the tag bound and replaces $\cA$ by $2\cA$ on the
same list. We enlarge both budgets before using actual defects and
rename them, keeping the input exponents bounded in terms of the original
ones. Admissibility is preserved.

\begin{theorem}[Return with bounded coefficients]\label{R:thm:hreturn}
For all $n,r\ge0$ and $c\ge1$ there is $C=C(n+r+1,c)$ with the following property.
Let $\cA=\cA(W,\beta,R)$ with $W$ a list of at most $Q^c$ vectors of short
provenance and $\beta\le Q^c$, and let $F\in\Bc^J_{n,r}[\cA]$ be admissible with
$J\le K^c$, shortness and provenance being meant with the exponent $c$. Then
$F\in\Ec_{n,r}^{K^C}[\cA(P,Q^C\beta,Q^CR)]$ for a list $P\supseteq W$ of at most $Q^C$
vectors of short provenance. Moreover every chain $f\in\Ac^J_{s}[\cA]$ whose values have
short provenance lies in $\Dc_s^{K^C}[\cA(P,Q^C\beta,Q^CR)]$ for such a list.
\end{theorem}

The proof is by induction on the total $s=n+r+1$; for a fixed total we prove the
cases $n=0,1,\ldots,s-1$ in turn, and then the chain statement for $\Ac_s$. The
case $n=0$ uses the chain statement of total $s-1$, and the chain statement of total
$0$ holds with $P$ consisting of $W$ and the constant. In this section
\emph{enlargement} means replacing $(\beta,R)$ by $(Q^C\beta,Q^CR)$ and adding to the
list a short number of vectors of short provenance; a bounded number of
enlargements is an enlargement. We write $\cA^+$ for an enlargement of $\cA$. An
enlargement \emph{on the list $W$} adds no vectors.

\subsection{Normal form of bottom inputs}
\begin{lemma}[Normalization]\label{R:lem:normalize}
Let $F\in\Bc^J_{n,r}[\cA]$ with $\cA=\cA(W,\beta,R)$, and let its bottom inputs $Y_p$ have
dimension at most $a$ and entries of bit length at most $\beta$. At every prefix $p$
choose $x_1,\ldots,x_t$ with $Y_p(x_1),\ldots,Y_p(x_t)$ a basis of the span of the values of
$Y_p$, let $\lambda_p(x)\in\Q^t$ be the coordinates of $Y_p(x)$ in this basis, and put
$\tilde\Gamma_p(z)=(F_p(x_k,z))_{k\le t}$. Then $F_p(x,z)=\ip{\lambda_p(x),\tilde\Gamma_p(z)}$, and
with these inputs and chains $F\in\Bc^J_{n,r}[\cA(W,\beta',aR)]$, where
$\beta'=4a^2(\beta+\log(2a))$. The input $\lambda_p$ spans $\Q^t$ and has at most $J$ defect
values, the values of $\tilde\Gamma_p$ are values of $F$, and the tags of $\tilde\Gamma_p$ are
those of the chain of $F$ at $p$.
\end{lemma}

\begin{proof}
Since $Y_p(x)=\sum_k\lambda_{p,k}(x)Y_p(x_k)$, we have
$F_p(x,z)=\sum_k\lambda_{p,k}(x)\ip{Y_p(x_k),\Gamma_p(z)}=\ip{\lambda_p(x),\tilde\Gamma_p(z)}$, and
$\lambda_p(x_k)$ is the $k$-th unit vector. The map $\lambda_p$ is a linear image of $Y_p$, so
its additive defects are images of those of $Y_p$. Clearing the denominators of $t$
independent rows of the system $\sum_k\lambda_kY_p(x_k)=Y_p(x)$ row by row gives an integer
system with entries of at most $(t+2)\beta$ bits, and Cramer's rule with Hadamard's
inequality bounds the bit length of $\lambda_p(x)$ by $3t^2\beta+t\log t\le\beta'$. The chain
$\tilde\Gamma_p$ is the image of $\Gamma_p$ under the linear map
$(v_i)_{i\le a}\mapsto(\sum_iY_p(x_k)_iv_i)_{k\le t}$, which by Lemma~\ref{R:lem:closure} maps
$\cA^a$ into $\cA(W,2a\beta+\log a,aR)^t$; Lemma~\ref{R:lem:closurerules}(1) shows that
$\tilde\Gamma_p$ is a regular chain with this allowance and the same tags. The prefix
structure of $F$ is unchanged.
\end{proof}

When $a$ and $\beta$ are short, as for admissible tables, the new allowance is an
enlargement of $\cA$ on the list $W$; the radius grows by the factor $a$, the length of
the raw input. Normalized tables of admissible tables are admissible, since the
values of $\tilde\Gamma_p$ are tuples of values of $F$.

\subsection{Tag-difference operators}
\begin{lemma}\label{R:lem:tagdiff}
Let $e^{(1)},\ldots,e^{(q)}\in\Ec^J_{n,r}$ be pure errors, $s=n+r+1$. There is a linear
operator $\mathfrak D$ on functions of $(p,x,z)$ of the form
$\mathfrak Df(\zeta)=\sum_{\sigma}\pm f(\sigma(\zeta))$, a signed sum of $2^s$ values at
points depending on $\zeta$, such that $\mathfrak De^{(i)}=0$ for all $i$ and
$f-\mathfrak Df\in\Ec_{n,r}^{J^{q2^s}}$ is pure for every $f$. If
$F\in\Bc^J_{n,r}[\cP]$, then $\mathfrak DF\in\Bc^{J'}_{n,r}[2^s\cP]$ with $J'\le
J^{O_s(q)}$. The bottom inputs of $\mathfrak DF$ are concatenations of $2^n$ bottom inputs
of $F$, at various prefixes, minus their values at a representative of the joint
$x$-tag class; they are short if those of $F$ are, but they need not span even if
those of $F$ do.
\end{lemma}

\begin{proof}
We define $\mathfrak D$ by recursion along the variables. At the first prefix
variable let $\kappa$ be the tuple of first tags of the $e^{(i)}$, choose a
representative $\varrho(p_1)$ of the class of $p_1$, and put
$\mathfrak Df(p_1,\cdot)=\mathfrak D^{(p_1)}(f(p_1,\cdot)-f(\varrho(p_1),\cdot))$, where
$\mathfrak D^{(p_1)}$ is constructed for the $2q$ suffix errors obtained from
$e^{(i)}(p_1,\cdot)$ and $e^{(i)}(\varrho(p_1),\cdot)$ by removing their first-tag terms. At the
bottom, subtract the value at a representative $x_0(x)$ of the joint $x$-tag of $x$,
and then apply an operator for the chain $z$ constructed for the chain parts regarded
as functions of $z$ with values in functions of $x$; this operator does not depend on
$x$. The first-tag terms cancel because $\kappa(p_1)=\kappa(\varrho(p_1))$, and the claims
about $\mathfrak De^{(i)}$ and $f-\mathfrak Df$ follow by induction, since
$f-\mathfrak Df=f(\varrho(p_1),\cdot)+(1-\mathfrak D^{(p_1)})(f(p_1,\cdot)-f(\varrho(p_1),\cdot))$
and the first term depends on $p_1$ only through its tag.

For the second claim induct as well. The slice $(\mathfrak DF)_{p_1}$ is
$\mathfrak D^{(p_1)}$ applied to $F_{p_1}-F_{\varrho(p_1)}\in\Bc^{J^2}_{n-1,r}[2\cP]$, so it is split
regular by the induction hypothesis for the suffix operator $\mathfrak D^{(p_1)}$; we apply
the induction to the operator itself, because subtracting an arbitrary suffix error
from a regular table need not preserve regularity. Its defect in $p_1$ is that of $F$
minus $F_{\varrho(a)}+F_{\varrho(b)}-F_{\varrho(a+b)}$, one of at most $J^{3q}$ functions, minus a
sum of three pure suffix errors $(1-\mathfrak D^{(\cdot)})(\cdots)$, so it lies in an enlarged
palette plus errors. At the bottom, $\ip{Y(x),\Gamma(z)}$ becomes
$\ip{Y(x)-Y(x_0(x)),\mathfrak D_z\Gamma(z)}$. The defects of $Y\circ x_0$ depend only on the
classes of $x$, $x'$ and $x+x'$, so $Y-Y\circ x_0$ has a bounded power of $J$ defect values;
the difference of two rational entries of at most $\beta$ bits takes at most
$2\beta+1$ bits, and the resulting values need not span. The chain
$\mathfrak D_z\Gamma$ is regular by the chain case. Along the prefix the inputs of
$F_{p_1}-F_{\varrho(p_1)}$ are the concatenations of two inputs of $F$, which gives the
description of the bottom inputs and fits the budget of $2^s\cP$.
\end{proof}

\subsection{An exact coordinate lift}
\emph{In words.} Once a table is known to be an error modulo a box, it can be
written as a short list applied to a short coordinate table whose regularity is
exact, with a remainder that uses only the original list $W$. Arbitrary linear maps
can then be applied to the coordinates.

\begin{lemma}[Exact lift]\label{R:lem:exactlift}
Let $\cA=\cA(W,\beta,R)$ and let $F\in\Bc^J_{n,r}[\cA]$ be admissible. Suppose
$F\in\Ec_{n,r}^J[\cA(P,\beta_1,R_1)]$ for a short list $P$ of short provenance, with
$\beta_1$ short. Then
\[
 F=Ub+e,\qquad e\in\Ec_{n,r}^{J'}\big[\cA(W,Q^C(\beta+\beta_1),Q^C(R+R_1))\big],
\]
where $U$ is a short list of short provenance, $b$ is a short coordinate table in
$\Bc_{n,r}^{J'}[\{0\}]$ whose bottom inputs span, and $J'\le J^{O_s(1)}$. The error $e$
uses only the original list $W$: no vector of $P$ survives in it.
\end{lemma}

The strengthening matters: an error allowed on a list $P_h$ depending on a slice $h$
would permit the vacuous choice $U=0$, $b=0$, $e=F$, and could not be combined across
slices in the network lemma.

\begin{proof}
Write $F=e_0+Pc_0+\varrho$, where $e_0$ is pure, $c_0$ is a coordinate table with entries
of bit length at most $\beta_1$, and $\cost(\varrho)\le R_1$ pointwise. Let $\mathfrak D$ kill
$e_0$ (Lemma~\ref{R:lem:tagdiff}) and put $F'=\mathfrak DF$, $b'=\mathfrak Dc_0$. Then $F-F'$ is a
pure error, $F'=Pb'+\mathfrak D\varrho$ with $\cost(\mathfrak D\varrho)\le2^sR_1$, $b'$ is short,
and $F'\in\Bc_{n,r}[2^s\cA]$ has short, possibly nonspanning, bottom inputs $Y'_p$.

We collect vectors in the coordinate space $\Q^{|P|}$, and for each we bound $Pv$ by an
allowance on the list $W$. \emph{(i) Prefix defects.} At every prefix level $j$, for
every value of the earlier prefix variables and every pair $(a,b)$ at level $j$, let
$(a_i,b_i)$ be a fixed reference pair with the same palette index $i$ in $F'$. The
difference $\Delta$ of the two defects of $F'$ is a suffix error with allowance
$2^{s+1}\cA$. Let $\mathfrak D'$ be a suffix operator killing the pure part of $\Delta$; then
$\mathfrak D'\Delta(\zeta)$ lies in the class allowance $2^{2s+1}\cA$,
by applying the closure rule to at most $2^s$ signed entries of the allowance
$2^{s+1}\cA$. For every
point $\zeta$ of the suffix, the vector $v=\mathfrak D'(\delta b'(a,b)-\delta b'(a_i,b_i))(\zeta)$ is
short, and
\[
 Pv=\mathfrak D'\Delta(\zeta)-\mathfrak D'\big(\delta\mathfrak D\varrho(a,b)-\delta\mathfrak D\varrho(a_i,b_i)\big)(\zeta),
\]
where the last term is a signed sum of at most $6\cdot2^{2s}$ values of $\varrho$, each of
cost at most $R_1$. By Lemma~\ref{R:lem:closure},
$Pv\in\cA(W,2^{2s+2}\beta,2^{2s+1}R+6\cdot2^{2s}R_1)$: its box part comes only from the
original allowance. Collect all such $v$. \emph{(ii) Bottom evaluations.} At every
prefix $p$, choose $x_1,\ldots,x_t$ with $Y'_p(x_1),\ldots,Y'_p(x_t)$ a basis of the span of
the values of $Y'_p$, and let $\lambda_p(x)$ be the coordinates of $Y'_p(x)$, which are
short. Then $F'_p(x,z)=\sum_k\lambda_{p,k}(x)F'_p(x_k,z)$ exactly, so the short vector
$v=b'_p(x,z)-\sum_k\lambda_{p,k}(x)b'_p(x_k,z)$ has
$Pv=-\mathfrak D\varrho_p(x,z)+\sum_k\lambda_{p,k}(x)\mathfrak D\varrho_p(x_k,z)$, of cost at most $(1+t)2^sR_1$
by subadditivity and scalar invariance; collect it. \emph{(iii) Bottom chains.} The
tuple $(F'_p(x_k,\cdot))_k$ is the normalized chain of Lemma~\ref{R:lem:normalize}: a regular
chain with joint tags whose allowance is an enlargement of $2^s\cA$ on the list $W$, the
radius being multiplied by at most the dimension of $Y'_p$. Collect for it, entry by entry and with one
operator for all entries, the vectors of type (i); as there, each collected $v$ has
$Pv$ in an allowance on $W$.

Let $\Sigma$ be the span of all collected vectors and choose a basis of $\Sigma$ among
them. As in the proof of Lemma~\ref{R:lem:regular}, there are an integer matrix $\pi$
with kernel $\Sigma$ and a rational $\sigma$ with $\pi\sigma=\id$, both short, and for every
short $w$ the vector $(1-\sigma\pi)w\in\Sigma$ is a combination of at most $|P|$ basis vectors
with coefficients of short bit length. Put $b=\pi b'$ and $U=P\sigma$. Then
\[
 F'-Ub=P(1-\sigma\pi)b'+\mathfrak D\varrho
\]
is at every point $\mathfrak D\varrho$ plus a short combination of at most $|P|$ vectors $Pv$
with $v$ collected, so Lemma~\ref{R:lem:closure} puts it pointwise in
$\cA(W,Q^C(\beta+\beta_1),Q^C(R+R_1))$; the bit lengths of the coefficients depend on
$\beta_1$ through those of $b'$. All collected vectors are killed by $\pi$: by (i), the
defects of $b$ at every level differ from a reference defect by $(1-\mathfrak D')$ of
something, a pure suffix error; by (ii), $b_p(x,z)=\ip{\lambda_p(x),(b_p(x_k,z))_k}$ with the
short spanning bottom input $\lambda_p$, which has few defect values; by (iii), the bottom
chain $(b_p(x_k,\cdot))_k$ is exactly regular. Hence $b\in\Bc_{n,r}[\{0\}]$ with spanning
bottom inputs, and $F=Ub+(F-F')+(F'-Ub)$ with $F-F'$ pure.
\end{proof}

\subsection{The chain statement and the case \texorpdfstring{$n=0$}{n=0}}
\emph{Chains from tables of type $(s-1,0)$.} Let $f\in\Ac_s^J[\cA]$ have values of short
provenance. Fix the first $s-1$ variables $y'$. The map $y_s\mapsto f(y',y_s)$ has
additive defects among $J$ constants plus $\cA$, so by Lemma~\ref{R:lem:counts}(2) it
has at least $|Z_s|^3/J$ additive quadruples with alternating sum in $2\cA$, and at
most a moderate number of values. Lemma~\ref{R:lem:regular} gives a popular set
$S_{y'}$, a short list $U_{y'}$ of short provenance and an exactly regular short integer
map $Y_{y'}$ with $f(y',y_s)-U_{y'}Y_{y'}(y_s)\in\cA^+$ on $S_{y'}$, where $\cA^+$ is an
enlargement on the list $W$. The difference $d(y_s)=f(y',y_s)-U_{y'}Y_{y'}(y_s)$ has
additive defects in a small list plus $\cA^+$ and lies in $\cA^+$ on a popular set, so
by Lemma~\ref{R:lem:translation} it is one of a small list of vectors plus $\cA^+$, the index
being a tag of $y_s$ depending on $y'$. Let $g(y',y_s)=U_{y'}Y_{y'}(y_s)$. Then $f-g$ is a
last-variable tag plus an allowance, so the defects of $g$ in the earlier variables
differ from those of $f$ by suffix errors, and $g$ is an admissible table of type
$(s-1,0)$ with the last variable as free variable and short, possibly nonspanning,
bottom inputs $Y_{y'}$. The case $n=s-1$, $r=0$ of the theorem, already proved at total
$s$, puts $g$ in $\Ec_{s-1,0}[\cA^+]=\Dc_s[\cA^+]$, and hence $f$ as well.

\emph{Tables of type $(0,r)$.} Let $F(x,z)=\ip{Y(x),\Gamma(z)}$ be admissible. By
Lemma~\ref{R:lem:normalize} we may assume that $Y$ spans, that $\Gamma(z)=(F(x_k,z))_k$ is a tuple
of values of $F$, so that its values have short provenance for the tuple alphabet, and
that $\Gamma\in\Ac_r[(\cA')^t]$ for an enlargement $\cA'$ of $\cA$ on the list $W$; here $V^t$
carries the cost $\max_i\cost(v_i)$ and the list $W^{(t)}$. If $r=0$, $\Gamma$ is a constant and
$F(x)=\sum_kY_k(x)\Gamma_k$ lies in the box on the list of the entries of $\Gamma$ with short
coefficients. If $r\ge1$, the chain statement at total $r$, applied to $\Gamma$ as one
tuple-valued chain, gives $\Gamma(z)=\epsilon(z)+P'c(z)+\varrho(z)$ with $\epsilon$ pure, $c(z)$ short
and each entry of $\varrho(z)$ of cost at most $R'$. Then
\[
 F(x,z)=\ip{Y(x),\epsilon(z)}+\sum_kc_k(z)\ip{Y(x),P'_k}+\ip{Y(x),\varrho(z)} .
\]
The first term is a chain error in $z$ with tags independent of $x$; the second lies in
the box on the short list of all entries of the vectors $P'_k$, with short
coefficients $c_k(z)Y_i(x)$; and the third has cost at most $tR'$, since it is a
combination of $t$ vectors of cost at most $R'$. This is where the radius is multiplied
by the length $t$ of a tuple; $t$ is short. Hence $F\in\Ec_{0,r}[\cA^+]$.

\subsection{The inductive step}
Let $n\ge1$, $m=n-1$, and let $F\in\Bc^J_{n,r}[\cA]$ be admissible with slices $F_h$,
$h\in H=P_1$, and defects
\begin{equation}\label{R:eq:houter}
 F_a+F_b-F_{a+b}=G_{i(a,b)}+e_{ab},\qquad e_{ab}\in\Ec_{m,r}[\cA],
\end{equation}
with palette members $G_i$ that are actual defects. We follow
Section~\ref{R:sec:sharpreturn} and describe each step with its modifications.

\emph{Step A$'$: a common input from the network lemma.} Each slice $F_h$ and each
palette member $G_i$, an admissible table of type $(m,r)$ with allowance $3\cA$, is by
the theorem at total $s-1$ an error modulo a box on a short list, with parameters
$Q^C\beta$ and $Q^CR$. Lemma~\ref{R:lem:exactlift}, with $\beta_1=Q^C\beta$, which is short,
gives $F_h=U_hb_h+e'_h$ and $G_i=V_if_i+e''_i$ with exact short coordinate tables
$b_h,f_i$ with spanning bottom inputs, short lists $U_h,V_i$ of short provenance, and
errors $e'_h,e''_i\in\Ec_{m,r}[\cA^+]$ for one enlargement $\cA^+$ of $\cA$ \emph{on the
original list $W$}, the same for all $h$ and $i$. Pad all lists to a common short
length. Fix a pair $(a,b)$, $l=a+b$, $i=i(a,b)$. The error
$\epsilon_{ab}=e_{ab}-e'_a-e'_b+e'_l+e''_i$ lies in $\Ec_{m,r}[5\cA^+]$; let $\mathfrak D_{ab}$ kill its
pure part, and put hats for the transformed coordinate tables. At every point $\zeta$,
\[
 U_a\hat b_a(\zeta)+U_b\hat b_b(\zeta)-U_l\hat b_l(\zeta)-V_i\hat f_i(\zeta)\in\cA^{++},
\]
an enlargement of $\cA$ on the list $W$ that does not depend on the pair. Choose points
$\zeta_1,\ldots,\zeta_q$ with $\hat f_i(\zeta_h)$ a basis of the span of the values of $\hat f_i$,
and short $\lambda_h(\zeta)$ with $\hat f_i(\zeta)=\sum_h\lambda_h(\zeta)\hat f_i(\zeta_h)$. Subtracting the
corresponding combination of the relations at the $\zeta_h$ eliminates $V_i$ and gives
three-list relations $U_au+U_bv-U_lw\in\cA^{+++}$ with short coefficient vectors, again
with one allowance on the list $W$ for all pairs, as Lemma~\ref{R:lem:network} requires.
The terms are short combinations of vectors of short provenance, so there are at most a
moderate number $T$ of them. Lemma~\ref{R:lem:network} gives a short list $Z$, the
concatenation of $W$ and a short number of the lists $U_v$, such that, outside a
twentieth of the pairs, every term lies in an enlargement of this allowance on the
list $Z$. For such a pair let $L_{ab}$ be a linear map on the coordinate space of $f_i$
sending $\hat f_i(\zeta_h)$ to $U_a\hat b_a(\zeta_h)$ and vanishing on a complement of
the span of these vectors spanned by standard coordinate vectors, chosen
by pivoting. A short minor then gives short provenance for its columns. Then
$U_a\hat b_a(\zeta)-L_{ab}\hat f_i(\zeta)$ is a term of a three-list relation, so
$\mathfrak D_{ab}(U_ab_a-L_{ab}f_i)$ lies pointwise in that enlargement, and $U_ab_a-L_{ab}f_i$
differs from it by a pure error. Freezing $i$ and one partner per $a$ gives a popular
$A\subseteq H$, an exact short table $T=f_i\in\Bc_{m,r}[\{0\}]$ and linear maps $M_a$ whose
columns have short provenance, with
\begin{equation}\label{R:eq:hcommon}
 F_a=M_aT+e_a,\qquad e_a\in\Ec_{m,r}[\cA_A]\qquad(a\in A),
\end{equation}
for one allowance $\cA_A$ on the list $Z$, an enlargement of $\cA$. Here $d$, the
length of $T$, is short.

\emph{Step B$'$: unary controls from anchors.} Call a space $\cC$ of forms on $\Q^d$
\emph{admissible} if it has a short basis and $\cC T$ is a pure error. If $MT$ is an
error with allowance $\cA'$, let $\mathfrak D$ kill its pure part and let $\cC_M$ be the
annihilator of the span of the values of $\mathfrak DT$. Then $\cC_M$ is admissible,
because $\cC_MT=\cC_M(T-\mathfrak DT)$, and $M$ sends every short vector of
$\cC_M^\perp$ into an enlargement of $\cA'$, by expressing it in a basis of actual
values of $\mathfrak DT$. Define $\cE$, $B_u$ and $M_\tau$ as in Step~B of
Section~\ref{R:sec:sharpreturn}, so that $M_\tau T$ is an error for $\tau\in\cE$. Fix in
advance an allowance $\cP_*$, an enlargement of $\cA_A$, and a set $\cZ$ of short
vectors of $\Q^d$ of prescribed bit length, large enough for the uses below; their
sizes depend only on the data already fixed. For each represented total $u$ apply
Lemma~\ref{R:lem:anchors} with $\cP=\cP_*$, $\cZ$ and $m_a=20(d+1)$ anchors, and let $W_u$ be
the list consisting of the columns of the anchor maps. With probability at least
$19/20$ over two independent triples $\tau,\tau'$ of total $u$, every $z\in\cZ$ with
$(M_\tau-M_{\tau'})z\in\cP_*$ is a short combination of at most $d$ such witnesses for
anchors, so $M_\tau z$ lies in an enlargement of $\cA(W_u,\cdot,\cdot)+\cP_*$. Freeze one
shift $\tau'-\tau$, the three unary indices and a reference triple as in
Section~\ref{R:sec:sharpreturn}, write $M_\tau-M_{\tau'}$ as a sum of three unary maps, and
let $\cC_1(a),\cC_2(b),\cC_3(c)$ be their admissible controls. Stack their bases into
$\Gamma$ and choose a short $S$ with $\Gamma S\Gamma=\Gamma$. The columns of $1-S\Gamma$ lie in
$\cZ$, are annihilated by the controls, and are sent by $M_\tau-M_{\tau'}$ into $\cP_*$.
Hence
\begin{equation}\label{R:eq:hunary}
 M_a+M_b+M_c-B_u=J^1_\tau+J^2_\tau+J^3_\tau+R_\tau,
\end{equation}
where $J^j_\tau$ has rows in $\cC_j(\tau_j)$ and the columns of $R_\tau$ lie in an
enlargement $\cA_u$ of $\cA(W_u,\cdot,\cdot)+\cP_*$.

\emph{Step C$'$: rectangles with boxes.} For role one,
$X_1=J^1(a,\pi)-J^1(a,\pi')$ has rows in $\cC_1(a)$, and $X_1=X'_1+\Delta$ with $X'_1$
having rows in $\cC'_1$ as in \eqref{R:eq:otherside} and $\Delta$ having columns in
$2\cA_u+2\cA_{u'}$: the alternating sum over the rectangle contains two remainders
$R_\tau$ of total $u$ and two of total $u'$. We enlarge the allowance once to contain
this set. Write $\Delta=\sum_kw_k\otimes\lambda_k+\sum_i\varrho_i\otimes e_i^*$, where
the $w_k$ run over the list, the $\lambda_k$ are short forms and the $\varrho_i$ have
bounded cost. Since $\Delta$ has rows in $\cC_1(a)+\cC'_1$, applying a short projection
onto this space to the forms does not change $\Delta$; then split each projected form,
by a short right inverse of subtraction, as a difference of forms in $\cC_1(a)$ and in
$\cC'_1$. This writes $\Delta=\Delta_1-\Delta_2$ with $\Delta_1$ having rows in $\cC_1(a)$, $\Delta_2$
having rows in $\cC'_1$, and both having columns in an enlargement of the allowance,
the cost being multiplied by at most $d$. The map $X''_1=X_1-\Delta_1=X'_1-\Delta_2$ has rows in
$\cC_1(a)\cap\cC'_1$.

\emph{Steps D$'$ and E$'$.} These are Steps~D and~E of
Section~\ref{R:sec:sharpreturn} verbatim: the collisions concern the pure tags of the
admissible controls, $T^*$ and $T'$ are exact short tables, whose bottom inputs are
short but need not span, the supports have short bases, and by the remark after Theorem~\ref{R:thm:intersection} the space $\cR_{*,p}$ has a
short basis. Choose the complement by extending that basis by standard
coordinate vectors. Computing the corresponding projection by a pivot minor
shows that $\pi_p$ is short. By Lemma~\ref{R:lem:xprojection}(2),
$X''_1T'_p$ is a pure chain error in $z$ with tags independent of $x$, and
$\Delta_1T'_p$ lies pointwise in an enlargement of the allowance, because $T'_p$ is short.

\emph{Step F$'$.} Freezing the replicas and the total exactly as in Step~F, with
$W_*$ the concatenation of the four lists $W_u$, gives
\begin{equation}\label{R:eq:htransposable}
 z\mapsto\big(x\mapsto(N_a+N'_b+N''_{u-a-b})T'_p(x,z)\big)\in\Dc_r[\cA_*^X]
\end{equation}
on a popular set of $(a,b,p)$, for one enlarged allowance $\cA_*$ whose list contains
$W_*$, because $R_\tau T'_p$ also lies in an enlargement of the allowance.
Take the bit budget of $\cA_*$ large enough for all the input lengths
and entry bit lengths of the exact $T'_p$. This costs only a polynomial
increase on the same list. The maps
$N_a$ have columns of short provenance, and $N_aT\in F_a+\Ec_{m,r}[\cA_A]$.

\emph{Steps G$'$ and H$'$.} Lemma~\ref{R:lem:transpose} at each retained $p$, which only
applies the arbitrary maps $N_a$ to the exact table $T'$, and Lemma~\ref{R:lem:glue} give
an admissible $G\in\Bc_{m,r+1}[\cA_*^+]$ agreeing with $N_aT'_p$ on a popular set
$\Omega^*$ of $(p,a)$; its values are bounded signed sums of values $N_aT'_p(x,z)$, which
have short provenance. Transposition first expresses the bottom inputs
in a basis of their actual values at each prefix. The subsequent gluing
uses a bounded number of concatenations, so the inputs are short. The inner induction hypothesis puts $G$
in $\Ec_{m,r+1}$ with an enlarged allowance on a list $P_G$. Collide the tag of $a$ with
that of a fixed $a_0$ as in Step~H, comparing glued slices of $G$ with each other and
using their agreement with the local fits $N_aT'_p$ only on $\Omega^{**}$. Since $T'_p$ is short, $N_{a_0}T'_p(x,z)$ lies in the box on the $d$ columns of
$N_{a_0}$ with short coefficients. Adding these columns to the list,
Lemma~\ref{R:lem:agreement} gives $N_aT'\in\Ec_{m,r}[\cA^+]$ for a popular set of $a$, hence
$F_a\in\Ec_{m,r}[\cA^+]$ there, using that $J^1(a,\pi')T$ is pure because its rows lie in
an admissible control. Lemma~\ref{R:lem:tabletranslation} and \eqref{R:eq:houter} finish
the proof of Theorem~\ref{R:thm:hreturn}. All lists added during the proof are
concatenations of a bounded number of short lists of short provenance.

\section{Bounded coefficients for cubes}\label{R:sec:metriccubes}

\emph{What this section proves.} Theorem~\ref{R:thm:metric}, a rational version of it
(Theorem~\ref{R:thm:rationalmetric}), and Theorem~\ref{R:thm:height}. The structure
parallels Section~\ref{R:sec:cubes}, with Theorem~\ref{R:thm:hreturn} in place of
Theorem~\ref{R:thm:return}; integrality is then obtained by reflecting cubes into a
set of marked bases and applying the denominator lemma. No random character or
scalar rounding is used.

Throughout, $V$ is a rational vector space with a cost as in \eqref{R:eq:cost}, the
alphabet is $\Omega=q(A)\cup\{p_1,\ldots,p_d\}\cup\{0\}$, short provenance refers to
this alphabet, and
\[
 Q=2+d+\log(2BMK)
\]
in the integral setting, or $Q=2+|W|+\beta+\log(2MK)$ for an allowance
$\cA(W,\beta,R)$. Every exponent of $K$ in a density depends only on $k$ and the input
exponents, never on $Q$.

\begin{proposition}[Box capture]\label{R:prop:boxcapture}
For all $s\ge0$ and $c\ge1$ there is $C$ with the following property. Let $\cA=\cA(W,\beta,R)$
with $W$ of short provenance, and let $\eta:D\to V$ with $|D|\ge K^{-c}|Z|$ have values of
short provenance and satisfy the hereditary line condition with constants
$(\kappa,C_0)$, $\kappa\ge K^{-c}$, $C_0\le c$, and errors $\cA$. There are $D'\subseteq D$
with $|D'|\ge K^{-C}|Z|$ and a list $P$ of at most $Q^C$ vectors of short provenance with
$\eta(D')\subseteq\cA(P,Q^C\beta,Q^CR)$.
\end{proposition}

\begin{proof}
For $s=0$ take $P=W\cup\{\eta\}$. For $s\ge1$, Lemma~\ref{R:lem:lift} gives a chain
$F\in\Ac_s[\cA^+]$, equal to $\eta$ on a popular $\Omega$, whose values are bounded
signed sums of values of $\eta$. By the chain statement of Theorem~\ref{R:thm:hreturn},
$F=e+w$ with $e$ pure and $w$ pointwise in $\cA(P_1,\cdot,\cdot)$. Lemma~\ref{R:lem:corners}
gives $z^0$ and a popular $\cX$ on which
$\eta(x)\in2^s\cA(P_1,\cdot,\cdot)-\sum_{S\ne\emptyset}(-1)^{|S|}\eta_S(x_{S^c})$. The slice maps
inherit the hypotheses, so the induction on $s$ and the same successive restriction as
in the proof of Proposition~\ref{R:prop:corners} give a popular $D'\subseteq\cX$ and short
lists $P_S$ with $\eta_S(x_{S^c})\in\cA(P_S,\cdot,\cdot)$ for $x\in D'$. Take
$P=P_1\cup\bigcup_SP_S$ and apply Lemma~\ref{R:lem:closure} to the $2^s$ terms.
\end{proof}

\begin{theorem}[Rational version]\label{R:thm:rationalmetric}
For every $k\ge1$ and $c\ge1$ there is $C$ with the following property. Let $q:A\to V$
take at most $M$ values, let $\cA=\cA(W,\beta,R)$ with $W$ a list of vectors, and let
$\cC$ be a set of at least $|H|^{k+1}/K^c$ cubes internal to $A$ with
$\partial q(\gamma)\in\cA$ for $\gamma\in\cC$. With $\Omega=q(A)\cup W\cup\{0\}$, there are $A'\subseteq A$ with
$|A'|\ge K^{-C}|H|$ and a list $P$ of at most $Q^C$ vectors of short provenance such that
$q(A')\subseteq\cA(P,Q^C\beta,Q^CR)$.
\end{theorem}

\begin{proof}
For $k=1$, some $x_0\in A$ has $q(y)-q(x_0)\in\cA$ for a fraction at least $K^{-c}$ of
$y\in H$, by averaging over the first point of the pairs; take $P=W\cup\{q(x_0)\}$ and
$A'$ the set of these $y$. Let $k\ge2$. Lemma~\ref{R:lem:atoms} with $\cP_0=\cA$ and with
$K^c$ in place of $K$ gives $T$ of density at least $1/(2K^c)$ and $\eta$, whose values
$\partial q(x_t;t)$ are signed sums of $2^{k-1}$ values of $q$, with the hereditary line
condition, constants $((2K^c)^{-4},4)$ and errors $4\cA$. Proposition~\ref{R:prop:boxcapture},
whose hypotheses hold with the exponent $4c+4+k$ (including the
provenance of the $2^{k-1}$ summands), gives $T'\subseteq T$ with $\dens(T')\ge K^{-a}$, $a$ depending only on
$k$ and $c$, and a short list $P_\eta$ with $\eta(T')\subseteq\cA(P_\eta,\cdot,\cdot)$. The
$(k-1)$-cubes $(y;t)$ with $t\in T'$, internal to $A$ and with $\partial q(y;t)-\eta(t)\in\cA$,
have density at least $\dens(T')/(2K^c)\ge K^{-(a+c+1)}$, and on them
$\partial q\in\cA(W\cup P_\eta,\cdot,\cdot)$. The case $k-1$ with exponent $a+c+1$, applied with
this allowance, whose list has short length and short provenance, gives the claim; $Q$
changes only by a polynomial factor.
\end{proof}

\subsection{Reflection into marked bases}
\begin{lemma}[Reflection]\label{R:lem:reflect}
Let $\cG$ be a set of $k$-cubes internal to $A$, of density $\sigma$, with
$\partial q(c)\in\cP$ for $c\in\cG$, where $\cP$ is symmetric and contains $0$. Then the set
of $k$-cubes all of whose vertices are bases of cubes in $\cG$ and with
$\partial q\in2^k\cP$ has density at least $\sigma^{2^k}$.
\end{lemma}

\begin{proof}
We proceed through the directions $j=1,\ldots,k$, keeping a family $\cG_j$ of density at
least $\sigma^{2^j}$, internal to $A$, with $\partial q\in2^j\cP$, such that every vertex whose
coordinates $\omega_{j+1},\ldots,\omega_k$ vanish is the base of a cube in $\cG$; $\cG_0=\cG$.
Given $\cG_{j-1}$, take two of its cubes $(x;h)$ and $(x';h')$ with $h_i=h'_i$ for $i\ne j$ and
$x+h_j=x'+h'_j$, that is, with the same upper face in direction $j$, and form the cube
$(x;h'')$ with $h''_i=h_i$ for $i\ne j$ and $h''_j=x'-x$. Its two faces in direction $j$
are the lower faces of the two cubes, so its alternating sum is the difference of their
alternating sums and lies in $2^j\cP$, and the invariant passes from the lower faces. By
Cauchy--Schwarz over the $|H|^k$ possible upper faces there are at least
$|\cG_{j-1}|^2/|H|^k$ such pairs, and each new cube arises from at most $|H|$ pairs, since
it determines $x$, $x'$ and all steps but $h_j$. Hence $\cG_j$ has density at least
$\dens(\cG_{j-1})^2$.
\end{proof}

\subsection{Proof of Theorem~\ref{R:thm:metric}}\label{R:sec:proofmetric}
Let $\cP_B=\{\sum_in_ip_i:|n_i|\le B\}$, so that $\cP_B+\Ball_D\subseteq\cA(p,\lceil\log
2B\rceil,D)$, where $p=(p_1,\ldots,p_d)$.

\emph{Step 1: marked bases.} Let $S_0$ be the set of $x\in A$ that are bases of at least
$|H|^k/(2K)$ cubes of $\cC$. The cubes of $\cC$ with base outside $S_0$ have density below
$1/(2K)$, so those with base in $S_0$ have density at least $1/(2K)$. By
Lemma~\ref{R:lem:reflect}, at least $(2K)^{-2^k}|H|^{k+1}$ cubes have all their vertices in
$S_0$, are internal to $A$, and satisfy $\partial q\in\cP_{2^kB}+\Ball_{2^kD}$.

\emph{Step 2: rational capture.} Theorem~\ref{R:thm:rationalmetric}, applied to $q$ on
$S_0$ with these cubes, gives a popular $S\subseteq S_0$, a short list $U$ of short
provenance, and for every $x\in S$ a short rational vector $c(x)$ and a vector $e(x)$ with
\[
 q(x)=Uc(x)+e(x),\qquad\cost(e(x))\le Q^CD .
\]

\emph{Step 3: original cubes based in $S$.} Every point of $S$ is the base of at least
$|H|^k/(2K)$ cubes of $\cC$, so these cubes have popular density. By
Lemma~\ref{R:lem:reflect} a popular family $\cG_3$ of cubes has all vertices in $S$, is
internal to $A$, and satisfies $\partial q\in\cP_{2^kB}+\Ball_{2^kD}$. For $C\in\cG_3$ choose
$n_C\in\Z^d$ with $|n_C|\le2^kB$ and $\partial q(C)-pn_C\in\Ball_{2^kD}$, and put
$z_C=(\partial c(C),-n_C)$, a short vector. Then $(U,p)z_C=\partial q(C)-pn_C-\partial e(C)$ has cost at
most $2^k(1+Q^C)D$.

\emph{Step 4: an exact integral relation.} Let $\Sigma$ be the span of all $z_C$, choose a
basis among them, and let $\pi$ be an integer matrix with kernel $\Sigma$ and $\sigma$ a rational
section, both short, as in the proof of Lemma~\ref{R:lem:regular}. For $x\in S$ the vector
$(1-\sigma\pi)(c(x),0)$ is a short combination of at most $|U|+d$ vectors $z_C$, so
$(U,p)(1-\sigma\pi)(c(x),0)$ has cost at most $Q^{C}D$. Put $\zeta(x)=\pi(c(x),0)$. Then
\[
 q(x)=(U,p)\sigma\,\zeta(x)+e'(x),\qquad\cost(e'(x))\le Q^CD\qquad(x\in S),
\]
and for $C\in\cG_3$, $\partial\zeta(C)=\pi(z_C+(0,n_C))=\pi(0,n_C)\in\Z^{n'}$, because $\pi$ is
an integer matrix.

\emph{Step 5: denominators.} Corollary~\ref{R:cor:denominators} at the base position gives
an integer $D_0\ge1$ with $\log D_0\le Q^C$ and a popular subfamily of $\cG_3$ at whose
bases $D_0\zeta$ is integral. Let $A'$ be the set of these bases; it has popular density.
For $x\in A'$, $q(x)=\sum_ju_jn_j(x)+e'(x)$ with $n(x)=D_0\zeta(x)\in\Z^{n'}$ of short bit
length and $u_j=(U,p)\sigma e_j/D_0$, which are rational combinations of a short number of
elements of $U\cup\{p_1,\ldots,p_d\}$ with coefficients of short bit length. This proves
Theorem~\ref{R:thm:metric}.

\subsection{Proof of Theorem~\ref{R:thm:height}}\label{R:sec:proofheight}
Use the cost that is $0$ at $0$ and $\infty$ elsewhere, and $D=0$. Steps 1--4 above then
give $e'=0$, so $q(x)=Y\zeta(x)$ exactly on $S$, with $Y=(U,p)\sigma$, and
$\partial\zeta(C)=\pi(0,n_C)$ on $\cG_3$. Apply Corollary~\ref{R:cor:denominators} at all
$2^k$ positions: there are an integer $D_0$ with $\log D_0\le Q^C$ and a popular subfamily
$\cG_5\subseteq\cG_3$ such that $\xi=D_0\zeta$ is integral at every vertex of every cube of
$\cG_5$. Let $S_5\subseteq S$ be this vertex set and $E$ the span of the $d$ vectors
$D_0\pi(0,e_i)$. Then $\partial\xi(C)\in E$ for $C\in\cG_5$, the cubes of $\cG_5$ are internal to
$S_5$, and their density is at least $K^{-c'}$ with $c'$ depending only on $k$.

Theorem~\ref{R:thm:main}, applied with $K^{c'}$ in place of $K$ to $\xi$ on $S_5$ with the
family $\cG_5$ and the error space $E$, gives $A'\subseteq S_5$ with $|A'|\ge K^{-C}|H|$ and
$\dim\spn\xi(A')\le d+C\log(2K)^{k-1}$. Choose $x_1,\ldots,x_r\in A'$ with
$\xi(x_1),\ldots,\xi(x_r)$ a basis of this span, and a nonsingular $r\times r$ minor of the
integer matrix with these columns. Let $\Delta\ge1$ be the absolute value of its
determinant, with $\Delta=1$ for the empty minor when $r=0$; it has short bit length
because $r$ and the entries are short. For $x\in A'$, Cramer's rule on the rows of the
minor gives integers $n_j(x)$ of short bit length, namely the numerator determinants,
negated if the determinant of the minor is negative, with
$\Delta\xi(x)=\sum_jn_j(x)\xi(x_j)$.
Applying the linear map $Y/D_0$ gives $\Delta q(x)=\sum_jn_j(x)q(x_j)$. The basis was chosen
among integer coordinate vectors, not among the outputs, so no height of the outputs
enters. All density exponents depend only on $k$. This proves
Theorem~\ref{R:thm:height}.

\papertitle{Auxiliary estimates for the normalized theorem}
\section{Metric compression on additive graphs}\label{A:sec:metric}

\emph{What this section proves.} Proposition~\ref{A:prop:metric} says that if a map
is approximately additive in a weak statistical sense, then on a
popular set its values, or all balanced weighted combinations of them,
lie close to the signed span of a short list. Corollary~\ref{A:cor:mixed}
gives the same conclusion from a three-term relation. \emph{Why we need
it.} It turns approximate additivity into a compact description at a
density cost polynomial in $K$, and in part~2 with no dependence on the
number of values. These estimates and the following integral network argument
are drawn from \cite[\S\S5 and 7]{PrivU4}. They are included to give
the proofs of the inputs of Section~\ref{N:sec:inputs}.
Here and in the next section logarithms are to base two.
A subset of $H$ is popular if its density is at least $K^{-C}$ for
an absolute constant $C$. The symbols $\HH$, $\MI$ and $\KL$ denote
entropy, mutual information and relative entropy in bits.

Let $H$ be a finite abelian group of order $N$. Let $V$ be an
abelian group with a translation invariant pseudometric, possibly
taking the value $+\infty$. Write $\|v\|$ for distance to zero.
For this section $A\subset H$, $F:A\to V$, $K\ge2$ and $L=\log(2K)$.
The signed span of a list uses coefficients $-1,0,1$.

It helps to picture the graph of $F$, the set of points $(x,F(x))$ in
$H\times V$. We call $x$ the horizontal coordinate and $F(x)$ the
vertical one. The hypothesis below says that above each horizontal
difference $h$, the vertical differences $F(x)-F(y)$ with $x-y=h$
cluster into at most $K$ balls of radius $r$. A homomorphism satisfies it
with one value above each $h$. The conclusion is a compression. The
vertical values, or certain combinations of them, lie close to the
signed span $\{\sum_i\epsilon_iv_i:\epsilon_i\in\{-1,0,1\}\}$ of a short
list $v_1,\ldots,v_Q$. Examples of targets $V$ are a rational
vector space with the discrete metric, the word metric of a box of
rational vectors (where different cosets of the generated subgroup are
at infinite distance), and the group of real
functions on $H$ with $\|D\|=\log|\im D|$.

\emph{In words.} If the vertical differences above each horizontal
difference fall into $K$ balls of radius $r$, then on a popular set all
values $F(x)-F(x_0)$ lie within $Qr$ of the signed span of $Q$ of them,
where $Q$ is polynomial in $L$ and $\log M$ (part~1). If in addition
doubling does not increase norms, then on a popular set every weighted
combination $\sum_ic_i(F(x_i)-F(y_i))$ with $s$ terms, integer weights
below $2^J$ and zero horizontal total lies within $Qr$ of the signed span
of $Q$ such combinations, now with $Q$ polynomial in $L$, $s$ and $J$
and independent of $M$ (part~2).

\begin{proposition}\label{A:prop:metric}
Suppose $|A|\ge N/K$ and above each difference $x-y$ the values
$F(x)-F(y)$ are covered by $K$ balls of radius $r\ge0$.
\begin{enumerate}
\item On a popular subset, all $F(x)-F(x_0)$, for a fixed point
$x_0$ in this subset, are within $Qr$ of the signed span of
$Q$ such differences, where $Q\le (L+\log(2M))^{O(1)}$
and $M=|F(A)|$.
\item Suppose $\|2v\|\le\|v\|$ for every $v$. For any
positive integers $s,J$ there exists a subset $S\subset A$ with
$|S|\ge N/K^C$, $C$ absolute, on which all the values
\begin{equation}\label{A:eq:weightedwords}
 \sum_{i=1}^s c_i(F(x_i)-F(y_i)),\qquad
 \sum_{i=1}^s c_i(x_i-y_i)=0,\quad |c_i|<2^J,\quad x_i,y_i\in S
\end{equation}
are within $Qr$ of the signed span of $Q$ such values, now with
$Q\le (L+s+J)^{O(1)}$. The $c_i$ are integers.
\end{enumerate}
The conclusions also hold if we only assume at least $N^3/K$
ordered quadruples in $A$ satisfy
$x-y=x'-y'$ and $\|F(x)-F(y)-F(x')+F(y')\|\le r$.
In either case, on the subset in part 1 we may also partition
the ordered pairs into at most $K^C N$ classes. Each class has
a single horizontal difference and vertical diameter at most $32r$.
\end{proposition}

\begin{example}[Why part~1 depends on the number of values]\label{A:ex:signed-span}
Take $H=A=C_N$, $V=\Z$ with the discrete metric ($\|v\|=0$ if $v=0$ and
$\|v\|=1$ otherwise), $r=0$, and $F(x)=3[x]$, where $[x]\in\{0,\ldots,N-1\}$
is the representative of $x$. Above each difference $h$ the values
$F(x)-F(y)$ lie in the pair $\{3[h],3[h]-3N\}$, and at $h=0$ only the value
$0$ occurs, so the hypothesis holds with $K=2$, and $M=N$. On any set $S$ the values $F(x)-F(x_0)$, $x\in S$, are
$|S|$ distinct integers, while a signed span of $Q$ values has at most
$3^Q$ elements. So part~1 needs $Q\ge\log_3|S|$, which for
$|S|\ge N/K^C$ is $\log_3N-O(1)$, a multiple of $\log M$. In part~2 the
situation is different. A combination in~\eqref{A:eq:weightedwords} equals
$3\sum_ic_i([x_i]-[y_i])$, and the sum is divisible by $N$ because
$\sum_ic_i(x_i-y_i)=0$ in $C_N$. So every such value is a multiple of
$3N$ of absolute value less than $3Ns2^J$. The numbers $3N\cdot2^j$ need
not be values of the form~\eqref{A:eq:weightedwords}, so take instead a
maximal dissociated set of $k$ such values, that is, a maximal set of them
whose $2^k$ subset sums are distinct. Every value of the
form~\eqref{A:eq:weightedwords} lies in its signed span, since otherwise it
could be added to the set. The subset sums are multiples of $3N$ of
absolute value less than $3Nks2^J$, so $2^k\le2ks2^J+1$ and $k=O(J+\log s)$,
with no dependence on $N$. The discrete metric satisfies $\|2v\|\le\|v\|$.
\end{example}

The distinction between the parameters in the two parts is essential.
The first uses the logarithm of the number of distinct vertical
values. The second imposes no bound on that number. We adapt variational
entropy growth as in Raghavan \cite{Rag} to observations at changing
scales.

Raghavan minimizes a functional built from entropic Ruzsa distances, for
a set $A$ with $|A+A|\le K_A|A|$. Given a constant $C$, he shows that either
$K_A=O_C(1)$, or a minimizer $X$ has polynomial growth of order
$d=O(\log(3K_A))$ at scale $Cd^5$, which means
$\HH(nX)\le\HH(X)+d\log n$ for all positive integers $n\le Cd^5$, where $nX$ is
the sum of $n$ independent copies of $X$ \cite[Definition 2.8 and
Proposition 2.11]{Rag}. The analogue here is~\eqref{A:eq:slowrecord}, which says that the cost of
describing a signed sum of $n$ independent graph points, at a scale that
grows polynomially with $n$, exceeds the trivial cost by only
$O(Ln^{1/10})$.

\subsection*{Plan of the proof}
\begin{enumerate}
\item \emph{Four-edge walks} (Section~\ref{A:sec:fourwalk}). The quadruple
hypothesis is reduced to the covering hypothesis, with polynomial
changes of parameters and radius $16r$.
\item \emph{Information at two scales} (Section~\ref{A:sec:twoscales}).
Laws $X,Y$ on the graph are chosen by an entropy minimization. Signed
sums of $n$ independent copies can then be described at a scale $t_n$
polynomial in $n$ at an information cost only $O(Ln^{1/10})$ above the
trivial cost, by~\eqref{A:eq:slowrecord}.
\item \emph{Packing} (Section~\ref{A:sec:packing}). A description this
cheap forces translates of the sum by differences of graph points to
look alike, while a packing bound limits how many well-separated values
a cheap description can distinguish. A greedy selection of differences
with separated subset sums must therefore stop after $Q$ steps, which
proves part~1.
\item \emph{Integer weights} (Section~\ref{A:sec:integer-weights}). The same
argument applied to binary combinations $\sum_i2^iU_i$ of independent
copies proves part~2.
\end{enumerate}

\subsection{A four-walk argument}\label{A:sec:fourwalk}
We record the elementary graph estimate used in the reduction below.

\begin{fact}[Four-edge walks]\label{A:fact:fourwalk}
A bipartite graph with parts of size $N$ and density $\beta$ has
a set of at least $\beta N/4$ left vertices, every two of which
are joined by at least $2^{-14}\beta^5N^3$ four-edge walks.
\end{fact}

\begin{proof}
Call an ordered left pair bad when it has fewer than
$\beta^2N/64$ common neighbours. In a uniform right neighbourhood
$C$ we have
\[
 \E\big(|C|^2-32\,\#\{\text{bad pairs in }C\}\big)
                         \ge\beta^2 N^2/2.
\]
Indeed $\E|C|\ge\beta N$ and the expected bad count is at most
$\beta^2N^2/64$. Fix such a neighbourhood and remove vertices with
more than $|C|/4$ bad partners. Each surviving pair has at least
$|C|/2$ common good partners in $C$. Counting the two-step walks
through each gives the claim.

In more detail, $C$ is the set of left neighbours of a uniformly random
right vertex, so $\E|C|=\beta N$ and $\E|C|^2\ge\beta^2N^2$. A fixed left
pair lies in $C$ with probability equal to its number of common
neighbours divided by $N$, so a bad pair lies in $C$ with probability
less than $\beta^2/64$, and there are at most $N^2$ bad pairs. For the
chosen $C$ we have $|C|^2\ge\beta^2N^2/2$, so $|C|\ge\beta N/\sqrt2$, and
at most $|C|^2/32$ bad pairs. Badness is symmetric in the pair. So at
most $|C|/8$ vertices of $C$ have more than $|C|/4$ bad partners, and at
least $7|C|/8\ge\beta N/4$ survive. For two survivors $x,x'$, at least
$|C|/2$ vertices $z\in C$ make both $(x,z)$ and $(z,x')$ good. Each such
$z$ gives at least $(\beta^2N/64)^2$ walks $x,y,z,y',x'$ with $y$ a common
neighbour of $x,z$ and $y'$ a common neighbour of $z,x'$. In total there
are at least $\frac{\beta N}{2\sqrt2}\cdot\frac{\beta^4N^2}{4096}\ge
2^{-14}\beta^5N^3$ walks.
\end{proof}

In the last hypothesis of Proposition~\ref{A:prop:metric}, take as
edges those ordered pairs for which the difference has at least
$N/(2K)$ matches within $r$ in its horizontal fibre, counted with
multiplicity. They form a symmetric graph with at least $N^2/(2K)$
edges. For a fixed horizontal difference their values are covered by
$2K$ balls of radius $2r$, by disjointness of the matching sets for
centres at distance greater than $2r$. Use the bipartite estimate,
padding with isolated vertices. Record on each walk its four
horizontal increments and four ball indices, with the appropriate
signs for reversed edges. For fixed endpoint difference there are
at most $N^3(2K)^4$ records. The starting point and the increments
determine the walk. The corresponding signed sum of centres is
within $8r$ of the output difference. Thus a family of differences
above the same increment at mutual distances greater than $16r$
has disjoint sets of records, each of size at least $N^3/K^{O(1)}$.
Maximality gives the initial covering hypothesis on the retained
left set with radius $16r$ and polynomial changes of parameters.
Recording the horizontal difference and a covering ball gives
the asserted partition, which persists under further restriction.

We check the claims of this paragraph.
\begin{itemize}
\item A match of $(x,y)$ is a pair $(x',y')$ with $x'-y'=x-y$ and
$\|F(x)-F(y)-F(x')+F(y')\|\le r$. Pairs with fewer than $N/(2K)$ matches
account for fewer than $N^3/(2K)$ of the $N^3/K$ quadruples, and each
pair has at most $N$ matches, so at least $N^2/(2K)$ pairs are edges.
Exchanging $x$ and $y$ negates the vertical difference, so the edge set
is symmetric.
\item Fix a horizontal difference and take edge values at mutual
distances greater than $2r$. Their sets of matches are disjoint, since
a common match would put both within $r$ of the same value. Each has at
least $N/(2K)$ elements inside a fibre of $N$ pairs, so there are at most
$2K$ of them, and a maximal such family gives centres for the covering.
\item In the bipartite graph with left and right parts equal to $H$ the
density is at least $1/(2K)$. A walk $x_0,y_1,x_1,y_2,x_2$ uses the edges
$(x_0,y_1)$, $(x_1,y_1)$, $(x_1,y_2)$, $(x_2,y_2)$, and
$F(x_0)-F(x_2)$ is the alternating sum of their four vertical
differences, each within $2r$ of its centre. With the endpoint
difference fixed, three increments and four ball indices determine a
record, which gives the count $N^3(2K)^4$.
\item If two pairs of retained vertices with the same horizontal
difference shared a record, both vertical differences would lie within
$8r$ of the same signed sum of centres, hence within $16r$ of each
other. By Fact~\ref{A:fact:fourwalk} each pair has at least
$2^{-14}(2K)^{-5}N^3$ walks, and distinct walks from the same start have
distinct records. So a family of vertical differences above one
horizontal difference, at mutual distances greater than $16r$, has at
most $2^{14}(2K)^9$ members. A maximal such family gives at most
$K^{O(1)}$ balls of radius $16r$ covering all vertical differences on
the retained set, which has at least $N/(8K)$ points.
\end{itemize}

We work henceforth under the covering hypothesis. In the
quadruple case we relabel the retained set, the enlarged parameter and
the new radius as $A,K,r$. An absolute factor in the radius is absorbed
into $Q$ at the end by increasing the list length with zero differences.

\subsection{Information at two scales}\label{A:sec:twoscales}
Give points of $H\times V$ with different horizontal coordinates
infinite distance. Use units of $2r$, interpreting all the finite
scales below as zero distance when $r=0$. For a finite random
variable $U$ in this product let $q_t(U)$ be the minimum of
$\MI(U;P)$ over finite observations for which every conditional
support of $U$ has diameter at most $t$. We call $P$ a record at
scale $t$. The alphabet can be taken to be the subsets of the
support of diameter at most $t$, by replacing each record value by
its conditional support. All the minima used here exist by compactness
on finite alphabets. A record always determines the horizontal
coordinate, denoted by $\pi U$.

So a ball of radius $r$ has diameter at most one unit, and the scale $t$
means distance at most $2rt$ in the original metric. A record at scale
$t$ describes $U$ up to error $t$, and $q_t(U)$ is the least information
such a description must carry. The quantity $q_t(U)$ does not increase
with $t$. Since a record determines $\pi U$, we have
$q_t(U)\ge\MI(\pi U;P)=\HH(\pi U)$ for every $t$. Replacing a record
value by its conditional support is a function of the record, so it
does not increase the information, and the conditional supports of the
new record are still contained in sets of diameter at most $t$.

Assign a fixed report $\Phi(x,y)$ to each pair of graph points.
It gives the horizontal difference and the index of a covering
ball for the vertical difference. Thus it determines the difference
up to diameter one in the chosen units and has at most $NK$ values.
Choose independent laws $X,Y$ on the graph minimizing
\[
 \HH(\Phi(X,Y))-c\big(\HH(X)+\HH(Y)\big),\qquad
            c=\tfrac12+\lambda,\quad \lambda=1/1000 .
\]
Put $B_0=\HH(\Phi(X,Y))$, $S_1=\HH(X)+\HH(Y)$ and
$D_1=B_0-S_1/2$. Then $D_1\ge0$ by the horizontal entropy bound.
Comparison with two uniform laws gives
\begin{equation}\label{A:eq:metricmin}
 D_1+\lambda(2\log|A|-S_1)\le 2\log K .
\end{equation}
Both input entropies are at least $\log N-O(L)$.

Here $\lambda$ is a number, unrelated to the noise of
Sections~\ref{R:sec:noise}--\ref{R:sec:projection}. The functional rewards
spread-out inputs whose reported differences are concentrated, an
entropic version of small doubling. We check the claims. The report $\Phi(X,Y)$
determines $\pi X-\pi Y$, whose entropy is at least $\max(\HH(X),\HH(Y))$
because a graph point is determined by its horizontal coordinate. This
gives $D_1\ge0$. Uniform laws on $A$ give the value at most
$\log(NK)-2c\log|A|$, and comparison yields~\eqref{A:eq:metricmin}
because $|A|\ge N/K$. With $D_1\ge0$, \eqref{A:eq:metricmin} gives
$S_1\ge2\log|A|-2000\log K$, and since each entropy is at most
$\log|A|$, each is at least $\log|A|-2000\log K\ge\log N-2001\log K$.

Take independent copies and arbitrary fixed signs, and put
$U=\sum_{i\le n}\epsilon_i X_i$, $V_0=\sum_{i\le n}\epsilon_i Y_i$
and $S_n(t)=q_t(U)+q_t(V_0)$. We claim
\begin{equation}\label{A:eq:block}
 q_{n+4t}(U-V_0)\le B_0+c(S_n(t)-S_1).
\end{equation}
\emph{In words.} The difference of the two signed sums can be described
at a slightly coarser scale for little more than the cost of one report,
provided the two sums themselves are cheap to describe at scale $t$.

Take optimal records $P,P'$ of the two sums separately at scale $t$.
Set $B_i=\Phi(X_i,Y_i)$ and $B=(B_i)_i$. Resample $B^*$ from its
conditional law given $P,P'$, independently of the other data given
that pair. For any compatible realization the original difference
lies within $2t$ of a signed sum admitted by $B^*$. The admitted
sums have diameter at most $n$. Thus $B^*$ is a record at scale
$n+4t$, of cost at most
\[
  \MI(P,P';B^*)=\MI(P,P';B)=n B_0-\HH(B\mid P,P').
\]
Expand the conditional entropy in input order and condition
further on both earlier input lists. At each $i<n$, given those
lists and the two records, the next two inputs are independent.
Minimality gives a contribution at least
\[
 B_0-cS_1+
 c\big(\HH(X_i\mid P,X_{<i})+\HH(Y_i\mid P',Y_{<i})\big)
\]
on average. At $i=n$ use zero. The last two conditional input
entropies vanish since the horizontal sums are known and the
inputs are on graphs. The conditional input entropies for $i<n$
thus sum to $nS_1-S_n(t)$. Substituting gives \eqref{A:eq:block}.

We fill in the steps.
\begin{itemize}
\item \emph{$B^*$ is a record.} Fix a value $b^*$. Every pair of record
values $(p,p')$ compatible with $b^*$ comes from some realization of the
inputs with reports $b^*$ and sums $u,v_0$ in the conditional supports
of $U$ and $V_0$. The true sums are within $t$ of $u$ and of $v_0$, so the
true difference is within $2t$ of $u-v_0$. The difference $u-v_0$ is a
signed sum of $n$ terms, each confined by its report to a set of
diameter at most one, so all such differences lie in one set of diameter
at most $n$. Hence the conditional support of $U-V_0$ given $b^*$ has
diameter at most $n+4t$.
\item \emph{The cost.} The record $B^*$ depends on the inputs only through $(P,P')$,
and $(P,P',B^*)$ has the same law as $(P,P',B)$. The reports $B_i$ are
independent with entropy $B_0$ each, so $\HH(B)=nB_0$.
\item \emph{The lower bound.} By the chain rule,
$\HH(B\mid P,P')\ge\sum_i\HH(B_i\mid P,P',X_{<i},Y_{<i})$. The record $P$
depends only on the $X$'s and $P'$ only on the $Y$'s, so given
$(P,X_{<i})$ and $(P',Y_{<i})$ the inputs $X_i$ and $Y_i$ are independent.
Their conditional laws are a pair of independent laws on the graph, so
by minimality the conditional entropy of their report is at least
$B_0-cS_1$ plus $c$ times the sum of their conditional entropies.
\item \emph{The sum.} Given $P$ and $X_{<n}$, the record determines $\pi U$
and hence $\pi X_n$, which determines $X_n$. So
$\sum_{i<n}\HH(X_i\mid P,X_{<i})=\HH(X_1,\ldots,X_n\mid P)=n\HH(X)-\MI(U;P)
=n\HH(X)-q_t(U)$, using that $P$ depends on the inputs only through $U$.
Adding the same identity for the $Y$'s gives $nS_1-S_n(t)$, and
$nB_0-(n-1)(B_0-cS_1)-c(nS_1-S_n(t))=B_0+c(S_n(t)-S_1)$.
\end{itemize}

If $U'$ is an independent copy of $U$ we have
\begin{equation}\label{A:eq:twoscale}
 q_{2v}(U-U')\le2q_v(U-V_0)-q_v(V_0).
\end{equation}
Indeed take independent channels on $U-V_0,U'-V_0$. Their joint
information on the three inputs is at most the sum of the individual
costs. Given $U,U'$ they have information at least $q_v(V_0)$
about $V_0$, since the first channel localizes it and $V_0$ is
independent of these inputs. Subtract and note that both channels
together localize $U-U'$.

In more detail, let $R_1,R_2$ be optimal records of $U-V_0$ and
$U'-V_0$ at scale $v$, conditionally independent given the inputs. Then
$\MI(U,U',V_0;R_1,R_2)\le2q_v(U-V_0)$. By the chain rule this equals
$\MI(U,U';R_1,R_2)+\MI(V_0;R_1,R_2\mid U,U')$. The pair $(R_1,U)$ pins
$V_0$ down to diameter $v$, so it is a record of $V_0$, and since $V_0$ is
independent of $(U,U')$ the last term is at least $q_v(V_0)$. Finally
$(R_1,R_2)$ pins $U-U'=(U-V_0)-(U'-V_0)$ down to diameter $2v$, so
$q_{2v}(U-U')\le\MI(U,U';R_1,R_2)\le2q_v(U-V_0)-q_v(V_0)$. In words,
part of the information that the two descriptions carry is about the
common term $V_0$, and that part is not needed to describe $U-U'$.

For dyadic $n$ use alternating signs beginning with plus, so that
the doubled sums are differences of independent copies. Combining
\eqref{A:eq:block} and \eqref{A:eq:twoscale}, with $v=n+4t$, gives
\[
 S_{2n}(2v)-S_1\le
    4D_1+(1+4\lambda)(S_n(t)-S_1)+S_n(t)-S_n(v).
\]
Start with $t_1=1$. Given $t_n$, consider $100$ consecutive steps
from it by $t\mapsto n+4t$. Since $S_n$ decreases and stays above
$S_1$ by horizontal independence, one step has
$S_n(t)-S_n(v)\le (S_n(t_n)-S_1)/100$. Set $t_{2n}=2v$ there.
Then $t_n\le n^{O(1)}$ and, since $1+4\lambda+1/100<2^{1/10}$,
\begin{equation}\label{A:eq:slowrecord}
           q_{t_n}(U)\le\HH(X)+CLn^{1/10}.
\end{equation}

We fill in these steps.
\begin{itemize}
\item \emph{Signs.} For $n=1$ the doubled sum $X_1-X_2$ is a difference of
independent copies. For dyadic $n\ge2$ the alternating sum of $n$ terms
is $\sum_{k\le n/2}(X_{2k-1}-X_{2k})$, a sum of independent symmetric
variables, so it is symmetric in law. Because $n$ is even, the
alternating sum of $2n$ terms is $U+U''$, where $U''$, the alternating
sum of the last $n$ terms, is an independent copy of $U$. Since $U''$ is
symmetric, $U+U''$ has the law of $U-U''$. The quantities $q_t$ depend
only on laws, so the doubled sums may be treated as differences of two
independent copies.
\item \emph{The combination.} Apply~\eqref{A:eq:twoscale} to the $X$ side
with $V_0$ as the common term, and to the $Y$ side with the roles of the
two sums exchanged. Negation preserves distances, so
$q_v(V_0-U)=q_v(U-V_0)$. Adding gives
$S_{2n}(2v)\le4q_v(U-V_0)-S_n(v)$, and~\eqref{A:eq:block} with $4c=2+4\lambda$
and $4B_0=4D_1+2S_1$ gives the display.
\item \emph{The scales.} The $100$ drops
$S_n(t^{(k)})-S_n(t^{(k+1)})$ along $t^{(0)}=t_n$, $t^{(k+1)}=n+4t^{(k)}$ add
up to at most $S_n(t_n)-S_1$, since $S_n(t)\ge\HH(\pi U)+\HH(\pi V_0)\ge S_1$.
Here $\HH(\pi U)\ge\HH(\pi X_1)=\HH(X)$ because adding independent terms
does not decrease entropy. One of the drops is therefore at most
$(S_n(t_n)-S_1)/100$. Since $t^{(k)}\le4^k(t_n+n)$, we get
$t_{2n}\le2(n+4^{101}(t_n+n))$, so $t_n$ is polynomial in $n$.
\item \emph{The growth.} Put $e_n=S_n(t_n)-S_1$. Then $e_1=0$, because $X$
itself is a record of $X$ at scale one and $q_1(X)\ge\HH(X)$. Since the
chosen $t$ satisfies $t\ge t_n$, we have $S_n(t)\le S_n(t_n)$, and the
display gives $e_{2n}\le4D_1+(1+4\lambda+1/100)e_n$. With
$1+4\lambda+1/100=1.014<2^{1/10}$ and $D_1\le2\log K$, dyadic iteration
gives $e_n\ll Ln^{1/10}$. Since $q_{t_n}(V_0)\ge\HH(Y)$, this
gives~\eqref{A:eq:slowrecord}.
\end{itemize}

\subsection{Packing by translations}\label{A:sec:packing}
For dyadic $n\ge2$ take such a record $P$ of $U$. By independence
and the last-coordinate observation used above,
\[
          \sum_{i<n}\MI(X_i;P)\le q_{t_n}(U)-\HH(X).
\]
Choose a positive position costing at most $CL n^{-9/10}$.
Pinsker's inequality and Markov give a set $S\subset A$ of
$X$-mass at least $1/2$ on which each conditional law of $P$ at
this position has total variation distance $O(\sqrt L n^{-9/20})$
from the original. By \eqref{A:eq:metricmin} and the entropy chain
rule applied to membership, $|S|\ge N/K^C$, uniformly in $n$.

The first display holds because for independent inputs
$\MI(X_i;P)\le\MI(X_i;P\mid X_{<i})$, these terms add up to
$\MI(X_1,\ldots,X_n;P)=q_{t_n}(U)$, and the last one,
$\MI(X_n;P\mid X_{<n})$, equals $\HH(X)$ because $P$ and $X_{<n}$
determine $X_n$. By~\eqref{A:eq:slowrecord} the left side is at most
$CLn^{1/10}$. With alternating signs exactly $n/2$ of the positions $i<n$
are positive, so one of them costs at most $2CLn^{1/10}/n=O(Ln^{-9/10})$. Its
cost is the average over $x$ of the relative entropy of the law of $P$
given $X_i=x$ from the law of $P$. By Markov's inequality this relative
entropy is at most twice the average on a set of $X$-mass at least
$1/2$, and Pinsker's inequality converts it into the total variation
bound. Finally, if $S$ has $X$-mass at least $1/2$, then
$\HH(X)\le1+\frac12\log|S|+\frac12\log N$, and $\HH(X)\ge\log N-O(L)$ gives
$|S|\ge N/K^{O(1)}$.

For $x,y\in S$ couple the two conditional record laws and draw
the sums conditionally on the records and the specified inputs.
The two sums are within $t_n$ except with probability
$\varepsilon=C\sqrt L n^{-9/20}$. Subtract the prescribed input
on each side, and add a common fresh copy of that input variable.
This couples a translate of $U$ by $(x-y,F(x)-F(y))$ to the
original law within the indicated tolerance. Couplings compose by
conditioning on the intermediate variable, with errors and failure
probabilities adding.

In detail, the two conditional laws of $P$ are within total variation
$2\cdot O(\sqrt Ln^{-9/20})$ of each other, so they can be coupled to
agree except with probability $\varepsilon$. When the two records
agree, the two sums lie in the same conditional support, which has
diameter at most $t_n$. Given $X_i=x$ the sum is $\hat x$ plus the other
terms, where $\hat x=(x,F(x))$ is the graph point. Removing $\hat x$ and
adding a fresh copy $\widetilde X$ of $X$ gives a variable with the law of
$U$, and the same holds on the $y$ side with the same $\widetilde X$. The
two results differ by the difference of the sums minus $\hat x-\hat y$.
So the translate of one copy of $U$ by $\hat x-\hat y$ is within $t_n$ of
another copy of $U$, except with probability $\varepsilon$. Gluing
couplings along a common middle variable adds the errors and the failure
probabilities.

Here is a packing observation.

\begin{fact}[Packing]\label{A:fact:packing}
If $R$ is a record of $T$ and
$\pi T$ is any coordinate determined by $R$, suppose
$\MI(T;R\mid\pi T)\le b$. There is a set $\mathcal B$ of $T$-mass
at least $1/2$ whose intersection with any fixed $\pi$-fibre has
packing number at most $2^{2b}$ at the record diameter.
\end{fact}

\begin{proof}
Indeed the divergence of the law of $R$ given $T$ from its law
given $\pi T$ has mean at most $b$. Keep points of divergence
at most $2b$. The possible records at such a point have probability
at least $2^{-2b}$ in the fibre law, by conditioning on this support
in the divergence inequality. Separated points have disjoint
record sets.

In more detail, $\MI(T;R\mid\pi T)$ is the average over $T$ of the
relative entropy of the law of $R$ given $T$ from its law given $\pi T$,
so by Markov's inequality the set $\mathcal B$ of points where this
relative entropy is at most $2b$ has mass at least $1/2$. For any laws
$P,Q$ one has $\KL(P\Vert Q)\ge\log(1/Q(\supp P))$, so at a point of
$\mathcal B$ the set of possible record values has probability at least
$2^{-2b}$ under the law of $R$ given the fibre. Two points of $\mathcal B$
in the same fibre at distance greater than the record diameter cannot
share a record value, because that value would have a conditional
support of larger diameter. So a set of such points has disjoint record
sets, and there are at most $2^{2b}$ of them.
\end{proof}

For part 1 let $W$ be the vertical coordinate of $U$. Since $P$
determines its horizontal coordinate,
\[
  \MI(W;P)=q_{t_n}(U)-\HH(\pi U\mid W)
                  \le\log M+CL n^{1/10}.
\]
Indeed condition on all vertical inputs. The independent horizontal
summands then have conditional sum entropy at least that of the
first, which on average is at least $\HH(X)-\log M$.
Use the packing observation on $W$ with the trivial coordinate.

The identity holds because
$\MI(U;P)=\MI(W;P)+\MI(\pi U;P\mid W)$ and $P$ determines $\pi U$, so the
last term is $\HH(\pi U\mid W)$. For the inequality, $W$ is a function
of the vertical inputs $F(X_1),\ldots,F(X_n)$, and given them the
horizontal inputs are independent, so
$\HH(\pi U\mid W)\ge\HH(\pi X_1\mid F(X_1))=\HH(X)-\HH(F(X_1))\ge\HH(X)-\log M$.
Combined with~\eqref{A:eq:slowrecord} this gives the bound. Applied to
$T=W$, the record $P$ and a trivial coordinate, Fact~\ref{A:fact:packing}
gives a set $\mathcal B$ of $W$-mass at least $1/2$ containing at most
$2^{2b}$ points at mutual distances greater than $t_n$, where
$b=\log M+CLn^{1/10}$.

Fix $x_0\in S$, put $m=\lceil C_0(1+L+\log M)^3\rceil$
and take $m^5\le n<2m^5$ dyadic. Greedily select differences
$F(x)-F(x_0)$ so their subset sums have mutual distances greater
than $(2m+1)t_n$. If the selection reaches $m$, for each subset
sum $v$ the probability that $W+v$ is within $mt_n$ of $\mathcal B$
is at least $1/2-m\varepsilon$. This follows by composing the
couplings. Thus for some fixed $W$ at least $2^m/4$ sums have
this property for sufficiently large $C_0$. The points of $\mathcal B$
they reach are separated by more than $t_n$. But
\[
                   m-2>2(\log M+CL n^{1/10})
\]
for large $C_0$, a contradiction. At termination a collision of
old and new subset sums within the separation threshold expresses
each remaining difference to that accuracy. This proves part 1.

We fill in the steps.
\begin{itemize}
\item \emph{Composing.} A subset sum $v$ of selected differences uses at
most $m$ of them. Composing at most $m$ of the couplings above couples
$W+v$ with a copy of $W$ within $mt_n$, except with probability at most
$m\varepsilon$. The copy lies in $\mathcal B$ with probability at least
$1/2$.
\item \emph{Counting.} With $n\ge m^5$ we have
$m\varepsilon\le C\sqrt Lm^{-5/4}\le1/4$ for large $C_0$. So the expected
number of subset sums with the property is at least $2^m/4$, and some
realization of $W$ attains this. Two subset sums are more than
$(2m+1)t_n$ apart, and each reached point of $\mathcal B$ is within
$mt_n$ of its translate, so reached points are more than $t_n$ apart.
\item \emph{Contradiction.} Fact~\ref{A:fact:packing} allows at most
$2^{2b}$ such points, so $m-2\le2b$. Since $n<2m^5$, we have
$CLn^{1/10}\le2CLm^{1/2}$, and $m\ge C_0(1+L+\log M)^3$ makes
$2(\log M+2CLm^{1/2})<m-2$ for large $C_0$.
\item \emph{Termination.} So the selection stops with $k<m$ differences
$v_1,\ldots,v_k$. For any further $x\in S$, adding $v=F(x)-F(x_0)$ creates
two subset sums within $(2m+1)t_n$. Two subset sums that both contain
$v$, or both do not, are already far apart by translation invariance.
So $v$ is within $(2m+1)t_n$ of $\sum_{j\in J'}v_j-\sum_{j\in I'}v_j$ for some
$I',J'\subseteq\{1,\ldots,k\}$, an element of the signed span. In the
original metric this is $2(2m+1)t_nr$, and with $t_n\le n^{O(1)}$ and
$n<2m^5$ part~1 follows with $Q=m^{O(1)}=(L+\log(2M))^{O(1)}$.
\end{itemize}

\subsection{Integer weights}\label{A:sec:integer-weights}
Take independent copies $U_i$ of $U$ and put $W_j=\sum_{i<j}2^iU_i$
with indices starting at zero. We claim that $W_J$ has a record $P_*$
of diameter $(2J+1)t_{4n}$ and cost
\begin{equation}\label{A:eq:binaryrecord}
                   \MI(W_J;P_*)\le \HH(X)+CJL n^{1/10}.
\end{equation}
The same bound holds with an extra negative copy of $U$.

\emph{In words.} A binary combination of $J$ independent copies of $U$
costs only $O(JLn^{1/10})$ more to describe than a single graph point.
Binary combinations are what allow integer weights up to $2^J$ while
the hypothesis $\|2v\|\le\|v\|$ keeps the errors from growing.

Indeed any signed sum of between one and four independent copies
of $U$ has a record at scale $t_{4n}$ of cost at most $\HH(X)+b_0$,
where $b_0=CLn^{1/10}$. This uses symmetry and \eqref{A:eq:slowrecord}.
To cover shorter sums, pad to four with fresh copies, then condition
on the padding. This merely translates the required sum, and
the mean conditional information is at most the original cost.

Since $U$ is symmetric in law, a signed sum of four independent copies
has the law of the alternating sum of $4n$ terms, to which
\eqref{A:eq:slowrecord} applies, and $(4n)^{1/10}$ is absorbed into $C$. For
fewer copies, the record of the padded sum together with the value of
the padding is a record of the shorter sum, and its information about
the shorter sum is at most the cost of the padded record.

Start at $j=0$ with the record for $-V$, where $V$ is a fresh
copy of $U$. Given a record for $W_j-V$, let $A$ be an independent
copy of $U$ or the difference of two independent copies.
With $Z$ another fresh copy, form
\[
       C=A+V+Z,\qquad D=V-Z,\qquad E=W_j-V.
\]
Then $C+D+2E=A+2W_j$, distributed as $W_{j+1}$ or as
$W_{j+1}$ minus a fresh copy. Take conditionally independent
records given $C,D,E$, each using only its own variable.
The new diameter is at most the previous one plus $2t_{4n}$ by
nonexpansion under doubling. Joint information on all inputs
is at most the sum of the three costs. Given $A,W_j$, the records
of $E,D$ recover the horizontal coordinates of $V,Z$ in that
order, of joint entropy at least $2\HH(X)$. Subtract this from
the joint information by the chain rule. The record for $A+2W_j$
therefore costs at most the previous cost plus $2b_0$. Use the
conditional channel given the target alone for the next step.
This proves \eqref{A:eq:binaryrecord} by induction.

The point of the construction is that $A+2W_j$ is written as $C+D+2E$,
a sum of three terms that are cheap to describe, $C$ and $D$ by the
previous paragraph and $E$ by induction. The fresh copies $V$ and $Z$ are
paid for and then refunded, because the records of $E$ and $D$ reveal their
horizontal coordinates, which carry at least $2\HH(X)$ bits that are not
about $A+2W_j$. We check the steps.
\begin{itemize}
\item $C$ is a signed sum of three or four copies and $D$ of two, so
their records cost at most $\HH(X)+b_0$ each.
\item If $E$ is pinned down to diameter $\delta$, then $2E$ is pinned down to
diameter $\delta$ because $\|2v\|\le\|v\|$. So $C+D+2E$ is pinned down to
diameter $\delta+2t_{4n}$. Starting from $t_{4n}$ for $-V$, after $J$ steps the
diameter is $(2J+1)t_{4n}$.
\item Given $A$ and $W_j$, the record of $E=W_j-V$ determines $\pi V$, and
then the record of $D=V-Z$ determines $\pi Z$. The variables $V,Z$ are
independent of $(A,W_j)$, and $\HH(\pi V)\ge\HH(X)$. So the three records
carry at least $2\HH(X)$ bits about $(V,Z)$ given $(A,W_j)$, and their
information about $(A,W_j)$, hence about $A+2W_j$, is at most the
previous cost plus $2(\HH(X)+b_0)-2\HH(X)$.
\item Replacing the three records by the conditional channel from
$A+2W_j$ alone keeps both the information and the conditional supports.
Using $A$ equal to a difference of two copies continues the induction
with $W_{j+1}-V$, and a single copy at the last step gives $W_J$, of
cost at most $\HH(X)+(2J+1)b_0$.
\end{itemize}

Apply the packing observation to $W_J$ with its horizontal
coordinate, of entropy at least $\HH(X)$. Since this coordinate
is determined by $P_*$, the conditional information is at most
$CJL n^{1/10}$. Translate $W_J$ by a value in \eqref{A:eq:weightedwords}
using signed binary expansions on its independent blocks.
The total horizontal shift is zero. The coupling error is at most
$sJt_n$ with failure probability at most $sJ\varepsilon$.

Here $\MI(W_J;P_*\mid\pi W_J)=\MI(W_J;P_*)-\HH(\pi W_J)$, and
$\HH(\pi W_J)\ge\HH(X)$. To translate, write each $c_i$ in signed binary,
$c_i=\sum_{k<J}\sigma_{ik}2^k$ with $\sigma_{ik}\in\{-1,0,1\}$, and translate
the block $U_k$ by $\sum_i\sigma_{ik}(\hat x_i-\hat y_i)$ using at most $s$ of
the couplings of Section~\ref{A:sec:packing}. Multiplication by $2^k$ does not
increase distances, so each of the at most $sJ$ elementary couplings
contributes an error of at most $t_n$.

Take $m=\lceil C_0(1+L+J+s)^5\rceil$, $m^5\le n<2m^5$ dyadic,
and separation $2msJt_n+(2J+1)t_{4n}$. If $m$ relations were
selected, the preceding argument would give at least $2^m/4$
points of $\mathcal B$ in one horizontal fibre, separated beyond
the record diameter. Indeed $msJ\varepsilon<1/4$ for large $C_0$,
and every successful comparison has equal horizontal coordinates.
This contradicts $m-2>2CJL n^{1/10}$. Maximality proves part 2
and completes the proof of Proposition~\ref{A:prop:metric}.

The details are as in part~1. A subset sum of $m$ selected values uses at most $msJ$
elementary couplings, with total error $msJt_n$ and failure probability
$msJ\varepsilon\le C\,sJ\sqrt L\,m^{-5/4}<1/4$. Reached points of $\mathcal B$
are more than $(2J+1)t_{4n}$ apart, and they lie in the horizontal fibre
of the starting point because the total horizontal shift is zero.
Fact~\ref{A:fact:packing} then gives $m-2\le2CJLn^{1/10}\le4CJLm^{1/2}$,
which is false for large $C_0$ since $JL\le(1+L+J+s)^2$ and
$m^{1/2}\ge C_0^{1/2}(1+L+J+s)^{5/2}$. At termination every further value
lies within the separation of the signed span of the fewer than $m$
selected values, and the separation is $m^{O(1)}$ units, which gives
$Q\le(L+s+J)^{O(1)}$.

\subsection*{A three-term version}
\emph{In words.} If $F(a)+G(b)+J(s-a-b)$ is small for many pairs, then
$F$ already satisfies the quadruple hypothesis, so part~1 applies to it.

\begin{corollary}\label{A:cor:mixed}
Suppose on at least $\beta N^2$ pairs one has
$\|F(a)+G(b)+J(s-a-b)\|\le r$ for three partial maps to $V$
and a fixed total $s$. Then part 1 applies to $F$ with
$K=\max(2,\beta^{-4})$ and initial radius $4r$.
\end{corollary}
\begin{proof}
Pair successes with the same $b$. There are $\ge\beta^2 N^3$
matches of differences of the first and third maps, on matching
horizontal differences, within $2r$. Pair the matches having the
same ordered third-role pair. There are $\ge\beta^4 N^4$ such
pairs of matches by Cauchy--Schwarz. Each resulting first-role
quadruple can have at most $N$ witnesses since the horizontal
difference is fixed. This gives the required quadruple count.

In more detail, if $(a,b)$ and $(a',b)$ are successes, then subtracting
the two relations gives
$\|F(a)-F(a')+J(c)-J(c')\|\le2r$ with $c=s-a-b$ and $c'=s-a'-b$, so
$c-c'=a'-a$. The number of such triples $(b,a,a')$ is
$\sum_b|A_b|^2\ge(\beta N^2)^2/N$, where $A_b$ is the set of successes
with second argument $b$. Each triple has a third-role pair $(c,c')$, and
there are at most $N^2$ such pairs, so by Cauchy--Schwarz at least
$\beta^4N^4$ pairs of triples share their third-role pair. Two triples
$(b_1,a_1,a'_1)$ and $(b_2,a_2,a'_2)$ with the same $(c,c')$ give
$a_1-a'_1=a_2-a'_2$ and $\|F(a_1)-F(a'_1)-F(a_2)+F(a'_2)\|\le4r$. The
quadruple $(a_1,a'_1,a_2,a'_2)$ determines the pair of triples once $b_1$ is
chosen, so it arises at most $N$ times. Hence at least $\beta^4N^3$
quadruples satisfy the quadruple hypothesis with radius $4r$, which is
the hypothesis of Proposition~\ref{A:prop:metric} with $K=\beta^{-4}$, or
$K=2$ if $\beta^{-4}<2$.
\end{proof}
\section{Integral relations involving three lists}\label{A:sec:network}
Let $H$ be a finite abelian group of order $N$, let $V$ be a rational vector
space, and take $B\ge1$. We regard a list $U$ of $d$ vectors in $V$ as the
linear map $\mathbb Q^d\to V$ with these columns.
An integral box of side $T$ consists of combinations with integral
coefficients of absolute value at most $T$.
We use the following elementary propagation lemma. Its error allowance
will be a fixed constant.

\emph{In words.} Suppose every vertex $v$ of $H$ carries a list $U_v$, and
the lists at $x$, $y$ and $x+y$ satisfy integer relations with bounded
coefficients. Then a short concatenation of the lists, at a few sampled
vertices, already produces every term occurring in the relations with
short integer coefficients, except on a twentieth of the pairs. The
sampled vertices are chosen so that relations can be followed outward
from them, like a network, without visiting the whole group.

\begin{lemma}\label{A:lem:network}
At each $v\in H$ let $U_v$ be a list of length $d$. At each
ordered pair $(x,y)$ specify any finite collection of relations
\[
                     U_x u+U_y v+U_{x+y}w=0
\]
with integer coefficient vectors of sup norm at most $B$. Suppose
the set of all individual terms occurring in the relations has
size at most $T$, where $T\ge1$. There is a list formed by concatenating at most
$\big(2+d+\log(2BT)\big)^{O(1)}$ of the $U_v$ such that, off
$N^2/20$ exceptional pairs, every term of every specified relation
is in the integral box on this list with log side length at most
$\big(2+d+\log(2BT)\big)^{O(1)}$.
\end{lemma}

If $d=0$ all terms vanish and the empty list suffices. The constants of the proof are collected here.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Role\\
\midrule
$\Delta=(2dB)^d$ & bound on covolumes and on indices of sublattices\\
$A=2d(1+\lceil\log\Delta\rceil)$ & bound on the length of a chain of lattices\\
$T_0=(2dB)^{6d+6}$ & number of generators needed to write a vector of the box\\
$\gamma=1/(80A)$ & pruning threshold\\
$\ell=\lceil\log(10^5T)\rceil$ & number of directions\\
$m=\lceil10^5\gamma^{-2}(A+\ell+1)^2\rceil$ & number of base points\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
\emph{Step 1: chains of lattices.}
Assume $d,B\ge1$. Write $\Delta=(2dB)^d$ and
$A=2d(1+\lceil\log\Delta\rceil)$. A chain of subgroups of
$\Z^d$, each generated inside $[-B,B]^d$, has at most $A$
strict changes. For an increasing chain the rank can increase
at most $d$ times. At fixed positive rank, the covolume in the
common span is at most $\Delta$ by independent generators and at
least one by the minors formula. A strict change improves it by
a factor of at least two. Reverse a decreasing chain.

In detail, a lattice of rank $r$ generated inside $[-B,B]^d$ contains the
lattice spanned by $r$ independent generators, whose covolume is at most
$\prod\|g_k\|_2\le(\sqrt d\,B)^r\le\Delta$ by Hadamard's inequality. The
squared covolume of an integer lattice is a sum of squares of integer
minors of a basis, by Cauchy--Binet, so it is at least one. A strict
inclusion of lattices of equal rank has index at least two and divides
the covolume by the index. So at each rank there are at most
$\lceil\log\Delta\rceil$ strict steps, and there are at most $d$ changes of
rank, which is within $A$.

\emph{Step 2: short representations.}
Moreover a vector in this box generated over $\Z$ by a subset
of the box is a signed sum of at most $T_0=(2dB)^{6d+6}$
of those generators with repetitions. Choose $r$ independent ones
spanning the rational span and project onto $r$ coordinates with
a nonsingular minor. Modulo the projected independent generators
the projected lattice has order at most $\Delta$. A shortest path
in this quotient expresses the required residue in at most $\Delta$
steps. The remaining coordinates are bounded by $(1+\Delta)B$ and
the remaining integral coefficients by Cramer's rule, giving the
stated estimate. The zero-rank case is immediate.

In detail, let $\Lambda$ be generated by $G\subseteq[-B,B]^d$, let
$g_1,\ldots,g_r\in G$ be independent with the same rational span, and
$\Lambda'=\langle g_1,\ldots,g_r\rangle$. The index $[\Lambda:\Lambda']$ is the
ratio of covolumes, so it is at most $\Delta$. In the finite group
$\Lambda/\Lambda'$, generated by the images of $G$, every element is
reached by a path of fewer than $\Delta$ steps from $\pm G$. So a vector $x$
of the box in $\Lambda$ is a signed sum of fewer than $\Delta$ generators plus
an element $y$ of $\Lambda'$ with $\|y\|_\infty\le(1+\Delta)B$. Writing
$y=\sum_kc_kg_k$ and solving on a nonsingular $r\times r$ minor, Cramer's rule
and Hadamard's inequality give $|c_k|\le r^{r/2}(1+\Delta)B^r$. The total
number of generators used is at most
$\Delta+d^{d/2+1}(1+\Delta)B^d\le T_0$.

\emph{Step 3: pruning.}
At vertex $z$ form the lattice $\Lambda_z$ generated by the
coefficient vectors of all its occurrences, counting repeated
positions separately. Put $\gamma=1/(80A)$. Whenever deleting at
most $\gamma N$ incident ordered pairs strictly reduces the lattice
at some vertex, delete those pairs globally and charge that vertex.
There are at most $A$ charges per vertex, so fewer than $N^2/40$
pairs are deleted. In the remaining system each proper subgroup
of $\Lambda_z$ misses coefficients on more than $\gamma N$
incident pairs.

Here an occurrence of $z$ is a position $x$, $y$ or $x+y$ of a relation at
a pair, and the incident pairs of $z$ are those with $z$ in one of these
positions. Deletions only shrink the lattices, so the lattice at each
vertex runs through a decreasing chain, which by Step~1 has at most $A$
strict steps. Charged deletions are among them, so the total number of
deleted pairs is at most $N\cdot A\cdot\gamma N=N^2/80$. If some proper
subgroup of $\Lambda_z$ contained the coefficients on all but $\gamma N$
incident pairs, deleting those pairs would shrink $\Lambda_z$, which no
longer happens when the pruning stops.

\emph{Step 4: a sampled network.}
We want to encounter the required terms without visiting the
entire group. Put $\ell=\lceil\log(10^5T)\rceil$. Choose
independent uniform directions $a_1,\ldots,a_\ell$ and independent
uniform $b_1,\ldots,b_m$, where
\[
                  m=\lceil 10^5\gamma^{-2}(A+\ell+1)^2\rceil .
\]
Retain the lists at
\[
               b_i,\qquad \pm(a_k+b_i-b_j)
             \quad(1\le k\le\ell,\ 1\le i,j\le m).
\]
For $I\subseteq[\ell]$ let $n_I=\sum_{k\in I}a_k$.
Condition on the directions, and for every nonempty $I$, take
$k=\max I$, $n=n_I$, $a=a_k$. For each $i\in[m]$ set $z=n+b_i$ and
\[
        x_j=n-a+b_j,\quad y_j=a+b_i-b_j,\quad x_j+y_j=z
        \qquad (j\ne i).
\]
Inspect the three pairs $(x_j,y_j),(z,-y_j),(-y_j,z)$,
taking the coefficients at the indicated occurrence of $z$ in
each of its three roles. Given $b_i$, these batches are independent
over $j$. Each role has a uniform partner. If the sampled lattice
is still proper, the next batch increases it with probability at
least $\gamma/3$, since at least one role accounts for a third
of the escaping pairs. Count every batch after completion as a
success. The number of successes dominates a binomial variable
with parameters $m-1,\gamma/3$, by successive conditional coupling.
More than $A$ successes force completion. The probability of
failure is at most $\exp(-(m-1)\gamma/24)$ by the binomial tail
bound. A union bound over at most $2^\ell m$ choices shows that
all these tests succeed with probability above $0.99$.

The points $n_I+b_i$ are the vertices to be reached, and the network
reaches $n_I+b_i$ from the points $x_j=n_{I\setminus\{k\}}+b_j$, which have one
direction fewer, through the retained points $\pm y_j$. In each of the three
inspected pairs the other two positions are $x_j$ and $\pm y_j$, since
$z-y_j=x_j$. The sampled lattice at $z$ is generated by the coefficients at
$z$ in the inspected relations. If it is a proper subgroup of $\Lambda_z$,
Step~3 gives more than $\gamma N$ incident pairs with a coefficient outside
it, and one of the three roles has more than $\gamma N/3$ of them among its
$N$ pairs. A uniform partner hits one of these with probability more than
$\gamma/3$, and then the sampled lattice grows strictly, which by Step~1
happens at most $A$ times. Conditioning on the past and using the fresh
$b_j$ at each batch gives the binomial comparison. The tail bound is the
Chernoff bound $\PP(X\le\mu/2)\le e^{-\mu/8}$ with $\mu=(m-1)\gamma/3\ge2A$,
and $2^\ell m\,e^{-(m-1)\gamma/24}<0.01$ by the choice of $m$.

\emph{Step 5: propagation.}
Suppose that at every $n-a+b_j$ the values of all coefficient
vectors in the final lattice and the original box are covered at
cost $C\ge B$ on the retained lists. Then at $n+b_i$ they are
covered at cost $3T_0 C$. Indeed express the vector by the sampled
generators just obtained. Each generator's relation uses one term
at $x_j$ and the other at $\pm y_j$, whose list was retained.
This reasoning applies to coincident vertices as well. Start
at $n=0$ with cost $B$ and proceed by induction on $|I|$.
The final cost at every sampled point is at most $B(3T_0)^\ell$.

Here a value is covered at cost $C$ if it lies in the integral box on the
retained lists with coefficients bounded by $C$. Once the sampled lattice
at $z$ is all of $\Lambda_z$, Step~2 writes a coefficient vector $c$ of the
box in $\Lambda_z$ as a signed sum of at most $T_0$ sampled generators. Each
generator $g$ comes from a relation in which $U_zg$ equals minus the sum of
a term at $x_j$, covered at cost $C$ by induction because its coefficient
lies in $\Lambda_{x_j}$ and in the box, and a term on the retained list at
$\pm y_j$ with coefficients at most $B\le C$. So $U_zc$ is covered at cost
at most $2T_0C$. At $n=0$ the vertices $b_i$ themselves are retained.

\emph{Step 6: hitting every term.}
For each term value $v$, let $D_v$ be the set of vertices at which
it occurs after pruning, and $p_v=|D_v|/N$. Before conditioning,
the $2^\ell$ points $n_I+b_1$ are pairwise independent uniform.
Indeed a coordinate of the symmetric difference gives a unit
coefficient in their difference, independently of the common
uniform translation. For $p_v>0$ the second moment bound on the
number of hits gives
\[
    \PP(D_v\text{ missed})\le (2^\ell p_v)^{-1},\qquad
    \E\sum_{v:\,D_v\text{ missed}} p_v\le T2^{-\ell}.
\]
Hence we can fix a sample passing all the propagation tests for
which the union of the missed $D_v$ has density below $1/1000$.
Only now remove the remaining pairs touching this union in any of
the three roles. This costs at most $3N^2/1000$ further pairs.
All terms still present have the required representations.

In detail, for $I\neq I'$ the difference $n_I-n_{I'}$ contains some $a_k$
with coefficient $\pm1$, so it is uniform, and it is independent of the
uniform translate $n_I+b_1$. Hence the two points are independent and
uniform. The number $X$ of $I$ with $n_I+b_1\in D_v$ has mean $2^\ell p_v$ and,
by pairwise independence, variance at most $2^\ell p_v$, so Chebyshev's
inequality gives the first bound. Summing $p_v$ times it over the at most
$T$ values gives the second, which is at most $10^{-5}$. By Markov's
inequality the union of the missed sets has density below $1/1000$ with
probability above $0.99$, so a sample with both properties exists. On a
pair that survives the final removal, every term value $v$ occurs at some
sampled point $n_I+b_1$, with a coefficient vector of the box in the
lattice there, so $v$ is covered at cost $B(3T_0)^\ell$. The deleted pairs
number fewer than $N^2/40+3N^2/1000<N^2/20$. The list consists of at most
$m+2\ell m^2$ lists $U_v$, and both this number and
$\log(B(3T_0)^\ell)$ are bounded by $(2+d+\log(2BT))^{O(1)}$.
\end{proof}

\clearpage

\papertitle{Direct constructions in orders three and four}\label{joint:part}
\section{What does a large third Gowers norm detect?}\label{U3:start}

An additive character becomes constant after one multiplicative
difference. A quadratic phase becomes constant after two. The third
Gowers norm asks, in an averaged sense, how close a function is to
passing the resulting test on the eight vertices of a cube.
On a cyclic group the functions it detects include phases built
using fractional parts. To describe these without a discontinuity
one uses a two-step nilmanifold.

Write $C_N=\Z/N\Z$, $\T=\R/\Z$, $e(t)=\exp(2\pi i t)$ and
use normalized counting measure. Our convention is
\[
 \Delta_h f(x)=f(x)\overline{f(x+h)},\qquad
 \|f\|_{U^1}=|\E f|,\qquad
 \|f\|_{U^{j+1}}^{2^{j+1}}=\E_h\|\Delta_h f\|_{U^j}^{2^j}.
\]
All logarithms are to base two. Let $\Hh_r$ have coordinates
$(s,t,z)\in\R^r\times\R^r\times\R$ and product
\begin{equation}\label{U3:eq:heis}
      (s,t,z)(s',t',z')=(s+s',t+t',z+z'+t\cdot s').
\end{equation}
Let $\Gamma_r$ consist of its integer points and
$X_r=\Hh_r/\Gamma_r$, using right lattice equivalence.
We use the right-invariant chain metric in these coordinates,
as defined below.

\begin{theorem}\label{U3:thm:upper}
There is an absolute $C$ such that for every $N\ge1$,
$0<\delta\le1$ and $f:C_N\to\C$ with $|f|\le1$ and
$\|f\|_{U^3}\ge\delta$, there are
\[
       d\le C\log(2/\delta),\qquad g\in\Hh_1^d,\quad
       g^N\in\Gamma_1^d,\qquad F:X_1^d\to\C
\]
satisfying
\[
 \|F\|_\infty+\Lip(F)\le1,\qquad
 \abs{\E_{n\in C_N} f(n)F(g^n\Gamma_1^d)}\ge(\delta/2)^C .
\]
\end{theorem}

The dimension is $3d$. Each block has integral unit commutator
coefficients and Lie structure constants of magnitude at most one.
The constants in the dimension and correlation bounds are absolute.
The readout may
depend on the function without a bit-complexity bound.
We also obtain the conclusion with period $N$ for the normalized
interval norm on $[0,N)$, as shown in Section~\ref{U3:sec:period}.

\begin{theorem}\label{U3:thm:lower}
For each integer $r\ge1$ there are $1$-bounded functions $f_N$ on
$C_N$ with $\|f_N\|_{U^3}\ge16^{-r}$ for all sufficiently large $N$
such that for every fixed degree, rationality and Lipschitz bound
\[
   \sup_{\dim G<2r+1}
   \abs{\E_{0\le n<N} f_N(n)F(g(n)\Gamma)}\ \longrightarrow\ 0 .
\]
Here the supremum allows connected simply connected nilpotent groups
$G$, cocompact lattices $\Gamma$, polynomial orbits on the integer
representatives and $1$-bounded Lipschitz readouts. We use
the connected filtration and adapted Mal'cev basis conventions
of \cite[Sections 2--3]{LSS}. The Lipschitz bound is measured in
the quotient chain metric of the same bounded-rationality basis.
\end{theorem}

Choosing $r=\lfloor\log_{16}(1/\delta)\rfloor$ gives a lower bound
of order $\log(1/\delta)$ for any positive guarantee uniform in
the group order. The conclusion still holds on restricting to primes.

\subsection{Background and the role of integer progressions}
Green and Tao \cite{GT3} established the inverse theorem at order
three. The elementary targets in \cite[Definition 1.8 and Theorem 1.9]{Equiv}
include products of Heisenberg nilmanifolds. Their Conjecture 1.11
asks for subpower dimension in $1/\delta$ and subpower bounds on
the logarithms of the other costs. Their Theorem 1.13 relates
this to a weak form of the inverse sumset problem in the integers.
Manners \cite{M} develops the quantitative theory of approximate
polynomials on cyclic groups, including the diagonal argument
we use. Leng, Sah and Sawhney \cite{LSS} give quasipolynomial
inverse bounds on intervals in every fixed higher degree.

For arbitrary finite abelian groups see Jamneshan and Tao
\cite[Theorem~1.10]{JTor}. For odd order groups Raghavan
\cite[Theorem~1.8]{Rag} gives a local quadratic correlation on a
translated Bohr set. Here the test is global and periodic. See
Green, Manners and Tao \cite[Theorem~1.11]{GMT} for the earlier
reduction in the inverse sumset argument.

Two ingredients from inverse sumset theory enter our proof.
Gowers, Green, Manners and Tao \cite[Theorem 1.3]{GGMT} give a
large subset of logarithmic affine dimension in a torsion-free
group. The entropy method of Raghavan \cite{Rag} gives a way to
bound the size of a convex progression. We need only a relatively
coarse bound on its size. In particular the argument neither assumes
nor proves the full polynomial volume bound for convex progressions
over the integers. The permission to choose an arbitrary Lipschitz
readout on a product of logarithmically many factors is important.

\subsection{Plan of proof}
Put $K=2/\delta$ and $L=\log(2K)$. Call a cardinality at most
$\poly$ small, and a proportion at least $\many$ popular. Constants
in these conventions may change by absolute factors at each of a
bounded number of steps. We first work on $C_p$ for arbitrarily
large primes $p$ depending on $K$. No estimate will depend on the
sizes of the particular frequencies.

For real $f$, write
\[
 S(a,y)=\E_x f(x)f(x+a)f(x+y)f(x+a+y).
\]
The $U^3$ hypothesis gives a large mean square for $S$. We will
find one significant Fourier frequency in $y$ at each of a popular
set of $a$'s. These frequencies fit a graph of small doubling.

\begin{center}
\begin{tikzpicture}[font=\small,box/.style={rounded corners=2pt,
draw=ink!55,inner sep=5pt,align=center,minimum height=1.06cm,text width=3.7cm},
arr/.style={-{Latex[length=1.7mm]},ink!75,thick}]
\node[box] (a) at (0,0) {Large partial\\ Fourier coefficients};
\node[box] (b) at (4.85,0) {Real lifts of\\ $O(L)$ characters};
\node[box] (c) at (9.7,0) {Integer parts with\\ a small-doubling graph};
\node[box,fill=deep!6] (d) at (9.7,-1.8) {Predictions from\\ $O(L)$ base characters};
\node[box,fill=deep!6] (e) at (4.85,-1.8) {Average of squared\\ Fourier coefficients};
\node[box,fill=deep!6] (f) at (0,-1.8) {One periodic test on\\ $O(L)$ factors};
\draw[arr] (a)--(b);\draw[arr] (b)--(c);\draw[arr] (c)--(d);
\draw[arr] (d)--(e);\draw[arr] (e)--(f);
\end{tikzpicture}
\end{center}

The integer parts present the main quantitative issue. There
can be $2^{O(L^2)}$ joint choices. Choosing the most common one
would only guarantee a quasipolynomial fraction. Instead we use
a probability distribution over the choices which varies smoothly
with $O(L)$ characters of the base point. The predictor need be
correct only on a popular fraction of trials. A positive Fourier
identity ensures that incorrect predictions cannot cancel the
contributions of correct ones.

\section{From Fourier coefficients to a small sumset}\label{U3:sec:graph}

For a function $u$ on $C_p$ use
$\widehat u(\xi)=\E_y u(y)e(-y\xi/p)$. We will often use
\[
   \|u\|_{U^2}^4=\sum_\xi|\widehat u(\xi)|^4 ,
\]
which follows by expanding the squared autocorrelation and
using Parseval. For real $1$-bounded $f$, the partial Fourier
coefficients of $S$ are
\[
    m(a,\xi)=\abs{\widehat{f(\cdot)f(\cdot+a)}(\xi)}^2,\qquad
    \sum_\xi m(a,\xi)\le1 .
\]
The same statement holds in the other variable by symmetry.
Averaging the squared second difference mean gives
$\E_{a,y} S(a,y)^2=\|f\|_{U^3}^8$. Thus on a set $U$ of density
at least $\delta^8/2$ we can prescribe a frequency $\xi(a)$
with $m(a,\xi(a))\ge\delta^8/2$. Indeed the largest coefficient
in each row dominates the sum of the squares of the coefficients.

For $R_y(a)=\ind_U(a)e(-y\xi(a)/p)$ we have
\[
 \delta^{16}/4\le \E_{a,y}R_y(a) S(a,y)
 \le \E_y\|\widehat{R_y}\|_\infty
 \le \E_y\|R_y\|_{U^2}.
\]
The middle bound uses the nonnegative spectrum of $S(\cdot,y)$
of total mass at most one. Raise to the fourth power and use
Jensen. By orthogonality, the graph of $\xi$ has at least
$(\delta^{16}/4)^4p^3$ ordered additive quadruples. Replace
$\xi$ by its integer representatives in $[0,p)$. This costs a
factor at most three in the count. For each horizontal difference
write $r(t)$ for the multiplicity of the ordinary vertical
difference $t$. A match modulo $p$ uses $r(t)r(t+jp)$ with
$j\in\{-1,0,1\}$. Each sum over $t$ is at most $\sum_t r(t)^2$
by Cauchy--Schwarz.

The frequency-graph argument goes back to Gowers \cite{Gowers98}.
See Green and Tao \cite[Section 5, Propositions 5.1 and 5.4]{GT3}.
Here we lift the frequencies to integers before passing to a set of small doubling.
By Balog--Szemer\'edi--Gowers \cite[Theorem 5.2]{GT3} and
Pl\"unnecke--Ruzsa there is a subset $A\subset U$ of popular
density on which
\[
             \mathcal G=\{(a,[\xi(a)]_p):a\in A\}\subset C_p\times\Z,
       \qquad |\mathcal G+\mathcal G|\le \poly|\mathcal G|.
\]
Here and below brackets denote representatives in $[0,p)$.

\section{Logarithmically many coordinates}\label{U3:sec:lifts}

An affine character lift on a subset of $C_p$ is a real function
equal modulo one to a character plus a constant. The following
two forms of coordinate control will be used, first on the graph
above and then on a set of frequencies. In this section, a small
doubling constant means at most $K^{C_0}$, and a popular fraction
means at least $K^{-C_0}$, with absolute powers in the conclusions
allowed to depend on the fixed $C_0$.

\begin{proposition}\label{U3:prop:coordinates}
For all sufficiently large primes $p$ in terms of $K$ the following
hold.
\begin{enumerate}
\item Let $A\subset C_p$ have popular density and let
$u:A\to\Z$ have a graph of small doubling in $C_p\times\Z$.
On a popular subset $D$ one has
\begin{equation}\label{U3:eq:readout}
              u(a)/p=c+\sum_{i=1}^r \alpha_i z_i(a),
              \qquad r=O(L),
\end{equation}
with arbitrary real coefficients, where $z_i$ are affine
character lifts of magnitude at most $2\lceil K\rceil$.
Writing $z_i=\{z_i\}+n_i$ with $\{z_i\}\in[0,1)$,
the graph of the integer vector $n$ on $D$ has small doubling.
We may also require each $\{z_i\}$ to lie in a fixed interval
of length $1/4$ on $D$.
\item Let $\mathcal A\subset C_p$ be nonempty, have small
doubling and satisfy $\log(2|\mathcal A|)\le C_0 L^2$.
A popular fraction of it lies in
\begin{equation}\label{U3:eq:freqbox}
 \left\{\sum_{i=1}^{d} m_i\gamma_i:\quad
               m_i\in\Z,\ |m_i|\le2\lceil K\rceil\right\}
\end{equation}
for some $\gamma_i\in C_p$ and $d=O(L)$.
\end{enumerate}
\end{proposition}

The sum of the logarithms of the coordinate widths is the relevant
quantity. A coordinate of size $K^j$ will cost $O(j)$ positions
when written in digits. We can afford total logarithmic width
$O(L^2)$ in $O(L)$ coordinates.

\subsection{A set with short character representatives}
We give the entropy calculation, following the method in
\cite[Sections 3--4]{Rag} with a fixed penalty. Let $\mathcal A$
be a finite set of size $M$ and small doubling in either $\Z$ or
$C_p\times\Z$. For a random variable $X$ let $nX$ denote the sum
of $n$ independent copies. Write $\ent$ for entropy in bits and
\[
             d(X,Y)=\ent(X-Y)-\tfrac12\ent(X)-\tfrac12\ent(Y)
\]
with independent draws, including for repeated laws.
We use the entropy triangle inequality and diminishing increments.
For independent $X,Y,Z$, the pair $(X-Y,Y-Z)$ determines
$X-Z$, and conditional on that difference it still has entropy
at least $\ent(Y)$ by conditioning further on $X,Z$.
This proves $d(X,Z)\le d(X,Y)+d(Y,Z)$.
Also $\ent(X+Z)-\ent(X)$ is the mutual information of $Z$ with
$X+Z$, so adding independent noise to $X$ can only decrease the
increment. See also \cite{MK}.

On probability laws supported on $\mathcal A$ take a minimizer
of $D_1-\lambda S_1$, where
\[
 D_n=d(nX,nY),\qquad S_n=\ent(nX)+\ent(nY),\qquad \lambda=10^{-3}.
\]
It exists by compactness. Taking uniform laws and using
$|\mathcal A-\mathcal A|\le|\mathcal A+\mathcal A|^2/M$ gives
$D_1+\lambda(2\log M-S_1)=O(L)$.
For $n\ge2$ condition the two first summands on their respective
totals $U=X_1+\cdots+X_n$, $V=Y_1+\cdots+Y_n$.
The pair
\[
        (X_1-Y_1,(U-X_1)-(V-Y_1))
\]
has independent components and determines $U-V$. Conditional
on $U-V$ its entropy is at least $\ent(X_1-Y_1\mid U,V)$.
The sum of the entropies of the two conditional first summands,
averaged over the totals, is $S_1+S_{n-1}-S_n$.
Consequently $D_1+D_{n-1}$ is at least $D_n$ plus the mean
conditional distance. Minimality bounds the latter below by
$D_1-\lambda(S_n-S_{n-1})$. Summing gives
\[
         D_n\le b_n:=D_1+\lambda(S_n-S_1).
\]
Diminishing increments, applied with a negative third copy of
any $Z$, give
\[
  \ent(Z_1+Z_2)\le\ent(Z_1+Z_2-Z_3)
                             \le2\ent(Z_1-Z_3)-\ent(Z).
\]
Using also $d(nX,nX)\le2D_n$ and its analogue for $Y$ gives
$S_{2n}-S_n\le8D_n$. Since $1+8\lambda<2^{1/10}$, dyadic
iteration and monotonicity yield
\begin{equation}\label{U3:eq:slow}
        \ent(X)\ge\log M-O(L),\qquad
        \ent(nX)-\ent(X)\ll L n^{1/10}.
\end{equation}

Take $n=\lceil C_1 L^2\rceil$. The next entropy increment
is $O(L n^{-9/10})$ by averaging the preceding increments.
It equals the mean relative entropy of $x+nX$ from $(n+1)X$
for $x$ drawn with law $X$. By Pinsker's inequality and Markov,
for a sufficiently large absolute $C_1$ there is a subset
$S\subset\mathcal A$ of $X$-mass at least $1/2$ on which any
two such translates have total variation distance at most $1/100$.
The entropy bound in \eqref{U3:eq:slow}, conditioning on membership
in $S$, gives $|S|\ge M/K^{O(1)}$.

On the compact dual of the ambient discrete group put
\[
                \Omega=\{\theta:|\E e(\theta(nX))|\ge1/2\}.
\]
Characters are written additively with values in $\T$.
For $a,b\in S$ the moduli of the differences of the phases
$e(\theta(a)), e(\theta(b))$ are at most $4/100$ throughout
$\Omega$. Thus $\|\theta(a-b)\|_\T<1/64$.

The normalized Haar measure of this set satisfies
\begin{equation}\label{U3:eq:omega}
                         |\Omega|\ge M^{-1}2^{-O(L^{7/5})}.
\end{equation}
To see this, let $U$ be uniform on $\mathcal A$ and take
$l=\lceil C_2 L^2\rceil$. By \eqref{U3:eq:slow},
\[
       \ent((ln)X+U)
          \le\ent(X+U)+\ent((ln)X)-\ent(X)
          \le\log M+O\big(L(ln)^{1/10}\big),
\]
where $ln$ denotes the product of the two integers.
Parseval gives
\[
 \int |\E e(\theta(nX))|^{2l}|\E e(\theta(U))|^2\,d\theta
                   \ge 2^{-\ent((ln)X+U)}
\]
since collision probability is at least two to the minus entropy.
The contribution from outside $\Omega$ is at most $4^{-l}/M$.
Choose $C_2$ sufficiently large after $C_1$. This proves
\eqref{U3:eq:omega}.

\subsection{Lifting into a real vector space}
In the graph case restrict horizontal representatives to one
interval of length less than $p/16$, losing a bounded factor in
size. Fix $a_0\in S$ after this restriction. Lift each $a\in S$
by retaining the ordinary integer coordinates, the chosen horizontal
representative if present, and the centred real representatives
of $\theta(a-a_0)$ for every $\theta\in\Omega$. Denote this lift by
$\ell(a)$. All equalities of two-term sums in $S$ lift to equalities
of real vectors. This follows from the widths of the horizontal
and character coordinates. Thus the lifted set has small doubling.

Apply the weak polynomial Freiman--Ruzsa theorem over the integers
\cite[Theorem 1.3]{GGMT}. The subgroup generated by the finitely
many lifted vectors is free abelian of finite rank, so we can
apply the theorem in integer coordinates and map back linearly.
On a popular fraction $S'$ of $S$ the lift has affine dimension
$r=O(L)$. Let $\mathcal L$ be the group generated by differences
of these lifts in their $r$-dimensional real span. This is a
lattice. Indeed a sufficiently small element in the inherited sup
norm has all ordinary and horizontal integer coordinates zero.
Every character coordinate is then integral by its defining
congruence, and hence zero if small. This argument works even
if $\Omega$ is infinite.

Let $C$ be the symmetric convex hull of these lift differences.
The projection back to the original group is injective on
$\mathcal L\cap C$ because the horizontal representatives have
width less than $p$ when present, and the character lifts have
width less than one. Every projected point has character values on
$\Omega$ lying in the arc of radius $1/8$. The Fourier transform of
$\ind_\Omega$ therefore has modulus at least $|\Omega|/\sqrt2$
at each such point. By Parseval and \eqref{U3:eq:omega},
\begin{equation}\label{U3:eq:count}
                      |\mathcal L\cap C|\le2/|\Omega|
                                       \le M\,2^{O(L^{7/5})}.
\end{equation}

For an integer set put $\Lambda=\mathcal L$. For a graph let
$\Lambda$ be the kernel in $\mathcal L$ of reduction onto $C_p$
in the horizontal coordinate. This reduction is onto since $S'$
has at least two distinct horizontal points when $p$ is sufficiently
large. Still in the graph case, translate $\Lambda\cap C$ by one difference from a fixed
anchor for each point of $S'$. These translates are disjoint in
$\mathcal L\cap 2C$. Grouping the latter points by residue modulo
$5\mathcal L$ and subtracting a fixed representative in each class
gives
\[
       |S'|\,|\Lambda\cap C|\le|\mathcal L\cap 2C|
                                      \le5^r|\mathcal L\cap C|.
\]
For the last bound divide each difference by five. In particular,
in the graph case $\log|\Lambda\cap C|\ll L^{7/5}$.

\subsection{The total cost of the coordinates}
In positive dimension choose a maximal absolute determinant frame
in $C$ as Euclidean coordinates. Replacing a frame member by any
point of $C$ bounds each new coordinate by one. The frame and
its negatives lie in $C$, so
\[
                   r^{-1/2} B_2^r\subseteq C\subseteq r^{1/2}B_2^r .
\]
Let $\lambda_i,\mu_i$ denote the increasing Euclidean successive
minima of $\Lambda$ and its dual. We use
\begin{equation}\label{U3:eq:width}
  \prod_{i=1}^r(1+\sqrt r\,\mu_i)
            \le (Cr)^{O(r)}|\Lambda\cap C|,
\end{equation}
where in the factor $Cr$ the letter $C$ denotes an absolute
constant. Indeed $\lambda_i\mu_{r+1-i}\ge1$ by the integral
pairing, while Minkowski's second theorem applied on both sides
gives $\prod_i\lambda_i\mu_i\le(Cr)^r$. It suffices therefore to
bound $\prod_i\max(1,\lambda_i^{-1})$. Take independent lattice
vectors of lengths $\lambda_i$. Nonnegative integer combinations
with each coefficient at most $\lfloor r^{-3/2}/\lambda_i\rfloor$
lie in $r^{-1/2}B_2^r$, so counting them proves the bound.

Take independent dual forms at the successive minima and apply
them to differences from one fixed lifted point. The resulting
coordinates have magnitudes at most $\sqrt r\,\mu_i$ and recover
all the input differences by a linear map. In the graph case
their reductions modulo one factor through the horizontal
coordinate since they are integral on its kernel. They are thus
affine character lifts on the original input set. Their total
logarithmic width is $O(L^{7/5}+L\log(2L))$ by \eqref{U3:eq:width}.
The original vertical coordinate divided by $p$ is a real affine
readout. Dimension zero just gives a constant.

For the integer-set application the dual coordinate map sends
$\mathcal L$ into $\Z^r$ with index at most
\[
        \det(\mathcal L)\prod_i\mu_i\le\prod_i\lambda_i\mu_i
                                             \le(Cr)^r.
\]
The first inequality here for the index is Hadamard's determinant
bound. The next uses an independent frame in $\mathcal L$.
Consequently the original integer-valued linear coordinate has
a readout in these new coordinates with denominator dividing
the index. By \eqref{U3:eq:count} and \eqref{U3:eq:width} the total cost
is $O(\log(2M)+L^{7/5}+L\log(2L))$ bits.

\begin{proof}[Completion of Proposition~\ref{U3:prop:coordinates}]
For part 1 write the integer part of each coordinate, including
its sign, in base $b=\lceil K\rceil$, leaving its fractional part
in the lowest digit. The other digits lift the zero character.
The coordinate count is bounded by
$O(r+\sum_i\log(2+\sqrt r\,\mu_i)/\log b)=O(L)$.
Multiply the readout coefficients by the corresponding place
values. The integer digit graph has small doubling. To verify
this, fix a sum of two points in the original graph. Each old
coordinate sum is then fixed. The sum of the two integer parts
has at most two choices. Once this integer sum is given, the sum
at the lowest digit is prescribed modulo $b$ and has at most four
choices in $[-2b+2,2b-2]$. Subtract and divide by $b$ and continue.
There are only $K^{O(1)}$ choices altogether. The horizontal
coordinate of the sum is already fixed. Finally restrict each
fractional part to one of four equal subintervals by joint
pigeonholing. The loss is at most $4^{O(L)}$.

For part 2 first rectify $\mathcal A$ into the integers. When
$p>16^{|\mathcal A|}$ two of the $p$ simultaneous dilates have
all coordinates in the same boxes of the partition of the circle
into sixteen equal intervals. Their nonzero difference sends
$\mathcal A$ into $(-p/16,p/16)$ in centred representatives.
All pair-sum equalities lift. The preceding integer construction
with $M=|\mathcal A|$ now gives total cost $O(L^2)$. Split the
integer coordinates into digits as before, taking also one
generator for the translate. The readout denominator is coprime
to $p$ once $p$ exceeds the uniform index bound. Reduce modulo
$p$ and undo the initial dilation. This gives \eqref{U3:eq:freqbox}.
\end{proof}

\section{Predicting the integer parts}\label{U3:sec:predict}

Let $n:D\to\Z^r$ be the vector in Proposition~\ref{U3:prop:coordinates}.
Pigeonholing this vector could lose more than a power of $K$. We
construct a distribution on its possible values that varies slowly
in a few additive coordinates. The distribution can have a very
large support.

\begin{lemma}\label{U3:lem:predict}
Suppose $D\subset C_p$ has popular density, the graph
$\mathcal B$ of $n$ has small doubling and
$\log(2|n(D)|)=O(L^2)$. For $p$ sufficiently large in terms of $K$
there are an additive map $\gamma:C_p\to\T^d$, $d=O(L)$, and
probability distributions $\nu_z$ on $n(D)$, $z\in\T^d$, such that
\begin{align}
   \E_a\ind_D(a)\nu_{\gamma(a)}(n(a)) &\ge\many,\label{U3:eq:success}\\
   \sum_{v\in n(D)}|\nu_z(v)-\nu_{z'}(v)|&\le\poly\|z-z'\|_{\T^d}.
   \label{U3:eq:predictlip}
\end{align}
An expression multiplied by $\ind_D(a)$ is taken to vanish off $D$.
We use the maximum of the circle distances.
\end{lemma}

\begin{proof}
\emph{A useful set of shifts.}
Let $E$ be a largest fibre of $n$ and $\beta=|E|/p$.
Then $\beta\ge |D|/(p|n(D)|)$, so $\log(2/\beta)=O(L^2)$.
The set $E$ has small doubling. Indeed, translating its graph
sumset by one graph point for each output value gives disjoint
subsets of $3\mathcal B$, so
\[
    |n(D)|\,|E+E|\le |3\mathcal B|\le \poly |D|.
\]
For fixed signed sums of a small-doubling set we use Ruzsa's
triangle inequality and \cite[Theorem 5.3]{GT3}, bounding the
size of a pure sum by adjoining a negative translate if needed.
If $a,u\in D$ and $a-u\in E-E$, then $n(a)-n(u)$ belongs to
\[
             R=\{v:(0,v)\in 2\mathcal B-2\mathcal B\}.
\]
Adding $\mathcal B$ gives $|R|\,|\mathcal B|\le|3\mathcal B-2\mathcal B|$,
so $R$ is small. Thus a shift in $E-E$ is useful even if it
does not preserve the label exactly.

\emph{Frequencies controlling some useful shifts.}
Write $J\ge2$ for a small bound on $|E+E|/|E|$.
Put $\sigma=(2J)^{-1/2}$ and
$\mathcal S=\{\xi:|\widehat{\ind_E}(\xi)|\ge\sigma\beta\}$.
By the additive energy bound and Parseval,
\[
    \sum_\xi|\widehat{\ind_E}(\xi)|^4\ge\beta^3/J,\qquad
    \sum_\xi|\widehat{\ind_E}(\xi)|^2=\beta .
\]
Removing the part outside $\mathcal S$ loses at most half the
first lower bound. Hence
$(2J\beta)^{-1}\le|\mathcal S|\le2J/\beta$.
Choose unit phases $c_\xi$ to align the terms in the Fourier sum.
H\"older and orthogonality give
\[
 \sigma\beta |\mathcal S|
 \le \abs{\E_x\ind_E(x)\sum_{\xi\in\mathcal S}c_\xi e(\xi x/p)}
 \le \beta^{3/4}\mathsf E(\mathcal S)^{1/4},
\]
where $\mathsf E$ counts ordered additive quadruples.
In particular $\mathsf E(\mathcal S)\ge|\mathcal S|^3/(2J)^3$.
Apply Balog--Szemer\'edi--Gowers as in Section~\ref{U3:sec:graph},
then part 2 of Proposition~\ref{U3:prop:coordinates}. We obtain
$T\subseteq\mathcal S$ in a box \eqref{U3:eq:freqbox} with
\[
         |T|\ge K^{-O(1)}/\beta,\qquad
         \sum_{\xi\in T}|\widehat{\ind_E}(\xi)|^2\ge\many\beta .
\]
The prime threshold can be fixed uniformly because the bound for
$\log(2/\beta)$ was set already.

\emph{A positive kernel.}
Put $\gamma(h)=(\gamma_i h/p)_{i=1}^d$ modulo one using that box,
and on $\T^d$ set
\[
 W(z)=\exp\left(-A\sum_i(1-\cos(2\pi z_i))\right),\qquad
 w(h)=\frac{W(\gamma(h))}{\E_u W(\gamma(u))}.
\]
Here $A\ge1$ will be a sufficiently large fixed power of $K$.
All the Fourier coefficients of $W$ are nonnegative by the
exponential series, which converges absolutely in Fourier norm.
Its constant coefficient is at least $(c/\sqrt A)^d$ by integrating
near zero in each coordinate. The same lower bound holds for the
denominator. The Fourier coefficients of $w$ are nonnegative as
well. Choose $\epsilon=1/(100(1+d)\lceil K\rceil)$.
Where $\|\gamma(h)\|_{\T^d}\le\epsilon$, every character in $T$
has real part at least $3/4$. The normalized $w$-mass of the
complement is at most
\[
            \exp(-8A\epsilon^2)(\sqrt A/c)^d <1/10
\]
after choosing $A$, since $d=O(L)$. It follows that
$\widehat w(\xi)\ge1/2$ on $T$.

For $c_E(h)=\E_x\ind_E(x)\ind_E(x-h)/\beta$, we have
$0\le c_E\le\ind_{E-E}$ and
$\widehat{c_E}=|\widehat{\ind_E}|^2/\beta$. Thus
$\E_h w(h)c_E(h)\ge\many$. The product $wc_E$ has nonnegative
Fourier coefficients, so one more use of Parseval yields
\begin{align}
 \E_{a,u}\ind_D(a)\ind_D(u)w(a-u)c_E(a-u)
 &\ge (|D|/p)^2\E_h w(h)c_E(h) \notag\\
 &\ge\many. \label{U3:eq:bothends}
\end{align}
It is important here that both endpoints must be in $D$.

\emph{The decision rule.}
At $z$ draw $u\in C_p$ with weights $W(z-\gamma(u))$, normalized
to total mass one. For $u\in D$ add an independent uniform element
of $R$ to $n(u)$. Replace invalid choices or values outside $n(D)$
by a fixed member of $n(D)$. At $z=\gamma(a)$ the density of
$u$ relative to uniform is $w(a-u)$. The useful pairs in
\eqref{U3:eq:bothends} have chance at least $1/|R|$ of returning
$n(a)$, proving \eqref{U3:eq:success}.

Finally $\log W$ has Lipschitz seminorm $O(Ad)$. For a change
of size $h$ each normalized weight therefore changes by a ratio
in $[\exp(-CAdh),\exp(CAdh)]$. For $Adh\le1$ sum the absolute
changes against the initial weights. For larger $h$ use the
trivial bound two. Subsequent randomization cannot increase the
sum of absolute changes. This proves \eqref{U3:eq:predictlip} with
no dependence on the number of possible guesses.
\end{proof}

\section{One Heisenberg orbit for every guess}\label{U3:sec:decode}

For a group with the ordered coordinates \eqref{U3:eq:heis} the
chain distance uses left increments $h$ and charges each increment
the smaller of the maximum absolute coordinates of $h$ and
$h^{-1}$. The distance is the infimum of total charges. For
products use the simultaneous coordinate system, and for tori
use their usual real covers. A step of charge $b\le1$ changes
the horizontal coordinates by at most $b$, and the central
coordinate of the step itself is at most $b+rb^2$ in absolute
value, by the inverse formula. Thus a chain of total cost
$b\le1$ starting at a point with $s$ in the unit box changes
$z$ by $O((r+1)b)$. This follows at once by summing the cross
terms in \eqref{U3:eq:heis}. We work on right quotients and may
right translate the entire chain by a common lattice element.

\subsection{Encoding a guessed frequency}
Apply Proposition~\ref{U3:prop:coordinates} to $u(a)=[\xi(a)]_p$.
Write $\{z_i(a)\}=\{\chi_i(a)\}$ with
$\chi_i(a)=r_i(a)\bmod1$ for real affine functions of the integer
representative of $a$, with slopes in $p^{-1}\Z$. Denote the affine
vector by $r(a)$ and its length by $l=O(L)$. In this section the
frequency identity is
\[
 \frac{[\xi(a)]_p}{p}=c+\sum_{i=1}^l\alpha_i
                    (\{r_i(a)\}+n_i(a)),\qquad a\in D.
\]
Let $\ell_i$ be a nearest integer to $p\alpha_i$ and put
$\eps_i=p\alpha_i-\ell_i$. Define $\ell_0,\eps_0$ in the same
way from $pc$. Set $t_0=[y]_p/p$. The letter $t_0$ denotes time,
to distinguish it from the horizontal vector $t$. In addition to
a circle coordinate $u=\ell_0 t_0\bmod1$, use the point of
$X_{l+1}$ represented by
\begin{equation}\label{U3:eq:orbit}
 s=(r(a),t_0),\qquad t=(\ell t_0,\ell\cdot r(a)),\qquad
 z=t_0\,\ell\cdot r(a).
\end{equation}
The two increments by $p$ in the inputs give integral changes in
$s,t$, and in either case the change in $z$ is exactly $t\cdot\Delta s$.
Thus these formulas define a map on $C_p^2$ into the quotient.
Reducing the first $l$ entries of $s$ to fractional parts by
right multiplication gives
\[
                          z=t_0\sum_i\ell_i\{r_i(a)\}\pmod1 .
\]
This is the reason for the last entry of $t$. It enforces the
period in $y$ without changing this formula.

Take a fixed nonnegative Lipschitz tent $h$ of positive integral,
bounded by one and supported inside $(1/4,3/4)$. For each guess
$v\in n(D)$ define the readout on the orbit over $a\in D$ by
\begin{equation}\label{U3:eq:guess}
 h(t_0)\,e\left(z+u+\sum_i v_i t_i+
             t_0\Big(\eps_0+\sum_i\eps_i(s_i+v_i)\Big)\right),
\end{equation}
using the reduced $s$ and summing only over $1\le i\le l$.
Here the $v_i$ are integers, making the expression independent of
the representatives of $t$. For the correct guess this is precisely
$h(t_0)e(\xi(a)y/p)$.

All these readouts are $1$-bounded with Lipschitz seminorm $\poly$.
Indeed for nearby points with at least one nonzero tent, lift a short
chain starting at the displayed representatives. At the far end it
must have the prescribed $s$ coordinates, since their first $l$
entries lie on quarter intervals and the clock is away from the cut.
Reduction of $t$ does not affect $z$ modulo one. The small-chain
calculation above and $|v_i|\le 2\lceil K\rceil+1$ give the bound
for \eqref{U3:eq:guess}. For points at distance bounded below by a
fixed constant use the supremum bound. The same argument proves
well-definedness on coincident orbit points. Extend the real and
imaginary parts by the McShane formula and project to the closed
unit disk. Denote the resulting tests evaluated on the common
orbit by $B_v(a,y)$.

\subsection{Averaging squares}
We now combine the guesses. For a shift $b\in C_p$ put
\[
     B_b^*(a,y)=\sum_{v\in n(D)}\nu_{\gamma(a)}(v)
                         B_v(a,y+b)\overline{B_v(a,b)}.
\]
This is a single $1$-bounded test on two copies of the orbit and
the base torus of Lemma~\ref{U3:lem:predict}. Its Lipschitz seminorm
is polynomial in $K$ by \eqref{U3:eq:predictlip} and the individual
bounds. The variation of the weights is charged once in total,
and the variation of the summands is averaged with weights of
sum one.

For $\widehat B_{v,a}$ denoting the Fourier transform in $y$,
the autocorrelation identity gives
\begin{align*}
 \E_{a,y,b} S(a,y)\overline{B_b^*(a,y)}
    &=\E_a\sum_{v,\xi}\nu_{\gamma(a)}(v)m(a,\xi)
                                   |\widehat B_{v,a}(\xi)|^2\\
    &\ge \E_a\ind_D(a)\nu_{\gamma(a)}(n(a))m(a,\xi(a))
                            \left(\E_y h([y]_p/p)\right)^2
      \ge \many .
\end{align*}
All summands in the first line are nonnegative.
Fix $b$ by averaging and take the real part to obtain a real
joint test $B$ with $\E S B\ge\many$.

\section{A single periodic sequence}\label{U3:sec:single}

\subsection{The diagonal argument}
We detail the order-two case of the argument of
\cite[Lemmas 5.5.1 and 5.5.5]{M}. Suppose
$\E_{a,y} S(a,y)B(a,y)\ge\eta>0$. Average over lines of
direction $(1,1)$ and fix one, parametrized by $(u+t,v+t)$,
such that, writing $b(t)=B(u+t,v+t)$,
\[
 \abs{\E_{x,t} f(x)b(t)F_1(x+t)F_2(x+2t)}\ge\eta .
\]
Here $F_1(w)=f(w+u)f(w+v)$ and $F_2(w)=f(w+u+v)$.
Hold $x+t$ fixed and apply Cauchy--Schwarz, doubling along
$(x,t)\mapsto(x+h,t-h)$. This removes $F_1$. Next hold $h$
and $x+2t$ fixed and double along
$(x,t)\mapsto(x+k,t-k/2)$, removing both factors from $F_2$.
We have used $p>2$. With $S_f=S$ and the same definition for
$S_b$, we obtain
\[
          \E_{h,k} S_f(h,k)S_b(-h,-k/2)\ge\eta^4 .
\]
For fixed $k$ let $V=\Delta_k f$, $W=\Delta_{-k/2}b$.
The mean in $h$ is $\sum_\xi|\widehat V(\xi)|^2|\widehat W(\xi)|^2$
by Fourier inversion and reality. By Jensen its square is at most
$\sum_\xi|\widehat V(\xi)|^2|\widehat W(\xi)|^4$.
For uniform $j$ put $W_j(t)=W(t)W(t+j)$. Then
\[
 \E_j|\widehat W_j(2\xi)|^2
       =\sum_{\lambda+\mu=2\xi}
                    |\widehat W(\lambda)|^2|\widehat W(\mu)|^2
       \ge |\widehat W(\xi)|^4 .
\]
This change of frequency makes the two slopes equal.
Indeed $W_j=\Delta_{-k/2}G_j$ for $G_j(t)=b(t)b(t+j)$.
Averaging in $k$ and using Jensen again gives a fixed $j$ with
\[
             \E_{h,k} S_f(h,k) S_{G_j}(-h/2,-k/2)\ge\eta^8 .
\]
The left side is the average over $t_*$ of
$\|f(x)G_j(t_*-x/2)\|_{U^2}^4$, by expansion. For some $t_*$
it is at least $\eta^8$. A Fourier coefficient then has modulus
at least $\eta^4$, by Parseval and the $U^2$ identity.

\subsection{Why the orbit is linear}
On any affine line in the inputs of \eqref{U3:eq:orbit}, use affine
integer representatives of that line. The horizontal coordinates
are affine in the line parameter, with slopes $a,b$ say.
The quadratic coefficient of the central coordinate is exactly
$a\cdot b/2$. Thus the curve is a fixed left translate of a
one-parameter subgroup, since the latter has the form
\begin{equation}\label{U3:eq:subgroup}
        t\longmapsto(at,bt,ct+(a\cdot b)t^2/2).
\end{equation}
At integer times the translated curve has period $p$ on the
quotient. Cancelling its initial point gives $g^p\in\Gamma$
for its generator $g$. This also applies to the circle factors.
A constant left translate $q$ can be written $q=q_0\gamma$ with
$q_0$ in the unit coordinate box and $\gamma$ in the lattice.
Then
\[
             qg^n\Gamma=q_0(\gamma g\gamma^{-1})^n\Gamma .
\]
To bound the cost of this translation, write $q_0=(a_0,b_0,c_0)$.
Conjugation sends a step $(s,t,z)$ to
\[
             (s,t,z+b_0\cdot s-t\cdot a_0).
\]
The same formula holds for the inverse step. Thus either coordinate
cost increases by a factor at most $1+2r$. Summing along chains
gives the same Lipschitz bound for left multiplication on $X_r$.
For a product, take the largest such factor over the blocks.

The two affine restrictions of $B$, together with the Fourier
character, give a product of a bounded number of Heisenberg
groups and a torus, of total dimension $O(L)$, with a
$1$-bounded readout of Lipschitz seminorm $\poly$ and correlation
at least $\many$. All orbits are linear through the identity.
For complex $f$ use the real or imaginary part having norm at
least $\delta/2$ by the triangle inequality. Expanding that part
in $f,\overline f$ gives the same correlation bound for $f$ with
the test or its conjugate. This proves the large-prime case before
the final normalization.

\section{Changing the period without increasing the order of dimension}
\label{U3:sec:period}

The prime threshold in Proposition~\ref{U3:prop:coordinates} can be
very large. The following transfer removes it. We use a cutoff as
in the periodic transfer of Manners \cite{Per}. In degree two a
direct formula keeps the extra number of coordinates bounded per
Heisenberg group.

\subsection{Complete blocks}
Fix a nonnegative Lipschitz tent $\rho$ on $\T$, bounded by one
with support in $(1/4,3/8)$ and positive integral. For sufficiently
large $N$ the mean of $\rho(n/N)$ is at least an absolute positive
constant. Average its translates against $f$ and use the triangle
inequality for $U^3$. By translation invariance some translate
$f_0$ of $f$ has
\[
          \|f_1\|_{U^3(C_N)}\gg\delta,\qquad
          f_1(n)=\rho(n/N)f_0(n).
\]
For bounded $N$ a Fourier character gives correlation at least
$\delta/N$ by Fourier inversion and the norm triangle inequality.
A character uses just one circle with a bounded Lipschitz cost.

Choose $p\ge8N$ prime, as large as necessary. Put
$b=\lfloor p/(4N)\rfloor$ and define $f_p$ on $C_p$ by
$f_p(r+Nj)=f_1(r)$ for $0\le r<N$, $0\le j<b$,
and zero elsewhere. Let $C_b$ count affine integer three-cubes
wholly inside $\{0,\ldots,b-1\}$. We have the exact identity
\[
          \|f_p\|_{U^3(C_p)}^8
           = (N/p)^4 C_b \|f_1\|_{U^3(C_N)}^8 .
\]
Indeed every contributing cube lies in $[0,p/4)$, so its square
face relations hold as integer equalities. The residues $r$
lie in $[0,N/2)$, so their square face relations also lift from
congruences to equalities. Subtraction and division by $N$ give
an integer cube of block indices. Conversely any such pair of
cubes combines to a cube in $C_p$. All steps, including zero steps,
are counted, and the product depends only on the residue cube.
Taking base and three nonnegative steps below $b/4$ gives
$C_b\ge (b/4)^4$. Hence $\|f_p\|_{U^3}\gg\delta$.

The large-prime result and averaging over the complete blocks
give one block with correlation at least $\many$ in normalized
measure on $C_N$. Its offset is a constant left translation, which
we absorb as above. We are left to represent the cutoff times
the test on the integer representatives of $C_N$.

\subsection{An explicit formula for each block}
Write $t=n/N\in[0,1)$. A linear orbit at these times has
form \eqref{U3:eq:subgroup}, with no bound on $a,b,c$.
Round $a,b$ coordinatewise to $A,B\in\Z^r$, writing
$a=A+\alpha$, $b=B+\beta$. Take $C\in\Z-A\cdot B/2$
with $|c-C|\le1/2$. Define
\[
                 q=\tfrac12(a\cdot b-A\cdot B)-\beta\cdot A
\]
and choose an integer $l$ with $|q-l|\le1/2$.
Use two new one-parameter subgroups
\[
 (At,Bt,Ct+(A\cdot B)t^2/2)\ \in\Hh_r,\qquad
                     (t,2lt,lt^2)\ \in\Hh_1.
\]
Both lie in their respective lattices at time one. On the support
of the cutoff use the lift of the first coordinate of the auxiliary
block in $[0,1)$ and read its centre $z'$ modulo one in this chart.
Left multiply the first block by
\[
             \big(\alpha t,\beta t,(c-C)t+(q-l)t^2+z'\big).
\]
The cross term is $\beta\cdot A\,t^2$, so the original orbit is
recovered exactly modulo the lattice. In particular, only the bounded
difference $q-l$ occurs in the continuous correction. A multi-circle
factor can be treated by rounding its velocity and adding the
bounded fractional correction times $t$ to the rounded orbit.
Include a single circle for $t$.

For precision about the readout, we need only prescribe its values
on these orbits. Between close points with at least one nonzero
cutoff the two times in the chosen chart are close, and the change
of $z'$ modulo one is bounded by a constant times the distance by
\eqref{U3:eq:heis}. In comparing two correcting elements choose the nearest lifts
of their central coordinates modulo one. This is legitimate
because central integer translations act trivially. If the
distance between the inputs is $b_*$, the two horizontal differences
and the central difference have magnitude $O(b_*)$ in the maximum
norm. Their group quotient adds a single cross term of magnitude
$O(rb_*)$ since the correcting horizontal coordinates are bounded.
Right invariance controls the effect of changing the correction.
The preceding conjugation formula controls the effect of changing
the main block while keeping the correction fixed. Multiply by the cutoff and use the supremum
bound for distant points. Extend to the full product by the same
Lipschitz extension as before. The number of dimensions remains
$O(L)$ and the readout costs at most $\poly$.
Undo the initial translate by conjugation as in Section~\ref{U3:sec:single}.

\begin{proof}[Completion of Theorem~\ref{U3:thm:upper}]
Each $\Hh_r$ is the image of $\Hh_1^r$ under the homomorphism
concatenating horizontal coordinates and adding central ones.
This map sends the integral lattice onto the integral lattice.
For a generator whose $N$th power belongs to $\Gamma_r$, lift
that power to the product lattice and take the $N$th root in the
ambient product group.
The image of the root is the original generator by uniqueness
of roots in \eqref{U3:eq:subgroup}. The quotient map has Lipschitz
cost at most $O(r)$ by the corresponding bound on each step.
A circle can be read from a horizontal coordinate of one extra
$\Hh_1$ with the other coordinates set to zero along the orbit.
All factors now have the prescribed form. Dividing by the maximum
of one and the full Lipschitz norm costs only $\poly$, as required.
\end{proof}

\subsection{The interval with its own period}
Extend a function on $I=[0,N)\cap\Z$ by zero to $C_{8N}$,
and define the interval norm as its cyclic norm divided by
$\|\ind_I\|_{U^3(C_{8N})}$. The denominator is at least $1/8$
by the mean bound. Theorem~\ref{U3:thm:upper} at period $8N$
therefore gives a test of correlation at least $\tau=\many$
on $I$ with normalized counting measure there. We may take
$0<\tau\le1$. If $N<100/\tau$, a Fourier character on $C_N$
gives correlation at least $\tau/\sqrt N$ by Cauchy--Schwarz
and Parseval.

Otherwise put $u=\tau/100$ and multiply the test by a cutoff
of $n/N$ that is one on $[2u,1-2u]$, zero off $[u,1-u]$
and linear on the two transition intervals. The loss is at most
$4u+2/N<\tau/2$. Apply the preceding explicit correction to each
Heisenberg factor of the period-$8N$ test, with time $t=n/N$.
The argument uses only a one-parameter subgroup on this interval,
regardless of its period. At distances below $u/2$ the clock chart
still works whenever one cutoff is nonzero. At greater distances
the supremum bound gives Lipschitz cost $O(1/u)$. Thus the new
orbit has period $N$ and only polynomial extra Lipschitz cost.
Normalization again gives the claimed bound.

\section{Why logarithmic dimension is necessary}\label{U3:sec:lower}

We give the order-two example in full. It uses a single central
oscillation. A competitor correlating with that oscillation must
account for all the independent directions that generate the centre.

\begin{proof}[Proof of Theorem~\ref{U3:thm:lower}]
Choose $\omega\in\R^{2r}$ such that $1$ and its coordinates are
rationally independent. Let $(a_N,b_N)\in N^{-1}\Z^{2r}$ converge
to $\omega$. Choose $c_N$ such that
\[
       Nc_N+N^2(a_N\cdot b_N)/2\in\Z.
\]
Use the orbit $g_N(n)$ given by \eqref{U3:eq:subgroup} at time $n$
with coefficients $a_N,b_N,c_N$. It has period $N$ modulo the
lattice. With $\langle t\rangle$ the centred fractional part and
$[t]$ a nearest integer, put
\[
 \Psi(s,t,z)=
    \prod_{i=1}^r(1-8|\langle s_i\rangle|)_+
                             \ e(z-t\cdot[s]).
\]
A right lattice translation leaves this expression unchanged,
as the central cross term cancels the change of the centre
correction modulo integers. The cutoff removes any ambiguity at
ties. The function is Lipschitz for fixed $r$ by the small-step
argument of Section~\ref{U3:sec:decode}. Put $f_N(n)=\Psi(g_N(n))$.

On any cube contributing to the norm, use integer lifts of the
base and the steps. The centred horizontal $s$ coordinates have
magnitude less than $1/8$, so their square identities hold over
the reals. Thus $[s]$ on the cube is affine. The phase in $\Psi$
is quadratic there, and the cube product equals that for the
absolute values. It follows that
\[
                  \|f_N\|_{U^3}=\||f_N|\|_{U^3}
                                   \ge\E|f_N|\longrightarrow 8^{-r}.
\]
For the last limit, every nonconstant Fourier character of the
$s$ torus has zero mean on the orbit for all sufficiently large
$N$, by the choice of $\omega$. Approximate the continuous product
tent by trigonometric polynomials. This proves the norm assertion.

\emph{A subgroup constraint.}
Suppose a sequence of competitors of dimensions below $2r+1$
gives correlations bounded away from zero along a sequence
$N\to\infty$. We can pass to a single competitor model $H/\Lambda$
by finiteness of the choices of bracket constants, filtration
dimensions and integral-coordinate lattice in adapted bases.
Use the standard convention of connected rational filtration
subgroups, with polynomial orbits on the integer representatives.
Let $P=\Hh_r\times H$ and let $\Delta=\Gamma_r\times\Lambda$.

For a connected rational subgroup $S$ of $P$ whose projection
onto the first horizontal space $\R^{2r}$ is onto, its projection
onto $\Hh_r$ is onto as well. Indeed the brackets of horizontal
directions generate the centre. The kernel in $\Lie S$ of the
projection to $\Lie H$ therefore has positive dimension. Its image
in $\Lie\Hh_r$ is a nonzero ideal. Every such ideal contains the
centre, since the alternating bracket on the horizontal quotient
is nondegenerate. Consequently $S$ contains the central line
$Z$ of the first factor. The product test on $P/\Delta$ transforms
by $e(u)$ under this line, and thus has mean zero on every
left translate of $S/(S\cap\Delta)$.

\emph{Descent.}
Start in $S=P$ with the product orbit and product test.
As we descend we keep a fixed connected rational subgroup $S$,
polynomial sequences $v_N$ in $S$ of uniformly bounded coordinate
degree on intervals of lengths $M_N\to\infty$, and uniformly
Lipschitz bounded tests on $S/(S\cap\Delta)$ with averages
bounded away from zero. The central transformation rule is
preserved whenever $Z\subset S$.
For the first horizontal projection, successive differences
modulo $\Z^{2r}$ tend uniformly to $q\omega\bmod1$ for a fixed
positive integer $q$, initially one. The projection of $S$ to
the first horizontal space must be onto. Otherwise a nonzero
integral linear form would vanish on it, contradicting this
limit. The tests therefore have Haar mean zero as just proved.

The one-parameter quantitative Leibman theorem
\cite[Theorem 2.9]{GT} supplies a nonzero horizontal character
of bounded modulus and bounded smoothness norm on $v_N$.
We use no multiparameter assertion, see \cite{GTe}.
For the hypotheses, one may take a fixed Mal'cev basis for the
lower central series of $S$ and repeat each layer a fixed
number of times larger than the bound on coordinate degrees.
The changes of fixed coordinates are polynomial and the criterion
of \cite[Lemma 6.7]{GT} applies. Choose the equidistribution
tolerance small enough for the basis and the lower bound on the
test average.

After passage to a subsequence the character is fixed. Write its
real lift as $m\theta$ with $\theta(S\cap\Delta)=\Z$, $m$ a
positive integer. By the definition of the smoothness norm,
\[
                   m\theta(v_N(n))=P_N(n)+A_N(n)
\]
where $P_N$ has integral binomial coefficients and the coefficients
of $A_N$ at binomial degree $i$ are $O(M_N^{-i})$, including
the constant term after rounding. For a fixed degree bound $b$,
$P_N$ is constant modulo $m$ on residue classes modulo $mb!$,
by expanding the binomial polynomials. On each such progression
we have $\theta(v_N(n))=s_N(n)+k_N(n)$, where $k_N$ is
integer-valued and $s_N$ is bounded with increments $O(1/M_N)$.
Both are polynomial on that progression.

Choose $\gamma\in S\cap\Delta$ with $\theta(\gamma)=1$. Then
\[
        v'_N(n)=\exp(-s_N(n)\log\gamma)\, v_N(n)\,\gamma^{-k_N(n)}
\]
belongs to the proper connected rational subgroup $\ker\theta$.
It has bounded coordinate degree by the polynomial group law.
The last factor vanishes on passage to the quotient. Subdivide
each progression into a fixed sufficiently large number of
nearly equal pieces. On a piece with average still bounded away
from zero, freeze the left correction at its initial value at a
cost less than half this lower bound. This is possible by right
invariance and the increment bound. The resulting left-translated
test restricted to the new subgroup has bounded Lipschitz norm,
since all translations lie in a fixed compact set. It retains
the central transformation rule. On reindexing the piece, the
horizontal difference limit persists with $q$ multiplied by
$mb!$, as the right correction is a lattice element and the left
correction varies by $o(1)$ per step.

This gives the same situation in strictly smaller dimension.
It cannot continue indefinitely. This contradiction proves the
uniform assertion.
\end{proof}

\clearpage
\section{A direct argument for the fourth norm}\label{U4:start}
This part gives an independent route to a normalized test, based on the
three-cube estimate of Theorem~\ref{U4:thm:bounded}. Its dimension
bound is polylogarithmic. For the sharper quadratic exponent with
the same normalization see Section~\ref{scope}.

Write $C_N=\Z/N\Z$, $e(t)=\exp(2\pi i t)$, and use probability
counting measure. For $f:C_N\to\C$ put
$\Delta_h f(x)=f(x)\overline{f(x+h)}$ and set
\[
 \|f\|_{U^1}=|\E f|,\qquad
 \|f\|_{U^{s+1}}^{2^{s+1}}=\E_h\|\Delta_h f\|_{U^s}^{2^s}.
\]
All logarithms are to base two. Quotients of nilpotent Lie groups are
by right multiplication by the lattice.

\begin{theorem}\label{U4:thm:inverse}
There is an absolute $C$ with the following property. Let $N\ge1$,
$0<\delta\le1$, and suppose $|f|\le1$ on $C_N$ and
$\|f\|_{U^4}\ge\delta$. There are a connected simply connected
nilpotent Lie group $G$ with a proper filtration of degree at most
three, a lattice $\Gamma$, an element $g\in G$ with $g^N\in\Gamma$
and a function $F:G/\Gamma\to\C$ such that
\[
 \dim G\le C(\log(2/\delta))^C,\quad
 \|F\|_\infty+\Lip(F)\le1,\quad
 \abs{\E_{n\in C_N} f(n) F(g^n\Gamma)}\ge(\delta/2)^C .
\]
There is an adapted Mal'cev basis of rationality at most two.
The metric is the right-invariant chain metric in that basis
\cite[Definitions 3.3--3.5]{LSS}. The assertion also holds in
the generator word metric \cite[Definition C.18]{M}.
\end{theorem}

The theorem concerns the simultaneous dependence of dimension,
regularity and correlation on $\delta$. It puts no bound on how
many bits are required to describe the function on the nilmanifold.
For $f$ on $[n]$, extend by zero to $C_{8n}$ and normalize the
interval $U^4$ norm by the cyclic norm of $\ind_{[n]}$, which
is at least $1/8$. Restricting the resulting test gives the
corresponding interval statement with ambient period $8n$.

\subsection{Background}
Green, Tao and Ziegler \cite{GTZ4,GTZ} established the qualitative
inverse theorems over intervals. Manners \cite{Per,M} developed the
periodic transfer and gave effective estimates via approximate
polynomials. Leng \cite[Theorem 4]{Leng} and Leng, Sah and Sawhney \cite{LSSfive,LSS}
obtained quasipolynomial bounds. The latter give polylogarithmic
dimension, with correlation at least $\exp(-(\log(2/\delta))^{O(1)})$,
for fixed order on intervals. On prime cyclic groups the periodic
conclusion of \cite[Appendix C]{LSSfive} has bounded complexity
and a quasipolynomial correlation estimate. In the other direction,
Candela and Szegedy \cite[Theorem 1.7]{CS} give correlation
$\delta^{16}/2$ on prime cyclic groups with other complexity
bounds unspecified. See also \cite{CGS} on compact abelian groups. Mili\'cevi\'c \cite{MilGen} gives
a different quantitative treatment of $U^4$ on finite abelian groups.
The inverse theorem of Green and Peluse \cite{GP} for vector spaces
over a fixed prime field uses exponents depending on the prime.

We follow the broad strategy of \cite{M} for cyclic groups. Two
difficulties are especially relevant here. A frequency map can take
arbitrarily many values, even though the reciprocal density is
small in comparison. Also a polynomial number of candidate frequency
graphs can already be too many to put on a product nilmanifold.
We describe the main steps in reverse order.

\subsection{One frequency per direction}
For a real $1$-bounded $f$ write
\[
 S_s f(h_1,\ldots,h_s)=
       \E_x\prod_{\omega\in\{0,1\}^s} f(x+\omega\cdot h).
\]
Its squared $L^2$ norm is $\|f\|_{U^{s+1}}^{2^{s+1}}$. As a
function of any one variable, it has nonnegative Fourier coefficients
summing to at most one. When $s=3$ we select just one frequency
at each point in part of a two-dimensional domain. We do so three
times, once per direction, choosing the later frequencies against
tests determined by the earlier choices. Positive symmetric
averaging and a final Cauchy--Schwarz inequality convert the three
descriptions into one nilsequence.

The averages can require very many samples. We use all nonempty
subset sums of a short list of independent group elements. These
samples are pairwise independent, and give a single Host--Kra cube
of the orbit. A cube of dimension $l$ on a degree-three group uses
only the coordinates indexed by subsets of size at most three.
This makes the real dimension polynomial in the logarithm of the
sample count. A lattice-preserving dilation then trades the required
resolution for more coordinates.

\subsection{What the selected frequency must satisfy}
A prescribed selection of large frequencies has many zero third
differences. After a real lift the task is to describe a real-valued
map on a set of polynomial density by a bounded lift of a degree-two
nilmanifold orbit and an ordinary polynomial readout. The coefficients
of the readout can be arbitrary. Theorem~\ref{U4:thm:quadratic} gives
such a description with polylogarithmic dimension and quasipolynomial
bounds on the lifts.

The proof separates functions that can have very large image
cardinality from a finite remainder. A metric form of entropy growth
controls weighted additive relations between the first differences.
A single large integer dilation then identifies their long-range
character components. Both arguments keep the cost of choosing a
positive-density set separate from the cost of bounding coordinates.

\subsection{A finite problem about integer coefficients}
The remaining labels take only $M$ values with $\log M$ bounded
by a polynomial in $\log(2/\delta)$. Fixing even one such label
by pigeonholing could lose the correlation estimate. Moreover a rank
bound over the rationals says nothing about coefficient heights for
integer-valued maps. Theorem~\ref{U4:thm:bounded} gives the following
conclusion on any finite abelian group. Suppose $1/K$ of all
three-cubes have alternating sums in a fixed integer box of rank
$d$ and side $B$. On a fraction at least $K^{-C}$ of the group
the labels lie in one integer box of rank
$d+O(\log^2(2K))$ and logarithmic side at most
$(2+d+\log(2BMK))^C$. The agreement exponent is independent of
$M,d,B$. This allows a dilation chosen in terms of that exponent.
The sharp rank estimate for this additive result concerns an
intermediate representation. The optimal dimension in
Theorem~\ref{U4:thm:inverse} remains a separate question.

Green and Peluse \cite[\S3]{GP} control intersections of random
subspaces over a fixed field. Here we measure a space of forms by
the number of its joint evaluations on a set $T$ of small doubling.
Theorem~\ref{U4:thm:intersection} controls intersections in this
measure. The key is to sample a random subgroup with additive
noise. Coupling two laws with the same marginal bounds the cost
of locating a sum of subgroups without multiplying earlier errors.

In the application we compare two independent representations
of a common total by three summands. This gives control of the
output coefficients before making sparse selections on the input
spaces. Fixing the total still leaves two free arguments for an
additive energy estimate.

\smallskip
\noindent\emph{Quantitative conventions.}
Throughout, $K\ge2$ bounds a reciprocal density or norm and may
be enlarged by absolute powers. A cardinality at most $K^{O(1)}$
is small and a proportion at least $K^{-O(1)}$ is popular.
A low bound is at most $C(\log(2K))^C$, and a moderate bound
is two to the power of a low bound. Exponents are absolute unless
indicated. We only make a bounded number of successive restrictions
to popular events.

The table uses $L=\log(2K)$, allowing $C$ to increase at each line.
\begin{center}
\small
\begin{tabular}{@{}p{0.43\linewidth}p{0.31\linewidth}l@{}}
\toprule
Step & Size controlled & Fraction kept\\
\midrule
Subspace intersection, Theorem~\ref{U4:thm:intersection}
 & $K^C$ evaluation values & $K^{-C}$\\
$M$ labels, Proposition~\ref{U4:prop:exact}
 & $(L+\log(2M))^C$ bits & $K^{-C}$\\
Rank refinement, Theorem~\ref{U4:thm:bounded}
 & $d+CL^2$ generators & $K^{-C}$\\
Real lifts, Theorem~\ref{U4:thm:quadratic}
 & $L^C$ dimensions and log size & $K^{-C}$\\
\bottomrule
\end{tabular}
\end{center}
Bits refer to integer coefficients on a fixed list of arbitrary vectors.
Absolute factors are understood.

\section{Coordinates and conventions}\label{U4:sec:coord}
A proper degree-$s$ filtration in this paper is $G=G_0=G_1\supseteq\cdots\supseteq
G_{s+1}=\{1\}$ with $[G_i,G_j]\subseteq G_{i+j}$, continuing by
the trivial group. The filtration subgroups are closed and connected.
We use the explicit presentations of Manners
\cite[Appendix C]{M}. Order the one-parameter generators
$\gamma_j(t)$ in increasing order of weights $w_j\in[1,s]$.
The ordered product gives global second-kind coordinates
$\sigma(g)$, with integer coordinates exactly on $\Gamma$,
and $G_i$ is given by vanishing of coordinates of weight $<i$.
Height $M$ means that the second-kind coordinates of commutators
of unit generators are integers of absolute value at most $M$.
This convention differs from the rationality of a basis, which
bounds the heights of the Lie bracket coefficients. We will ensure
both bounds on the final target. The height of a rational
coefficient in a Lie bracket is the larger of the absolute
numerator and positive denominator in lowest terms.

We use the word norm given by the infimum of the sums of absolute
parameters in representations by the one-parameter generators.
Use the resulting right-invariant distance $d(g,h)=\|gh^{-1}\|$
and the quotient distance. The chain metric of \cite{LSS}
uses steps charged the smaller sup norm of the second-kind
coordinates of a left displacement and of its inverse.
The chain distance is at most the word distance, which is at most
the dimension times the chain distance. This follows by using single
generators as steps in one direction and expanding each step or
its inverse in the other. The same comparisons hold on quotients. Unless specified
otherwise we work with the word metric.

The groups of cubes $\cg^a(G)$ are generated by configurations
equal to $g\in G_j$ on a face of codimension $j$ of the Boolean
$a$-cube and equal to the identity elsewhere. On $G/\Gamma$ take
the projected configurations. A polynomial map from an additive
group to this quotient is one taking every additive cube to such
a cube. We use the following coordinate facts, in the precise
form of \cite[Propositions C.6, C.13--C.19]{M}.
\begin{enumerate}
\item In a group cube, a coordinate of weight $i$ is a Boolean
polynomial of degree at most $i$. Conversely every such list is a
group cube. Polynomial maps from $\Z^m$ to the quotient
admit a polynomial group lift, with ordinary coordinate degrees at
most the respective weights. In particular this applies after
precomposing a cyclic-group map with reduction from $\Z$.
\item In ordered coordinates a product in weight $i$ is the sum of
the two input coordinates plus a polynomial of weighted degree
at most $i$ in lower weights. Inverses obey the corresponding
triangular rule. At fixed $s$ the coefficients are bounded by
$(2DM)^{O_s(1)}$, where $D\ge1$ bounds dimension. Fundamental
representatives can be taken in the unit box.
\item For word norm $b$, the sup norm of the coordinates is at most
$b(2DM(1+b))^{O_s(1)}$ by \cite[Proposition C.19]{M}. In particular
it is at most $(2DM)^{O_s(1)}b$ for $b\le1$. The reverse inequality
with factor $D$ follows from the ordered product.
\end{enumerate}
For the cube description one may also directly multiply the
generators indexed by upper faces in increasing coordinate order.
The triangular rule gives closure and Boolean M\"obius inversion
gives the converse. A filtered group homomorphism carrying lattice to
lattice induces a polynomial map of the quotients. Products are
taken with the bases interleaved by weight. Their heights are bounded
by the maximum height of a factor. All component projections are
contractions for either metric.

By a degree-$s$ nilsequence on an additive group we mean
$F\circ p$ for a polynomial map $p$ into such a quotient and
a Lipschitz readout $F$. When we assert a bound on a Lipschitz
constant we bound the seminorm, and give a bound on the supremum
norm separately. In Theorem~\ref{U4:thm:inverse} we bound their sum.

\section{Covering random subgroups in the presence of noise}\label{U4:sec:noise}

For a finite abelian group $G$ write $m_U$ for uniform measure on
a subgroup $U\le G$. Write $\HH$ for entropy, $\MI$ for mutual
information and $\KL$ for relative entropy. We use variables and
their laws interchangeably. In the expressions
\[
 d(P,Q)=\HH(P-Q)-\tfrac12\HH(P)-\tfrac12\HH(Q),
 \qquad h_P(V)=\HH(P+V)-\HH(P)
\]
the draws from the laws are independent, including at repeated
arguments. Thus $h_P(V)$ is the information between $V$ and its sum with
independent noise of law $P$, the Ruzsa divergence of
\cite[Definition 1, Lemma 1]{MK} with the second argument negated. If an argument is a random
conditional law, we indicate averaging over that law by $\E$.
In this section $d$ denotes entropic Ruzsa distance.

\begin{theorem}\label{U4:thm:noisy}
Let $e$ have a finite law $p$ and specify a subgroup $U_e$ of $G$.
Let $\mu=\sum_e p(e)m_{U_e}$. For any noise law $\lambda$ on $G$ put
\[
                   L=1+d(\lambda,\lambda)+h_\lambda(\mu).
\]
For an absolute $C$ there exists a subgroup $W$ satisfying
\[
 h_\lambda(m_W)\le CL,\qquad
 \PP_{e\sim p}(U_e\subseteq W)\ge 2^{-CL}.
\]
\end{theorem}

For point noise this gives a group-independent version of the
random subspace estimate in \cite[Lemma 3.3]{GP}, with logarithmic
order in place of dimension. For a fixed prime $p$ on $\mathbf F_p^d$
one can also deduce a version with $p$-dependent constants from
\cite[Theorem 1.3]{GGMTodd} and \cite[Lemma 3.3]{GP}. Indeed find
a subgroup $J$ with $d(\lambda,m_J)\ll_p d(\lambda,\lambda)$,
use \eqref{U4:eq:noisecompare} below to control the entropy modulo $J$,
then apply the latter lemma in the quotient and lift. Uniformity in
the group will let us encode rational observations by finite cyclic
ones in Section~\ref{U4:sec:projection}.

The main difficulty is that the entropy of $\lambda$ itself
could be very large. We control the information in a sum observed
with this noise. For this purpose we first construct laws whose
addition has very little effect on a common background law.

\subsection{Entropy estimates}
For independent $P,Q,R$, the pair $(P-Q,Q-R)$ determines $P-R$
and has conditional entropy at least $\HH(Q)$ given $P-R$, by
conditioning further on $P,R$. This gives the Ruzsa triangle
inequality. Also $d(P,Q)\ge|\HH(P)-\HH(Q)|/2$ by conditioning.
We shall repeatedly use
\begin{equation}\label{U4:eq:noisecompare}
 h_{P+Q}(V)\le h_P(V),\qquad h_P(V)\le h_Q(V)+2d(P,Q).
\end{equation}
The first inequality is data processing and the second follows
from the triangle inequality through $Q$ applied to $P,-V$.
If $(V,V')$ is any coupling and $P$ is fresh independent noise, then
\begin{equation}\label{U4:eq:coupling}
                 h_P(V)\le \MI(V;V')+h_P(V-V').
\end{equation}
Indeed condition $P+V$ on $V'$, use data processing, subtract $V'$
inside the conditional entropy and drop the conditioning. With an
auxiliary variable one can average the inequality and use concavity
of entropy to keep the last difference unconditional.

Here is a useful way to handle dependence. Let $D,R$ be jointly
distributed, and take fresh independent $Z,M$. Then
\begin{equation}\label{U4:eq:addmask}
            h_Z(D+R)\le h_Z(D)+h_Z(M)+h_M(-R).
\end{equation}
Indeed the pair $(Z+D+M,R-M)$ determines $Z+D+R$ and has
conditional entropy at least $\HH(M)$ given this sum, by further
conditioning on $Z,D,R$. Use subadditivity and
$h_{Z+D}(M)\le h_Z(M)$. Thus we can pay for adding $R$ using only
its marginal distribution, even if it depends on all preceding
errors.

\begin{lemma}\label{U4:lem:noises}
There are a symmetric law $Z$ with $d(Z,\lambda)\ll L$ and
laws $N_s,M_s$, $s\ge0$, with
\[
       d(N_s,Z)\ll(s+2)L,\qquad
       h_Z(M_s)+h_{M_s}(-N_s)\ll L/(s+2)^2 .
\]
\end{lemma}

\begin{proof}
Use the variational and chain rule method of \cite{GGMT}.
Minimize
\[
 d(X,Y)+\epsilon\big(d(X,\lambda)+d(Y,\lambda)\big),
 \qquad\epsilon=1/100,
\]
over the two compact simplices of laws. Put $k=d(X,Y)$. Comparison
with $X=Y=\lambda$ gives $k,d(X,\lambda),d(Y,\lambda)\ll L$,
and $d(X,X)\le2k$. Take $Z$ to be the law of $X-X'$ with $X'$ an
independent copy. Then $d(Z,X)\le 2d(X,X)$ by applying the first
inequality of \eqref{U4:eq:noisecompare} to the two increments in
$\HH(X-X'-X'')-\HH(X)$.

For independent $X_1,\ldots,X_n$ with law $X$ set
\[
 T_n=(X_i-X_1)_{2\le i\le n},\qquad
 B_n=\mathcal L(X_1\mid T_n),\qquad t_n(X)=\MI(X_1;T_n).
\]
Here $B_n$ denotes the random law obtained by drawing $T_n$ first.
Define $T_n^Y,C_n,t_n(Y)$ similarly, independently. We claim
\begin{equation}\label{U4:eq:leader}
 \E d(B_n,C_n)\le k+\tfrac{\epsilon}{2}(t_n(X)+t_n(Y)).
\end{equation}
Applying the same invertible transformation to both input vectors
and using the entropy chain rule gives
\[
 nk\ge d(T_n,T_n^Y)+\E d(B_n,C_n).
\]
For the last entropy of the output difference, condition on both
difference vectors in place of their difference. Likewise the first
term on the right is at least the sum of the $n-1$ expected distances
of the successive coordinate laws given their own earlier coordinates.
Each such law on the $X$ side is the law of $X_i-P$, where $P$ is a
draw from the posterior of $X_1$ given earlier differences and $X_i$
is fresh. By \eqref{U4:eq:noisecompare},
\[
 d(X_i-P,\lambda)-d(X,\lambda)
       \le \tfrac12(\HH(X_i-P)-\HH(X)).
\]
The entropy increases sum in expectation to
$\HH(T_n)-(n-1)\HH(X)=t_n(X)$. Minimality on each conditional
pair now proves \eqref{U4:eq:leader}.

Two independent blocks of $n$ samples with their internal differences,
together with the difference of their first entries, determine all
the relative differences in the combined block and conversely. Hence
\[
 t_{2n}(X)-t_n(X)
     =\E d(B_n,\widetilde B_n)\le 2\E d(B_n,C_n)
\]
with independent conditional laws in each distance. Indeed the
extra entropy contributed by the difference of the first entries is
$\HH(X)-t_n(X)+\E d(B_n,\widetilde B_n)$. Consequently
$u_n=t_n(X)+t_n(Y)$ satisfies
$u_{2n}\le(1+2\epsilon)u_n+4k$ and $u_1=0$, giving
$u_n\ll n^{1/10}k$ by monotonicity and dyadic iteration.
The observations are conditionally independent and identically
distributed given $X_1$, so the increments of $t_n(X)$ decrease.
We obtain
\begin{align}
 \E h_X(-B_n)&=t_{n+1}(X)-t_n(X)\ll n^{-9/10}k,\label{U4:eq:finet}\\
 \E d(B_n,Z)&\ll n^{1/10}L.\label{U4:eq:finet2}
\end{align}
For the second inequality use
$\E d(B_n,X)=\E h_X(-B_n)+t_n(X)/2$.
Choose one conditional law $F_n$ satisfying both bounds with
three times the constants, by Markov's inequality.

For any fixed law $D$, shifting all $m$ samples by one independent
draw of $-D$ preserves their differences. The increase in their
joint entropy is exactly the average increase for the first sample
given the differences. Subadditivity therefore gives
\begin{equation}\label{U4:eq:mask}
                         \E h_{B_m}(-D)\le m h_X(-D).
\end{equation}
Set $m=(s+2)^3$, $n=(s+2)^8$, and take $N_s=F_n$.
Then $d(N_s,Z)\ll(s+2)L$. Since $Z=X-X'$, symmetry and
\eqref{U4:eq:noisecompare} give $h_Z(B_m)\le h_X(-B_m)$ in each
conditional law. Equations \eqref{U4:eq:finet} and \eqref{U4:eq:mask} yield
\[
 \E\big(h_Z(B_m)+h_{B_m}(-N_s)\big)
     \ll L(m^{-9/10}+m n^{-9/10})\ll L/(s+2)^2.
\]
Fix one such choice of $B_m$ as $M_s$.
\end{proof}

\subsection{A coupling for successive sums of subgroups}
\begin{proof}[Proof of Theorem~\ref{U4:thm:noisy}]
At stage $s$ we have a finite transcript $T$ and, conditional on it,
a tuple $E$ of $2^s$ labels specifying the subgroup
$H_E=\sum_{i=1}^{2^s}U_{E_i}$. Put
$\mu_T=\E(m_{H_E}\mid T)$. Keep a coupling $(S,S')$ of $\mu_T$
with itself given $T$. The coupling is required to have these
marginals only given the transcript. Set
\[
 J_s=\MI(S;S'\mid T),\qquad
 D_s=\E_T\KL(\mathcal L(E\mid T)\Vert p^{\otimes 2^s}).
\]
We also track $a_s=h_Z(S-S')$ for the \emph{unconditional}
difference, with $Z$ from Lemma~\ref{U4:lem:noises}.

Start with a trivial transcript and the original label law.
Draw $S$ of law $\mu$ and observe $S+N$ with independent noise
$N\sim\lambda$. Draw $S'$ independently from the same posterior
given this observation. Then $J_0\le h_\lambda(\mu)$, $D_0=0$,
and $S-S'$ is the difference of two variables of marginal law
$\lambda$. The two noises need not be independent. Equation~\eqref{U4:eq:addmask}
with $M$ of law $-\lambda$ for the subtracted noise gives
$a_0\le 2h_Z(\lambda)+d(\lambda,\lambda)\ll L$, using symmetry of $Z$.

At every stage we have
\begin{equation}\label{U4:eq:fineinformation}
 \E_T h_Z(\mu_T)\le J_s+a_s,\qquad
 b_s:=\E_T h_{N_s}(\mu_T)\le J_s+a_s+C(s+2)L .
\end{equation}
These follow from \eqref{U4:eq:coupling}, the lemma and
\eqref{U4:eq:noisecompare}.

Starting from the coupling, draw the underlying tuple $E$ by its
posterior given $T,S$ in the mixture defining $\mu_T$. Choose
$X_1$ uniform on $H_E$ and set $X_2=S-X_1$. Given $T,E$ these
are independent uniform variables on $H_E$. Make the observations
\[
                    A=X_1+N,\qquad B=X_2+\widetilde N
\]
using independent noises of law $N_s$. Let $U$ be $t$ additional
observations of fresh uniform elements of $H_E$ with the same
type of independent noise. Make the primed experiment on $S'$
as well. The two experiments are conditionally independent given
$T,S,S'$ and each uses only its own point and $T$.

We may take a deterministic $t<(s+2)^4$ with
\begin{equation}\label{U4:eq:observations}
 \MI(A;B\mid T,U)\le b_s/(s+2)^4,\qquad \MI(E;U\mid T)\le t b_s .
\end{equation}
Indeed the numbers $\HH(A\mid T,U_1,\ldots,U_j)-\HH(N_s)$
decrease from $b_s$ and are nonnegative. The drop at $j$ equals
$\MI(A;B\mid T,U_1,\ldots,U_j)$ by exchangeability. Sum the first
$(s+2)^4$ drops. The second bound follows from the chain rule
and the lower bound of the noise entropy for each record entropy
given the tuple. These arguments condition only on observations
from the same side.

Set $T^+=(T,U,U')$ and concatenate $E,E'$. Given $T^+$, both
tuples and both old points, $X_1,X'_1$ are independent uniform
draws in their respective subgroups. Hence
\[
                    D=X_1-X'_1,\qquad D'=X'_2-X_2
\]
are each uniform in $H_E+H_{E'}$, since $D'=D+S'-S$.
We now resample the two outputs independently, one from
$\mathcal L(D\mid T^+,A,A')$, the other from
$\mathcal L(D'\mid T^+,B,B')$. Call them $\widetilde D,\widetilde D'$.
Each has the desired mixture marginal given $T^+$. We will again
use a fresh posterior of the enlarged tuple given each point at the
next step.

The difference of the new outputs is
\[
             (S-S')+(\widetilde D-D)+(D'-\widetilde D').
\]
For example, $D=A-A'-N+N'$ with two noises of law $N_s$. Sampling
the compatible noises jointly with $\widetilde D$ gives the same
formula with two more noises of these unconditional marginals.
This uses the original distribution of the conditioning data.
The other correction works in the same way.
The old difference occurs once, with eight new signed terms.
Apply \eqref{U4:eq:addmask} successively, using $M_s$ or $-M_s$
according to the sign. By symmetry of $Z$ the price is the same
for either sign, so
\[
                  a_{s+1}\le a_s+CL/(s+2)^2,\qquad a_s\ll L .
\]

By data processing,
\begin{align*}
 J_{s+1}
 &\le\MI(A,A';B,B'\mid T,U,U')\\
 &\le 2\MI(A;B\mid T,U)+\MI(A,B,U;A',B',U'\mid T)\\
 &\le 2b_s/(s+2)^4+J_s .
\end{align*}
For the middle inequality, bound the two positive entropies by the
sums of their respective same-side conditional entropies. Expand
the joint entropy and discard the resulting term
$-\MI(U;U'\mid T)$. The last step uses the conditional generation
from $S,S'$. The chain rule also gives
\begin{align*}
 D_{s+1}-2D_s
   &=\MI(E;E'\mid T)+\MI(E,E';U,U'\mid T)\\
   &=2\MI(E;U\mid T)+\MI(E,U;E',U'\mid T)-\MI(U;U'\mid T)\\
   &\le 2t b_s+J_s .
\end{align*}
In particular no bound on the unconditioned entropy of the
observations is necessary. By \eqref{U4:eq:fineinformation},
\[
 J_{s+1}\le(1+2/(s+2)^4)J_s+CL/(s+2)^3.
\]
The product of the factors is bounded and the error series converges,
so $J_s\ll L$. Dividing the other recurrence by $2^{s+1}$ gives
$D_s\ll 2^s L$ since $\sum_s2^{-s}(s+2)^5$ converges.

Finally take $n=2^s\ge 2(1+\log |G|)$. Under $p^{\otimes n}$,
at most $\log |G|$ successive subgroup additions can strictly
increase the running sum. The chance that the final sum contains
subgroups of total original mass less than $\beta$ is at most
$2^n\beta^{n/2}$. Indeed at each step the conditional probability
of a redundant addition while the running sum has coverage below
$\beta$ is at most $\beta$. Use a union bound on the positions.
By convexity, the unconditioned divergence of the new tuple law from
$p^{\otimes n}$ is at most $D_s$. Under that law the event has
probability at most $1/4$
for $\beta=2^{-C' L}$ with $C'$ sufficiently large. This follows
from $D_s\ll nL$ and the binary inequality
$\KL(P\Vert Q)\ge P(E)\log(1/Q(E))-1$.
On the other hand
\[
 \E_{T,E}h_Z(m_{H_E})\le \E_T h_Z(\mu_T)\ll L
\]
by concavity and \eqref{U4:eq:fineinformation}. Use Markov to obtain
one tuple with the required coverage and cost, and apply
\eqref{U4:eq:noisecompare} to change the noise back to $\lambda$.
\end{proof}

\section{Intersections of linear observations}\label{U4:sec:projection}

If $P$ is a linear space of rational forms, write $PS$ for the
joint evaluation of a basis on $S$. Its cardinality is the number
of classes into which the forms separate $S$.

\begin{theorem}\label{U4:thm:intersection}
Let $S\subset\Q^d$ be nonempty and finite with $|S+S|\le K|S|$,
$K\ge2$. Let $i,j$ be independent finite random labels. Suppose the
row spaces $P_i,Q_j$ satisfy $|P_i S|,|Q_j S|\le K$.
Given an event of product probability at least $1/K$, there is a
subevent of original probability at least $K^{-C}$ such that
\[
              P_i\cap Q_j\subseteq W,\qquad |WS|\le K^C
\]
for one fixed space $W$. The constant is absolute.
\end{theorem}

We will prove a statement allowing arbitrary partitions of $S$.
The key is to find noise for which the entropy cost of adding a
uniform subgroup measures the number of different observations.

\subsection{A Fourier estimate}
Let $G$ be finite abelian of order $D$ and let $A$ be a nonempty
set of characters on $G$. Write the dual group additively. Suppose
$N=|A|$ and $m=|A+A|\le KN$. For $U\le G$, let $q_U$ be the
number of distinct restrictions of characters in $A$ to $U$.
Put
\[
        f(x)=\sum_{\chi\in A}\chi(x),\qquad
        a(x)=|f(x)|^2,\qquad B=\sum_{x\in G}a(x)^2.
\]
We use the probability \emph{mass} $\lambda(x)=a(x)^2/B$.
We claim that
\begin{equation}\label{U4:eq:dualheight}
 d(\lambda,\lambda)\le 4\log K,\qquad
 \log q_U-3\log K\le h_\lambda(m_U)\le2\log q_U .
\end{equation}

For any probability mass $p$ with $p(x)\le c\,b(x)^2$ and $b\ge0$,
\begin{equation}\label{U4:eq:entropycomparison}
                    \HH(p)\le\log\big(c(\textstyle\sum_x b(x))^2\big).
\end{equation}
To see this, put $Z=\sum_x b(x)$. Comparing $p$ with the
probability mass $b/Z$ gives
\[
          \HH(p)\le\sum_{p(x)>0}p(x)\log(Z/b(x))
                   \le\log(Z\sqrt c)+\tfrac12\HH(p).
\]
Rearranging proves the estimate.

Let $b(t)=\sum_x a(x)a(x-t)$. For fixed $t$, the function
$f(x)f(x-t)$ has frequency support in $A+A$. Thus Parseval and
Cauchy--Schwarz give
\[
            D\,a(x)a(x-t)\le m b(t).
\]
Setting $x=t=0$ gives $B\ge DN^3/K$. Also $\sum_xa(x)=DN$ and
$a(x)\le N^2$. Consequently $\lambda(x)\le KN/D$, and
\eqref{U4:eq:entropycomparison} gives
\[
             \log(D/(KN))\le\HH(\lambda)\le\log(KD/N).
\]
For the mass $w$ of the difference of two independent draws,
\[
 w(t)=B^{-2}\sum_x a(x)^2 a(x-t)^2
       \le \frac{m b(t)^2}{D B^2}.
\]
Since $\sum_t b(t)=(DN)^2$, the same comparison gives
$\HH(w)\le\log(K^3 D/N)$. This proves the first bound.

Now group $A$ into fibres by restriction to $U$. Orthogonality yields
\[
 \E_{u\in U} a(x+u)=
       \sum_{\text{fibres }C}\left|\sum_{\chi\in C}\chi(x)\right|^2 .
\]
By Cauchy--Schwarz this is at least $a(x)/q_U$. It is at most
$N m/q_U$, since adding one representative of each fibre to the
largest fibre gives disjoint translates in $A+A$.
Write $\lambda_U=\lambda*m_U$. Squaring the lower estimate and using
$a\le N^2$ in the upper estimate give
\[
        \lambda(x)\le q_U^2\lambda_U(x),\qquad
        \lambda_U(x)\le N^3m/(q_U B)\le K^2N/(Dq_U).
\]
Use $h_\lambda(m_U)=\KL(\lambda\Vert\lambda_U)$ by invariance of
$\lambda_U$, and $\HH(\lambda_U)\ge\log(Dq_U/(K^2N))$.
This proves \eqref{U4:eq:dualheight}.

\subsection{Conditioning the labels}
Take subgroups $L_i,R_j\le G$ with $q_{L_i},q_{R_j}\le K$.
Let $U_{ij}\le L_i\cap R_j$. Condition the independent labels
on the given event. Their mutual information is at most $\log K$
by the chain rule for divergence from a product law. Given the pair,
sample $X$ uniformly on $U_{ij}$ and take $O=X+\lambda$ with
independent noise. The chain rule gives
\[
 \HH(O)\le\HH(O\mid i)+\HH(O\mid j)-\HH(O\mid i,j)+\MI(i;j),
\]
with slack $\MI(i;j\mid O)$. Given $i$, adding independent
uniform noise on $L_i$ can only increase entropy and gives the
law $\lambda*m_{L_i}$. The analogous assertion holds given $j$,
and $\HH(O\mid i,j)\ge\HH(\lambda)$. By \eqref{U4:eq:dualheight},
$h_\lambda(X)\le5\log K$. Apply Theorem~\ref{U4:thm:noisy} and
\eqref{U4:eq:dualheight} again. We obtain a fixed subgroup $U$ with
$q_U\le\poly$ containing $U_{ij}$ on a popular subevent.
Here the original probability is the conditional probability
multiplied by the probability of the event.

\subsection{Shared observations on a set of small doubling}
A Freiman map on $S$ is a function preserving every equality of
two pair sums in $S$. Suppose each label gives an arbitrary partition
of $S$ into at most $K$ classes. We show that on a popular subevent
there is one partition with $\poly$ classes that determines every
rational-valued Freiman map determined separately by the two
partitions of any retained pair. A map is determined by a partition
when it is constant on each class.

Choose an integer $M$ such that the level sets of each rational
Freiman map on $S$ are also the level sets of a Freiman map to
$C_M$. This is possible because there are only finitely many
partitions. For each realizable one choose a witnessing map, clear
denominators, and take $M$ larger than every resulting diameter.
Let $G$ be the finite abelian group of all Freiman maps
$u:S\to C_M$, with pointwise addition. Put
\[
        \chi_x(u)=e(u(x)/M)\quad(x\in S),\qquad
        A=\{\chi_x:x\in S\}.
\]
The characters are distinct since the coordinate forms separate
$S$. Pair sums of these characters are determined by the
corresponding pair sums in $S$. Thus $|A+A|\le K|A|$.

Let $L_i,R_j$ consist of the maps in $G$ determined by the respective
partitions. These are subgroups, and $q_{L_i},q_{R_j}\le K$
since the evaluation characters agree within classes.
Use $U_{ij}=L_i\cap R_j$. The partition by $\chi_x|_U$ has
$\poly$ classes. It determines all elements of every retained
$U_{ij}$ and hence the level sets of every rational Freiman map
determined separately by both partitions. This proves the assertion.

\begin{proof}[Proof of Theorem~\ref{U4:thm:intersection}]
Use the partitions by the joint evaluations of $P_i,Q_j$.
Each form in $P_i\cap Q_j$ restricts to a Freiman map of the indicated
kind. Take $W$ to be the sum of the retained intersections. Its
joint evaluation is still determined by the common partition.
\end{proof}

If the original spaces have short rational bases, one can take a
short basis of $W$ by selecting from the intersection bases.
Each such basis is obtained by a single linear solve on the initial
data. We also use events involving additional variables. If the two
labels are independent before restriction to an event of probability
$\eta$, the pairs where its conditional probability is at least
$\eta/2$ have measure at least $\eta/2$. Apply the theorem to those
pairs and then restore the other variables. The loss stays polynomial.

\section{Metric compression on additive graphs}\label{U4:sec:metric}

Let $H$ be a finite abelian group of order $N$. Let $V$ be an
abelian group with a translation invariant pseudometric, possibly
taking the value $+\infty$. Write $\|v\|$ for distance to zero.
For this section $A\subset H$, $F:A\to V$, $K\ge2$ and $L=\log(2K)$.
The signed span of a list uses coefficients $-1,0,1$.

\begin{proposition}\label{U4:prop:metric}
Suppose $|A|\ge N/K$ and above each difference $x-y$ the values
$F(x)-F(y)$ are covered by $K$ balls of radius $r\ge0$.
\begin{enumerate}
\item On a popular subset, all $F(x)-F(x_0)$, for a fixed point
$x_0$ in this subset, are within $Qr$ of the signed span of
$Q$ such differences, where $Q\le (L+\log(2M))^{O(1)}$
and $M=|F(A)|$.
\item Suppose $\|2v\|\le\|v\|$ for every $v$. For any
positive integers $s,J$ there exists a subset $S\subset A$ with
$|S|\ge N/K^C$, $C$ absolute, on which all the values
\begin{equation}\label{U4:eq:weightedwords}
 \sum_{i=1}^s c_i(F(x_i)-F(y_i)),\qquad
 \sum_{i=1}^s c_i(x_i-y_i)=0,\quad |c_i|<2^J,\quad x_i,y_i\in S
\end{equation}
are within $Qr$ of the signed span of $Q$ such values, now with
$Q\le (L+s+J)^{O(1)}$. The $c_i$ are integers.
\end{enumerate}
The conclusions also hold if we only assume at least $N^3/K$
ordered quadruples in $A$ satisfy
$x-y=x'-y'$ and $\|F(x)-F(y)-F(x')+F(y')\|\le r$.
In either case, on the subset in part 1 we may also partition
the ordered pairs into at most $K^C N$ classes. Each class has
a single horizontal difference and vertical diameter at most $32r$.
\end{proposition}

The distinction between the parameters in the two parts is essential.
The first uses the logarithm of the number of distinct vertical
values. The second imposes no bound on that number. We adapt variational
entropy growth as in Raghavan \cite{Rag} to observations at changing
scales.

\subsection{A four-walk argument}
We record the elementary graph estimate used here and later.
A bipartite graph with parts of size $N$ and density $\beta$ has
a set of at least $\beta N/4$ left vertices, every two of which
are joined by at least $2^{-14}\beta^5N^3$ four-edge walks.
Call an ordered left pair bad when it has fewer than
$\beta^2N/64$ common neighbours. In a uniform right neighbourhood
$C$ we have
\[
 \E\big(|C|^2-32\,\#\{\text{bad pairs in }C\}\big)
                         \ge\beta^2 N^2/2.
\]
Indeed $\E|C|\ge\beta N$ and the expected bad count is at most
$\beta^2N^2/64$. Fix such a neighbourhood and remove vertices with
more than $|C|/4$ bad partners. Each surviving pair has at least
$|C|/2$ common good partners in $C$. Counting the two-step walks
through each gives the claim.

In the last hypothesis of Proposition~\ref{U4:prop:metric}, take as
edges those ordered pairs for which the difference has at least
$N/(2K)$ matches within $r$ in its horizontal fibre, counted with
multiplicity. They form a symmetric graph with at least $N^2/(2K)$
edges. For a fixed horizontal difference their values are covered by
$2K$ balls of radius $2r$, by disjointness of the matching sets for
centres at distance greater than $2r$. Use the bipartite estimate,
padding with isolated vertices. Record on each walk its four
horizontal increments and four ball indices, with the appropriate
signs for reversed edges. For fixed endpoint difference there are
at most $N^3(2K)^4$ records. The starting point and the increments
determine the walk. The corresponding signed sum of centres is
within $8r$ of the output difference. Thus a family of differences
above the same increment at mutual distances greater than $16r$
has disjoint sets of records, each of size at least $N^3/K^{O(1)}$.
Maximality gives the initial covering hypothesis on the retained
left set with radius $16r$ and polynomial changes of parameters.
Recording the horizontal difference and a covering ball gives
the asserted partition, which persists under further restriction.

\subsection{Information at two scales}
Give points of $H\times V$ with different horizontal coordinates
infinite distance. Use units of $2r$, interpreting all the finite
scales below as zero distance when $r=0$. For a finite random
variable $U$ in this product let $q_t(U)$ be the minimum of
$\MI(U;P)$ over finite observations for which every conditional
support of $U$ has diameter at most $t$. We call $P$ a record at
scale $t$. The alphabet can be taken to be the subsets of the
support of diameter at most $t$, by replacing each record value by
its conditional support. All the minima used here exist by compactness
on finite alphabets. A record always determines the horizontal
coordinate, denoted by $\pi U$.

Assign a fixed report $\Phi(x,y)$ to each pair of graph points.
It gives the horizontal difference and the index of a covering
ball for the vertical difference. Thus it determines the difference
up to diameter one in the chosen units and has at most $NK$ values.
Choose independent laws $X,Y$ on the graph minimizing
\[
 \HH(\Phi(X,Y))-c\big(\HH(X)+\HH(Y)\big),\qquad
            c=\tfrac12+\lambda,\quad \lambda=1/1000 .
\]
Put $B_0=\HH(\Phi(X,Y))$, $S_1=\HH(X)+\HH(Y)$ and
$D_1=B_0-S_1/2$. Then $D_1\ge0$ by the horizontal entropy bound.
Comparison with two uniform laws gives
\begin{equation}\label{U4:eq:metricmin}
 D_1+\lambda(2\log|A|-S_1)\le 2\log K .
\end{equation}
Both input entropies are at least $\log N-O(L)$.

Take independent copies and arbitrary fixed signs, and put
$U=\sum_{i\le n}\epsilon_i X_i$, $V_0=\sum_{i\le n}\epsilon_i Y_i$
and $S_n(t)=q_t(U)+q_t(V_0)$. We claim
\begin{equation}\label{U4:eq:block}
 q_{n+4t}(U-V_0)\le B_0+c(S_n(t)-S_1).
\end{equation}
Take optimal records $P,P'$ of the two sums separately at scale $t$.
Set $B_i=\Phi(X_i,Y_i)$ and $B=(B_i)_i$. Resample $B^*$ from its
conditional law given $P,P'$, independently of the other data given
that pair. For any compatible realization the original difference
lies within $2t$ of a signed sum admitted by $B^*$. The admitted
sums have diameter at most $n$. Thus $B^*$ is a record at scale
$n+4t$, of cost at most
\[
  \MI(P,P';B^*)=\MI(P,P';B)=n B_0-\HH(B\mid P,P').
\]
Expand the conditional entropy in input order and condition
further on both earlier input lists. At each $i<n$, given those
lists and the two records, the next two inputs are independent.
Minimality gives a contribution at least
\[
 B_0-cS_1+
 c\big(\HH(X_i\mid P,X_{<i})+\HH(Y_i\mid P',Y_{<i})\big)
\]
on average. At $i=n$ use zero. The last two conditional input
entropies vanish since the horizontal sums are known and the
inputs are on graphs. The conditional input entropies for $i<n$
thus sum to $nS_1-S_n(t)$. Substituting gives \eqref{U4:eq:block}.

If $U'$ is an independent copy of $U$ we have
\begin{equation}\label{U4:eq:twoscale}
 q_{2v}(U-U')\le2q_v(U-V_0)-q_v(V_0).
\end{equation}
Indeed take independent channels on $U-V_0,U'-V_0$. Their joint
information on the three inputs is at most the sum of the individual
costs. Given $U,U'$ they have information at least $q_v(V_0)$
about $V_0$, since the first channel localizes it and $V_0$ is
independent of these inputs. Subtract and note that both channels
together localize $U-U'$.

For dyadic $n$ use alternating signs beginning with plus, so that
the doubled sums are differences of independent copies. Combining
\eqref{U4:eq:block} and \eqref{U4:eq:twoscale}, with $v=n+4t$, gives
\[
 S_{2n}(2v)-S_1\le
    4D_1+(1+4\lambda)(S_n(t)-S_1)+S_n(t)-S_n(v).
\]
Start with $t_1=1$. Given $t_n$, consider $100$ consecutive steps
from it by $t\mapsto n+4t$. Since $S_n$ decreases and stays above
$S_1$ by horizontal independence, one step has
$S_n(t)-S_n(v)\le (S_n(t_n)-S_1)/100$. Set $t_{2n}=2v$ there.
Then $t_n\le n^{O(1)}$ and, since $1+4\lambda+1/100<2^{1/10}$,
\begin{equation}\label{U4:eq:slowrecord}
           q_{t_n}(U)\le\HH(X)+CLn^{1/10}.
\end{equation}

\subsection{Packing by translations}
For dyadic $n\ge2$ take such a record $P$ of $U$. By independence
and the last-coordinate observation used above,
\[
          \sum_{i<n}\MI(X_i;P)\le q_{t_n}(U)-\HH(X).
\]
Choose a positive position costing at most $CL n^{-9/10}$.
Pinsker's inequality and Markov give a set $S\subset A$ of
$X$-mass at least $1/2$ on which each conditional law of $P$ at
this position has total variation distance $O(\sqrt L n^{-9/20})$
from the original. By \eqref{U4:eq:metricmin} and the entropy chain
rule applied to membership, $|S|\ge N/K^C$, uniformly in $n$.

For $x,y\in S$ couple the two conditional record laws and draw
the sums conditionally on the records and the specified inputs.
The two sums are within $t_n$ except with probability
$\varepsilon=C\sqrt L n^{-9/20}$. Subtract the prescribed input
on each side, and add a common fresh copy of that input variable.
This couples a translate of $U$ by $(x-y,F(x)-F(y))$ to the
original law within the indicated tolerance. Couplings compose by
conditioning on the intermediate variable, with errors and failure
probabilities adding.

Here is a packing observation. If $R$ is a record of $T$ and
$\pi T$ is any coordinate determined by $R$, suppose
$\MI(T;R\mid\pi T)\le b$. There is a set $\mathcal B$ of $T$-mass
at least $1/2$ whose intersection with any fixed $\pi$-fibre has
packing number at most $2^{2b}$ at the record diameter.
Indeed the divergence of the law of $R$ given $T$ from its law
given $\pi T$ has mean at most $b$. Keep points of divergence
at most $2b$. The possible records at such a point have probability
at least $2^{-2b}$ in the fibre law, by conditioning on this support
in the divergence inequality. Separated points have disjoint
record sets.

For part 1 let $W$ be the vertical coordinate of $U$. Since $P$
determines its horizontal coordinate,
\[
  \MI(W;P)=q_{t_n}(U)-\HH(\pi U\mid W)
                  \le\log M+CL n^{1/10}.
\]
Indeed condition on all vertical inputs. The independent horizontal
summands then have conditional sum entropy at least that of the
first, which on average is at least $\HH(X)-\log M$.
Use the packing observation on $W$ with the trivial coordinate.

Fix $x_0\in S$, put $m=\lceil C_0(1+L+\log M)^3\rceil$
and take $m^5\le n<2m^5$ dyadic. Greedily select differences
$F(x)-F(x_0)$ so their subset sums have mutual distances greater
than $(2m+1)t_n$. If the selection reaches $m$, for each subset
sum $v$ the probability that $W+v$ is within $mt_n$ of $\mathcal B$
is at least $1/2-m\varepsilon$. This follows by composing the
couplings. Thus for some fixed $W$ at least $2^m/4$ sums have
this property for sufficiently large $C_0$. The points of $\mathcal B$
they reach are separated by more than $t_n$. But
\[
                   m-2>2(\log M+CL n^{1/10})
\]
for large $C_0$, a contradiction. At termination a collision of
old and new subset sums within the separation threshold expresses
each remaining difference to that accuracy. This proves part 1.

\subsection{Integer weights}
Take independent copies $U_i$ of $U$ and put $W_j=\sum_{i<j}2^iU_i$
with indices starting at zero. We claim that $W_J$ has a record $P_*$
of diameter $(2J+1)t_{4n}$ and cost
\begin{equation}\label{U4:eq:binaryrecord}
                   \MI(W_J;P_*)\le \HH(X)+CJL n^{1/10}.
\end{equation}
The same bound holds with an extra negative copy of $U$.

Indeed any signed sum of between one and four independent copies
of $U$ has a record at scale $t_{4n}$ of cost at most $\HH(X)+b_0$,
where $b_0=CLn^{1/10}$. This uses symmetry and \eqref{U4:eq:slowrecord}.
To cover shorter sums, pad to four with fresh copies, then condition
on the padding. This merely translates the required sum, and
the mean conditional information is at most the original cost.

Start at $j=0$ with the record for $-V$, where $V$ is a fresh
copy of $U$. Given a record for $W_j-V$, let $A$ be an independent
copy of $U$ or the difference of two independent copies.
With $Z$ another fresh copy, form
\[
       C=A+V+Z,\qquad D=V-Z,\qquad E=W_j-V.
\]
Then $C+D+2E=A+2W_j$, distributed as $W_{j+1}$ or as
$W_{j+1}$ minus a fresh copy. Take conditionally independent
records given $C,D,E$, each using only its own variable.
The new diameter is at most the previous one plus $2t_{4n}$ by
nonexpansion under doubling. Joint information on all inputs
is at most the sum of the three costs. Given $A,W_j$, the records
of $E,D$ recover the horizontal coordinates of $V,Z$ in that
order, of joint entropy at least $2\HH(X)$. Subtract this from
the joint information by the chain rule. The record for $A+2W_j$
therefore costs at most the previous cost plus $2b_0$. Use the
conditional channel given the target alone for the next step.
This proves \eqref{U4:eq:binaryrecord} by induction.

Apply the packing observation to $W_J$ with its horizontal
coordinate, of entropy at least $\HH(X)$. Since this coordinate
is determined by $P_*$, the conditional information is at most
$CJL n^{1/10}$. Translate $W_J$ by a value in \eqref{U4:eq:weightedwords}
using signed binary expansions on its independent blocks.
The total horizontal shift is zero. The coupling error is at most
$sJt_n$ with failure probability at most $sJ\varepsilon$.

Take $m=\lceil C_0(1+L+J+s)^5\rceil$, $m^5\le n<2m^5$ dyadic,
and separation $2msJt_n+(2J+1)t_{4n}$. If $m$ relations were
selected, the preceding argument would give at least $2^m/4$
points of $\mathcal B$ in one horizontal fibre, separated beyond
the record diameter. Indeed $msJ\varepsilon<1/4$ for large $C_0$,
and every successful comparison has equal horizontal coordinates.
This contradicts $m-2>2CJL n^{1/10}$. Maximality proves part 2
and completes the proof of Proposition~\ref{U4:prop:metric}.

\begin{corollary}\label{U4:cor:mixed}
Suppose on at least $\beta N^2$ pairs one has
$\|F(a)+G(b)+J(s-a-b)\|\le r$ for three partial maps to $V$
and a fixed total $s$. Then part 1 applies to $F$ with
$K=\max(2,\beta^{-4})$ and initial radius $4r$.
\end{corollary}
\begin{proof}
Pair successes with the same $b$. There are $\ge\beta^2 N^3$
matches of differences of the first and third maps, on matching
horizontal differences, within $2r$. Pair the matches having the
same ordered third-role pair. There are $\ge\beta^4 N^4$ such
pairs of matches by Cauchy--Schwarz. Each resulting first-role
quadruple can have at most $N$ witnesses since the horizontal
difference is fixed. This gives the required quadruple count.
\end{proof}

\section{From many cube equations to global identities}\label{U4:sec:hierarchy}

Here $H$ is finite abelian of order $N$, and $V$ is any rational
vector space. A $k$-cube $C=(x;h)$ has vertices
$C(\omega)=x+\omega\cdot h$, $\omega\in\{0,1\}^k$. Define
\[
 \partial^k g(C)=\sum_{\omega}(-1)^{|\omega|} g(C(\omega)),
 \quad d_a g(x)=g(x+a)-g(x),\quad
 \delta g(a,b)=g(a)+g(b)-g(a+b).
\]
We allow repeated vertices. In particular
$\partial^3g(x;a,b,c)=-\partial^2(d_a g)(x;b,c)$.

\begin{proposition}\label{U4:prop:hierarchy}
Let $g_0:A\to V$, $A\subseteq H$, and suppose for $K\ge2$ at least $N^4/K$
three-cubes lie in $A$ and satisfy $\partial^3g_0=0$.
There is a total $g:H\to V$ agreeing with $g_0$ on a popular set.
There are a small set $\mathcal D$ and a small family of functions
$\mathcal F$ vanishing at zero with $\im\delta F\subseteq\mathcal D$
for $F\in\mathcal F$, such that on every cube
\begin{equation}\label{U4:eq:palette}
 \partial^3g(x;a,b,c)\in
   \mathcal D+\mathcal F(x)+\mathcal F(a)+\mathcal F(b)+\mathcal F(c).
\end{equation}
Here $\mathcal F(x)=\{F(x):F\in\mathcal F\}$.
There are also functions $B_h:H\to V$, with $B_h(0)=0$ and
$|\im\delta B_h|\le\poly$ for each $h$, such that
\begin{align}
 d_h g(x)&= B_h(x)+F_{i(h,x)}(x)+t_h(x),\label{U4:eq:row}\\
 B_a(x)+B_b(x)-B_{a+b}(x)&= F_{j(a,b)}(x)+R_{ab}(x).\label{U4:eq:rowdefect}
\end{align}
The indexed functions are in an enlarged family of the same type,
and $|\im t_h|,|\im R_{ab}|\le\poly$ for each fixed choice of
subscripts. In \eqref{U4:eq:rowdefect} the index is fixed for the
entire function of $x$.
\end{proposition}

\subsection{A graph observation}
If $F$ has at most $J$ additive defect values and has an atom of
mass $\rho$ under uniform measure, then
\begin{equation}\label{U4:eq:atom}
                         |\im F|\le J/\rho .
\end{equation}
Indeed translate the graph above this atom by one graph point for
each output value. The translates are disjoint and lie in the
graph sumset, of size at most $JN$.

We use the following consequence of the four-walk argument.
Let $f:H\to V$ and suppose there are at least $N^3/J$ quadruples
\[
        x-y=x'-y',\qquad f(x)-f(y)=f(x')-f(y'),\qquad x\in R .
\]
Only the first point is restricted to $R$. There are a function
$U:H\to V$ vanishing at zero with $|\im\delta U|\le(2J)^{O(1)}$
and a constant $c\in\im f$ such that $f=U+c$ on at least
$N/(8J)$ points of $R$. All values of $U$ belong to $\im f-\im f$.

Indeed, join $x\in R$ on the left to $y\in H$ on the right
if their graph difference has at least $N/(2J)$ representations
in the full graph. There are at least $N^2/(2J)$ edges and at most
$2JN$ possible edge differences. Section~\ref{U4:sec:metric} gives
$S\subset R$ of size at least $N/(8J)$ with many four-edge walks
between each ordered pair. Write $Z$ for the graph of $f|_S$.
The four edge differences determine the endpoint difference and,
given the start, the whole walk. Taking one pair for every element
of $Z-Z$ gives
\[
             |Z-Z|\,2^{-14}(2J)^{-5}N^3\le(2JN)^4.
\]
Choose $b_0\in S$, taking $b_0=0$ if possible. Cover $H$ by
$T+S-S$, taking as $T$ a maximal disjoint family of translating
parameters for $S$ and adjoining $0,b_0$. Choose
$h=t+s-s'$ with $t\in T$, $s,s'\in S$ and put
$U(h)=f(s)-f(s')$. On $S$ use $(t,s,s')=(b_0,h,b_0)$, and at
zero take $s=s'$. This gives the required agreement with $c=f(b_0)$.
For $\mathcal B=\im\delta U$, we have
\[
  (\{0\}\times\mathcal B)+Z
       \subseteq ((T+T-T)\times\{0\})+4Z-3Z.
\]
The left side has size $|\mathcal B|\,|Z|$. Pl\"unnecke--Ruzsa
\cite[Theorem 5.3]{GT3} and $|T|\le 8J+2$ give the claim.

\subsection{Translating whole cubes}
We adapt the hierarchy construction of \cite[\S2]{M}. Put
$\alpha=1/K$. First we obtain \eqref{U4:eq:palette} outside an
$\epsilon$ fraction of cubes, with set sizes bounded by powers
of $2K/\epsilon$ and agreement at least $K^{-C}$ independently
of $\epsilon$. We will take $\epsilon$ inverse polynomial in $K$.

Extend $g_0$ by zero to a function $f$. For $h\in H$, mark $x$
if $\partial^2(d_h f)(x;b,c)=0$ for at least $\eta N^2$ pairs
$(b,c)$, where $\eta=\alpha^2/8$. For each $h$ there is a list
of $\poly$ pairs $(U,c)$ as above, representing $d_h f(x)=U(x)+c$
at all but $\eta N$ marked points. Indeed, as long as at least
$\eta N$ marked points remain, use them as $R$ in the graph
observation for $d_h f$ with $J=\eta^{-2}$, then remove the points
just represented.

Draw a directed edge $x\to y$ if a pair on the list for $y-x$
represents $f(y)-f(x)$ at $x$. Let $p(x)$ be the density of
original successful cubes based at $x$ and $k(x)$ the density
of outgoing neighbours. The fraction of directions marked at
$x$ is at least $p(x)-\eta$. The total fraction of missed marks
is at most $\eta$. Hence
\[
             \E_x p(x)k(x)\ge \E_x p(x)^2-2\eta\ge3\alpha^2/4 .
\]
Set $\rho=\alpha^2/4$, $\lambda=\rho^8$, $\theta=\lambda/16$
and $\tau=\rho\theta$. Call $x,y$ bad if they have fewer than
$\tau N$ common outgoing neighbours. In the in-neighbourhood
of a uniform vertex the expected number of ordered bad pairs
is at most $\tau N^2$. Remove vertices with more than $\theta N$
bad partners in this neighbourhood, losing at most $\rho N$
vertices in expectation. Thus there is a remaining neighbourhood
whose intersection $V_0$ with $A$ satisfies
$\E_x\ind_{V_0}(x)p(x)\ge\rho$.

The density of zero cubes internal to $V_0$ is at least $\lambda$.
To see this, start with zero cubes of $f$ with just their base in
$V_0$. Successively require the initial edge, square and whole cube
to be in $V_0$. Each step at worst squares the previous density.
Indeed fix the upper face in the next direction, including its two
steps, and sample two lower faces with those steps and independent
uniform bases. By Cauchy--Schwarz, both completed cubes satisfy
the previous conditions with at least the squared probability.
The two lower faces then have the same alternating sum. Joining
them gives a zero cube with the enlarged restriction. Before any
restriction the joined cube is uniform, as the new direction is
the difference of the independent bases.

We use the following elementary covering rule. If every input
accepts at least a fraction $a$ of the available choices, a list
of $O(1/(a\zeta))$ choices misses at most a fraction $\zeta$ of
inputs, by independent sampling. First choose such a list of shifts
$b$, including zero first, so $x+b\in V_0$ for all but $\epsilon/32$
of $x$. Define $g(x)=f(x+b)$ with the first working shift, using
zero when none works. This preserves agreement throughout $V_0$.

Consider a cube $C$ where all eight shifts work. Take an
independent cube $c$ with four uniform parameters. Then $C+c$
is an internal zero cube
in $V_0$ with probability at least $\lambda$. For each vertex
$z=C(\omega)$ the fixed shifted point $z+b$ has at most $\theta N$
bad partners in $V_0$. The probability of internal success with
no bad pair $(z+b,z+c(\omega))$ is therefore at least
$\lambda-8\theta=\lambda/2$. Choose a list of translations missing
at most $\epsilon/4$ of these cubes and fix one working translation
on each covered cube. For each position choose a list of offsets
$u$ such that $z+u$ is a common outgoing neighbour of the two
points, allowing failure on $\epsilon/32$ of the covered cubes
per position. This uses the rule with $a=\tau$.
All lists have size $(2K/\epsilon)^{O(1)}$.

Subtract the zero alternating sum on $C+c$. At each vertex,
$g(z)-f(z+c(\omega))$ is a difference of the two edge increments
ending at $z+u$. The lists just fixed leave only polynomially many
choices of the shifts and hence of the derivative models. Expand
each $U$ at a shifted vertex using its additive defects, then at
the base and the three steps. A bounded number of signed sums of
these functions and constants suffices for \eqref{U4:eq:palette}
outside at most $\epsilon$ of the cubes.

\subsection{Completion}
We give the details of removing the exceptions. Allow an absolute
number of enlargements by bounded signed sums of the constants,
functions and their defects. Denote an expression from the resulting
sets of constants and functions at the listed arguments by
$\mathcal N_*(x_1,\ldots,x_l)$. Membership in such an expression
is stable under substituting bounded integer linear combinations
of the arguments, after such an enlargement. The following elimination
rule will be useful. For fixed $x$, if $z\in\mathcal N_*(x,u)$
for a popular fraction of uniform auxiliary inputs $u$, then
$z\in\mathcal N_*(x)$ after enlargement. Indeed fix the choices
by pigeonholing. The part involving $u$ then has a popular atom.
For each fixed choice collect all such atoms, a small set independent
of $x$. This also applies to a fixed tuple in place of $x$.

Retain bases $S$ where the conditional cube failure is at most
$1/100$, losing at most $100\epsilon$ of the points. Write
$D_x(t)=\partial^3g(x;t)$ for a triple of directions $t$. Call
$t$ good at $x$ if the seven nonbase vertices belong to $S$.
For every $x$ this holds with probability at least $1-700\epsilon$,
which we take to be at least $0.99$. We use the identity
\begin{equation}\label{U4:eq:splitcube}
 \partial^k g(x;h)=\sum_{\omega}(-1)^{|\omega|}
           \partial^k g(x+\omega\cdot h;v-\omega h),
 \qquad (\omega h)_i=\omega_i h_i ,
\end{equation}
obtained by telescoping in each direction. For any two good
triples $t,u$ at $x$,
\[
                  D_x(t)-D_x(u)\in\mathcal N_*(x,t,u).
\]
Indeed use the same uniform $v$ in both splittings. The base terms
cancel. Each of the other fourteen terms has a base in $S$ and
uniform directions, so all fourteen tests succeed with probability
at least $0.86$. Eliminate $v$.

For each $x$ there is a correction $d(x)$ such that
$D_x(u)-d(x)\in\mathcal N_*(x,u)$ for a popular fraction of good
$u$. On $S$ take $d(x)=0$, using the original tests. Elsewhere
fix one good $t$ and use the comparison just proved. As $u$ varies,
freeze the choices attached to $t$ by pigeonholing and move that
part, together with $D_x(t)$, into $d(x)$. Compare any good triple
with this popular set and eliminate $u$. It follows that
$D_x(t)-d(x)\in\mathcal N_*(x,t)$ for \emph{every} good $t$.

For any cube use \eqref{U4:eq:splitcube} with uniform $v$. With
probability at least $0.92$ all eight triples on the right are
good at their bases. Subtract the signed sum of $d$ at those
bases, then eliminate $v$. This gives \eqref{U4:eq:palette} everywhere
for $g-d$. Take $\epsilon=\rho/5000$, so agreement has density
at least $49\rho/50$, and rename $g-d$ as $g$.

For later use suppose a total function has third differences in
a finite set $D$ except on an $\epsilon\le1/70000$ fraction of
cubes. The same correction changes at most $100\epsilon$ of the
points and leaves all third differences in $60D_0-60D_0$, where
$D_0=D\cup\{0\}$. Indeed the comparison of two good triples costs
$7D-7D$. Off $S$ take $d(x)=D_x(t)$ at any good $t$. On $S$
compare with a good successful triple. Each good residual lies
in $8D_0-7D_0$ and the final splitting uses four of each sign.

\subsection{The derivative equations}
Fix $h$ and put $f_h=d_h g$. At base zero,
\[
 f_h(a+b)= f_h(a)+f_h(b)-f_h(0)-\partial^3g(0;h,a,b).
\]
Freeze the choices in \eqref{U4:eq:palette} on a popular set of
pairs. This gives $f_h(a+b)=U(a)+V'(b)$ on those pairs for
two functions $U,V'$. The mixed count in the proof of
Corollary~\ref{U4:cor:mixed} at radius zero gives at least
$N^3/K^{O(1)}$ additive quadruples of $f_h$, taking the first
argument to be $a+b$ and the others $-a,-b$.
The graph observation supplies $B_h(0)=0$ with small defect set
such that $r_h=f_h-B_h$ is constant on a set $S_h$ of popular
density.

For each $x$ substitute $a=x-y$, $b=y$ with $x-y\in S_h$.
The preceding base-zero identity expresses $r_h(x)$ as
$r_h(y)+r_h(x-y)$ plus terms from \eqref{U4:eq:palette}, $-f_h(0)$
and an additive defect of $B_h$. Expand the functions at $x-y$.
The terms at $x$ come from a common small family independent of
$h$. The terms depending on $y$, including $r_h(y)$, come from
a small family for this row. Eliminate $y$ by the same atom
argument, keeping the resulting constants separately for each
$h$. This gives \eqref{U4:eq:row}.

Finally $d_{a+b}g(x)=d_ag(x+b)+d_bg(x)$. Insert \eqref{U4:eq:row}
and expand the translated functions by their defects. For each
$a,b$ this expresses $B_a+B_b-B_{a+b}$ as a function from a
fixed small family at $x$, plus one of a small list of constants
depending on the pair. Freeze both on a popular set of $x$.
The remaining function after subtracting the chosen family member
has small additive defect range and a popular atom. Apply
\eqref{U4:eq:atom} to obtain \eqref{U4:eq:rowdefect} and complete the
proof of Proposition~\ref{U4:prop:hierarchy}.

\begin{remark}\label{U4:rem:words}
All values of $g$, of the functions in the fixed family, and of
all $B_h$ together are signed sums of a bounded number of values
of $g_0$. Indeed the graph extensions use a difference of two old values
and record a third as the constant. Each subsequent
enlargement takes bounded sums, differences or evaluations of
previous expressions. In elimination, use only atoms actually
attained. Each correction uses one original cube and a bounded
sum of earlier terms, with no iteration over the missing points. Finally the construction of each $B_h$ extends
one piece of the graph of $d_hg$ in the same manner.
Thus if $g_0$ takes at most $M$ values, the union of all the
indicated images has size $(2M)^{O(1)}$.
\end{remark}

\section{Short coefficients for the derivative rows}\label{U4:sec:arithmetic}

We need uniform bounds as the group grows. Write $M\ge1$ for an
upper bound on the number of values of $g_0$, and put $Q=2+\log(MK)$.
In this section \emph{short} dimensions and bit lengths are bounded
by $Q^{O(1)}$. Call a set of size at most $2^{Q^{O(1)}}$ a bounded
alphabet. Taking short rational combinations of short lists from
a bounded alphabet produces another bounded alphabet.
All density exponents and the exponents in small cardinalities are
independent of $Q$. A list $P$ is a linear map $\Q^d\to V$ given
by its $d$ columns. For short $d$ we write $[P]$ for a rational
box consisting of combinations with numerators and a positive
common denominator of short bit length. The denominator may depend
on the point. An integral box uses only integer coefficients. The
columns themselves have no height bound.

We allow explicit bounds of these types to increase by an absolute
power at each of a bounded number of stages. Sums of $Q^{O(1)}$
such combinations remain short, by multiplying the denominators.
A consistent linear system with rational data of short dimensions
and bit lengths has a short solution by clearing denominators
and applying Cramer's rule to a maximal nonsingular minor. This also applies
to bases of kernels, linear sections on an image, extensions by a
coordinate complement and decompositions in sums of subspaces.
We never apply this principle to the unbounded output vectors.

\begin{proposition}\label{U4:prop:rows}
For the functions constructed in Proposition~\ref{U4:prop:hierarchy},
on a popular set of $h$ one has
\[
                        B_h(H)\subseteq [W]+C_h
\]
for a single short list $W$ and small sets $C_h$.
\end{proposition}

\subsection{Individual coordinates}
Any function $F:H\to V$ with small additive defect set and
bounded alphabet takes values
in a short integral box plus a small set. Indeed fix one defect
on a popular fraction of pairs, and use Corollary~\ref{U4:cor:mixed}
at radius zero in the discrete metric, including one base value.
If $A$ is the resulting popular set, a maximal collection of
disjoint translates gives $H=X+A-A$ with small $X$. For
$h+v=t+u$ with $u,v\in A,t\in X$, the value $F(h)-F(u)+F(v)$
differs from $F(t)$ by a difference of two defects. This proves
the claim with enlarged integral coefficients. This applies to
all the functions we need by Remark~\ref{U4:rem:words}.

In a representation $F(x)=Pz(x)+t(x)$ of this kind, where $z$ is
short integral and $t$ has small image, one may further require
$z$ to have a small \emph{joint} additive defect set. Group pairs
$(x,y)$ by $\delta F(x,y)$ and the three tags at $x,y,x+y$.
Differences of $\delta z$ within classes lie in $\ker P$. Choose a
short integer matrix $\pi$ whose rational kernel is their span.
Then $P=P'\pi$, and $\delta(\pi z)$ is constant on each class.
Use $\pi z$ as new coordinates. In particular their image has small
doubling, since its sumset lies in $K^{O(1)}$ translates of itself.

\subsection{Integral relations involving three lists}
We use the following elementary propagation lemma. Its error allowance
will be a fixed constant.

\begin{lemma}\label{U4:lem:network}
At each $v\in H$ let $U_v$ be a list of length $d$. At each
ordered pair $(x,y)$ specify any finite collection of relations
\[
                     U_x u+U_y v+U_{x+y}w=0
\]
with integer coefficient vectors of sup norm at most $B$. Suppose
the set of all individual terms occurring in the relations has
size at most $T$, where $T\ge1$. There is a list formed by concatenating at most
$\big(2+d+\log(2BT)\big)^{O(1)}$ of the $U_v$ such that, off
$N^2/20$ exceptional pairs, every term of every specified relation
is in the integral box on this list with log side length at most
$\big(2+d+\log(2BT)\big)^{O(1)}$.
\end{lemma}

\begin{proof}
Assume $d,B\ge1$. Write $\Delta=(2dB)^d$ and
$A=2d(1+\lceil\log\Delta\rceil)$. A chain of subgroups of
$\Z^d$, each generated inside $[-B,B]^d$, has at most $A$
strict changes. For an increasing chain the rank can increase
at most $d$ times. At fixed positive rank, the covolume in the
common span is at most $\Delta$ by independent generators and at
least one by the minors formula. A strict change improves it by
a factor of at least two. Reverse a decreasing chain.

Moreover a vector in this box generated over $\Z$ by a subset
of the box is a signed sum of at most $T_0=(2dB)^{6d+6}$
of those generators with repetitions. Choose $r$ independent ones
spanning the rational span and project onto $r$ coordinates with
a nonsingular minor. Modulo the projected independent generators
the projected lattice has order at most $\Delta$. A shortest path
in this quotient expresses the required residue in at most $\Delta$
steps. The remaining coordinates are bounded by $(1+\Delta)B$ and
the remaining integral coefficients by Cramer's rule, giving the
stated estimate. The zero-rank case is immediate.

At vertex $z$ form the lattice $\Lambda_z$ generated by the
coefficient vectors of all its occurrences, counting repeated
positions separately. Put $\gamma=1/(80A)$. Whenever deleting at
most $\gamma N$ incident ordered pairs strictly reduces the lattice
at some vertex, delete those pairs globally and charge that vertex.
There are at most $A$ charges per vertex, so fewer than $N^2/40$
pairs are deleted. In the remaining system each proper subgroup
of $\Lambda_z$ misses coefficients on more than $\gamma N$
incident pairs.

We want to encounter the required terms without visiting the
entire group. Put $\ell=\lceil\log(10^5T)\rceil$. Choose
independent uniform directions $a_1,\ldots,a_\ell$ and independent
uniform $b_1,\ldots,b_m$, where
\[
                  m=\lceil 10^5\gamma^{-2}(A+\ell+1)^2\rceil .
\]
Retain the lists at
\[
               b_i,\qquad \pm(a_k+b_i-b_j)
             \quad(1\le k\le\ell,\ 1\le i,j\le m).
\]
For $I\subseteq[\ell]$ let $n_I=\sum_{k\in I}a_k$.
Condition on the directions, and for every nonempty $I$, take
$k=\max I$, $n=n_I$, $a=a_k$. For each $i\in[m]$ set $z=n+b_i$ and
\[
        x_j=n-a+b_j,\quad y_j=a+b_i-b_j,\quad x_j+y_j=z
        \qquad (j\ne i).
\]
Inspect the three pairs $(x_j,y_j),(z,-y_j),(-y_j,z)$,
taking the coefficients at the indicated occurrence of $z$ in
each of its three roles. Given $b_i$, these batches are independent
over $j$. Each role has a uniform partner. If the sampled lattice
is still proper, the next batch increases it with probability at
least $\gamma/3$, since at least one role accounts for a third
of the escaping pairs. Count every batch after completion as a
success. The number of successes dominates a binomial variable
with parameters $m-1,\gamma/3$, by successive conditional coupling.
More than $A$ successes force completion. The probability of
failure is at most $\exp(-(m-1)\gamma/24)$ by the binomial tail
bound. A union bound over at most $2^\ell m$ choices shows that
all these tests succeed with probability above $0.99$.

Suppose that at every $n-a+b_j$ the values of all coefficient
vectors in the final lattice and the original box are covered at
cost $C\ge B$ on the retained lists. Then at $n+b_i$ they are
covered at cost $3T_0 C$. Indeed express the vector by the sampled
generators just obtained. Each generator's relation uses one term
at $x_j$ and the other at $\pm y_j$, whose list was retained.
This reasoning applies to coincident vertices as well. Start
at $n=0$ with cost $B$ and proceed by induction on $|I|$.
The final cost at every sampled point is at most $B(3T_0)^\ell$.

For each term value $v$, let $D_v$ be the set of vertices at which
it occurs after pruning, and $p_v=|D_v|/N$. Before conditioning,
the $2^\ell$ points $n_I+b_1$ are pairwise independent uniform.
Indeed a coordinate of the symmetric difference gives a unit
coefficient in their difference, independently of the common
uniform translation. For $p_v>0$ the second moment bound on the
number of hits gives
\[
    \PP(D_v\text{ missed})\le (2^\ell p_v)^{-1},\qquad
    \E\sum_{v:\,D_v\text{ missed}} p_v\le T2^{-\ell}.
\]
Hence we can fix a sample passing all the propagation tests for
which the union of the missed $D_v$ has density below $1/1000$.
Only now remove the remaining pairs touching this union in any of
the three roles. This costs at most $3N^2/1000$ further pairs.
All terms still present have the required representations.
\end{proof}

\subsection{One common input}
Use the individual coordinates to write
\[
 B_a(x)=U_a b_a(x)+t'_a(x),\qquad
 F_i(x)=V_i f_i(x)+t''_i(x)
\]
with short integral coordinates, small tag sets per function,
and $|\im\delta f_i|$ small. Pad the lists to common short length.
For a fixed pair $(a,b)$, write $l=a+b$, $j=j(a,b)$. Partition
the inputs by the three $B$ tags, the $F_j$ tag and $R_{ab}(x)$.
There are $K^{O(1)}$ classes. Subtract the value at a chosen point
of each class throughout, denoting the differences by primes.
By \eqref{U4:eq:rowdefect},
\[
       U_a b'_a(x)+U_b b'_b(x)-U_l b'_l(x)=V_j f'_j(x).
\]
Choose a basis $f'_j(x_i)$ from the union of the difference
columns over \emph{all} the classes. A pivot minor gives
\[
             D f'_j(x)=\sum_i c_i(x) f'_j(x_i)
\]
with $D$ a single positive integer, and each $c_i$ a fixed
integral linear form in $f'_j(x)$. All entries have short bit
length. In rank zero use $D=1$. Multiply the preceding identity by
$D$ and subtract the identities at the $x_i$ with coefficients
$c_i(x)$. This gives exactly the three-list relations of
Lemma~\ref{U4:lem:network}. Its alphabet requirement holds. For
example the term at $a$ is $D$ times a within-class difference
of $B_a$ minus a short integer combination of such differences,
since the tag was fixed within each class. Remark~\ref{U4:rem:words}
and the bit bounds thus give $\log(2T)\le Q^{O(1)}$.
In particular, off the exceptional pairs,
\[
       U_a\left(D b'_a(x)-\sum_i c_i(x)b'_a(x_i)\right)
\]
belongs to a fixed short integral box for every $x$.

Divide by $D$ and restore the class values. On each such pair,
$B_a$ is a linear map of $f_j$ plus an error in one fixed short
rational box and a tag taking at most $K^{O(1)}$ values. Choose one $j$
occurring on popular pairs and one witnessing partner for each
occurring $a$. We have proved that for a popular $S\subset H$,
\begin{equation}\label{U4:eq:oneinput}
 B_a(x)=P_a T(x)+w_a(x)+u_a(x)\quad(a\in S),\qquad
 w_a(x)\in[W],\quad |\im u_a|\le\poly ,
\end{equation}
where $T=f_j$ has short length $d$, short integer entries and a
small-doubling image $\mathcal T=T(H)$. The linear maps $P_a$
have arbitrary output columns in $V$. Here $T$ denotes the common map, no longer a cardinality.
Across all these rows the columns of the $P_a$ lie in one bounded
alphabet. Indeed the adjugate calculation expresses each column
as a short rational combination of the within-class differences
of $B_a$. We regard $T$ as a map into the rational coordinate space. If the same value of $T$ occurs
at several points, one witness from that fibre suffices for any
assertion about a linear map on $\mathcal T$.

\subsection{Comparing three inputs with the same total}
The comparison of two representations and the removal of partner
dependence have precedents for matrix defects in
\cite[Lemmas 6.2, 7.1 and 7.2]{GP} and
\cite[Appendix A]{Arisan}. Here the input and output spaces play
different roles. We compare triples so that even after fixing the
total we retain two free inputs. We first make a high-probability
selection for output coefficients, and only later impose the
sparse restrictions needed for the input spaces.

Call a subspace $A$ of the dual of $\Q^d$ inexpensive if it admits
a short basis and $|A\mathcal T|\le\poly$. A sum of constantly many
such spaces is inexpensive. If $D:\Q^d\to V$ takes $\mathcal T$
into $[W]$ plus a small set, choose a tag at each point. The
annihilator $A_D$ of the span of within-tag differences is
inexpensive. Moreover $D$ sends all short vectors in $A_D^\perp$
to $[W]$ after a short enlargement of the coefficient bounds.
Indeed choose a basis from those differences and express the
vectors on this basis by minors. We call $A_D$ a control for $D$.
We can fix this choice from $D$ and the fixed data alone.

For a pair of observations indexed by a sparse subset of a product
we have Theorem~\ref{U4:thm:intersection}. On the output side, we
will arrange to use the following simpler fact about independent
lists. Let $L,L'$
be independent random lists of length at most $d$ and let $W$
be fixed. Except with probability $1/10$, all the equalities
\[
                     Lu=L'v+Ww
\]
with coefficients subject to any prescribed short bounds have their
common values in one fixed short box $[U,W]$. To prove this, take
$m=20(d+1)$ independent anchors with the law of $L$ and one test
copy. For fixed $L'$ associate to each of the $m+1$ lists the span
of its possible vectors $v$ in the equalities. At most $d$ of these
spaces can have a direction outside the sum of the others. By
exchangeability the test space lies in the sum of the anchor spaces
except with probability $d/(m+1)$. Pick a basis of actual witness
vectors $v$ from the anchors. Cramer's rule in this basis and
substitution in the equalities put the common values on the
anchor lists and $W$. Fix the anchors by averaging. This argument
works with arbitrary linear dependencies in $V$.

We now complete the proof of Proposition~\ref{U4:prop:rows}. The
index in \eqref{U4:eq:rowdefect} is particularly useful because it
is an equality of functions. On $S^3$ freeze the four indices
\begin{equation}\label{U4:eq:fourindices}
            j(a,b),\quad j(a,c),\quad j(b,c),\quad j(a+b,c)
\end{equation}
on a popular set $\mathcal E$ of triples. For each represented
total $s$ fix one triple from $\mathcal E$ of this total and write
$N_s$ for its sum of three $P$ maps. Put
\[
          F_{abc}=P_a+P_b+P_c-N_s,\qquad s=a+b+c.
\]
Every difference of these three-term sums at the same total takes
$\mathcal T$ into $[W]$ plus a small set. Indeed the first and last
indices of \eqref{U4:eq:fourindices} give cancellation of $B_s$ and
the two indexed functions, and we use \eqref{U4:eq:oneinput} on
the six terms. Enlarge $[W]$ by a fixed number of copies here and
below.

Let $m_s$ count triples of $\mathcal E$ of total $s$. Choose $s$
with weights proportional to $m_s^2$ and then two independent
triples of that total in $\mathcal E$. Apply the independent list
fact to the columns of $F=F_{abc}$ and $F'=F_{a'b'c'}$
conditionally on $s$, obtaining a short list $U_s$ including $W$.
On at least $9/10$ of the pairs we have
\begin{equation}\label{U4:eq:tworeps}
                    (F-F')z\in[W]\ \Longrightarrow\ Fz\in[U_s]
\end{equation}
for all the tested short vectors $z$. The height for this test
will be specified below.

There are at least $|\mathcal E|^2/N$ pairs of triples before
this last test. Fix shifts $t_1=a'-a,t_2=b'-b,t_3=c'-c$,
which have sum zero, to retain at least
$0.9|\mathcal E|^2/N^3$ good triples. Among these freeze
$j(a,t_1),j(b,t_2),j(c,t_3)$ on a popular subfamily. Fix an
anchor $(a_0,b_0,c_0)$ there. The map $F-F'$ is the sum of its
value at the anchor and the three unary maps of the form
\[
                  P_a-P_{a+t_1}-P_{a_0}+P_{a_0+t_1}.
\]
Each unary map takes $\mathcal T$ into $[W]$ plus a small set,
since in \eqref{U4:eq:rowdefect} the term $B_{t_1}$ and the fixed
indexed function cancel. The shifts need not lie in $S$.
Take controls $A^1_a,A^2_b,A^3_c$ of these maps and add the
control for the anchor difference to $A^1_a$ for every $a$.
Extend controls by zero outside the used labels if necessary.

It follows from \eqref{U4:eq:tworeps} that $F$ sends short vectors
annihilating $A^1_a+A^2_b+A^3_c$ into $[U_s]$. More precisely,
stack the three basis matrices into $C$ and choose a short section
$B$ with $CBC=C$. Test just the columns of $1-BC$ in
\eqref{U4:eq:tworeps}. The bounds on these columns and on the $W$
representations follow from a fixed number of linear solves on
differences of points of $\mathcal T$ and the original box bounds.
Consequently these test bounds could be set before choosing any
anchors or shifts. Split $FBC$ by the three blocks. We have on
a popular event in $H^3$
\begin{equation}\label{U4:eq:splitthree}
                  F_{abc}=J^1_{abc}+J^2_{abc}+J^3_{abc}+R_{abc},
\end{equation}
where each $J^i$ factors through the indicated single-label
observation and $R_{abc}$ maps short inputs to $[U_s]$. No height
estimate on the output columns of the $J^i$ is asserted.

\subsection{Removing dependence on the partners}
We will change each $J^i$ so it depends only on its label and $s$.
Inductively keep the event popular and allow the estimate for
$R_{abc}$ only on the annihilator of a common inexpensive space
$A_0$, initially zero. The three individual controls stay fixed.

For the first role take $a,b,c,b'$ independent uniform in $H$
and $c'=b+c-b'$. Requiring both $(a,b,c)$ and $(a,b',c')$ in the
current event costs at most squaring its density, by conditioning
on $(a,b+c)$ and applying Cauchy--Schwarz. We have
\[
              F_{abc}-F_{ab'c'}=P_b+P_c-P_{b'}-P_{c'} .
\]
The fixed third index in \eqref{U4:eq:fourindices} ensures that
this map takes $\mathcal T$ to $[W]$ plus a small set. Choose a
control $D(b,c,b')$ as a function of the partners alone, padding
by zero on unused triples of partners. Set
\[
 A=A^1_a,\qquad
 B=A_0+A^2_b+A^3_c+A^2_{b'}+A^3_{c'}+D(b,c,b').
\]
These inexpensive spaces depend on independent indices in the
original product experiment. Theorem~\ref{U4:thm:intersection} gives
a fixed inexpensive space $A_*$ containing $A\cap B$ on a popular
subevent. Adjoin $A_0$ to $A_*$.

For short $z\in A_*^\perp$, write $z=u+v$ with $u\in A^\perp$,
$v\in B^\perp$, using $(A\cap B)^\perp=A^\perp+B^\perp$ and
short linear solves. The difference $J^1_{abc}-J^1_{ab'c'}$
vanishes on $u$. On $v$ use the difference of the two identities
\eqref{U4:eq:splitthree}. The partner terms vanish there, the
difference of the $F$ terms has its output on $[W]$, and the
old remainder terms both lie on $[U_s]$ since $A_0\subseteq B$.
Thus this change of first term is admissible in the new remainder.

Choose one $b'_l$ for each $l=b+c$, with $c'_l=l-b'_l$,
by first choosing them uniformly and then averaging. A popular
set of triples still satisfies the subevent with these partners.
On this set replace $J^1_{abc}$ by
$J^1_{a,b'_{s-a},c'_{s-a}}$. This depends only on $a,s$,
and still factors through $A^1_a$. Use $A_*$ as the new common
space. Do the same for the second and third roles, respectively
using the partner pairs $(a,c)$ and $(a,b)$ in their indicated
order in \eqref{U4:eq:fourindices}. Previously chosen terms keep
their individual controls even though their readouts depend on
the total. All these are a fixed number of restrictions and solves.

\subsection{One total}
Fix $s$ supporting at least $\beta N^2$ final triples, where
$\beta$ is popular. Let $R$ be a short projection onto the final
common annihilator. The three functions of one label
\[
    (P_a-J^1_{a,s})R,\qquad (P_b-J^2_{b,s})R,\qquad
    (P_c-J^3_{c,s})R-N_sR
\]
have sum in a fixed rational box of matrices on these triples.
Indeed each column is on the same $U_s$ list, so use its copies
in the $d$ column positions. The box is finite and symmetric. Give
its elements unit cost in the word pseudometric, allowing infinite
distances between different cosets of the generated subgroup.
To apply Corollary~\ref{U4:cor:mixed}, note that the first map
has bounded alphabet. The original $J^1$ is a sum of six signed
$P$ matrices composed with short rational matrices.
Eliminating the partners only selects previously constructed
$J^1$ matrices. The projection $R$ is short as well. Thus the
image has logarithmic cardinality at most $Q^{O(1)}$, even though
the output columns are unrestricted. By the corollary, the first
map is in one short rational box on a popular set of $a$.
Adjoin a base point to the
signed span generators. The error uses only $Q^{O(1)}$ copies of the
original matrix box, still of short logarithmic height.

Evaluate this conclusion on $\mathcal T$ and include all columns
of the matrix generators in a single list. The omitted terms
$J^1_{a,s}T$ and $(P_a-J^1_{a,s})(1-R)T$ each have small image,
by their individual and common controls respectively. Restoring
\eqref{U4:eq:oneinput} proves Proposition~\ref{U4:prop:rows}.

\section{Cubes with a bounded number of labels}\label{U4:sec:bounded}

In this section $H$ is an arbitrary finite abelian group of order
$N$ and $K\ge2$. The sizes of the actual outputs are unrestricted.
The cost in density will be independent of the number of different
outputs, the size of the group and the number of generators of
any allowed error progression.

\subsection{A common denominator}
We use the following elementary consequence of the geometry of
a three-cube in an arbitrary finite abelian group.

\begin{lemma}\label{U4:lem:seven}
Give every point at each vertex position a list of at most $l$
symbols, $l\ge1$. Suppose on an event of cube density $\Delta>0$
every symbol at the base occurs at one of the other seven positions.
There is a fixed list of at most $l(14l)^5$ symbols containing the
base list on a subevent of density at least $\Delta^{10}/2$.
\end{lemma}
\begin{proof}
Denote the vertices by $X_i$, $i\in\{0,1\}^3$. If $A_i$ have
densities $p_i$, then
\[
                \PP(X_i\in A_i\ \forall i)
                  \le p_0\prod_{i\ne0}p_i^{3/7}.
\]
Indeed the base and any three independent nonzero indices over
$\mathbf F_2$ give independent uniform points. Their three by
three determinant is odd and has absolute value at most two
by bordering with ones, converting to signs and applying Hadamard.
Thus it is a unit over the integers. Take the geometric mean over
all such triples.

Maximize the mass $q$ of the given event restricted to these
sets, divided by $p_0^{9/10}\prod_{i\ne0}p_i^{3/10}$, over nonempty
sets. This ratio is at least $\Delta$ and at most $q^{1/10}$.
In the conditional law on the maximizing event, the probability
of any two further restrictions on the base and position $i$
is at most $a^{9/10}b^{3/10}$, where $a,b$ are their uniform
relative densities in $A_0,A_i$. This follows by comparison with
the smaller sets in the maximization.

Write $a_v,b_{iv}$ for these relative densities for inclusion of
symbol $v$ in the respective lists. Each family sums to at most
$l$. Keep all symbols with $a_v\ge\theta=(14l)^{-5}$. The chance
that the base includes any other symbol is at most
\[
 \sum_{i\ne0}\sum_{a_v<\theta} a_v^{9/10} b_{iv}^{3/10}
   \le 7\theta^{1/5}l=\tfrac12
\]
by H\"older. The cardinality and density claims follow.
\end{proof}

Here is the use of the lemma. Suppose that at each position $i$
a label value has an expression $U w_i(X_i)$ on a fixed list $U$,
with short rational coefficients. On an event of popular density
suppose its alternating sum is given by $Uc$, with short integer
coefficients allowed to depend on the cube. These bounds may use
any common size parameter $Q\ge2+\log K$. Kill the rational span
of all
\[
                   \sum_i (-1)^{|i|} w_i(X_i)-c
\]
on this event by an integer matrix $\pi$ with precisely that
kernel. It has short height, by clearing the at most eight
denominators per relation separately, selecting a basis of the
resulting vectors and using a pivot minor. We have $U=U'\pi$.
The alternating sum of the $\pi w_i$ is integral. Give each point
the list of \emph{all prime powers} dividing the least common
denominator of its vector $\pi w_i$, with empty lists where the
description is undefined. Each list length is at most the
logarithmic denominator bound. Each base symbol must occur at
another position, by considering a coordinate with the maximal
power of that prime in its denominator. By Lemma~\ref{U4:lem:seven}
one fixed list of short length suffices for the base on a popular
event. Its least common multiple $D$ has short bit length. The
list $U'/D$ gives an integral box for all these base labels.
The density of the base set is at least that of the event.

\subsection{Exact cubes with a bounded image}
\begin{proposition}\label{U4:prop:exact}
Let $H$ be finite abelian of order $N$ and $q:A\to V$ take values
in a rational vector space. Suppose $|\im q|\le M$.
If at least $N^4/K$ internal three-cubes
have $\partial^3 q=0$, then on a subset of $A$ of size at least
$N/K^C$ the values lie in an integral box of rank and logarithmic
side length at most $(2+\log(MK))^C$.
\end{proposition}
\begin{proof}
Apply Propositions~\ref{U4:prop:hierarchy} and \ref{U4:prop:rows}.
Let $A_0$ be the popular set of agreement of $q,g$ and $S$ the
popular set of rows with common rational box $[W]$. For every
$z\in A_0$ and $h\in S$, writing $x=z-h$, we have
\[
 q(z)-g(x)\in F_{i(h,x)}(x)+c_{h,l(h,x)}+[W].
\]
Here we have enumerated a small set of constants for each row by
a common small index range. Fix $i,l$ on a popular set of pairs.
This puts us in Corollary~\ref{U4:cor:mixed} with three arguments
$z,-h,-x$ of sum zero, using the word metric of $[W]$.
Consequently $q$ takes values in a single short rational box on a
popular $A_1\subset A_0$. We insisted on $z\in A_0$ before any
selection of pairs.

The fraction of cubes internal to $A_1$ is at least its density
to the eighth power by repeated Cauchy--Schwarz. On them use
\eqref{U4:eq:palette} and freeze the four functions and the constant
on a popular event. Each function has an individual integral box
plus small tags by Section~\ref{U4:sec:arithmetic}. Freeze those four
tags as well. We have obtained one integral box containing the
alternating sum, by adjoining the constant contribution. Combine
its generators with the preceding rational list, and use the
common denominator argument. The use of \eqref{U4:eq:palette} on all
cubes avoids any assumption about the initial exact cubes surviving
passage to $A_1$.
\end{proof}

\subsection{One scalar observation}
By an integral box of rank $d$ and side $B\ge1$ in a rational vector
space we mean $\mathcal P=P([-B,B]^d\cap\Z^d)$ on a list $P$.
No uniqueness is assumed.

\begin{proposition}\label{U4:prop:boxerror}
Proposition~\ref{U4:prop:exact} holds with
$\partial^3q\in\mathcal P$ in place of $\partial^3q=0$,
with rank and log side at most $(2+d+\log(2BMK))^C$.
The retention exponent is still absolute.
\end{proposition}
\begin{proof}
For $d=0$ use Proposition~\ref{U4:prop:exact}. Take $d\ge1$ and
suppose $N>56K$, since otherwise a point suffices. Put
$K'=(C_0 K)^8$ for a sufficiently large absolute $C_0$.
Fix bounds $r,T\ge2$ for the rank and side in
Proposition~\ref{U4:prop:exact} at $K'$ with image size at most
$247M$. These are independent of all numerical labels to come. Set
$B_*=(10rT)^{3r}$. Let $\mathcal R$ consist of all integer
combinations of at most $r+1$ output values with coefficient
magnitudes at most $B_*$. Then $\log(2|\mathcal R|)$ is polynomial
in $\log(2MK)$, by counting choices among the $M$ actual values. Choose an integer
\[
            Q=\left\lceil 10^6|\mathcal R|(r+1) B_*\right\rceil .
\]

There exists a character $\chi$ of the discrete group generated by
the labels and the $P_i$ with
\begin{align}
 \|\chi(P_i)\|_{\T}&\le (10dBQ)^{-1},\label{U4:eq:smallP}\\
 v\in\mathcal R,\quad\|\chi(v)\|_{\T}
     &\le 10(r+1)B_*/Q
   \ \Longrightarrow\
       mv\in P([-l,l]^d\cap\Z^d)\ \text{for some }1\le m\le Q ,
       \label{U4:eq:smallv}
\end{align}
where $\log(2l)$ is polynomial in $2+d+\log(2BMK)$.
The first test is empty for $d=0$. Sample on the compact dual with
density proportional to $\prod_i\cos^{2l}(\pi\chi(P_i))$ relative
to Haar measure. All Fourier coefficients before and after
removing any one factor are nonnegative. The constant coefficient
of the removed factor is at least $1/(2l+1)$, so its removal
increases the integral by a factor at most $2l+1$. The bound
$\cos^{2l}(\pi t)\le\exp(-4l\|t\|_{\T}^2)$ shows that
\eqref{U4:eq:smallP} holds except with probability less than $1/4$
for $l$ a sufficiently large constant times $(1+dBQ)^4$,
rounded up.

For $v$ failing the conclusion of \eqref{U4:eq:smallv}, the first
$Q$ nonconstant Fourier coefficients of the law of $\chi(v)$
vanish, by the frequency support of the density. Thus each
translate of the Fej\'er kernel of order $Q$ has expectation one.
Since $\frac1Q|\sum_{j=0}^{Q-1}e(jt)|^2\ge Q/4$ when
$\|t\|_{\T}\le1/(4Q)$, the probability of the arc in
\eqref{U4:eq:smallv} is at most $400(r+1)B_*/Q$. A union bound
proves the assertion.

Independently at each input choose uniform integers $u\in[-9,9]$
and $j\in[-6,6]$ and put
\[
                 f(x)=\lfloor Q\{\chi(q(x))\}\rfloor+u+jQ ,
\]
where braces denote the representative in $[0,1)$.
There are at most $19\cdot13M=247M$ values of $f$,
regardless of $Q$. On any successful cube with distinct vertices the alternating sum
of the floors is within nine of a multiple of $Q$, by
\eqref{U4:eq:smallP}. The multiplier has absolute value at most five.
Prescribe zero corrections on seven vertices and suitable
corrections on the eighth. With absolute positive probability
the new sum vanishes over the integers. Repetitions cost at most
$28/N$ in cube density. Fix the rounding so a popular fraction,
at least $c/K$, satisfy both tests.

We need descriptions at all eight vertices simultaneously.
While at least half these cubes have a vertex in the unmodelled
remainder $R\subset A$, fix a position accounting for at least
a sixteenth of the original count. The mixed count of all exact
$f$ cubes restricted to $R$ there and $A$ elsewhere, in ambient
density, is at least $c/(16K)$. Write the zero test by integrating
$e(\theta\partial^3 f)$ over $\T$. Gowers--Cauchy--Schwarz
bounds the absolute integrand after cube averaging by
$\|\ind_R e(\theta f)\|_{U^3}$, the other seven norms being at
most one. Jensen and integration therefore give density at least
$(c/(16K))^8$ for exact $f$ cubes entirely in $R$.
Take $C_0\ge16/c$ and apply Proposition~\ref{U4:prop:exact} on $R$.
Remove its model set and continue. Each step removes a popular
fraction of the ambient group, so there are at most $K^{O(1)}$
steps. Fix one tuple of eight model indices on a popular family
of the original simultaneous cubes.

In each of these models choose an integral coefficient vector
per $f(x)$ and select from the vectors a basis of their span.
By a common nonzero minor, for the corresponding anchors $x_i$
we have
\[
 D f(x)=\sum_{i=1}^{r'} n_i(x)f(x_i),\quad
 r'\le r,\quad 1\le D\le B_*,\quad |n_i(x)|\le B_*.
\]
Here $D,n_i(x)$ are integral, with $D=1$ in rank zero.
The corresponding linear combination
$v=D q(x)-\sum_i n_i(x)q(x_i)$ belongs to $\mathcal R$
and passes the premise of \eqref{U4:eq:smallv}, because
$\|f(x)/Q-\chi(q(x))\|_{\T}\le10/Q$.
Consequently $q(x)$ is on the list of the anchors and $P$
with short rational coefficients of denominator at most $QB_*$.
Combine the eight lists. On the retained cubes the original test
gives the required integral expression for the alternating sum.
The common denominator argument applies, proving the proposition.
\end{proof}

\subsection{The rank of the box}
The preceding proof bounds both rank and logarithmic side by a
polynomial in the logarithmic parameters. We now remove the number
of labels from the rank bound altogether.

\begin{theorem}\label{U4:thm:bounded}
Let $K\ge2$, let $H$ be any finite abelian group, and let
$q:A\to V$ on $A\subset H$ take at most $M$ values in a rational
vector space. Suppose at least $|H|^4/K$ internal three-cubes
have $\partial^3q\in\mathcal P$, an integral box of rank $d$
and side $B\ge1$. On a subset of $A$ of size at least $|H|/K^C$
the values then lie in an integral box of rank and logarithmic
side respectively at most
\[
          d+C\log^2(2K),\qquad (2+d+\log(2BMK))^C .
\]
The constant $C$ is absolute. The order of the first bound when
$d=0$ is sharp, even on groups of prime order with integer labels.
\end{theorem}

Write $L=\log(2K)$. We use two rank reductions. Each starts with
a short representation already proved. We impose only the relations
needed in that representation before choosing a smaller basis.
Choosing a basis directly in the target could introduce coefficients
of uncontrolled height.

\subsubsection*{Reducing the lists in metric compression}
Consider part 1 of Proposition~\ref{U4:prop:metric} with errors in the
word metric of a short rational box on a list $W$. Require the
integer radius to be at most $Q^{O(1)}$ in magnitude. The
applications here have radius zero or one before taking mixed
differences. We may use the zero list for exact equality.
Use the partition in Proposition~\ref{U4:prop:metric} on the retained
set. Within each class both pairs have the same horizontal
difference and their vertical differences differ by a sum of
$Q^{O(1)}$ elements of $[W]$, hence by an element of $[W]$ after
a short height enlargement. We have on this popular set $D$ a
representation
\[
                      F(x)=Z z_x+W w_x
\]
with short lists and coefficients, including one base value.
In this application $z_x$ is integral.

For two pairs of the same horizontal difference and class, put
$v=z_x-z_y-z_{x'}+z_{y'}$. Then $Zv$ has short coefficients on
$W$. Take a short integral matrix $\pi$ whose rational kernel is
the span of all these $v$. By using an actual basis of witnesses
and a minor, $Z$ sends every short vector in that kernel to $[W]$.
For the graph $\mathcal G=\{(x,\pi z_x):x\in D\}$ one has
$|\mathcal G-\mathcal G|\le\poly|\mathcal G|$, since the projected
difference is constant on each class.
Its vertical image $Y$ has $|Y+Y|\le\poly|Y|$. Indeed translating
a largest fibre over $Y$ by one representative for each value of
$Y+Y$ in $2\mathcal G$ gives disjoint translates in $3\mathcal G$,
and we use \cite[Theorem 5.3]{GT3}.

By the weak polynomial Freiman--Ruzsa theorem over the integers
\cite[Theorem 1.3]{GGMT}, $Y$ has a subset $Y_0$ of relative
size at least $\many$ and affine dimension $O(L)$. Taking a maximal disjoint
family of translates of $Y_0$ centred in $Y$ covers $Y$ by $\poly$
translates of $Y_0-Y_0$. Thus one such translate contains $\pi z_x$
on a popular set of \emph{inputs}. Take a linear basis from the
actual $\pi z_x$ there, of size $O(L)$. All coefficients in this
basis are short with one common denominator by a fixed minor.
Subtract the corresponding combination of the original $z_x$ and
apply the kernel observation. This leaves just $O(L)$ new generators
besides $W$. Absorb the common denominator into those new generators.
The same applies in Corollary~\ref{U4:cor:mixed}. For matrix outputs,
this reduction adds $O(L)$ matrices in total.

\subsubsection*{Reducing the lists in three-term relations}
We need a radial position argument. Related approximate isotropy
estimates for subspaces under an admissible-basis hypothesis are
given in \cite[Theorems 1.4 and 3.8]{DH}. This is also the
setting of geometric Brascamp--Lieb normalization for a star of
linear maps, as in \cite[Definition 5 and Theorem 14]{CI}.
We include a direct proof of the one-sided estimate.

Let $V_i\subseteq\mathbb R^n$ be finitely many subspaces, with
probability weights $p_i$. Suppose
\[
 \sum_i p_i\dim(V_i\cap U)\le \alpha\dim U
       \qquad(U\subseteq\mathbb R^n\text{ a subspace}).
\]
For every $\beta>\alpha$ there exists an invertible linear map $T$
such that for the orthogonal projections $P_i$ onto $TV_i$,
\begin{equation}\label{U4:eq:rank-radial}
       \sum_i p_i P_i\preceq\beta I_n .
\end{equation}
For $n=0$ the conclusion is automatic. Otherwise let $Q_i$ be the
matrix whose columns are an orthonormal basis of $V_i$, and minimize
\[
 \mathcal F(A)=\sum_i p_i\log\det(Q_i^\top A Q_i)-\beta\log\det A
\]
over positive definite symmetric matrices $A\preceq I$. Empty
determinants equal one. To prove existence, take a sequence with
smallest eigenvalue tending to zero. Pass to a subsequence on which
the ordered orthonormal eigenbases converge, with eigenvalues
$0<\lambda_1\le\cdots\le\lambda_n\le1$. Let $E_k$ be the span of
the first $k$ limiting eigenvectors, and express each $Q_i$ in the
limiting basis. Greedily take independent rows of this matrix in the
order $n,n-1,\ldots,1$, obtaining $J_i$. Since the rank of the
rows after $k$ is $\dim V_i-\dim(V_i\cap E_k)$, we have
$|J_i\cap[1,k]|=\dim(V_i\cap E_k)$. The corresponding square minor
is bounded away from zero along the subsequence. Cauchy--Binet gives
\[
 \log\det(Q_i^\top A Q_i)
 \ge \sum_{j\in J_i}\log\lambda_j-O(1)
\]
along it. Set $\lambda_{n+1}=1$. Summing and using the hypothesis
with the nonpositive weights $\log\lambda_k-\log\lambda_{k+1}$ yields
\[
 \mathcal F(A)\ge
 (\alpha-\beta)\sum_{k=1}^n\log\lambda_k-O(1)\longrightarrow+\infty .
\]
Hence a minimizer exists. For a unit vector $v$ vary the minimizer
to $A^{1/2}(I-\epsilon vv^\top)A^{1/2}$ with $\epsilon>0$. The
right derivative at zero, multiplied by $\ln 2$, is
$\beta-\sum_i p_i\|P_i v\|^2$ for the projections onto
$A^{1/2}V_i$. It is nonnegative, proving \eqref{U4:eq:rank-radial}.

\begin{lemma}\label{U4:lem:rank-triple}
If $(U_h)_{h\in H}$ are subspaces of a finite-dimensional real vector
space and $\dim U_h\le d$ with $d\ge1$, there is a single subspace
$W$ of dimension $O(d^2)$ such that for at least $99/100$ of
$(a,b)\in H^2$ the three spaces
\[
 \pi U_a,\qquad \pi U_b,\qquad \pi U_{a+b}
\]
form a direct sum in the quotient by $W$, where $\pi$ is the quotient
map. Repeated indices are counted as separate spaces.
\end{lemma}
\begin{proof}
Put $\alpha=1/(10^5d)$ and maximize
$\mathbb E_h\dim(U_h\cap W)-\alpha\dim W$ over subspaces $W$.
The objective has finite range and is nonnegative at the zero
subspace, so a maximizer exists with dimension at most $10^5d^2$.
For the quotient family, comparison with each subspace containing
$W$ gives exactly the hypothesis of \eqref{U4:eq:rank-radial}. Use that
estimate with $\beta=2\alpha$ in the quotient. Write $P_h$ for the
resulting projections. For independent uniform $a,b$,
\[
 \mathbb E\operatorname{tr}(P_aP_b)
 =\operatorname{tr}\big((\mathbb E P_h)^2\big)\le2\alpha d.
\]
The same bound holds for the other two pairs since $a,b,a+b$
are pairwise independent. By Markov's inequality, outside a set of
probability at most $3\cdot16\cdot2\alpha d<1/100$, all three traces
are below $1/16$. The cross operator norms are then below $1/4$
since $\|P_aP_b\|_{\rm HS}^2=\operatorname{tr}(P_aP_b)$.
For vectors $v_i$ in the three spaces, the absolute inner products
of different vectors are bounded by $\|v_i\|\|v_j\|/4$, whence
$\|\sum_i v_i\|^2\ge\frac12\sum_i\|v_i\|^2$. This proves directness,
which is unchanged on undoing the invertible map.
\end{proof}

Apply Lemma~\ref{U4:lem:network}, using $d_0$ for the length of each
input list. For each term $U_x c$ still occurring after its
exceptional pairs are removed, fix a short integral vector $z_{x,c}$
on the preliminary common list $Z$, so that $U_x c=Zz_{x,c}$.
At each $x$ choose a basis from the occurring $c$'s. Impose two kinds of relations on the vectors $z$.
\begin{itemize}
\item the expressions of all $c$'s in their respective local bases,
using the same coefficients on the corresponding $z$'s,
\item the signed three-term relations on all the retained pairs.
\end{itemize}
Both sets of relations are short, the first by minors on the
$c$'s. Their vectors lie in $\ker Z$. Take a short integer matrix
$\pi$ killing precisely their rational span and write $Z=Z'\pi$.
At $x$ the real span of the $\pi z_{x,c}$ has dimension at most
$d_0$, by the first relations.

By Lemma~\ref{U4:lem:rank-triple}, outside another $N^2/100$ pairs
the three spans are in direct sum modulo one subspace of dimension
$O(1+d_0^2)$. By the second set of relations the three projected terms
sum to zero in the quotient. Hence each vector $\pi z_{x,c}$
appearing on such a pair lies in this subspace. Choose a basis from all these integral
vectors. Their real and rational ranks coincide. A single minor
gives short integer numerators with a fixed short denominator.
Applying $Z'$ and incorporating the denominator into the new
generators now suffices. In particular the common list may have
length $O(1+d_0^2)$ if it need not consist of original columns.
The total exceptional fraction is less than $1/10$.

\begin{proof}[Proof of the upper bound in Theorem~\ref{U4:thm:bounded}]
Apply the metric reduction first to the individual coordinates
of Section~\ref{U4:sec:arithmetic} with no error list, and then use
the same covering by translates there. Each individual list now
has length $O(L)$. The subsequent projection imposing joint
defects can be taken to have no more output than input coordinates.
The three-term reduction therefore costs $O(L^2)$ generators.
In \eqref{U4:eq:tworeps} the independent lists add $O(L^2)$ further
generators at the chosen total, since there are $O(L)$ anchors
of $O(L)$ columns each. Removing the partners adds no output
generators.

At the one-total application of Corollary~\ref{U4:cor:mixed}, the
metric reduction adds $O(L)$ matrices, hence $O(L^2)$ columns.
The copies of the old list in the different matrix positions all
use the \emph{same} generators after evaluation on $\mathcal T$.
This proves Proposition~\ref{U4:prop:rows} with $O(L^2)$ generators.
In Proposition~\ref{U4:prop:exact} the next mixed return adds $O(L)$
generators. The four functions and the fixed constant add $O(L)$
more after their tags are frozen. The common-denominator projection
and rescaling do not increase the length. Finally the scalar
observation uses $K'=(C_0 K)^8$ and at most eight such lists,
with the original $d$ error generators included just once.
The shortness estimates are preserved throughout, since each
extra reduction uses a bounded number of rounds of short linear
solves. This proves the upper bound.
\end{proof}

\subsubsection*{Sharpness}
Let $n$ tend to infinity, put $b=2^{n^2}$, and take a prime
$b^n<p<2b^n$. In $C_p$ let $A$ consist of the integers in
$[0,b^n)$ all of whose $n$ base-$b$ digits are in $[0,b/4)$.
Write $u(x)$ for this vector of digits. Sums of two such integers
are less than $p$ and there are no digit carries. Thus all square
relations internal to $A$ hold digitwise, and on every internal
three-cube each digit is affine in the cube coordinates.
The vector $v(x)=(u_i(x)u_j(x))_{1\le i\le j\le n}$ therefore
has zero third difference there. This gives the hypothesis with
$K=(2\cdot4^n)^8$.

Put $r=n(n+1)/2$ and $D=2^{2^n}$. In some fixed order write the
coordinates as $v_0,\ldots,v_{r-1}$ and use the single integer
label $q(x)=\sum_{j=0}^{r-1}D^j v_j(x)$. It too has zero third
difference on every internal cube, and $\log(2MK)=O(n^3)$.
On any subset of $A$ of size at least $p/K^C$, for fixed $C$ and
sufficiently large $n$, the $v(x)$ span $\Q^r$. Otherwise a
nonzero polynomial of degree two would vanish on more than
$2/(b/4)$ of the digit grid, contrary to the elementary polynomial
zero bound.

Choose $r$ independent vectors from this set. If their integer
labels lay in a box of rank less than $r$ with logarithmic side
polynomial in $n$, a maximal minor of the coefficient matrix gives
a nonzero integral relation on these labels with coefficient bit
lengths polynomial in $n$. In this relation the absolute value
of the coefficient of each $D^j$, after substitution of the
digits, is below $D$ for large $n$. Successive reduction modulo $D$
forces every coefficient to vanish, contradicting independence.
This proves the sharpness assertion.

There is also a restriction on the side. Write $E$ for the retained
set of digit vectors. At least $|E|^n/2$ matrices with columns in $E$
are invertible for large $n$, by excluding one hyperplane at a time.
For a fixed value of $UU^\top$, row $i$ of an invertible $U$ has
prescribed inner products with the $i-1$ preceding independent rows.
It has at most $b^{n-i+1}$ choices by solving for pivot coordinates.
Hence the number of different Gram matrices is at least
$b^{n(n-1)/2}2^{-O_C(n^2)}$. Their upper triangles are sums of $n$
of our vectors, and the integer encoding preserves these sums since
$n b^2<D$. A box of rank $r'$ and side $T$ permits at most
$(2nT+1)^{r'}$ such sums. Thus, with $M$ the actual label count,
\[
                r'\log(2nT+1)\gg L\log M .
\]
In particular logarithmic side $\Omega(\log M/L)$ can be necessary
at rank $O(L^2)$.

\begin{corollary}\label{U4:cor:universal}
Let $A\subset H$ and let $\mathcal C$ be any family of at least
$|H|^4/K$ three-cubes in $A$. Colour $A$ with at most $M$ colours.
There is a set $A'\subseteq A$ of size at least $|H|/K^C$ and
a list of at most $C\log^2(2K)$ integer-valued functions on $A'$
of bit lengths at most $(2+\log(2MK))^C$ with the following
property. Every rational-valued function on $A$ constant on colour
classes with zero alternating sum on $\mathcal C$ restricts to a
linear combination of this same list.
\end{corollary}
\begin{proof}
Take one rational basis vector per colour and quotient by the
span of the alternating sums of these vectors on $\mathcal C$.
The resulting map satisfies Theorem~\ref{U4:thm:bounded} with no
error generators. Choose an integer representation of every
retained value on the resulting list. The coordinate functions
of these representations work simultaneously, since every
function in the question factors through a linear functional
on the quotient.
\end{proof}

\section{From approximate addition to character lifts}\label{U4:sec:linear}

From here on low and moderate bounds depend on $K$ alone.
We work on $H=C_{p^e}^j$, where $j\le4$, $e=1,2$ and $p$ is a
prime sufficiently large in terms of $K$. All lower thresholds
on $p$ are independent of the function and of its coefficients.
We shall be free to take $p$ arbitrarily large.

We record a construction used twice below. A character lift is
a real-valued function whose reduction modulo one is an additive
homomorphism to $\T$. We allow any real representatives satisfying
the stated bounds.

\subsection{Choosing short weighted differences}
Let $F:H\to V$ take values in a rational vector space with
translation invariant pseudometric satisfying $\|cx\|=\|x\|$
for nonzero rational $c$. Suppose above each difference the
values of $F(a)-F(b)$ are covered by $\poly$ balls of radius $r$.
Apply Proposition~\ref{U4:prop:metric}(2) with $s=9$ and
$J=1+\lceil\log D\rceil$, where $D$ is the product of the first
$\lceil C_0\log(2K)\rceil$ primes. By Bertrand's postulate $J$
is low. Take $p>D$. The selected set $S$ has density
$\alpha\ge K^{-C_1}$ for $C_1$ independent of $C_0$.
Choose the absolute $C_0$ so that the number $l$ of positive
divisors of $D$ exceeds $10/\alpha^2$, using this lower bound.

Each $t\in H$ has a representation
\begin{equation}\label{U4:eq:divisors}
         t=(a-b)/d-(c-e')/d',\qquad a,b,c,e'\in S,\quad d,d'\mid D .
\end{equation}
Indeed, for uniform independent $s,v\in H$, the $l$ points
$s+dv$ for $d\mid D$ are pairwise independent uniform, since
the difference of distinct divisors is a unit modulo $p^e$.
The number of hits on $S$ has mean $l\alpha$ and variance at most
$l\alpha$. The probability of no hit is at most $1/(l\alpha)$.
For every $v$ with no $dv$ in $S-S$, no hit occurs whenever
$s\in S$. Thus the fraction of such $v$ is at most
$1/(l\alpha^2)<1/2$. Taking differences gives \eqref{U4:eq:divisors}.

Take a maximal disjoint family of translates $t+S$. There are
$\poly$ of them and the sets $t+S-S$ cover $H$. For each such
$t$ fix \eqref{U4:eq:divisors} and put
\[
      T_t=(F(a)-F(b))/d-(F(c)-F(e'))/d'.
\]
Choose $h=t+u-v$ with $u,v\in S$ and set
\[
                   \bar F(h)=T_t+F(u)-F(v).
\]
Each of $\pm D\delta\bar F(a,b)$
is a balanced word of at most nine differences, with integer
weights bounded by $D$. By the choice of $S$, after dividing by $D$
we have
\begin{equation}\label{U4:eq:worddefect}
          \pm\delta\bar F(a,b)= n_{ab}P+E_{ab},
          \qquad \|E_{ab}\|\le Qr .
\end{equation}
Here we fix the sign throughout, $Q$ is low, the column $P$ has
length at most $Q$, and each entry is one selected word divided
by $D$. The rows $n_{ab}$ have entries in $\{-1,0,1\}$.
Each component of $P$ uses at most eighteen values of $F$.

\subsection{Making the coefficients a cocycle}
Associativity shows that every row
\[
       w=n_{ab}+n_{a+b,c}-n_{a,b+c}-n_{bc}
\]
satisfies $\|wP\|\le4Qr$. Let $L$ be their rational span.
By taking a basis of actual rows and using scalar invariance,
\begin{equation}\label{U4:eq:costkernel}
                  \|zP\|\le4Q^2r \qquad (z\in L).
\end{equation}
In particular this bound does not involve the height of $z$.

Choose a nonsingular pivot minor of a basis matrix of $L$ with
rows among the $w$'s. Call its absolute determinant $m$, with
$m=1$ in rank zero. Subtract from each $n_{ab}$ the vector of
$L$ agreeing in the pivot positions. Retain the other coordinates
and multiply by $m$ to get $\omega(a,b)$. This linear operation
has kernel $L$. Each new entry is, up to sign, the determinant of the pivot
minor bordered by $n_{ab}$ and the corresponding column.
The entries are thus moderate integers by the minor bound on
matrices with entries of size at most four. With $P'$
the corresponding sublist of $P$ divided by $m$, we obtain
\begin{align}
  \pm\delta\bar F(a,b)&=\omega(a,b)P'+E'_{ab},
   &\|E'_{ab}\|&\le (Q+4Q^2)r, \label{U4:eq:projectedword}\\
  \omega(a,b)+\omega(a+b,c)&=\omega(a,b+c)+\omega(b,c).
  \notag
\end{align}
Averaging the second identity over $c$ gives
\begin{equation}\label{U4:eq:primitive}
       \omega(a,b)=\psi(a)+\psi(b)-\psi(a+b),\qquad
       \psi(a)=\E_c\omega(a,c).
\end{equation}
The entries of $\psi$ are moderately bounded character lifts.
In particular $p^e\psi(a)$ is integral, regardless of the denominator
used in the average.

\begin{lemma}[Linear lifts]\label{U4:lem:lift}
If $F:H\to\R$ has at most $K$ additive defect values, then
\[
                         F(x)=A z(x)+t(x)
\]
where $z$ is a tuple of $O(\log(2K))$ moderately bounded character
lifts with $z(0)=0$, $A$ is a real linear functional and
$|\im t|\le K^C$. The joint vector $\delta z$ takes only
$K^{O(1)}$ values.
\end{lemma}
\begin{proof}
Use the discrete metric at radius zero. At fixed difference $a-b$,
the value of $F(a)-F(b)$ is determined by one additive defect.
In the construction above,
\[
 F(h)-\bar F(h)=F(t)-T_t+\delta F(h,v)-\delta F(t,u)
\]
has small range. Thus $\delta\bar F$ also has small range.
Choose the positive sign in \eqref{U4:eq:worddefect} and take the
signed representation as a function of the defect value.
Then $\omega$ has small joint range as well. Both error terms
are zero. The function $\bar F-\psi P'$ is additive, hence zero
since $H$ is finite. This already proves the conclusion with a
low number of coordinates.

For the sharper length, $Y=\psi(H)$ satisfies
$|Y+Y|\le K^{O(1)}|Y|$ since $\delta\psi=\omega$.
Apply \cite[Theorem 1.3]{GGMT} to $p^eY$ and cover by translates
of differences as in Section~\ref{U4:sec:bounded}. On a popular set
of inputs, $\psi$ lies in an affine subspace of dimension
$O(\log(2K))$. Select that many coordinates $z$ on which projection
of the subspace is injective. Then $F-Az$ takes only a small number
of values there for a suitable $A$, and has a small additive
defect set globally. It has a popular atom, so \eqref{U4:eq:atom}
bounds its range on all of $H$. Subtract $z(0)$, which is integral,
adjusting the tags.
\end{proof}

\section{Large images with a finite third-difference alphabet}
\label{U4:sec:alphabet}

We first bound the height of a rational span using only additive
relations of bounded length. This will let us work uniformly as
the prime grows.

\begin{lemma}\label{U4:lem:kernel}
Let $D\subset\Q^r$ be nonempty, with low $r$ and moderately bounded
absolute values. Suppose its reduction modulo $\Z^r$ lies in a
finite subgroup of order $J$ and meets at least $J/T$ classes for
moderate $T$. Its rational span has a basis of moderately bounded
integral vectors, independently of $J$.
\end{lemma}
\begin{proof}
Let $S$ be the set of residues and $G$ the group it generates.
Every member of $G$ is a sum of at most $m=\lceil3T\rceil$ signed
elements of $S$. Indeed, on a shortest path with steps in $S\cup(-S)$
the translates of $S$ at every third vertex are disjoint. Any
overlap would connect the corresponding vertices in at most two
steps. All translates lie in $G$, which has size at most $J$.

Let $L$ be the rational span of the signed sums of at most $3m$
members of $D$ having zero residue. These are moderately bounded
integer vectors. For each member of $G$, lift one of its short
representations to the corresponding signed sum in $D$. Modulo
$L$ this is well-defined and additive, by the length allowance
for comparing two or three representations. The resulting
homomorphism $G\to\Q^r/L$ vanishes. Considering the length-one
representations gives $D\subset L$. This proves the assertion.
\end{proof}

\begin{corollary}\label{U4:cor:weakrows}
Let $z:H\to p^{-e}\Z^r$ be a low list of moderately bounded
lifts whose reductions modulo one are characters. Suppose a real
linear combination $Az$ has an atom of reciprocal-moderate mass.
Then its image is in a low-rank integral box of moderate side
length, with no height dependence on the readout $A$.
\end{corollary}
\begin{proof}
Take differences of $z$ on the fibre from one fixed point of the
fibre. They satisfy the lemma with $J$ the size of the character
image, since every residue in that image has the same multiplicity
on $H$. Use a moderate integer matrix $\pi$ whose kernel is
their rational span. The character $\pi z\bmod1$ is constant on
the fibre and hence trivial, since each nontrivial character has
image size at least $p$. The readout factors through $\pi$ on
$\Q^r$, proving the claim.
\end{proof}

\begin{proposition}\label{U4:prop:alphabet}
Let $H=C_{p^e}^j$, $j=1,2$, $e=1,2$, with $p$ sufficiently large
in terms of $K$. If $q:H\to\R$ has at most $K$ third-difference
values, it is a real linear combination of a low number of
moderately bounded lifts of quadratic maps $H\to\T$ plus a
function of moderate range cardinality. Here quadratic means
that the third differences vanish, allowing lower degrees.
\end{proposition}

\begin{proof}
Subtract a constant so $q(0)=0$. Put
\[
            B(h,y)=q(h+y)-q(h)-q(y).
\]
Its additive defects in either variable belong to one common
set $\mathcal D$ of cardinality at most $K$, by expanding a cube
based at zero. Apply Lemma~\ref{U4:lem:lift} to every row, with uniform
bounds, to obtain
\[
             B(h,y)=A_h z_h(y)+t_h(y),
\]
where the $z_h$ are character lifts of lengths at most $r$ and
coordinate magnitudes at most $M_0$, for low $r$ and moderate
$M_0$, and $|\im t_h|\le\poly$. We use the small number of tags of each row below.

\subsection*{Detecting large directions with a single dilation}
Let $m\ge2$ be a polynomially bounded integer. We will specify
it after obtaining a tag bound independent of $m$. Consider
\[
                  C(h,y)=m B(h,y)-B(h,my).
\]
Its total range is moderate because binary doubling and addition express
each value as a sum of $O(\log(2m))$ multiples of elements of
$\mathcal D$ with coefficients of magnitude at most $m$.
In both arguments, all the partial additive defects of $C$
belong to $m\cdot\mathcal D-\mathcal D$, of size at most $K^2$
independently of $m$.

As a function on $H^2$, $C$ has a small alphabet of third
differences. Indeed in each joint difference split the translation
into a translation in the first argument and one in the second.
On expanding a third difference, each of the eight terms contains
two differences in the same argument, so it is a bounded signed
sum of partial additive defects. Equivalently the expansion of $C$
by its definition uses a bounded number of third differences of $q$.
For fixed first two directions the values of the second difference
as the base varies consequently number at most $K^{O(1)}$, by
subtracting the value at one fixed base. Two independent uniform
bases give a collision with popular probability. Thus a popular
fraction of all third differences of $C$ are exactly zero.

Theorem~\ref{U4:thm:bounded} on $H^2$ puts $C$ in a fixed integral box
on a popular set of pairs. The exponent in this proportion is
independent of $m$. On a popular set of rows this holds on a
popular set of columns. Covering each such column domain by the
difference-set argument of Section~\ref{U4:sec:arithmetic}, and using
the partial additive defect bound, gives on these rows
\[
              C(h,y)\in P[-M,M]^l_{\Z}+T_h\quad(y\in H)
\]
with $P$ a fixed list, $l$ low, $M$ moderate, and
$|T_h|\le K^{C_1}$.
Here $M$ includes the doubling of side length in taking differences.
The subscript $\Z$ denotes integer coefficient boxes. The exponent $C_1$ can be bounded before
choosing $m$.

Fix one such row. The vector
$u_y=m z_h(y)-z_h(my)$ is integral and moderately bounded.
Partition $y$ by the chosen tag in $T_h$ and by the two tags
$t_h(y),t_h(my)$. Let $W_h$ be the rational span of the differences
of $u$ within these cells. On a basis of actual differences the
readout $A_h$ takes values in $P[-2M,2M]^l_{\Z}$. Hence for a
short rational projection $Q_h$ with kernel $W_h$ we have
\[
                    A_h(1-Q_h)=P G_h
\]
for a rational matrix $G_h$ with moderate entries and a common
moderate denominator. Here projections and matrices are bounded
by minors on the integral differences.

Let $d_0$ be a moderate positive integer clearing the denominators
of $Q_h$ and put $Y=d_0Q_h z_h(H)$. The number of cells is at most $A=K^{C_2}$
for $C_2$ independent of $m$. Since $Q_h u_y$ is constant on
each cell,
\[
                    m\cdot Y\subseteq Y+U,\qquad |U|\le A .
\]
Now take $m=\lceil 2A\rceil$. The tuple $d_0Q_h z_h$ reduces
modulo one to a homomorphism. Its entries are bounded in magnitude
by a moderate $B_1$ independent of $p$. Iteration gives
\[
           Y\subseteq m^{-n}\cdot Y+\sum_{i=1}^n m^{-i}\cdot U .
\]
Each coordinate therefore lies in at most $A^n$ intervals of
length $2B_1/m^n$. If its character is nontrivial, its reduction
contains a uniform cyclic grid of order at least $p$. A single
interval of length $w$ covers at most a fraction $w+1/p$ of
that grid. Hence
\[
                    1\le 2B_1(A/m)^n + A^n/p .
\]
Choose the least $n$ with $2^n>8(B_1+1)$, then take $p>4A^n$.
The latter threshold is moderate and the inequality is impossible. Thus $Q_h z_h$ is moderately bounded rational with
a common moderate denominator.

Write $\gamma_h=G_h z_h$ and let $q_h$ be a moderate common
denominator of $G_h$. The reduction $q_h\gamma_h\bmod1$ is a
character tuple killed by $p^e$. Define
\[
          \beta_h=q_h^{-1}(q_h\gamma_h\bmod1)
\]
using the inverse modulo $p^e$. The difference
$\gamma_h-\{\beta_h\}$ has denominator dividing $q_h$ and
moderate magnitude. We conclude
\begin{equation}\label{U4:eq:betarow}
              B(h,y)=P\{\beta_h(y)\}+R_h(y),
                   \qquad |\im R_h|\text{ moderate}.
\end{equation}
The canonical representative $\{\ \}$ is taken coordinatewise in
$[0,1)$. All lower bounds on $p$ here are set after the bounds
depending on $K,m$, so no height estimate has used the magnitude
of a modular inverse.

Let $S$ be the good row set, of density $\alpha$. For every $h$
there are $s,s'\in S$ and $1\le n\le\lfloor 1/\alpha\rfloor$
with $nh=s-s'$, by overlap among $S+ih$,
$0\le i\le\lfloor 1/\alpha\rfloor$. Thus $nB(h,y)$ differs from
$B(s,y)-B(s',y)$ by a function of moderate range cardinality, using
$O(\log(2n))$ defects in a binary addition chain and one further
defect. Set $\beta_h=n^{-1}(\beta_s-\beta_{s'})$ in the character
group. Then $n\{\beta_h\}-\{\beta_s\}+\{\beta_{s'}\}$ is integral
and bounded by $n+2$ coordinatewise. This extends
\eqref{U4:eq:betarow} to all rows.

\subsection*{Making the coefficients bilinear and symmetric}
For each $h,k$ put $w=\{\beta_h\}+\{\beta_k\}-\{\beta_{h+k}\}$.
Then $Pw$ has moderate range, so on a fibre of reciprocal-moderate
density the differences of $w$ from one point belong to $\ker P$.
They satisfy Lemma~\ref{U4:lem:kernel}, since $w\bmod1$ is a
character. Thus their span has moderately bounded integral
generators, uniformly over all $h,k$.

Take the rational span in $\ker P$ of all integral vectors up to
that uniform bound. A basis can be chosen from these vectors.
Project away precisely that span by a moderate integral matrix
$\pi$. For all $h,k$ the tuple $\pi w\bmod1$ is constant on the
indicated large fibre, hence trivial. Thus $\pi\beta_h(y)$ is
bilinear in $h,y$. Factor $P=P'\pi$ over the rational coefficient
space, replacing $\pi\{\beta_h\}$ by $\{\pi\beta_h\}$ and absorbing
the moderately bounded integral carry in $R_h$. Relabel, so $\beta$
in \eqref{U4:eq:betarow} is bilinear.

Since $B$ is symmetric, enumerate the possible $R_h(y)$ in row
$h$, using a moderate common index range. Colour $(h,y)$ by the
index for $R_h(y)$ in its row and that for $R_y(h)$ in its row.
Some colour has reciprocal-moderate density. By two applications
of Cauchy--Schwarz a reciprocal-moderate fraction of rectangles
$(h,h';y,y')$ have this colour throughout. On them the rectangular
difference of
\[
                         \{\beta(h,y)\}-\{\beta(y,h)\}
\]
lies in $\ker P$, because its image under $P$ is the rectangular
difference of $R_y(h)-R_h(y)$ and the two terms cancel separately.
Modulo one this vector equals the skew bilinear map on $h-h',y-y'$.

For a reciprocal-moderate fraction of first differences $d=h-h'$,
the successful second differences $y-y'$ have reciprocal-moderate
density, by uniformity of both differences before restriction.
For each such $d$ take the set of bounded rational rectangle
vectors just obtained. Their residues all belong to the image of
the skew character at $d$, and they hit a reciprocal-moderate
fraction of that image. Apply Lemma~\ref{U4:lem:kernel} again and
make one more common projection as above. The projected skew
character vanishes for each of these $d$. By additivity in $d$
and the index lower bound $p$ for a proper subgroup, it vanishes
identically. Factor the readout and absorb the carries once more.
We have achieved a symmetric bilinear $\beta$, with a symmetric
remainder $R(h,y)=R_h(y)$ of moderate range per row.

\subsection*{A common remainder}
The partial additive defects of $R$ lie in a common moderate
alphabet, by \eqref{U4:eq:betarow} and the bounded integer carries.
Let $M_1$ bound the row cardinalities. Call a value frequent if it
occurs in at least $|H|/(4M_1)$ rows. There are at most $4M_1^2$
frequent values. For fixed $h$ and uniform $u$, the chance that
$R(h,u)$ is infrequent is at most $1/4$, since it belongs to a
list of length $M_1$ and each occurrence also puts it in row $u$.
For any $y$ therefore write $y=u+(y-u)$ with both summands giving
frequent values in row $h$. This proves that $R$ has moderate
total range.

Finally $L_0(x)=2q(x)-B(x,x)$ has small additive defect set by
expanding the two arguments of $B$ and using symmetry. Apply
Lemma~\ref{U4:lem:lift} to $L_0$. The diagonal of each coordinate of
$\beta$ is quadratic modulo one, and
$2q(x)=L_0(x)+P\{\beta(x,x)\}+R(x,x)$. This proves the proposition.
\end{proof}

\section{Compressing the variable terms}\label{U4:sec:strip}

\begin{definition}
A real nil-polynomial of degree at most two on $H$ is a function
$P(r(x))$, where $r(x)$ is a bounded choice of lift into a
degree-two group of a polynomial map $H\to G/\Gamma$, and $P$
is a real polynomial of weighted degree at most two in ordered
coordinates. The coefficients in $P$ are arbitrary. The choice
of lifts need not be continuous.
\end{definition}

\begin{theorem}\label{U4:thm:quadratic}
Let $H=C_p^j$, $j=1,2$, with $p$ a sufficiently large prime in
terms of $K$. Suppose $g_0:A\to\R$ on $A\subset H$ has at least
$|H|^4/K$ internal cubes with zero third difference. Then on a
popular subset of $A$ it agrees with a real nil-polynomial of
degree at most two, of low dimension, presentation height at most
one and moderate word norm of its lifts.
\end{theorem}

The polynomial agreement bound is also present in Manners
\cite[Theorem 1.3.3]{M}. The point here is the dimension and
the logarithmic bound on the lifts at this agreement level.
Applying Theorem~\ref{U4:thm:bounded} directly could give a lift bound
depending on $p$, since $g_0$ may have as many values as inputs.

\subsection{A common list for the row defects}
Apply Proposition~\ref{U4:prop:hierarchy} to $g_0$. On the group of
real functions on $H$ use the pseudonorm
\[
                         \|D\|=\log|\im D|.
\]
Subadditivity follows by taking the product of the two images,
and integer dilations are nonexpanding. By \eqref{U4:eq:rowdefect},
above each horizontal difference $a-b$ the values $B_a-B_b$ lie
in $K^{O(1)}$ balls of radius $O(\log(2K))$ centred at functions
of the form $B_{a-b}-F_i$.

Apply the construction of Section~\ref{U4:sec:linear} to the map
$h\mapsto B_h$ in this pseudometric. Scalar invariance holds since
nonzero rational scaling preserves the cardinality of the image.
We obtain $\bar B_h=T_t+B_u-B_v$ when $h=t+u-v$.
Each row has small additive defect set as a function of $x$,
since it is a fixed combination of at most six original rows.
By \eqref{U4:eq:rowdefect} at $h+v=t+u$, the difference
$B_h-\bar B_h$ belongs up to a function of small image to the
small list $B_t-T_t+F_i-F_{i'}$. It follows that
\begin{equation}\label{U4:eq:correctrow}
 d_hg(x)=\bar B_h(x)+G_{i(h,x)}(x)+u_h(x)
\end{equation}
with $\poly$ functions $G_i$, each with small additive defect set,
and $u_h$ of small image for each $h$.

Use the negative sign in \eqref{U4:eq:projectedword}, calling
the resulting list $P$ and the error $E_{ab}$. Thus
\begin{equation}\label{U4:eq:correctdefect}
              \bar B_{a+b}-\bar B_a-\bar B_b =
                 \omega(a,b)P+E_{ab},\qquad |\im E_{ab}|\text{ moderate}.
\end{equation}
Each entry of $P$ is a fixed scaled combination of at most eighteen
rows $B_v$. It has small additive defect set. The coefficient row
$\omega$ is integral, has low length and moderate magnitude, and
satisfies the exact identity \eqref{U4:eq:primitive}.

\subsection{A function chosen at each vertex}
Choose $\epsilon=10^{-6}$ independently of $K$. Use
$d_{a+b}g(x)=d_ag(x+b)+d_bg(x)$ with
\eqref{U4:eq:correctrow} and \eqref{U4:eq:correctdefect}.
For fixed $a,b$, the function
\[
           G_{i(a+b,x)}-G_{i(a,x+b)}-G_{i(b,x)}+\omega(a,b)P
\]
evaluated at $x$ belongs to a moderate set depending on $a,b$.
Here the translated rows have been expanded by their additive
defects. Discard those index triples occurring on less than
$\epsilon$ divided by the number of possible triples as a fraction
of $x$. For each remaining choice the fixed function has an atom
of reciprocal-moderate mass. Its additive defect set has moderate
size. Thus \eqref{U4:eq:atom} bounds its full range by a moderate
quantity. There are only moderately many combinations of indices
and coefficient rows $\omega(a,b)$. Take the union of the ranges
over the combinations that survive for at least one pair. This
union has moderate size. In particular on a successful triple the same fixed
function can now be evaluated at any argument.

Use $x_0$ as the base argument in that calculation and put
$b=x-x_0$. By averaging fix $x_0$ with success on at least
$1-\epsilon$ of the pairs $(x,a)$. Set
\[
 W(x)=G_{i(x-x_0,x_0)},\qquad g'(x)=g(x)-W(x)(x).
\]
For these pairs $G_{i(a,x)}=W(x+a)-W(x)+\omega(a,x-x_0)P$
as functions up to errors in the common moderate set. Evaluate
at $x$ and expand $W(x+a)(x+a)$ by its additive defect.
We obtain
\begin{equation}\label{U4:eq:derivativeapprox}
         d_a g'(x)=\bar B_a(x)+\omega(a,x-x_0)P(x)+v_a(x)
\end{equation}
with a moderate number of possible values of $v_a(x)$ per fixed $a$.
In particular the term $W(x+a)(a)$ costs only the number of
choices of $W$.

Apply Lemma~\ref{U4:lem:lift} to the individual functions of $P$.
Their tags, multiplied by the possible coefficient rows, give
only moderately many values in total. Absorb these in $v_a$.
The remaining middle term in \eqref{U4:eq:derivativeapprox}
is a sum of a low number of expressions
\begin{equation}\label{U4:eq:onecomponent}
        \alpha\, w_a(x)Y(x),\qquad
        w_a(x)=\omega_i(a,x-x_0)=\psi_i(a)+X(x+a)-X(x),
\end{equation}
where $X(x)=\psi_i(-x_0)-\psi_i(x-x_0)$ and $\alpha\in\R$ is
unrestricted. Both $X$ and $Y$ are moderately bounded character
lifts vanishing at zero. In particular the entire multiplier
$w_a(x)$ is a moderately bounded integer.

\section{Integration and return to the original domain}
\label{U4:sec:realise}

We finish Theorem~\ref{U4:thm:quadratic}. We will integrate
\eqref{U4:eq:onecomponent} using the primitive already obtained
from associativity. As in \cite[\S\S3--4]{M}, we use an auxiliary
period to represent the resulting products.

\subsection{An auxiliary period}
Use $J=C_{p^2}^j$ and let $\rho:J\to H$ be reduction modulo $p$.
For a term \eqref{U4:eq:onecomponent} choose real linear representatives
$X_0(n)=a_X\cdot n/p$, $Y_0(n)=a_Y\cdot n/p$ on $\Z^j$ for the
two characters, with integral frequency vectors. On $J$ set
\[
                   Z(n)=\{Y_0(n)(X(\rho n)-X_0(n))\}.
\]
The second factor is integral. A shift by a multiple of $p^2$
changes each linear representative by a multiple of $p$, so
the product changes by an integer.

Take an affine integer lift of a cube of $J$, and let
$(x;a,b,c)$ denote its projection to $H$. Write
\[
              Y^*(i,j',k)=Y(x)+iY(a)+j'Y(b)+kY(c).
\]
At the vertices $Y_0$ and $Y^*$ agree modulo one. Thus the third
difference of $Z$ equals the third difference of $Y^* X$ modulo
one, since $Y^* X_0$ is quadratic on the integer cube.
Let $\Sigma$ denote the signed sum over $j',k\in\{0,1\}$, with
$u=x+j'b+kc$. Grouping the two faces in direction $a$ gives
\[
   \partial^3(Y^*X)=
        -\Sigma\big(w_a(u)Y^*(0,j',k)\big)-Y(a)\Sigma X(u+a).
\]
Indeed $w_a(u)$ differs from $X(u+a)-X(u)$ by the constant
$\psi_i(a)$ from \eqref{U4:eq:onecomponent}, and the alternating sum
of the affine function $Y^*(0,j',k)$ vanishes. Since $w_a$ is
integral, replacing $Y^*(0,j',k)$ by $Y(u)$ changes the result
by an integer. Also $\Sigma X(u+a)$ is integral. We conclude
\[
                  \partial^3 Z=-\Sigma(w_a(u)Y(u))+m_1+m_2Y(a)
\]
for moderately bounded integers $m_1,m_2$. To see the bound on
$m_1$, observe that the terms involving the potentially large
linear representatives have already disappeared. Only $Z,X,Y$
and $w_a$ enter the displayed formula.

Subtract the indicated real combination of the $Z$'s from
$g'\circ\rho$ and denote the result by $q$. For each fixed
projected step $a$, $\partial^3q$ belongs to a set $D_a$ of
moderate size whenever \eqref{U4:eq:derivativeapprox} holds at
the four points $u$. Indeed
$\partial^3 g'=-\Sigma d_a g'(u)$, so all products cancel.
The second difference of $\bar B_a$ is controlled by two additive
defects. The four $v_a$ terms have moderate range for this $a$,
as do the integer errors and multiples of $Y(a)$.
The real scalars in the linear combination do not affect these
counts.

For uniform cubes this argument fails with probability at most
$4\epsilon$, since each $(u,a)$ is uniform. The same bound holds
for $D_b$ by symmetry. Let $M$ bound all $|D_a|$ and keep the
values present in $D_b$ for at least $\epsilon/M$ of the choices
of $b$. There are at most $M^2/\epsilon$ such values. For fixed $a$,
the probability that $D_b$ contains any other member of $D_a$
is at most $\epsilon$, by independence of $a,b$. Thus off
$9\epsilon$ of the cubes of $J$ the third difference of $q$
lies in one moderate alphabet.

Apply the completion argument of Section~\ref{U4:sec:hierarchy}
with no variable functions, changing at most $900\epsilon$ of
the values. Apply Proposition~\ref{U4:prop:alphabet} to the corrected
function with the enlarged moderate alphabet size as its parameter.
All resulting dimensions are low and the lift bounds moderate in the
original parameter. The result for $g'\circ\rho$ is, up to a
function of moderate range, a fixed real combination of the $Z$'s
and moderately bounded lifts $Q$ of quadratic maps on $J$, outside
the exceptional set. Indeed $9\epsilon\le1/70000$ and
$900\epsilon<0.01$, so we have agreement on at least $0.99$ of $J$.

\subsection{Descending to the prime period}
Write $[x]$ for the componentwise representatives in $[0,p)$.
By averaging over the kernel fix a section $x\mapsto [x]+pl$
with the description valid on at least $0.99$ of $H$.
For clarity we give the group coordinates for this step.
Use groups with law
\[
      (s,t,z)(s',t',z')=(s+s',t+t',z+z'+t\cdot s'),
      \qquad s,t\in\R^m,\quad z\in\R,
\]
integer lattice and coordinates ordered as displayed. The horizontal
coordinates have weight one and the central coordinate weight two.
The presentation height is one. Affine horizontal and quadratic
central coordinates give polynomial orbits on $\Z^j$, descending
to $H$ if their cosets are $p$-periodic in each variable.

For $Z$ take $m=j+1$ and
\[
 s=(X_0(n+pl),n/p),\qquad
 t=(Y_0(n+pl),-a_XY_0(n+pl)),\qquad z=0.
\]
Under $n\mapsto n+pe_i$ the horizontal increments are integral and
$t\cdot(s(n+pe_i)-s(n))=0$, proving periodicity. At canonical
representatives replace $s_1$ by $X(n\bmod p)$, keep $n/p$
fixed and reduce $t$ modulo integers. By right multiplication
by a lattice element the central coordinate can then be taken
to be $Z(n+pl)$.

For $Q$ choose a real quadratic $q(n)$ lifting $Q(n+pl)\bmod1$
on $\Z^j$. Such a representative is obtained by matching the
constant second differences, the first differences at zero and
the value at zero in the binomial polynomial basis. Use $m=j$ and
\[
          s=n/p,\qquad t_i=q(n+pe_i)-q(n),\qquad z=q(n).
\]
Each increment of $t$ under a $p$-shift is $p^2$ times
the corresponding unit second difference. It is integral
by $p^2$-periodicity of the circle polynomial.
The central increment in direction $pe_i$ is exactly $t_i$.
This gives periodicity of the coset. Reduce $t$ and choose
$z=Q(n+pl)$ by right lattice multiplication. In both constructions
the selected lifts are moderately bounded. Product and linear
readout therefore give
\begin{equation}\label{U4:eq:majority}
               g'(x)=N(x)+q_*(x)
\end{equation}
on at least $0.99$ of $H$, for a nil-polynomial $N$ with the
stated parameters and $q_*$ of moderate range cardinality.

\subsection{A bound on the third differences of the model}
We record a property on \emph{all} cubes, including ones crossing
a period boundary. For any degree-two nil-polynomial $P(r(x))$
with these bounds, its third differences lie in one low-rank
integer box of moderate sides plus moderately bounded integer
combinations of a low list of scaled character lifts at the base
and the three steps.

Indeed, choose a coherent group lift $u_\omega$ of the quotient
cube, using a bounded fundamental representative in $\cg^3(G)$.
Such a representative is obtained by reducing in order the
coefficients on the upper faces of the cube, as in the coordinate
description of Section~\ref{U4:sec:samples}. Its vertex coordinates
are moderately bounded. Write $u_\omega=r(x_\omega)\gamma_\omega$
with $\gamma_\omega\in\Gamma$ of moderately bounded integral
coordinates by collection. The alternating sum of $P(u_\omega)$
vanishes. In ordered coordinates every term of
$P(r\gamma)-P(r)$ uses a positive-weight coordinate of $\gamma$,
leaving degree at most one in the weight-one coordinates of $r$.
The real coefficients can be collected in one low list of constants
as the degree is fixed. The weight-one coordinates of $r$ modulo
one are affine characters by the cube condition. Subtract their
values at zero and expand each at a vertex in terms of the base
and steps, with moderate integer carries. This proves the property.
It is preserved by translations of the argument and by sums
of a bounded number of such models.

\subsection{Returning to the prescribed domain}
Let $A_0$ be the original set of agreement of $g$ with $g_0$.
There is a fixed triple of directions such that for at least half
of $x\in A_0$ all seven other vertices satisfy \eqref{U4:eq:majority}.
Indeed for fixed $x$ each other vertex is uniform in random
directions. Solve \eqref{U4:eq:palette} for $g(x)$ there, substituting
\eqref{U4:eq:majority} and $g(v)=g'(v)+W(v)(v)$ at the other vertices.
On a popular subset $A_1\subseteq A_0$ freeze only the
$\poly$ choices in \eqref{U4:eq:palette} and the seven choices of $W$.
The values of $q_*$ remain variable.
Apply Lemma~\ref{U4:lem:lift} to the bounded number of fixed functions
that occur. Translated character lifts can be kept as lifts of
affine characters. We obtain
\[
                  g_0(x)=N_1(x)+q(x)\qquad(x\in A_1)
\]
where $q$ has moderate image cardinality and $N_1$ is a
nil-polynomial of the same type. Constants from the fixed directions
can be absorbed into its readout.

The proportion of cubes internal to $A_1$ is popular by
Cauchy--Schwarz. Freeze the indices and the constant in
\eqref{U4:eq:palette} on a popular set of these cubes. Apply
Lemma~\ref{U4:lem:lift} to the fixed functions, and freeze their small
tags as well. Subtract the preceding third-difference description
of $N_1$. On the resulting popular family,
\[
 \partial^3 q(x;h)\in
      \mathcal P+[Y(x),Y(h_1),Y(h_2),Y(h_3)]_{\Z}
\]
for one low-rank integral box of moderate sides (including fixed
constants) and a low list of scaled moderately bounded character
lifts $Y$. Assign to each retained cube one witnessing array of integer
coefficients, including the coefficients on $\mathcal P$, and
record also the actual value of $\partial^3q$. There are at most
$M_2$ such records for moderate $M_2$. If the retained density is
$\eta$, discard records with mass below $\eta/(2M_2)$, keeping at
least half the mass. For each remaining record, fixing any three
of the four arguments forces the value of the active row on the
fourth. The arguments were independent before restriction, so the
record mass is bounded by the largest atom of that row.
Apply Corollary~\ref{U4:cor:weakrows} to the readouts corresponding
to a basis chosen from the surviving integer rows on the scaled
lifts. Every other row is a combination of this basis by moderate
rationals with one common moderate denominator, by a single nonzero
minor.
Thus the alternating sums belong to one low-rank integral box of
moderate side length, after absorbing the common denominator into
the generators.

Apply Theorem~\ref{U4:thm:bounded} to $q$ on $A_1$. On a popular
subset its values are combinations of one low list with moderately
bounded integer coefficients. Such coefficients are lifts of the
zero map to circles, extended by zero off the subset. Add the
corresponding linear readout to $N_1$. This proves
Theorem~\ref{U4:thm:quadratic}.

\section{Large frequencies on a single graph}\label{U4:sec:freq}

Throughout this section $H=C_p$, $p>3$ is prime and $f$ is real
and $1$-bounded. We carry out the reduction of \cite[\S\S5.1--5.4]{M}
in the two cases $s=2,3$. Both cases may use a degree-three
target, since we will need the lower-order conclusion only within
the fourth-norm argument.

\subsection{Extracting the frequencies}
For $a\in H^{s-1}$ put
$F_a(x)=\prod_{\omega\in\{0,1\}^{s-1}}f(x+\omega\cdot a)$.
Then $S_sf(a,y)=\E_x F_a(x)F_a(x+y)$. Its Fourier coefficients
in $y$ are
\[
   m(a,\xi)=|\widehat F_a(\xi)|^2,\qquad
   \sum_{\xi\in H}m(a,\xi)\le1 ,
\]
where $\widehat u(\xi)=\E_x u(x)e(-\xi x/p)$.

Suppose $U\subset H^{s-1}$ has density at least $\eta$ and for
every $a\in U$ a frequency $\xi(a)$ is specified with
$m(a,\xi(a))\ge\eta$. We first show that $\xi$ has zero
alternating sum on at least an $(\eta/2)^{O(1)}$ fraction of all
$s$-cubes, counting only cubes whose vertices are in $U$.

Here is the argument for prescribed choices of the frequencies,
as in \cite[Corollary 5.1.3]{M}. Put $d=s-1$. For $1$-bounded
$R:H^d\to\C$ and $g_\omega:H\to\C$ write
\[
 \mathcal A=\E_{a,x}R(a)
       \prod_{\omega\in\{0,1\}^d}g_\omega(x+\omega\cdot a).
\]
We claim $|\mathcal A|^{2^{2^d}}\le\|R\|_{U^s}$. Replace the
factor in slot $\theta$ by
\[
 g'_\theta(z)=
    \E_a\overline{R(a)}
     \prod_{\omega\ne\theta}
       \overline{g_\omega(z+(\omega-\theta)\cdot a)}.
\]
After writing $z=x+\theta\cdot a$, Cauchy--Schwarz shows the new
average is at least $|\mathcal A|^2$. This replacement is an
average over $u_1+\cdots+u_s=z$ of a product of bounded functions
each missing one of the $u_i$. Indeed put
$u_i=(2\theta_i-1)a_i$ for $i\le d$, and set
$u_s=z-\sum_{i\le d} u_i$. Each factor with $\omega\ne\theta$
omits an input where $\omega$ differs from $\theta$, and $R$
omits $u_s$.

Replace each slot once. In the resulting expression write
$a=\sum_{i=1}^s t_i$ for independent uniform $t_i\in H^d$,
and in the representation of each replaced slot use
$u_{\omega,i}=z_{\omega,i}+\omega\cdot t_i$,
where given $x$ the tuples $(z_{\omega,i})_i$ are independent
uniform decompositions of $x$. These have the correct conditional
laws since translation is a bijection onto decompositions of
$x+\omega\cdot a$. For fixed $x,z_{\omega,i}$ we are averaging
$R(\sum_i t_i)$ against a product of bounded functions each missing
one $t_i$. Successive Cauchy--Schwarz inequalities in the other
variables double the missing variable. The resulting box average
is $\|R\|_{U^s}^{2^s}$, since the sum of the first copies is
uniform independently of all the differences. This proves the claim.

Apply the claim with $R_y(a)=\ind_U(a)e(-\xi(a)y/p)$ and
$g_\omega(x)=f(x)f(x+y)$. The mean of $\mathcal A$ over $y$ is
at least $\eta^2$. Hence Jensen gives
$\E_y\|R_y\|_{U^s}^{2^s}\ge(\eta/2)^{O(1)}$.
Character orthogonality identifies this with the asserted cube
fraction. When $s=2$, two independent bases with the same directions
give a three-cube with zero alternating sum whenever both squares
qualify. Averaging in the directions and using Cauchy--Schwarz
therefore gives a polynomial fraction of three-cubes in this case
as well.

View the frequencies divided by $p$ as values in $\R/\Z$.
Discard three-cubes with repeated vertices, a fraction at most
$28/p^{s-1}$ of all cubes. Independently at each input add a uniform
choice of $-1,0,1$ to the representative in $[0,1)$. Each qualifying
cube had an integral alternating sum of absolute value less than four,
and at least one of the $3^8$ choices makes that sum exactly zero.
Averaging gives a real lift with a polynomial fraction of zero
third differences. Theorem~\ref{U4:thm:quadratic} now gives a
nil-polynomial $\phi$ for which $\phi(a)=\xi(a)/p\bmod1$ on a
subset of ambient density at least $(\eta/2)^{O(1)}$.
Here $p$ is taken sufficiently large in terms of $\eta$.

\subsection{Representing each frequency on its fibre}
A nil-polynomial can make different lattice choices at different
inputs. The next step uses the fact that $a$ is fixed while
comparing two values of $y$. We include the argument of
\cite[Lemma 5.4.2]{M} using the quotient by the right action of the lattice.

\begin{lemma}\label{U4:lem:fibre}
Suppose $\phi=P\circ r$ is a degree-two nil-polynomial on
$H^{s-1}$ whose presenting group $G$ has dimension at most $D$,
and height at most $M$, with $D,M\ge1$. There is
one polynomial map $p_*:H^s\to X_*$ of degree at most three,
dimension $(2D)^{O(1)}$ and height $(2DM)^{O(1)}$, such that
whenever $p\phi(a)$ is integral and the lift $r(a)$ has word
norm at most $M$,
\begin{equation}\label{U4:eq:fibre}
 |e(\phi(a)y)-e(\phi(a)y')|
       \le (2DM)^{O(1)}d_{X_*}(p_*(a,y),p_*(a,y')) .
\end{equation}
\end{lemma}
\begin{proof}
Put $L=\R\times G$ with the new coordinate of weight one and
integer lattice $\Lambda=\Z\times\Gamma$. Use real polynomials
$\mathcal P_j$ of weighted degree at most $j$ in ordered
coordinates on $L$, with $\mathcal P_j=0$ for $j<0$.
The integer-valued ones on $\Lambda$ are exactly those with
integer coefficients in the basis $\prod_i\binom{x_i}{m_i}$
with $\sum_i w_i m_i\le j$, by finite differences at zero.
Let $\tau_g U(x)=U(g^{-1}x)$. The triangular formula for the
coordinates shows
\[
    (\tau_g-1)\mathcal P_j\subseteq\mathcal P_{j-i}
                    \qquad(g\in L_i).
\]
Every surviving monomial in the difference has a coordinate of
the translating element, of weight at least $i$.

Use the semidirect product
\[
  \mathcal H=L\ltimes\mathcal P_2,\qquad
 (g,U)(h,V)=(gh,U+\tau_g V),\qquad
 \mathcal H_i=L_i\ltimes\mathcal P_{3-i}\quad(i\ge1).
\]
The rule just proved gives the filtration. Take the base generators
and the binomial monomials, giving a monomial of weighted degree $j$
the weight $3-j$ and ordering all generators in increasing weight.
The ordered coordinates are global. In fact the first component
gives the base coordinates, and each polynomial monomial is
translated by a prefix of the base word. This adds only terms of
strictly smaller polynomial weight. Triangular substitution recovers
the coefficients and preserves integrality in both directions
for integral base coordinates. Thus the lattice is
$\Lambda\ltimes\mathcal P_2(\Z)$ using the integer-valued convention.

The number of generators is $O((1+D)^2)$. The commutator of two
base generators is unchanged. The commutator of a base generator
with a polynomial generator is a signed finite difference of that
monomial under a unit translation. Its binomial coefficients are
integral of size $(2DM)^{O(1)}$ by the coordinate bounds in
Section~\ref{U4:sec:coord}, or by taking finite differences of the
translated monomial at zero. The polynomial subgroup is abelian.
This proves the height claim. Moreover, for a step $(h,V)$ of
word length $\ell\le1$, the raw coefficients of $V$ are at most
$(2DM)^{O(1)}\ell$ by converting the ordered coordinates using the
same triangular description.

Write $p\,tP(g)=J(t,g)+E(t,g)$ for $(t,g)\in L$, by rounding
the coefficients in the binomial basis. Here $J\in\mathcal P_3$
takes integer values on $\Lambda$ and $E$ has bounded coefficients.
The map
\[
   \iota(l)=(l,J-\tau_lJ)
\]
is a homomorphism by telescoping. It respects the filtration by
the translation rule and sends the lattice into the lattice.
Let $p_*(a,y)$ be the coset of $\iota(y/p,r(a))$. This is polynomial
because both the initial map into the base quotient and the induced
map on quotients preserve cubes.

At fixed $a$ choose any lift $t$ of $y/p$ and put $l=(t,r(a))$.
For any representative $(l,U)$ of the indicated orbit point with this
base coordinate,
\[
       e(E(l)+U(l))=e(p\,t\phi(a)).
\]
At $\iota(l)$ this uses $J(1_L)\in\Z$. Every other such
representative changes $U(l)$ by the value of an integer-valued
polynomial at $1_L$. The result is independent of the lift of
$t$ when $p\phi(a)$ is integral.

For two points at distance $b$, fix the first representative with
$0\le t<1$ and choose a second one related by a left step $(h,V)$
of word length $\ell<b+\epsilon'$ for arbitrarily small $\epsilon'>0$.
This is possible by common right translation. If $b+\epsilon'$
is smaller than a sufficiently small inverse polynomial in $2DM$,
the $G$ component of $h$ is the identity. Indeed it is conjugate to
an element of $\Gamma$ since the two projected points share $r(a)\Gamma$.
A nonidentity lattice element has a nonzero integer in its first
nonzero layer, unchanged in that layer by conjugation, contrary
to the small-step estimate. Thus $hl=(t',r(a))$ with $|t'-t|\le\ell$.
The change in the raw phase is exactly
\[
                 E(hl)-E(l)+V(hl)
\]
since $\tau_h U(hl)=U(l)$. It is independent of the potentially
large coefficients of $U$. Bounded coefficients of $E$, the
small-step bound for $V$ and the all-radius estimate of
Section~\ref{U4:sec:coord} for $r(a)$ of word norm at most $M$
give absolute value at most $(2DM)^{O(1)}\ell$. Send $\epsilon'$
to zero. Larger distances use the modulus bound, proving
\eqref{U4:eq:fibre}.
\end{proof}

\section{Selecting and combining the frequency graphs}\label{U4:sec:samples}

Throughout this section distances are the generator word metrics.
Let $k=2$ or $3$, $H=C_p$ and $S=S_k f$ for a real $1$-bounded
$f$. Write $\langle U,V\rangle=\E U\overline V$.

\begin{proposition}\label{U4:prop:gluing}
Suppose $\|S\|_2^2\ge1/K$ and $p$ is sufficiently large in terms
of $K$. There is a real $1$-bounded degree-three nilsequence $B$
on $H^k$ with low dimension, moderate presentation height and
Lipschitz bound, and $\langle S,B\rangle\ge K^{-C}$.
\end{proposition}

\subsection{Selection against a prescribed test}
Suppose $V$ is $1$-bounded and $\Re\langle S,V\rangle\ge\eta$
with $\eta$ popular. On any chosen axis write the input as $(a,y)$
and use the partial Fourier coefficients $m(a,\xi)$ of
Section~\ref{U4:sec:freq}. Parseval gives
\[
 \E_a\sum_\xi m(a,\xi)\Re\overline{\widehat V(a,\xi)}\ge\eta.
\]
The terms with $m(a,\xi)<\eta^2/16$ contribute at most $\eta/4$
in absolute value at each $a$, by Cauchy--Schwarz. Thus on a set
of density at least $\eta/4$ the remaining sum is at least
$\eta/2$. There choose one of the remaining frequencies with
$\Re\widehat V(a,\xi(a))\ge\eta/2$, using
$\sum_\xi m(a,\xi)\le1$.

By Section~\ref{U4:sec:freq} and Lemma~\ref{U4:lem:fibre}, on a
popular subset $U$ this graph admits a single polynomial map
$p_i:H^k\to X_i$ of degree at most three, low dimension and
moderate height, where $i$ is the chosen axis. Put
\[
                 S_i(a,y)=\ind_U(a)m(a,\xi(a))e(\xi(a)y/p)
\]
with value zero off $U$. This function is $1$-bounded, has
$\Re\langle S_i,V\rangle\ge K^{-C}$, and satisfies
\[
 |S_i(a,y)-S_i(a,y')|\le R_i d_{X_i}(p_i(a,y),p_i(a,y'))
\]
for moderate $R_i$. We will also use the identity
\begin{equation}\label{U4:eq:shiftselect}
 S_i(a,y)=\E_t S(a,y+t)c_t(a),\qquad
       c_t(a)=\ind_U(a)e(-\xi(a)t/p).
\end{equation}

\subsection{Coordinates for samples on a cube}
In the following construction the filtration degree $s$ is at
most three. We may pad all filtrations to degree three.

Let $X=G/\Gamma$ be one of the targets. Give
$U=\cg^q(G)$ the filtration
$U_i=U\cap(G_i)^{\{0,1\}^q}$, retaining the original weights.
The ordered generators are
\[
 \gamma_{j,A}(t)(\omega)=\gamma_j(t\omega^A),\qquad
 \omega^A=\prod_{a\in A}\omega_a,\qquad |A|\le w_j ,
\]
in original basis order and then any fixed order of $A$.
Indeed each weight-$i$ coordinate is a Boolean polynomial of
degree at most $i$ and its monomial coefficients are exactly the
new coordinates. Boolean M\"obius inversion shows they are integral
precisely when the coordinates at every vertex are integral.
This identifies the lattice $\Delta=U\cap\Gamma^{\{0,1\}^q}$ and
gives global coordinates. The group commutator of two unit generators
is the corresponding original commutator on the upper face indexed
by the union of their two subsets and is trivial elsewhere. Its
nonzero coefficients occur in weights at least the sum of the two
original weights, so the new height is at most $M$. Consequently
\begin{equation}\label{U4:eq:hkdimension}
     \dim(U/\Delta)=\sum_j\sum_{a=0}^{w_j}\binom qa
                 \le D(1+q)^s .
\end{equation}
Each vertex evaluation is a contraction for the word metric, since a
generator evaluates to an original generator or to the identity.

A tuple of cosets forming a cube determines a unique element of
$U/\Delta$. Existence is the definition of a cube, and two group
lifts differ on the right by a member of $\Delta$. For any affine
map $a:H^k\times\Z^q\to H^k$ and polynomial $p:H^k\to X$,
the map
\begin{equation}\label{U4:eq:sampleorbit}
 x\longmapsto \big(p(a(x,\omega))\big)_{\omega\in\{0,1\}^q}
       \in U/\Delta
\end{equation}
is polynomial. Indeed a further $c$-cube in $x$ gives a joint
$(c+q)$-cube, which has a group lift. Its ordered coordinate of
weight $i$ is a Boolean polynomial of total degree at most $i$ in
both sets of bits. The coefficient of $\omega^A$ therefore has
degree at most $i-|A|\le i$ in the new bits. These are precisely
the conditions for a $c$-cube in the group $U$.
No coherent choice of group representatives as $x$ varies is needed.

\subsection{Positive symmetric averaging}
For each selected $S_i$ and any popular tolerance $\gamma$
we construct an operator $T_i$ on its axis which is positive
semidefinite and contracts $L^2$ and $L^\infty$, with
$\|S_i-T_i S_i\|_2\le\gamma$. Denote the other coordinates by
$\xi$. Put $\eta=\gamma/(2\max(1,R_i))$. Use a partition of
unity $(\theta_j)_{j\le J_i}$ on $X_i$ by nonnegative functions
with supports of diameter at most $\eta$ and moderate Lipschitz
norms, with $J_i$ moderate. Indeed in dimension $D$ with height
$M$, the unit fundamental box admits an $\eta/4$-net of size at
most $(2DM/\eta)^{O(D)}$ by collection in fixed degree. Normalize
the tents $(1-2d(\cdot,x_j)/\eta)_+$ by their sum, which is at
least $1/2$. Their Lipschitz constants are $O(J_i/\eta)$.

On the fibre set $w_j(t)=\theta_j(p_i(\xi;t))$ and
$b_j=\E_t w_j(t)$. Put $\tau_i=\gamma^2/(4J_i)$ and
\[
 K_i(t,u)=\sum_j\frac{w_j(t)w_j(u)}{\tau_i+b_j},
          \qquad (T_i F)(\xi;t)=\E_u K_i(t,u)F(\xi;u).
\]
The kernel on each fibre is a sum of positive rank-one kernels.
It is symmetric, nonnegative and has row averages at most one,
giving both contractions by Cauchy--Schwarz. Moreover
\[
           \E_t(1-\E_u K_i(t,u))
                 =\sum_j\frac{\tau_i b_j}{\tau_i+b_j}\le J_i\tau_i.
\]
Every contributing pair has images within $\eta$. Since the squared
loss of row mass is bounded by the loss itself, this proves the
approximation assertion.

\subsection{The order of the selections}
For $k=3$ first take $V=S$ and the second axis. Select $S_2$,
and make $T_2$ accurate to less than half the lower bound on
$\Re\langle S_2,S\rangle$. Then
\[
       \|T_2 S\|_2\ge|\langle S_2,T_2 S\rangle|\ge\many,\qquad
       \langle S,T_2 S\rangle\ge\|T_2 S\|_2^2,
\]
since $T_2$ is a positive contraction. Next take $V=T_2 S$
on the first axis to obtain $S_1$ with
$\Re\langle S,T_2 S_1\rangle\ge\many$. Take $V=T_2 S_1$
on the third axis to obtain $S_3$ with
$\Re\langle S_1,T_2 S_3\rangle\ge\many$.
For $k=2$ select $S_1$ against $S$ and then $S_2$ against
$S_1$ to obtain $\Re\langle S_1,S_2\rangle\ge\many$.
In both cases choose $T_1,T_k$ with errors less than one eighth
of the last lower bound. Move $T_1$ onto $S_1$ by self-adjointness
and apply $T_k$ directly to $S_k$. Replacing each endpoint this
way costs at most its error by contraction, without commuting
any operators. Thus
\begin{equation}\label{U4:eq:positive}
          \Re\langle S_1,T_1\cdots T_k S_k\rangle
                     \ge \gamma_0\ge\many .
\end{equation}
All the thresholds can be taken at fixed inverse powers of $K$
since there are a bounded number of selections.

\subsection{Sampling without a large product of manifolds}
For each $i$ choose $m$ independent uniform seeds $y_{i,a}\in H$,
independently between the axes. Use all $T=2^m-1$ samples
\[
              y_i^\omega=\sum_{a=1}^m \omega_a y_{i,a},
                       \qquad 0\ne\omega\in\{0,1\}^m .
\]
Any two distinct nonzero Boolean rows have a two-column minor
of determinant $1$ or $-1$. Thus the samples on each axis are
pairwise independent and uniform. Denote their empirical average
by $\widetilde\E_i$ and put
\begin{equation}\label{U4:eq:emp}
 (\widetilde T_iF)(\xi;t)=
 \sum_j w_j(t)
 \frac{\widetilde\E_i [w_j(u)F(\xi;u)]}
      {\tau_i+\widetilde\E_i w_j(u)} .
\end{equation}
The identical samples in the two means give an $L^\infty$ contraction.
For each fixed $1$-bounded input and each point the root mean square
error in either mean is at most $T^{-1/2}$. For $|a|\le b$,
$b,\tilde b\ge0$ and $\tau>0$ we have
\[
 \left|\frac{\tilde a}{\tau+\tilde b}-\frac a{\tau+b}\right|
       \le\frac{|\tilde a-a|+|\tilde b-b|}{\tau}.
\]
Thus the pointwise root mean square error in the operator is at most
$2/(\tau_i\sqrt T)$. Telescope the product difference with empirical
operators to the left and exact operators to the right. Conditional
on the left seeds this bound passes through the left operators by
positivity and the bound on row mass. Take $m$ minimal with
$2k/(\min_i\tau_i\sqrt T)\le\gamma_0/2$. Then $m$ is low, and
some fixed seeds give
\[
 B_0=\widetilde T_1\cdots\widetilde T_k S_k,\qquad
                   \|B_0-T_1\cdots T_k S_k\|_2\le\gamma_0/2.
\]

The $i$th orbit in this expression is evaluated at
\[
       (y_1^{\omega_1},\ldots,y_{i-1}^{\omega_{i-1}},
                              t,x_{i+1},\ldots,x_k),
            \qquad t=x_i\ \text{or}\ t=y_i^{\omega_i}.
\]
For each of these two patterns take the entire array of $p_i$,
including zero rows for the construction of the cube. The pattern
is affine jointly in $x$ and the $km$ Boolean indices. By
\eqref{U4:eq:sampleorbit} the arrays form two polynomial orbits into
cube manifolds per axis. If $D$ bounds the original dimensions
the product costs at most $2kD(1+km)^3$ dimensions. After every
variable has been replaced, $S_k$ occurs only at fixed points,
so those values are just scalars in the formula for the readout.

Evaluate \eqref{U4:eq:emp} recursively on the product of these cube
manifolds. Each level still uses the same empirical weights in the
two means, so the function remains $1$-bounded everywhere. Vertex
evaluations are contractions. If the inner functions have Lipschitz
constant at most $B_*$ then the new bound is at most
$B_*+O(J_i^2/(\eta\tau_i))$, with that axis's $\eta$, by first
varying the inner functions and then the weights using the displayed
ratio estimate. This is moderate after the fixed number of levels.

\subsection{Removing the remaining selector}
By \eqref{U4:eq:positive} we have $|\langle S_1,B_0\rangle|\ge
\gamma_0/2$. Insert \eqref{U4:eq:shiftselect} and fix the shift by
averaging. After translation, for a $1$-bounded $c$ and a
translated or conjugated $B_0$ denoted by $B_1$ we obtain
\[
             |\E_{u,v} S(u,v)c(v)B_1(u,v)|\ge\many,
               \qquad u\in H,\quad v\in H^{k-1}.
\]
Write $S(u,v)=\E_x F_v(x)F_v(x+u)$ as in Section~\ref{U4:sec:freq}.
Cauchy--Schwarz in $x,v$ eliminates $F_v(x)c(v)$. Expand the
square in $u,u'$ and put $d=u'-u$, obtaining
\[
             \E_{u,d,v}S(d,v) B_1(u,v)\overline{B_1(u+d,v)}
                          \ge\many .
\]
Fix $u$ with at least this lower bound on the real part. The
real part of the indicated product is the required $B$, using two
copies of the same manifold and affine substitution. This proves
Proposition~\ref{U4:prop:gluing}.

\section{From the joint estimate to a single variable}
\label{U4:sec:diagonal}

We include the real case of the diagonal argument of
\cite[Lemma 5.5.1]{M}. The use of the whole joint function in this
step is the reason for retaining it as one nilsequence.

\begin{lemma}\label{U4:lem:diag}
Let $H=C_p$ for $p>s$ prime. If $f:H\to[-1,1]$,
$B:H^s\to[-1,1]$ and $\E_h S_sf(h)B(h)\ge\eta>0$, then
there is a product $G_0$ of $(s!)^{s-1}$ affine diagonal restrictions
of $B$ for which $\|fG_0\|_{U^s}\ge\eta^{(s!)^{s-1}}$.
\end{lemma}
\begin{proof}
Write $h=a+(t,\ldots,t)$ and fix $a$ by averaging over $t$
and the cube base point. Grouping vertices by Hamming weight gives
\[
 \abs{\E_{x,t} f(x)g(t)\prod_{i=1}^s F_i(x+it)}
       \ge\eta,\qquad
 g(t)=B(a+(t,\ldots,t)),
\]
where $F_i(y)=\prod_{|\omega|=i}f(y+\omega\cdot a)$.
To eliminate $F_i$ hold $x+it$ fixed and double along
$(x,t)\mapsto(x+u_i,t-u_i/i)$ by Cauchy--Schwarz. After earlier
steps its translates are also constant along this direction, with
the earlier increments fixed. Each application squares the lower
bound, by Jensen in those increments. After $s$ steps we obtain
\begin{equation}\label{U4:eq:diag}
 \E_h S_sf(h)\,S_sg(-h_1,-h_2/2,\ldots,-h_s/s)
             \ge\eta^{2^s}.
\end{equation}

For nonzero $c_i\in H$ write
$C_c(f,g)=\E_h S_s f(h) S_s g(c_1h_1,\ldots,c_sh_s)$.
Fix all increments except $h_i$. Collecting the factors with the
other directions gives the inner correlation
\[
 \E_h\E_x F(x)F(x+h)\,\E_y G(y)G(y+c_i h)
   =\sum_\xi |\widehat F(\xi)|^2 |\widehat G(c_i^{-1}\xi)|^2,
\]
using the even Fourier moduli of real functions. For $l$ a
positive integer prime to $p$, the $l$th power is at most
\[
 \sum_\xi |\widehat F(\xi)|^2
 \sum_{\xi_1+\cdots+\xi_l=l c_i^{-1}\xi}
                         \prod_{j=1}^l|\widehat G(\xi_j)|^2.
\]
Use Jensen with weights of total mass at most one, then keep all
nonnegative terms in the inner sum, including the diagonal.
By Fourier inversion this last expression is the average over
independent shifts $v_j$ of the one-increment correlation with
$c_i$ replaced by $c_i/l$ and $G$ replaced by
$\prod_jG(\cdot+v_j)$. Indeed the average of the two copies of
this product at a fixed displacement is the $l$th power of the
old autocorrelation. Jensen over the other increments then gives
a fixed choice of shifts with
\[
 C_{c'}\left(f,\prod_jg(\cdot+v_j)\right)\ge C_c(f,g)^l
\]
for the new tuple $c'$.

Starting at \eqref{U4:eq:diag}, apply this step once per coordinate
with $l=s!/i$. The multipliers become $-1/s!$, and there are
$b=(s!)^{s-1}$ copies of $g$. Rescale their common input by
$-1/s!$ and call the product $V$. Now
\[
  \E_t \|f(\cdot)V(\cdot+t)\|_{U^s}^{2^s}
      =\E_h S_sf(h)S_s V(h)\ge\eta^{2^s b},
\]
by averaging over independent base points. Choose a translate.
\end{proof}

\begin{proposition}\label{U4:prop:prime}
For $0<\delta\le1$ and all sufficiently large primes $p$ in terms
of $\delta$, a $1$-bounded function of $U^4(C_p)$ norm at least
$\delta$ has absolute correlation at least $K^{-C}$ with a
$1$-bounded degree-three nilsequence on $C_p$, where $K=2/\delta$.
The polynomial orbit has low-dimensional target with moderate
height and Lipschitz bound.
\end{proposition}
\begin{proof}
For real $f$ apply Proposition~\ref{U4:prop:gluing} with $k=3$ and
input parameter at least $\delta^{-16}$ since
$\|S_3 f\|_2^2\ge\delta^{16}$. Lemma~\ref{U4:lem:diag} makes the
product of $f$ with $36$ affine restrictions of the joint test a
real $1$-bounded function of $U^3$ norm at least $K^{-C_1}$.
Apply the same propositions with $k=2$ and the corresponding
parameter. Two further factors give a function $u$ of $U^2$ norm
at least $K^{-C_2}$. Since
$\|u\|_{U^2}^4=\sum_\xi|\widehat u(\xi)|^4\le
\|\widehat u\|_\infty^2$, keep one maximizing character.
The product map, including the circle for that character, has
degree at most three. Dimensions add, heights take the maximum
and the Lipschitz constants of the factors add as an upper bound.
The number of factors is absolute.

For complex $f$, one of the real and imaginary parts has $U^4$
norm at least $\delta/2$. Expanding that part in $f,\bar f$ shows
that the resulting test or its conjugate has at least the same
absolute correlation with $f$. All prime thresholds in this
finite sequence of applications depend only on the initial
$\delta$.
\end{proof}

\section{Quantitative period transfer from primes to every cyclic order}
\label{U4:sec:period-transfer}

We give the quantitative details of the suspension construction of
Manners \cite[Theorem 1.5]{Per}. See also \cite[Appendix C,
Proposition C.2]{LSSfive} for a quantitative right-quotient
construction, including the linear orbit on the properly filtered
subgroup. Here we track the costs directly in the curve coordinates.
The final group has a proper filtration of the
original degree. Its dimension, rationality and Lipschitz costs are
polynomial even when the dimension of the original group varies.

To apply this to Proposition~\ref{U4:prop:prime}, first lift the given
polynomial map along $\Z\to C_p$ by \cite[Proposition C.17]{M}.
In a presentation of height $M_0$, the coefficient of $ab$ in the
ordered coordinates of the commutator of $\gamma_i(a),\gamma_j(b)$
is the Lie bracket up to sign. These coordinates are integer-valued
polynomials on integral inputs, of bounded degree. Hence
\cite[Corollary C.16]{M} and the binomial basis bound the bracket
heights by $(1+d+M_0)^{O_s(1)}$ in dimension $d$. Conversely the
unit commutators are integral by the lattice property and have
polynomial size at fixed degree by the coordinate estimates below.
The metric comparison of Section~\ref{U4:sec:coord} thus permits either
convention at polynomial cost.

Use a connected simply connected filtered nilpotent group $G=G_0=G_1$
of degree at most $s$, with connected filtration subgroups and an adapted
Mal'cev basis $X_1,\ldots,X_d$ having structure constants of height at
most $M$. Let $w_i\in[1,s]$ denote the original weight of $X_i$, so that
$\mathfrak g_j$ is spanned by the $X_i$ with $w_i\ge j$, in order of
nondecreasing weight. The lattice $\Gamma$ has integral second-kind
coordinates. Use the right-invariant chain metric in these coordinates.
An input Lipschitz bound in the word metric can first be multiplied
by $\max(1,d)$ by Section~\ref{U4:sec:coord}.

\begin{lemma}\label{U4:lem:quant-suspension}
Let $s\ge1$ and let $g:\mathbb Z\to G$ be polynomial for this filtration, $F$ a
$1$-bounded $B$-Lipschitz function on $G/\Gamma$, and
$\rho:\mathbb R/\mathbb Z\to[0,1]$ a $B_0$-Lipschitz function supported
in $(0,1/2)$. For each positive integer $N$ the sequence
\[
 n\longmapsto \rho(n/N)\,F(g([n]_N)\Gamma),
 \qquad [n]_N\in\{0,\ldots,N-1\},
\]
has a $1$-bounded nilsequence representation with an $N$-periodic
linear orbit through the identity, on a properly filtered group of
degree at most $s$, of dimension $1+\sum_i w_i\le1+sd$, Mal'cev
rationality at most $O_s(M)$, presentation height at most
$(1+d+M)^{O_s(1)}$, and Lipschitz norm at most
$(1+B+B_0)(1+d+M)^{O_s(1)}$. The same estimates apply to any translate
of the integer argument, up to changing the implicit exponent.
\end{lemma}

\begin{proof}
For $j\ge0$ let $\mathcal P_j$ be the group of curves $q:\mathbb R\to G$
with second-kind coordinate polynomials of degrees at most $w_i-j$,
where negative degrees mean the zero coordinate. Use pointwise
multiplication and write $\mathcal P=\mathcal P_0$.
The collection formula in these coordinates is triangular in the
original weights. In the $i$-th coordinate it is the sum of the two
input coordinates and monomials involving only lower original weights,
of total weight at most $w_i$. This follows from the finite
Baker--Campbell--Hausdorff formula and conversion in order of weight.
These facts give group closure and identify the Lie algebra of
$\mathcal P_j$ with the span of the curves
$X_i\binom{x}{k}$ for $0\le k\le w_i-j$. In particular these groups
are connected and simply connected. The polynomial $g$ extends to a
curve in $\mathcal P$ by the usual Taylor expansion in binomial powers
of elements of $G_i$, or equivalently by polynomial interpolation of
the individual second-kind coordinates.

Let $T_t q(x)=q(x+t)$, and use the auxiliary group law
\[
 (q,t)(r,u)=(q\,T_{-t}r,t+u)
\]
on $\mathcal P\rtimes\mathbb R$. Write $\mathcal P_\Gamma$ for the
curves taking $\mathbb Z$ to $\Gamma$. In the indicated coordinates
these have integer binomial coefficients, by finite differences.
Thus $\mathcal P_\Gamma\rtimes\mathbb Z$ is a subgroup. The actual
filtered group used is
\[
 H=H_0=H_1=\mathcal P_1\rtimes\mathbb R,\qquad
 H_j=\mathcal P_j\times\{0\}\quad(j\ge2)
\]
with lattice $\Delta=H\cap(\mathcal P_\Gamma\rtimes\mathbb Z)$.
Indeed polynomial curve brackets add the shifted weights and the
infinitesimal translation operator is negative differentiation, raising
shifted weight by at least one.

For precision, take the translation generator first, then the basis curves
$X_i\binom{x}{k}$ with $0\le k\le w_i-1$ in nondecreasing order of
the shifted weights $w_i-k$. In Lie brackets of two basis curves the
coefficient is an original structure constant times one of the bounded
integer coefficients in the binomial expansion of
$\binom{x}{k}\binom{x}{l}$. Brackets with the translation generator use
the fixed rational coefficients of $-\frac{d}{dx}\binom{x}{k}$.
This proves the rationality bound. Second-kind coordinates in this
basis are integral exactly on $\Delta$. For an integer translation
coordinate its action preserves integer-valued curves, so it suffices
to check the ordered product of the other generators. Integer parameters
plainly give lattice values at integer arguments. Conversely, proceed
in order of the \emph{original} weights. The coordinate polynomial in
direction $X_i$ is its direct sum of binomial terms plus the contribution
from the original lower weights. Once their parameters are integral,
this latter contribution is integer-valued because the product of the
corresponding lower-weight curves is itself lattice-valued at integer
arguments. The remaining binomial coefficients must therefore be
integers. The same triangular argument gives global second-kind
coordinates. This proves the lattice and basis claims, including
cocompactness by reduction of the coordinates in order.

Set $q(x)=g(Nx)\in\mathcal P$. Choose
$q=q_0\gamma$ with $\gamma\in\mathcal P_\Gamma$, and the binomial
coefficients of the second-kind coordinate polynomials of $q_0$ in
$[0,1)$. This is obtained by right multiplying by integer-valued
coordinate curves to reduce the binomial coefficients one original
weight at a time. No bound on the coefficients of $\gamma$ is needed.
The curve
\[
 h(t)=(\gamma T_{-t}\gamma^{-1},t)
     =(\gamma,0)(1,t)(\gamma,0)^{-1}
\]
is a one-parameter subgroup in $H$. The membership follows since
translation reduces polynomial degree by one on taking differences.
Indeed $\operatorname{Lie}\mathcal P_1$ is an ideal of
$\operatorname{Lie}\mathcal P$ by the shifted weight rule. Thus
$\mathcal P_1$ is normal in $\mathcal P$. Translation induces
the identity on the quotient Lie algebra and hence on the
quotient group. Also $h(1)\in\Delta$.

On the auxiliary quotient put
\[
 \mathcal F(r,t)=
   \rho(\{t\})\,F\big(r(\{t\})\Gamma\big),\qquad 0\le\{t\}<1.
\]
It is right invariant under $\mathcal P_\Gamma\rtimes\mathbb Z$, since
right translation multiplies the evaluated point on the right by the
lattice curve evaluated at $\{t\}-t\in\mathbb Z$. Take
$\widetilde F(r,t)=\mathcal F((q_0,0)(r,t))$ on $H/\Delta$.
Then
\[
 \widetilde F(h(n/N))=\mathcal F(q,n/N)
       =\rho(n/N)\,F(g([n]_N)\Gamma),
\]
as required. The orbit itself is periodic since $h$ is a homomorphism
and $h(1)\in\Delta$.

We check the Lipschitz bound without using compactness constants.
For fixed $s$, products, inversion and conversion between first- and
second-kind coordinates are polynomials with bounds
$(1+d+M)^{O_s(1)}$ on coefficients and number of monomials per output
coordinate. Indeed only brackets of length at most $s$ occur and one
can collect iteratively by original weight in at most $s$ stages.
Equivalently the product of $O_s(d)$ exponentials in the chosen order
can be computed by retaining words of length at most $s$ in the
truncated tensor algebra before applying the finite logarithm. Each
Lie word has at most $(1+d)^{O_s(1)}$ terms on expansion. The same
bounds hold in $H$ by the basis just constructed.

Consider a left step $(r',a)$ of second-kind coordinate sup norm
$\eta\le1/4$ from $(r,t)$. For $u=\{t\}$, when $u+a\in[0,1)$,
the two evaluations inside $F$ differ by left multiplication by
\[
 q_0(u+a)\,r'(u+a)\,q_0(u)^{-1}.
\]
The second-kind coordinates of $q_0$ and their first derivatives on
$[-2,2]$ are $O_s(1)$ by construction. Those of $r'$ have absolute
value at most $(1+d+M)^{O_s(1)}\eta$ there by collection of the basis
curves and the small translation component. By polynomial collection
and subtraction of the value at the identity step, the displayed
multiplier has coordinates bounded by
$(1+d+M)^{O_s(1)}\eta$. The estimate is independent of $r$ and
$\gamma$. If the step crosses an integer in $t$, both cutoff values
are at most $B_0\eta$ by the vanishing at zero. Large steps use the
supremum bound. Interchange the endpoints for a step measured in the
reverse direction, sum along chains and descend to the quotient.
This proves the asserted Lipschitz bound.

For a translate of the integer argument write the constant orbit offset
as $a_0\delta$ with $a_0$ in a bounded second-kind fundamental cell
and $\delta\in\Delta$. Absorb $a_0$ by left translation of the decoder,
which costs $(1+d+M)^{O_s(1)}$ by conjugating each small step.
Conjugate the one-parameter subgroup by $\delta$. This preserves
periodicity and does not change the group or basis.
\end{proof}

\section{Trading resolution for dimension without losing periodicity}
\label{U4:sec:dyadic-resolution}

We use the explicit presentations of Manners \cite[Appendix C]{M}. In particular a polynomial map into a
nilmanifold is a map preserving Host--Kra cubes. Put $D=1+\dim X$.

\begin{proposition}\label{U4:prop:dyadic-resolution}
Let $X=G/\Gamma$ have degree at most three and explicit presentation
height $M\ge1$. For every $R\ge2$ there is a degree-at-most-three
nilmanifold $Y$, of dimension at most
\[
 C D^3\log(2DMR)
\]
and explicit height and Mal'cev rationality at most two,
together with an injection $\Theta:X\to Y$ induced by a
lattice-preserving filtered group homomorphism. In particular
$\Theta$ preserves cubes.
For all $x,y\in X$ either
\[
 d_Y(\Theta x,\Theta y)\ge (2D)^{-C}
 \quad\text{or}\quad
 d_X(x,y)\le R^{-1}d_Y(\Theta x,\Theta y).
\]
Here $C$ is an absolute constant. The target metric may be either
the word metric of Manners or the right-invariant chain metric
of Leng--Sah--Sawhney.

In particular, for any $R$-Lipschitz $1$-bounded $F:X\to\mathbb C$
there is a $(2D)^C$-Lipschitz $1$-bounded $\widetilde F:Y\to\mathbb C$
with $F=\widetilde F\circ\Theta$. For every polynomial map $p$ from
any filtered group into $X$, the map $\Theta\circ p$ is polynomial
and all periods of $p$ are periods of $\Theta\circ p$.
This holds for arbitrary finite cyclic products, with no change of
modulus.
\end{proposition}

\begin{proof}
Write $(x,y,z)\in\mathbb R^r\times\mathbb R^s\times\mathbb R^t$ for the
second-kind coordinates in layers $1,2,3$. Empty layers are permitted.
The horizontal map $g\mapsto x(g)$ is a homomorphism. Its kernel $G_2$
is abelian since $G_4$ is trivial, and in these coordinates the law on
$G_2$ is addition. Put $s(u)=(u,0,0)$.

\emph{The ambient group.}
Let $\mathcal P_j$ be the real polynomials in $r$ variables of degree
at most $j$. Form
\[
 U=\mathbb R^r\ltimes(\mathcal P_1^s\oplus\mathcal P_2^t),\qquad
 (x,P)(a,Q)=(x+a,P(\cdot)+Q(\cdot+x)).
\]
Write $P=(P_2,P_3)$ with $\deg P_j\le j-1$. The discrete subgroup
$\Delta$ is given by $x\in\mathbb Z^r$ and both polynomial blocks
integer-valued on $\mathbb Z^r$. Thus the lattice condition is
integrality of coefficients in the binomial basis
\[
 1,\quad u_i,\quad u_i u_j\ (i<j),\quad \binom{u_i}{2},
\]
using just the first two families for $P_2$. This description follows
by finite differences at the origin. It is stable under integer shifts.

Give $x$ weight one. A coefficient of degree $a$ in $P_j$ has weight
$j-a$. For the filtration subgroup of index $i$ require all components
of weights below $i$ to vanish. This is a filtration because commutation
with a translation takes a polynomial difference and lowers its degree
by at least one. Use the basis of individual polynomial directions in
the displayed binomial basis and the coordinate translations. Order by
increasing weight, placing translations last among weight-one
directions. These exponentials give unique ordered coordinates. Indeed
the weight-one polynomial directions precede translations, while all
the later directions undergo translation of their arguments by $x$.
The resulting triangular change and its inverse preserve integrality
when $x$ is integral. Fundamental representatives in ordered
coordinates have all entries in $[0,1)$.
The basic group commutators are zero or unit finite differences of
the displayed basis functions, with integral coefficients bounded by
two. The Lie brackets instead differentiate these functions, giving
rational coefficients of height at most two. Thus both complexity
claims hold. The dimension is
$r+(r+1)s+\binom{r+2}{2}t=O(D^3)$.

\emph{The embedding.}
For $g\in G$ set
\[
 \iota(g)=\big(x(g),P_g\big),\qquad
 P_g(u)=s(u)g\,s(u+x(g))^{-1}\in G_2 .
\]
Interpret $P_g$ in the additive coordinates of $G_2$. By Manners,
Corollary C.16, multiplication and inversion in the original
coordinates are weighted polynomials with coefficient bounds
$(2DM)^{O(1)}$. Therefore the layer-$j$ component of $P_g$ has total
weighted degree at most $j$ in $u$ and $g$, giving $u$ weight one.
When $g$ is the identity this polynomial vanishes, so its degree in
$u$ alone is at most $j-1$. If $g\in G_i$, every surviving term involves
a component of $g$ of weight at least $i$, and the degree in $u$ is
at most $j-i$. Direct cancellation gives
\[
 P_{gh}(u)=P_g(u)+P_h(u+x(g)),
\]
so $\iota$ is a filtration-preserving homomorphism.
It maps $\Gamma$ into $\Delta$ by evaluating at integer $u$.

There is a polynomial left inverse in coordinates, namely
\[
 \mathcal R(x,P)=P(0)s(x)\in G .
\]
In particular $\mathcal R(\Delta)\subseteq\Gamma$ and
$\mathcal R(\iota(g))=g$. Thus $\iota^{-1}(\Delta)=\Gamma$.
We obtain a cube-preserving injection $\bar\iota:X\to U/\Delta$,
since a filtered homomorphism maps every generating face of a
Host--Kra cube to such a face.

\emph{Local coordinates and inverse estimate.}
Use the sup norm $|a|_U$ of the translation and raw binomial
coefficients of $a\in U$. Put $E=(2D)^C$ with a sufficiently large
absolute exponent, enlarged a bounded number of times below.
Near the identity the word distance in $U$ and $|a|_U$ are comparable
within a factor $E$. This follows directly from Proposition C.19 of
Manners and the triangular coordinate change above. For the chain
metric the same assertion follows since the word metric is between
the chain metric and $\dim(U)$ times the chain metric. Indeed a
one-parameter generator is an allowed chain step, and each chain
increment or its inverse can be written as an ordered word with
$\ell^1$ cost at most the dimension times its $\ell^\infty$ cost.
These comparisons descend to the quotient. Multiplication, inversion
and conjugation by a fundamental representative have coordinate
Lipschitz bounds $E$ on a fixed neighbourhood of the identity, by
the explicit group law.

Let $g,h$ be bounded fundamental representatives in $G$ and suppose
$a\in U$ satisfies
\[
 a\,\iota(g)\Delta=\iota(h)\Delta,\qquad
 |a|_U\le(2DM)^{-C_0}
\]
for a sufficiently large absolute $C_0$.
Then $\lambda=\iota(h)^{-1}a\iota(g)$ belongs to $\Delta$ and
differs from $\iota(h^{-1}g)$ in raw coordinates by at most
$(2DM)^{O(1)}|a|_U$. This follows from the bounded-degree group law
and the $(2DM)^{O(1)}$ coordinate bounds on $\iota(g),\iota(h)$.
The same polynomial bounds apply on these boxes to $\mathcal R$ and
$\iota\circ\mathcal R$ by their coordinate formulae.
Consequently $\lambda$ and $\iota(\mathcal R(\lambda))$ differ by at
most $(2DM)^{O(1)}|a|_U$ and both have integral raw coordinates.
Taking $C_0$ large forces equality. Hence
$a=\iota(h\mathcal R(\lambda)g^{-1})$ and
\[
 d_X(g\Gamma,h\Gamma)
 \le d_G(1,\mathcal R(a))\le(2DM)^{C_0}|a|_U.
\]
The last inequality follows from the coordinate left inverse at
the identity and the ordered word bound.

\emph{Dyadic separation.}
For integers $m\ge1$ let
\[
 \delta_m(x,P_2,P_3)
 =(mx,m^2P_2(\cdot/m),m^3P_3(\cdot/m)).
\]
This is a filtration-preserving automorphism of the real group.
It sends $\Delta$ into $\Delta$. The only non-monomial check is
\[
 m^3\binom{u_i/m}{2}
 =m\binom{u_i}{2}+\frac{m-m^2}{2}u_i.
\]
The maps compose multiplicatively, so they induce cube-preserving
self-maps of $U/\Delta$. In monomial coefficients every component
is multiplied by at least $m$. The binomial and monomial bases above
have uniformly bounded conversion in sup norm. In particular
$|\delta_2a|_U\le C_1|a|_U$ and
$|a|_U\le C_1 m^{-1}|\delta_m a|_U$ for an absolute $C_1$.

Two points of $U/\Delta$ at distance at most $\epsilon\le E^{-1}$
are related by a displacement $a$ acting on the left with
$|a|_U\le E\epsilon$, by the quotient metric and the local coordinate
bounds. Separately, there is at most one displacement of raw
size at most $E^{-1}$ after increasing $E$. The two statements
apply together when $\epsilon\le E^{-2}$. For if $a,a'$ give the
same motion from $g_0\Delta$ for a bounded fundamental representative
$g_0$, then $g_0^{-1}(a')^{-1}a g_0\in\Delta$. Its coordinates have
norm below one when the displacements are sufficiently small relative
to $D$, so it is the identity.

Let $\Theta$ be the tuple
\[
 \Theta(x)=\big(\delta_{2^i}\bar\iota(x)\big)_{0\le i\le J}
        \in Y=(U/\Delta)^{J+1},
\]
where $J=O(\log(2DMR))$ is chosen so that
$2^J\ge C_1 E(2DM)^{C_0}R$. The product has the same height
bounds by using the merged component bases ordered by weight.
Each component projection is nonexpanding in either target metric.
If $\epsilon=d_Y(\Theta x,\Theta y)<(2C_1 E^2)^{-1}$,
take the small displacements $a_i$ of the component pairs. The
element $\delta_2 a_i$ is another displacement at level $i+1$, of
size at most $C_1 E\epsilon<E^{-1}$. Uniqueness gives
$a_{i+1}=\delta_2 a_i$ for all $i<J$. Thus
\[
 |a_0|_U\le C_1 2^{-J} E\epsilon
 \le (2DM)^{-C_0}R^{-1}\epsilon.
\]
Applying the local inverse estimate proves the assertion.

For a bounded $R$-Lipschitz function this makes $F\circ\Theta^{-1}$
on the embedded image Lipschitz with constant $(2D)^{O(1)}$, using
boundedness for distant pairs. Extend real and imaginary parts by
McShane's formula and project to the closed unit disc. This preserves
the prescribed values and costs at most a factor $\sqrt2$ in the
Lipschitz constant. Composition of cube-preserving maps proves the
polynomial and periodicity claims.
\end{proof}

\section{Proof for every cyclic order}\label{U4:sec:end}

\begin{proof}[Proof of Theorem~\ref{U4:thm:inverse}]
Choose a fixed Lipschitz function $\rho:\T\to[0,1]$ supported
inside $(0,1/2)$ and of positive integral. For sufficiently large
$N$ its mean on the denominator-$N$ grid is bounded below by a
positive absolute constant. For bounded $N$ Fourier inversion
and the triangle inequality give
$\delta\le\|f\|_{U^4}\le\sum_\xi|\widehat f(\xi)|$, since every
character has norm one. Some character has correlation at least
$\delta/N$,
which suffices after a constant scaling on the circle.

Average translates of the cutoff and apply the $U^4$ triangle
inequality. For some translate $f_0$ of $f$,
$f_1(n)=\rho(n/N)f_0(n)$ has $U^4(C_N)$ norm at least $c\delta$.
To use Proposition~\ref{U4:prop:prime} with no restriction on its
threshold, let $p$ tend to infinity along the primes and use on
$C_p$ the function
\[
               f_p(x)=\ind_{[0,p/4)}([x]_p) f_1([x]_p\bmod N).
\]
Every contributing cube has all its vertices in an interval
of diameter less than $p/2$, so all square face identities lift
to integer parallelograms. Thus it lifts uniquely to an affine
integer cube, determined by the base and the four adjacent
vertices. The five parameters lie in $p\mathcal D$, where
\[
 \mathcal D=\{(x,h)\in\R^5:0\le x+\omega\cdot h<1/4
                               \text{ for all }\omega\in\{0,1\}^4\}.
\]
This polytope has positive volume. For each fixed residue vector
modulo $N$ the number of parameters is
$(p/N)^5\vol(\mathcal D)+O((1+p/N)^4)$, by tiling and counting
the boundary cells of finitely many hyperplanes. Hence for fixed $N$
\[
   \|f_p\|_{U^4(C_p)}^{16}\longrightarrow
          \vol(\mathcal D)\|f_1\|_{U^4(C_N)}^{16}.
\]
Take $p$ large enough to apply Proposition~\ref{U4:prop:prime}.
Its correlation lower bound and its complexity bounds depend
only on $\delta$. Partition the interval of support into full
blocks of length $N$ and one remainder. The latter costs at most
$N/p$ in normalized correlation, so for sufficiently large $p$
one full block gives absolute correlation at least $K^{-C}$
with $f_1$, where $K=2/\delta$. Translation of the polynomial
map on the prime group has no effect on the complexity of its
target.

Lift the translated orbit to the integers. Insert $\rho$ into
the test by Lemma~\ref{U4:lem:quant-suspension} and undo the initial
translation. This gives a $1$-bounded test with an $N$-periodic
linear orbit in low dimension $D$, of moderate explicit height
$M$ and Lipschitz bound $R$. Apply Proposition~\ref{U4:prop:dyadic-resolution}.
The embedding preserves the relation $g^N\in\Gamma$ and the
resulting dimension $O((1+D)^3\log(2(1+D)MR))$ is low. The new
Lipschitz bound is polynomial in $1+D$ and the rationality is
at most two. Divide the test by the maximum of one and its full
Lipschitz norm. The correlation is still at least $(\delta/2)^C$.
\end{proof}

\addtocontents{toc}{\protect\newpage}

\papertitle{Scalar bracket phases and Gaussian lattice tests}\label{BR:part}
\begingroup
\renewcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\renewcommand{\Ball}{B_2}
\renewcommand{\lin}{\operatorname{lin}}
\section{The two classes of tests}\label{BR:start}

Write $C_p=\Z/p\Z$, $[m]=\{0,\ldots,m-1\}$ for $m\ge1$, $e(t)=\exp(2\pi i t)$
and $\{t\}=t-\lfloor t\rfloor$. We use the representatives $[p]$,
normalized counting measure, and natural logarithms unless a base is
specified. Write $\norm{t}_{\T}$ for distance to the nearest integer.
For $s\ge1$ our convention is
\[
 \norm{f}_{U^s(C_p)}^{2^s}
   =\E_{x,h_1,\ldots,h_s\in C_p}
     \prod_{\omega\in\{0,1\}^s}\mathcal C^{|\omega|}
               f(x+\omega\cdot h),
\]
where $\mathcal C$ denotes complex conjugation.

\begin{definition}[Scalar bracket tests]\label{BR:def:scalar}
Give $n$ weight one. Take a list of $D$ fractional parts, in the
indicated order,
\[
 u_i(n)=\fp{P_i(n,u_1(n),\ldots,u_{i-1}(n))},\qquad
            1\le w_i\le j,\quad 1\le i\le D.
\]
The weights $w_i$ are integers. Each $P_i$ is a real polynomial of
weighted degree at most $w_i$, assigning weight $w_h$ to $u_h$.
A scalar test of degree at most $j$ and rank $D$ is
\begin{equation}\label{BR:eq:test}
 T(n)=e(Q(n,u(n)))\prod_{i=1}^D\ind_{I_i}(u_i(n)),
\end{equation}
where $Q$ has weighted degree at most $j$. Each $I_i$ is any interval
in $[0,1)$, with either endpoint convention, including singletons
and the full interval. Coefficients are arbitrary real numbers.
\end{definition}

We call a listed fractional part a gate. No bound on nesting depth
is imposed beyond the gate count. In particular a gate may use
earlier gates of the same weight linearly. This convention includes
expressions made from real constants, $n$, addition, multiplication,
floors and fractional parts with formal degree at most $j$.
Addition takes the maximum of the degrees, multiplication adds them,
and either rounding operation preserves the input degree.
Evaluate constant gates first and substitute $\lfloor P\rfloor=P-\{P\}$
at each remaining floor. A shared gate need only be listed once.
An extra interval check on a real polynomial of permitted weight can
also be charged as one gate, by affine rescaling of its finite range
into $[1/4,3/4]$.

\begin{definition}[Gaussian lattice tests]\label{BR:def:gaussian}
For a full lattice $\LL\subset\R^d$, a homomorphism $B:\LL\to C_p$,
a shift $b\in C_p$ and a real polynomial $q$ of degree at most $j$ on
$\R^d$, put
\[
 g(z)=e^{-\pi |z|^2},\qquad
 m=\sum_{z\in\LL}g(z),\qquad m_0=\sum_{z\in\ker B}g(z).
\]
Here $|z|$ is Euclidean length. The test of rank $d$ is
\[
 \Psi(n)=\frac{1}{m_0}\sum_{\substack{z\in\LL\\ Bz=n-b}}g(z)e(q(z)).
\]
Poisson summation bounds the Gaussian mass of each coset of the
kernel by $m_0$, so $|\Psi|\le1$.
\end{definition}

\begin{theorem}\label{BR:thm:main}
Fix an integer $j\ge2$. There are positive constants $c_j,C_j$
such that for every sufficiently large even $k$ there are a prime
$p$ and a function $f_j:C_p\to\C$, $|f_j|\le1$, with
\[
 \log p\asymp k\log k,\qquad
 \log(1/\delta)\asymp_j k,\qquad
 \delta=\norm{f_j}_{U^{j+1}(C_p)}.
\]
They have the following properties.
\begin{enumerate}
\item For every scalar test in Definition~\ref{BR:def:scalar},
\begin{equation}\label{BR:eq:main}
 \rho=\abs{\E_{n\in[p]} f_j(n)T(n)}
       \le \exp\big(C_j(D+1)-c_j k\log k\big).
\end{equation}
In particular, for $\rho>0$,
\[
 D+\log(1/\rho)\gg_j k\log k.
\]
\item There are Gaussian data as in Definition~\ref{BR:def:gaussian},
with $d=k+2$ and $b=0$, for which
\begin{equation}\label{BR:eq:positive}
 m_0\le e^{C_j k}\frac{m}{p},\qquad
 \Re\sum_{z\in\LL}g(z) f_j(Bz)e(q(z))\ge \tfrac18 m.
\end{equation}
Thus $|\E_{n\in C_p} f_j(n)\Psi(n)|\ge e^{-O_j(k)}$.
\end{enumerate}
The prime, the support and the Gaussian lattice and homomorphism
can be chosen in common for any fixed finite list of orders.
\end{theorem}

At rank $O_j(k)$ the upper bound in \eqref{BR:eq:main} is
$p^{-\Omega_j(1)}$. At correlation $\delta^{O_j(1)}$ the rank
must therefore be $\Omega_j(\log(1/\delta)\log\log(1/\delta))$.
The choice of the scalar class matters. The rank bound concerns scalar tests. Section~\ref{BR:sec:scope} explains how a normalized Lipschitz function on a nilmanifold can still give polynomial correlation on these examples. In particular the construction is compatible with the
convex polynomial Freiman--Ruzsa conjecture.

\subsection*{Strategy}
Green and Tao \cite[Lemma~3.2]{Equiv} encode a Freiman homomorphism
as a phase on a long rectangular array. We use their encoding with
a higher power of the second variable. The labels of the array
come from the lattice ball of Lovett and Regev \cite{LR}.
The Gaussian test uses the lattice ball as a whole.

To obstruct scalar tests we first show that accurate prediction of
the labels by successive affine floors forces an impossibly small
determinant in half the lattice dimensions. The key is that when
the first several rounding errors in a difference have vanished,
the next one is integral. Each such condition removes at most one
dimension. The analytic part of the proof converts correlation to
this kind of prediction. We remove gates of the highest weight by
Fourier expansion, control the number of scales required by the
sharp cutoffs, and then take a difference along the long variable.
At degree two a matrix estimate gives the prediction directly.

\section{A lattice count at the Gaussian scale}\label{BR:sec:theta}

All lattice determinants are intrinsic covolumes in the real span.
The zero lattice has determinant one. For a lattice $\Gamma$ let
\[
 \theta(\Gamma)=\sum_{z\in\Gamma} e^{-\pi |z|^2},\qquad
 \tau(\Gamma)=\min_{D\subseteq\Gamma}\det D ,
\]
where $D$ runs over sublattices of every rank, including zero.
The minimum exists by discreteness of the exterior powers of
$\Gamma$. We will keep the logarithm of the counting loss linear in the dimension.

\begin{lemma}\label{BR:lem:theta}
For every rank-$r$ lattice $\Gamma$ and every $R>0$,
\[
  \theta(\Gamma)\le \frac{e^{r/2}}{\tau(\Gamma)},\qquad
  |\Gamma\cap R\Ball|\le\frac{\exp(r/2+\pi R^2)}{\tau(\Gamma)},
\]
where $\Ball$ denotes the closed Euclidean unit ball.
\end{lemma}

We give a direct specialization of the maximization in
Letwin, Reis and Rothvoss \cite[Section~3]{LRR}, using the Gaussian
inequality of Regev and Stephens-Davidowitz \cite{RS}, also proved in \cite[Lemma~3.1]{LRR}.
The estimate with an unspecified absolute constant in the exponent
also follows from \cite[Corollary~4.4]{LRR}.

\begin{proof}
First suppose $\tau(\Gamma)=1$ and $r>0$. Work in the span of
$\Gamma$. For a nonzero positive semidefinite matrix $A$, let
$E=\im A$, let $A^+$ be its inverse on $E$ and zero on $E^\perp$,
and put
\[
 g_A(x)=
 \begin{cases}
    \exp(-\pi\langle x,A^+ x\rangle),&x\in E,\\
    0,&x\notin E.
 \end{cases}
 \qquad
 \Phi(A)=\frac{\log \sum_{z\in\Gamma}g_A(z)}{\tr A}.
\]
There is a positive maximum $\mu$ of $\Phi$. Indeed the extended
quadratic form in the exponent is
$\sup_y(2\langle x,y\rangle-\langle y,Ay\rangle)$, including the
value $+\infty$ off $E$. Thus $g_A(x)$ is upper semicontinuous in
$A$. For $t=\tr A$ it is bounded above by $\exp(-\pi |x|^2/t)$.
This gives summable domination for bounded trace. As $t\to0$ the
numerator is $O_\Gamma(\exp(-c_\Gamma/t))$ by the positive shortest
length. For $t\ge1$, Poisson summation bounds the sum before taking
logarithms by $t^{r/2}\theta(\Gamma)$. Hence the objective tends to
zero at both ends, and compactness gives the maximum.

Fix a maximizing $A$ and set $D=\Gamma\cap E$, $m=\dim E$.
Perturb $A$ by an arbitrary symmetric matrix on $E$, extended by
zero on $E^\perp$. Small perturbations in either direction preserve
the support subspace. Differentiating termwise, justified by a
polynomial times a summable Gaussian locally, gives
\begin{equation}\label{BR:eq:stationary}
 \pi A^+\E[zz^\top] A^+=\mu I_E,\qquad
 \PP(z=u)=\frac{g_A(u)}{\sum_{v\in D}g_A(v)}
 \quad(u\in D).
\end{equation}
Indeed the derivative of the logarithm in a direction $H$ is the
trace pairing of the left side with $H$, and optimality makes it
$\mu\tr H$. In particular $D$ spans $E$.

For $x\in E$ write
\[
 S(x)=\sum_{u\in D}g_A(x+u),\qquad
 L(x)=\log\frac{S(x)}{g_A(x)}.
\]
The ratio inside the logarithm is
$S(0)\E\exp(-2\pi\langle x,A^+z\rangle)$.
By symmetry and \eqref{BR:eq:stationary},
\[
 L(x)-L(0)=2\pi\mu |x|^2+o(|x|^2).
\]
We extend this lower bound to all $x$ using
$S(x)^4\le S(0)^3S(2x)$. To see the inequality, sums and differences
give
\[
 S(x)^2=\sum_{\substack{a,b\in D\\a\equiv b\pmod{2D}}}
             \sqrt{g_A(a+2x)g_A(b)}.
\]
Apply Cauchy--Schwarz over the cosets of $2D$.
The squared norms of the two lists of coset sums are
$S(2x)S(0)$ and $S(0)^2$, by the reverse change of variables.
Since $g_A(2x)=g_A(x)^4$, we have
$L(2x)-L(0)\ge4(L(x)-L(0))$. Iteration from $x/2^h$ and passage
to the limit give $L(x)\ge L(0)+2\pi\mu |x|^2$.

The sum of $e^{-L}$ on every coset of $D$ in $E$ equals one.
Integrating over a fundamental domain yields
\[
 1\le\det D=\int_E e^{-L(x)}\,dx
       \le S(0)^{-1}(2\mu)^{-m/2}\le(2\mu)^{-m/2}.
\]
Thus $\mu\le1/2$. Testing at $A=I$ gives
$\theta(\Gamma)\le e^{r/2}$. Rank zero is immediate.

For general $\Gamma$ choose $D$ attaining $\tau(\Gamma)$. It is
primitive, since saturation would otherwise decrease its determinant.
The orthogonal quotient $\Gamma/D$ has all subdeterminants at least
one, by lifting a basis of any sublattice and adjoining $D$.
The same is true of the dual lattice $D^*$ in its span.
Indeed each primitive section of $D^*$ is dual to the orthogonal
quotient of $D$ by its annihilator. This quotient has determinant at
most one by minimality of $\det D$. These quotient identities follow
by extending a basis of a primitive sublattice to a basis and
projecting the remaining vectors orthogonally. Nonprimitive sections
have larger determinant than their saturations.

The Gaussian mass of any translate of $D$ in its span is maximized
at $D$ by Poisson summation. Summing on quotient fibres and applying
Poisson again gives
\[
 \theta(\Gamma)\le\theta(\Gamma/D)\theta(D)
 =\frac{\theta(\Gamma/D)\theta(D^*)}{\det D}
 \le\frac{e^{r/2}}{\tau(\Gamma)} .
\]
Each point of the stated ball contributes at least $e^{-\pi R^2}$.
\end{proof}

\section{A lattice ball with hard-to-predict labels}\label{BR:sec:ball}

\subsection{The labels}
By Shapira and Weiss \cite[Proposition~3]{SW}, in the form also given
by Lovett and Regev \cite[Theorem~3.1]{LR}, for all sufficiently large
even $k$ there is a unimodular lattice $\Lambda\subset\R^k$ such that
each sublattice $D$ of rank $1\le r<k$ satisfies
\begin{equation}\label{BR:eq:lr}
   (\det D)^{1/r}\ge c_0 k^{(1-r/k)/2}.
\end{equation}
Indeed the estimate holds simultaneously in all ranks with probability
tending to one for a Haar random unimodular lattice. Saturating a
sublattice can only decrease its determinant. In particular, decreasing
$c_0$ if necessary, the shortest nonzero length is at least
$c_0\sqrt k$, and the right side of \eqref{BR:eq:lr} is at least
$c_0 k^{1/4}$ for $r\le k/2$.

Set $H=k^{1/8}$ and $R=H\sqrt k$. With a sufficiently large absolute
constant $C$, choose primes by Bertrand's postulate so that
\begin{equation}\label{BR:eq:primes}
 (CH)^k<N<2(CH)^k,\qquad k^{4k}<M<2k^{4k},\qquad
 8NM<p<16NM .
\end{equation}
Choose homomorphisms
\[
 \psi:\Lambda\to C_N,\qquad \phi:\Lambda\to C_M
\]
such that
\begin{equation}\label{BR:eq:kernels}
  \ker\psi\cap 4R\Ball=\{0\},\qquad
  \ker\phi\cap k^3\Ball=\{0\}.
\end{equation}
In fact the number of lattice points up to length $T$ is at most
$(1+2T/(c_0\sqrt k))^k$ by disjoint balls. For $T=4R,k^3$ these
bounds are smaller than $N,M$, respectively. No nonzero vector in
either ball is divisible in $\Lambda$ by the corresponding prime,
by the shortest length bound. Choosing independent uniform values
on a basis makes the image of each such vector uniform. The union
bound proves \eqref{BR:eq:kernels}. Fix a real linear form $\ell$ on
$\R^k$ lifting $\phi$ on $\Lambda$, by lifting its values on a basis.

Put
\[
  A=\Lambda\cap R\Ball,\qquad S=\psi(A)\subseteq C_N.
\]
We identify $S$ with its integer representatives in $[N]$. There is
a unique $a_x\in A$ above each $x\in S$. Moreover,
\begin{equation}\label{BR:eq:freiman}
  x_1+x_2=x_3+x_4\ \text{in }C_N,\quad x_i\in S
  \quad\Longrightarrow\quad a_{x_1}+a_{x_2}=a_{x_3}+a_{x_4}.
\end{equation}
Both facts follow from the first kernel exclusion. We have
\begin{equation}\label{BR:eq:density}
        e^{-O(k)}\le |S|/N\le e^{-\Omega(k)} .
\end{equation}
For the upper bound use the same packing estimate and choose $C$
large. For the lower bound some translate of $(R/2)\Ball$ contains
at least its volume in lattice points, by averaging over a fundamental
domain. Subtract one such point. The resulting points lie in $A$,
and the half-radius ball contains a cube of side $H$. Thus
$|S|=|A|\ge H^k$.

\subsection{The obstruction for successive affine floors}
A list of $d$ affine floors in $x$ has the form
\[
 z_i(x)=\fl{F_i(x,z_1(x),\ldots,z_{i-1}(x))}\qquad(1\le i\le d)
\]
for real affine forms $F_i$. We pay for the number of floors only.

\begin{proposition}\label{BR:prop:prediction}
Let $c$ be an integer coprime to $M$ and let $\beta$ be any real
affine form in $x,z_1,\ldots,z_d$. If $S'\subseteq S$ satisfies
\begin{equation}\label{BR:eq:approx}
 \norm{\beta(x,z(x))-c\ell(a_x)/M}_{\T}\le 1/(100M)
            \qquad(x\in S'),
\end{equation}
then
\[
  |S'|\le N\exp\big(O(k+d)-\tfrac1{16} k\log k\big).
\]
\end{proposition}

\begin{proof}
For a good input set $z_{d+1}=\lfloor M\beta+1/2\rfloor$.
Then
\begin{equation}\label{BR:eq:last}
 |z_{d+1}-M\beta|\le 1/100,\qquad z_{d+1}\equiv c\phi(a_x)\pmod M .
\end{equation}
In particular no modular inverse multiplies the real error.
Write $F_i^{\lin}$ and $\beta^{\lin}$ for the homogeneous linear
parts. In $\R^{k+d+2}$ take the lattice $\Gamma$ of vectors
\begin{equation}\label{BR:eq:graph}
 \left(\frac aH,\ \frac xN,\
  \big(z_i-F_i^{\lin}(x,z_{<i})\big)_{i=1}^d,\
                   z_{d+1}-M\beta^{\lin}(x,z_{\le d})\right)
\end{equation}
for $a\in\Lambda$, $x,z_1,\ldots,z_{d+1}\in\Z$ satisfying
\[
       x\equiv\psi(a)\pmod N,\qquad z_{d+1}\equiv c\phi(a)\pmod M .
\]
This is an invertible linear image of a finite-index sublattice of a
product lattice, even for irrational coefficients. If $S'$ is nonempty,
subtract one fixed good vector from every good vector. The affine
constants cancel, so the first block has length at most $2\sqrt k$,
the next $d+1$ coordinates have absolute value at most one, and the
last has absolute value at most $2/100$. This gives $|S'|$ distinct
points of squared length at most $4k+d+2$.

We bound every subdeterminant of $\Gamma$. Recall that if a
coordinate projection $\pi$ maps a lattice $D$ to a discrete group,
then
\begin{equation}\label{BR:eq:proj}
     \det D\ge\det(D\cap\ker\pi)\det(\pi D).
\end{equation}
Indeed take the orthogonal quotient by the kernel in $D$ and then
apply the coordinate projection, a contraction. Discreteness ensures
that the real rank after projection equals the group rank, so the
contraction acts between spaces of the same dimension.

Write $r$ for the rank of the image of $D\subseteq\Gamma$ on the
first block $a/H$. The kernel of this projection has determinant at
least one. In that kernel $x/N$ is integral. Once $x/N$ and all the
preceding error coordinates have been set to zero, the next error
coordinate is integral, since $x$ and all preceding $z_i$ vanish.
Each cut by a zero coordinate therefore cannot increase determinant,
by \eqref{BR:eq:proj}, and the final kernel has determinant one.
By \eqref{BR:eq:lr}, whenever $0\le r\le k/2$ we obtain
\begin{equation}\label{BR:eq:small}
        \det D\ge(c_0 k^{1/4}/H)^r=(c_0 k^{1/8})^r\ge1 .
\end{equation}

Suppose $r>k/2$. Now impose the same ordered cuts on $D$ itself,
starting with $x/N=0$ and leaving the first block free. The first
coordinate cut costs at most a factor $N$ in determinant, since its
image lies in $N^{-1}\Z$. Every subsequent cut costs at most one.
Each cut lowers the rank of the first-block image by at most one.
If this rank reaches $k/2$, apply \eqref{BR:eq:small} at that step to get
\[
        N\det D\ge(c_0 k^{1/8})^{k/2}.
\]
Otherwise the final lattice has rank $r'>k/2$ and consists of first
blocks alone. All integer variables $x,z_i$ are zero, so
$c\phi(a)=0$ and hence $a\in\ker\phi$. Its shortest nonzero length
after scaling is greater than $k^3/H$. Packing half that radius in
its span gives determinant at least
$(k^3/(H\sqrt{r'}))^{r'}$, by the inscribed cube bound.
This is more than sufficient. Thus in all cases, including
\eqref{BR:eq:small} since $N>(CH)^k$,
\[
     \tau(\Gamma)\ge N^{-1}\exp\big(\tfrac1{16}k\log k-O(k)\big).
\]
Apply Lemma~\ref{BR:lem:theta} to the good differences to finish.
\end{proof}

\section{The cyclic functions and their Gaussian witnesses}\label{BR:sec:examples}

Fix $j\ge2$ and take $k$ large enough that $M>j$.
On $C_p$ put
\begin{equation}\label{BR:eq:encoding}
 f_j(x+4Ny)=e\big(\ell(a_x)y^{j-1}/M\big)
          \quad (x\in S,\ y\in[M]),
\end{equation}
and put $f_j=0$ elsewhere. These representations are distinct.
Each sum of two support representatives is less than $8NM<p$.
Consequently every two-dimensional face of an additive cube inside
the support satisfies its parallelogram relation over $\Z$.
Reduction modulo $4N$ gives the same relation for the $x$-labels
over $\Z$, since the absolute horizontal difference is less than
$2N$. Subtraction gives it for the $y$-labels as well.
By \eqref{BR:eq:freiman} it holds for the $a_x$-labels.

It follows that on this cube $y$ and $a_x$ are affine functions of
the cube bits. The phase in \eqref{BR:eq:encoding} has degree at most
$j$ in those bits, so its alternating sum on a $(j+1)$-cube vanishes.
Writing $E$ for the support and $\sigma=|E|/p$, we have
\[
 \sigma\le \norm{f_j}_{U^{j+1}}
   =\norm{\ind_E}_{U^{j+1}}\le \sigma^{1/2^{j+1}}.
\]
The lower bound follows by repeated Cauchy--Schwarz, or by the
monotonicity of the Gowers norms, and the upper bound follows by
keeping one vertex. By \eqref{BR:eq:primes} and \eqref{BR:eq:density},
$\log(1/\sigma)\asymp k$.

\subsection{A Gaussian witness with no shift}
Take the lattice
\begin{equation}\label{BR:eq:witness}
 \LL=\left\{z=\left(\frac{\sqrt k\,t}{N},\frac aH,
                         \frac{\sqrt k\,s}{M}\right):
 t,s\in\Z,\ a\in\Lambda,\ t\equiv\psi(a)\pmod N\right\}.
\end{equation}
Set
\[
       Bz=t+4Ns\pmod p,\qquad q(z)=-\ell(a)s^{j-1}/M .
\]
The unscaled coordinates are linear functions of $z$, so this is
a real polynomial of degree at most $j$. The congruence in
\eqref{BR:eq:witness} has index $N$ before scaling. Thus
$\det\LL=k/(MH^k)$ and Poisson summation gives
\[
               m\ge (\det\LL)^{-1}=MH^k/k\ge p e^{-O(k)}.
\]

If $|z|<\sqrt k$ then $|t|<N$, $|s|<M$ and $|a|<R$.
In this ball a congruence $t+4Ns\equiv x+4Ny\pmod p$ with
$x\in[N],y\in[M]$ forces $t=x$, $s=y$. Indeed
\[
 |t-x|+4N|s-y|\le 2N-2+4N(2M-2)<8NM,
\]
and after equality over $\Z$ one reduces modulo $4N$.
Taking $x=y=0$ and using \eqref{BR:eq:kernels} proves that every
nonzero kernel vector has length at least $\sqrt k$.
In dimension $k+2$ shell packing therefore gives
\[
    m_0\le 1+\sum_{h\ge1}(2h+3)^{k+2} e^{-\pi h^2 k}\le e^{O(k)} .
\]
This proves the first inequality in \eqref{BR:eq:positive}.

Inside the same ball the summand $f_j(Bz)e(q(z))$ equals one
when $t,s\ge0$, because $a\in A$ and $a=a_t$. It equals zero in
the other quadrants by the congruence calculation. The two
involutions $(t,a)\mapsto(-t,-a)$ and $s\mapsto-s$ preserve the
lattice and the weight. Hence at least a quarter of the Gaussian
mass in the ball has $t,s\ge0$. The mass outside satisfies
\[
 m_{\rm out}\le e^{-\pi k/2}\sum_{z\in\LL} e^{-\pi |z|^2/2}
       \le e^{-\pi k/2}2^{(k+2)/2}m ,
\]
by Poisson summation and comparison on the dual lattice. The
real part of the desired sum is at least
$(m-m_{\rm out})/4-m_{\rm out}\ge m/8$ for large $k$.
This proves \eqref{BR:eq:positive}. Dividing by $p m_0$ gives the
normalized test correlation.

\section{Removing the highest weight in the presence of sharp cuts}
\label{BR:sec:remove}

A gate of the highest allowed weight can occur in the phase only
linearly, with a constant coefficient. This suggests expanding in its
Fourier modes. A sharp interval can have a large sum of absolute
Fourier coefficients even on a finite sample. We address this by
choosing smooth pieces jointly across the gates. The number of
relevant \emph{tuples} of scales can be bounded independently of the
finest scale.

\subsection{A counting lemma for joint scales}
In this section $\log_2$ denotes the binary logarithm.
A uniform additive $s$-cube consists of the $2^s$ positions
$x+\omega\cdot h$ in $C_p$ for independent uniform $x,h_1,\ldots,h_s$.
Two different positions are independent uniform points, since
one increment occurs at precisely one of them. For a set of density
$\beta$, the probability that all positions lie in it is at least
$\beta^{2^s}$. This follows by iterating the cube identity and Jensen's
inequality, starting from the square of the density in dimension one.

\begin{lemma}\label{BR:lem:scales}
Let $A_0\subseteq C_p$ be nonempty and let
$J:A_0\to\Z^m$. Suppose that $A_0$ is partitioned into at most
$2^b$ cells, $b\ge0$. On every $s$-cube in one cell suppose that
for each $i$ there are two different positions $u,v$ with
$|J_i(u)-J_i(v)|\le L$. The pair may depend on $i$.
For $0<\epsilon<1$ there is a list of at most
\[
     \exp\big(O_{s,L}(m+b+1+\log(1/\epsilon))\big)
\]
tuples that contains $J(x)$ for every $x\in A_0$ with at most
$\epsilon p$ exceptions.
\end{lemma}

\begin{proof}
We can take $L$ to be a nonnegative integer. For $x$ uniform in
$A_0$ define
\[
 w_i(x)=-\log_2\PP_{A_0}\big(J_i=J_i(x)\mid J_{<i}=J_{<i}(x)\big),
 \qquad W(x)=\sum_i w_i(x).
\]
The chain rule gives $W(x)=-\log_2\PP_{A_0}(J=J(x))$.
For $H_0\ge m+1$ let $\gamma$ be the \emph{ambient} density of the
set where $H_0\le W<2H_0$. Suppose $\gamma>0$.
Refine this set by the original cells and the integers
$a_i=\lfloor w_i\rfloor$. For any fixed $\eta>0$ the number of
possible integer lists is bounded by
\[
    2^{\eta H_0}\prod_{i=1}^m\sum_{a\ge0}2^{-\eta a/2}
       =2^{\eta H_0+O_\eta(m)},
\]
since $\sum a_i<2H_0$. A largest refined cell has density at least
$\gamma 2^{-b-\eta H_0-O_\eta(m)}$.

Write $v_s=2^s$ and $q_s=\binom{v_s}{2}$. On a cube in that refined
cell assign each index $i$ to one witnessing pair. Some pair is
assigned a subset $I$ with
\[
                  \sum_{i\in I}a_i\ge (H_0-m)/q_s.
\]
For a fixed pair and a fixed such $I$, expose the first vertex.
We may require it to lie in the cell. Under the original cube law
the second vertex remains uniform. Its probability of being in
$A_0$ and meeting the required matches with $w_i\ge a_i$ on $I$
is at most
\[
               (2L+1)^m\,2^{-\sum_{i\in I}a_i}.
\]
Indeed we may upper bound this probability by the corresponding
conditional probability in $A_0$. Reveal the second tuple in order.
At each selected index, given any prefix of positive probability,
at most $2L+1$ values qualify and each costs at most $2^{-a_i}$.
The other indices impose no cost. This estimate uses pairwise
independence before imposing any condition on the full cube.

A union bound over the pairs and subsets, and the lower bound for
cubes in the refined cell, now give
\[
 \big(\gamma 2^{-b-\eta H_0-O_\eta(m)}\big)^{v_s}
       \le q_s\,2^m(2L+1)^m 2^{-(H_0-m)/q_s}.
\]
Take $\eta=1/(2v_s q_s)$. We obtain
$\gamma\le 2^{O_{s,L}(m+b+1)-\Omega_s(H_0)}$.
Sum over $H_0,2H_0,4H_0,\ldots$, beginning with
$H_0=C_{s,L}(m+b+1+\log(1/\epsilon))$ for a sufficiently large
constant. The exceptional ambient density is at most $\epsilon$.
The remaining tuples each have conditional probability greater
than $2^{-H_0}$, so there are at most $2^{H_0}$ of them.
\end{proof}

\subsection{Applying the lemma to nested coordinates}
\begin{proposition}\label{BR:prop:remove}
Let $r\ge2$ and let $T$ be a scalar test of degree at most $r$
and rank $D$ on $[p]$. If $|F|\le1$ and
$|\E_{n\in[p]} F(n)T(n)|\ge\rho>0$, there is a scalar test $T_0$
of degree at most $r$ with only the gates of weights less than $r$,
keeping their interval restrictions, for which
\[
       \abs{\E_{n\in[p]} F(n)T_0(n)}
            \ge\exp\big(-O_r(D+1+\log(1/\rho))\big).
\]
\end{proposition}

\begin{proof}
Let $A_0$ be the set where all intervals in \eqref{BR:eq:test} pass.
It has density at least $\rho$. We may suppose there is at least
one gate of weight $r$. For each such $i$, choose $\delta_i>0$ so
small that all the finitely many values of $u_i$ lie in
$(-\delta_i,1-\delta_i)$. Inside this interval of length one choose
an open interval $(a_i,b_i)$ with closure in the interval, inducing
exactly the original check on the sample. Indeed the accepted
distinct values are consecutive, so we may put the endpoints in
the two gaps, using the outer boundaries when necessary. This also
covers a singleton, a value at zero, and a gate with no restriction.

Write $l_i=b_i-a_i$ and, for a real variable $u$, set
\[
       t_{i,-}(u)=(u-a_i)/l_i,\qquad
       t_{i,+}(u)=(b_i-u)/l_i .
\]
On $A_0$ these numbers at $u=u_i(n)$ lie in $(0,1)$.
Use the tuple of both labels
\[
       J_{i,\pm}(n)=\fl{-\log_2 t_{i,\pm}(u_i(n))}
\]
for every gate of weight $r$, in any fixed order.

Partition $A_0$ according to intervals of length at most $1/8$
for $n/p$, and intervals of length at most $2^{-r-3}$ for
\emph{all} gates, of every weight. This takes $2^{O_r(D+1)}$
cells. On an $(r+1)$-cube in a single cell, the representatives
$n$ are affine functions of the bits. Each two-face alternating
sum is a multiple of $p$ of absolute value less than $p$.
Inductively each gate $u_i$ is a real polynomial in the bits
of degree at most $w_i$. Indeed substitution of the earlier
polynomials in $P_i$ gives degree at most $w_i$, after replacing
powers of bits by the bits themselves. On any $(w_i+1)$-face the
alternating sum of $u_i$ is then integral. It has absolute value
less than one by the cell width, so it vanishes. The vanishing
of these face sums implies the claimed degree, by the multilinear
expansion on the Boolean cube. This induction is in gate order
and allows arbitrary dependencies within one weight.

Each endpoint distance has zero alternating sum on the full
cube. All distances for a fixed label are positive there, so the
largest has a partner of the opposite parity at least $2^{-r}$
times as large. The dyadic labels differ by at most $r+1$.
Lemma~\ref{BR:lem:scales} with $s=r+1$, $m\le2D$ and
$\epsilon=\rho/2$ gives a list of
$\exp(O_r(D+1+\log(1/\rho)))$ tuples, missing at most $\rho p/2$
inputs of $A_0$. The cells have now served their purpose. We do
not impose their restrictions on any test.

\subsection*{A smooth partition at the selected scales}
Choose a smooth nondecreasing $\eta:\R\to[0,1]$ equal to zero
on $(-\infty,1/2]$ and to one on $[1,\infty)$. Put
\[
 h(t)=\eta(2t)-\eta(t),\qquad h_a(t)=h(2^a t)\quad(a\ge-1,\ a\in\Z).
\]
Then $h\ge0$ is supported in $[1/4,1]$. For $0<t<1$ the sum
$\sum_{a\ge-1}h_a(t)$ telescopes to $1-\eta(t/2)=1$, and the
sum vanishes for $t\le0$. Consequently
\[
 \ind_{(a_i,b_i)}(u)=
   \sum_{a,b\ge-1} W_{i,a,b}(u),\qquad
 W_{i,a,b}(u)=h_a(t_{i,-}(u))h_b(t_{i,+}(u)).
\]
Every summand is smooth with compact support inside $(a_i,b_i)$.
For a nonzero term its two indices are within two of the two
labels at that input.

For each listed tuple take all joint choices of indices within two
in every entry. Use their union, counting each joint index once.
Its size is at most $5^{2D}$ times the list size. Replace the
highest-weight interval product by the sum of the corresponding
products of $W_{i,a,b}$. Keep the lower-weight windows. The new
mask lies between zero and the old one at every sampled input,
and agrees with it on every retained input, by nonnegativity
and the partition identity. Thus the absolute change in correlation
is at most $\rho/2$.

\subsection*{Fourier expansion in reverse order}
For one chosen bump $W=W_{i,a,b}$ let
$\lambda=l_i2^{-\max(a,b)}$. Its support has length at most
$\lambda\le2$, and its derivatives of orders $h'=0,1,2$ are
bounded by $C_{h'}\lambda^{-h'}$. For any real $\xi$ periodize
$W(u)e(\xi u)$ with period one. This agrees with the real formula
at every sampled gate value, since all values and the support lie
inside the chosen interval of length one. Its Fourier coefficient
at $m\in\Z$ is $\widehat W(m-\xi)$, with the real Fourier transform
using $e(-tu)$. The trivial estimate and two integrations by parts
give
\[
       |\widehat W(m-\xi)|
          \le C\lambda(1+\lambda|m-\xi|)^{-2}.
\]
The sum over $m$ is bounded by an absolute constant uniformly in
both $\lambda$ and $\xi$. In particular the Fourier series is
absolutely convergent and gives the periodized function pointwise.

Eliminate weight-$r$ gates in reverse order. The last remaining
such gate has a constant coefficient $\xi$ in the current phase
and cannot enter a gate of lower weight. Expand its modulated bump
as above. In each term $e(m u_i)=e(m P_i)$ since $m$ is integral.
This affects only the remaining phase and preserves weighted degree
at most $r$. The uniform estimate permits all later coefficients
to depend on the chosen frequencies. The resulting series has
total absolute coefficient mass at most $C^D$ for each joint
index. Summing over the retained indices and taking one term by
the triangle inequality proves the proposition.
\end{proof}

\section{Taking a difference with the lower cuts intact}\label{BR:sec:diff}

\begin{lemma}\label{BR:lem:diff}
Let $r\ge3$ and suppose a scalar test $T_0$ of degree at most $r$
has $D$ gates, all of weight at most $r-1$. For any integer shift
$l$, the function
\[
        T_0(n+l)\ol{T_0(n)}
\]
is a sum of at most $2^D$ scalar tests of degree at most $r-1$
and rank at most $3D$. Here all formulas are evaluated on the
integers, without reducing the shifted input.
\end{lemma}

\begin{proof}
Keep each old gate $u_i$ and its unshifted interval. We proceed
in order, branching on one binary choice at each gate. On a fixed
preceding branch, suppose the shifted values already have the form
$u_h+\Delta_h$ where $\Delta_h$ has weighted degree at most $w_h-1$
in the enlarged list. Then
\[
 R_i=P_i(n+l,(u_h+\Delta_h)_{h<i})-P_i(n,u_{<i})
\]
has weighted degree at most $w_i-1$. In expanding any monomial
that survives the subtraction, at least one factor has been
replaced by an increment of weight at least one less.
For $w_i=1$ put $v_i=\{R_i\}$, a constant on this branch. Otherwise
adjoin $v_i=\{R_i\}$ as a gate of weight $w_i-1$.

The only possible increments of $u_i$ are $\Delta_i=v_i-t_i$
with $t_i\in\{0,1\}$. For each choice adjoin the gate
\[
        b_i=\fp{(u_i+v_i)/2},\qquad
        b_i\in (I_i+t_i)/2 ,
\]
of weight $w_i$. Since $0\le u_i+v_i<2$, the last check says
exactly that $u_i+v_i-t_i\in I_i\subseteq[0,1)$. It checks both
the carry and the shifted interval, including at equality.
Induction therefore leaves exactly one branch at every input
passing both masks, and none at the other inputs.

On each branch the new phase is
$Q(n+l,u+\Delta)-Q(n,u)$, of weighted degree at most $r-1$
by the same expansion. All gates now have weight at most $r-1$.
At most two gates per old gate have been added.
\end{proof}

\section{Recovering an affine-floor prediction}\label{BR:sec:fibre}

\subsection{A quadratic test on the long variable}
We isolate the estimate in which it is important to allow arbitrary
coefficients. All matrix norms below are Schatten norms with counting
measure, so $\|A\|_{S^q}$ is the $\ell^q$ norm of the singular values.

\begin{lemma}\label{BR:lem:fibre}
Let $S\subseteq[N]$, let $U,V$ be complex functions bounded by one
on $[N],[M]$ with $U$ supported on $S$, and let $\theta:S\to\R$.
Let $T$ be a scalar quadratic test using only weight-one gates, of
rank $d$. Suppose, for some integer $b$, that
\[
       \abs{\E_{x\in[N],\,y\in[M]}
       U(x)V(y)e(\theta(x)y)T(x+by)}\ge\lambda>0,
\]
with the formulas evaluated on integer inputs. Then for some list
of at most $2d$ successive affine floors $z$ in $x$ and a real affine
form $\beta$ we have
\[
       \norm{\theta(x)-\beta(x,z(x))}_{\T}\le 1/(100M)
\]
on at least $N e^{-O(d+1)}\lambda^{16}$ inputs $x\in S$.
\end{lemma}

\begin{proof}
Extend $\theta$ arbitrarily off $S$. Split each fractional part
successively between the variables $x$ and $y$. On a branch with
the preceding carries fixed the next argument has the form
$A_i(x)+B_i(y)$, affine in the two separate lists. Write
\[
 u_i(x+by)=u_i^X(x)+u_i^Y(y)-c_i,\qquad
 u_i^X=\{A_i\},\quad u_i^Y=\{B_i\},\quad c_i\in\{0,1\}.
\]
The constants from earlier carries enter the next arguments.
The carry is selected by one comparison between a function of $x$ and
a function of $y$. The interval adds at most two more. The separate
formulas for a fixed branch are defined on the entire rectangle.
Some branch among at most $2^d$ contributes at least $2^{-d}\lambda$
in absolute value. Absorb pure terms of the phase into separate
weights. Before imposing its comparisons the matrix on this branch
has entries
\begin{equation}\label{BR:eq:matrix}
 A_{xy}=U_1(x)V_1(y)
 e\left(\theta(x)y+\sum_{i=0}^{d} b_i(X)Y_i\right),
 \quad X=(x,u^X),\quad Y=(y,u^Y),\quad Y_0=y,
\end{equation}
where the $b_i$ are affine. All weights are bounded by one and the
$x$-weight is still supported on $S$.

For one comparison put $H_{xy}=\ind_{a(x)\le b(y)}A_{xy}$.
Order columns by increasing $b(y)$. On the upper triangle $H^*H$
agrees with $H^*A$. Hermitian symmetry and Cauchy--Schwarz for
the trace give
\[
 \norm{H}_{S^4}^4\le 2\norm{H^*A}_{S^2}^2
       \le 2\norm{H}_{S^4}^2\norm{A}_{S^4}^2.
\]
The same proof works for strict comparisons, and reversed ones
follow by changing signs. The absolute mean of a matrix is at
most its operator norm divided by $\sqrt{NM}$.
Applying the bound for the at most $3d$ comparisons shows that
\[
     \norm{A}_{S^4}/\sqrt{NM}\ge 2^{-5d/2}\lambda.
\]
The fourth power of the left side is
$\E_{x,x',y,y'} A_{xy}\ol{A_{xy'}}\ol{A_{x'y}}A_{x'y'}$.
Fixing $x',y'$ gives a correlation at least $2^{-10d}\lambda^4$
in modulus with the phase in \eqref{BR:eq:matrix} and new separate
bounded weights. The $x$-weight retains its support.

Remove $Y_d,\ldots,Y_1$ in this order. For the current coefficient
$c(X)$ of $Y_i$, record $m_i=\lfloor c(X)\rfloor$.
Modulo one, $m_iY_i$ may be replaced by $m_i B_i(y)$.
This adds a pure $x$-term and updates the coefficients of earlier
$Y$-coordinates by linear combinations of the recorded floors.
The remaining exponential is
\[
   e(\{c(X)\}Y_i)
       =\sum_{a\ge0}\frac{(2\pi i)^a}{a!}\{c(X)\}^aY_i^a.
\]
These are products of separate factors bounded by one, with sum of
absolute coefficients $e^{2\pi}$. At each step the current coefficient
is affine in $X$ and the floors already recorded. The entries of $X$
are affine in $x$ and the $d$ floors used to define them. Hence
at most $2d$ successive affine floors suffice in total.

Taking a term of the absolutely convergent series and discarding
the $x$-weight by absolute values, we obtain an affine $\gamma$ and
a weight $|V_2|\le1$ with
\[
 \E_x\ind_S(x)
  \abs{\E_y V_2(y)e((\theta(x)+\gamma(x,z))y)}
               \ge e^{-O(d+1)}\lambda^4 .
\]
Consequently for some $\epsilon\ge e^{-O(d+1)}\lambda^4$ at least
$\epsilon N$ rows in $S$ have inner magnitude at least $\epsilon$.
Round their frequencies modulo one to the nearest multiple of
$1/J$, with $J=\lceil1000M/\epsilon\rceil$. The mean changes by
at most $\pi M/J<\epsilon/2$. By orthogonality,
\[
 \sum_{a=0}^{J-1}\abs{\E_{y\in[M]}V_2(y)e(ay/J)}^2
          =\frac{J}{M^2}\sum_{y\in[M]}|V_2(y)|^2\le J/M .
\]
At most $4J/(M\epsilon^2)=O(\epsilon^{-3})$ grid points occur.
Some single $a/J$ therefore accounts for $\gg\epsilon^4N$ inputs.
Take $\beta=a/J-\gamma$, using $1/(2J)<1/(100M)$.
\end{proof}

\subsection{Descent to degree two}
We now combine the removal of highest-weight gates with differences
along the long variable. We retain the actual rectangular support
at every step, so the differences never require a periodicity
assumption on a test.

\begin{proof}[Proof of Theorem~\ref{BR:thm:main}]
Section~\ref{BR:sec:examples} proves the norm bounds and the positive
assertion. Suppose $\rho>0$ in \eqref{BR:eq:main}. We begin with the
rectangle in \eqref{BR:eq:encoding}. At a stage $r$ between $j$ and
$2$ we have a correlation of magnitude $\alpha>0$ of the form
\begin{equation}\label{BR:eq:stage}
 \E_{x\in[N],\,y\in[M]} U(x)V(y)
       e\big(\ell(a_x)P(y)/M\big)\,T(x+4Ny).
\end{equation}
Here $U,V$ are bounded by one, $U$ is supported on $S$, and we
may take $a_x=0$ outside $S$. The polynomial $P\in\Z[y]$ has
degree $r-1$ with leading coefficient nonzero modulo $M$.
The test has degree at most $r$ and rank $D_r$.
Initially $r=j$, $U=\ind_S$, $V=1$, $P(y)=y^{j-1}$, $D_j=D$,
and $\alpha=p\rho/(NM)\ge\rho$.

Extend the product of the weights and encoding phase in
\eqref{BR:eq:stage} by zero from the rectangle to $[p]$. Its
correlation with $T$ on $[p]$ is $\alpha NM/p\ge\alpha/16$.
Apply Proposition~\ref{BR:prop:remove} and restrict back to the
rectangle. This gives a test $T_0$ without weight-$r$ gates and
a correlation of magnitude $\lambda$ satisfying
\begin{equation}\label{BR:eq:account}
 \log(1/\lambda)\le C_r\big(D_r+1+\log(1/\alpha)\big).
\end{equation}
If $r=2$ keep this test for the final step.

For $r\ge3$ apply Cauchy--Schwarz in $x$ to the last correlation
and expand the square of the inner $y$-average. The result is
\[
 \lambda^2\le \frac1M\sum_{|l|<M}
 \E_{x,y} |U(x)|^2 V_l(y)
  e\big(\ell(a_x)(P(y+l)-P(y))/M\big)
       T_0(n+4Nl)\ol{T_0(n)},
\]
where $n=x+4Ny$ and
$V_l(y)=\ind_{[M]}(y+l)V(y+l)\ol{V(y)}$, defining $V=0$
off $[M]$. The sum is real and the $l=0$ contribution is at most
$1/M$. If $\lambda^2\le2/M$ we stop. Otherwise some nonzero
$|l|<M$ gives an average of magnitude at least $\lambda^2/4$.
On the contributing inputs both arguments of the test are in $[p]$.
Apply Lemma~\ref{BR:lem:diff} and take one term. We have
\eqref{BR:eq:stage} at order $r-1$ with
\[
       D_{r-1}\le3D_r,\qquad
       \alpha_{\rm new}\ge 2^{-D_r}\lambda^2/4.
\]
The new polynomial $P(y+l)-P(y)$ has degree $r-2$ and leading
coefficient the previous one times $(r-1)l$. This is nonzero
modulo $M$, since $M>j$ is prime and $0<|l|<M$.

There are at most $j-2$ differences. Thus $D_r\le3^{j-r}D$ and
every application of \eqref{BR:eq:account} gives
\[
           \log(1/\lambda)\le C'_j(D+1+\log(1/\rho)).
\]
In the stopping case this is at least $\tfrac12\log(M/2)$ on the
left, which already gives $D+1+\log(1/\rho)\gg_j k\log k$.

Otherwise at order two write $P(y)=cy+c'$ and absorb the constant
term into $U$. Apply Lemma~\ref{BR:lem:fibre} with
$\theta(x)=c\ell(a_x)/M$ and $b=4N$. Its hypotheses now hold
since every remaining gate has weight one.
For $d\le 2\cdot 3^{j-2}D$ affine floors, \eqref{BR:eq:approx} holds on
a set $S'$ of size
\[
         |S'|\ge N\exp\big(-O_j(D+1+\log(1/\rho))\big).
\]
As $c$ is a unit modulo $M$, Proposition~\ref{BR:prop:prediction}
implies
\[
       \tfrac1{16}k\log k
            \le O(k)+O_j(D+1+\log(1/\rho)).
\]
For sufficiently large $k$ this gives the same lower bound as in
the stopping case, which rearranges to \eqref{BR:eq:main}. All data
in \eqref{BR:eq:primes}, \eqref{BR:eq:kernels} and \eqref{BR:eq:witness}
were fixed before choosing any test. Their choice works for all
orders in a fixed finite list once $k$ is sufficiently large.
\end{proof}

\section{Consequences and scope}\label{BR:sec:scope}

\begin{corollary}\label{BR:cor:mass}
Suppose a function $F$ on the representatives has
$|\E f_j F|\ge \rho>0$ and is approximated in mean absolute error
at most $\epsilon<\rho$ by an absolutely summable combination
$\sum_\nu c_\nu T_\nu$ of scalar tests of degree at most $j$, each of
rank at most $D$. Then
\[
 \sum_\nu|c_\nu|\ge
       (\rho-\epsilon)\exp\big(c_j k\log k-C_j(D+1)\big).
\]
\end{corollary}
\begin{proof}
The approximant has correlation at least $\rho-\epsilon$ by
$|f_j|\le1$. Apply \eqref{BR:eq:main} term by term.
\end{proof}

For instance the rank-$(k+2)$ Gaussian witness in
Theorem~\ref{BR:thm:main} requires absolute coefficient mass
$\exp(\Omega_j(k\log k))$ in any such approximation of rank $O_j(k)$
at error at most half its correlation. The margin in the error
condition is relevant here.

The scalar obstruction also permits a product of uniformly bounded
variation factors of individual gates, with a change in constants.
Indeed, on a finite ordered set of observed values, a function of
supremum norm at most one and variation at most $V$ is its initial
value plus a sum of terminal interval indicators times successive
differences. The absolute coefficient sum is at most $1+V$.
Expanding one such factor per gate and intersecting intervals thus
costs at most $(1+V)^D$. In particular this includes rescalings
and translates of a fixed smooth compactly supported function of
one variable, bounded by one. This argument does not control a
general joint function of many gate values.

\subsection*{The interval norm}
The same example works on the integer interval $[p]$. Use
\[
 \norm{f}_{U^s[p]}
 =\norm{f\,\ind_{[p]}}_{U^s(C_{8p})}/
  \norm{\ind_{[p]}}_{U^s(C_{8p})}
\]
with zero extension. The denominator lies in $[1/8,1]$. All
two-face equalities on the support still hold over the integers.
The numerator for $f_j$ is therefore the norm of its support
indicator in $C_{8p}$. It lies between $\sigma/8$ and
$(\sigma/8)^{1/2^{j+1}}$, where $\sigma$ is as in
Section~\ref{BR:sec:examples}. The correlations, taken on $[p]$,
are unchanged. The positive test is the restriction of the
$p$-periodic test already constructed.

\subsection*{A consequence for Heisenberg readouts}
At $j=2$ the distinction can be seen even within a single family
of nilmanifolds. Equip the standard real Heisenberg group with law
\[
 (a,b,c)(a',b',c')=(a+a',b+b',c+c'+ba')
\]
and take the right quotient by the integer lattice. Use $d$ copies
of this group. On a linear orbit, before reduction to a fundamental
cube, the block coordinates $A(n),B(n),C(n)$ are respectively affine,
affine and quadratic. A fundamental representative has coordinates
\[
 \left(\{A(n)\},\{B(n)\},\{C(n)-B(n)\lfloor A(n)\rfloor\}\right).
\]
Indeed, right multiplication by an integer triple reduces the
horizontal components and adds the indicated cross term in the
center. Every ordinary Fourier monomial in the $3d$ cube coordinates,
pulled back to this orbit, is a scalar quadratic test of rank at most
$2d$. The outer braces disappear at integer frequencies, and
$\lfloor A\rfloor=A-\{A\}$.

It follows from Corollary~\ref{BR:cor:mass} that on \emph{any} such
orbit with $d=O(k)$, a readout correlating by $\rho\ge e^{-O(k)}$
with $f_2$ requires absolute Fourier coefficient sum at least
$\exp(\Omega(k\log k))$ in any cube trigonometric approximation
of mean absolute error at most $\rho/2$ on that orbit. The claim
concerns the joint Fourier expansion. It does not impose a bound
on a vertical expansion with unrestricted horizontal coefficients.

To see directly that normalized Lipschitz readouts can succeed,
choose $k$ independent uniform characters on $C_p$. With
$r=p^{-1/k}/10$, a fixed nonzero difference maps to a vector
of circle sup norm at most $r$ with probability at most
$(2r+1/p)^k$. A union bound over the $p-1$ differences gives
a choice separating all points by at least $r$. Use these
characters in the first horizontal coordinates, taking all other
coordinates zero. On this orbit prescribe the values
$(r/10)\overline{f_2(n)}$. Their real and imaginary parts have
Lipschitz seminorm at most $1/5$ on the horizontal torus with
its sup distance. Extend each by the infimum of its given values
plus $1/5$ times distance to the corresponding point, and clip to
$[-r/10,r/10]$. The resulting complex function has supremum norm
plus Lipschitz seminorm less than one. The horizontal projection
is $1$-Lipschitz for the quotient chain metric in which a step
costs the smaller of the coordinate sup norms of the displacement
and its inverse, since either bounds horizontal movement. The
correlation is $r\sigma/10=e^{-O(k)}$.
This last construction uses the size of the particular modulus
in~\eqref{BR:eq:primes}. It provides no inverse theorem uniform in
the modulus.

\endgroup

\papertitle{Integer sumsets and entropy}\label{PFR:part}
The dimension of a generalized progression and the number of its
parameters present different difficulties. To keep track of the
latter, we count lattice points before taking the integer image.
We first give two equivalent formulations of the convex progression
conjecture over the integers. We then study bounded lifts of defects
of additivity, and give two entropy estimates. The reductions require
no inverse theorem for Gowers norms. The polynomial volume estimate
for arbitrary integer sets remains open.

\section{A bounded-diameter reduction for integer Freiman--Ruzsa}
\label{FD:section}

Write $K\ge2$, $L=\log_2(2K)$ and $J=L\log_2 L$. A convex progression
in $\Z^b$ is $U(C\cap\Z^r)$, with $U$ integral linear and $C$ a bounded
closed origin-symmetric convex body. Its rank is $r$ and its size is
$|C\cap\Z^r|$, counting all representations. Write $\mathcal P(A,K)$
for the conclusion that $A$ is covered by $K^{O(1)}$ translates of one
such progression of rank $O(L)$ and size $K^{O(1)}|A|$.

\begin{theorem}\label{FD:main}
For finite nonempty $A\subset\Z$ with $|A+A|\le K|A|$, the following
versions of $\mathcal P(A,K)$ are equivalent.
\begin{enumerate}
\item The assertion for all $A$.
\item The assertion for $|A|\le 2^{CJ}$.
\item The assertion for $A\subset[0,2^{CJ}]$.
\end{enumerate}
In either restriction any one fixed $C>0$ suffices.
\end{theorem}

We first separate a large set into a bounded number of real character
coordinates and a label with few possible values. The label can be very
large as an integer. A second argument, using random characters and a
finite list of ellipsoids, removes this dependence on its magnitude.

\subsection*{Conventions}
All logarithms here are binary. Polynomial means $K^{O(1)}$ and
popular means a proportion $K^{-O(1)}$. We may enlarge the doubling
bound $K$ to any fixed power, which also allows arbitrarily large fixed
$C$ in the hypotheses. We use Pl\"unnecke--Ruzsa
\cite[Theorem~1.2]{Petridis} for fixed signed sums of sets of polynomial
doubling. For positive integers $a$,
\[
 |aC\cap\Z^r|\le (2a+1)^r |C\cap\Z^r|.
\]
Indeed, in each residue class modulo $2a+1$ subtract one point and
divide by $2a+1$. Linear constraints cutting out flat bodies are allowed,
by thickening slightly without adding lattice points. A popular subset
$A'$ in a translate suffices. A maximal disjoint family of $x+A'$,
$x\in A$, has at most $|A+A|/|A'|$ members and its centers plus
$A'-A'$ cover $A$.

We will use integer encodings $e(w)=\sum_{i=1}^b w_i B^{i-1}$ for
vectors with $|w_i|\le R$, taking $B=\lceil10(R+1)\rceil$.
This preserves doubling by uniqueness on the doubled box. When
$b=O(L)$ we can pull a scalar progression back to vectors at polynomial
cost. Subtract a fixed hit, double its parameter body and adjoin
integer variables $|w_i|\le2R$ with $e(w)=Uu$, where $u$ is the
parameter and $U$ the scalar map. There is at most one $w$ for each $u$.

\subsection*{A sparse lift}
The following argument uses the entropy method of
\cite[Propositions~2.11 and~2.13]{Rag}. We give details since the
rank and the density loss enter differently.

\begin{lemma}\label{FD:sparse}
Let $A_0\subset\Z^b$ have size $M$ and polynomial doubling.
There is $S\subset A_0$ of size at least $M2^{-O(J)}$ and a lift
$\ell$ retaining the original coordinates and preserving all two-sum
equalities on $S$. Its differences generate a lattice $\mathcal L$ of
rank $O(L)$ and their convex hull $C$ satisfies
$|\mathcal L\cap C|\le M2^{O(J)}$.
\end{lemma}

\begin{proof}
Minimize $D_1-\lambda S_1$ over two probability laws $X,Y$ supported
on $A_0$, where $nX$ denotes a sum of independent copies and
\[
 S_n=\ent(nX)+\ent(nY),\qquad
 D_n=\ent(nX-nY)-S_n/2,\qquad \lambda=1/(100\log L).
\]
Existence follows by compactness. Comparison with uniform laws gives
$D_1+\lambda(2\log M-S_1)=O(L)$, so $\ent(X)\ge\log M-O(J)$.
For $n\ge2$ condition each first summand on its own total. Their
conditional entropies sum on average to $S_1+S_{n-1}-S_n$.
The first and remaining differences are independent and determine
the total difference. Conditioning the first difference further on
both totals shows that $D_1+D_{n-1}$ is at least $D_n$ plus the mean
conditional distance $D_1$ of the two posterior laws. By minimality
this last mean is at least $D_1-\lambda(S_n-S_{n-1})$. Hence
\[
 D_n\le b_n:=D_1+\lambda(S_n-S_1),\qquad S_{2n}-S_n\le8D_n.
\]
For the second bound use the entropic triangle inequality through
$nY$ for the self-distance of $nX$, and conversely, together with
$\ent(Z+Z')\le2\ent(Z-Z')-\ent(Z)$ for iid copies. The latter follows
by starting with $-Z''$ and adding $Z,Z'$ with diminishing entropy
increments. These inequalities are also in
\cite[Proposition~A.6]{Rag}. Thus $b_{2n}\le(1+8\lambda)b_n$, giving
$\ent(nX)-\ent(X)=O(J)$ for $n\le L^{16}$.

Take $n=\lceil L^{12}\rceil$, $l=\lceil L^2\rceil$, for large $L$.
The next entropy increment $O(J/n)$ is the mean relative entropy
of $x+nX$ from $(n+1)X$. By Pinsker's inequality
\cite[Theorem~A.4]{Rag} and Markov, on a set $S$ of $X$-mass at
least half these translates have pairwise total variation distance
$O(\sqrt{J/n})$. Conditioning on membership gives the claimed size.
Put
\[
 \Omega=\{\xi\in\T^b:|\E e(\xi\cdot nX)|\ge1/2\}.
\]
The chord bound gives $\|\xi\cdot(x-y)\|_{\T}\le L^{-4}$ for
$x,y\in S$, $\xi\in\Omega$. With $V$ independent uniform on $A_0$,
diminishing increments give
\[
 \ent((ln)X+V)\le\ent(X+V)+\ent((ln)X)-\ent(X)
 \le\log M+O(J),
\]
where $ln$ is the product. The collision probability is at least
$M^{-1}2^{-O(J)}$ by Jensen. Parseval bounds it above by
$|\Omega|+4^{-l}/M$, using the Fourier transform of $V$ off
$\Omega$. Thus normalized Haar measure satisfies
$|\Omega|\ge M^{-1}2^{-O(J)}$.

Adjoin to $x$ the centered real values of $\xi\cdot(x-x_0)$ for
all $\xi\in\Omega$, with $x_0\in S$ fixed. The short arcs preserve
two-sum equalities. The difference group is discrete in its finite
dimensional span with the sup norm: a small element projects to zero
in $\Z^b$, so all its added coordinates are small integers.
On lattice points with added coordinates in $[-1/8,1/8]$ projection
is injective, and the Fourier transform of $1_\Omega$ at each image
has modulus at least $|\Omega|/\sqrt2$. Thus at most $2/|\Omega|$
such points exist, proving the count.

If the rank is at least $r=\lceil C_1L\rceil$, choose $r$ actual
lifted differences independent modulo $q\mathcal L$, where $q$ is
a power of two in $[L,2L)$: independence modulo two suffices by
successive division. Their combinations with coefficients in
$[0,q)\cap\Z$, plus $q(\ell(x)-\ell(x_0))$ for $x\in S$, give
$q^r|S|$ distinct points of added widths at most $q(r+1)L^{-4}<1/8$.
This contradicts the count for large fixed $C_1$. Bounded $L$ is
handled by increasing the input bound to a fixed constant.
\end{proof}

\begin{lemma}\label{FD:basis}
For a full lattice $\Lambda$ in dimension $r$ and a symmetric convex
body $C$, some basis $b_i$ of $\Lambda^*$ satisfies
\[
 \sum_i\log(2+\sup_C|b_i|)\le\log|\Lambda\cap C|+O(r\log(2r)).
\]
\end{lemma}
\begin{proof}
In positive rank use a maximal determinant frame in $C$ as coordinates.
Then $r^{-1/2}B_2\subset C\subset\sqrt r B_2$ by Cramer's rule.
Let $\lambda_i,\mu_i$ be increasing Euclidean successive minima of
$\Lambda,\Lambda^*$. We have $\lambda_i\mu_{r+1-i}\ge1$ by integral
pairing and $\prod_i\lambda_i\mu_i\le(C_2r)^r$. Indeed in an orthonormal
frame adapted to primal minima vectors the open ellipsoid of semiaxes
$\lambda_i$ contains no nonzero lattice point, by considering its last
nonzero coordinate. Half of it packs modulo $\Lambda$. Apply the
same argument to the dual and use the inscribed cube in the unit ball.
Thus $\prod_i\max(1,\mu_i)\le(C_2r)^r\prod_i\max(1,1/\lambda_i)$.
Primal minima vectors with integer coefficients between zero and
$\lfloor r^{-3/2}/\lambda_i\rfloor$ give distinct points in $C$,
bounding the latter product by $r^{3r/2}|\Lambda\cap C|$.
For independent dual minima vectors $v_i$, take the successive
intersections of their span flag with $\Lambda^*$. Each quotient
is infinite cyclic. Its generator lifts, after choice of sign and
subtraction of earlier $v_j$, to
$v_i/h_i+\sum_{j<i}a_jv_j$ with $h_i\ge1$ integral and $|a_j|\le1/2$.
These lifts form a basis with norms at most $(1+i/2)\mu_i$, as needed.
\end{proof}

\subsection*{From small cardinality to arbitrary sets}
Assume (2) of Theorem~\ref{FD:main}. Given $A$ as in (1), put
$N=20|2A-2A|\le20K^4|A|$. Choose $\theta\in\T$ with
$\|\theta h\|_\T>3/N$ for every nonzero $h\in2A-2A$ by the union
bound. Restrict to one quarter interval for $\{N\theta a\}$,
keeping at least $|A|/4$ points. The map
$a\mapsto x=\lfloor N\{\theta a\}\rfloor\bmod N$ is a Freiman
two-isomorphism there. Equal pair sums give an integral difference of
rounding errors of modulus less than one, and equal modular sums force
$\|\theta h\|_\T<1/N$. Write $\phi:D\to A$ for the inverse on the
image $D\subset C_N=\Z/N\Z$. Its ordinary graph has polynomial
doubling, allowing two horizontal carries.

Apply Lemma~\ref{FD:sparse} to this graph. In the resulting lattice let
$\Lambda$ be the kernel of the horizontal projection modulo $N$.
Translating $\Lambda\cap C$ by one anchored difference for every
retained point gives disjoint subsets of $\mathcal L\cap2C$. Hence
$|\Lambda\cap C|\le 2^{O(J)}$. The forms of Lemma~\ref{FD:basis}
on anchored differences reduce modulo one to affine characters of $x$:
they are integral on the kernel, and characters of subgroups of
$C_N$ extend. The vertical coordinate is an integral linear form
in these coordinates up to translation, by evaluation on the primal
basis of $\Lambda$. Consequently on the sparse subset
\[
 \phi(x)=\alpha\cdot\{\beta x\}+u_0(x),\quad
 \alpha\in\Z^r,\quad N\beta\in\Z^r,\quad |\im u_0|\le 2^{O(J)}.
\]
Braces act coordinatewise. Indeed the possible integer parts are
bounded by the product of the widths, and removing the affine shifts
costs one further carry per coordinate.

The same formula holds on all $D$ with a label $u$ of range size
$2^{O(J)}$. To see this, cover the modular graph by translates of the
sparse graph minus itself, using at most $2^{O(J)}$ centers by the
disjoint-translate argument. The new label is determined by a center,
two old labels and at most three carries per coordinate. Crucially
\[
 G=\{(x,Nu(x)):x\in D\}\subset C_N\times\Z
\]
has polynomial doubling: at fixed original graph sum the new label
sum has at most $2^r$ choices by fractional carries. The number of
centers does not enter this estimate.

\parhead{Predicting a label}
Let $E$ be a largest fibre of $Nu$, $\eta=|E|/N$, so
$\log(1/\eta)=O(J)$. Adding one point per label to the doubled fibre
gives $|\im u|\,|E+E|\le|3G|$, so $B=|E+E|/|E|$ is polynomial.
Also $R=\{v:(0,v)\in2G-2G\}$ has polynomial size by adding $G$.
When $x,y\in D$ and $x-y\in E-E$, we have $Nu(x)-Nu(y)\in R$.

Use normalized Fourier analysis on $C_N$. Put $\sigma=(2B)^{-1/2}$
and $S=\{\xi:|\widehat{1_E}(\xi)|\ge\sigma\eta\}$.
The fourth moment is at least $\eta^3/B$ by Cauchy--Schwarz on
$E+E$, with at most half this bound off $S$ by Parseval. Thus
$(2B\eta)^{-1}\le|S|\le2B/\eta$. For $s\in S-S$ the product
$g_s(\xi)=\widehat{1_E}(\xi)\widehat{1_E}(\xi-s)$ has inverse
transform supported on $E+E$. Cauchy--Schwarz gives
\[
 \sigma^4\eta^4\le\|g_s\|_\infty^2\le B\eta\sum_\xi |g_s(\xi)|^2.
\]
Summing over $s$ yields $|S-S|\le B/(\sigma^4\eta)$, so $S$ has
polynomial doubling.

Apply (2) to the ordinary representatives of $S$, which cost at most
a factor two in doubling. One translate of a progression of rank
$O(L)$ and size $2^{O(J)}$ captures a popular subset $T$ of $S$.
Apply Lemma~\ref{FD:basis} to its parameter lattice. Split the integer
coordinates into signed base $b=\lceil L\rceil$ digits. Their total
number is $O(L+J/\log b)=O(L)$, and the original readout is integral
in this basis. Including one generator for the translate gives
\[
 T\subset\left\{\sum_{i=1}^d m_i\gamma_i:|m_i|\le b,\ m_i\in\Z\right\},
 \qquad d=O(L),\qquad
 \sum_{\xi\in T}|\widehat{1_E}(\xi)|^2\ge\eta K^{-O(1)} .
\]
Here $\gamma_i\in C_N$. Set $p=100(1+d)b$, let
$\gamma(x)=\Gamma x=(\gamma_i x/N)_i\bmod1$, and put
\[
 H=\{x:\|\gamma(x)\|_\infty\le1/p\},\qquad
 w=\frac{1_H*1_{-H}}{(|H|/N)^2},\qquad c_E=\frac{1_E*1_{-E}}\eta .
\]
Both transforms are nonnegative and $\widehat w\ge1/2$ on $T$ by
the choice of $p$. Thus the transform of $wc_E$ is nonnegative and
\[
 \E_{x,y}1_D(x)1_D(y)w(x-y)c_E(x-y)
 \ge (|D|/N)^2\E wc_E\ge K^{-O(1)} .
\]
Since $w\le N/|H|$ is supported on $H-H$ and $c_E\le1_{E-E}$, there
are at least $N|H|K^{-O(1)}$ such pairs with both differences allowed.

Partition by $q(x)=\lfloor p\{\Gamma x\}\rfloor$, and write
$Q=q(C_N)$. Each cell contains at most $|H|$ points. Conversely
$|H|\le5^d N/|Q|$ by adding $H$ to one representative per cell
and counting neighboring cells. For each cell let $m_q$ be the
largest number of points of $D$ there sharing a label. For fixed
$x$ a good $y$ has one of at most $7^d$ neighboring cells and one
of at most $|R|$ labels. Summing first over $x$ gives
\[
 N|H|K^{-O(1)}\le7^d|R|\,|H|\sum_q m_q .
\]
Keep one maximizing label $v(q)$ and discard cells with
$m_q<N/(P|Q|)$ for a sufficiently large polynomial $P$. The
remaining graph $B_0$ of $(q,v(q))$ has size at least $|Q|/K^{O(1)}$
and polynomial doubling. Indeed each sum in $B_0+B_0$ gives at least
$N/(P|Q|)$ distinct sums in $G+G$ by varying one summand in a fixed
cell pair. Each sum in $G+G$ permits at most $4^d$ cell sums by carries.

\parhead{Reassembly}
Since $|B_0|\le p^d=2^{O(J)}$, apply (2) again after integer encoding,
using any sufficiently large radix. Pull back to the vector graph
as above. Some translate of a progression with parameter body $W$
and map $(U_q,U_v)$ hits a popular fraction of $B_0$, hence a popular
fraction of $D$ by the cutoff. Subtract a fixed hit. Use integer
variables $z\in2W$, $|t|\le N$, $j\in\Z^d$, $h\in\Z^r$, $a\in\Z$
subject to
\[
 \|p(\Gamma t-j)-U_qz\|_\infty\le1,\qquad
 \|\beta t-h\|_\infty\le1,\qquad
 Na=N\alpha\cdot(\beta t-h)+U_vz .
\]
These bounded symmetric constraints contain the chosen differences,
with $a$ the original output difference. At fixed $z$, feasible $t$'s
differ modulo $N$ by elements of $\{x:\|\gamma(x)\|_\infty\le2/p\}$,
of size at most $7^d N/|Q|$ by the same neighbor count. Each residue
has at most three representatives, each floor coordinate at most
three choices, and $a$ at most one. Since $|W\cap\Z^{\dim W}|\le
K^{O(1)}|Q|$, the parameter count is at most $K^{O(1)}N$. Projection
to $a$ and covering prove (1).

\subsection*{From bounded diameter to small cardinality}
Assume (3), and let $M=|A|\le2^{CJ}$. Choose $D=\lceil C_0L\rceil$,
$C_0>10(C+1)$, $p=\lceil L\rceil$, and independent uniform
$\theta_i\in\T$. Put
$q(a)=(\lfloor p\{\theta_i a\}\rfloor)_{i=1}^D$.
This is injective with probability at least $1-M^2(2/p)^D$, and
on that event has doubling at most $4^D K$ by carries. Encode the
grid in base $5p$. Its bit length is $O(J)$, so (3) and the vector
pullback give a progression of rank $O(D)$ and size $M2^{O(D)}$
hitting a popular fraction, up to translation.

\parhead{Counting possible tests}
By the argument of Manners \cite[Theorems~1.4 and~1.7]{FD:Manners},
we may use a translated ellipsoid at cost $2^{O(D)}$. Indeed Milman's
reverse Brunn--Minkowski inequality gives an equal-volume ellipsoid
$E$ with $\vol(C+E)\le C_3^r\vol E$ for the parameter body $C$ in
rank $r$. Packing by translates of $E/2$ covers $C\cap\Z^r$ with
$(3C_3)^r$ lattice translates of $E\cap\Z^r$, and conversely. Keep
one popular translate and restrict to the lattice span of its points.

Every resulting affine image modulo $p$ is contained in one of
$2^{O(D^2\log L)}$ sets of size $M2^{O(D)}$, listed independently
of the $\theta_i$. To see this, in positive rank choose a frame $V$
of lattice points of $E$ of largest absolute determinant $I$.
The frame cross-polytope and averaging lattice counts over translates
of $E/2$ give
\[
 2^r I/r!\le\vol E\le2^r|E\cap\Z^r|.
\]
Hence $\log I=O(D\log L)$. In coordinates $z=V^{-1}u$ the lattice
$V^{-1}\Z^r$ contains $\Z^r$ with index $I$, giving at most $I^{2r}$
possibilities: record at most $r$ cyclic factor orders of product $I$
and their generators modulo $\Z^r$, with at most $I^r$ choices for
each list of data. Every lattice point of $E$ lies in $[-1,1]^r$ in
these coordinates by Cramer's rule. Writing the ellipsoid as
$\|Tz\|_2\le1$, all column norms of $T$ are at most one. Round its
entries at mesh $1/(10r^2)$. On the cube the norm changes by at most
$1/10$, so testing the rounded norm at threshold $6/5$ inside the
cube captures all points and lies inside the doubled ellipsoid.
This costs $O(r^2\log(2r))$ bits and at most $5^r$ in cardinality.
For each lattice fix a basis and list the $p^{D(r+1)}$ affine maps
modulo $p$. Discard tests exceeding the stated size and include
singletons for rank zero. This proves the list bound.

\parhead{Dissociated tuples}
For a tuple $a_1,\ldots,a_k$ having no nonzero relation
$\sum h_i a_i=0$ with integers $|h_i|\le p$, the probability of
any prescribed tuple of grid images is at most $(C_4/p)^{Dk}$.
Indeed majorize each prescribed interval by a translate of
$C_4 F_p/p$, where
$F_p(t)=|\sum_{j=0}^{p-1}e(jt)|^2/p$ is the Fej\'er kernel.
It has mean one and is at least $4p/\pi^2$ within $1/(2p)$ of zero.
For one uniform character only the constant Fourier term of the
product survives by the relation condition. Multiply over rows.
The logarithm of the probability that any listed test captures any
such tuple is therefore at most
\[
 O(D^2\log L)+k\big(2\log M-D\log p+O(D)\big).
\]
Here we allowed $M^k$ input tuples. The parenthesis is at most
$-(D/2)\log L$ for large $L$. Choose $k=\lceil C_5D\rceil$ for
a sufficiently large fixed $C_5$. With positive probability both
injectivity and exclusion hold. Bounded $L$ needs only singletons.

Take a maximal such tuple $b_1,\ldots,b_s$ in the captured subset
of $A$. Thus $s<k$ and every retained $a$ satisfies
$ha=\sum n_i b_i$ for $1\le h\le p$, $|n_i|\le p$. Fix $h$ on a
popular subset. In each coset of the kernel of $n\mapsto\sum n_i b_i$
choose a shortest representative for $ha$, of norm at most $p\sqrt s$.
These representatives have polynomial doubling: sums with the same
output lie in one coset in twice the kernel Voronoi region, and are
distinct modulo five times the kernel since the $4/5$ dilate of that
region contains no nonzero kernel vector. Thus there are at most $5^s$
such sums per output. Their encoding needs $O(J)$ bits after translation.
Apply (3) once more and pull back the resulting progression to the
representatives. After subtracting an anchor impose the extra equation
$ha=\sum w_i b_i$ on the vector output $w$, with $a$ integral. This
adds at most one choice per parameter. Projection and covering prove
(2), completing the equivalence.

\section{A Voronoi normal form for integer convex Freiman--Ruzsa}\label{VN:sec:normal}

Write $C_N=\Z/N\Z$ and let $[x]_N\in[0,N)$ denote the integer
representative of $x$. For $F:C_N\to\Z$ put
\[
 D_F=\{F(x)+F(y)-F(x+y):x,y\in C_N\}.
\]
We give a formulation in which a single nearest-point rule applies
on the entire cyclic group. The quadratic form in this rule is
arbitrary. All implied constants below are absolute.

\begin{theorem}\label{VN:thm:equivalence}
The following assertions are equivalent, with $K\ge2$ in each.
\begin{enumerate}
\item For every finite nonempty $A\subset\Z$ with $|A+A|\le K|A|$,
there are $r=O(\log K)$, an origin-symmetric convex body
$C\subset\R^r$, and a homomorphism $B:\Z^r\to\Z$ such that
\[
 |C\cap\Z^r|\le K^{O(1)}|A|
 \quad\text{and}\quad
 A\subset T+B(C\cap\Z^r),\qquad |T|\le K^{O(1)}.
\]
\item For every $N\ge1$ and $F:C_N\to\Z$ with $|D_F|\le K$,
there are a Euclidean lattice $\Lambda$ of rank $O(\log K)$,
a surjection $\pi:\Lambda\to C_N$ and a homomorphism
$B:\Lambda\to\Z$ such that
\[
 \big|\{F(x)-Bv:x\in C_N,\ \pi v=x,\ 
       \|v\|=\min_{\pi w=x}\|w\|\}\big|\le K^{O(1)}.
\]
\item For every $N,F$ as in (2), there are $r=O(\log K)$,
$\alpha\in N^{-1}\Z^r$ of order $N$ modulo $\Z^r$,
$\beta\in\Z^r$ with $\beta\cdot\alpha\in\Z$, and a positive
definite quadratic form $Q$ on $\R^r$ such that
\[
 F(n)=\beta\cdot\big(n\alpha-\operatorname{round}_Q(n\alpha)\big)+t(n),
 \qquad |\im t|\le K^{O(1)}.
\]
Here $0\le n<N$, and $\operatorname{round}_Q(u)$ minimizes
$Q(u-z)$ over $z\in\Z^r$. The bound holds for any choice at ties.
\end{enumerate}
\end{theorem}

\begin{proof}
We use two elementary counts. For a lattice $L$ of rank $s$, a
symmetric convex body $E$ in its span and a positive integer $m$,
\begin{equation}\label{VN:eq:dilate}
 |mE\cap L|\le (2m+1)^s |E\cap L|.
\end{equation}
In each residue class modulo $(2m+1)L$, subtract one point of
$mE\cap L$ and divide by $2m+1$. This gives an injection of that
class into $E\cap L$. Also, for the closed Voronoi cell
\[
 V=\{w:\|w\|\le\|w-\ell\|\text{ for all }\ell\in L\}
\]
in the span of $L$, the only lattice point of $aV$ for $0\le a<1$
is zero. Indeed, for nonzero $\ell\in L$, a point $w\in V$
satisfies $2\langle w,\ell\rangle\le\|\ell\|^2$. The cell is
symmetric and convex by these inequalities, bounded by the covering
radius of a fundamental parallelepiped, and contains a neighborhood
of zero.

\parhead{Equivalence of (2) and (3)}
Choose a basis of $L=\ker\pi$ and write a preimage of $1\in C_N$
as $\alpha$ in that basis. Then $\Lambda=\Z^r+\Z\alpha$ in
these coordinates, and the metric gives $Q$. The linear extension
of $B$ has integer coefficient vector $\beta$ on the chosen basis
and takes integer values on $\alpha$. The shortest representatives
of $n$ are precisely the differences in (3). Conversely, use this
lattice with the metric of $Q$, send $\alpha$ to $1$ and $\Z^r$
to zero, and use $\beta$ for the readout. The order condition
makes the map well defined. Even if just one choice of minimizers
is specified in (3), replacing it changes the representatives by
elements of $2V\cap L$. These number at most $5^r$ by reduction
modulo $5L$, since $(4/5)V\cap L=\{0\}$.

\parhead{From (1) to a dense family of short representatives}
Encode the graph by the set
\[
 U=\{[x]_N+10N F(x):x\in C_N\}\subset\Z.
\]
It has size $N$ and doubling at most $2K$: a sum is determined
by the input sum modulo $N$, its carry, and one member of $D_F$.
By (1) and Manners's equivalence of the convex and ellipsoid
formulations \cite[Theorem~1.4]{FD:Manners}, some translate of
$\ell(E_0\cap\Z^k)$ contains at least $N/K^{O(1)}$ members of $U$.
Here $k=O(\log K)$, $\ell:\Z^k\to\Z$ is additive,
$E_0=\{u:Q_0(u)\le1\}$ is an ellipsoid, and
$|E_0\cap\Z^k|\le K^{O(1)}N$. We charge the count before
projection throughout.

Subtract a fixed hit at $x_0$ and one of its parameters. In the lattice
\[
 \Lambda=\{(u,a)\in\Z^k\times\Z:a\equiv\ell(u)\pmod{10N}\}
\]
take $\pi(u,a)=a\bmod N$, $B(u,a)=(\ell(u)-a)/(10N)$ and
$\|(u,a)\|^2=Q_0(u)+a^2/N^2$. For each retained $x$, the parameter
difference $u$ belongs to $2E_0$, and $a=[x]_N-[x_0]_N$ satisfies
the congruence. Thus for a set $S\subset H=\pi\Lambda$ of size
at least $N/K^{O(1)}$, there are $q_s\in\Lambda$ with
\[
 \|q_s\|\le3,\qquad \pi q_s=s,\qquad
 Bq_s=F(x_0+s)-F(x_0)\quad(s\in S).
\]
The ball of radius $12$ in $\Lambda$ contains at most
$3\cdot25^k |E_0\cap\Z^k|$ points by \eqref{VN:eq:dilate},
since each $u$ permits at most three choices of $a$.

\parhead{From a dense family to the entire group}
Let $E$ be the ball of radius $3$ and $V$ the Voronoi cell of
$L=\ker\pi$. We claim
\begin{equation}\label{VN:eq:kernel}
 |L\cap(4E+2V)|\le 8^{k+1}|L\cap 2E|
 \le 8^{k+1}|\Lambda\cap4E|/|S|\le K^{O(1)}.
\end{equation}
Indeed, subtraction within each class modulo $8L$ and division by
eight gives a point of $L\cap(E+V)$. If $\ell'=e+w$ is such
a point with $e\in E$, $w\in V$, then
$\|w\|\le\|w-\ell'\|=\|e\|$, so $\ell'\in2E$.
For the second inequality, the translates $q_s+(L\cap2E)$ are
disjoint in $\Lambda\cap4E$.

Choose a maximal disjoint family $t+S$, $t\in X\subset H$.
Then $|X|\le |H|/|S|$ and $H=X+S-S$. Fix shortest
representatives $v_t$ of the centers. For $h=t+s-s'$ and
\emph{any} shortest representative $v$ of $h$,
\[
 v-v_t-q_s+q_{s'}\in L\cap(4E+2V).
\]
Comparing $h+(x_0+s')=t+(x_0+s)$ shows that
\[
 F(h)-Bv\in F(t)-Bv_t+D_F-D_F-B\big(L\cap(4E+2V)\big).
\]
By \eqref{VN:eq:kernel} this gives the desired bound on $H$.

Write $q=[C_N:H]\le N/|S|$. To make the projection onto,
adjoin one orthogonal integer coordinate $j$, send $(v,j)$ to
$\pi v+j$ modulo $N$ and leave the readout unchanged.
Give the new unit vector squared length greater than the squared
covering radius of $L$. For a prescribed input $x$, the allowable
$j$ form one residue class modulo $q$. A minimizing $j$ must have
least absolute value in that class, since any increase in $j^2$
costs more than the maximum squared length needed in the old
component. There are at most $q+1$ such integers altogether.
The old component minimizes over $x-j\in H$, and
$F(x)\in F(x-j)+F(j)-D_F$. This proves (2).

\parhead{From (2) to (1)}
Let $A$ be as in (1). We use
$|iA-jA|\le K^{i+j}|A|$ for $i+j\ge2$ by
\cite[Theorem~1.2]{Petridis}. Put $N=12|2A-2A|$.
Choose $\theta\in\R/\Z$ with $\|\theta b\|_{\R/\Z}>3/N$
for all nonzero $b\in2A-2A$. Each excluded event has Haar
measure $6/N$, so the union bound suffices.
Keep at least $|A|/4$ inputs $a$ for which $\{N\theta a\}$
lies in one fixed quarter interval. Map them to
$x=\lfloor N\{\theta a\}\rfloor\bmod N$. This preserves
and reflects two-term sum equalities. In fact the signed rounding
error of any two pairs has magnitude less than one. An original
equality makes it integral, hence zero, and a modular equality
gives $\|\theta b\|_{\R/\Z}<1/N$ for the original difference
$b$ of sums, forcing $b=0$. In particular the map is injective.

Let $S\subset C_N$ be the image, $\phi:S\to A$ the inverse,
and $E$ its graph. Then $|E+E|\le K|A|\le4K|E|$.
Choose a maximal family of disjoint translates $t+S$ with centers
$T\subset C_N$, starting with a fixed $s_0\in S$ as one center.
Thus $|T|\le N/|S|\le48K^4$ and every $x$ has a representation
$x=t+s-s'$. Choose one such representation per $x$ and put
$F(x)=\phi(s)-\phi(s')$, using $(t,s,s')=(s_0,x,s_0)$ on $S$.
Its graph $G$ lies in $(T\times\{0\})+E-E$. The sets
$(0,d)+E$, $d\in D_F$, are disjoint in $2G-G+E$, since $E$
is a graph. Therefore
\[
 |D_F|\,|E|\le |T|^3|4E-3E|\le |T|^3(4K)^7 |E|.
\]

Apply (2) with this polynomial bound. In the resulting lattice of
rank $r=O(\log K)$ let $V$ be the Voronoi cell of the kernel.
Each coset of the kernel has at most $3^r$ points in $V$, since
two in the same residue class modulo three times the kernel would
give a kernel vector in $(2/3)V$ after subtraction and division.
Thus $|V\cap\Lambda|\le3^r N$. Since $F=\phi-\phi(s_0)$ on $S$,
one translate of $B(V\cap\Lambda)$ contains a subset $A'\subset A$
of size at least $|A|/K^{O(1)}$. A maximal disjoint family of
translates of $A'$ with centers in $A$ has at most
$|A+A|/|A'|$ members, and its centers plus $A'-A'$ cover $A$.
Now $A'-A'\subset B(2V\cap\Lambda)$, whose parameter count
is at most $5^r3^r N$ by \eqref{VN:eq:dilate}. Choosing a lattice
basis and using $N\le12K^4|A|$ proves (1).
\end{proof}

\section{Bounded lifts from a randomized addition chain}\label{AC:sec}

Let $G$ be a finite abelian group and let $q\ge2$ be an integer with
$qG=0$. Write $\ent$ for Shannon entropy in bits, and let $X,Y,Z$ be
independent uniform elements of $G$. For a symmetric function $b$ on
$G^2$ define its associator by
\[
 A(x,y,z)=b(x,y)+b(x+y,z)-b(x,y+z)-b(y,z).
\]
Write $\delta f(x,y)=f(x)+f(y)-f(x+y)$. The identity $A=0$ for
$b=\delta f$ follows by cancellation. We give a quantitative converse
for real vector spaces, measuring the error by its entropy.

\begin{theorem}\label{AC:thm}
Let $E$ be a nonempty origin-symmetric convex set in a real vector
space, let $b:G^2\to E$ be symmetric, and put $h=\ent(A(X,Y,Z))$.
Suppose an addition chain starts at $1$ and reaches $q$ in $\ell$
steps, each step adjoining the sum of two earlier entries, possibly
equal. There exist $f,g,k:G\to 3E$ such that
\begin{equation}\label{AC:three}
 \ent\big(b(X,Y)-f(X)-g(Y)+k(X+Y)\big)\le 12\ell h.
\end{equation}
One may also use a single $f:G\to 3E$, with
\begin{equation}\label{AC:one}
 \ent\big(b(X,Y)-\delta f(X,Y)\big)\le (1+180\ell)h .
\end{equation}
If $b$ takes values in a lattice $\Lambda$, all three functions may
be taken in $q^{-1}\Lambda$. In particular one may take
$\ell\le 2\lfloor\log_2 q\rfloor$.
\end{theorem}

The averaging identity for an exact cocycle uses all partners of
each input. Here each step uses only a bounded number of associator
values. The random translations below ensure that each of these is
sampled on a uniform triple, even when doubling is singular on $G$.

\begin{proof}
For $a,b_0,c,d\in G$ put
\[
 T(a,b_0,c,d)=b(a,b_0)+b(c,d)+b(a+b_0,c+d)
\]
and write $C(a,b_0,c,d)=T(a,b_0,c,d)-T(a,c,b_0,d)$. Expanding and
using symmetry gives
\begin{equation}\label{AC:exchange}
 \begin{aligned}
 C(a,b_0,c,d)
   ={}& A(a,b_0,c+d)-A(a,c,b_0+d)\\
      &-A(b_0,c,d)+A(c,b_0,d).
 \end{aligned}
\end{equation}
For four independent uniform inputs, each triple on the right is
itself independent uniform. Thus the entropy of $C$ is at most $4h$.

At each entry $n$ construct maps
\[
 U_n(x)=nx+R_n,\quad V_n(y)=ny+S_n,\quad
 W_n(z)=nz+R_n+S_n
\]
and real vector functions $f_n,g_n,k_n$ on $G$. Start with
$R_1=S_1=0$ and all three functions zero. At a step $n=i+j$ take
four fresh independent uniform elements $r,w,s,t$ of $G$, independent
of the inputs and all previous choices. Set
\[
 R_n=R_i+R_j+r+w,\qquad S_n=S_i+S_j+s+t.
\]
Abbreviate $u=U_i(x)$, $u'=U_j(x)$, $v=V_i(y)$ and $v'=V_j(y)$.
With
\[
 D(a,a';r,w)=b(a,r)+b(a',w)+b(a+r,a'+w)
\]
define
\[
 \begin{aligned}
 f_n(x)&=f_i(x)+f_j(x)+D(u,u';r,w),\\
 g_n(y)&=g_i(y)+g_j(y)+D(v,v';s,t),\\
 k_n(z)&=k_i(z)+k_j(z)+D(W_i(z),W_j(z);r+s,w+t).
 \end{aligned}
\]
Each function takes values in $3(n-1)E$ by induction. The expression
for $k_n(x+y)$ uses $W_i(x+y)=u+v$ and $W_j(x+y)=u'+v'$.

Consider the errors
\[
 H_n= n b(x,y)-b(U_n(x),V_n(y))-f_n(x)-g_n(y)+k_n(x+y).
\]
We have $H_1=0$. Substitution and grouping the terms into three
exchanges gives
\begin{equation}\label{AC:recursion}
 \begin{aligned}
 H_n={}&H_i+H_j-b(r,s)-b(w,t)\\
       &-C(u,r,v,s)-C(u',w,v',t)\\
       &-C(u+r,u'+w,v+s,v'+t).
 \end{aligned}
\end{equation}
Indeed the first two exchanges compare adding the translations
separately with adding them after forming $u+v$ and $u'+v'$.
Their terms $b(u+r,v+s)$ and $b(u'+w,v'+t)$ cancel against the
third exchange.

Before fixing the translations, all three exchanges have four
independent uniform arguments. For the first two, the two sides use
independent inputs and disjoint families of translations. Each old
entry is uniform, since at $1$ it is the original input and at every
later step it received a fresh uniform translation. For the third
exchange, condition on all old entries and use the four fresh
translations. This also proves the assertion when $i=j$.

Let $\mathcal R$ record the three exchange values at each step,
and let $\mathcal M$ record the translations. By subadditivity and
\eqref{AC:exchange},
\[
 \ent(\mathcal R\mid\mathcal M)\le\ent(\mathcal R)\le12\ell h .
\]
Fix translations for which the conditional entropy is at most this
bound. The input pair remains independent uniform. Equation
\eqref{AC:recursion} now determines $H_q$ from $\mathcal R$.
An earlier entry used twice requires just its original record.
Since $qG=0$, $b(U_q(x),V_q(y))$ is constant. Dividing by $q$ and
taking $(f,g,k)=(f_q,g_q,k_q)/q$ proves \eqref{AC:three}, including
the range and lattice claims.

For the single function put
$e(x,y)=b(x,y)-f(x)-g(y)+k(x+y)$ and $a=\ent(e(X,Y))$.
By symmetry, $(g-f)(X)-(g-f)(Y)=e(X,Y)-e(Y,X)$.
The entropy of a difference of independent variables is at least
that of either summand, by conditioning on the other. Hence
$\ent((g-f)(X))\le2a$. Set $e'(x,y)=e(x,y)+(g-f)(y)$ and $v=f-k$.
Then
\[
 b(x,y)=\delta f(x,y)+v(x+y)+e'(x,y),\qquad
 \ent(e'(X,Y))\le3a.
\]
Taking associators gives $A(x,y,z)=v(x+y)-v(y+z)+A_{e'}(x,y,z)$,
where $A_{e'}$ denotes the same four-term expression for $e'$.
The sums $X+Y,Y+Z$ are independent uniform, and each pair in
$A_{e'}$ is independent uniform. Thus $\ent(v(X))\le h+12a$ and
$\ent(b(X,Y)-\delta f(X,Y))\le h+15a$, proving \eqref{AC:one}.
Finally, after the leading binary digit of $q$, each digit takes one
doubling and at most one addition of $1$.
\end{proof}

\begin{corollary}\label{AC:lift}
Let $V$ be a finite-dimensional real vector space, $\Lambda\subset V$
a lattice, $B:\Lambda\to Y_0$ a homomorphism to an abelian group,
and $F:G\to Y_0$. Suppose $b$ in Theorem~\ref{AC:thm} takes values in
$E\cap\Lambda$. In the quotient
\[
 U=(Y_0\times V)/\{(Bn,n):n\in\Lambda\}
\]
there is a lift $P(x)=[F(x),f(x)]$, with $f(x)\in3E\cap q^{-1}\Lambda$,
such that
\[
 \ent(\delta P(X,Y))
 \le \ent\big(\delta F(X,Y)-Bb(X,Y)\big)+(1+180\ell)h .
\]
In particular if $Bb=\delta F$, the graph of $P$ has at least
$2^{-(1+180\ell)h}|G|^3$ ordered additive quadruples.
\end{corollary}

\begin{proof}
Subtracting the lattice graph element $(Bb,b)$ gives
$\delta P=[\delta F-Bb,\delta f-b]$. Subadditivity and
\eqref{AC:one} give the entropy bound. The sum of two independent
uniform graph points is determined by $X+Y$ and $\delta P(X,Y)$.
When $Bb=\delta F$ its entropy is therefore at most
$\log_2|G|+(1+180\ell)h$. For a law of entropy $H$ the collision
probability is at least $2^{-H}$ by Jensen's inequality. Multiplying
by $|G|^4$ gives the claimed count.
\end{proof}

\section{A lattice lift with a uniform Fourier bound}\label{OP:sec}

The choice of lattice affects both the covariance determinant and the
large Fourier coefficients. We optimize over lifts, rewarding independent
binary coordinates. A character concentrated on a short arc can then
be halved repeatedly inside successively shorter arcs. This gives a
global Fourier bound and isolates an entropy summability problem for
the polynomial Freiman--Ruzsa conjecture over the integers.

Use natural logarithms in this section. Write $nX$ for a sum of $n$
independent copies, $2\cdot X$ for dilation, and
\[
 d(X,Y)=H(X-Y)-\tfrac12(H(X)+H(Y))
\]
with independent inputs, also for repeated laws. Put $e(t)=\exp(2\pi i t)$.
For a full lattice $\Lambda\subset\R^r$, write $\det\Lambda$ for its
covolume and $\Lambda^*$ for its dual. Put
$\dist_\Sigma(\theta,\Lambda^*)=\min_{\xi\in\theta+\Lambda^*}
(\xi^{\mathsf T}\Sigma\xi)^{1/2}$.

\begin{theorem}\label{OP:main}
Let $A\subset\Z$ be finite and nonempty, $M=|A|$, $|A+A|\le KM$,
$L=\log(2K)$. Fix $0<\lambda\le10^{-4}$ and put
$\alpha=\log_2(1+16\lambda)$, with base two in this formula only.
There exist a lattice $\Lambda$ of rank $r$, a homomorphism
$h:\Lambda\to\Z$ and independent $\Lambda$-valued $X,Y$ such that
$h$ is injective on each support and sends each into a translate of $A$.
The internal differences of the two supports together generate $\Lambda$.
With $D=d(X,Y)$ and
$\Sigma=(\operatorname{Cov}X+\operatorname{Cov}Y)/2$, one has
\begin{align}
 r+D+\lambda(2\log M-H(X)-H(Y))&\ll L, \label{OP:size}\\
 |\E e(\theta X)|^2,\ |\E e(\theta Y)|^2
 &\le \exp\{-c_\lambda\min(1,\dist_\Sigma(\theta,\Lambda^*)^2)\}
 \label{OP:fourier}
\end{align}
for every character $\theta$, with $c_\lambda>0$.
For $W=X-X'$ with $X'$ an independent copy, put
$V=\sqrt{\det\Sigma}/\det\Lambda$. Then
\begin{align}
 H(nW)-H(W)&\ll_\lambda L n^\alpha,\label{OP:growth}\\
 \log(V/M)&=H(nW)-H(W)-\tfrac r2\log n+O_\lambda(L)
 \label{OP:trade}
\end{align}
where \eqref{OP:growth} holds for all $n\ge1$ and \eqref{OP:trade}
holds for $n\ge C_\lambda L^{1/(1-\alpha)}$.
A translate of an integer image of a centered ellipsoid in rank $r$
contains $M\exp(-O_\lambda(L))$ elements of $A$ and uses at most
$V\exp(O_\lambda(L))$ lattice points before projection.
\end{theorem}

\subsection{Choosing the pair}

We use the entropic triangle inequality: for independent $U,V_1,Z$,
the pair $(U-V_1,V_1-Z)$ determines $U-Z$ and has conditional entropy
at least $H(V_1)$ given $U-Z$, by conditioning further on $U,Z$.
Also, adding independent noise to $U$ decreases the increment
$H(U+Z)-H(U)=\MI(Z;U+Z)$. Our binary input is
\cite[Theorem 1.8]{GGMT}: for laws $P,Q$ on a finite binary vector
space some subgroup $B$ satisfies
\[
 d(P,U_B)+d(Q,U_B)\le11d(P,Q),
\]
where $U_B$ is uniform on $B$. Each distance bounds half the absolute
entropy difference and half the entropy modulo $B$, since
$2d(P,U_B)=2H(P\bmod B)+\log|B|-H(P)$.

Initially allow two finite families $X_t,Y_u$ with independent random
labels $t,u$. The support and readout requirements of
Theorem~\ref{OP:main} apply separately to every component. Translate
components independently to contain zero and take as lattice the group
generated by their internal differences, in lattice coordinates.
Use bars for averages over labels, for instance
$\bar D=\E_{t,u}d(X_t,Y_u)$, $\bar H_X=\E_t H(X_t)$.
Fix $0<\kappa\le\lambda/10$ sufficiently small in terms of $\lambda$
as specified below and set $\mu=\lambda\kappa$.
Designate a surjection $\Lambda\to\mathbb F_2^k$, allowing $k=0$.
For every composite quotient $\pi$ of dimension $j>0$ require
\[
 a_\pi=\tfrac12(\E_t H(\pi X_t)+\E_u H(\pi Y_u))\ge\kappa j .
\]
Minimize over all these choices
\begin{equation}\label{OP:objective}
 \bar D-\lambda(\bar H_X+\bar H_Y)-\mu k .
\end{equation}

For every lattice law $Z$,
$H(Z\bmod2\Lambda)\le3d(Z,Z)$. Indeed $Z-2\cdot Z'$ determines
the residue and has entropy at least $H(Z)$ conditional on it.
Write it as the sum of $Z-Z'-Z''$ and $Z''-Z'$ with independent
copies. Given the sum the second term has entropy at least $H(Z'')$
by fixing $Z,Z'$. Diminishing increments bound the first entropy by
$2H(Z-Z')-H(Z)$. This proves the claim. Triangle through the opposite
family gives $\kappa k\le6\bar D$. Comparing to uniform laws on $A$
with $k=0$, using $d(U_A,U_A)\le2\log K$, gives
\[
 (1-6\lambda)\bar D+\lambda(2\log M-\bar H_X-\bar H_Y)\le2\log K
\]
for all candidates no worse than this comparison.

Thus $k$ is bounded. With one family fixed, finite convex combination
reduction preserves the objective and all quotient entropy averages
using at most the number of quotient kernels plus two labels on the
other side. Do this on both sides. For these bounds there are finitely
many patterns of atom indices in $A$, parity values, and partitions
into equal differences for each pair of components. These data determine
all quantities being optimized as functions of the weights. Keep one
realization of each realizable pattern and use compactness of the closed
weight simplices. After discarding zero weights, regenerate the lattice
and restrict the designation. Positive entropy in every binary direction
guarantees surjectivity. This proves attainment.

\begin{lemma}\label{OP:pure}
There is a minimizing pair with singleton label sets. Every designated
quotient of dimension $j$ has mean entropy at least $0.9j\log 2$.
For this pair, $S=X-Y$, and channels $T,U$ applied separately to $X,Y$
with independent randomness,
\begin{equation}\label{OP:sdpi}
 \MI(S;T,U)\le(1/2+2\lambda)(\MI(X;T)+\MI(Y;U)).
\end{equation}
\end{lemma}

\begin{proof}
First improve the entropy constraints for a minimizing family. If $k>0$
take a quotient minimizing $b=a_\pi/j$. Condition both families on this
quotient, adding the outcomes to their labels. Keep a complementary
list of $k-j$ bits. Any $m$ independent combinations of these bits
have new mean entropy at least $b(j+m)-bj=bm$ by the chain rule.
Translations and regeneration preserve feasibility. The distance
decreases by at least $\delta=\E_{t,u}d(\pi X_t,\pi Y_u)$, by expanding
the entropy of each difference first over its quotient and then
conditioning further on both quotient inputs. Hence
$\delta\le2\lambda a_\pi+\mu j\le3\lambda a_\pi$.
Choose $t_0,u_0$ for which the distance of the projected pair plus
its row and column averages is at most $3\delta$. The binary input and
triangle give a common subgroup $B$ with sum of mean distances to
$U_B$ at most $33\delta$. Thus
\[
 |a_\pi-\log|B||\le33\delta,\qquad b\codim B\le33\delta,
\]
where the second inequality uses the minimizing ratio on the further
quotient. Consequently
\[
 b\ge(1-99\lambda)\log 2/(1+99\lambda)>0.9\log 2 .
\]

Write $c=1/2+\lambda$ and $F(P,Q)=H(P-Q)-c(H(P)+H(Q))$.
With component laws fixed, the objective apart from the reward is
bilinear in the label weights. All constraints are slack. Its first
variations vanish on the weight simplices, and the mixed variation
vanishes too, since either sign is permitted. Thus every active pair
has the same value $F_*$ of $F$.

Fix one such pair $X_t,Y_u$. Keeping the old $X$ family and only
$Y_u$ is feasible with slack: the old $X$ family contributes at least
$0.4j\log2$ to each mean. Refining the label $t$ alone by a channel
of sufficiently small information and using minimality gives
$\MI(X_t-Y_u;T)\le c\MI(X_t;T)$. The reverse holds as well.
No nonzero designated bit can be constant on $X_t$: otherwise the
difference reveals the bit on every $Y_u$, so by testing a rare
revelation of that bit it is constant on each $Y_u$. This contradicts
the mean bound. The same applies with the roles reversed.

Refine the fixed pair by arbitrary finite channels of information
costs $J_X,J_Y$. Use the refined $X_t$ with weight $1-\epsilon$
and the original $X$ family with weight $\epsilon=4\kappa$, against
the refined $Y_u$. This preserves feasibility since
$0.4\epsilon\log2>\kappa$. The original family against the refined
$Y_u$ costs at most $F_*+cJ_Y$ on average by concavity of entropy.
Thus the average $F$ of the refined pair is at least
$F_*-\epsilon cJ_Y/(1-\epsilon)\ge F_*-\lambda J_Y$.
Expansion gives \eqref{OP:sdpi} for this pair. General channels follow
by finite quantization.

For its designated quotients $P,Q$, \eqref{OP:sdpi} gives
$d(P,Q)\le2\lambda(H(P)+H(Q))$, since $P-Q$ is read from the
difference. The minimum entropy ratio is positive by the bit argument.
Repeating the subgroup calculation above with constant $11$ instead
of $33$ gives ratio at least $(1-44\lambda)\log2/(1+44\lambda)$.
The pair alone is therefore feasible, with the optimal value. Regenerate
its lattice before proceeding.
\end{proof}

\subsection{Halving concentrated characters}

For a real function $f$ of $S$ we have
\begin{equation}\label{OP:dual}
 \log\E_X\exp(c^{-1}\E_Y f(X-Y))\le c^{-1}\log\E e^{f(S)} .
\end{equation}
Indeed the one-sided small-information inequality in the proof of
Lemma~\ref{OP:pure} gives
$\KL(P*(-Y)\Vert S)\le c\KL(P\Vert X)$ for any law $P$ on the
support of $X$, writing $\KL$ for relative entropy and $*$ for
convolution of laws. Use a binary channel with posterior $P$ of
probability $\epsilon$ and complementary posterior
$(p_X-\epsilon p_P)/(1-\epsilon)$. The complementary divergences are
$O(\epsilon^2)$ on the fixed finite supports. Divide by $\epsilon$
and pass to zero. The exponential variational formula, obtained by
tilting the reference law and using nonnegativity of relative entropy,
gives \eqref{OP:dual}. Both assertions hold interchanging inputs.
Expanding \eqref{OP:dual} to second order gives
$\operatorname{Var}(\E[f(S)\mid X])\le c\operatorname{Var} f(S)$.
In particular the two covariances are comparable, by testing linear
functions. Their mean is positive definite by generation.

Put $v=1-|\E e(\theta X)|^2$, $w=1-|\E e(\theta Y)|^2$,
$d_\theta^2=(v+w)/2$. Testing real and imaginary parts of
$e(\theta S)$ gives $v(1-w)\le c(v+w-vw)$ and the reversed inequality.
Hence $d_\theta^2\ll v$ when $v$ is small, and similarly for $w$.

Center each phase at the argument of its mean, in turns, writing
$R,T\in[-1/2,1/2)$ for the resulting representatives. We claim
\begin{equation}\label{OP:fourth}
 \E |R|^4+\E |T|^4\ll d_\theta^4 .
\end{equation}
The second moments are $O(d_\theta^2)$ by the chord bound. Apply
\eqref{OP:dual} and its reverse to $s$ times the circle distance of
the centered difference from zero. Both triangle inequalities give,
with $a=\max(\E|R|,\E|T|)$ and
$M_0(s)=\max(\E e^{s|R|},\E e^{s|T|})$,
\[
 \log M_0(s/c)\le (2/c)\log M_0(s)+sa/c .
\]
If $a>0$, choose $M_0(s_0)=2$. Then $s_0a\le\log2$ and
$M_0(s_0/c)\ll1$. By $e^x-1\le x^{1-c}e^x$ for $x\ge0$ and
H\"older, $1\le(s_0a)^{1-c}M_0(s_0/c)^c$. Thus $s_0\gg1/a$,
proving \eqref{OP:fourth}. The case $a=0$ is immediate.
For unit phases $z,z'$ one has
$|z^2-(z')^2|^2=4|z-z'|^2-|z-z'|^4$. Using independent copies
and \eqref{OP:fourth} gives an absolute $C$ with
\begin{equation}\label{OP:double}
 d_{2\theta}^2\ge 4d_\theta^2-Cd_\theta^4 .
\end{equation}

Take $d_\theta^2\le\kappa$. For a real lift $\theta_0$ and the two
centers $p,q$, append the integer coordinates
$\theta_0 X-p-R$ and $\theta_0 Y-q-T$ to the supports. Given $S$
their difference is determined except for a ternary carry, nonzero
only if $|R|$ or $|T|$ is at least $1/4$. By \eqref{OP:fourth}
the entropy cost is $O(\kappa^2\log(2/\kappa))<\mu$ for $\kappa$
sufficiently small in terms of $\lambda$. The new bit cannot be
designated together with the old ones. A deficient quotient of
dimension $j\ge2$ would contain $j-1$ old combinations, already
contributing $0.9(j-1)\log2>\kappa j$. Thus the new bit plus an
old parity $m$ has mean entropy below $\kappa$, including the case of
a dependence after regeneration. Lift $m$ to an integral covector.
Each corrected bit differs from a fixed value with probability
$O(\kappa)$, since binary entropy dominates the smaller probability.
Consequently $\psi=(\theta_0+m)/2$ has $d_\psi^2\ll\kappa$, by
comparison to half the corresponding center plus a fixed half-turn.

Choose $\kappa$ small enough that \eqref{OP:double} now yields
$3d_\psi^2\le d_\theta^2$. Repeat, obtaining halves $\theta_i$
with $\theta_0$ understood modulo the dual lattice and
$d_{\theta_i}^2\le3^{-i}d_\theta^2$. More precisely,
\[
 2^j d_{\theta_j}\le d_\theta
 \prod_{i=1}^j(1-Cd_{\theta_i}^2/4)^{-1/2}\ll d_\theta .
\]
Only zero has vanishing phase variance on both supports. By compactness
$\theta_j\to0$ in the dual torus. Near zero,
$d_\xi^2=4\pi^2\xi^{\mathsf T}\Sigma\xi+o(\|\xi\|^2)$.
Multiplying a sufficiently late small real representative by $2^j$
gives a lift of $\theta$ of $\Sigma$-norm $O(d_\theta)$.
This proves \eqref{OP:fourier}. Finally $k=r$: otherwise one can add
an old independent parity at zero cost. The same deficient-quotient
argument would give a nontrivial order-two character of squared phase
deviation $O(\kappa)$, contradicting \eqref{OP:double}. The full
quotient bound and the parity entropy estimate now give $r\ll D$,
proving \eqref{OP:size}.

\subsection{Growth and the determinant}

Write $D_n=d(nX,nY)$, $S_n=H(nX)+H(nY)$. As in the entropy growth
argument of \cite[Proposition 3.1]{Rag}, condition the first summands
on their respective totals. Their combined information loss is
$S_n-S_{n-1}$. By \eqref{OP:sdpi} the mean posterior distance is at
least $D-2\lambda(S_n-S_{n-1})$. The independent first and remaining
differences determine the total difference, and conditional on this
total their joint entropy is at least the entropy of the first
difference given both totals. Subtracting the marginal entropy terms
therefore gives
\[
 D_n-D_{n-1}\le2\lambda(S_n-S_{n-1}).
\]
For iid $U,U',U''$, adding $-U''$ and using diminishing increments
gives $H(U+U')-H(U)\le2d(U,U)$. Triangle then gives
$S_{2n}-S_n\le8D_n$. Thus $D+2\lambda(S_n-S_1)$ grows by a factor
at most $1+16\lambda$ on doubling $n$. Since
$H(nW)=H(nX)+d(nX,nX)\le H(nX)+2D_n$, this proves
\eqref{OP:growth} by dyadic iteration.

Here are details ensuring a single exponential lattice correction.
Every binary quotient of $X$ has entropy at least $0.8$ times its
log order by Lemma~\ref{OP:pure} and the trivial upper bound for $Y$.
This persists for every independent sum containing a copy of $X$ or
$-X$. For any such sum reduced modulo $2\Lambda$, with law $P$, put
$e_P=r\log2-H(P)$. Applying the binary theorem to $P,P$ gives
\begin{equation}\label{OP:decay}
 e_P\le 25d(P,P)=25(e_P-e_{P+P'}),
\end{equation}
since the log index of the resulting subgroup is at most
$11d(P,P)/0.8$ and its log size differs from $H(P)$ by at most
$11d(P,P)$.

Whiten by $\Sigma^{-1/2}$, writing $J$ for the transformed lattice,
of covolume $1/V$. Form
$T_m=\sum_{i=1}^m 2^{-i}Z_i$ using independent batches $Z_i$ of
$2^i$ whitened copies of $X$. Its covariance has trace at most $2r$.
Modulo $J$ its entropy is at least $mr\log2-O(r)$. Indeed multiply
by $2^m$ and reduce modulo $2^mJ$. The lowest digit reveals $Z_m$
modulo $2J$. Conditioning further on all of $Z_m$ leaves the preceding
digits with their original entropy. Iterate and sum the deficits
using \eqref{OP:decay}. Center $T_m$ and add an independent uniform
point of a centered fundamental parallelepiped of $2^{-m}J$ for
$m$ large enough that its second moment is at most $r$. The resulting
density modulo $J$ has differential entropy at least
$-\log V-O(r)$ by disjointness of the digit cells. Its nearest
representative $R_0$ has the same differential entropy and second
moment at most $3r$.

For any independent finitely supported $J$-valued $Z$, the translates
of this Voronoi cell have disjoint interiors. Thus the differential
entropy of $Z+R_0$ is $H(Z)+h_{\rm diff}(R_0)$. Comparison by
nonnegative relative entropy with the density
$(2n)^{-r/2}\exp(-\pi\|x\|^2/(2n))$ gives
\begin{equation}\label{OP:count}
 H(Z)\le \log V+\tfrac r2\log n+O(r)+\pi\E\|Z\|^2/n
 \qquad(n\ge1).
\end{equation}
This bounds $H(nW)$ after whitening, as the second moment is $O(nr)$.
It also bounds the number of lattice points in any centered ball of
radius $O(\sqrt r)$ by $Ve^{O(r)}$, using the uniform law and $n=1$.
The whitened $X$ has at least half its mass within $2\sqrt r$ of its
mean. This gives at least $M\exp(-O_\lambda(L))$ atoms there by
conditioning entropy on membership, using \eqref{OP:size} and
$|\supp X|\le M$. Subtract one such atom and apply the count in the
doubled ball to prove the ellipsoid conclusion.

For the other direction, stationarity of \eqref{OP:objective} within
the support of $X$ gives for every atom $x$
\[
 c(-\log p_X(x)-H(X))
 =\KL(x-Y\Vert S)-(H(S)-H(Y)).
\]
Indeed differentiate in the direction $\delta_x-p_X$ using the slack
in the designation constraints. Thus
$\max p_X\le M^{-1}\exp(O_\lambda(L))$. The Fourier transform of $W$
is $g(\theta)=|\E e(\theta X)|^2\ge0$. By Fourier inversion on the
lattice, the largest atom of $nW$ is at zero and
\[
 \max p_{nW}=\int g^n\le
 \frac{(C_\lambda/\sqrt n)^r}{V}
 +\frac{\exp(O_\lambda(L)-c_\lambda(n-1))}{M}.
\]
On a dual Voronoi cell in the $\Sigma$ metric, integrate
\eqref{OP:fourier} inside the unit ball with Haar normalization
$\det\Lambda$, and outside use $\int g=\sum p_X^2$.
For $n\ge C_\lambda L^{1/(1-\alpha)}$ the second term is at most
$\tfrac12\exp(-H(nW))$ by \eqref{OP:growth} and
$H(W)=\log M+O_\lambda(L)$. Since $\max p_{nW}\ge\exp(-H(nW))$,
this and \eqref{OP:count} prove \eqref{OP:trade}, completing
Theorem~\ref{OP:main}. In rank zero use the empty determinant convention.

\subsection{The remaining summability problem}

Let $W_j$ now denote a sum of $2^j$ copies of $W$, and $W_j'$ an
independent copy. With $P_j=(W_j+W_j')\bmod2\Lambda$, put
\[
 b_j=\MI(W_j+W_j';W_j-W_j'\mid P_j),\qquad e_j=r\log2-H(P_j).
\]
Both outputs determine $P_j$ and together recover the inputs.
Symmetry gives equal marginal laws, so exactly
\[
 2(H(W_J)-H(W))-Jr\log2=\sum_{j<J}(b_j-e_j).
\]
By \eqref{OP:decay}, $\sum e_j=O(r)$. Letting $J$ increase in
\eqref{OP:trade} therefore gives
\[
 \sum_{j\ge0} b_j=2\log(V/M)+O_\lambda(L).
\]
In particular the tail after $2^J\ge C_\lambda L^{1/(1-\alpha)}$
is $O_\lambda(L)$. The bounds above give
$\log(V/M)\ll_\epsilon L^{1+\epsilon}$ for every fixed $\epsilon>0$
by choosing $\lambda$ accordingly.

\begin{question}\label{OP:question}
For some fixed choice of the parameters, can one always choose the
optimizing pair so that $\sum_{j\ge0} b_j\ll L$?
\end{question}

An affirmative answer would give the polynomial convex progression
bound over $\Z$. Indeed the ellipsoid in Theorem~\ref{OP:main} would
have at most $M\exp(O(L))$ parameter points. For its translated
intersection $E$ with $A$, a maximal disjoint family of translates
$a+E$, $a\in A$, has size at most $KM/|E|$ and covers $A$ after
replacing $E$ by $E-E$. Doubling the ellipsoid costs at most $5^r$
in lattice points, by grouping points modulo $5\Lambda$, subtracting
a representative in each class and dividing by five.

\section{Entropy doubling and Gaussian smoothing}\label{FI:sec}

Let $X$ have finite support in $\R^r$, let $X'$ be an independent copy,
and put $D=\HH(X-X')-\HH(X)$. Throughout this section entropy is in nats.
For an independent standard Gaussian $G$ in $\R^r$ and $t>0$, put
\[
 Z_t=X+\sqrt t\,G,\qquad Q_t=t^{-1}\operatorname{Cov}(X\mid Z_t),
 \qquad B_t=\E Q_t.
\]
We write $\|\cdot\|_{\rm HS}$ for the Hilbert--Schmidt norm.

\begin{theorem}\label{FI:main}
For every such $X$,
\[
 \int_0^\infty \E\|Q_t-B_t\|_{\rm HS}^2\,\frac{dt}{t}
 =\int_0^\infty \tr(B_t-B_t^2)\,\frac{dt}{t}
 \le 21D .
\]
\end{theorem}

The projection of a score onto functions of individual summands is a
useful tool in the entropic central limit theorem
\cite[Lemmas 3 and 7]{FI:Maitre}. Here we project in the Gaussian
noise variable. To control the term depending only on $X$, we treat
all noise levels as a single Hilbert-space-valued function.

\subsection{The score and its projections}

Let $p_t$ be the density of $Z_t$ and write
\[
 T_t=\E[G\mid Z_t]=-\sqrt t\,\nabla\log p_t(Z_t),\qquad
 J_t=\E[T_tT_t^\top]=I-B_t,\qquad u_t(X)=\E[T_t\mid X].
\]
The first identity follows by differentiation of the Gaussian mixture
and the second by total covariance. Use a tilde for the corresponding
quantities with input $\widetilde X=(X-X')/\sqrt2$. Let $G'$ be an
independent copy of $G$, and use primes for the copy built from $X',G'$.
Then $(T_t-T'_t)/\sqrt2$ projects onto the functions of
$(Z_t-Z'_t)/\sqrt2$ as the conditional mean of $(G-G')/\sqrt2$.
Consequently the squared projection error is
\[
 \delta_t=\tr(J_t-\widetilde J_t)\ge0,\qquad
 \int_0^\infty\delta_t\,\frac{dt}{t}=2D.                    \tag{1}\label{FI:loss}
\]
Indeed, writing $h$ for differential entropy, the heat equation
$\partial_t p_t=\Delta p_t/2$ and integration by parts give
$2t\,\partial_t h(Z_t)=\tr J_t$. All differentiations and boundary
terms here are justified by Gaussian tails on compact positive
$t$-intervals. The difference $h(Z_t)-h(\sqrt t\,G)$ equals
$\MI(X;Z_t)$. It tends to zero at infinity, being bounded above by
$\E\|X\|^2/(2t)$ by comparison to the centered noise density.
At zero, nearest-atom decoding has error probability $p\to0$, so
$\HH(X\mid Z_t)\le h_2(p)+p\log|\supp X|\to0$, where $h_2$ is binary
entropy. Apply these limits to both inputs to obtain \eqref{FI:loss}.
Integrating from $t$ to infinity also gives
$h(\widetilde Z_t)\ge h(Z_t)$ for every $t>0$.

Define
\[
 E_t=\tr(J_t-J_t^2)-\E\|u_t(X)\|^2,\qquad
 R_t=\E\tr\operatorname{Cov}(u_t(X)-u_t(X')\mid X-X').
\]
We claim that
\begin{equation}\label{FI:hermite}
 E_t\ge0,\qquad E_t+R_t\le2\delta_t .
\end{equation}
Expand $T_t$ in orthonormal Hermite polynomials of $G$ with coefficients
depending on $X$. The constant term is $u_t(X)$, and the degree-one
term is $A(X)G$ with $\E A=\E[T_tG^\top]=J_t$. Thus $E_t$ is the energy
remaining after removing $u_t(X)$ and $J_tG$.

Project the signed pair instead onto the larger data
$(X-X',H)$, where $H=(G-G')/\sqrt2$. Its error is at most $\delta_t$.
The degree-zero error is $R_t/2$. For any normalized Hermite polynomial
of multi-index $\alpha$ and degree $k=|\alpha|$, conditioning on $H$
replaces the polynomial in $G$ or $G'$ by the same polynomial in $H$
times $2^{-k/2}$ or $(-1)^k2^{-k/2}$, respectively. This follows by
conditioning $\exp(\langle z,G\rangle-\|z\|^2/2)$ and comparing
coefficients. For $k\ge2$ a coefficient $a(X)$ therefore contributes
at most
\[
 2^{-k-1}\E\|a(X)-(-1)^k a(X')\|^2\le 2^{1-k}\E\|a(X)\|^2
\]
to the projected energy. The centered linear coefficient becomes
$(A(X)+A(X'))/2-J_t$ before conditioning on $X-X'$, losing at least
half its energy by independence. The deterministic linear part
projects exactly. Orthogonality in $H$ proves \eqref{FI:hermite}.

\subsection{A simultaneous estimate over the noise levels}

Fix a compact interval $I_0\subset(0,\infty)$ and set
$\cH=L^2(I_0,dt/t;\R^r)$ and $V=(u_t(X))_{t\in I_0}$.

\begin{lemma}\label{FI:innovation}
For every $a\in\cH$,
$\log\E\exp\langle a,V\rangle_{\cH}\le\|a\|_{\cH}^2/2$.
\end{lemma}

\begin{proof}
Set $s=1/t$, let $W_s$ be a standard Brownian motion independent of
$X$, and put $Y_s=sX+W_s$, $m_s=\E[X\mid Y_s]$. On any finite
observation grid ending at $s$, the likelihood of $x$ is proportional
to $\exp(\langle Y_s,x\rangle-s\|x\|^2/2)$ by multiplication of
Gaussian increment densities. Thus $m_s$ is also the posterior mean
given the grid history. Since $Y_s/s$ is an observation at variance
$1/s$,
\[
 u_{1/s}(X)=\sqrt s\,\E[X-m_s\mid X].
\]
For continuous $a$, partition the reciprocal interval into steps
$[s_j,s_j+h_j]$ and put $a_j=a(1/s_j)/\sqrt{s_j}$. Given the
observation history up to $s_j$, the innovation
$Y_{s_j+h_j}-Y_{s_j}-h_jm_{s_j}$ is a fresh Gaussian increment plus
$h_j(X-m_{s_j})$. The latter is centered with norm at most $2h_j R$,
where $R=\max_{x\in\supp X}\|x\|$. Its log moment generating function
in direction $a_j$ is at most $2h_j^2 R^2\|a_j\|^2$ by the chord bound
for the exponential on a symmetric interval and
$\cosh z\le\exp(z^2/2)$.

Sum the scalar innovations against $a_j$. Iterated conditioning bounds
the log moment generating function of this sum at one by
$\sum_j(h_j/2+2h_j^2R^2)\|a_j\|^2$. Conditioning the sum on $X$ only
decreases this bound by Jensen, and gives the random variable
\[
 \sum_j (h_j/s_j)\langle a(1/s_j),u_{1/s_j}(X)\rangle .
\]
The conditional means are continuous in positive precision by the
finite posterior formula and dominated convergence. Passing to the
Riemann integral proves the assertion, and density extends it to
$\cH$ since $V$ has finite support.
\end{proof}

\begin{lemma}\label{FI:feature}
Write $q=\E\|V\|_{\cH}^2$ and $c_*=(1-e^{-1/2})/4$. Then
\[
 c_*q\le D+\frac14\int_{I_0} R_t\,\frac{dt}{t}.
\]
\end{lemma}

\begin{proof}
Work in the finite-dimensional span of the possible values of $V$.
For an observation $U$, comparison of each posterior with the
exponential tilt of the prior in direction $\E[V\mid U]$ gives
$\MI(V;U)\ge\E\|\E[V\mid U]\|^2/2$ by Lemma~\ref{FI:innovation}
and nonnegativity of relative entropy. For independent standard
Gaussian noise $G_0$ in this span, put
$F(b)=\MI(V;\sqrt b\,V+G_0)$. Differentiating the difference of
entropies at variance $1/b$ by the heat calculation above gives
\[
 F'(b)=\tfrac12(q-\E\|\E[V\mid\sqrt b\,V+G_0]\|^2)
        \ge q/2-F(b).
\]
Since $F(1/2)\le q/4$, integration gives
$F(1)-F(1/2)\ge c_*q$.

Let $V'=v(X')$ be the independent copy, writing $V=v(X)$, and set
$Z=(V-V')/\sqrt2+G_0$. The entropy comparison following
\eqref{FI:loss}, applied to $V$ at variance one, gives
$h(Z)\ge h(V+G_0)$, whereas $h(Z\mid X)=h(V/\sqrt2+G_0)$. Hence
\[
 F(1)-F(1/2)\le\MI(X;Z)
 \le D+\MI(X,X';Z\mid X-X').
\]
For the last information compare each conditional output law given
$X,X'$ to a Gaussian with identity covariance centered at
$\E[Z\mid X-X']$. Averaging the Gaussian divergences bounds it by
$\E\tr\operatorname{Cov}(V-V'\mid X-X')/4$. This is the required
integral by Fubini.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{FI:main}]
By \eqref{FI:loss} and \eqref{FI:hermite},
$\int_{I_0}(R_t+E_t)\,dt/t\le4D$. Since $4c_*<1$,
Lemma~\ref{FI:feature} gives
\[
 c_*\int_{I_0}\tr(B_t-B_t^2)\,\frac{dt}{t}
 =c_*q+c_*\int_{I_0}E_t\,\frac{dt}{t}\le2D.
\]
Now exhaust the positive axis and use $2/c_*<21$.

For the identity, write $C_s=\operatorname{Cov}(X\mid Y_s)$ and
$M_s=\E C_s$ in the notation of Lemma~\ref{FI:innovation}. Then
$M'_s=-\E C_s^2$. Indeed, an additional independent observation
$\sqrt h X+G'$ raises precision from $s$ to $s+h$. Given the old
posterior with mean $m$ and covariance $C$, the new mean is
$m+\sqrt h\,C G'+O_{L^2}(h)$ by expanding the posterior weights
$\exp(\sqrt h\langle y,x\rangle-h\|x\|^2/2)$ at
$y=G'+\sqrt h X$. The error is uniform over priors on the fixed
support since the first two derivatives of the tilted mean in its
linear and quadratic parameters are bounded centered moments.
Total covariance gives the right derivative, continuous by the
posterior formula, and hence the derivative claimed. As
$B_t=M_{1/t}/t$, we obtain $tB'_t=\E Q_t^2-B_t$.
The matrix $B_t$ tends to zero at infinity by the second moment
bound and at zero by exponentially accurate nearest-atom decoding.
Taking traces and integrating proves the identity.
\end{proof}

\begin{corollary}\label{FI:det}
On $L^2((0,\infty),ds;\R^r)$ define
$(Kf)(s)=\int_s^\infty M_u f(u)\,du$. The operator
$T=I-(I-K)(I-K)^*$ is a positive trace-class contraction with
\[
 \tr T\le21D,\qquad \det(I-T)=\exp(-2\HH(X)).
\]
In particular at most $42D$ eigenvalues $q_i$ of $T$ exceed $1/2$,
and $\sum_{q_i>1/2}-\tfrac12\log(1-q_i)$ differs from $\HH(X)$
by at most $21D$.
\end{corollary}

\begin{proof}
The derivative of $F$ in Lemma~\ref{FI:feature}, applied to $X$,
gives $\int_0^\infty\tr M_s\,ds=2\HH(X)$.
Put $N_s=-M'_s-M_s^2=\E(C_s-M_s)^2$. The operator $K$ is
Hilbert--Schmidt since $\int s\tr M_s^2\,ds\le\int\tr M_s\,ds$
by integration by parts. Multiplying kernels gives
\[
 T(s,t)=M_{\max(s,t)}-\int_{\max(s,t)}^\infty M_u^2\,du
       =\int_{\max(s,t)}^\infty N_u\,du .
\]
This is an integral of positive operators with kernels
$\ind_{s<u}\ind_{t<u}N_u$ of trace $u\tr N_u$. Theorem~\ref{FI:main}
bounds the integrated trace by $21D$ upon setting $t=1/u$.
The same representation with $-M'_u$ in place of $N_u$ shows
$\tr(K+K^*)=2\HH(X)$.

Compress $K$ by orthogonal projections $P$ onto step functions on
bounded intervals exhausting the axis, with mesh tending to zero.
The matrices $K_P=PKP$ are block triangular, with positive diagonal
blocks $|I|^{-1}\int_I(u-\inf I)M_u\,du$ on the partition intervals.
Their maximum norm tends to zero since $M_u$ is bounded. Their
traces sum to $\tr(P(K+K^*)P)/2\to\HH(X)$, so
$\det(I-K_P)^2\to\exp(-2\HH(X))$ by expanding the logarithm.
Since $K_P\to K$ in Hilbert--Schmidt norm and $K+K^*$ is trace
class, $K_P+K_P^*-K_PK_P^*\to T$ in trace norm. This gives the
asserted Fredholm determinant by continuity: in the exterior-power
expansion each fixed term is trace-norm continuous by multilinearity
and the degree-$j$ term for an operator $A$ is bounded in modulus by
$\|A\|_1^j/j!$ using its singular values, with $\|\cdot\|_1$ the
trace norm. Finally $-\tfrac12\log(1-q)\le q$ on $[0,1/2]$, which
gives the stated truncation.
\end{proof}

\papertitle{Correlation, prime progressions and ergodic averages}\label{AP:part}
\begingroup
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\R}{}\renewcommand{\R}{\mathbb R}
\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\T}{}\renewcommand{\T}{\mathbb T}
\providecommand{\E}{}\renewcommand{\E}{\mathbb E}
\providecommand{\PP}{}\renewcommand{\PP}{\mathbb P}
\providecommand{\ind}{}\renewcommand{\ind}{\mathbf1}
\providecommand{\Lip}{}\renewcommand{\Lip}{\operatorname{Lip}}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\Lie}{}\renewcommand{\Lie}{\operatorname{Lie}}
\providecommand{\norm}{}\renewcommand{\norm}[1]{\left\|#1\right\|}
\providecommand{\abs}{}\renewcommand{\abs}[1]{\left|#1\right|}
\providecommand{\nil}{}\renewcommand{\nil}{\mathcal N}
\providecommand{\corr}{}\renewcommand{\corr}{\operatorname{corr}}
\definecolor{deep}{HTML}{006F6A}
\definecolor{ink}{HTML}{19374C}
\definecolor{clay}{HTML}{994421}
\setlength{\emergencystretch}{2em}
\section{The dimension cost of correlation}\label{AP:T:start}
Two short shifts reveal a pattern that a global test may find hard
to follow. Divide a long cyclic group into $m$ consecutive intervals.
On each interval put a linear phase with its own frequency.
When a point and its three translates stay in one interval, the
second multiplicative difference is exactly one. This happens for
most points whenever both shifts are short. Yet to follow many of
the phases, a single nilsequence must have many dimensions.

Write $C_N=\Z/N\Z$, $\T=\R/\Z$, $e(t)=\exp(2\pi i t)$, and use
normalized counting measure. For $f:C_N\to\C$ put
\[
 \Delta_h f(x)=f(x)\overline{f(x+h)},\qquad
 \|f\|_{U^1}=|\E f|,\qquad
 \|f\|_{U^{k+1}}^{2^{k+1}}=\E_h\|\Delta_h f\|_{U^k}^{2^k}.
\]
An inverse theorem seeks a structured test $v$ such that
$\corr(f,v)=|\E_n f(n)\overline{v(n)}|$ is large whenever
$\|f\|_{U^k}\ge\delta$. We study two exponents
\[
              p_k=\frac{2^k}{k+1},\qquad q_k=2^{k-1}.
\]
The first is the critical exponent in the Gowers norm inequality
$\|f\|_{U^k}\le\|f\|_{p_k}$ \cite[(5)--(6)]{AP:T:ET}.
It places a limit on correlation even with arbitrary bounded tests.
Indeed an interval of relative length $w$ contains a proportion
$\gg_k w^{k+1}$ of the additive $k$-cubes for large $N$, by taking
the base and each step in a sufficiently short interval. Its
indicator has correlation at most $w+o(1)$ with any $1$-bounded
test. The second exponent arises from the two shifts above.

\subsection{Test class}
Using representatives $0\le n<N$, write $\nil_{d,s,M,B}(N)$ for
the $1$-bounded tests
\[
                        v(n)=F(g(n)\Gamma)
\]
on a connected simply connected nilpotent Lie group $G$ of dimension
at most $d$ with a cocompact lattice $\Gamma$. Use a rational filtration
$G=G_0=G_1\supseteq\cdots\supseteq G_{s+1}=\{1\}$ of connected subgroups
with $[G_i,G_j]\subseteq G_{i+j}$, and an adapted Mal'cev basis
of rationality at most $M$. We use the right-invariant chain metric
in these coordinates and its quotient metric, as in
\cite[Definitions 3.3--3.5]{LSS}. We require $\|F\|_\infty\le1$
and Lipschitz seminorm at most $B$. The map $g:\Z\to G$ is polynomial
for this filtration, with arbitrary coefficients. We allow nonperiodic
orbits. The usual periodic tests lift to this setting and the word
metric is equivalent at fixed dimension \cite[Appendix C]{M}.
Write $\corr(f,\nil)$ for the supremum over the test class.

\begin{theorem}\label{AP:T:thm:necessary}
For integers $k\ge3$, $m\ge2$ there are functions
$f_N:C_N\to\{-1,1\}$, with $|\sum_n f_N(n)|\le1$, such that
\[
 \liminf_{N\to\infty}\|f_N\|_{U^k}\ge c_k m^{-1/q_k},
 \qquad
 \limsup_{N\to\infty}\corr(f_N,\nil_{d,s,M,B}(N))
             \le\min\{1,d/m\}
\]
for every fixed $d,s,M,B\ge1$. One can instead take the functions
to be complex phases, linear on each of the $m$ intervals.
\end{theorem}

\begin{corollary}\label{AP:T:cor:necessary}
Suppose that for each sufficiently small $\delta>0$ every $1$-bounded
function of $U^k$ norm at least $\delta$ has correlation at least
$c_0\delta^a$ with a test in $\nil_{d,s,M,B}(N)$ for all sufficiently
large prime $N$. All four parameters may be arbitrary finite functions
of $\delta$, independent of $N$. Then
\[
                         d\gg_k c_0\delta^{a-q_k}.
\]
The same conclusion holds if the guarantee is required only on the
sign functions of Theorem~\ref{AP:T:thm:necessary}.
\end{corollary}
\begin{proof}
Fix $\delta$ first and set $m=\lfloor(c_k/(2\delta))^{q_k}\rfloor$.
Take $N$ to infinity along the primes with all parameters fixed.
Then $c_0\delta^a\le d/m$, as required.
\end{proof}

Thus at order four any bound $d=(\log(2/\delta))^{O(1)}$ forces
$a\ge8$. The lower bound is compatible with a polynomial correlation
guarantee with unspecified power. At the mass exponent $a=p_4=16/5$,
it forces $d\gg c_0\delta^{-24/5}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.96cm,y=.68cm,font=\small]
\fill[clay!10] (0,0)--(4.8,0)--(0,4.8)--cycle;
\fill[deep!9] (0,4.8)--(4.8,0)--(6.4,0)--(6.4,5.65)--(0,5.65)--cycle;
\foreach \a in {1,2,3,4,5}{\draw[ink!14] (0,\a)--(6.4,\a);}
\foreach \a in {.8,1.8,2.8,3.8,4.8,5.8}{\draw[ink!14] (\a,0)--(\a,5.65);}
\draw[very thick,deep] (0,4.8)--(4.8,0)--(6.4,0);
\draw[ink,-{Latex}] (0,0)--(0,5.95) node[above] {$b$};
\draw[ink,-{Latex}] (0,0)--(6.8,0) node[right] {$a$};
\foreach \a/\b in {0/{16/5},.8/4,1.8/5,2.8/6,3.8/7,4.8/8,5.8/9}
{\draw (\a,.07)--(\a,-.07) node[below] {$\b$};}
\foreach \b in {1,2,3,4,5}{\node[left] at (0,\b) {$\b$};}
\fill[deep] (0,4.8) circle (2.2pt) node[above right] {$(16/5,24/5)$};
\fill[deep] (4.8,0) circle (2.2pt);
\node[clay] at (1.55,1.15) {Impossible};
\node[deep,align=center] at (4.55,3.5) {Attainable on\\the interval class};
\node[rotate=-35.3,fill=white,inner sep=1pt] at (2.32,2.48) {$a+b=8$};
\end{tikzpicture}
\caption{Order four. For dimension $O(\delta^{-b})$ and correlation
$\gg\delta^a$, necessarily $a+b\ge8$. The line is attained on the
class in Section~\ref{AP:T:sec:model}. The range $a<16/5$ is excluded
by an interval indicator regardless of dimension.}
\label{AP:T:fig:boundary}
\end{figure}

The paper gives two routes to the lower bound on dimension.
Section~\ref{AP:T:sec:net} gives a short counting proof with a
degree-dependent factor. Section~\ref{AP:T:sec:joint} removes the factor
and works for every choice of independent limiting frequencies.
Section~\ref{AP:T:sec:signs} transfers the obstruction to balanced signs.
We finish with a matching theorem for disjoint intervals.

\section{The intervals and a counting proof}\label{AP:T:sec:net}

Partition the circle into the half-open intervals
$I_j=[(j-1)/m,j/m)$ for $1\le j\le m$. For integers $b_{j,N}$ put
\begin{equation}\label{AP:T:eq:example}
 u_N(n)=e(b_{j,N} n/N)\quad \text{when } n/N\in I_j.
\end{equation}
No condition on the frequencies is needed for the norm estimate.

\begin{lemma}\label{AP:T:lem:shifts}
For all $N$ and $k\ge3$,
\[
    \|u_N\|_{U^k}^{2^k}\ge
          (100m)^{-2}(24/25)^{2^{k-2}} .
\]
\end{lemma}
\begin{proof}
Take $0\le h,h'\le\lfloor N/(100m)\rfloor$. At most $m(h+h')$
of the points $n$ have an interval boundary between $n$ and
$n+h+h'$ in cyclic order, counting a boundary at the right end.
At every other point $\Delta_h\Delta_{h'}u_N(n)=1$. Thus this
second difference has mean of modulus at least $24/25$.
Two applications of the defining recursion give
\[
 \|u_N\|_{U^k}^{2^k}
 =\E_{h,h'}\|\Delta_h\Delta_{h'}u_N\|_{U^{k-2}}^{2^{k-2}} .
\]
Every summand is nonnegative and every norm on the right is at
least the absolute mean, by Cauchy--Schwarz. Restricting to the
indicated shifts proves the bound.
\end{proof}

\subsection{How many tests are distinguishable?}
A sup norm $\tau$-net is a finite list within distance $\tau$ of
every member of a class, simultaneously at every input.
We use a standard covering bound, keeping track of the exponent.
See Frantzikinakis \cite[Proposition 6.2]{AP:T:Fra} for earlier discretization
of linear orbits, Bhattacharya, Ganguly, Shao and Zhao
\cite[Lemmas B.6--B.7]{AP:T:BGSZ} for the polynomial orbit estimate,
and Altman \cite[Appendix A]{AP:T:Alt} for the passage to nilsequences.
Bri\"et and Green \cite[Section 3]{AP:T:BG} use such nets with random
signs on sparse sets. Here the independent choices will be the
frequencies on whole intervals.

\begin{lemma}\label{AP:T:lem:net}
For each fixed $d,s,M,B$ and $0<\tau<1$, the test class has a
sup norm $\tau$-net in the class of size at most
\[
                 C_{d,s,M,B,\tau}\, N^{d s(s+1)/2}.
\]
\end{lemma}
\begin{proof}
Only finitely many coordinate models occur. Indeed the bracket
constants belong to a finite set of rationals, which fixes finitely
many simply connected Lie groups in basis coordinates. The lattice
has integral second-kind coordinates and the filtration is specified
by the dimensions of the final coordinate segments. Fix a model.
The orbit bound in \cite[Lemma B.7]{AP:T:BGSZ} has exponent
$\sum_{i=1}^s i\dim G_i\le ds(s+1)/2$. We give a direct check of
the upper estimate that suffices here.

Order coordinates by weights $w=1,\ldots,s$. In a coordinate of
weight $w$, a polynomial curve has the form
$\sum_{j=0}^w a_j\binom n j$. The product law adds the two
coordinates and a polynomial in lower coordinates of weighted
degree at most $w$ \cite[Lemma 6.7 and Appendix A]{GT}.
By right multiplication by lattice curves, reduce all $a_j$ to
$[0,1)$. In fact one may successively subtract an integer-valued
binomial polynomial in each coordinate. This leaves the earlier
coordinates unchanged, preserves the bounds on degrees and does
not change the orbit in the quotient.

Partition the range of $a_j$ into cells of length at most
$cN^{-(s-w+j)}$ for a small fixed $c>0$. The coordinate difference
between two curves in one cell of the product partition is
$O_s(cN^{w-s})$, and each coordinate is $O_s(N^w)$.
In the coordinate polynomial of $g'(n)g(n)^{-1}$ subtract its
value at $g'=g$. Each term in the resulting expansion has total
weight at most $s$ and contains a changed coordinate, which saves
a factor $N^s$. Hence each displacement coordinate is $O_G(c)$.
The quotient distance is at most the sum of their absolute values.
The number of cells per weight-$w$ coordinate contributes exponent
\[
       \sum_{j=0}^w(s-w+j)
       =\frac{s(s+1)-(s-w)(s-w-1)}2
       \le\frac{s(s+1)}2 .
\]
On the fixed compact quotient the readouts have a finite sup norm
net independent of $N$ by Arzel\`a--Ascoli. Take its radius less
than $\tau/4$, then $c$ small enough that the orbit error times
$B$ is below $\tau/2$. Taking one representative test from each
nonempty joint cell proves the result.
\end{proof}

\begin{proposition}\label{AP:T:prop:count}
Suppose $\mathcal A_N$ is any class of $1$-bounded functions on
$C_N$ with sup norm $\tau$-nets of size $O_\tau(N^b)$ for every
fixed $\tau>0$, with a common exponent $b\ge0$. Choose the $m$ frequencies in \eqref{AP:T:eq:example}
independently and uniformly in $C_N$. For fixed $m,\tau$,
\[
 \PP\left(\sup_{v\in\mathcal A_N}\corr(u_N,v)>
     \lfloor b\rfloor(1/m+1/N)+2\tau\right)=o(1).
\]
Here the nets are taken inside the class.
\end{proposition}
\begin{proof}
For a fixed net member $v$ let
\[
 X_j=\frac1N\sum_{n/N\in I_j}
              e(b_{j,N}n/N)\overline{v(n)} .
\]
Then $|X_j|\le1/m+1/N$. Orthogonality gives
$\E|X_j|^2=N^{-2}\sum_{n/N\in I_j}|v(n)|^2\le1/N$.
The $X_j$ are independent, so the probability that $|X_j|>\tau/m$
on at least $r=\lfloor b\rfloor+1$ intervals is at most
$\binom mr (m^2/(\tau^2 N))^r$. After summing over the net this
is $O_{m,\tau}(N^{b-r})$. Outside this event the small contributions
sum in modulus to at most $\tau$. Approximation by the net costs
another $\tau$.
\end{proof}

Combining the two lemmas and the proposition already gives the
power in Corollary~\ref{AP:T:cor:necessary} for fixed degree, with a
constant that can depend on that degree. One first fixes the
parameters of the proposed inverse theorem, then takes $N$ large
for each $\tau$. The next argument replaces $ds(s+1)/2$ by $d$
and makes the choice of frequencies explicit.

\section{A limit on simultaneous frequencies}\label{AP:T:sec:joint}

Let $\alpha_1,\ldots,\alpha_m\in\R$ be such that
$1,\alpha_1,\ldots,\alpha_m$ are linearly independent over $\mathbb Q$.
For example one can use the first $m$ positive powers of a
transcendental number in $(0,1)$. Take any integers $b_{j,N}$
such that $b_{j,N}/N\to\alpha_j$.

\begin{proposition}\label{AP:T:prop:simultaneous}
Fix an orbit $g_N$ for each $N$ on the same filtered nilmanifold
$H/\Gamma$, with bounded polynomial degree. Let $I_j$ be fixed
subintervals of $[0,1)$ of positive lengths. Use any uniformly
bounded and uniformly Lipschitz functions $F_{j,N}$ on $H/\Gamma$.
If the limits
\[
 c_j=\lim_{N\to\infty}\frac1N\sum_{n/N\in I_j}
    e(b_{j,N}n/N)\overline{F_{j,N}(g_N(n)\Gamma)}
\]
exist along a common subsequence, then at most $\dim H$ of these
limits are nonzero.
\end{proposition}

\begin{proof}
Let $J$ be the set of indices with nonzero limit. Put
$P=\R^m\times H$ and $\Lambda=\Z^m\times\Gamma$ and consider
\[
              u_N(n)=(n b_N/N,g_N(n)),\qquad
              b_N=(b_{1,N},\ldots,b_{m,N}).
\]
The point of the product is to handle all the correlations on
the same orbit. We will find a fixed connected rational subgroup
$S$ of $P$ such that
\begin{enumerate}
\item the projection of $\Lie S$ onto $\R^m$ is onto,
\item if $(v,0)\in\Lie S$, then $v_j=0$ for every $j\in J$.
\end{enumerate}
The projected map from $\Lie S$ to $\R^J$ then factors through
its projection to $\Lie H$, giving $|J|\le\dim H$.

\subsection*{The maintained factorization}
Starting with $S=P$, pass to subsequences and write, on the whole
integer interval,
\[
                 u_N(n)=\eps_N(n)v_N(n)\gamma_N(n).
\]
The degree bounds in fixed Mal'cev coordinates are uniform in $N$.
The middle
factor takes values in $S$. The left factor stays in a fixed compact
set and has successive increments $O(1/N)$. The right factor has
rational coordinate polynomials with uniformly bounded common
denominator in the monomial basis. These conditions hold initially
with trivial left and right factors. The constants may change in
each step, but only a bounded number of steps will be used.

There is a fixed $Q$ such that the cosets $\gamma_N(n)\Lambda$
have period $Q$ and belong to one fixed finite set of rational
cosets. Indeed $\gamma_N(n)^{-1}\gamma_N(n+t)$ has rational
coordinate polynomials in $n,t$ of bounded denominator with no
$t$-constant term. Taking $t$ to be a multiple of that denominator
gives integral coordinates. Reduction to the unit coordinate box
by right lattice multiplication preserves a bounded denominator
by the triangular group law. Also the projection of $S$ onto
$\R^m$ is necessarily onto. Otherwise some nonzero integral row
$\ell$ annihilates this rational subspace. Comparing $n$ and
$n+Q$ in the first $m$ coordinates would give
$\|Q\ell\cdot b_N/N\|_{\T}=O(1/N)$, contrary to independence in
the limit.

\subsection*{A dimension drop}
Suppose the second property fails, say $(v,0)\in\Lie S$ and
$v_j\ne0$ for some $j\in J$. Split the interval of the $j$th
correlation into residue classes modulo $Q$, then divide each
class into a sufficiently large fixed number of nearly equal
pieces. On each piece the left factor may be replaced in the
test by its value at the start with arbitrarily small fixed loss.
This uses right invariance of the ambient metric, independently
of the middle factor. On some piece the frozen average stays
bounded away from zero. After passing to a subsequence the
piece has the form $a_N+Qn$, $1\le n\le M_N$, with
$M_N\gg N$, $|a_N|=O(N)$, and the right coset is fixed, say
$\gamma_0\Lambda$ for a rational $\gamma_0$.

The resulting test of $v_N$ lives on
\[
                    S/(S\cap\gamma_0\Lambda\gamma_0^{-1}).
\]
This is a compact nilmanifold. A rational conjugate of a lattice
is commensurable with it, and $S$ is rational. The displayed
lattice is the one required because the variable is multiplied
on the right by $\gamma_0$. The Lipschitz constants of the tests
remain bounded, since the ambient left translations vary in a
compact set and the other maps are fixed smooth maps of compact
quotients. Translation in $S$ by the central element $(tv,1_H)$
multiplies the test by $e(tv_j)$. Its integral therefore vanishes.
Consequently the middle orbit on the piece fails equidistribution
at a fixed positive tolerance.

Apply the one-parameter quantitative Leibman theorem of Green
and Tao \cite[Theorem 2.9]{GT}. Only its one-parameter conclusion
is used here, see also \cite{GTe}. To check the polynomial
hypothesis, choose a fixed rational basis adapted to the lower
central series on this quotient. The coordinate degrees remain
bounded by some $b\ge1$, by the polynomial coordinate changes.
Repeat each lower central layer $b$ times in the filtration.
The coordinate criterion \cite[Lemma 6.7]{GT} now applies.
Take the tolerance small enough also for the rationality of the
chosen fixed basis. The nonzero horizontal character supplied by
the theorem has bounded modulus, so we may pass to a fixed one.
Let $\theta:S\to\R$ be its real lift, integral on the displayed
lattice. By the smoothness bound \cite[Definition 2.7]{GT},
\[
              \theta(v_N(a_N+Qn))=P_N(n)+A_N(n)
\]
where $P_N$ has integer binomial coefficients and the coefficients
of $A_N$ in binomial degree $i$ are $O(N^{-i})$, including $i=0$.
For the constant coefficient simply subtract a nearest integer.

This is an identity of real polynomials, so we can substitute
$n=(x-a_N)/Q$ on the \emph{whole} interval. The two resulting
polynomials $r_N(x),s_N(x)$ have, respectively, bounded rational
denominator and bounded size with increments $O(1/N)$. The first
assertion uses that $a_N$ is integral and the degree and $Q$ are
bounded. The second follows by differentiating on $|n|=O(N)$.
Choose a rational vector $Y\in\Lie S$ with $d\theta(Y)=1$. Write
\[
 v_N(x)=\exp(s_N(x)Y)\,v'_N(x)\,\exp(r_N(x)Y).
\]
Then $v'_N$ takes values in the fixed proper connected rational
subgroup $\ker\theta$. Absorb the outside factors into the left
and right corrections in that order. Polynomial group operations
preserve the degree and denominator conditions with new fixed
bounds, and products of the two compact slow factors remain slow.
This lowers the subgroup dimension while preserving the original
orbit on every interval. Continuing must therefore yield the two
properties asserted at the outset.
\end{proof}

For \eqref{AP:T:eq:example} take $b_{j,N}$ to be nearest integers to
$N\alpha_j$. Given a purported violation of the $d/m$ bound,
pass to a fixed competitor model using the finiteness noted in
Lemma~\ref{AP:T:lem:net}. Pass again so that all interval correlations
converge. Each has limiting modulus at most $1/m$, and at most
$d$ limits are nonzero by Proposition~\ref{AP:T:prop:simultaneous}.
This proves the phase assertion of Theorem~\ref{AP:T:thm:necessary}.

\section{Balanced signs}\label{AP:T:sec:signs}
We complete the proof of Theorem~\ref{AP:T:thm:necessary}. Choose
$w_N$ to be the real or imaginary part of $u_N$ with larger
$U^k$ norm. Its norm is at least half the norm of $u_N$ by the
triangle inequality, and its supremal correlation is bounded by
that of $u_N$ because the test class is closed under conjugation.
The mean of $w_N$ tends to zero by the geometric sum formula on
each interval, since no limiting frequency is an integer.

Independently at each point choose a sign $Z_N(n)$ of expectation
$w_N(n)$. The $2^k$th power of its $U^k$ norm has expectation
$\|w_N\|_{U^k}^{2^k}+O_k(1/N)$. Indeed two distinct vertices of a
uniform additive cube coincide with probability $1/N$, and on
cubes without repetitions the expectation factors. The variance
is $O_k(1/N)$ as well. The products for two cubes are independent
if they are disjoint, and two independent cubes meet with probability
at most $2^{2k}/N$.

For each fixed $1$-bounded test $v$ and each $\tau>0$, Hoeffding's
inequality applied to real and imaginary parts gives
\[
       \PP\big(\corr(Z_N-w_N,v)>\tau\big)
                       \le 4\exp(-c\tau^2 N).
\]
Use Lemma~\ref{AP:T:lem:net} with mesh $\tau/4$ and take a union bound.
With probability tending to one the supremum for the fixed class
is at most $2\tau$. Choose deterministic realizations by a diagonal
argument. At stage $j$ demand the bounds with $\tau=1/j$,
$d,s,M,B\le j$, and an error at most $1/j$ in the norm power.
Each fixed stage is attainable for all sufficiently large $N$.
Taking the stage to infinity sufficiently slowly gives the required
simultaneous estimates. The constant test shows $\E Z_N=o(1)$.
Changing $o(N)$ signs makes the sum zero for even $N$ and of absolute
value one for odd $N$. This changes each correlation by $o(1)$
uniformly and the norm power by $o(1)$ by telescoping the cube
product. Lemma~\ref{AP:T:lem:shifts} gives the asserted lower bound
after a constant adjustment.

\section{A matching result on disjoint intervals}\label{AP:T:sec:model}

Now allow arbitrary fixed disjoint half-open subintervals
$I_1,\ldots,I_m$ of $[0,1)$ with positive lengths $w_j$. Write
\[
 f_N(n)=\sum_{j=1}^m\ind_{I_j}(n/N)\,e(b_{j,N}n/N),\qquad
                  b_{j,N}/N\longrightarrow\alpha_j,
\]
where $1,\alpha_1,\ldots,\alpha_m$ are rationally independent.
Denote by $\mathcal T_d(N)$ the tests on tori of dimension at
most $d$ of the form $F(n\beta)$ with $N\beta=0$ and
$\|F\|_\infty+\Lip(F)\le1$ in the maximum circle metric.

\begin{theorem}\label{AP:T:thm:attain}
Let $k\ge3$, $0<\delta\le1$, $d\ge1$. If
$\limsup_N\|f_N\|_{U^k}\ge\delta$, then
\[
          \liminf_N\corr(f_N,\mathcal T_d(N))
                     \gg_k \min\{\delta^{p_k},d\delta^{q_k}\}.
\]
For each sufficiently small $\delta$ and each $d$ there are examples
in the class with $\liminf_N\|f_N\|_{U^k}\ge\delta$ and
\[
          \limsup_N\corr(f_N,\nil_{d,s,M,B}(N))
                     \ll_k \min\{\delta^{p_k},d\delta^{q_k}\}
\]
for every fixed $s,M,B$. Both conclusions hold along the primes.
\end{theorem}

There are two ways to obstruct correlation. A single short interval
is difficult because of its small mass. Many intervals of equal
length can have total mass one, but a low-dimensional test can
see only a few frequencies. We show that these two obstructions
suffice in the stated class.

\begin{lemma}\label{AP:T:lem:tail}
One has
\[
              \limsup_N\|f_N\|_{U^k}^{2^k}
                \le \binom{2^k-1}{2}\sum_{j=1}^m w_j^3 .
\]
\end{lemma}
\begin{proof}
Assign an interval index $j(\omega)$ to each vertex of the
$k$-cube. On inputs giving that assignment, the product in the
Gowers average is the additive character of $(x,h_1,\ldots,h_k)$
with frequency vector
\[
       \sum_j b_{j,N} v_j,\qquad
       v_j=\sum_{\omega:\,j(\omega)=j}(-1)^{|\omega|}(1,\omega).
\]
The expression remains valid when a vertex wraps around, by
integrality of the frequencies. If some $v_j$ is nonzero, one
coordinate of the frequency vector divided by $N$ tends to a
noninteger by rational independence. With all other coordinates
fixed, the allowed values of the corresponding variable form a
union of $O_k(1)$ intervals, since each condition is the translate
of an interval or is independent of the variable. The geometric
sum in that variable is $O(1)$ for the fixed assignment. Its
normalized contribution tends to zero. There are finitely many
assignments.

If every $v_j$ is zero, each occupied interval receives at least
four vertices. The counts of both parities agree, and a class
of size two would require identical vertices of the Boolean cube.
Thus the interval containing the base contains at least two other
vertices. The base and any two prescribed other vertices are
independent uniform points of $C_N$. Indeed the two distinct
nonzero Boolean rows have a two-column minor of determinant
$\pm1$, so their increments form a uniform pair for every $N$.
Taking a union bound over pairs gives the claim.
\end{proof}

\begin{lemma}\label{AP:T:lem:mass}
Order the lengths decreasingly. For an integer $t\ge1$ put
$w=\sum_{j\le\min(t,m)}w_j$. Under the norm hypothesis of
Theorem~\ref{AP:T:thm:attain},
\[
                         w\gg_k\min(\delta^{p_k},t\delta^{q_k}).
\]
\end{lemma}
\begin{proof}
Split $f_N$ after the first $t$ intervals. The $U^k$ norm of
the first part is at most $(w+o(1))^{1/p_k}$. To recall the
Gowers norm inequality directly, at each vertex take the product
of the absolute values there and at its $k$ neighbours. The
product over all vertices of these products, each raised to
$1/(k+1)$, is the original absolute cube product. H\"older with
$2^k$ equal exponents now gives the bound, since each vertex
and its $k$ neighbours are jointly independent uniform.
For the other part, Lemma~\ref{AP:T:lem:tail} gives a bound for the
limsup of the norm power by
\[
        \binom{2^k-1}{2}\sum_{j>t} w_j^3
                 \le \binom{2^k-1}{2}(w/t)^2 .
\]
The inequality follows from $w_j\le w/t$ in the tail and total
length at most one. By the triangle inequality at least one of
the two parts has limiting upper norm at least $\delta/2$.
\end{proof}

\subsection{Separating the selected intervals with few coordinates}
Discard from the first $\min(t,m)$ intervals all those with length
less than $w/(2t)$. The retained total length is at least $w/2$.
In each remaining interval take its closed middle $10^{-5}$ fraction
as a core. We claim that there are $O(\log(2t))$ integers $a_i$
such that the images of distinct cores under
\[
                  \sigma(x)=(a_i x\bmod1)_i
\]
are at mutual distance at least $1/10$ in the maximum metric.

For two centres let $\Delta$ be their shorter circle distance.
Disjointness gives $\Delta\ge(w_j+w_l)/2\ge w/(2t)$.
For $\Delta\ge w/64$, take an integer $a$ uniformly in
$[1,\lceil 100/w\rceil]$. By the geometric sum formula,
\[
                  |\E e(a\Delta)|\le
                  (2\lceil100/w\rceil\Delta)^{-1}\le0.32.
\]
Since $\cos(2\pi x)\ge 1/\sqrt{2}$ when $\|x\|_{\T}<1/8$,
the probability that $\|a\Delta\|_{\T}\ge1/8$ is bounded below
absolutely. Moving from the two centres to any two core points
costs at most $10^{-5}a(w_j+w_l)/2<0.002$. A union bound over
at most $t^2$ pairs now gives simultaneous separation by
$O(\log(2t))$ such coordinates.

For $\Delta<w/64$, start at $a=\lceil1/w\rceil$ and double until
$a\Delta\ge1/4$. Initially $a\Delta\le1/32$, and the first
successful product is at most $1/2$. The displacement to core
points costs at most $10^{-5}a\Delta$. Taking all the doubling
levels needed for the smallest possible distance $w/(2t)$
adds only $O(\log(2t))$ coordinates. This proves the claim.

\begin{proof}[Proof of Theorem~\ref{AP:T:thm:attain}]
Let $K_j$ be the image of the $j$th retained core and put
$\theta_j(z)=\max(0,1-40\,\operatorname{dist}(z,K_j))$. Here distance is
in the maximum metric. Use the torus orbit with coordinates
$\sigma(n/N)$ and $b_{j,N}n/N$ for the retained $j$. It is
linear and $N$-periodic. Use the readout
\[
                         F(z,y)=\sum_j\theta_j(z)e(y_j).
\]
At each point at most one summand is nonzero. Its supremum norm
is at most one, and its Lipschitz seminorm is bounded absolutely.
For points in the same support this follows from the product
rule. Distinct supports are at distance at least $1/20$.
When one point is outside all supports use the Lipschitz bound
of the tent at the other point. Scale by an absolute constant.

The diagonal contributions to the correlation before scaling
are nonnegative and sum to at least $10^{-5}w/2+o(1)$.
Every cross term tends to zero. It is a geometric progression
whose frequency tends to a noninteger, weighted by a fixed
piecewise continuous function of $n/N$. Approximation by step
functions proves the assertion. We have used $t+O(\log(2t))$
coordinates at most. For large $d$ take $t=\lfloor d/2\rfloor$.
For the remaining bounded $d$, just use the first character with
constant scaling. It gives limiting correlation a constant times
$w_1$ by the same cancellation of cross terms. The lower bound
follows from Lemma~\ref{AP:T:lem:mass}.

For the reverse bound, if $d\delta^{q_k}\le\delta^{p_k}$ use
the equal intervals from Theorem~\ref{AP:T:thm:necessary} with
$m=\lfloor(c_k/(2\delta))^{q_k}\rfloor$ and use the phase version.
Otherwise take a single interval of length $w=C_k\delta^{p_k}$
with an irrational limiting slope. Its mean absolute value tends
to $w$, which bounds correlation. The phase cancels exactly
on every internal cube. The base and all steps in $[0,w/(2k))$
in normalized units give such cubes for an interval starting at
zero, so choosing $C_k$ sufficiently large gives the norm bound.
\end{proof}

\subsection*{Scope}
The example rules out correlation of order $\delta^{p_k}$ in
polylogarithmic dimension. It leaves open whether the exponent $q_k$ is
attainable with polylogarithmic dimension for arbitrary inputs,
and whether the mass exponent $p_k$ can always be attained at
dimension of order $\delta^{p_k-q_k}$. The positive assertion of
Theorem~\ref{AP:T:thm:attain} concerns only the interval model.
These lower bounds are independent of any quantitative
inverse theorem.
\clearpage
\endgroup

\clearpage
\begingroup
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\R}{}\renewcommand{\R}{\mathbb R}
\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\N}{}\renewcommand{\N}{\mathbb N}
\providecommand{\T}{}\renewcommand{\T}{\mathbb T}
\providecommand{\E}{}\renewcommand{\E}{\mathbb E}
\providecommand{\PP}{}\renewcommand{\PP}{\mathbb P}
\providecommand{\one}{}\renewcommand{\one}{\mathbf 1}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\Lip}{}\renewcommand{\Lip}{\operatorname{Lip}}
\providecommand{\sgn}{}\renewcommand{\sgn}{\operatorname{sgn}}
\providecommand{\supp}{}\renewcommand{\supp}{\operatorname{supp}}
\providecommand{\Span}{}\renewcommand{\Span}{\operatorname{span}}
\providecommand{\id}{}\renewcommand{\id}{\mathrm{id}}
\providecommand{\norm}{}\renewcommand{\norm}[1]{\left\|#1\right\|}
\providecommand{\abs}{}\renewcommand{\abs}[1]{\left|#1\right|}
\providecommand{\fl}{}\renewcommand{\fl}[1]{\lfloor #1\rfloor}
\providecommand{\cl}{}\renewcommand{\cl}[1]{\lceil #1\rceil}
\providecommand{\rz}{}\renewcommand{\rz}[1]{\|#1\|_{\R/\Z}}
\providecommand{\cC}{}\renewcommand{\cC}{\mathcal C}
\providecommand{\cV}{}\renewcommand{\cV}{\mathcal V}
\providecommand{\cS}{}\renewcommand{\cS}{\mathfrak S}
\providecommand{\Dn}{}\renewcommand{\Dn}[1]{\|#1\|_{D,i}}
\providecommand{\Lam}{}\renewcommand{\Lam}{\Lambda_D}
\providecommand{\nup}{}\renewcommand{\nup}{\bar\nu}
\providecommand{\Th}{}\renewcommand{\Th}{\Theta_i}
\providecommand{\Lm}{}\renewcommand{\Lm}{\mathcal L_{m,i}}
\providecommand{\Ps}{}\renewcommand{\Ps}{\Psi_i}
\providecommand{\wmi}{}\renewcommand{\wmi}{w_{-}}
\providecommand{\wpl}{}\renewcommand{\wpl}{w_{+}}
\providecommand{\Cinv}{}\renewcommand{\Cinv}{C_{\mathrm{inv}}}
\providecommand{\Dinv}{}\renewcommand{\Dinv}{D_{\mathrm{inv}}}
\providecommand{\Csd}{}\renewcommand{\Csd}{C_{\mathrm{sd}}}
\providecommand{\Cdir}{}\renewcommand{\Cdir}{C_{\mathrm{dir}}}
\definecolor{deep}{HTML}{006F6A}
\definecolor{ink}{HTML}{19374C}
\definecolor{clay}{HTML}{994421}
\setlength{\emergencystretch}{2em}
\section{Narrow five-term progressions with shifted-prime differences}\label{AP:P:start}

\subsection{The question}
Green and Tao proved that every subset of the primes of positive relative
upper density contains arbitrarily long arithmetic progressions \cite{AP:P:GT}. Two natural
refinements ask how \emph{short} the common difference of such a progression
can be, and whether the common difference can be prescribed to lie in a thin
arithmetic set such as the shifted primes $p-1$. Here we treat both
refinements at once for progressions of length five, in sets of primes whose
relative density is allowed to tend to zero.

A random model indicates the scale of the problem. Up to $X$ the primes
have density about $1/\log X$. A random set of that density in an interval
of length $M=(\log X)^{B}$ has relative density about $M^{-1/B}$, and a
random subset of $[M]$ has a threshold of order $M^{-1/(k-1)}$
for the following property, with $k\ge3$ and $\delta>0$ fixed:
every subset of relative density at least $\delta$ contains a nonconstant
$k$-term progression. See Conlon and Gowers \cite[Theorem 1.12]{AP:P:CG}
and independently Schacht \cite[Theorem 2.2]{AP:P:Schacht}. Tao and Ziegler
\cite[Proposition 2]{AP:P:TZ} apply this principle in the Cram\'er model. So one expects relatively dense sets of
primes to contain $k$-term progressions with difference at most
$(\log X)^{B}$ as soon as $B>k-1$. Tao and Ziegler
\cite[Proposition~1]{AP:P:TZ} showed that $B\ge k-1$ is necessary: a subset of
the primes of positive relative density can avoid all $k$-term progressions
with difference below $\eps(\log X)^{k-1}$. They also showed that some
exponent $B=B(k)$ suffices \cite{AP:P:TZ}. Shao obtained
$B=(k-1)2^{k-2}+\eps$ \cite{AP:P:ShOld} and recently
$B=k2^{k-3}+\eps$ \cite{AP:P:Sh}, both for fixed relative density and with
constants depending on it. For $k=5$ the latter exponent is $20$.

Restricting the difference to shifted primes is a separate classical
theme. For dense sets of integers it goes back to S\'ark\"ozy \cite{AP:P:Sar} for two terms,
and to Wooley and Ziegler \cite{AP:P:WZ} and to Frantzikinakis, Host and Kra for longer
patterns \cite{AP:P:FHK}. L\^e and Wolf \cite{AP:P:LW} proved that dense subsets of the
primes contain $a+P_1(p-1),\ldots,a+P_k(p-1)$ for polynomials vanishing at
zero; their argument takes $p-1$ up to a small power of $X$. Le and L\^e
\cite{AP:P:LeLe} extended this to multidimensional configurations in the primes.
Krause, Mousavi, Tao and
Ter\"av\"ainen \cite{AP:P:KMTT} recently gave quantitative bounds for dense
subsets of the integers lacking $x,x+(p-1),\ldots,x+(k-1)(p-1)$.

\subsection{Results}
Informally, our main result says the following. If a set of primes up to
$X$ has relative density at least $\exp(-(\log\log\log X)^c)$, then it
contains five primes in arithmetic progression whose common difference is
one less than a prime and has size $(\log X)^{20+o(1)}$, where the $o(1)$
is a negative power of $\log\log X$. This threshold rests on the dense
Szemer\'edi bound of \cite{AP:P:OAI}; with the bound of \cite{AP:P:LSSz} in its place
the same holds at relative density $\exp(-(\log\log\log\log X)^{c'})$.
Throughout, logarithms are natural and $\pi(X)$ is the number of primes up
to $X$.

\begin{theorem}\label{AP:P:thm:main}
There are absolute constants $c,c',\tau>0$ and $X_0$ with the following
property. Let $X\ge X_0$, let $A$ be a set of primes in $[1,X]$ with
$|A|\ge\delta\pi(X)$, and put
$Q(X)=(\log X)^{20}\exp\big((\log\log X)^{1-\tau}\big)$.
\begin{enumerate}
\item[(a)] If $\delta\ge\exp\big(-(\log\log\log X)^{c}\big)$, then there are
a prime $p$ and an integer $x$ such that
\[
     x+j(p-1)\in A\quad(j=0,1,2,3,4),\qquad 1\le p-1\le Q(X).
\]
This part uses the quantitative Szemer\'edi theorem
\cite[Theorem~1.1, (1.2)]{AP:P:OAI}, in its version dated 23~September~2026, as a black box.
\item[(b)] Without that input, using \cite[Theorem~1.1]{AP:P:LSSz} in its place,
the same conclusion holds whenever
$\delta\ge\exp\big(-(\log\log\log\log X)^{c'}\big)$.
\end{enumerate}
\end{theorem}

Dropping the requirement that $p$ is prime gives a nonconstant five-term
progression in $A$ with common difference at most $Q(X)$. Since
\[
   Q(X)=(\log X)^{20+\epsilon(X)},\qquad
   \epsilon(X)=(\log\log X)^{-\tau},
\]
the excess of the exponent over $20$ tends to zero at a fixed polynomial
rate in $1/\log\log X$. The constants are absolute and the statement is
uniform in $A$. The proof gives counts of the expected order up to a factor
$(\log X)^{o(1)}$. Write $\delta_X=\exp(-(\log\log\log X)^c)$ in case~(a) and
$\delta_X=\exp(-(\log\log\log\log X)^{c'})$ in case~(b). The corollaries
below hold in both cases, each with the input of the corresponding case of
Theorem~\ref{AP:P:thm:main}.

\begin{corollary}\label{AP:P:cor:counts}
Under the hypotheses of either case of Theorem~\ref{AP:P:thm:main}, where all
$o(1)$ terms tend to zero as $X\to\infty$ uniformly in $A$:
\begin{enumerate}
\item the number of pairs $(x,p)$ as in Theorem~\ref{AP:P:thm:main} is at least
$X(\log X)^{15-o(1)}$;
\item the number of distinct primes $p$ occurring in such pairs is at least
$(\log X)^{20-o(1)}$.
\end{enumerate}
\end{corollary}

Grouping short intervals by residue classes gives a statement for almost
all short intervals, with the density threshold measured against
$H/\log X$ rather than the number of primes in the interval.

\begin{corollary}\label{AP:P:cor:short}
Let $\delta_X$ be the threshold of either case of Theorem~\ref{AP:P:thm:main},
and let $Q(X)\le H\le X/2$. For all
but at most $16\delta_X^{1/2}X$ integers $x\in[0,X-H]$, every set of primes
in $(x,x+H]$ with at least $\delta_X^{1/2}H/\log X$ elements contains five
primes $x'+j(p-1)$, $0\le j\le4$, with $p$ prime and $1\le p-1\le Q(X)$.
\end{corollary}

Greedy extraction in each colour class gives a covering statement.

\begin{corollary}\label{AP:P:cor:colour}
Let $\delta_X$ and $Q(X)$ be as above. For every colouring of the primes up
to $X$ with at most $\delta_X^{-1/2}$ colours there is a family of
monochromatic configurations $x+j(p-1)$, $0\le j\le4$, with $p$ prime and
$1\le p-1\le Q(X)$, whose sets of terms are pairwise disjoint, covering all
but at most $\delta_X^{1/2}\pi(X)$ of the primes up to $X$.
\end{corollary}

The counts rest on a transference statement, Theorem~\ref{AP:P:thm:transfer},
which is simultaneous in the following sense. After the $W$-trick, every
function $f$ bounded both by the fixed-level majorant $\nu_0$ and by $m$ times
the capped majorant $\nu_1$ has a model $g(f)$ with values in $[0,2]$, chosen
from $f$ alone. For any five such functions the progression count of
$(f_1,\ldots,f_5)$ differs from that of $(g(f_1),\ldots,g(f_5))$ by a negative
power of $\log\log X$, and the count weighted by the normalized shifted-prime
difference differs from the unweighted count by another such power. Both
bounds hold for all $f_1,\ldots,f_5$ in this class, with absolute implied
constants that do not depend on the means of the $f_j$. We do not claim them
for functions dominated by only one of the two majorants.
The density of $A$ enters only through the dense count of the model.

\subsection{Comparison with earlier results}
Table~\ref{AP:P:tab:compare} lists the results closest to
Theorem~\ref{AP:P:thm:main}. Their hypotheses differ in the ambient set, in the
admissible relative density, in the restriction on the difference and in the
width. We read each statement directly from the cited source.

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\caption{Hypotheses and conclusions of related results for five-term
patterns. Here $X$ or $N$ is the size of the ambient interval and $\delta$
is the relative density, and $\log_4X=\log\log\log\log X$. A dash means that
no restriction is imposed.}
\label{AP:P:tab:compare}
\begin{tabular}{@{}lllll@{}}
\toprule
Source & Ambient set & Relative density & Difference & Width\\
\midrule
Tao--Ziegler \cite{AP:P:TZ} & primes & fixed $\delta>0$ & -- & $(\log X)^{L}$, $L=L(k)$\\
Shao \cite[Thm 1.3]{AP:P:ShOld} & primes & fixed $\delta>0$ & -- & $(\log X)^{32+\eps}$\\
Shao \cite[Thm 1.1]{AP:P:Sh} & primes & fixed $\delta>0$ & -- & $(\log X)^{20+\eps}$\\
Ter\"av\"ainen--Wang \cite[Thm 1.1]{AP:P:TW} & primes & $\exp(-(\log\log\log X)^{c})$ & -- & --\\
L\^e--Wolf \cite[Thm 4]{AP:P:LW} & primes & fixed $\delta>0$ (upper) & $p-1$ & $X^{\eta}$ (proof)\\
KMTT \cite[Cor 1.1]{AP:P:KMTT} & integers & $\exp(-(\log\log\log N)^{c})$ & $p-1$ & --\\
Theorem~\ref{AP:P:thm:main}(a) & primes & $\exp(-(\log\log\log X)^{c})$ & $p-1$ & $(\log X)^{20+o(1)}$\\
Theorem~\ref{AP:P:thm:main}(b) & primes & $\exp(-(\log_4X)^{c'})$ & $p-1$ & $(\log X)^{20+o(1)}$\\
\bottomrule
\end{tabular}
\end{table}

The width exponent in Theorem~\ref{AP:P:thm:main} is Shao's exponent for $k=5$.
We do not improve it. What changes is the dependence on the density, the
rate at which the excess decays, and the restriction of the difference. For
the density we follow the dense-model strategy of Ter\"av\"ainen and Wang
\cite{AP:P:TW}: a bounded model of the prime function is produced and a
quantitative Szemer\'edi theorem is applied to it. Here that input is
\cite[Theorem~1.1]{AP:P:OAI} in case~(a) and \cite[Theorem~1.1]{AP:P:LSSz} in
case~(b). The dense count costs a factor $L^{-3}$, where $L$ is a length at
which the dense theorem applies, and it must beat errors that are negative
powers of $\log\log X$. So $L$ may be at most a small power of $\log\log X$:
the quasipolynomial saving of \cite{AP:P:OAI} then allows a triple-logarithmic
density, and the saving $\exp(-(\log\log L)^{c_{\mathrm{LSS}}})$ of
\cite{AP:P:LSSz} a quadruple-logarithmic one. The rate of the excess comes from
running Shao's method with a moment order $m$ that grows like a small power
of $\log\log X$. That requires estimates for the sieve majorant that are
uniform in $m$, and a dense model whose error is a power of $1/\log\log X$.
Shao \cite{AP:P:ShPure} showed that Gowers uniformity of a majorant alone does not
control progression counts in general. Our counting argument uses, besides
Gowers norms, the explicit structure of the sieve weights through Shao's
restricted linear forms.

\subsection{Main ideas}
\emph{Two majorants.} After the $W$-trick a set of primes becomes a
function $f$ on $\Z/N\Z$ with $N\asymp X/W$. We bound $f$ by two different
Selberg-type sieve weights. The first, $\nu_0$, has a fixed level and is used
to build the dense model and to control dual functions. The second,
$\nu_1$, has a level divided by $m$ and is capped. It supports the growing
trace moments. Both weights are products of a medium-prime factor $\cC$,
which only records coprimality to primes in an interval $(w,z]$, and a
large-prime factor. On a sum over $n$ with distinct shifts, every product of
these weights has a main term depending only on which positions carry
$\cC$. This exact cancellation drives the whole argument.

\emph{A dense model on short windows.} Cut $\Z/N\Z$ into windows of length
$H=(\log X)^{20+o(1)}$. On most windows the majorant $\nu_0$ is close to
$1$ in $U^4$ and bounded in $U^5$. On such a window we build a bounded model
$g$ of $f$ by an energy increment. Each step needs a structured function
correlating with $f-g$. Theorem~\ref{N:thm:main} at $s=4$ gives, for $1$-bounded functions on cyclic groups, correlation
$(\delta/2)^{C}$ with a nilsequence of dimension $C(1+\log(2/\delta))^{C}$. We
transfer it to functions bounded by a majorant using only fourth and fifth
Gowers norms of the majorant (Proposition~\ref{AP:P:prop:sparse}). The test
functions produced in this way are positive combinations of polynomially
many nilsequences of polylogarithmic dimension. The medium-prime factor
$\cC$ has a positive bias against such tests of at most $\exp(-w^{b_0})$.
This is proved by a step-reduction argument after Ter\"av\"ainen and Wang,
with Leng's equidistribution theorem. Polynomial correlation keeps the
number of increment steps below the available dimension budget. With a
quasipolynomial input the same argument gives a dense model error only of
size $\exp(-(\log w)^{\lambda}/4)$, and then, for unrestricted differences, an
excess over $20$ decaying like $\exp(-(\log\log\log X)^{\lambda+o(1)})$ rather than
a power of $1/\log\log X$; see Section~\ref{AP:P:sec:remarks}.

\emph{Counting at growing moment order.} To compare progression counts of
$f$ and of its model we follow Shao \cite{AP:P:Sh}. After $k-3=2$ applications
of Cauchy--Schwarz, an average over two short variables is bounded by an
operator norm, and $\|T\|_{op}^{2m}\le \operatorname{tr}((TT^*)^m)$. The
trace is a sieve average over a system $\Lm$ of $40m$ linear forms. Shao
showed that, after excluding a set of degenerate parameters $\Th$, every
collision of these forms has codimension cost at most $20(1+4/m)$ powers
of $\log N$. Running this with $m$ a power of $w$ requires moment estimates
for $\nu_1$ uniform over products of $O(m)$ factors. We use a fixed
Gevrey cutoff in the sieve weights, whose Fourier transform decays like
$\exp(-c_\psi|t|^{1/2})$ for an absolute $c_\psi>0$.

\emph{The prime selector stays in the kernel.} The difference weight
$t=\lambda-1$, where $\lambda(d)$ is the normalized logarithmic weight of the
prime $Wd+1$, never becomes an extra position. In Shao's argument it enters only through the
short shifts of the two difference variables. After the Cauchy--Schwarz
steps it is a bounded multiplier independent of $n$, which we place inside
the operator kernel. Averaging over $n$ first, the main terms of all centred
products cancel pointwise in the shift variables. Hence no form is added
and the exponent remains $20$. The weighted counts are then compared with
unweighted counts by an induction on the number of sparse positions whose
base case is the generalized von Neumann inequality with the selector in
the difference slot. This needs only $\|t\|_{U^5[D]}$.

\emph{The shifted primes.} For the Gowers uniformity of the normalized
shifted primes on $[D]$ we use the argument of \cite{AP:P:KMTT}, which compares
the primes with a Siegel model. If an exceptional zero exists at the
relevant scale and its conductor divides the small modulus, the normalized
weight is $\rho^{-1}$ times the prime indicator with
$\rho\gg(\text{conductor})^{-1}$. We choose between two values of $w$ so
that $\rho^{-1}$ is at most $\exp(O(w^{\vartheta}))$, which is harmless in
the kernel estimate. Mousavi \cite[Proposition~4.1]{AP:P:Mou} gives the same
uniformity with $\rho=1$ using an external exclusion of Landau--Siegel
zeros. We do not need that input.

\subsection{Plan of the proof}
Figure~\ref{AP:P:fig:plan} shows the dependencies. Section~\ref{AP:P:sec:setup} fixes
notation, normalizations and all parameters. Section~\ref{AP:P:sec:inverse}
proves the sparse inverse theorem from the bounded cyclic theorem.
Section~\ref{AP:P:sec:nil} collects the nilsequence tools: a direct estimate for
unbounded inputs, a factorization lemma with bounded denominators and an
extrapolation lemma. Section~\ref{AP:P:sec:sieve} proves the sieve moment
estimates, fixed and growing, and records the collision bounds.
Section~\ref{AP:P:sec:windows} builds the local dense model and passes to the
narrow dual norm. Section~\ref{AP:P:sec:kernel} proves the kernel estimate with
difference weights. Section~\ref{AP:P:sec:transfer} carries out both
transference inductions. Section~\ref{AP:P:sec:primes} supplies the shifted-prime
input. Section~\ref{AP:P:sec:proofs} proves the theorem and corollaries, and
Section~\ref{AP:P:sec:remarks} compares with quasipolynomial inputs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,box/.style={draw=ink!60,rounded corners=2pt,
 align=center,inner sep=4pt,minimum height=0.95cm,text width=3.45cm},
 arr/.style={-{Latex[length=1.6mm]},ink!70,thick}]
\node[box,fill=clay!6] (cyc) at (0,0) {Bounded cyclic $U^4$\\ inverse, Thm~\ref{AP:P:thm:cu4}};
\node[box,fill=deep!5] (sp) at (0,-1.6) {Sparse inverse,\\ Prop.~\ref{AP:P:prop:sparse}};
\node[box,fill=deep!5] (sv) at (4.6,0) {Sieve moments,\\ \S\ref{AP:P:sec:sieve}};
\node[box,fill=clay!6] (len) at (9.2,0) {Leng's theorem,\\ Thm~\ref{AP:P:thm:leng}};
\node[box,fill=deep!5] (pos) at (9.2,-1.6) {Medium primes vs\\ nilsequences, Prop.~\ref{AP:P:prop:B}};
\node[box,fill=deep!5] (win) at (4.6,-1.6) {Typical windows,\\ Prop.~\ref{AP:P:prop:windows}};
\node[box,fill=deep!5] (dm) at (4.6,-3.2) {Local dense model,\\ Prop.~\ref{AP:P:prop:dm}};
\node[box,fill=deep!5] (dn) at (4.6,-4.8) {Narrow dual norm,\\ Prop.~\ref{AP:P:prop:dualnorm}};
\node[box,fill=deep!5] (ker) at (0,-4.8) {Kernel estimate\\ with weights, Prop.~\ref{AP:P:prop:kernel}};
\node[box,fill=deep!5] (unw) at (4.6,-6.4) {Unweighted counts,\\ Prop.~\ref{AP:P:prop:unweighted}};
\node[box,fill=clay!6] (oai) at (9.2,-6.4) {Dense bound \cite{AP:P:OAI}\\ or \cite{AP:P:LSSz}, Lemma~\ref{AP:P:lem:dense}};
\node[box,fill=deep!5] (wtd) at (0,-6.4) {Weighted comparison,\\ Prop.~\ref{AP:P:prop:weighted}};
\node[box,fill=clay!6] (km) at (0,-8.0) {Shifted primes in $U^5$\\ \cite{AP:P:KMTT}, Prop.~\ref{AP:P:prop:kmtt}};
\node[box,fill=ink!6] (main) at (4.6,-8.0) {Theorem~\ref{AP:P:thm:main}};
\draw[arr] (cyc)--(sp); \draw[arr] (sp)--(dm); \draw[arr] (sv)--(win);
\draw[arr] (win)--(dm); \draw[arr] (len)--(pos); \draw[arr] (pos)--(dm);
\draw[arr] (dm)--(dn); \draw[arr] (dn)--(unw); \draw[arr] (ker)--(unw);
\draw[arr] (sv.north) -- ++(0,0.35) -| (-2.25,-4.8) -- (ker.west);
\draw[arr] (ker)--(wtd); \draw[arr] (km)--(wtd);
\draw[arr] (oai)--(unw); \draw[arr] (unw)--(main); \draw[arr] (wtd)--(main);
\end{tikzpicture}
\caption{Structure of the proof. Shaded orange boxes are quoted inputs.}
\label{AP:P:fig:plan}
\end{figure}

\subsection{What is borrowed and what is new}
The overall transference structure, the systems $\Ps$ and $\Lm$, their
collision exponents and the Schatten norm step are Shao's \cite{AP:P:Sh}.
Shao points to Pascadi's use of Schatten norms in sparse regularity
\cite{AP:P:Pascadi}. For the Goldston--Y{\i}ld{\i}r{\i}m divisor sums,
their smoothing and the fixed-order shift calculation, see
\cite[Appendix D]{GTlinear} and \cite[Section 3]{AP:P:ShOld}. The
dense-model route with a quantitative Szemer\'edi input and the step
reduction for nilsequences are modelled on Ter\"av\"ainen and Wang
\cite{AP:P:TW}, with Leng's equidistribution theorem \cite{LengGeneral} as the
engine. The shifted-prime uniformity is from \cite{AP:P:KMTT}. The dense
Szemer\'edi input is \cite[Theorem~1.1, (1.2)]{AP:P:OAI} in case~(a) and
\cite[Theorem~1.1]{AP:P:LSSz} in case~(b), each used only as stated. The bounded
inverse theorem is Theorem~\ref{N:thm:main} at $s=4$. The
arguments written out in full here are the transfer of that theorem to
majorized functions, the moment estimates uniform in the number of factors,
the bias bound for the medium-prime factor against nilsequences with the
bounded-denominator factorization, the window construction, the kernel
estimate with multipliers, and the two inductions. Several of these are
adaptations of the cited arguments and we indicate the source at each
point. We make no claim of priority for any of the ingredients or for
their combination.
\section{Notation, normalizations and parameters}\label{AP:P:sec:setup}

This section fixes conventions used everywhere else. Subsection~\ref{AP:P:ssec:gowers}
records the Gowers norms in three normalizations and two elementary lemmas
relating them. Subsection~\ref{AP:P:ssec:nil} states the nilsequence conventions of
Leng and of Leng, Sah and Sawhney, and lists the facts quoted from their
appendices. Subsection~\ref{AP:P:ssec:param} fixes all parameters at once.

\subsection{General notation}
We write $[N]=\{1,\ldots,N\}$ and $C_N=\Z/N\Z$, and $[n]\in[N]$ denotes the
representative of $n\in C_N$. For a finite nonempty set $S$ we write
$\E_{x\in S}=|S|^{-1}\sum_{x\in S}$, and $\E$ alone means the average over
$C_N$. We put $e(t)=\exp(2\pi i t)$ and write $\rz{t}$ for the distance from $t$
to the nearest integer. All logarithms are natural. A statement holds for $X$
\emph{sufficiently large} if it holds for all $X$ larger than an absolute
constant, and $A\ll B$ or $A=O(B)$ means $|A|\le KB$ with an absolute $K$.
Subscripts indicate any other dependence. An interval is a set of consecutive
integers.

\subsection{Gowers norms}\label{AP:P:ssec:gowers}
For a finite abelian group $G$, functions $F_\omega:G\to\C$ indexed by
$\omega\in\{0,1\}^k$, and the conjugation $\mathcal C^{j}z=\bar z$ for odd $j$
and $z$ for even $j$, the Gowers inner product and norm are
\[
 \langle(F_\omega)\rangle_{U^k(G)}=\E_{x\in G,\,h\in G^k}
         \prod_{\omega}\mathcal C^{|\omega|}F_\omega(x+\omega\cdot h),\qquad
 \|F\|_{U^k(G)}^{2^k}=\langle(F)_{\omega}\rangle_{U^k(G)}.
\]
We use the Gowers--Cauchy--Schwarz inequality
$|\langle(F_\omega)\rangle|\le\prod_\omega\|F_\omega\|_{U^k(G)}$, the
monotonicity $\|F\|_{U^{k-1}(G)}\le\|F\|_{U^k(G)}$, the identity
$\|F\|_{U^1(G)}=|\E F|$, and the recursion
$\|F\|_{U^{k+1}(G)}^{2^{k+1}}=\E_{s}\|\Delta_sF\|_{U^k(G)}^{2^k}$ with
$\Delta_sF(x)=F(x)\overline{F(x+s)}$. If $\mu\ge0$ and $|F|\le\mu$
pointwise, then $\|F\|_{U^k(G)}\le\|\mu\|_{U^k(G)}$, by taking absolute
values inside the cube average.

For finitely supported $F:\Z\to\C$ we use the unnormalized norm
$\|F\|_{U^k(\Z)}^{2^k}=\sum_{x\in\Z,h\in\Z^k}\prod_\omega\mathcal
C^{|\omega|}F(x+\omega\cdot h)$. For a finite interval $I$ we use the
normalized norm
\[
       \|F\|_{U^k[I]}=\frac{\|F\one_I\|_{U^k(\Z)}}{\|\one_I\|_{U^k(\Z)}},
\]
which is the normalization of \cite{AP:P:KMTT} and \cite{AP:P:Mou}. For $k\ge2$ it is a
norm. The quantity $\|\one_I\|_{U^k(\Z)}^{2^k}$ is the number of integer
$k$-cubes $\{x+\omega\cdot h\}$ contained in $I$. If $|I|=H\ge 4k$ it lies
between $(H/4)(H/4k)^{k}$ and $H(2H)^{k}$, by taking $x\le H/2$ and
$0\le h_i\le H/2k$ for the lower bound. Finally, for $x_0\in C_N$ and
$F:C_N\to\C$ we write $\|F\|_{U^k[x_0+[H]]}$ for the interval norm on $[H]$
of $n\mapsto F(x_0+n)$.

\begin{lemma}[Cube lifting]\label{AP:P:lem:lift}
Let $I$ be an interval of length $H$, let $P\ge3H$ and identify $I$ with its
image in $C_P$. If $F:C_P\to\C$ vanishes outside $I$ and $\tilde F:\Z\to\C$
is the function supported on $I$ that agrees with $F$ there, then
\[
   P^{k+1}\|F\|_{U^k(C_P)}^{2^k}=\|\tilde F\|_{U^k(\Z)}^{2^k}
        \qquad(k\ge1).
\]
In particular $\|F\|_{U^k(C_P)}=c_{k}(I,P)\|\tilde F\|_{U^k[I]}$ with
$c_k(I,P)^{2^k}=\|\one_I\|^{2^k}_{U^k(\Z)}/P^{k+1}$, which lies between
$4^{-1}(4k)^{-k}(H/P)^{k+1}$ and $2^{k}(H/P)^{k+1}$ when $H\ge4k$.
\end{lemma}

\begin{proof}
Translate so that $I=[H]$. A cube $(x,h)$ in $C_P$ all of whose vertices lie
in $[H]$ has a unique integer lift with $x\in[H]$ and $h_i\in(-H,H)$ such
that $x+h_i\in[H]$, since $P>2H$. We show by induction on $|\omega|$ that
every vertex $x+\omega\cdot h$ of the lift lies in $[H]$. For $|\omega|\le1$
this is the definition. For $|\omega|\ge2$ choose $i\ne j$ in the support of
$\omega$ and put $y=x+(\omega-e_i-e_j)\cdot h$. By induction $y$, $y+h_i$ and
$y+h_j$ lie in $[H]$, so $y+h_i+h_j\in(-H,2H]$. Its residue modulo $P$ lies
in $[H]$ by assumption, and $(-H,2H]$ has length $3H\le P$, so it is that
element of $[H]$. Conversely every integer cube in $[H]$ maps to a cube in
$C_P$ with vertices in $[H]$, and the two maps are inverse. Counting
$P^{k+1}$ cubes in $C_P$ gives the identity, and the remaining assertions
follow from the bounds on the number of cubes.
\end{proof}

\begin{lemma}[Monotonicity on intervals]\label{AP:P:lem:mono}
For $k\ge2$ and $F$ supported on an interval $I$,
$\|F\|_{U^{k-1}[I]}\ll_k\|F\|_{U^k[I]}$. In particular
$|\E_{n\in I}F(n)|\ll_k\|F\|_{U^k[I]}$.
\end{lemma}

\begin{proof}
Let $H=|I|$; we may assume $H\ge4k$, the remaining cases being trivial up to
the constant. Embed $I$ in $C_P$ with $3H\le P\le6H$. By Lemma~\ref{AP:P:lem:lift}
and monotonicity on $C_P$,
$\|F\|_{U^{k-1}[I]}=c_{k-1}^{-1}\|F\|_{U^{k-1}(C_P)}\le c_{k-1}^{-1}
\|F\|_{U^k(C_P)}=(c_k/c_{k-1})\|F\|_{U^k[I]}$, and $c_k/c_{k-1}\ll_k1$
because $H/P\in[1/6,1/3]$. The last claim is the case $k-1=1$ iterated,
since $\|F\|_{U^1[I]}=|\sum_I F|/H$.
\end{proof}

We use two cases of the generalized von Neumann inequality. The first has
the weight in the difference slot, which is the case needed for shifted-prime
differences.

\begin{lemma}\label{AP:P:lem:gvn}
Let $G=C_P$.
\begin{enumerate}
\item For $t:G\to\C$ and $F_0,\ldots,F_4:G\to\C$ bounded by $1$,
\[
 \Big|\E_{x,d\in G}t(d)\prod_{j=0}^{4}F_j(x+jd)\Big|\le\|t\|_{U^5(G)}.
\]
\item If $P>8$ is prime and $c_1,\ldots,c_4\in[-4,4]$ are distinct nonzero
integers, then for $F_*:G\to\C$ and $F_1,\ldots,F_4$ bounded by $1$,
\[
\Big|\E_{x,d\in G}F_*(x)\prod_{j=1}^{4}F_j(x+c_jd)\Big|\le\|F_*\|_{U^4(G)}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $r=(r_0,\ldots,r_4)\in G^5$ the substitution
$(x,d)\mapsto(x-\sum_j jr_j,\,d+\sum_jr_j)$ preserves the uniform measure, so
the average equals
\[
 \E_{x,d,r}\,t\Big(d+\sum_jr_j\Big)\prod_{l=0}^{4}
             F_l\Big(x+ld+\sum_{j\ne l}(l-j)r_j\Big).
\]
The factor $F_l$ does not depend on $r_l$. Apply the Cauchy--Schwarz inequality
successively in $r_0,\ldots,r_4$, each time bounding the factors not depending
on the current variable by one in absolute value. After five steps the
$32$-nd power of the average is at most
$\E_{d,r^{(0)},r^{(1)}}\prod_{\omega\in\{0,1\}^5}\mathcal C^{|\omega|}
t(d+\sum_jr_j^{(\omega_j)})=\|t\|_{U^5(G)}^{32}$, by putting
$d'=d+\sum_jr^{(0)}_j$ and $h_j=r_j^{(1)}-r_j^{(0)}$.

(2) The same argument with the substitution
$(x,d)\mapsto(x+\sum_jc_jr_j,\,d-\sum_jr_j)$ makes $F_j$ independent of $r_j$
and leaves $F_*(x+\sum_jc_jr_j)$. Four Cauchy--Schwarz steps bound the
$16$-th power by the cube average of $F_*$ with steps $c_jh_j$, and
$h_j\mapsto c_jh_j$ is a bijection of $G$ because $P$ is a prime exceeding
$4$.
\end{proof}

\subsection{Nilmanifolds and nilsequences}\label{AP:P:ssec:nil}
We follow the conventions of Leng \cite[\S2]{LengGeneral} and Leng, Sah and Sawhney
\cite[\S3]{LSS}, restricted to filtrations of degree at most three.

\begin{definition}\label{AP:P:def:nil}
A \emph{nilmanifold of degree at most $3$, dimension $d$ and complexity at
most $M$} consists of a connected, simply connected nilpotent Lie group $G$ of
dimension $d$, a discrete cocompact subgroup $\Gamma$, a filtration
$G=G_0=G_1\supseteq G_2\supseteq G_3\supseteq G_4=\{\id\}$ by closed connected
subgroups with $[G_i,G_j]\subseteq G_{i+j}$, and a basis $X_1,\ldots,X_d$ of
$\mathfrak g=\log G$ such that $\log G_i=\Span(X_j:j>d-\dim G_i)$, such that
$\Gamma$ is the set of $\exp(t_1X_1)\cdots\exp(t_dX_d)$ with $t\in\Z^d$, and
such that all structure constants $[X_i,X_j]=\sum_lc_{ijl}X_l$ are rationals of
height at most $M$. We write $\psi(g)=(t_1,\ldots,t_d)$ for these coordinates
of the second kind.
\end{definition}

Because the basis is adapted to the filtration and $[G_i,G_j]\subseteq
G_{i+j}$, one has $[X_i,X_j]\in\Span(X_l:l>\max(i,j))$, which is the nesting
condition in \cite[Definition~2.4]{LengGeneral}. So these are nilmanifolds of
complexity at most $M$ in the sense of \cite{LengGeneral}. We use the
right-invariant metric of \cite[Definition~2.7]{LengGeneral} and
\cite[Definition~3.4]{LSS},
\[
 d(x,y)=\inf\Big\{\sum_{i=1}^{n}\min\big(|\psi(x_ix_{i-1}^{-1})|,
 |\psi(x_{i-1}x_i^{-1})|\big):x_0=x,\ x_n=y\Big\},
\]
with $|\cdot|$ the $\ell^\infty$ norm, and the induced metric on $G/\Gamma$.
For $F:G/\Gamma\to\C$, $\|F\|_{\Lip}=\|F\|_\infty+\sup_{x\ne y}|F(x)-F(y)|/d(x,y)$.
A sequence $g:\Z\to G$ is \emph{polynomial}, written $g\in\operatorname{poly}(\Z,G_\bullet)$,
if $g(n)=g_0g_1^{\binom n1}g_2^{\binom n2}g_3^{\binom n3}$ with $g_i\in G_i$.
These sequences form a group under pointwise multiplication
\cite[Definition~2.5]{LengGeneral}. The $g_i$ are words in values of $g$ obtained by
iterated discrete differences, so if $g$ takes values in a closed subgroup
$G'$ then $g\in\operatorname{poly}(\Z,G'_\bullet)$ with $G'_i=G'\cap G_i$.
Composing with an affine map $n\mapsto a+qn$ preserves polynomiality.

A \emph{nilsequence of degree at most $3$, dimension at most $d$ and
complexity at most $M$} is a function $n\mapsto F(g(n)\Gamma)$ on $\Z$ or on
an interval, where $G/\Gamma$ is as in Definition~\ref{AP:P:def:nil} and
$\|F\|_{\Lip}\le M$. A \emph{horizontal character} is a continuous
homomorphism $\eta:G\to\R$ with $\eta(\Gamma)\subseteq\Z$. In coordinates
$\eta(g)=k\cdot\psi(g)$ with $k\in\Z^d$ and the size of $\eta$ is $|k|$. If
$H\le Z(G)$ is a rational subgroup, a function $F$ is an $H$-vertical
character with frequency $\xi$, a continuous homomorphism
$\xi:H/(H\cap\Gamma)\to\R/\Z$, if $F(hx)=e(\xi(h))F(x)$. For a polynomial
$p(n)=\sum_{i=0}^{3}\alpha_i\binom ni$ and $L\ge1$ we put
$\|p\|_{C^\infty[L]}=\max_{1\le i\le3}L^{i}\rz{\alpha_i}$
\cite[Definition~2.2]{LengGeneral}. For a horizontal character $\eta$ and
$g\in\operatorname{poly}(\Z,G_\bullet)$, $\eta\circ g$ is a polynomial of
degree at most $3$.

We quote the following facts. Each is a bounded number of rational
operations in fixed degree, and the constants in the exponents are absolute
because the degree is at most three.

\begin{fact}\label{AP:P:fact:nil}
Let $G/\Gamma$ be a nilmanifold of degree at most $3$, dimension $d$ and
complexity at most $M\ge2$.
\begin{enumerate}
\item \emph{Fundamental domain and left translation}
\cite[Lemma~2.1 and its proof, Lemmas~B.2--B.4]{LengGeneral}. Each $g\in G$ factors
uniquely as $g=\{g\}[g]$ with $\psi(\{g\})\in[-\tfrac12,\tfrac12)^d$ and
$[g]\in\Gamma$. If $|\psi(b)|\le Q$ with $Q\ge2$, then
$\|F(b\,\cdot)\|_{\Lip}\le(QM)^{O(d^{O(1)})}\|F\|_{\Lip}$. Moreover
$d(x,\id)\le|\psi(x)|$, and $|\psi(x)|\le(QM)^{O(d^{O(1)})}d(x,\id)$ when
$d(x,\id)\le Q$ \cite[Lemma~B.3]{LengGeneral}.
\item \emph{Vertical expansion} \cite[Lemma~A.6]{LengGeneral}. If $H\le Z(G)$ is a
$Q$-rational subgroup, $F$ is $L$-Lipschitz and $0<\eps<1/100$, then
$\sup|F-\sum_{\xi}F_\xi|\le\eps$, where $\xi$ runs over the frequencies of size
at most $(\eps/(QL))^{-O(d^{O(1)})}$ and each $F_\xi$ is an $H$-vertical character of
frequency $\xi$ with $\|F_\xi\|_{\Lip}\le(\eps/(QML))^{-O(d^{O(1)})}$. The last
subgroup $G_{(s)}$ of the lower central series and each $G_i$ are
$M^{O(d^{O(1)})}$-rational.
\item \emph{Products} \cite[Lemma~2.4]{AP:P:TW}. A product of $J$ nilsequences of
degree at most $3$, dimension at most $d$ and complexity at most $M$ is a
nilsequence of degree at most $3$, dimension at most $Jd$ and complexity at
most $(J+1)M^J$, on the product nilmanifold with the product filtration.
On that product the metric dominates the metric of each factor, because a
chain projects to chains in each factor.
\item \emph{Rational operations} \cite[Lemmas~B.1, B.2, B.12, B.13 and B.15]{LengGeneral}.
The coordinate changes between the first and second kinds, and the product
and inverse maps in second-kind coordinates, are polynomials of degree $O(1)$
with rational coefficients of height $M^{O(d^{O(1)})}$. If
$G'\le G$ is a $Q$-rational subgroup, then $G'_i=G'\cap G_i$ admits an
adapted Mal'cev basis whose elements are $(QM)^{O(d^{O(1)})}$-rational
combinations of the $X_j$. Conjugating a $Q$-rational subgroup by an element
with $Q$-rational coordinates bounded by $Q$ gives a
$(QM)^{O(d^{O(1)})}$-rational subgroup. Quotients by rational central subgroups
and the corresponding Lipschitz norms are controlled in the same way, as in
the proof of \cite[Lemma~2.2]{LengGeneral}.
\item \emph{Normalized square} \cite[proof of Lemma~B.5]{LSS},
\cite[Lemmas~A.3 and A.4]{LengGeneral}. Suppose the filtration has degree $j\ge1$,
$F$ is a $G_j$-vertical character with $\|F\|_{\Lip}\le M_1$ and
$g\in\operatorname{poly}(\Z,G_\bullet)$. For each $t\in\Z$ there is a
nilsequence of degree at most $j-1$, dimension at most $2d$ and complexity at
most $(MM_1)^{O(d^{O(1)})}$, the bound being uniform in $t$, equal to
$n\mapsto F(g(n)\Gamma)\overline{F(g(n+t)\Gamma)}$ for all $n\in\Z$. It lives
on $G^{\square}/G_j^{\triangle}$, where $G^\square=\{(x,y):x^{-1}y\in G_2\}$
carries the filtration $G^\square_i=\{(x,y):x,y\in G_i,\ x^{-1}y\in
G_{i+1}\}$ and $G_j^\triangle$ is the diagonal copy of $G_j$.
\end{enumerate}
\end{fact}

\subsection{Parameters}\label{AP:P:ssec:param}
All parameters are fixed here, in the order listed. Absolute constants come
first, then exponents, then scales depending on $X$.

\emph{Absolute constants.} $\Cinv,\Dinv\ge1$ are the constants of
Proposition~\ref{AP:P:prop:sparse}, $\Cdir\ge1$ that of
Proposition~\ref{AP:P:prop:direct}, $\Csd\ge1$ that of Proposition~\ref{AP:P:prop:B},
$A_5,A_5'\ge1$ those of \eqref{AP:P:eq:oai} and \eqref{AP:P:eq:lss} below, and $c_0\in(0,1/11)$, $c_K>0$ and
$\eta_K\in(0,1]$ those of Proposition~\ref{AP:P:prop:kmtt}.

\emph{Exponents.} We put
\begin{gather*}
 a_0=\frac1{8\Csd},\quad b_0=\frac{a_0}{8\Cdir},\quad
 b_1=\min\Big(\frac1{128\Dinv},\frac{b_0}{8\Cinv}\Big),\quad
 \gamma=\frac{b_1}{8},\quad\kappa'=\frac{\eta_K}{2},\\
 a=2^{-12}\min(\gamma,\kappa'),\quad \vartheta=\frac a4,\quad
 \beta=\frac a{10},\quad\zeta=\min\Big(\frac1{10},\frac{c_0c_K}2\Big),\\
 \kappa=10^{-3},\quad c=\frac1{4A_5},\quad c'=\frac1{4A_5'},\quad
 \tau=\frac{\zeta\vartheta\beta}{2}.
\end{gather*}

\emph{Scales.} Let $X$ be large and put
\begin{gather*}
 u=\log\log X,\qquad \wpl=\fl{u^{\zeta}},\qquad\wmi=\fl{\wpl^{\vartheta}},\qquad
 m=\cl{\wmi^{\beta}},\qquad D=\Big\lceil(\log X)^{20}e^{200u/m}\Big\rceil.
\end{gather*}
In Section~\ref{AP:P:sec:primes} the parameter $w$ is chosen to be $\wmi$ or
$\wpl$ according to a test that depends on $D$ alone. Given $w$, put
\begin{gather*}
 W=8\prod_{p\le w}p,\qquad N\ \text{a prime in}\ [4X/W,8X/W],\qquad
 z_0=e^{w^{a_0}},\qquad z_1=e^{w^{a}},\\
 R_0=N^{\kappa},\qquad R_1=N^{\kappa/m},\qquad L=(\log N)e^{w^a},\qquad
 S=\fl{De^{-w^a}},\qquad H=\cl{Dw^{b_1/4}} .
\end{gather*}

Table~\ref{AP:P:tab:param} summarizes the roles of these quantities.

\begin{table}[ht]
\centering\small
\caption{Parameters and their roles. Exponents are absolute and chosen in the
order listed in the text.}\label{AP:P:tab:param}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Value & Role\\
\midrule
$u$ & $\log\log X$ & basic scale\\
$\wpl,\ \wmi$ & $\fl{u^\zeta}$, $\fl{\wpl^{\vartheta}}$ & the two candidates for $w$ (Section~\ref{AP:P:sec:primes})\\
$w,\ W$ & $\wmi$ or $\wpl$; $8\prod_{p\le w}p$ & $W$-trick\\
$N$ & prime in $[4X/W,8X/W]$ & ambient group $C_N$\\
$m$ & $\cl{\wmi^{\beta}}$ & Schatten moment order (Section~\ref{AP:P:sec:kernel})\\
$D$ & $\cl{(\log X)^{20}e^{200u/m}}$ & range of the difference variable\\
$S$ & $\fl{De^{-w^a}}$ & short shifts in Shao's argument\\
$H$ & $\cl{Dw^{b_1/4}}$ & window length (Section~\ref{AP:P:sec:windows})\\
$z_0,\ R_0$ & $e^{w^{a_0}}$, $N^{\kappa}$ & medium cutoff and level of $\nu_0$\\
$z_1,\ R_1,\ L$ & $e^{w^{a}}$, $N^{\kappa/m}$, $(\log N)e^{w^a}$ & medium cutoff, level and cap of $\nu_1$\\
$a_0\gg b_0\gg b_1\gg\gamma$ & see text & step reduction, test budget, dense model, dual norm\\
$a,\ \beta,\ \vartheta$ & see text & cutoff of $\nu_1$, growth of $m$, lower scale\\
$\zeta,\ \kappa,\ c,\ c',\ \tau$ & see text & scale, sieve level, density and width exponents\\
\bottomrule
\end{tabular}
\end{table}

For $X$ sufficiently large the following hold for both choices of $w$, and we
use them without comment:
\begin{gather}
 u^{\zeta\vartheta}/2\le\wmi\le w\le\wpl\le u^{\zeta},\qquad
 m\ge200,\qquad m\le 2w^{\beta},\qquad m^{2}w^{a}\le u^{1/2},\label{AP:P:eq:p1}\\
 \log W\le 2w,\qquad 20u\le\log D\le 21u,\qquad
 \log S\ge 20u+\frac{200u}m-w^{a}-1,\qquad H\le N^{1/8}.\label{AP:P:eq:p2}
\end{gather}
Indeed $m^2w^a\le4u^{\zeta(2\beta+a)}$ and $\zeta(2\beta+a)<1/4$. The constants
implied by $\ll$ below may depend on $\zeta$ and $\vartheta$, which are
absolute. In particular $\log w\asymp\log u$ for both choices of $w$.

\emph{The prime function.} Let $A$ be as in Theorem~\ref{AP:P:thm:main}. For a
residue $b$ modulo $W$ with $(b,W)=1$ define
$A_{W,b}=\{n\in[N]:Wn+b\in A,\ Wn+b>\sqrt X\}$ and, for $n\in C_N$,
\begin{equation}\label{AP:P:eq:f}
   f(n)=f_{W,b}(n)=c_f\frac{\varphi(W)}{W}\log X\cdot\one_{A_{W,b}}([n]),
   \qquad c_f=\tfrac12\chi(0)^2\kappa,
\end{equation}
with $\chi$ the cutoff of Section~\ref{AP:P:sec:sieve}. Since $Wn+b\le X$ forces
$[n]\le N/4$, the support of $f$ lies in $[N/4]$.
\section{A sparse inverse theorem for the \texorpdfstring{$U^4$}{U4} norm}\label{AP:P:sec:inverse}

For earlier forms of transference see Green and Tao
\cite[Proposition~10.1]{GTlinear}, Dodos and Kanellopoulos
\cite[Theorem~5.1]{AP:P:DK} and Tao and Ter\"av\"ainen
\cite[Theorem~8.3]{AP:P:TT}. The proof of \cite[Theorem~2.5]{AP:P:TW}
explicitly traces the induction to the latter theorem.

This section transfers the bounded cyclic inverse theorem to functions
dominated by a majorant $\mu$. The hypotheses on $\mu$ are only that
$\|\mu-1\|_{U^4}$ is polynomially small and $\|\mu\|_{U^5}$ is bounded.
Proposition~\ref{AP:P:prop:sparse} is used once, in the local dense model of
Section~\ref{AP:P:sec:windows}, through Corollary~\ref{AP:P:cor:sparse}.

The known transferred inverse theorem of Ter\"av\"ainen and Wang
\cite[Theorem~2.5]{AP:P:TW} assumes that $\|\nu-1\|_{U^{8}[N]}$ is
quasipolynomially small when inverting $U^4$. On our windows the eighth norm
is not available: a single coincidence among the $256$ vertices of an
$8$-cube costs $2^7=128$ powers of $\log N$, far beyond the window length.
The point of the argument below is a diagonal change of variables in the
pair of cubes, which replaces the $2k$-dimensional cube of the densification
method \cite{AP:P:CFZ,AP:P:TW} by a $k$-cube and a fifth norm.

\subsection{The bounded input}
We record the precise form of the bounded inverse theorem used here.

\begin{theorem}[Cyclic bounded input]\label{AP:P:thm:cu4}
There is an absolute constant $C_0\ge1$ with the following property. Let
$P\ge1$, $0<\delta\le1$ and $F:C_P\to\C$ with $|F|\le1$ and
$\|F\|_{U^4(C_P)}\ge\delta$. There are a nilmanifold $G/\Gamma$ of degree at
most $3$, dimension at most $C_0\ell(\delta)^{C_0}$ and complexity at
most $2$, an element $g\in G$ with $g^P\in\Gamma$, and $F_0:G/\Gamma\to\C$
with $\|F_0\|_{\Lip}\le1$, such that
$|\E_{n\in C_P}F(n)F_0(g^n\Gamma)|\ge(\delta/2)^{C_0}$.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{N:thm:main} with $s=4$ and $N=P$. Its adapted basis
has integral structure constants of absolute value at most one, so the
complexity in Definition~\ref{AP:P:def:nil} is at most two. The chain metric
in that theorem gives the Lipschitz bound of Subsection~\ref{AP:P:ssec:nil}.
Writing $C=C_4$ and using $\log_2(2/\delta)\le 2\ell(\delta)$ and
$\ell(\delta)\ge1$, we may take $C_0=2^C C$ in both bounds.
\end{proof}

\subsection{The diagonal estimate}
The following inequality controls a weighted square of a dual function by a
fourth norm of the weight and fifth norms of the factors.

\begin{lemma}\label{AP:P:lem:diag}
Let $G$ be a finite abelian group, $a:G\to\C$, and for
$\omega\in\{0,1\}^4\setminus\{0\}$ let $F_\omega:G\to\C$. Put
$\mathcal H(x)=\E_{h\in G^4}\prod_{\omega\ne0}F_\omega(x+\omega\cdot h)$. Then
\[
 \big|\E_x a(x)|\mathcal H(x)|^2\big|\le\|a\|_{U^4(G)}
              \prod_{\omega\ne0}\|F_\omega\|_{U^5(G)}^{2}.
\]
\end{lemma}

\begin{proof}
Expanding the square and writing the second cube variable as $h+t$,
\[
 \E_x a(x)|\mathcal H(x)|^2=\E_{t\in G^4}\E_{x,h}a(x)\prod_{\omega\ne0}
 F_{\omega,t}(x+\omega\cdot h),\qquad
 F_{\omega,t}(y)=F_\omega(y)\overline{F_\omega(y+\omega\cdot t)}.
\]
For fixed $t$ the inner average is a Gowers inner product of order four,
after writing each $F_{\omega,t}$ as $\mathcal C^{|\omega|}$ applied to
$\mathcal C^{|\omega|}F_{\omega,t}$, a function with the same norm. By the
Gowers--Cauchy--Schwarz inequality it is at most
$\|a\|_{U^4}\prod_{\omega\ne0}\|F_{\omega,t}\|_{U^4}$. By H\"older's
inequality with exponent $16$ on each of the fifteen factors, the remaining
exponent going to the constant function one,
\[
 \E_t\prod_{\omega\ne0}\|F_{\omega,t}\|_{U^4}\le\prod_{\omega\ne0}
 \Big(\E_t\|F_{\omega,t}\|_{U^4}^{16}\Big)^{1/16}.
\]
For $\omega\ne0$ the map $t\mapsto\omega\cdot t$ pushes the uniform measure
on $G^4$ to the uniform measure on $G$, so
$\E_t\|F_{\omega,t}\|_{U^4}^{16}=\E_s\|\Delta_sF_\omega\|_{U^4}^{16}=
\|F_\omega\|_{U^5}^{32}$.
\end{proof}

\subsection{Densification}
We now prove the sparse inverse theorem. The output is a single nilsequence
with polynomial correlation. Its Lipschitz constant is quasipolynomial in
$1/\delta$, which is all that Section~\ref{AP:P:sec:windows} needs.

\begin{proposition}[Sparse inverse theorem]\label{AP:P:prop:sparse}
There are absolute constants $\Cinv,\Dinv\ge1$ with the following property.
Let $G=C_P$, $0<\delta\le1$ and $B\ge1$. Let $\mu:G\to[0,\infty)$ satisfy
\[
 \|\mu\|_{U^5(G)}\le B,\qquad \|\mu-1\|_{U^4(G)}\le\eta:=(\delta/2B)^{\Dinv}.
\]
If $r:G\to\C$ satisfies $|r|\le\mu$ and $\|r\|_{U^4(G)}\ge\delta$, then there
is a function $\psi(n)=F(g^n\Gamma)$ on a nilmanifold of degree at most $3$,
dimension at most $\Cinv\ell(\delta)^{\Cinv}$ and complexity at most $2$,
with $g^P\in\Gamma$, $\|F\|_\infty\le1$ and
$\|F\|_{\Lip}\le\exp(\Cinv\ell(\delta)^{\Cinv})$, such that
\[
           \big|\E_{n\in G}r(n)\psi(n)\big|\ge(\delta/2)^{\Cinv}.
\]
\end{proposition}

\begin{proof}
\emph{Families and rerooting.} Consider families $\mathcal F=(F_\omega)_{\omega
\in\{0,1\}^4}$ in which $F_0=r$, each other $F_\omega$ is either $r$ (an
\emph{original} vertex) or a nilsequence bounded by one (a \emph{test}
vertex), and write $\Lambda(\mathcal F)=\langle\mathcal F\rangle_{U^4(G)}$.
For $\omega_0\in\{0,1\}^4$ the map $(x,h)\mapsto(x+\omega_0\cdot h,h')$ with
$h'_i=(-1)^{(\omega_0)_i}h_i$ preserves the uniform measure and sends
$x+\omega\cdot h$ to $x+(\omega\oplus\omega_0)\cdot h'$, where $\oplus$ is
addition modulo two. Hence
\begin{equation}\label{AP:P:eq:reroot}
 \Lambda(\mathcal F)=\E_x G_0(x)\mathcal H(x),\qquad
 \mathcal H(x)=\E_{h}\prod_{\omega\ne0}G_\omega(x+\omega\cdot h),\qquad
 G_\omega=\mathcal C^{|\omega\oplus\omega_0|}F_{\omega\oplus\omega_0}.
\end{equation}
Thus any vertex can be moved to the root, all conjugations being absorbed into
the functions $G_\omega$.

\emph{One replacement.} Suppose $|\Lambda(\mathcal F)|\ge\lambda$ and that the
vertex $\omega_0\ne0$ is original. Write \eqref{AP:P:eq:reroot}; then
$G_0\in\{r,\bar r\}$ and every $G_\omega$ with $\omega\ne0$ is dominated by
$\mu$ or bounded by one. Hence $\|G_\omega\|_{U^5}\le\max(1,\|\mu\|_{U^5})\le B$
and
$\|G_\omega\|_{U^4}\le\max(1,\|\mu\|_{U^4})\le1+\eta$, the maximum being
needed at test vertices because $\|\mu\|_{U^4}$ may be smaller than one. We
assume $\eta\le1/30$.

\begin{enumerate}
\item By the weighted Cauchy--Schwarz inequality,
$\lambda^2\le(\E\mu)(\E\mu|\mathcal H|^2)$, and $\E\mu\le1+\eta$ since
$|\E(\mu-1)|\le\|\mu-1\|_{U^4}$. Lemma~\ref{AP:P:lem:diag} with $a=\mu-1$ gives
$\E(\mu-1)|\mathcal H|^2\le\eta B^{30}$. Therefore
$\E|\mathcal H|^2\ge\lambda^2/(1+\eta)-\eta B^{30}$.
\item Let $\mathcal A(x)=\E_h\prod_{\omega\ne0}M_\omega(x+\omega\cdot h)$ with
$M_\omega=\mu$ at original vertices and $M_\omega=1$ at test vertices. Then
$|\mathcal H|\le\mathcal A$. Write $\mu=1+(\mu-1)$ at each original vertex
and expand. Testing against the sign of $\mathcal A-1$ at the root and using
the Gowers--Cauchy--Schwarz inequality for each nonempty set of factors
$\mu-1$ gives $\E|\mathcal A-1|\le(1+\eta)^{15}-1\le30\eta$.
\item Let $S=\{\mathcal A>2\}$. Then $\PP(S)\le30\eta$, and
$\|\one_S\|_{U^4}^{16}\le\E\one_S=\PP(S)$ by dropping fifteen indicators.
Lemma~\ref{AP:P:lem:diag} with $a=\one_S$ gives
$\E\one_S|\mathcal H|^2\le(30\eta)^{1/16}B^{30}$.
\item Let $K=\one_{\{|\mathcal H|\le2\}}\overline{\mathcal H}/2$, a function
bounded by one. Since $\{|\mathcal H|>2\}\subseteq S$,
\[
 \E K\mathcal H=\tfrac12\E\one_{\{|\mathcal H|\le2\}}|\mathcal H|^2\ge
 \tfrac12\Big(\frac{\lambda^2}{1+\eta}-\eta B^{30}-(30\eta)^{1/16}B^{30}\Big)
 \ge\frac{\lambda^2}4,
\]
provided $2(30\eta)^{1/16}B^{30}\le\lambda^2/8$.
\item $\E K\mathcal H$ is a Gowers inner product with root $K$, so
$\lambda^2/4\le\|K\|_{U^4}(1+\eta)^{15}$ and $\|K\|_{U^4}\ge\lambda^2/8$.
Theorem~\ref{AP:P:thm:cu4} gives $\psi_0(n)=F_0(g^n\Gamma)$ with
$|\E K\psi_0|\ge(\lambda^2/16)^{C_0}$.
\item Returning to $\mathcal H$ costs the clipped part only:
$\E\one_{\{|\mathcal H|>2\}}|\mathcal H|\le\E\one_S\mathcal A\le
\E|\mathcal A-1|+\PP(S)\le60\eta$. Hence
\[
 |\E\,\overline{\psi_0}\,\mathcal H|=|\E\overline{\mathcal H}\psi_0|\ge
 2|\E K\psi_0|-60\eta\ge(\lambda^2/16)^{C_0},
\]
provided $60\eta\le(\lambda^2/16)^{C_0}$.
\end{enumerate}
Replace $G_0$ by $\overline{\psi_0}$ and undo the rerooting. The vertex
$\omega_0$ of $\mathcal F$ now carries the bounded nilsequence
$\mathcal C^{|\omega_0|}\overline{\psi_0}$, and the new family has
$|\Lambda|\ge(\lambda^2/16)^{C_0}$.

\emph{Fifteen replacements.} Start with the family of sixteen copies of $r$,
for which $\Lambda=\|r\|_{U^4}^{16}\ge\delta^{16}$, and perform the replacement
at the fifteen nonzero vertices in turn, keeping the vertex $0$. Writing
$\lambda_j\ge(\delta/2)^{E_j}$ for the bound after $j$ steps, we may take
$E_0=16$ and $E_{j+1}=(2E_j+4)C_0$, because $1/16\ge(\delta/2)^4$. Put
$E_*=E_{15}$. All $\lambda_j$ are at least $(\delta/2)^{E_*}$, so the two
provisos above hold at every step once $\eta\le(\delta/2B)^{\Dinv}$ with
$\Dinv=32(E_*+5)+480$. At the end
\[
 \Big|\E_{x,h}r(x)\prod_{\omega\ne0}\psi_\omega(x+\omega\cdot h)\Big|
          \ge(\delta/2)^{E_*},
\]
where each $\psi_\omega$ is a bounded nilsequence produced by
Theorem~\ref{AP:P:thm:cu4} with $\delta$ replaced by some $\lambda_j^2/8\ge
(\delta/2)^{2E_*+3}$, possibly conjugated.

\emph{Freezing and translating.} Choose $h\in G^4$ with
$|\E_xr(x)\prod_{\omega\ne0}\psi_\omega(x+a_\omega)|\ge(\delta/2)^{E_*}$,
where $a_\omega=\omega\cdot h$, viewed as an integer. Write
$\psi_\omega(n)=F_\omega(g_\omega^n\Gamma_\omega)$ with
$g_\omega^P\in\Gamma_\omega$. With the factorization of
Fact~\ref{AP:P:fact:nil}(1), $g_\omega^{a_\omega}=b_\omega\gamma_\omega$ with
$\psi(b_\omega)\in[-\frac12,\frac12)^{d}$ and $\gamma_\omega\in\Gamma_\omega$,
and
\[
 g_\omega^{n+a_\omega}\Gamma_\omega=b_\omega\gamma_\omega g_\omega^n\Gamma_\omega
 =b_\omega\big(\gamma_\omega g_\omega\gamma_\omega^{-1}\big)^n\Gamma_\omega .
\]
The new generator $\gamma_\omega g_\omega\gamma_\omega^{-1}$ has $P$-th power
$\gamma_\omega g_\omega^P\gamma_\omega^{-1}\in\Gamma_\omega$, the nilmanifold
is unchanged, and the readout $F_\omega(b_\omega\,\cdot)$ is bounded by one
with Lipschitz norm $2^{O(d^{O(1)})}$ by Fact~\ref{AP:P:fact:nil}(1). This is
the only point where periodicity is used: it makes all translates bounded
left translates of the same orbit. The product over the fifteen vertices is a
nilsequence on the product nilmanifold by Fact~\ref{AP:P:fact:nil}(3). Ordering
the union of the bases by filtration degree gives an adapted basis whose
structure constants are those of the factors, so the complexity is still at
most $2$, the coordinates of the product lattice are integral, and the
orbit is $n\mapsto g^n\Gamma$ with $g=(\gamma_\omega g_\omega
\gamma_\omega^{-1})_\omega$ and $g^P\in\Gamma$. Its dimension is at most
$15C_0((2E_*+4)\ell(\delta))^{C_0}$, because
$\ell(\lambda_j^2/8)\le(2E_*+4)\ell(\delta)$, and, as $|F_\omega|\le1$, its
readout has Lipschitz norm at most fifteen times the largest factor. Taking
$\Cinv$ large in terms of $C_0$ and $E_*$ proves the proposition.
\end{proof}

\subsection{The form used on windows}
We apply the proposition to the residual of a dense model on an interval,
extended by zero to a cyclic group, with the majorant extended by one.

\begin{corollary}\label{AP:P:cor:sparse}
Let $I$ be an interval of length $H\ge16$, let $\nu:I\to[0,\infty)$, and let
$f,g:I\to\R$ with $0\le f\le\nu$ and $0\le g\le2$. Let $0<\eps\le1$ and
suppose
\[
 \|\nu-1\|_{U^4[I]}\le(\eps/60)^{\Dinv},\qquad \|\nu-1\|_{U^5[I]}\le1,
 \qquad\|f-g\|_{U^4[I]}\ge\eps .
\]
Then there is a function $\psi:I\to[-1,1]$ of the form
$\psi(n)=F(g_1(n)\Gamma)$, with $g_1$ a linear sequence $n\mapsto g_0g^n$ on
a nilmanifold of degree at most $3$, dimension at most
$\Cinv(1+\log(30/\eps))^{\Cinv}$ and complexity at most $2$, and with
$\|F\|_{\Lip}\le\exp(\Cinv(1+\log(30/\eps))^{\Cinv})$, such that
\[
              \E_{n\in I}(f-g)(n)\psi(n)\ge(\eps/30)^{\Cinv}.
\]
\end{corollary}

\begin{proof}
Translate so that $I=[H]$ and put $P=8H$. Let $r=(f-g)/3$ on $I$ and $r=0$
elsewhere in $C_P$, and $\mu=(\nu+2)/3$ on $I$ and $\mu=1$ elsewhere. Then
$|r|\le\mu$ and $\mu-1=(\nu-1)\one_I/3$. By Lemma~\ref{AP:P:lem:lift} the
constants $c_4(I,P)$ and $c_5(I,P)$ are at most one, and $c_4(I,P)\ge1/5$
because $c_4^{16}\ge4^{-1}16^{-4}8^{-5}=2^{-33}$. Hence
$\|\mu-1\|_{U^4(C_P)}\le(\eps/60)^{\Dinv}$,
$\|\mu\|_{U^5(C_P)}\le1+\frac13\|\nu-1\|_{U^5[I]}\le2$, and
$\|r\|_{U^4(C_P)}\ge\eps/15$. Proposition~\ref{AP:P:prop:sparse} with $B=2$ and
$\delta=\eps/15$ gives $\psi_0$ with
$|\E_{C_P}r\psi_0|\ge(\eps/30)^{\Cinv}$. Since $r$ vanishes off $I$,
$|\E_I(f-g)\psi_0|=3(P/H)|\E_{C_P}r\psi_0|\ge(\eps/30)^{\Cinv}$. Choose a
phase $\phi$ with $e^{i\phi}\E_I(f-g)\psi_0\ge0$ and let $\psi$ be the real
part of $e^{i\phi}\psi_0$, whose readout is the real part of $e^{i\phi}F$.
\end{proof}
\section{Nilsequence tools}\label{AP:P:sec:nil}

This section proves four facts about nilsequences on intervals. The first
bounds the correlation of an \emph{unbounded} function with a nilsequence by
an $L^1$ term and a $U^4$ term (Proposition~\ref{AP:P:prop:direct}). It lets us
compare the sieve weight $\nu_0$ with its medium-prime factor against the
test functions of the dense model, without any pointwise bound for $\nu_0$.
The other three are used in the step reduction of Section~\ref{AP:P:sec:windows}:
an extrapolation lemma with an explicit multiplier, a factorization lemma
which keeps track of denominators only, and a statement of Leng's
equidistribution theorem.

\subsection{A direct estimate for unbounded inputs}
The following is the argument of \cite[Lemma~B.5]{LSS}, the converse of the
inverse theorem, in which we keep the approximation errors in $L^1$ rather
than using a bound for $h$.

\begin{proposition}\label{AP:P:prop:direct}
There is an absolute constant $\Cdir\ge1$ with the following property. Let
$I$ be an interval of length $H$, let $\psi(n)=F(g(n)\Gamma)$ be a
nilsequence of degree at most $3$, dimension at most $d$ and complexity at
most $M\ge2$, and let $h:\Z\to\C$ be supported on $I$. For $0<\tau\le1/2$,
\[
 \big|\E_{n\in I}h(n)\psi(n)\big|\le\tau\,\E_{n\in I}|h(n)|
     +\exp\big((2+d+\log(M/\tau))^{\Cdir}\big)\|h\|_{U^4[I]}.
\]
\end{proposition}

\begin{proof}
For $0\le j\le3$ put $N_j(h)=(H^{-j-2}\|h\|_{U^{j+1}(\Z)}^{2^{j+1}})^{1/2^{j+1}}$.
Since $\|\one_I\|_{U^4(\Z)}^{16}\le H(2H)^4$, we have
$N_3(h)\le16^{1/16}\|h\|_{U^4[I]}\le2\|h\|_{U^4[I]}$. We prove by induction
on $j$ that for every nilsequence $\psi$ of filtration degree at most $j$,
dimension at most $d$ and complexity at most $M$, and every $h$ supported on
an interval of length $H$,
\begin{equation}\label{AP:P:eq:Pj}
 \Big|H^{-1}\sum_nh(n)\psi(n)\Big|\le\tau H^{-1}\sum_n|h(n)|+K_jN_j(h),
 \qquad \log K_j\le(2+d+\log(M/\tau))^{C_j},
\end{equation}
with absolute $C_j$. For $j=0$ the group is trivial, $\psi$ is a constant of
modulus at most $M$, and $N_0(h)=H^{-1}|\sum h|$, so $K_0=M$ works.

Let $j\ge1$. The subgroup $G_j$ is central and $M^{O(d^{O(1)})}$-rational.
Fact~\ref{AP:P:fact:nil}(2) with error $\tau/2$ gives $F=\sum_{\xi\in\Xi}F_\xi+E$
with $|E|\le\tau/2$, $J=|\Xi|\le\exp(O(d^{O(1)})\log(M/\tau))$ and
$\|F_\xi\|_{\Lip}\le M_1=(M/\tau)^{O(d^{O(1)})}$. Let
$v(n)=F_\xi(g(n)\Gamma)$. Expanding the square and putting
$\Delta_th(n)=h(n)\overline{h(n+t)}$,
\[
 \Big|H^{-1}\sum_nh(n)v(n)\Big|^2=H^{-1}\sum_{|t|<H}H^{-1}
 \sum_n\Delta_th(n)\,v(n)\overline{v(n+t)} .
\]
By Fact~\ref{AP:P:fact:nil}(5), for each $t$ the sequence
$v(n)\overline{v(n+t)}$ is a nilsequence of degree at most $j-1$, dimension
at most $2d$ and complexity at most $M_2=(MM_1)^{O(d^{O(1)})}$, uniformly in
$t$. The function $\Delta_th$ is supported in $I$. Apply \eqref{AP:P:eq:Pj} at
degree $j-1$ with $\tau'=(\tau/2J)^2$ on the interval $I$. The $L^1$ terms
sum exactly to $\tau'(H^{-1}\sum|h|)^2$, because
$\sum_t\sum_n|h(n)||h(n+t)|=(\sum|h|)^2$. For the other terms, H\"older's
inequality over the $2H-1$ values of $t$ and the identity
$\sum_t\|\Delta_th\|_{U^j(\Z)}^{2^j}=\|h\|_{U^{j+1}(\Z)}^{2^{j+1}}$ give
\[
 H^{-1}\sum_{|t|<H}N_{j-1}(\Delta_th)\le2\Big(H^{-1}\sum_tH^{-j-1}
 \|\Delta_th\|_{U^j(\Z)}^{2^j}\Big)^{1/2^j}=2N_j(h)^2 .
\]
Hence $|H^{-1}\sum hv|^2\le\tau'(H^{-1}\sum|h|)^2+2K_{j-1}'N_j(h)^2$ with
$K_{j-1}'=K_{j-1}(2d,M_2,\tau')$. Taking square roots and summing over the
$J$ frequencies gives \eqref{AP:P:eq:Pj} with $K_j=J(2K'_{j-1})^{1/2}$, whose
logarithm has the stated form. The case $j=3$ and $N_3(h)\le2\|h\|_{U^4[I]}$
prove the proposition.
\end{proof}

\subsection{Extrapolation along a subprogression}
Leng's theorem gives smoothness of horizontal characters along a
subprogression. We need it on the whole progression. The following one-variable
statement has an explicit integer multiplier depending only on the step.

\begin{lemma}\label{AP:P:lem:extrap}
Let $Q:\Z\to\R$ be a polynomial of degree at most $3$. Let $b\ge1$ and
$c$ be integers with $|c|<b$, and let $L,L'\ge1$ with $L\le KbL'$ for some
$K\ge1$.
Then
\[
   \|6b^3Q\|_{C^\infty[L]}\le10^{5}K^3b^{6}\,\|Q(c+b\,\cdot)\|_{C^\infty[L']} .
\]
\end{lemma}

\begin{proof}
Write $\tilde Q(y)=Q(c+by)=\sum_{j\le3}\beta_j\binom yj$, so that
$\rz{\beta_j}\le L'^{-j}\|\tilde Q\|_{C^\infty[L']}$ for $j\ge1$. As
polynomials in a real variable, $Q(x)=\tilde Q((x-c)/b)$, so
\[
 6b^3Q(x)=6b^3\beta_0+\sum_{j=1}^{3}\beta_jT_j(x),\qquad
 T_j(x)=\frac{6}{j!}\,b^{3-j}\prod_{l=0}^{j-1}(x-c-lb).
\]
Each $T_j$ has integer coefficients, and since $|c+lb|<3b$ for $l\le2$, its
coefficient of $x^i$ is at most $6\binom ji(3b)^{j-i}b^{3-j}\le486b^3$ in
absolute value. Since
$x=\binom x1$, $x^2=2\binom x2+\binom x1$ and
$x^3=6\binom x3+6\binom x2+\binom x1$, we may write
$T_j(x)=\sum_{l\le j}\tau_{jl}\binom xl$ with $\tau_{jl}\in\Z$ and
$|\tau_{jl}|\le12000b^3$. The coefficient of $\binom xl$ in $6b^3Q$, for
$l\ge1$, is $\gamma_l=\sum_{j\ge l}\tau_{jl}\beta_j$, an integer combination.
Hence
\[
 L^l\rz{\gamma_l}\le\sum_{j\ge l}|\tau_{jl}|\frac{L^l}{L'^j}
 \|\tilde Q\|_{C^\infty[L']}\le3\cdot12000\,b^3(Kb)^3\|\tilde Q\|_{C^\infty[L']},
\]
because $L^l/L'^j\le(Kb)^jL^{l-j}\le(Kb)^3$ for $j\ge l\ge1$.
\end{proof}

\subsection{Factorization with bounded denominators}
The factorization lemmas of Green and Tao and of Leng \cite[Lemma~A.1]{LengGeneral}
write a polynomial sequence with smooth horizontal characters as a smooth
part, a part in the kernel of the characters, and a rational part. In the
published proof of \cite[Lemma~A.1]{LengGeneral} the rational part is chosen by
Cramer's rule with bounded \emph{numerators}. That cannot be arranged in
general: for $G=\R$, $\Gamma=\Z$, the character $\eta=\id$ and $g(n)=Kn$
with an arbitrary integer $K$, the rational part must contain $Kn$. What
matters is that its \emph{denominators} are bounded, which determines the
period. The following version, for degree at most three and one variable,
records exactly this. It is the form used in Section~\ref{AP:P:sec:windows}.

\begin{lemma}\label{AP:P:lem:factor}
Let $G/\Gamma$ be a nilmanifold of degree at most $3$, dimension $d$ and
complexity at most $M\ge2$. Let $\chi_1,\ldots,\chi_r$ be linearly
independent horizontal characters of size at most $L_0\ge2$, put
$G'=\bigcap_l\ker\chi_l$, and let $g\in\operatorname{poly}(\Z,G_\bullet)$
with $g(0)=\id$ and $\|\chi_l\circ g\|_{C^\infty[L]}\le B_0$ for all $l$.
There is $K_1=(dL_0)^{O(d)}$ such that if $L>K_1B_0$, then
$g=\eps g_1\gamma$, where $\eps,g_1,\gamma\in\operatorname{poly}(\Z,G_\bullet)$,
$\eps(0)=\gamma(0)=\id$, $g_1\in\operatorname{poly}(\Z,G'_\bullet)$, and:
\begin{enumerate}
\item for $n,n'\in[0,L]$, $d(\eps(n),\eps(n'))\le
(|n-n'|/L)(dML_0B_0)^{O(d^{O(1)})}$ and
$d(\eps(n),\id)\le(dML_0B_0)^{O(d^{O(1)})}$;
\item $\gamma(n)\Gamma$ is periodic in $n$ with period at most
$(dML_0)^{O(d^{O(1)})}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $g(n)=g_1^{\binom n1}g_2^{\binom n2}g_3^{\binom n3}$ with $g_i\in G_i$,
and $Y_i=\log g_i\in\mathfrak g_i=\log G_i$. Define the linear map
$\mathsf A:\mathfrak g\to\R^r$ by $\mathsf A(Y)=(d\chi_l(Y))_l$. Since
$\exp(X_j)\in\Gamma$ has coordinates $e_j$, the vectors $\mathsf A(X_j)$ are
integral with entries at most $L_0$. As $\chi_l$ is a homomorphism,
$\chi_l(g(n))=\sum_i\binom ni\mathsf A(Y_i)_l$, so the hypothesis says that
each coordinate of $\mathsf A(Y_i)$ is within $B_0L^{-i}$ of an integer.
Let $\mathsf A_i$ be the restriction of $\mathsf A$ to $\mathfrak g_i$,
let $V_i=\mathsf A_i(\mathfrak g_i)$, spanned by the integral vectors
$\mathsf A(X_j)$ with $X_j\in\mathfrak g_i$, and let $z_i\in\Z^r$ be the
nearest integer vector to $\mathsf A_i(Y_i)$.

\emph{The integer part lies in the image.} By Cramer's rule
\cite[Lemma~A.7]{LengGeneral}, $V_i^\perp$ is spanned by integer vectors of size at
most $(rL_0)^{O(r)}$. If $z_i\notin V_i$, one of them, say $a$, has
$a\cdot z_i\in\Z\setminus\{0\}$. But $a\cdot\mathsf A_i(Y_i)=0$, so
$1\le|a\cdot(z_i-\mathsf A_i(Y_i))|\le r|a|B_0L^{-i}$, which is impossible
when $L>K_1B_0$ for suitable $K_1=(dL_0)^{O(d)}$.

\emph{Rational right inverses.} Choose integral vectors
$v_1=\mathsf A(X_{j_1}),\ldots,v_s=\mathsf A(X_{j_s})$ forming a basis of
$V_i$, and a set $\rho$ of $s$ coordinates on which the $s\times s$ minor
$\Delta_i$ of $(v_1,\ldots,v_s)$ is invertible. The coordinate projection to
$\rho$ is injective on $V_i$. For $v\in V_i$ put
$\mathsf R_i(v)=\sum_kc_kX_{j_k}$ with $c=\Delta_i^{-1}v_\rho$. Then
$\mathsf A\mathsf R_i(v)=v$, the vector $\mathsf R_i(v)$ lies in
$\mathfrak g_i$, its coordinates lie in $(\det\Delta_i)^{-1}\Z$ if $v$ is
integral, and $|\mathsf R_i(v)|\le(dL_0)^{d}|v|$ in general, since
$1\le|\det\Delta_i|\le(dL_0)^d$. Put
\[
 Y_i^{\mathrm{rat}}=\mathsf R_i(z_i),\qquad
 Y_i^{\mathrm{sm}}=\mathsf R_i(\mathsf A_i(Y_i)-z_i),
\]
which is legitimate because both $z_i$ and $\mathsf A_i(Y_i)$ lie in $V_i$.
Thus $Y_i^{\mathrm{rat}}$ has coordinates in $q^{-1}\Z$ with
$q=\prod_i|\det\Delta_i|\le(dL_0)^{3d}$, while
$|Y_i^{\mathrm{sm}}|\le(dL_0)^dB_0L^{-i}$.

\emph{The factorization.} Put
$\eps(n)=\prod_{i=1}^{3}\exp(\binom niY_i^{\mathrm{sm}})$,
$\gamma(n)=\prod_{i=1}^{3}\exp(\binom niY_i^{\mathrm{rat}})$ and
$g_1=\eps^{-1}g\gamma^{-1}$. Since $Y_i^{\mathrm{sm}},Y_i^{\mathrm{rat}}\in
\mathfrak g_i$, these are polynomial sequences, and so is $g_1$. For every
$l$,
\[
 \chi_l(g_1(n))=\sum_i\binom ni\big(\mathsf A(Y_i)-\mathsf A(Y_i^{\mathrm{sm}})
 -\mathsf A(Y_i^{\mathrm{rat}})\big)_l
 =\sum_i\binom ni\big(\mathsf A_i(Y_i)-(\mathsf A_i(Y_i)-z_i)-z_i\big)_l=0,
\]
so $g_1$ takes values in $G'$ and lies in $\operatorname{poly}(\Z,G'_\bullet)$.
There is no error term in this step. Part (2) is Lemma~\ref{AP:P:lem:period} with
this $q$, and part (1) is Lemma~\ref{AP:P:lem:smooth} with
$\sigma=(dL_0)^dB_0$.
\end{proof}

In degree at most three the two remaining facts are short computations with
the Baker--Campbell--Hausdorff formula. Since $[\mathfrak g_i,\mathfrak g_j]
\subseteq\mathfrak g_{i+j}$ and $\mathfrak g_4=0$, for $A\in\mathfrak g_1$,
$B\in\mathfrak g_2$ and $C\in\mathfrak g_3$ we have
\begin{equation}\label{AP:P:eq:bch}
 \log\big(e^Ae^Be^C\big)=A+B+C+\tfrac12[A,B],\qquad
 \log(e^{-U}e^{V})=V-U-\tfrac12[U,V]
\end{equation}
whenever $[U,V]$ is central, as $\mathfrak g_3$ is central and
$\mathfrak g_2$ is abelian.

\begin{lemma}\label{AP:P:lem:period}
Let $G/\Gamma$ be a nilmanifold of degree at most $3$, dimension $d$ and
complexity at most $M$. Let $q\ge1$ and $Y_i\in\mathfrak g_i$ with
coordinates in $q^{-1}\Z$, and put
$\gamma(n)=\prod_{i=1}^3\exp(\binom niY_i)$. Then $\gamma(n+P)\Gamma=
\gamma(n)\Gamma$ for all $n$ whenever $P$ is a multiple of $6q^2Q_M$, where
$Q_M\le M^{O(d^{O(1)})}$ depends only on $G/\Gamma$ and its basis.
\end{lemma}

\begin{proof}
By Fact~\ref{AP:P:fact:nil}(4) the second-kind coordinates of $\exp(Z)$ are
polynomials without constant term in the coordinates of $Z$, with linear
part the identity and rational coefficients of height $M^{O(d^{O(1)})}$.
Let $Q_\Gamma$ be the least common multiple of their denominators. If $Z$
has coordinates in $Q_\Gamma\Z$, every monomial of degree at least two is
then an integer, so $\exp Z\in\Gamma$. Let $D_M\le M^{d^3}$ be the least
common multiple of the denominators of the structure constants, so that
$[Y_1,Y_2]$ has coordinates in $(q^2D_M)^{-1}\Z$, and put
$Q_M=D_MQ_\Gamma$. By \eqref{AP:P:eq:bch},
$\Upsilon(n):=\log\gamma(n)=nY_1+\binom n2Y_2+\binom n3Y_3+\frac12n\binom n2
[Y_1,Y_2]$, and $[\Upsilon(n),\Upsilon(n+P)]=(n\binom{n+P}2-(n+P)\binom n2)[Y_1,Y_2]$
is central. Hence
\[
 \log\big(\gamma(n)^{-1}\gamma(n+P)\big)=PY_1+\Big(\tbinom{n+P}2-\tbinom n2\Big)Y_2
 +\Big(\tbinom{n+P}3-\tbinom n3\Big)Y_3+\frac P2\Big(\tbinom{n+P}2+\tbinom n2\Big)[Y_1,Y_2].
\]
If $6q^2Q_M\mid P$, each of the four integer coefficients is a multiple of
$q^2Q_M$: this is clear for $P$ and $\frac P2(\ldots)$, and follows from
$\binom{n+P}2-\binom n2=Pn+\frac{P(P-1)}2$ and
$\binom{n+P}3-\binom n3=P\binom n2+\frac{P(P-1)}2n+\frac{P(P-1)(P-2)}6$.
So the logarithm has coordinates in $Q_\Gamma\Z$, and
$\gamma(n)^{-1}\gamma(n+P)\in\Gamma$.
\end{proof}

\begin{lemma}\label{AP:P:lem:smooth}
With $G/\Gamma$ as above, let $\sigma\ge1$, $L\ge1$ and $Z_i\in\mathfrak g_i$
with $|Z_i|\le\sigma L^{-i}$, and put $\eps(n)=\prod_{i=1}^3\exp(\binom niZ_i)$.
For $n,n'\in[0,L]$,
\[
 d(\eps(n),\eps(n'))\le\frac{|n-n'|}{L}\,(dM\sigma)^{O(d^{O(1)})},\qquad
 d(\eps(n),\id)\le(dM\sigma)^{O(d^{O(1)})}.
\]
\end{lemma}

\begin{proof}
By \eqref{AP:P:eq:bch},
$\log(\eps(n)\eps(n')^{-1})=E(n)-E(n')-\frac12[E(n),E(n')]$ with
$E(n)=nZ_1+\binom n2Z_2+\binom n3Z_3+\frac12n\binom n2[Z_1,Z_2]$. For
$n,n'\in[0,L]$ we have $|\binom ni-\binom{n'}i|\le3|n-n'|L^{i-1}$ and
$|[Z_1,Z_2]|\le d^2M\sigma^2L^{-3}$, because the structure constants are at
most $M$ in absolute value. The only nonzero bracket in $[E(n),E(n')]$ is
$(n\binom{n'}2-n'\binom n2)[Z_1,Z_2]$, and
$|n\binom{n'}2-n'\binom n2|\le2|n-n'|L^2$. So the logarithm has size at most
$O(|n-n'|/L)(\sigma+d^2M\sigma^2)$. A single step of the chain in the
definition of $d$ gives $d(x,\id)\le|\psi(x)|$, and by
Fact~\ref{AP:P:fact:nil}(4) $|\psi(\exp Y)|\le M^{O(d^{O(1)})}|Y|(1+|Y|)^{O(1)}$.
Right invariance gives $d(\eps(n),\eps(n'))=d(\eps(n)\eps(n')^{-1},\id)$.
The second bound is the case $n'=0$.
\end{proof}

\subsection{Leng's equidistribution theorem}
We quote the one-parameter case of \cite[Theorem~4]{LengGeneral} for filtrations of
degree at most three. Here $G_{(s)}$ is the last nontrivial term of the
lower central series of an $s$-step group.

\begin{theorem}[{\cite[Theorem~4]{LengGeneral}}]\label{AP:P:thm:leng}
There is an absolute constant $C_L\ge1$ with the following property. Let
$0<\delta<1/10$, $L'\ge1$ and $M\ge1$. Let $G/\Gamma$ be a nilmanifold of
degree at most $3$, dimension $d$ and complexity at most $M$, with $G$ of
step $s\ge1$. Let $F:G/\Gamma\to\C$ be $M$-Lipschitz and a vertical
character of nonzero $G_{(s)}$-frequency $\xi$ with $|\xi|\le M/\delta$, and
let $g\in\operatorname{poly}(\Z,G_\bullet)$ satisfy
$|\E_{n\in[L']}F(g(n)\Gamma)|\ge\delta$. Then either
$L'\le(M/\delta)^{C_Ld^{C_L}}$, or there are $1\le r\le\dim(G/[G,G])$
horizontal characters $\eta_1,\ldots,\eta_r$ of size at most
$(M/\delta)^{C_Ld^{C_L}}$ with
$\|\eta_i\circ g\|_{C^\infty[L']}\le(M/\delta)^{C_Ld^{C_L}}$, such that
$\xi([[w_1,w_2],\ldots,w_s])=0$ for all $w_1,\ldots,w_s\in\bigcap_i\ker\eta_i$.
\end{theorem}

Leng's proof of this theorem \cite[\S4.1]{LengGeneral} itself invokes
\cite[Lemmas~A.1 and A.2]{LengGeneral}, whose written proofs choose the rational part
with bounded numerators. The layer-by-layer argument of
Lemma~\ref{AP:P:lem:factor}, applied to the layers of degree at least two in the
case of Lemma~A.2, gives the same factorizations with bounded denominators,
and we expect this to suffice there. We use Theorem~\ref{AP:P:thm:leng} as stated
and have not rechecked every upstream lemma of its proof.
\section{The sieve weights and their moments}\label{AP:P:sec:sieve}

This section defines the two majorants and proves the moment estimates used
everywhere else. The key feature is Proposition~\ref{AP:P:prop:eval}: on distinct
shifts, the average of any product of the weights has a main term depending
only on which positions carry the medium-prime factor. It is uniform in the
number of factors up to $O(m)$, which is what Shao's method at growing $m$
requires. Subsection~\ref{AP:P:ssec:coll} records the collision bounds for the
systems of linear forms that occur, citing Shao's exact combinatorial lemmas
for his two systems.

\subsection{The cutoff and the weights}
Let $\chi(x)=c_\chi\exp(-1/(1-x^2))$ for $|x|<1$ and $\chi(x)=0$ otherwise,
with $c_\chi>0$ chosen so that $\int_0^\infty\chi'(x)^2\,dx=1$. Then $\chi$ is
smooth, even, supported on $[-1,1]$ and $\chi(0)=c_\chi/e>0$. Define $\psi$ by
\[
   e^x\chi(x)=\int_\R\psi(t)e^{-ixt}\,dt,\qquad
   \psi(t)=\frac1{2\pi}\int_\R e^{x}\chi(x)e^{ixt}\,dx .
\]

\begin{lemma}\label{AP:P:lem:gevrey}
$|\psi(t)|\ll\exp(-c_\psi|t|^{1/2})$ for an absolute $c_\psi>0$.
\end{lemma}

\begin{proof}
Let $0\le x<1$ and $r=(1-x)/4$. For $|z-x|\le r$ we have
$\operatorname{Re}(1-z)\ge\frac34(1-x)$, $|1-z|\le\frac54(1-x)$,
$\operatorname{Re}(1+z)\ge\frac34$ and $|1+z|\le\frac94$. Since the imaginary
parts of $1-z$ and $1+z$ are opposite, $\operatorname{Re}(1-z^2)\ge
\frac9{16}(1-x)$, while $|1-z^2|\le\frac{45}{16}(1-x)$, so
$\operatorname{Re}(1/(1-z^2))\ge 0.07/(1-x)$. By the Cauchy estimates and
symmetry, for $|x|<1$,
\[
 |\chi^{(j)}(x)|\le c_\chi\,j!\,4^j(1-|x|)^{-j}e^{-0.07/(1-|x|)}
 \le c_\chi\,j!\,4^j\sup_{s>0}s^{-j}e^{-0.07/s}\le c_\chi\,60^j(j!)^2 .
\]
Hence $|(e^x\chi)^{(j)}|\le ec_\chi61^j(j!)^2$, and integrating by parts $j$
times gives $|\psi(t)|\le ec_\chi(61j^2/|t|)^j$. Taking
$j=\fl{(|t|/61e^2)^{1/2}}$ proves the lemma.
\end{proof}

Recall the parameters of Subsection~\ref{AP:P:ssec:param}. For $\iota\in\{0,1\}$
let $P_\iota=\prod_{p\le z_\iota}p$, $P(w)=\prod_{p\le w}p$, and
\[
 c_\iota=\prod_{w<p\le z_\iota}\Big(1-\frac1p\Big)^{-1},\qquad
 \cC_\iota(n)=c_\iota\one\big[(W[n]+b,P_\iota/P(w))=1\big],
\]
\[
 \cV_\iota(n)=\frac{\varphi(P_\iota)}{P_\iota}\log R_\iota\Big(\sum_{e\mid W[n]+b,\
 (e,P_\iota)=1}\mu(e)\chi\Big(\frac{\log e}{\log R_\iota}\Big)\Big)^2,
\]
\[
            \nu_0=\cC_0\cV_0,\qquad \nu_1=\min(\cC_1\cV_1,L).
\]
Here $W[n]+b$ is the integer attached to $n\in C_N$. Note that
$c_\iota\varphi(P_\iota)/P_\iota=\varphi(W)/W$, that $c_\iota\le2w^{a_\iota}$
with $a_1=a$ by Mertens' theorem, and that $\cV_\iota\le R_\iota^2\log R_\iota$
because the sum has at most $R_\iota$ terms.

\begin{lemma}\label{AP:P:lem:majorant}
With $f$ as in \eqref{AP:P:eq:f}, $0\le f\le\nu_0$ and $0\le f\le m\nu_1$.
\end{lemma}

\begin{proof}
Let $f(n)\ne0$, so $p=W[n]+b>\sqrt X$ is prime. Then $p>R_0\ge R_1$ and
$p>z_0$, so the only divisor $e$ of $p$ with $\chi(\log e/\log R_\iota)\ne0$
is $e=1$, and $\cC_\iota(n)=c_\iota$. Hence
$\cC_\iota\cV_\iota(n)=(\varphi(W)/W)\chi(0)^2\log R_\iota$. For $\iota=0$
this is $(\varphi(W)/W)\chi(0)^2\kappa\log N\ge f(n)$ since $\log N\ge\frac12
\log X$. For $\iota=1$ it is at most $\log N\le L$, so the cap is inactive, and
$m\nu_1(n)=(\varphi(W)/W)\chi(0)^2\kappa\log N\ge f(n)$.
\end{proof}

\subsection{Evaluation of correlations}
For distinct integers $h_1,\ldots,h_r$ and $J\subseteq[r]$ put
\[
 \cS_\iota(h_J)=\prod_{w<p\le z_\iota}\Big(1-\frac1p\Big)^{-|J|}
                \Big(1-\frac{\nu_p(h_J)}p\Big),
\]
where $\nu_p(h_J)$ is the number of residues modulo $p$ of the $h_i$ with
$i\in J$. For $\mu\ge1$ let
\[
 F_\mu(t_1,\ldots,t_{2\mu})=\prod_{\emptyset\ne\mathcal A\subseteq[2\mu]}
 \Big(\sum_{l\in\mathcal A}(1+it_l)\Big)^{-(-1)^{|\mathcal A|}},
\]
\[
 \gamma_\mu=\int F_\mu\prod_l\psi(t_l)\,dt,\qquad
 \Gamma_\mu=\int|F_\mu|\prod_l|\psi(t_l)|\,dt .
\]
Each factor with $|\mathcal A|$ even has modulus at least $|\mathcal A|\ge2$, so
$|F_\mu(t)|\le(2\mu(1+\max_l|t_l|))^{2^{2\mu-1}}$ and $\Gamma_\mu<\infty$ by
Lemma~\ref{AP:P:lem:gevrey}.

\begin{lemma}\label{AP:P:lem:gy}
$\gamma_1=1$.
\end{lemma}

\begin{proof}
$F_1=(1+it_1)(1+it_2)/(2+it_1+it_2)$ and
$(2+it_1+it_2)^{-1}=\int_0^\infty e^{-x(2+it_1+it_2)}dx$. By Fubini,
$\gamma_1=\int_0^\infty\Phi(x)^2dx$ with
$\Phi(x)=\int\psi(t)(1+it)e^{-x(1+it)}dt=-\frac d{dx}\big(e^{-x}e^x\chi(x)\big)
=-\chi'(x)$, so $\gamma_1=\int_0^\infty\chi'(x)^2dx=1$.
\end{proof}

\begin{proposition}\label{AP:P:prop:eval}
Let $\iota\in\{0,1\}$ and let $h_1,\ldots,h_r$ be distinct integers with
$|h_i|\le e^{u^2}$. Let $c_i,\mu_i\ge0$ be integers with $c_i\ge1$ whenever
$\mu_i\ge1$. Positions with $c_i=\mu_i=0$ contribute the factor one and are
discarded first, so every position has $c_i\ge1$. Put $J=\{i:c_i\ge1\}$ and
$T=\sum_i\mu_i$, and suppose that one of the following holds:
\begin{enumerate}
\item $\iota=0$, $c_i\ge\mu_i$ for every $i$, and $\sum_i(c_i+\mu_i)\le128$, so
that $T\le64$;
\item $\iota=1$, $r\le42m$, every $c_i\le2$, and $\mu_i\le1$ for all $i$ except
at most one, for which $\mu_i\le2$; so $T\le42m+1$.
\end{enumerate}
Then
\[
 \E_{n\in C_N}\prod_{i=1}^r\cC_\iota(n+h_i)^{c_i}\cV_\iota(n+h_i)^{\mu_i}
 =\mathfrak M+O\big(\mathfrak M'e^{-w^{a_\iota}/3}+e^{-(\log N)^{1/10}}\big),
\]
where, with $\varpi_\iota=(\varphi(P_\iota)/P_\iota)\log R_\iota$,
\[
 \mathfrak M=\cS_\iota(h_J)\prod_{i\in J}c_\iota^{c_i-1}
 \prod_{\mu_i\ge1}\varpi_\iota^{\mu_i-1}\gamma_{\mu_i},\qquad
 \mathfrak M'=\cS_\iota(h_J)\prod_{i\in J}c_\iota^{c_i-1}
 \prod_{\mu_i\ge1}\varpi_\iota^{\mu_i-1}\Gamma_{\mu_i}.
\]
\end{proposition}

\begin{proof}
Write $z=z_\iota$, $R=R_\iota$, $P=P_\iota$, $c=c_\iota$, $\cC=\cC_\iota$ and
$\cV=\cV_\iota$. In both cases $R^{2T}\le N^{0.13}$ because
$\kappa=10^{-3}$, and $P\le e^{2z}=N^{o(1)}$ because
$z\le e^{u^{a_0\zeta}}=(\log X)^{o(1)}$. Put $K=\sum_i(2^{2\mu_i}-1)$, the
number of nonempty sets of slots within a single position. In case (1),
$K\le64\cdot2^{128}$; in case (2), $K\le3r+12\le130m$, as at most one position
has four slots. The prefactor $\prod_{i\in J}c^{c_i-1}\prod_{\mu_i\ge1}
\varpi^{\mu_i-1}$ is at most $w^{O(1)}(\log N)^{64}$ in case (1) and at most
$(2w^a)^{r}\log N=e^{O(m\log w)}\log N$ in case (2).

\emph{Wrap-around.} Let $\mathcal N$ be the set of $n\in[N]$ with
$n+h_i\in[N]$ for all $i$, so $|[N]\setminus\mathcal N|\le2re^{u^2}\le
N^{1/8}$. The product is at most $c^{\sum c_i}(R^2\log R)^{T}\le N^{0.14}$,
so the integers outside $\mathcal N$ contribute $O(N^{-0.7})$. For
$n\in\mathcal N$ the attached integers are $W([n]+h_i)+b$.

\emph{Counting.} Expand every $\cV$ factor. The product becomes
$\prod_{i\in J}c^{c_i}\varpi^{T}$ times a sum over tuples of squarefree
$e_{i,l}$ coprime to $P$, $1\le l\le2\mu_i$, of
$\prod\mu(e_{i,l})\chi(\log e_{i,l}/\log R)$ times the indicator of the
conditions $e_{i,l}\mid W(n+h_i)+b$ and $(W(n+h_i)+b,P/P(w))=1$ for $i\in J$.
These are congruence conditions on $n$ modulo $(P/P(w))\cdot\mathrm{lcm}(e)$,
because $W$ is invertible modulo every prime above $w$. At a prime
$p\in(w,z]$ they exclude $\nu_p(h_J)$ classes. At a prime $p>z$ dividing some
$e_{i,l}$ they are compatible if and only if all $h_i$ with $p\mid e_{i,l}$
for some $l$ are congruent modulo $p$, and then they fix one class. The count
over the interval $\mathcal N$ is therefore $|\mathcal N|$ times the density
plus $O(P)$. Summing the error over at most $R^{2T}$ tuples costs
$O(N^{-1}\cdot(\log N)^{O(T)}c^{\sum c_i}R^{2T}P)=O(N^{-0.8})$. The
density factors as $\prod_{w<p\le z}(1-\nu_p(h_J)/p)$ times
$g(e)=\prod_{p\mid\mathrm{lcm}(e)}p^{-1}$ on compatible tuples.

\emph{Fourier representation.} Since $\chi(\log e/\log R)=\int\psi(t)
e^{-(1+it)\log e/\log R}dt$, put $\zeta_{i,l}=(1+it_{i,l})/\log R$ and
$\zeta_{\mathcal A}=\sum_{(i,l)\in\mathcal A}\zeta_{i,l}$ for a set
$\mathcal A$ of slots. By multiplicativity and absolute convergence for each
$t$ (all real parts are at least $1/\log R$),
\[
 \sum_e\prod\mu(e_{i,l})\chi\Big(\frac{\log e_{i,l}}{\log R}\Big)g(e)
 =\int\prod_{i,l}\psi(t_{i,l})\prod_{p>z}\lambda_p(t)\,dt,\qquad
 \lambda_p=1+\frac1p\sum_{\mathcal A}(-1)^{|\mathcal A|}p^{-\zeta_{\mathcal A}},
\]
the inner sum running over nonempty sets of slots compatible at $p$. If
$p\nmid\Delta=\prod_{i<i'}(h_i-h_{i'})$, compatible sets lie in a single block
$I_i$ of the $2\mu_i$ slots of position $i$.

\emph{Comparison with zeta factors.} Put
$\zeta_{>z}(s)=\prod_{p>z}(1-p^{-s})^{-1}$. For $p\nmid\Delta$,
$\lambda_p\prod_i\prod_{\emptyset\ne\mathcal A\subseteq I_i}
(1-p^{-1-\zeta_{\mathcal A}})^{(-1)^{|\mathcal A|}}=1+O(K^2p^{-2})$, and for
$p\mid\Delta$ the same ratio is $1+O(2^{2T}/p)$. Since $\log|\Delta|\le
r^2(u^2+1)$, the primes $p>z$ dividing $\Delta$ number at most
$r^2(u^2+1)/w^{a_\iota}$. Therefore
\[
 \prod_{p>z}\lambda_p=\prod_i\prod_{\emptyset\ne\mathcal A\subseteq I_i}
 \zeta_{>z}(1+\zeta_{\mathcal A})^{(-1)^{|\mathcal A|}}\,
 \big(1+O(e^{-w^{a_\iota}/2})\big),
\]
using $K^2/z+2^{2T}r^2u^3/z\le e^{-w^{a_\iota}/2}$, which holds because
$m\log w+\log u=o(w^{a})$.

\emph{Central region.} Let $T_c=(\log R)^{1/4}$ and suppose $|t_{i,l}|\le T_c$
for all slots. Then $|\zeta_{\mathcal A}|\le(\log R)^{-1/2}$ and
$|\zeta_{\mathcal A}|\log z\le(\log R)^{-1/2}$. From $\zeta(1+s)=s^{-1}+O(1)$
and $|p^{-s}-1|\le|s|\log p$ for $\operatorname{Re}s\ge0$ we get
$\zeta_{>z}(1+s)=(\varphi(P)/P)s^{-1}(1+O(|s|\log z+|s|))$. Since
$\sum_{\emptyset\ne\mathcal A\subseteq I}(-1)^{|\mathcal A|}=-1$, the product over
$\mathcal A\subseteq I_i$ equals $\varpi^{-1}F_{\mu_i}(t_{I_i})$ up to a factor
$1+O(K(\log R)^{-1/2})$. Multiplying by the prefactor $\varpi^{\mu_i}$ gives
$\varpi^{\mu_i-1}F_{\mu_i}$ for each position with $\mu_i\ge1$, and
$c^{|J|}\prod_{w<p\le z}(1-\nu_p(h_J)/p)=\cS(h_J)$.

\emph{Tails.} On the complement of the central region, the absolute Euler
product is at most $\prod_{p>z}(1+Kp^{-1-1/\log R})\prod_{p\mid\Delta,p>z}
(1+2^{2T}/p)\le(\log R)^{K}e^{O(K)}$, while by Lemma~\ref{AP:P:lem:gevrey} the
integral of $\prod|\psi(t_{i,l})|$ over that complement is at most
$2T\,C^{2T}\exp(-c_\psi T_c^{1/2})$. The full prefactor
$\prod_{i\in J}c^{c_i}\varpi^{T}$ is at most $e^{O(m\log w)}(\log N)^{43m}$ in
both cases. As $K\le130m$ for $\iota=1$ and $K=O(1)$ for $\iota=0$, and
$\log R\ge(\log N)^{0.99}$, the product of these bounds is at most
$\exp(-(\log N)^{1/10})$. The same bound with the polynomial growth of
$F_\mu$ handles the tail of the main term integral, whose prefactor was
bounded above. The relative
errors $O(e^{-w^{a_\iota}/2}+K(\log R)^{-1/2})$ in the central region are
multiplied by at most $\prod_i\Gamma_{\mu_i}=e^{O(r)}$. Since
$r=O(m)=o(w^{a})$ when $\iota=1$, all of this is
$O(\mathfrak M'e^{-w^{a_\iota}/3})$.
\end{proof}

We record the cases used later. Put $\nup=\nu_1+\cC_1+1$.

\begin{corollary}\label{AP:P:cor:moments}
Let $h_1,\ldots,h_t$ be integers with $|h_i|\le e^{u^2}$.
\begin{enumerate}
\item \emph{(Fixed level.)} If $h_1,\ldots,h_t$ are distinct, $t\le64$, and
each position carries $\nu_0$, $\cC_0$ or $1$, then $\E_n\prod_i\phi_i(n+h_i)=
\cS_0(h_J)(1+O(e^{-w^{a_0}/3}))+O(e^{-(\log N)^{1/10}})$, where $J$ is the set of
positions carrying $\nu_0$ or $\cC_0$. The main term does not depend on which of
these positions carry $\nu_0$.
\item \emph{(Fixed level with repetitions.)} If $t\le64$, the $h_i$ take $r$
distinct values and each position carries $\nu_0$, $\cC_0$ or $1$, then
$\E_n\prod_i\phi_i(n+h_i)\ll(\log N)^{t-r}w^{64a_0}\cS^*+e^{-(\log N)^{1/10}}$, where
$\cS^*$ is the largest value of $\cS_0$ on the distinct values.
\item \emph{(Growing level.)} If $h_1,\ldots,h_t$ are distinct, $t\le42m$, and
each position carries $\nu_1$, $\cC_1$ or $1$, then
$\E_n\prod_i\phi_i(n+h_i)=\cS_1(h_J)+O(e^{-w^a/4})$. The main term does not
depend on which positions of $J$ carry $\nu_1$.
\item \emph{(Growing level with repetitions.)} If $t\le42m$, the $h_i$ take $r$
distinct values and each $\phi_i\in\{\nu_1,\cC_1,1,\nup\}$, then
$\E_n\prod_i\phi_i(n+h_i)\le(\log N)^{t-r}e^{O(mw^a)}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) and (2) are Proposition~\ref{AP:P:prop:eval} with $\iota=0$, using
$\nu_0^{\mu}=\cC_0^{\mu}\cV_0^{\mu}$ and
$c_0^{\mu-1}\varpi_0^{\mu-1}=((\varphi(W)/W)\kappa\log N)^{\mu-1}$. Grouping equal
shifts, a value carrying $\mu$ copies of $\nu_0$ and $c'$ copies of $\cC_0$ has
$c_i=\mu+c'\ge\mu_i=\mu$, and $\sum_i(c_i+\mu_i)\le2t\le128$, so case (1) of the
proposition applies; positions carrying $1$ are discarded. The power of
$\log N$ is $\sum_i(\mu_i-1)_+\le t-r$, and the remaining factors $c_0$ number
at most $t$. In (1),
$\gamma_1=1$ and $\mathfrak M'\ll\cS_0(h_J)$. For (3), first replace $\nu_1$ by
$\cC_1\cV_1$. All $\mu_i\le1$ and $r\le42m$, so case (2) of
Proposition~\ref{AP:P:prop:eval} applies and gives $\cS_1(h_J)$ with error
$O(\Gamma_1^{t}\cS_1(h_J)e^{-w^a/3}+e^{-(\log N)^{1/10}})$, and
$\cS_1(h_J)\le c_1^{t}\le e^{O(m\log w)}$. For the cap, if $0\le b_i\le a_i$ then
$0\le\prod a_i-\prod b_i\le\sum_l(a_l-b_l)\prod_{i\ne l}a_i$, and
$\cC_1\cV_1-\nu_1\le(\cC_1\cV_1)^2/L$. Proposition~\ref{AP:P:prop:eval}, case (2),
with $c_l=\mu_l=2$ at the single doubled position bounds each term by
$L^{-1}e^{O(m\log w)}\log N\le e^{-w^a/2}$. For (4), each
$\phi_i\le\nup\le2L$, so a value of multiplicity $\mu$ contributes at most
$(2L)^{\mu-1}\nup$; expanding $\nup$ at the $r$ distinct values and applying
(3) to each of the $3^r$ terms gives
$(2L)^{t-r}3^re^{O(m\log w)}$, and $(2L)^{t-r}\le(2\log N)^{t-r}e^{(t-r)w^a}$.
\end{proof}

\subsection{Singular series}
The factors $\cS_\iota$ are bounded pointwise for a fixed number of shifts,
and close to one on average over boxes.

\begin{lemma}\label{AP:P:lem:ss}
Let $h_1,\ldots,h_r$ be distinct with $|h_i|\le e^{u^2}$, $r$ fixed, and
$\Delta=\prod_{i<i'}(h_i-h_{i'})$. Then
$|\log\cS_\iota(h)|\le O(r^2/w)+2r\sum_{p\mid\Delta,p>w}1/p$, and for $X$
sufficiently large in terms of $r$,
\[
          \sum_{p\mid\Delta,\ p>w}\frac1p\le\log\frac{8}{\zeta\vartheta}+1.
\]
In particular $\cS_\iota(h)\ll_r1$. Moreover, let $\psi_1,\ldots,\psi_r$ be
distinct homogeneous linear forms in $\ell$ variables with integer
coefficients bounded by $8$, and let $B$ be a box whose sides have length at
least $u$ and on which $|\psi_a(x)|\le e^{u^2}$ for every $a$. Then
$\E_{x\in B}\one[\psi(x)\text{ distinct}]\,|\cS_\iota(\psi(x))-1|\ll_{r,\ell}1/w$.
\end{lemma}

\begin{proof}
For $p>2r$ with $p\nmid\Delta$ the factor of $\cS_\iota$ at $p$ is
$1+O(r^2/p^2)$, and for $p\mid\Delta$ its logarithm is at most $2r/p$ in
absolute value. Split the primes dividing $\Delta$ at $u^2$. By Mertens'
theorem the primes in $(w,u^2]$ contribute at most
$\log(2\log u/\log w)+O(1/\log w)$, and $\log w\ge\frac12\zeta\vartheta\log u$
by \eqref{AP:P:eq:p1}. At most $\log|\Delta|/\log u^2\le r^2(u^2+1)/(2\log u)$
primes exceed $u^2$, contributing at most $r^2/\log u$. For the average, $|\cS-1|\le x e^{x}$ with
$x$ the bound for $|\log\cS|$, and $x\ll_r1$ pointwise, so it suffices to
bound $\E_xx$. For a pair $a\ne b$ the form $\psi_a-\psi_b$ has a nonzero
coefficient at some variable, prime to $p>w>8$. Fixing the other variables,
$\PP(p\mid\psi_a(x)-\psi_b(x))\le1/p+1/u$. Summing $1/p$ times this over
$w<p\le e^{r^2(u^2+1)}$ gives $O_r(1/w+\log u/u)=O_r(1/w)$.
\end{proof}

\subsection{Collisions}\label{AP:P:ssec:coll}
For a system $\Psi=(\psi_1,\ldots,\psi_t)$ of distinct homogeneous linear forms
in $\ell$ integer variables and a partition $\pi$ of $[t]$, write $s(\pi)$ for
the number of blocks, $U_\pi=\Span\{\psi_a-\psi_b:a\sim_\pi b\}$, and
$\Pi(\pi)=\{x:\psi_a(x)=\psi_b(x)\text{ whenever }a\sim_\pi b\}$, a subspace
of codimension $\dim U_\pi$. The partition is trivial if and only if
$\dim U_\pi=0$. We say that $E$ is a \emph{collision exponent} for $\Psi$ if
$|\Psi|-s(\pi)\le E\dim U_\pi$ for every nontrivial $\pi$.

\begin{lemma}\label{AP:P:lem:pivot}
If $B$ is a box with sides of length at least $S'$, the set of $x\in B$ whose
coincidence pattern is $\pi$ has at most $S'^{-\dim U_\pi}|B|$ elements.
\end{lemma}

\begin{proof}
Such $x$ lie in $\Pi(\pi)$. Choose $\dim U_\pi$ independent elements of
$U_\pi$ and pivot variables on which their coefficient matrix is invertible.
The remaining variables determine the pivots.
\end{proof}

\begin{lemma}\label{AP:P:lem:exponents}
The following are collision exponents. In each case the same exponent holds
for every subcollection, by extending a partition of the subcollection with
singletons.
\begin{enumerate}
\item The cube $\{x+\omega\cdot h:\omega\in\{0,1\}^k\}$ in the variables
$x,h_1,\ldots,h_k$: $E=2^{k-1}$.
\item The system $\{cd_l:c\in\mathcal K,\ 1\le l\le q\}$ in the variables
$d_1,\ldots,d_q$, where $\mathcal K$ is a set of distinct nonzero integers:
$E=|\mathcal K|$.
\item Shao's system $\Ps$ \cite[\S3, (3.1)]{AP:P:Sh} for $k=5$: $E=20$
\cite[\S4.1]{AP:P:Sh}.
\item Shao's system $\Lm$ \cite[\S3, (3.2)]{AP:P:Sh} for $k=5$ and any $m\ge3$,
restricted to partitions with $\Pi(\pi)\not\subseteq\Th^c$:
$E=20(1+4/m)$ \cite[\S4.2]{AP:P:Sh}.
\item Any system of $t$ distinct forms: $E=t-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\rho=\dim U_\pi\ge1$. The restrictions of $x,h_1,\ldots,h_k$ to
$\Pi(\pi)$ span its dual, of dimension $k+1-\rho$, so some $k-\rho$ of the
$h_i$ restrict to independent functionals. The $2^{k-\rho}$ vertices using only
these $h_i$ differ pairwise by nonzero $\pm1$ combinations of them, hence are
distinct on $\Pi(\pi)$ and lie in distinct blocks. So $2^k-s(\pi)\le
2^k-2^{k-\rho}\le2^{k-1}\rho$. (2) Choose $q-\rho$ coordinates which are
independent on $\Pi(\pi)$. The forms $cd_l$ with $l$ among them are pairwise
distinct on $\Pi(\pi)$, so $s(\pi)\ge(q-\rho)|\mathcal K|$. (3) and (4) are the
statements $L(\Ps)\le k2^{k-3}$ and $L_{\Th^c}(\Lm)\le k2^{k-3}(1+4/m)$ proved
in \cite[\S\S4.1--4.2]{AP:P:Sh}; they are exact linear-algebra statements valid
for every $m\ge3$. (5) is trivial.
\end{proof}

We do not use collision bounds for any other systems of short forms. The
systems in (3) and (4) are the only ones for which the exponent reaches
$20$, and there the margin comes from the factor $e^{200u/m}$ in $D$.

\begin{lemma}\label{AP:P:lem:fixedsys}
Let $\Psi$ be a system of $t\le64$ distinct forms with coefficients bounded
by $8$ and a collision exponent $E\le20$, and let $B$ be a box with sides of
length at least $S'\ge(\log X)^{E}e^{100u/m}$ on which $|\psi_a(x)|\le e^{u^2}$
for every $a$. Fix one sieve level throughout: either every form carries a
weight from $\{\nu_0,\cC_0,1\}$, or every form carries a weight from
$\{\nu_1,\cC_1,1,\nup\}$. Then
\[
 \E_{x\in B}\E_n\prod_a\phi_a(n+\psi_a(x))\ll1,
\]
and the part of the left side coming from $x$ with $\psi(x)$ not pairwise
distinct is $O(e^{-50u/m})$.
\end{lemma}

\begin{proof}
For $x$ with distinct values the inner average is $O(1)$ by
Corollary~\ref{AP:P:cor:moments}(1),(3), after expanding each $\nup$ into three
terms, and Lemma~\ref{AP:P:lem:ss}. For a nontrivial
pattern $\pi$ with $\rho=\dim U_\pi$, Lemma~\ref{AP:P:lem:pivot} and
Corollary~\ref{AP:P:cor:moments}(2),(4) bound the contribution, up to a
negligible additive error, by $S'^{-\rho}(\log N)^{t-s(\pi)}$ times a level
factor: $w^{64a_0}\le e^{O(w^{a_0})}$ at the fixed level, using $\cS^*\ll1$
from Lemma~\ref{AP:P:lem:ss}, and $e^{O(mw^a)}$ at the growing level. As
$t-s(\pi)\le E\rho$, $\log N\le\log X$ and $S'\ge(\log X)^Ee^{100u/m}$, the
contribution is at most $e^{-100\rho u/m}$ times the level factor. At the
fixed level $w^{a_0}\le u^{1/80}=o(u/m)$, since $w\le u^{\zeta}$,
$\zeta\le1/10$, $a_0\le1/8$ and $m\le2w^\beta$. At the growing level
$mw^a\le u^{1/2}/m=o(u/m)$, because $m^2w^a\le u^{1/2}$ by \eqref{AP:P:eq:p1}.
There are at most $t^t$ patterns.
\end{proof}
\section{Dense models on short windows}\label{AP:P:sec:windows}

This section produces, for every function $0\le f\le\nu_0$ on $C_N$, a
function $0\le g\le2$ that is close to $f$ in each narrow dual norm
(Proposition~\ref{AP:P:prop:dualnorm}). We first show that most windows of length
$H$ are good for $\nu_0$ (Proposition~\ref{AP:P:prop:windows}). On a good window
the energy increment needs a bound for $\E_I(\nu_0-2)\Psi$ against
nonnegative nilsequences $\Psi$. Proposition~\ref{AP:P:prop:direct} reduces this
to the medium-prime factor $\cC_0$, and Proposition~\ref{AP:P:prop:B} bounds the
latter by a step reduction. The models on different windows are not glued.

\subsection{Typical windows}
A window is a set $I=x_0+[H]$ with $x_0\in C_N$. It is \emph{good} if it
does not wrap around, that is $[x_0]+H\le N$, and
\begin{gather*}
 \text{(G1)}\ \ \|\nu_0-1\|_{U^4[I]}\le w^{-1/64},\qquad
 \text{(G2)}\ \ \|\nu_0-1\|_{U^5[I]}\le1,\\
 \text{(G3)}\ \ \|\nu_0-\cC_0\|_{U^4[I]}\le e^{-w^{a_0}/100},\qquad
 \text{(G4)}\ \ |\E_{n\in I}\nu_0(n)-1|\le1 .
\end{gather*}
A good window is an interval of $[1,N]$, on which $\cC_0$ and $\nu_0$ are
functions of the integers $Wn+b$.

\begin{proposition}\label{AP:P:prop:windows}
For $x_0$ uniform in $C_N$, the window $x_0+[H]$ fails to be good with
probability $O(w^{-3/4})$, and $\E_{x_0}(\E_{n\in x_0+[H]}\nu_0(n))^2\ll1$.
\end{proposition}

\begin{proof}
Wrapping has probability at most $H/N$. For $F:C_N\to\R$, the quantity
$\E_{x_0}\|F\|_{U^k[x_0+[H]]}^{2^k}$ is the average over integer $k$-cubes
$(x,h)$ in $[H]$ of $\E_{x_0}\prod_\omega F(x_0+x+\omega\cdot h)$. Take $k=4$
and $F=\nu_0-1$, and expand the product as
$\sum_{S\subseteq\{0,1\}^4}(-1)^{16-|S|}\prod_{\omega\in S}\nu_0$. On cubes
with sixteen distinct vertices, Corollary~\ref{AP:P:cor:moments}(1) evaluates each
term as $\cS_0(v_S)+O(e^{-w^{a_0}/3})$, where $v_S$ is the set of vertices in
$S$. Since $\sum_S(-1)^{16-|S|}=0$, the sum is at most
$\sum_S|\cS_0(v_S)-1|+O(e^{-w^{a_0}/3})$. The number of cubes is at least
$c|B|$ for the box $B=[H]\times(-H,H)^4$, so the average over cubes of the
nonnegative quantity $\one[\text{distinct}]|\cS_0(v_S)-1|$ is $O(1/w)$ by
Lemma~\ref{AP:P:lem:ss}. Degenerate cubes contribute $O(e^{-50u/m})$ by
Lemma~\ref{AP:P:lem:fixedsys} with the cube system, whose collision exponent is
$8$ by Lemma~\ref{AP:P:lem:exponents}(1), applied on $B$ after bounding the
integrand by $\prod(\nu_0+1)$. Hence $\E_{x_0}\|\nu_0-1\|_{U^4[x_0+[H]]}^{16}
\ll1/w$. The same argument with $k=5$, thirty-two vertices and collision
exponent $16$ gives $\E_{x_0}\|\nu_0-1\|_{U^5[x_0+[H]]}^{32}\ll1/w$.

For (G3), expand $\prod_\omega(\nu_0-\cC_0)$. On nondegenerate cubes every
vertex carries $\nu_0$ or $\cC_0$, so by Corollary~\ref{AP:P:cor:moments}(1) every
term has the same main term $\cS_0(v_{\{0,1\}^4})$, and these cancel. The
remaining errors are $O(e^{-w^{a_0}/3})$, and degenerate cubes contribute
$O(e^{-50u/m})\le O(e^{-w^{a_0}/3})$. For (G4), expand
$\E_{x_0}\E_{x,x'\in[H]}(\nu_0-1)(x_0+x)(\nu_0-1)(x_0+x')$. Off the diagonal
the inner average is $\cS_0(x,x')-1+O(e^{-w^{a_0}/3})$, whose average is
$O(1/w)$ by Lemma~\ref{AP:P:lem:ss}, and the diagonal contributes
$O(H^{-1}\log N)$, because $\E\nu_0^2\ll\log N$ by
Proposition~\ref{AP:P:prop:eval} with a single position carrying the exponents
$c_i=\mu_i=2$. Markov's inequality now
bounds the probability that (G1), (G2), (G3) or (G4) fails by
$O(w^{1/4}w^{-1}+w^{-1}+e^{16w^{a_0}/100-w^{a_0}/3}+w^{-1})$. The second
assertion follows from the bound for (G4).
\end{proof}

\subsection{The medium primes on progressions}
Put $T_0=w^{a_0}=\log z_0$ and $J_0=2\cl{T_0}$. For a progression
$\mathcal P=\{a+qy:1\le y\le L_{\mathcal P}\}\subseteq[1,N]$, call
$\mathcal P$ \emph{obstructed} if some prime $p\in(w,z_0]$ dividing $q$ also
divides $Wa+b$.

\begin{lemma}\label{AP:P:lem:medium}
Let $\mathcal P$ be as above with $q\le e^{w^{1/2}}$ and
$L_{\mathcal P}\ge He^{-w^{1/2}}$.
\begin{enumerate}
\item If $\mathcal P$ is obstructed, $\cC_0$ vanishes on $\mathcal P$.
Otherwise $\E_{n\in\mathcal P}\cC_0(n)\le3/2$.
\item If $\mathcal P$ is not obstructed, let $\mathcal P'$ be the set of primes
in $(w,z_0]$ not dividing $q$ and define, for $n\in\mathcal P$,
\[
 U_{\mathcal P}(n)=c_0\sum_{e\mid\prod\mathcal P',\ \omega(e)\le J_0}\mu(e)
 \one[e\mid Wn+b].
\]
Then $U_{\mathcal P}\ge\cC_0$ on $\mathcal P$,
$\E_{\mathcal P}(U_{\mathcal P}-\cC_0)\le e^{-2T_0}$ and
$\E_{\mathcal P}U_{\mathcal P}\le3/2$. In the coordinate $y$, each indicator
$\one[e\mid Wn+b]$ is the indicator of one residue class modulo $e$, there
are at most $e^{3T_0^2}$ terms, each $e$ is at most $e^{3T_0^2}$, and the
coefficients are at most $c_0\le2T_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
On $\mathcal P$, $Wn+b=(Wa+b)+Wqy$. For $p\in(w,z_0]$ with $p\mid q$ this is
constant modulo $p$, and for $p\nmid q$ exactly one class of $y$ modulo $p$
makes it divisible by $p$, because $Wq$ is invertible modulo $p$. If
$\mathcal P$ is not obstructed, $\cC_0=c_0$ times the indicator that $y$
avoids these classes for all $p\in\mathcal P'$. By the Bonferroni
inequalities, truncating the inclusion-exclusion sum at the even level $J_0$
gives an upper bound and at $J_0-1$ a lower bound, so $U_{\mathcal P}\ge\cC_0$.
Each $e\mid\prod\mathcal P'$ corresponds by the Chinese remainder theorem to
one class modulo $e$ of density $1/e+O(1/L_{\mathcal P})$ in $[L_{\mathcal P}]$.
With $\sigma=\sum_{w<p\le z_0}1/p\le\log T_0+1$,
\[
 \E_{\mathcal P}(U_{\mathcal P}-\cC_0)\le c_0\sum_{\omega(e)=J_0}\frac1e+
 \frac{2c_0e^{3T_0^2}}{L_{\mathcal P}}\le
 2T_0\frac{\sigma^{J_0}}{J_0!}+\frac{e^{4T_0^2}}{L_{\mathcal P}}\le e^{-2T_0},
\]
since $\sigma^{J_0}/J_0!\le(e\sigma/J_0)^{J_0}\le e^{-4T_0}$ for large $T_0$,
and $e^{4T_0^2}\le e^{4u^{2\zeta a_0}}$ is tiny compared with
$L_{\mathcal P}\ge(\log X)^{19}$. Similarly the Bonferroni bound gives
$\E_{\mathcal P}U_{\mathcal P}\le c_0\prod_{p\in\mathcal P'}(1-1/p)+e^{-T_0}
=\prod_{w<p\le z_0,\,p\mid q}(1-1/p)^{-1}+e^{-T_0}$, and at most
$w^{1/2}/\log w$ primes above $w$ divide $q$, so this is at most
$\exp(2w^{-1/2})+e^{-T_0}\le3/2$. This proves both parts, the bound for
$\cC_0$ following from $\cC_0\le U_{\mathcal P}$. The counts of terms and
moduli follow from $\pi(z_0)^{J_0}\le e^{T_0(2T_0+2)}$.
\end{proof}

\subsection{Medium primes against nonnegative nilsequences}
The following is a version of the step reduction in
\cite[Proposition~4.3]{AP:P:TW}, adapted to the medium-prime weight. No Type~I or
Type~II information is needed, only divisibility tests with small moduli.
The changes are the use of the local upper truncation $U_{\mathcal P}$ only
in the positive direction, the description of the averaging subgroup by
independent frequencies and real kernels, the extrapolation of
Lemma~\ref{AP:P:lem:extrap} and the factorization of Lemma~\ref{AP:P:lem:factor}.

\begin{proposition}\label{AP:P:prop:B}
There is an absolute constant $\Csd\ge1$ such that the following holds with
$a_0=1/(8\Csd)$ and $b_0\le a_0/2$, for $X$ sufficiently large. Let
$I\subseteq[1,N]$ be an interval with $D\le|I|\le2H$, and let
$\Psi(n)=F(g(n)\Gamma)$ be a nilsequence of degree at most $3$ with
$0\le F\le1$, dimension at most $w^{b_0}$, complexity at most $e^{w^{b_0}}$ and
$\|F\|_{\Lip}\le e^{w^{b_0}}$. Then
\[
             \E_{n\in I}(\cC_0(n)-2)\Psi(n)\le e^{-w^{b_0}} .
\]
\end{proposition}

\begin{proof}
Suppose the contrary and put $\gamma_0=e^{-w^{b_0}}$. For a progression
$\mathcal P=\{a+qy:y\in[L_{\mathcal P}]\}\subseteq I$ and a nilsequence
$\Psi_{\mathcal P}(y)=F_{\mathcal P}(g_{\mathcal P}(y)\Gamma_{\mathcal P})$ in
the coordinate $y$, with $0\le F_{\mathcal P}\le1$, define its \emph{cost}
$K$ as the maximum of the dimension, the logarithms of the complexity and of
$\|F_{\mathcal P}\|_{\Lip}$, $\log q$, $\log(|I|/L_{\mathcal P})$ and
$\log(1/\gamma)$, where $\gamma$ is the current lower bound below. We
construct $(\mathcal P_j,\Psi_j)$ for $j=0,1,\ldots$ with $\mathcal P_0=I$,
$\Psi_0=\Psi$,
\[
 \E_{y\in[L_{\mathcal P_j}]}(\cC_0-2)(a_j+q_jy)\Psi_j(y)\ge\gamma_j:=
 \gamma_04^{-j},
\]
the step of the group decreasing with $j$, and cost
$K_{j+1}\le(T_0+K_j)^{C}$ with an absolute $C$. Since the initial step is at
most three, after at most three descents the group is trivial. With
$\Csd=C^3+1$ every cost is at most $(4w^{a_0})^{\Csd}\le w^{1/4}$, so every
$\mathcal P_j$ has $q_j\le e^{w^{1/4}}$ and $L_{\mathcal P_j}\ge|I|e^{-w^{1/4}}
\ge He^{-w^{1/2}}$, and Lemma~\ref{AP:P:lem:medium} applies to it and to all the
subprogressions used below. When the group is trivial, $\Psi_j$ is a
constant $c\in[0,1]$, and Lemma~\ref{AP:P:lem:medium}(1) gives
$\E(\cC_0-2)c\le0$, a contradiction.

It remains to perform one descent. Let $(\mathcal P,\Psi_{\mathcal P})$ have
step $s\ge1$, cost $K$ and bound $\gamma=\gamma_j$. All bounds below of the
form $e^{\mathrm{poly}}$ mean $\exp((T_0+K)^{O(1)})$ with absolute exponents.

\emph{Normalization.} Write $g(0)=\{g(0)\}[g(0)]$ and replace $g$ by
$\{g(0)\}^{-1}g[g(0)]^{-1}$ and $F$ by $F(\{g(0)\}\,\cdot)$. This does not
change $\Psi_{\mathcal P}$, makes $g(0)=\id$, and costs a factor
$M^{O(d^{O(1)})}$ in the Lipschitz norm by Fact~\ref{AP:P:fact:nil}(1).

\emph{Upper truncation.} $\mathcal P$ is not obstructed, since otherwise the
average would be nonpositive. As $U_{\mathcal P}\ge\cC_0$ and
$\Psi_{\mathcal P}\ge0$, we have $\E_{\mathcal P}(U_{\mathcal P}-2)\Psi_{\mathcal
P}\ge\gamma$. The truncation is used only in this direction.

\emph{Active frequencies.} Apply Fact~\ref{AP:P:fact:nil}(2) to $F$ along the
central subgroup $G_{(s)}$ with error $\gamma/100$:
$F=\sum_{\xi\in\Xi}F_\xi+E$. Let $J''=|\Xi|$ and call $\xi\ne0$ \emph{active}
if $|\E_{\mathcal P}(U_{\mathcal P}-2)F_\xi(g(y)\Gamma)|>\gamma/(100(1+J''))$.
Each $\xi$ lifts to a linear functional $\tilde\xi$ on $\log G_{(s)}$ taking
integer values on $\log(\Gamma\cap G_{(s)})$. Let $H_0$ be the intersection
of the \emph{real kernels} $\exp(\ker\tilde\xi)$ over active $\xi$, or
$H_0=G_{(s)}$ if there are none. It equals the intersection over a maximal
linearly independent set of active $\tilde\xi$, of size at most $\dim G$, so
it is a connected central subgroup, rational with height $e^{\mathrm{poly}}$,
and $H_0\cap\Gamma$ is a lattice in it. Let
$\tilde F(x)=\int_{H_0/(H_0\cap\Gamma)}F(hx)\,dh$. Then $0\le\tilde F\le1$,
$\tilde F$ is $H_0$-invariant, and $\Lip(\tilde F)\le\Lip(F)$ because left
translation by central elements is an isometry of the right-invariant metric.
Averaging the expansion, $\tilde F=\sum_{\xi|_{H_0}=0}F_\xi+\tilde E$ with
$|\tilde E|\le\gamma/100$. Every $\xi$ with $\xi|_{H_0}\ne0$ is nonzero and
inactive, so, using $\E_{\mathcal P}|U_{\mathcal P}-2|\le2+3/2$,
\[
 \big|\E_{\mathcal P}(U_{\mathcal P}-2)(F-\tilde F)(g\Gamma)\big|\le
 \frac{\gamma}{100}+2\Big(2+\frac32\Big)\frac{\gamma}{100}=\frac{8\gamma}{100}.
\]
Replacing $U_{\mathcal P}$ by $\cC_0$ now, before any subdivision, costs at
most $e^{-2T_0}\le\gamma/100$ by Lemma~\ref{AP:P:lem:medium}(2), since
$\gamma\ge\gamma_04^{-3}=e^{-w^{b_0}}/64$ and $b_0\le a_0/2$, so
\begin{equation}\label{AP:P:eq:afteravg}
       \E_{\mathcal P}(\cC_0-2)\tilde F(g(y)\Gamma)\ge0.9\gamma .
\end{equation}

\emph{Characters for each active frequency.} Let $\xi$ be active. By
Lemma~\ref{AP:P:lem:medium}(2), $U_{\mathcal P}-2$ is a combination of at most
$e^{3T_0^2}+1$ indicators of classes $y\equiv y_e\pmod e$, $e\le e^{3T_0^2}$,
with coefficients at most $2T_0$. Pigeonholing, one class satisfies
$|\E_{y\in\mathcal Y}F_\xi(g(y)\Gamma)|\ge\delta':=\gamma e^{-4T_0^2}/(400
(1+J'')T_0)$, where $\mathcal Y=\{c'+ey'':y''\in[L_e]\}$ is that class in
$[L_{\mathcal P}]$, written with $-e<c'\le0$ and $L_e\ge L_{\mathcal P}/2e$.
The case of the constant term is the case $e=1$. Apply
Theorem~\ref{AP:P:thm:leng} to $y''\mapsto g(c'+ey'')$ on $[L_e]$. The first
alternative is impossible because $\log L_e\ge18u$ while all bounds are
$e^{\mathrm{poly}}$ with $\mathrm{poly}=O(w^{1/4})$. We obtain horizontal
characters $\eta$ with $\|\eta\circ g(c'+e\,\cdot)\|_{C^\infty[L_e]}\le
e^{\mathrm{poly}}$ and with $\xi$ vanishing on all $s$-fold commutators of
elements of $\bigcap\ker\eta$. By Lemma~\ref{AP:P:lem:extrap} with $b=e$ and
$K=2$, the integer multiples $6e^3\eta$, which have the same kernels, satisfy
$\|6e^3\eta\circ g\|_{C^\infty[L_{\mathcal P}]}\le e^{\mathrm{poly}}$.

\emph{One subgroup.} Let $\chi_1,\ldots,\chi_r$ be a maximal linearly
independent subfamily of all these characters, over all active $\xi$, and
$G'=\bigcap_l\ker\chi_l$. Then $G'$ is contained in the common kernel attached
to each active $\xi$, so $\xi$ vanishes on the subgroup $G'_{(s)}$ generated
by $s$-fold commutators of $G'$. This subgroup is connected, so the lift
$\tilde\xi$ vanishes on its logarithm, and $G'_{(s)}\subseteq H_0$. If there
are no active frequencies take $G'=G$, for which $G_{(s)}=H_0$.

\emph{Factorization and subdivision.} If there are active frequencies, apply
Lemma~\ref{AP:P:lem:factor} to $g$ on $[L_{\mathcal P}]$; its condition
$L_{\mathcal P}>K_1B_0$ holds because $\log L_{\mathcal P}\ge18u$. This
gives $g=\eps g_1\gamma'$ with $g_1\in\operatorname{poly}(\Z,G'_\bullet)$,
$\gamma'\Gamma$ periodic of period $q'\le e^{\mathrm{poly}}$, and
$d(\eps(y),\eps(y'))\le K_\eps|y-y'|/L_{\mathcal P}$ with $K_\eps\le
e^{\mathrm{poly}}$. If there are none take $\eps=\gamma'=\id$, $g_1=g$ and
$q'=1$. Put $L''=\fl{\gamma L_{\mathcal P}/(200q'K_\eps(1+\Lip\tilde F))}$
and divide each class $y\equiv y_1\pmod{q'}$ of $[L_{\mathcal P}]$ into
consecutive blocks with between $L''$ and $2L''$ elements. For $y$ in a block
with first element $y_b$ we have $\gamma'(y)\Gamma=\gamma'(y_b)\Gamma$ and,
by right invariance,
\[
 |\tilde F(g(y)\Gamma)-\tilde F(\eps(y_b)g_1(y)\gamma'(y_b)\Gamma)|\le
 \Lip(\tilde F)\,d(\eps(y),\eps(y_b))\le\gamma/100 .
\]

\emph{The new nilsequence.} Write $\gamma'(y_b)=b'[\gamma'(y_b)]$ with
$b'=\{\gamma'(y_b)\}$. Periodicity alone does not control $b'$, so we track
denominators. In the proof of Lemma~\ref{AP:P:lem:factor},
$\gamma'(y_b)=\prod_i\exp(\binom{y_b}iY_i^{\mathrm{rat}})$ with coordinates of
$Y_i^{\mathrm{rat}}$ in $q^{-1}\Z$. By \eqref{AP:P:eq:bch}, $\log\gamma'(y_b)$ has
coordinates in $(2q^2D_M)^{-1}\Z$, with arbitrarily large numerators. By
Fact~\ref{AP:P:fact:nil}(4) the second-kind coordinates of $\gamma'(y_b)$, and then
those of $b'=\gamma'(y_b)[\gamma'(y_b)]^{-1}$, whose second factor has integral
coordinates, are values of polynomials with rational coefficients of height
$M^{O(d^{O(1)})}$ at such points. Hence they lie in $Q^{-1}\Z$ for some
$Q=e^{\mathrm{poly}}$. As $|\psi(b')|\le\frac12$, the coordinates of $b'$ are
rationals of height at most $Q$. Moreover $\eps(y_b)$ has coordinates of size
$e^{\mathrm{poly}}$ by Lemma~\ref{AP:P:lem:factor}(1) and Fact~\ref{AP:P:fact:nil}(1).
Then
\[
 \tilde F(\eps(y_b)g_1(y)\gamma'(y_b)\Gamma)=F'(g_2(y)\Gamma),\qquad
 F'=\tilde F(\eps(y_b)b'\,\cdot),\quad g_2=b'^{-1}g_1b',
\]
and $g_2$ takes values in $K'=b'^{-1}G'b'$, a rational subgroup of height
$e^{\mathrm{poly}}$. Since $H_0$ is central, $F'$ is invariant under
$K'\cap H_0$, and $K'_{(s)}=b'^{-1}G'_{(s)}b'\subseteq H_0$. Hence $F'$
descends to the nilmanifold $(K'/(K'\cap H_0))/\pi(K'\cap\Gamma)$, whose
step is at most $s-1$, and $g_2$ restricted to the block, in its own
coordinate, is a polynomial sequence there. By Fact~\ref{AP:P:fact:nil}(1),(4)
this nilmanifold has dimension at most $d$ and complexity $e^{\mathrm{poly}}$,
and the descended readout has Lipschitz norm $e^{\mathrm{poly}}$. Each block
is a progression $\{a+q(y_1+q'(y_0+y''')):y'''\in[\ell']\}$ with step
$qq'$ and $\ell'\ge L''$, so its cost is at most $(T_0+K)^{C}$.

\emph{Choosing a block.} By \eqref{AP:P:eq:afteravg}, averaging over blocks with
weights proportional to their sizes, and using on each block
$\E|\cC_0-2|\le2+3/2$ from Lemma~\ref{AP:P:lem:medium}(1), some block
$\mathcal P'$ satisfies
$\E_{\mathcal P'}(\cC_0-2)\Psi_{\mathcal P'}\ge0.9\gamma-0.035\gamma\ge
\gamma/4$, where $\Psi_{\mathcal P'}$ is the new nilsequence. This is the next
pair, with $\gamma_{j+1}=\gamma/4$.
\end{proof}

\begin{corollary}\label{AP:P:cor:C}
Let $b_0=a_0/(8\Cdir)$ and let $I$ be a good window. For every
$\Psi$ as in Proposition~\ref{AP:P:prop:B} with $I$ in place of the interval,
$\E_{n\in I}(\nu_0(n)-2)\Psi(n)\le5e^{-w^{b_0}}$.
\end{corollary}

\begin{proof}
Write $\nu_0-2=(\nu_0-\cC_0)+(\cC_0-2)$. The second part is at most
$e^{-w^{b_0}}$ by Proposition~\ref{AP:P:prop:B}. For the first, apply
Proposition~\ref{AP:P:prop:direct} to $h=(\nu_0-\cC_0)\one_I$ with
$\tau=e^{-w^{b_0}}$, $d\le w^{b_0}$ and $M=e^{w^{b_0}}$. By (G3), (G4) and
Lemma~\ref{AP:P:lem:medium}(1) with $q=1$, it is at most
$\tau(2+\frac32)+\exp((4w^{b_0})^{\Cdir})e^{-w^{a_0}/100}\le4e^{-w^{b_0}}$,
because $(4w^{b_0})^{\Cdir}=4^{\Cdir}w^{a_0/8}$.
\end{proof}

\subsection{The local dense model}
We now build the model on a good window by an energy increment. Here the
polynomial correlation of Corollary~\ref{AP:P:cor:sparse} is essential: the number
of increments is a power of $w$, so the final test has dimension
$w^{O(b_1)}$, within the budget $w^{b_0}$ of Corollary~\ref{AP:P:cor:C}.

\begin{proposition}\label{AP:P:prop:dm}
Let $I$ be a good window and $f:I\to[0,\infty)$ with $f\le\nu_0$ on $I$. There
is $g:I\to[0,2]$ with $\|f-g\|_{U^4[I]}\le\eps_0:=w^{-b_1}$.
\end{proposition}

\begin{proof}
Let $\mathsf P(t)=\min(2,\max(0,t))$ and $\Phi(t)=\int_0^t\mathsf P$. Then
$\Phi'=\mathsf P$ is $1$-Lipschitz, $\Phi=0$ on $(-\infty,0]$ and
$\Phi(t)\ge2t-2$ for $t\ge0$. Start with $h_0=0$ and, while
$\|f-\mathsf P(h_l)\|_{U^4[I]}>\eps_0$, apply Corollary~\ref{AP:P:cor:sparse} to
$f$, $g=\mathsf P(h_l)$ and $\nu=\nu_0$. Its hypotheses hold by (G1), (G2)
and $b_1\Dinv\le1/128$, and it gives $\psi_l:I\to[-1,1]$ with
$\E_I(f-\mathsf P(h_l))\psi_l\ge\rho:=(\eps_0/30)^{\Cinv}\ge w^{-2\Cinv b_1}$.
Put $h_{l+1}=h_l+\rho\psi_l$ and $\mathcal Q(h)=\E_I(fh-\Phi(h))$. Since
$\Phi(t+s)-\Phi(t)\le\mathsf P(t)s+s^2/2$,
\[
 \mathcal Q(h_{l+1})-\mathcal Q(h_l)\ge\rho\E_I(f-\mathsf P(h_l))\psi_l
 -\rho^2/2\ge\rho^2/2 .
\]
On the other hand $fh-\Phi(h)\le(f-2)h_++2$ pointwise, because $f\ge0$, so
$\mathcal Q(h)\le2+\E_I(\nu_0-2)(h)_+$. For $l\le l_*=\cl{10/\rho^2}$ we have
$|h_l|\le11/\rho$, and $\Psi_l=(h_l)_+/(12/\rho)$ takes values in $[0,1]$. It
is $\tilde F(\tilde g(n)\tilde\Gamma)$ on the product of the nilmanifolds of
$\psi_0,\ldots,\psi_{l-1}$, with $\tilde F=(\rho/12)(\rho\sum_{l'}F_{l'})_+$ and
the product of the linear orbits. Since $1+\log(30/\eps_0)\le2b_1\log w$, by
Corollary~\ref{AP:P:cor:sparse} and Fact~\ref{AP:P:fact:nil}(3) its dimension is at most
$l_*\Cinv(2b_1\log w)^{\Cinv}\le w^{5\Cinv b_1}\le w^{b_0}$, its complexity is
at most $2$, and its readout has Lipschitz norm at most
$e^{\Cinv(2b_1\log w)^{\Cinv}}\le e^{w^{b_0}}$, as $b_1\le b_0/(8\Cinv)$.
Corollary~\ref{AP:P:cor:C} gives $\mathcal Q(h_l)\le2+(12/\rho)5e^{-w^{b_0}}\le3$.
Since $\mathcal Q(h_0)=0$, the process must stop before $l_*$ steps, at some
$h_l$ with $\|f-\mathsf P(h_l)\|_{U^4[I]}\le\eps_0$.
\end{proof}

\subsection{From windows to the narrow dual norm}
For $i\in[5]$, a function $b$ on $[D]$ and functions $F_j$ on $C_N$, put
\[
 D_i^{b}((F_j)_{j\ne i})(n)=\E_{d\in[D]}b(d)\prod_{j\in[5]\setminus\{i\}}
 F_j(n+(j-i)d),
\]
and write $D_i$ when $b\equiv1$. With $\langle F,G\rangle=\E_{n\in C_N}F(n)G(n)$,
the narrow dual norm of Shao \cite[\S2.1]{AP:P:Sh} is
$\Dn{h}=\sup|\langle h,D_i((u_j)_{j\ne i})\rangle|$ over functions $u_j$
bounded by one. The progression count is
$\Lam(f_1,\ldots,f_5)=\E_n\E_{d\in[D]}\prod_jf_j(n+(j-1)d)
=\langle f_i,D_i((f_j)_{j\ne i})\rangle$.

\begin{proposition}\label{AP:P:prop:dualnorm}
There is $x_0\in C_N$, depending only on $\nu_0$, with the following
property. Let $I_l=x_0+lH+[H]$ for $0\le l<\fl{N/H}$, and let $\mathcal G$ be
the set of good windows among them. For $f:C_N\to[0,\infty)$ with $f\le\nu_0$
let $g=g(f)$ equal the model of Proposition~\ref{AP:P:prop:dm} for $f|_I$ on each
$I\in\mathcal G$ and $0$ elsewhere. Then $0\le g\le2$ and, for every $i\in[5]$,
\[
               \Dn{f-g}\ll w^{-2\gamma},\qquad |\E(f-g)|\ll w^{-2\gamma}.
\]
\end{proposition}

\begin{proof}
\emph{Choice of $x_0$.} For fixed $n$ and uniform $x_0$, the window
containing $n$ starts at a given $z$ with $n\in z+[H]$ with probability at
most $1/H$, and $n$ lies outside all windows with probability at most $H/N$.
So the expected mass $N^{-1}\sum\nu_0(n)$ over $n$ outside good windows is at
most $(H/N)\E\nu_0+\E_z\one[z+[H]\text{ not good}]\E_{z+[H]}\nu_0$, which is
$O(w^{-3/8})$ by Proposition~\ref{AP:P:prop:windows} and the Cauchy--Schwarz
inequality. Fix $x_0$ with lost mass $O(w^{-3/8})$.

\emph{One window.} Fix $i$, functions $u_j$ bounded by one, and
$I\in\mathcal G$. Let $r=\fl{Dw^{-b_1/4}}$ and
$\phi=\one_{[D]}*\mu_r$, with $\mu_r$ the uniform probability on $[-r,r]$.
Since $|\one_{[D]}-\phi|\le1$ is supported on $4r+2$ points and
$\E_I|f-g|\le\E_I\nu_0+2\le4$, replacing $\one_{[D]}$ by $\phi$ in
$\E_{n\in I}(f-g)(n)D_i((u_j))(n)$ costs $O(w^{-b_1/4})$. For $n\in I$ and
$d\in\supp\phi\subseteq[1-r,D+r]$ the points $n+(j-i)d$ lie in an interval
$I^+\supseteq I$ of length at most $2H$. Let $P$ be a prime in $[8H,16H]$ and
identify $I^+$ with its image in $C_P$. Put $F_*=(f-g)\one_I$ and let
$\tilde u_j$ be $u_j$ on $I^+$ and $0$ elsewhere. Then
\[
 \E_{n\in I}(f-g)(n)\frac1D\sum_d\phi(d)\prod_{j\ne i}u_j(n+(j-i)d)=
 \frac{P^2}{HD}\E_{x,d\in C_P}F_*(x)\phi(d)\prod_{j\ne i}\tilde u_j(x+(j-i)d).
\]
Expand $\phi(d)=\sum_\xi\hat\phi(\xi)e(\xi d/P)$. Bounding the two factors of
$\hat\phi$ by the geometric series bounds,
$\sum_\xi|\hat\phi(\xi)|\ll1+\log(D/r)\ll\log w$. For each $\xi$, choose
$j_1\ne j_2$ in $[5]\setminus\{i\}$; then $d=(j_1-j_2)^{-1}((x+(j_1-i)d)-
(x+(j_2-i)d))$ in $C_P$, so $e(\xi d/P)$ is absorbed into $\tilde u_{j_1}$ and
$\tilde u_{j_2}$. Lemma~\ref{AP:P:lem:gvn}(2) bounds each term by
$\|F_*\|_{U^4(C_P)}\le\|f-g\|_{U^4[I]}\le w^{-b_1}$, using
Lemma~\ref{AP:P:lem:lift}. Since $P^2/(HD)\le512w^{b_1/4}$, the window contributes
$O(w^{-b_1/4}+w^{b_1/4}\log w\cdot w^{-b_1})=O(w^{-b_1/4})$.

\emph{Summation.} Off the good windows $g=0$ and $|fD_i(u)|\le\nu_0$, so
$|\langle f-g,D_i(u)\rangle|\le O(w^{-3/8})+\sum_{I\in\mathcal G}(H/N)
O(w^{-b_1/4})=O(w^{-b_1/4})$, and $b_1/4=2\gamma$. Taking all $u_j=1$ gives the
bound for the mean.
\end{proof}
\section{The kernel estimate with difference weights}\label{AP:P:sec:kernel}

This section proves the estimate that drives both transference inductions:
the medium-prime part of $\nu_1$ can be removed from a product of two dual
functions, even when the dual functions carry arbitrary bounded weights on the
difference variables. For constant weights this is Shao's estimate
\cite[Proposition~2.3(2)]{AP:P:Sh} in our normalization, with $\nu-1$ replaced by
$\nu_1-\cC_1$ and with explicit dependence on $m$. The weights are carried
through Shao's argument as a multiplier that depends only on the short shift
variables and the differences, never on the base point $n$. After the
Cauchy--Schwarz steps it enters the operator kernel, not the vertex weights,
and in the trace we average over $n$ first. No linear form is added, so the
collision exponent stays $20(1+4/m)$.

\begin{proposition}\label{AP:P:prop:kernel}
Let $i\in[5]$, let $t_0,t_1:[D]\to[-1,1]$, and for $j\in[5]\setminus\{i\}$ and
$\tau\in\{0,1\}$ let $f^{(\tau)}_j:C_N\to\R$ satisfy $|f^{(\tau)}_j|\le\nu_1+1$. Then
\[
 \Big|\E_n(\nu_1-\cC_1)(n)\,D_i^{t_0}\big((f^{(0)}_j)_{j\ne i}\big)(n)\,
 D_i^{t_1}\big((f^{(1)}_j)_{j\ne i}\big)(n)\Big|\le e^{-w^a/(50m)} .
\]
\end{proposition}

Throughout the proof, $\nu_+=\nu_1+1$ bounds the partners and $\nup=\nu_1+\cC_1+1$
bounds every factor in absolute value. Fix two distinct indices
$j_1=j_1(i)$, $j_2=j_2(i)$ in $[5]\setminus\{i\}$, as Shao's $a$ and $b$, and
let $E=[5]\setminus\{i,j_1,j_2\}$, so $|E|=2$. For $d=(d_0,d_1)$ and
$s=(s_l)_{l\ne i}$ put $\sigma(s)=\sum_{l\ne i}s_l$ and
\[
 \psi^{(\tau)}_l(d,s)=(l-i)d_\tau+\sum_{l'\ne i}(l-l')s_{l'}\qquad(l\in[5]),
\]
which does not depend on $s_l$, and for $l=i$ not on $d$. We write
$\psi_i(s)$ for the latter.

\subsection{Short shifts}
Let $I$ be the average in the proposition and $\tilde t_\tau=t_\tau\one_{[D]}$
on $\Z$.

\begin{lemma}\label{AP:P:lem:shift}
With $B(d,s)=\tilde t_0(d_0+\sigma(s))\tilde t_1(d_1+\sigma(s))$,
\[
 I=\E_{n\in C_N,\,d\in[D]^2,\,s\in[S]^4}B(d,s)(\nu_1-\cC_1)(n+\psi_i(s))
 \prod_{l\ne i,\,\tau}f^{(\tau)}_l\big(n+\psi^{(\tau)}_l(d,s)\big)+O(S/D).
\]
\end{lemma}

\begin{proof}
For each $s\in[S]^4$, substituting $n\mapsto n+\psi_i(s)$ and
$d_\tau\mapsto d_\tau+\sigma(s)$ rewrites $I$ exactly as the same expression
with $d$ ranging over all $d\in\Z^2$ with $d_\tau+\sigma(s)\in[D]$, which is
where $B\ne0$, and with the normalization $D^{-2}$. Indeed
$n+(l-i)d_\tau$ becomes $n+\psi^{(\tau)}_l(d,s)$. The terms with
$d\in[D]^2$ but $d_\tau+\sigma(s)\notin[D]$ vanish because $\tilde t_\tau$ does.
The remaining discrepancy consists of $d$ with some $d_\tau\in[1-4S,0]$. Bound
all factors by $\nup$ and $|B|\le1$. These $d$ lie in two boxes with sides of
length at least $S$, and the system of the nine forms $\psi_i(s)$ and
$\psi_l^{(\tau)}(d,s)$ has collision exponent $8$ by
Lemma~\ref{AP:P:lem:exponents}(5). Lemma~\ref{AP:P:lem:fixedsys} shows that the
average of the bound over each box is $O(1)$, and the boxes have relative
measure $O(S/D)$.
\end{proof}

\subsection{Cauchy--Schwarz with multipliers}
For $E'\subseteq E$ we use the variables $n\in C_N$, $d\in[D]^2$,
$s_l^{(0)},s_l^{(1)}\in[S]$ for $l\in E'$ and $s_l\in[S]$ for
$l\notin E'\cup\{i\}$. For $\omega\in\{0,1\}^{E'}$ let $s^{(\omega)}$ have
entries $s_l^{(\omega_l)}$ for $l\in E'$ and $s_l$ otherwise, and write
$\psi_l^{(\tau,\omega)}=\psi_l^{(\tau)}(d,s^{(\omega)})$ and
$\psi_i^{(\omega)}=\psi_i(s^{(\omega)})$. Define
$B_{E'}=\prod_{\omega\in\{0,1\}^{E'}}B(d,s^{(\omega)})$ and
\[
 J_{E'}=\E\,B_{E'}\prod_{\omega}(\nu_1-\cC_1)(n+\psi_i^{(\omega)})
 \prod_{\substack{l\in E',\,\tau\\ \omega\in\{0,1\}^{E'\setminus\{l\}}}}
 \nu_+(n+\psi_l^{(\tau,\omega)})
 \prod_{\substack{l\notin E'\cup\{i\},\,\tau\\ \omega\in\{0,1\}^{E'}}}
 f_l^{(\tau)}(n+\psi_l^{(\tau,\omega)}),
\]
where for $l\in E'$ the form $\psi_l^{(\tau,\omega)}$ does not depend on
$\omega_l$, so we index it by $\omega\in\{0,1\}^{E'\setminus\{l\}}$. The
multiplier $B_{E'}$ takes values in $[-1,1]$ and does not depend on $n$.
Lemma~\ref{AP:P:lem:shift} says $I=J_\emptyset+O(S/D)$.

\begin{lemma}\label{AP:P:lem:cs}
For $E'\subsetneq E$ and $\ell\in E\setminus E'$, $J_{E'}^2\ll J_{E'\cup\{\ell\}}$,
and $J_{E'\cup\{\ell\}}\ge0$. Consequently $|I|^4\ll J_E+O(S/D)^4$.
\end{lemma}

\begin{proof}
The factors $f_\ell^{(\tau)}(n+\psi_\ell^{(\tau,\omega)})$ do not depend on
$s_\ell$, while $B_{E'}$ and the other factors may. Write $J_{E'}$ as an
average of $\prod_{\tau,\omega}f_\ell^{(\tau)}(n+\psi_\ell^{(\tau,\omega)})$
times $\E_{s_\ell}(\cdots)$, bound the first product by
$\prod_{\tau,\omega}\nu_+(n+\psi^{(\tau,\omega)}_\ell)$ and apply the
Cauchy--Schwarz inequality. The first factor is the average of
$\prod_{\tau,\omega}\nu_+(n+\psi_\ell^{(\tau,\omega)})$, a system of at most
eight distinct forms in independent variables, hence $O(1)$ by
Lemmas~\ref{AP:P:lem:exponents}(5) and \ref{AP:P:lem:fixedsys}. The second factor is
the average of $\prod_{\tau,\omega}\nu_+(n+\psi_\ell^{(\tau,\omega)})$ times
$|\E_{s_\ell}(\cdots)|^2$. Expanding the square with two copies
$s_\ell^{(0)},s_\ell^{(1)}$ gives exactly $J_{E'\cup\{\ell\}}$, the two copies of
the multiplier multiplying to $B_{E'\cup\{\ell\}}$. It is nonnegative as an
average of nonnegative weights times a square. Iterating twice from
$J_\emptyset$ gives the consequence.
\end{proof}

From now on $E'=E$ and we use Shao's notation \cite[\S3]{AP:P:Sh}:
$\theta=(d_0,d_1,(s^{(0)}_l,s^{(1)}_l)_{l\in E})$, and we write $x=s_{j_1}$ and
$y=s_{j_2}$ for Shao's $u$ and $v$, to avoid a clash with $u=\log\log X$. The
forms appearing in $J_E$ are precisely Shao's system $\Ps$ of
$(k+2)2^{k-3}=28$ forms \cite[(3.1)]{AP:P:Sh}, written $\psi(\theta,x,y)$. Let
$\Th$ be the set of $\theta$ for which these are distinct as linear forms in
$(x,y)$ \cite[\S3]{AP:P:Sh}. Its complement is a finite union of proper
hyperplanes in the $\theta$ variables.

\begin{lemma}\label{AP:P:lem:outside}
$\E_{n,\theta,x,y}\one[\theta\notin\Th]\prod_{\psi\in\Ps}\nup(n+\psi(\theta,x,y))
\ll e^{-50u/m}$.
\end{lemma}

\begin{proof}
The form $\psi_l^{(\tau,\omega)}$ has coefficients $(l-j_1,l-j_2)$ in
$(x,y)$, and so does $\psi_i^{(\omega)}$ with $l=i$; hence forms attached to
different positions $l$ differ there. So if $\theta\notin\Th$, two distinct
forms of $\Ps$ attached to the same position have equal $\theta$-parts, and
then they take equal values for all $(x,y)$. Hence the event $\theta\notin\Th$ is contained in the event that
the $28$ values $\psi(\theta,x,y)$ are not pairwise distinct, which is a
sub-event of the unrestricted coincidences of $\Ps$. By
Lemma~\ref{AP:P:lem:fixedsys} with collision exponent $20$ from
Lemma~\ref{AP:P:lem:exponents}(3), that part of the average is $O(e^{-50u/m})$;
note that $S\ge(\log X)^{20}e^{100u/m}$ by \eqref{AP:P:eq:p2} and that all values
are at most $e^{u^2}$. The bound $O(S^{-1})$ is not available here: the event
$s_l^{(0)}=s_l^{(1)}$ has probability $S^{-1}$ and forces two root factors to
coincide, contributing at least a constant times $c_1/S$.
\end{proof}

\subsection{The operator and its trace}
For fixed $n$ and $\theta$ put
\[
 \alpha(y)=\prod_{\tau,\omega}\nu_+(n+\psi_{j_1}^{(\tau,\omega)}(\theta,y)),\qquad
 \beta(x)=\prod_{\tau,\omega}\nu_+(n+\psi_{j_2}^{(\tau,\omega)}(\theta,x)),
\]
\[
 K(y,x)=B_E(\theta,x,y)\prod_\omega(\nu_1-\cC_1)(n+\psi_i^{(\omega)})
 \prod_{l\in E,\tau,\omega}\nu_+(n+\psi_l^{(\tau,\omega)}),
\]
where the forms $\psi_{j_1}$ do not involve $x$ and the forms $\psi_{j_2}$ do not
involve $y$. With $A(y)$ and $B'(x)$ the products of the partners
$f_{j_1}^{(\tau)}$ and $f_{j_2}^{(\tau)}$, so that $|A|\le\alpha$ and
$|B'|\le\beta$,
\[
 J_E=\E_{n,\theta}\,\mathcal J_{n,\theta},\qquad
 \mathcal J_{n,\theta}=\E_{x,y\in[S]}K(y,x)A(y)B'(x).
\]
The multiplier $B_E$ sits in the kernel $K$ and not in the vertex weights
$\alpha,\beta$. Let $T$ be the $S\times S$ matrix with entries
$T(y,x)=S^{-1}\sqrt{\alpha(y)\beta(x)}K(y,x)$. Then
$|\mathcal J_{n,\theta}|\le\|T\|_{op}(\E_y\alpha)^{1/2}(\E_x\beta)^{1/2}$ by
the Cauchy--Schwarz inequality.

\begin{lemma}\label{AP:P:lem:trace}
$\E_{n,\theta}\one[\theta\in\Th]\operatorname{tr}((TT^*)^m)\le e^{-w^a/5}$.
\end{lemma}

\begin{proof}
Expanding the trace with $y_{m+1}=y_1$,
\[
 \E_{n,\theta}\one_{\Th}\operatorname{tr}((TT^*)^m)=
 \E_{\theta,x,y}\one_{\Th}(\theta)\,\mathfrak B(\theta,x,y)\,
 \E_n\prod_{\psi\in\Lm}\phi_\psi(n+\psi(\theta,x,y)),
\]
where $x,y\in[S]^m$,
$\mathfrak B=\prod_{h=1}^{m}B_E(\theta,x_h,y_h)B_E(\theta,x_h,y_{h+1})\in[-1,1]$
does not depend on $n$, the forms are exactly Shao's system $\Lm$ of
$mk2^{k-2}=40m$ forms \cite[(3.2)]{AP:P:Sh}, none added and none repeated, and
$\phi_\psi=\nu_1-\cC_1$ at the $8m$ forms coming from the roots and
$\phi_\psi=\nu_+$ at the others.

\emph{Distinct values.} Fix $(\theta,x,y)$ such that the $40m$ values
$\psi(\theta,x,y)$ are distinct, and average over $n$ first. Expand every
$\nu_+=\nu_1+1$ and every root factor $\nu_1-\cC_1$. Each resulting term is a
product over distinct shifts of $\nu_1$, $\cC_1$ or $1$, and by
Corollary~\ref{AP:P:cor:moments}(3) it equals $\cS_1(h_J)+O(e^{-w^a/4})$, where
$J$ is the set of positions carrying $\nu_1$ or $\cC_1$. Every root position
belongs to $J$ whichever of $\nu_1$ and $\cC_1$ it carries, so for each choice
at the partner positions the $2^{8m}$ signed terms from the roots have equal
main terms and these cancel. Hence the $n$-average is at most
$4^{40m}e^{-w^a/4}$ in absolute value, pointwise in $(\theta,x,y)$. Only now
do we take absolute values and multiply by $|\mathfrak B|\le1$.

\emph{Collisions.} Bound all factors by $\nup$. For $\theta\in\Th$ the
coincidence pattern $\pi$ of the values satisfies $\Pi(\pi)\not\subseteq
\Th^c$, so by Lemma~\ref{AP:P:lem:exponents}(4) the number of coincidences is at
most $20(1+4/m)\dim U_\pi$. Lemma~\ref{AP:P:lem:pivot} and
Corollary~\ref{AP:P:cor:moments}(4) bound the contribution of $\pi$ by
$S^{-\dim U_\pi}(\log N)^{20(1+4/m)\dim U_\pi}e^{O(mw^a)}$. By \eqref{AP:P:eq:p2},
\[
 \log S-20(1+4/m)\log\log N\ge 20u+\frac{200u}m-w^a-1-20u-\frac{80u}m\ge
 \frac{100u}m,
\]
using $mw^a\le u^{1/2}$. There are at most $(40m)^{40m}$ patterns, and
$m\log m+mw^a=o(u/m)$, so collisions contribute at most $e^{-50u/m}$.
Adding, the trace average is at most $4^{40m}e^{-w^a/4}+e^{-50u/m}\le
e^{-w^a/5}$, because $m=o(w^a)$ and $w^a=o(u/m)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{AP:P:prop:kernel}]
By Lemma~\ref{AP:P:lem:outside}, $J_E=\E_{n,\theta}\one_{\Th}\mathcal J_{n,\theta}
+O(e^{-50u/m})$. By the Cauchy--Schwarz inequality over $(n,\theta)$,
\[
 \big|\E_{n,\theta}\one_{\Th}\mathcal J_{n,\theta}\big|^2\le
 \E_{n,\theta}\one_{\Th}\|T\|_{op}^2\cdot\E_{n,\theta,x,y}\alpha(y)\beta(x).
\]
The second factor is $O(1)$ by Lemma~\ref{AP:P:lem:fixedsys}, as the forms are the
sixteen forms of $\Ps$ attached to $j_1,j_2$. By H\"older's inequality and
$\|T\|_{op}^{2m}\le\operatorname{tr}((TT^*)^m)$, the first factor is at most
$(\E\one_{\Th}\operatorname{tr}((TT^*)^m))^{1/m}\le e^{-w^a/(5m)}$ by
Lemma~\ref{AP:P:lem:trace}. The constant from the second factor is raised only to
the power one, before the $2m$-th root is taken. Hence $J_E\ll
e^{-w^a/(10m)}+e^{-50u/m}\ll e^{-w^a/(10m)}$, as $w^a=o(u/m)$, and
Lemma~\ref{AP:P:lem:cs} gives $|I|\ll e^{-w^a/(40m)}+(S/D)\le e^{-w^a/(50m)}$.
\end{proof}
\section{Transference}\label{AP:P:sec:transfer}

Let $\mathcal F$ be the class of functions $f:C_N\to[0,\infty)$ with $f\le\nu_0$
and $f\le m\nu_1$. By Lemma~\ref{AP:P:lem:majorant} the prime functions
\eqref{AP:P:eq:f} lie in $\mathcal F$. We do not claim the comparisons below for
functions dominated by only one of $\nu_0$ and $m\nu_1$: the first bound
controls dual functions and supplies the model, the second supplies the
kernel estimate. This section compares unweighted counts of functions in
$\mathcal F$ with those of their models (Proposition~\ref{AP:P:prop:unweighted}),
proves a lower bound for counts of bounded dense functions
(Lemma~\ref{AP:P:lem:dense}), and compares counts weighted by a Gowers-uniform
difference weight with unweighted counts (Proposition~\ref{AP:P:prop:weighted}).

\subsection{Moments of dual majorants}

\begin{lemma}\label{AP:P:lem:dualmom}
Let $i\in[5]$ and $M_j\in\{\nu_0,1\}$ for $j\ne i$, and let $t:[D]\to\R$ with
$\E|t|\le3$ and $\|t\|_\infty\le T_t\le(\log X)$. Put $G=D_i((M_j))$ and
$G^{t}=D_i^{|t|}((M_j))$. Then $\E(G-1)^2\ll1/w$ and $\E(G^{t})^3\ll1$.
\end{lemma}

\begin{proof}
Let $\mathcal K=\{j-i:M_j=\nu_0\}$, a set of at most four distinct nonzero
integers. By Corollary~\ref{AP:P:cor:moments}(1), for $d\in[D]$ we have
$\E_n\prod_{c\in\mathcal K}\nu_0(n+cd)=\cS_0(cd:c\in\mathcal K)+
O(e^{-w^{a_0}/3})$, and Lemma~\ref{AP:P:lem:ss} on the box $[D]$ gives
$\E G=1+O(1/w)$. For $\E G^2$ the shifts are $cd_\tau$ with $\tau\in\{0,1\}$.
Distinct values give $1+O(1/w)$ in the same way on the box $[D]^2$, and
coincidences contribute $O(e^{-50u/m})$ by Lemmas~\ref{AP:P:lem:exponents}(2) and
\ref{AP:P:lem:fixedsys}. Hence $\E(G-1)^2=\E G^2-2\E G+1\ll1/w$. For the third
moment the shifts are $cd_\kappa$ with $\kappa\in\{1,2,3\}$. Where they are
distinct the $n$-average is $O(1)$, and the weight averages to at most
$(\E|t|)^3\le27$. A coincidence pattern of rank $\rho\ge1$ has density at most
$D^{-\rho}$ in $[D]^3$, weight at most $T_t^3$, and by
Lemma~\ref{AP:P:lem:exponents}(2) and Corollary~\ref{AP:P:cor:moments}(2) average at
most $(\log N)^{4\rho}w^{O(1)}$. So coincidences contribute
$O(D^{-1}(\log X)^{7}w^{O(1)})=o(1)$.
\end{proof}

\subsection{Unweighted counts}

\begin{proposition}\label{AP:P:prop:unweighted}
For $f\in\mathcal F$ let $g(f)$ be the function of
Proposition~\ref{AP:P:prop:dualnorm}. For all $f_1,\ldots,f_5\in\mathcal F$,
\[
  \big|\Lam(f_1,\ldots,f_5)-\Lam(g(f_1),\ldots,g(f_5))\big|\ll w^{-\gamma/16}.
\]
\end{proposition}

\begin{proof}
We follow \cite[\S6.2]{AP:P:Sh}, which goes back to \cite{AP:P:CFZ}. Consider
configurations in which each position $i\in[5]$ carries a pair
$(h_i,\tilde h_i)$ of one of two types: either $h_i=\tilde h_i$ is an
arbitrary function $C_N\to[0,1]$, or $h_i=f/2$ and $\tilde h_i=g(f)/2$ for some
$f\in\mathcal F$, which we call a sparse position. Let $\mathcal E_j$ be the
supremum of $|\Lam(h_1,\ldots,h_5)-\Lam(\tilde h_1,\ldots,\tilde h_5)|$ over
configurations with at most $j$ sparse positions. Then $\mathcal E_0=0$, and
the proposition asserts $32\mathcal E_5\ll w^{-\gamma/16}$.

Fix a configuration with $j\ge1$ sparse positions and a sparse position $i$,
with $h_i=f/2$. With $F=D_i((h_l)_{l\ne i})$ and
$\tilde F=D_i((\tilde h_l)_{l\ne i})$,
\[
 \Lam(h)-\Lam(\tilde h)=\langle h_i,F-\tilde F\rangle+
 \langle h_i-\tilde h_i,\tilde F\rangle .
\]
The second term is at most $\frac12\Dn{f-g(f)}\ll w^{-2\gamma}$ by
Proposition~\ref{AP:P:prop:dualnorm}, since $\tilde F$ is a dual function of
functions with values in $[0,1]$. For the first, $h_i\le m\nu_1$ and
$\E h_i\le\E\nu_0\le2$, so
\[
 |\langle h_i,F-\tilde F\rangle|^2\le2m\,\E\nu_1(F-\tilde F)^2\le
 2m\big(c_1\E(F-\tilde F)^2+|\E(\nu_1-\cC_1)(F-\tilde F)^2|\big).
\]
Expanding the square, the last term is a sum of three terms
$\E(\nu_1-\cC_1)D_i(\cdot)D_i(\cdot)$ whose partners are $h_l$ or $\tilde h_l$.
Dividing each sparse partner by $m$ makes all partners bounded by $\nu_1+1$,
so Proposition~\ref{AP:P:prop:kernel} with $t_0=t_1=1$ bounds the term by
$4m^8e^{-w^a/(50m)}$. Next let $G=D_i((M_l))$ with $M_l=\nu_0$ at sparse
partners and $M_l=1$ otherwise, so $0\le F\le G$ and $0\le\tilde F\le1$, and let
$F^\sharp=\min(F,1)$. Then $(F-\tilde F)(F-F^\sharp)\le(G+1)(G-1)_+$ and, by
Lemma~\ref{AP:P:lem:dualmom},
$\E(G+1)(G-1)_+\le\E(G-1)^2+2(\E(G-1)^2)^{1/2}\ll w^{-1/2}$. Moreover
\[
 \E(F^\sharp-\tilde F)(F-\tilde F)=\Lam(\ldots,F^\sharp-\tilde F,\ldots)
 -\Lam(\ldots,F^\sharp-\tilde F,\ldots),
\]
the two counts having the function $F^\sharp-\tilde F$ at position $i$ and the
$h_l$, respectively $\tilde h_l$, elsewhere. Splitting $F^\sharp-\tilde F$ into
positive and negative parts with values in $[0,1]$, this is at most
$2\mathcal E_{j-1}$. Since $c_1\le2w^a$ and $m\le2w^\beta$,
\[
 \mathcal E_j\ll w^{-2\gamma}+w^{(a+\beta)/2}\big(w^{-1/4}+
 \mathcal E_{j-1}^{1/2}\big)+e^{-w^a/(200m)}.
\]
As $a+\beta\le\gamma/16\le1/64$, induction gives $\mathcal E_1\ll w^{-2\gamma}$
and $\mathcal E_j\ll w^{(a+\beta)-2\gamma2^{1-j}}$ for $j\ge2$, so
$\mathcal E_5\ll w^{(a+\beta)-\gamma/8}\le w^{-\gamma/16}$.
\end{proof}

\subsection{Dense counts}
In case~(a) of Theorem~\ref{AP:P:thm:main} we use the quantitative Szemer\'edi
theorem of \cite{AP:P:OAI}, in its version dated 23~September~2026, in the form of its
displayed inversion \cite[Theorem~1.1, (1.2)]{AP:P:OAI}: there is an absolute
$A_5\ge1$ such that for $0<\alpha\le1$, every subset of $[L]$ with at least
$\alpha L$ elements contains a nonconstant five-term progression whenever
\begin{equation}\label{AP:P:eq:oai}
                  \log L\ge A_5\big(2+\log(1/\alpha)\big)^{A_5}.
\end{equation}
In case~(b) we use instead \cite[Theorem~1.1]{AP:P:LSSz}: there is
$c_{\mathrm{LSS}}\in(0,1)$ with $r_5(L)\ll L\exp(-(\log\log L)^{c_{\mathrm{LSS}}})$,
where $r_5(L)$ is the largest size of a subset of $[L]$ without a nonconstant
five-term progression. Inverting this, there is an absolute $A_5'\ge1$ such
that for $0<\alpha\le1$, every subset of $[L]$ with at least $\alpha L$
elements contains a nonconstant five-term progression whenever
\begin{equation}\label{AP:P:eq:lss}
          \log\log L\ge A_5'\big(2+\log(1/\alpha)\big)^{A_5'}.
\end{equation}
Indeed, let $r_5(L)\le KL\exp(-(\log\log L)^{c_{\mathrm{LSS}}})$ for $L\ge16$
with $K\ge e$, and take $A_5'=\max(1/c_{\mathrm{LSS}},2(\log K)^{1/c_{\mathrm{LSS}}})$.
Since $\log K+\log(1/\alpha)\le(\log K)(2+\log(1/\alpha))$,
\eqref{AP:P:eq:lss} gives $(\log\log L)^{c_{\mathrm{LSS}}}>\log K+\log(1/\alpha)$, so
$r_5(L)<\alpha L$.

\begin{lemma}\label{AP:P:lem:dense}
Let $g:C_N\to[0,2]$ with $\E g\ge\delta_1>0$, and let $L$ be the least
integer satisfying \eqref{AP:P:eq:oai} with $\alpha=\delta_1/8$, or the least
satisfying \eqref{AP:P:eq:lss} when that input is used instead. If $D\ge2L$, then
$\Lam(g,\ldots,g)\ge(\delta_1/2)^{5}\,\delta_1/(16L^3)$.
\end{lemma}

\begin{proof}
Let $\mathcal B=\{g\ge\delta_1/2\}$. From $\E g\le2\PP(\mathcal B)+\delta_1/2$
we get $\PP(\mathcal B)\ge\delta_1/4$. For $d_0\in[\fl{D/L}]$ and $x\in C_N$
the $L$ points $x+jd_0$, $0\le j<L$, are distinct, and for each $d_0$ the
average over $x$ of the number lying in $\mathcal B$ is $L\PP(\mathcal B)$.
Since this number is at most $L$, a proportion at least $\delta_1/8$ of the
$x$ give at least $\delta_1L/8$ of them. The corresponding set of indices
contains $j,j+e,\ldots,j+4e$ with $e\ge1$, by \eqref{AP:P:eq:oai} or
\eqref{AP:P:eq:lss}, which gives a
progression in $\mathcal B$ with difference $ed_0\le D$. A given progression
$(y,d)$ arises from at most $L^2$ pairs $(x,d_0)$, determined by $e$ and $j$.
Hence the number of $(y,d)\in C_N\times[D]$ with $y+ld\in\mathcal B$ for
$0\le l\le4$ is at least $(\delta_1/8)N\fl{D/L}L^{-2}$, so
$\Lam(\one_{\mathcal B})\ge\delta_1/(16L^3)$, and
$\Lam(g)\ge(\delta_1/2)^5\Lam(\one_{\mathcal B})$.
\end{proof}

\subsection{Weighted counts}
For $t:[D]\to\R$ put
$\Lam^{t}(f_1,\ldots,f_5)=\E_{n\in C_N}\E_{d\in[D]}t(d)\prod_jf_j(n+(j-1)d)$,
so that $\Lam^t=\langle f_i,D_i^t((f_l)_{l\ne i})\rangle$ for every $i$.

\begin{proposition}\label{AP:P:prop:weighted}
Let $t:[D]\to\R$ satisfy
\[
 \E_{d\in[D]}|t(d)|\le3,\qquad \|t\|_\infty\le T_t,\qquad
 \log T_t\le\frac{w^a}{400m},\qquad\|t\|_{U^5[D]}\le w^{-\kappa'} .
\]
Then $|\Lam^t(f_1,\ldots,f_5)|\ll w^{-\kappa'/2048}$ whenever each $f_j$ lies
in $\mathcal F$ or takes values in $[-1,1]$.
\end{proposition}

\begin{proof}
Let $\mathcal E'_j$ be the supremum of $|\Lam^t(f_1,\ldots,f_5)|$ over
configurations with at most $j$ functions in $\mathcal F$ and the others with
values in $[-1,1]$.

\emph{No sparse functions.} Write $n=z+x$ with $z\in C_N$ and $x\in[D]$
uniform. For fixed $z$ the points $z+x+(j-1)d$ with $x,d\in[D]$ correspond to
integers in $[1,5D]$. Embed $[-5D,5D]$ in $C_{P'}$ for a prime
$P'\in[11D,22D]$. With $\tilde t=t\one_{[D]}$ and $F_0=\one_{[D]}f_1(z+\cdot)$,
the average over $x$ and $d$ equals $(P'/D)^2$ times an average over
$x,d\in C_{P'}$ of $\tilde t(d)F_0(x)\prod_{j\ge2}\tilde f_j(x+(j-1)d)$, where
$\tilde f_j$ is $f_j(z+\cdot)$ on $[1,5D]$ and zero elsewhere.
Lemma~\ref{AP:P:lem:gvn}(1), with the weight in the difference slot, bounds this by
$\|\tilde t\|_{U^5(C_{P'})}$, and Lemma~\ref{AP:P:lem:lift} gives
$\|\tilde t\|_{U^5(C_{P'})}\ll(D/P')^{6/32}\|t\|_{U^5[D]}$. Hence
$\mathcal E'_0\ll\|t\|_{U^5[D]}\le w^{-\kappa'}$. No pointwise bound for $t$ is
used here.

\emph{A sparse root.} Fix a configuration with $j\ge1$ sparse functions and a
sparse position $i$. Let $F=D_i^t((f_l)_{l\ne i})$, a real function. Then
$|\Lam^t|^2=|\langle f_i,F\rangle|^2\le2m\,\E\nu_1F^2\le
2m(c_1\E F^2+|\E(\nu_1-\cC_1)F^2|)$. Dividing $t$ by $T_t$ and each sparse
partner by $m$, Proposition~\ref{AP:P:prop:kernel} gives
$|\E(\nu_1-\cC_1)F^2|\le T_t^2m^8e^{-w^a/(50m)}\le m^8e^{-w^a/(100m)}$.
Let $G^t=D_i^{|t|}((M_l))$ with $M_l=\nu_0$ at sparse partners and $1$
otherwise, so $|F|\le G^t$. For $R\ge1$ let $F_R=\max(-R,\min(F,R))$. Then
$\E F(F-F_R)\le\E(G^t)^2\one[G^t>R]\le\E(G^t)^3/R\ll1/R$ by
Lemma~\ref{AP:P:lem:dualmom}, while $\E FF_R=\Lam^t(\ldots,F_R,\ldots)$ with $F_R$ at
position $i$, which is at most $R\mathcal E'_{j-1}$ because $F_R/R$ takes values
in $[-1,1]$. Hence
\[
 \mathcal E'_j\ll(mw^a)^{1/2}\big(R^{-1/2}+R^{1/2}\mathcal E'^{\,1/2}_{j-1}\big)
 +m^{9/2}e^{-w^a/(200m)} .
\]
If $\mathcal E'_{j-1}\ll w^{-\gamma'_{j-1}}$, take $R=w^{\gamma'_{j-1}/2}$ to get
$\mathcal E'_j\ll w^{-\gamma'_j}$ with $\gamma'_j=\gamma'_{j-1}/4-(a+\beta)/2$.
Starting from $\gamma'_0=\kappa'$, we get
$\gamma'_5\ge\kappa'/1024-\frac23(a+\beta)\ge\kappa'/2048$, since
$a+\beta\le2^{-11}\kappa'$.
\end{proof}

\subsection{Summary}
The statements of this section are simultaneous in the following sense.

\begin{theorem}\label{AP:P:thm:transfer}
For every $f\in\mathcal F$ the model $g(f)$ of Proposition~\ref{AP:P:prop:dualnorm}
takes values in $[0,2]$ and depends only on $f$ and $\nu_0$. For every
$i\in[5]$, $\Dn{f-g(f)}\ll w^{-2\gamma}$. For all
$f_1,\ldots,f_5\in\mathcal F$, chosen independently,
\[
 |\Lam(f_1,\ldots,f_5)-\Lam(g(f_1),\ldots,g(f_5))|\ll w^{-\gamma/16},
\]
and for every $t$ as in Proposition~\ref{AP:P:prop:weighted},
$|\Lam^t(f_1,\ldots,f_5)|\ll w^{-\kappa'/2048}$. The implied constants are
absolute.
\end{theorem}

The model does not depend on the weight $t$, on the other functions, or on the
positions. In particular the shifted-prime weight of the next section is
compared with the constant weight for the actual prime functions, not only for
their models.
\section{The shifted primes on short scales}\label{AP:P:sec:primes}

This section produces the weight $t$ of Proposition~\ref{AP:P:prop:weighted} from
the shifted primes $p=Wd+1$, $d\le D$. The uniformity input is the argument of
Krause, Mousavi, Tao and Ter\"av\"ainen \cite{AP:P:KMTT}, which compares the primes
with a Siegel model and so accounts for a possible exceptional zero. Our only
task is to choose $w$ so that the normalizing factor $\rho$ coming from such a
zero is harmless. The choice depends on $D$ alone, which was fixed in
Subsection~\ref{AP:P:ssec:param} before $w$.

\subsection{The input}
Let $c_0\in(0,1/11)$ be the absolute constant of \cite[Definition~2.3]{AP:P:KMTT}.
For $M\ge3$ put $\tilde Q_M=\cl{\exp((\log M)^{c_0})}$, exactly as in
\cite[\S2.1 and Definition~2.3]{AP:P:KMTT}. A \emph{Siegel zero at scale
$M$} is a real zero $\beta$ of $L(s,\chi_S)$ for a primitive real character
$\chi_S$ of conductor $q_S\le\tilde Q_M$ with $\beta\ge1-1/(1000\log\tilde Q_M)$.
If it exists it is unique \cite[Definition~2.3]{AP:P:KMTT}.

\begin{proposition}[{\cite[proof of Proposition~4.6]{AP:P:KMTT}}]\label{AP:P:prop:kmtt}
There are absolute constants $c_K>0$, $\eta_K\in(0,1]$ and $w_K\ge2$ such that
the following holds for all sufficiently large $M$. Let $w$ be an integer
with $w_K\le w\le(\log\tilde Q_M)^{c_K}$, let $W=8\prod_{p\le w}p$, and put
$\rho=1-(WM+1)^{\beta-1}$ if a Siegel zero $\beta$ exists at scale $M$ with
$q_S\mid W$, and $\rho=1$ otherwise. Then
\[
 \Big\|\frac{\varphi(W)}W\Lambda(W\cdot+1)-\rho\Big\|_{U^5[M]}\le\rho\,w^{-\eta_K}.
\]
Moreover $\rho\gg q_S^{-1}$ in the first case.
\end{proposition}

This is \cite[(4.49)]{AP:P:KMTT} together with \cite[(4.57)]{AP:P:KMTT}, specialized to
$s=5$, $d=1$, $X=M$, $Q=W$ and $b=1$, so that $\chi_S(b)=1$ and
\cite[(4.46)]{AP:P:KMTT} gives our $\rho$. Their bound (4.49) carries an
implied constant depending only on $s$ and $d$; we absorb it by shrinking the
exponent to $\eta_K$ and enlarging $w_K$. The proof of (4.49) given there uses
only \cite[Lemmas~2.2, 3.1, 4.3 and 4.4]{AP:P:KMTT} and the bound (4.57), and it
applies verbatim for every fixed $s\ge2$; the constants then depend on $s$,
which is fixed at $5$. We do not use the counting statement (4.47) or the
generalized von Neumann bound (4.48) of that proposition. The hypotheses
(4.44) and (4.45) hold: $8\prod_{p\le w}p\mid W$, $P^+(W)\le w$,
$\log W\le w^2$, $1\le b\le W$, $(b,W)=1$, and $M=X$ with $d=1$. Lemma~3.1 of
\cite{AP:P:KMTT}, the Gowers norm approximation of the primes by the Siegel model,
is cited there from Matthiesen, Ter\"av\"ainen and Wang
\cite[Proposition~4.6]{AP:P:MTW}, whose proof is based on Leng's equidistribution
theorem \cite{LengGeneral}; we have not checked that proof independently. We do not
use any exclusion of Landau--Siegel zeros. Mousavi \cite[Proposition~4.1]{AP:P:Mou}
proves the analogous estimate with $\rho=1$, $d=1$ and $S=5$ using an external
exclusion of Landau--Siegel zeros; with that input one could take $w=\wpl$
always.

\subsection{Choice of $w$ and the difference weight}
Apply Proposition~\ref{AP:P:prop:kmtt} at scale $M=D$. Since $\log D\ge20u$ and
$\zeta\le c_0c_K/2$, every $w\le\wpl$ satisfies $w\le u^{\zeta}\le
(\log\tilde Q_D)^{c_K}$, and $\wmi\ge w_K$ for $X$ large.

\begin{definition}\label{AP:P:def:w}
Let $W(v)=8\prod_{p\le v}p$. If a Siegel zero exists at scale $D$ and its
conductor divides $W(\wmi)$, put $w=\wpl$; otherwise put $w=\wmi$. Let
$W=W(w)$, let $\rho$ be as in Proposition~\ref{AP:P:prop:kmtt} for this $W$ and
$M=D$, and define for $d\in[D]$
\[
 \lambda(d)=\frac{\varphi(W)}{W\rho}\log(Wd+1)\one[Wd+1\text{ prime}],
 \qquad t(d)=\lambda(d)-1 .
\]
\end{definition}

\begin{lemma}\label{AP:P:lem:weight}
If $w=\wmi$ then $\rho=1$, and if $w=\wpl$ then $\rho\ge e^{-3\wmi}$. The
weight $t$ satisfies the hypotheses of Proposition~\ref{AP:P:prop:weighted}:
\[
 \|t\|_{U^5[D]}\le w^{-\kappa'},\qquad\E|t|\le3,\qquad\|t\|_\infty\le T_t,
 \qquad\log T_t\le\frac{w^a}{400m},
\]
with $T_t=60u/\rho$. Moreover $\|\lambda\|_\infty\le T_t$.
\end{lemma}

\begin{proof}
If $w=\wmi$, either there is no Siegel zero at scale $D$ or its conductor does
not divide $W(\wmi)=W$, so $\rho=1$. If $w=\wpl$, the conductor divides
$W(\wmi)$, hence also $W(\wpl)$, and
$\rho\gg q_S^{-1}\ge W(\wmi)^{-1}\ge e^{-2\wmi}$.

Let $\nu_\Lambda(d)=(\varphi(W)/W)\Lambda(Wd+1)$ and
$e=\nu_\Lambda-\rho\lambda\ge0$, which is supported on $d$ with $Wd+1$ a prime
power with exponent at least two. Proposition~\ref{AP:P:prop:kmtt} gives
$\|\lambda-1\|_{U^5[D]}\le w^{-\eta_K}+\rho^{-1}\|e\|_{U^5[D]}$. For a
nonnegative $e$ supported on $[D]$, keeping one vertex of each cube gives
$\|e\|_{U^5[D]}^{32}\le\|e\|_\infty^{31}(2D)^5\|e\|_1/\|\one_{[D]}\|_{U^5(\Z)}^{32}
\ll\|e\|_\infty^{31}\|e\|_1/D$. Here $\|e\|_\infty\le\log(WD+1)\le22u$ and
$\|e\|_1\le2(WD+1)^{1/2}\log^2(WD+1)$, and $W=D^{o(1)}$, so
$\|e\|_{U^5[D]}\le D^{-1/70}$. As $\rho^{-1}\le e^{3\wmi}=D^{o(1)}$, we get
$\|t\|_{U^5[D]}\le2w^{-\eta_K}\le w^{-\kappa'}$ for $X$ large, recalling
$\kappa'=\eta_K/2$. By Lemma~\ref{AP:P:lem:mono},
$|\E t|\ll\|t\|_{U^5[D]}$, so $\E|t|\le\E\lambda+1=2+\E t\le3$. Next
$\lambda\le\rho^{-1}\log(WD+1)\le22u/\rho$, so $\|t\|_\infty\le T_t$. If
$w=\wmi$, $\log T_t=\log(60u)=O(\log w)$, which is at most $w^a/(400m)$
because $m\le2w^\beta$. If $w=\wpl$, $\log T_t\le4\wmi\le4\wpl^{\vartheta}$,
while $w^a/(400m)\ge\wpl^{a-\vartheta\beta}/800$, and
$\vartheta<a-\vartheta\beta$.
\end{proof}

In both cases $w\ge\wmi\ge u^{\zeta\vartheta}/2$, so all estimates of
Sections~\ref{AP:P:sec:sieve}--\ref{AP:P:sec:transfer} hold with this $w$, and
$\rho^{-1}\le e^{3\wmi}=(\log X)^{o(1)}$.
\section{Proof of the main theorem and its corollaries}\label{AP:P:sec:proofs}

Let $X$ be sufficiently large, let $A$ satisfy the hypotheses of
Theorem~\ref{AP:P:thm:main}, and fix all parameters as in
Subsection~\ref{AP:P:ssec:param}, with $w$ chosen by Definition~\ref{AP:P:def:w}. Write
$\delta_X=\exp(-(\log u)^c)$ in case~(a) of Theorem~\ref{AP:P:thm:main} and
$\delta_X=\exp(-(\log\log u)^{c'})$ in case~(b), so $\delta\ge\delta_X$ and
$\delta_X=w^{-o(1)}$ in both cases. Lemma~\ref{AP:P:lem:dense} is applied with
\eqref{AP:P:eq:oai} in case~(a) and with \eqref{AP:P:eq:lss} in case~(b).

\subsection{Good residue classes}
Let $\mathcal G_W$ be the set of reduced residues $b$ modulo $W$ with
$|A_{W,b}|\ge\delta X/(4\varphi(W)\log X)$. Removing the primes up to $\sqrt X$
and those dividing $W$ leaves at least $\delta\pi(X)/2\ge\delta X/(3\log X)$
elements of $A$, distributed among the classes. By the Brun--Titchmarsh
inequality each class contains at most $2X/(\varphi(W)\log(X/W))\le
3X/(\varphi(W)\log X)$ primes up to $X$. Hence
\[
 \frac{\delta X}{3\log X}\le|\mathcal G_W|\frac{3X}{\varphi(W)\log X}
 +\varphi(W)\frac{\delta X}{4\varphi(W)\log X},\qquad
 |\mathcal G_W|\ge\frac{\delta\varphi(W)}{36}.
\]
For $b\in\mathcal G_W$ let $f=f_{W,b}$ as in \eqref{AP:P:eq:f}. Then
$f\in\mathcal F$ by Lemma~\ref{AP:P:lem:majorant}, and since $N\le8X/W$,
\[
 \E f=c_f\frac{\varphi(W)}W\log X\frac{|A_{W,b}|}N\ge\frac{c_f\delta X}{4WN}
 \ge\frac{c_f\delta}{32}.
\]

\subsection{The key inequality}
\begin{proposition}\label{AP:P:prop:key}
For $b\in\mathcal G_W$ and $f=f_{W,b}$,
\[
 \E_{n\in C_N}\E_{d\in[D]}\lambda(d)\prod_{j=1}^5f(n+(j-1)d)\ge
 \eta_*:=\exp(-(\log u)^{1/2}).
\]
\end{proposition}

\begin{proof}
Let $g=g(f)$. By Theorem~\ref{AP:P:thm:transfer},
$\E g\ge\E f-O(w^{-2\gamma})\ge c_f\delta/64=:\delta_1$, because
$\delta\ge\delta_X=w^{-o(1)}$. Let $L$ be as in Lemma~\ref{AP:P:lem:dense}. In
case~(a), $2+\log(8/\delta_1)\le(\log u)^c+O(1)\le2(\log u)^c$ and
$cA_5=1/4$, so $\log L\le A_52^{A_5}(\log u)^{1/4}+1\le(\log u)^{1/3}$. In
case~(b), $2+\log(8/\delta_1)\le2(\log\log u)^{c'}$ and $c'A_5'=1/4$, so
$\log\log L\le A_5'2^{A_5'}(\log\log u)^{1/4}+1\le\frac13\log\log u$, and again
$\log L\le(\log u)^{1/3}$. Hence $L\le D/2$ and Lemma~\ref{AP:P:lem:dense} gives
\[
 \Lam(g,\ldots,g)\ge(\delta_1/2)^6/(8L^3)\ge\exp(-4(\log u)^{1/3}).
\]
By Theorem~\ref{AP:P:thm:transfer}, $\Lam(f,\ldots,f)\ge\Lam(g,\ldots,g)-
O(w^{-\gamma/16})$, and the weighted average in the proposition equals
$\Lam(f,\ldots,f)+\Lam^{t}(f,\ldots,f)$ with $t=\lambda-1$, where
$|\Lam^t(f,\ldots,f)|\ll w^{-\kappa'/2048}$ by Lemma~\ref{AP:P:lem:weight} and
Theorem~\ref{AP:P:thm:transfer}. Since $\log w\ge\frac12\zeta\vartheta\log u$, every
negative power of $w$ is smaller than $\exp(-3(\log u)^{1/2})$ for $X$ large,
and the claim follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{AP:P:thm:main}]
Take any $b\in\mathcal G_W$. By Proposition~\ref{AP:P:prop:key} there are
$n\in C_N$ and $d\in[D]$ with $\lambda(d)>0$ and $f(n+(j-1)d)>0$ for
$j=1,\ldots,5$. Then $p=Wd+1$ is prime and $[n+(j-1)d]\in A_{W,b}$. As $f$ is
supported on $[N/4]$ and $4d\le4D<N/2$, there is no wrap-around:
$[n+(j-1)d]=[n]+(j-1)d$. With $x=W[n]+b$ we get $x+(j-1)(p-1)\in A$ for
$1\le j\le5$. Finally, by \eqref{AP:P:eq:p1} and \eqref{AP:P:eq:p2},
\[
 p-1=Wd\le WD\le(\log X)^{20}\exp\big(2u^{\zeta}+1+200u/m\big),
\]
and $u/m\le u\,\wmi^{-\beta}\le2u^{1-\zeta\vartheta\beta}=2u^{1-2\tau}$, so the
exponent is at most $u^{1-\tau}$ for $X$ large, since $\zeta+2\tau<1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{AP:P:cor:counts}]
(1) For $b\in\mathcal G_W$, every pair $(n,d)\in[N]\times[D]$ contributing to
the average in Proposition~\ref{AP:P:prop:key} gives a pair $(x,p)$ as in the
theorem, and distinct triples $(b,n,d)$ give distinct pairs because
$x\equiv b\pmod W$. The summand is at most
$\|\lambda\|_\infty(c_f(\varphi(W)/W)\log X)^5$, and $\|\lambda\|_\infty\le
60u/\rho$ by Lemma~\ref{AP:P:lem:weight}. Hence the number of pairs is at least
\begin{align*}
 |\mathcal G_W|\cdot ND\eta_*\frac{\rho}{60u}\Big(c_f\frac{\varphi(W)}W\log X
 \Big)^{-5}&\ge\frac{\delta\varphi(W)}{36}\cdot\frac{4X}W D\eta_*\frac{\rho}
 {60u}\Big(c_f\frac{\varphi(W)}W\log X\Big)^{-5}\\
 &\ge\frac{XD}{(\log X)^{5+o(1)}},
\end{align*}
since $W/\varphi(W)\ge1$ and $\delta$, $\eta_*$, $\rho$ and $1/u$ are all
$(\log X)^{-o(1)}$. As $D\ge(\log X)^{20}$ this is $X(\log X)^{15-o(1)}$.

(2) Fix $b\in\mathcal G_W$. For $d\in[D]$ let
$\mathrm{Pr}(d)=\E_n\prod_jf(n+(j-1)d)$. Since $f\le\nu_0$ and the five shifts
$(j-1)d$ are distinct, Corollary~\ref{AP:P:cor:moments}(1) and Lemma~\ref{AP:P:lem:ss}
give $\mathrm{Pr}(d)\ll1$ for every $d$. Hence
\[
 \eta_*\le\E_d\lambda(d)\mathrm{Pr}(d)\ll\frac{\|\lambda\|_\infty}D\,
 \#\{d\in[D]:\lambda(d)\mathrm{Pr}(d)>0\},
\]
and each such $d$ gives a distinct prime $p=Wd+1$ occurring in a pair. So
there are at least $D\eta_*\rho/O(u)=(\log X)^{20-o(1)}$ such primes.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{AP:P:cor:short}]
Let $Q=Q(X)$ and $K=\cl H+4\cl Q\le12H$. For an integer $x\in[0,X-H]$ let
$a(x)$ be the largest size of a set of primes in $(x,x+H]$ containing no
configuration $x'+j(p-1)$, $0\le j\le4$, with $p$ prime and $1\le p-1\le Q$.
Fix a residue $r$ modulo $K$ and choose such extremal sets $A_x$ for all
$x\equiv r\pmod K$. Distinct intervals $(x,x+H]$ in this class are separated
by gaps of length greater than $4Q$, while consecutive terms of a
configuration differ by at most $Q$. Hence every configuration in
$\bigcup_{x\equiv r}A_x$ lies in a single interval, which is impossible. By
Theorem~\ref{AP:P:thm:main} the union has fewer than $\delta_X\pi(X)$ elements, so
$\sum_{x\equiv r}a(x)<\delta_X\pi(X)$. Summing over the $K$ classes,
$\sum_xa(x)<12H\delta_X\pi(X)$. By Markov's inequality, the number of $x$
with $a(x)\ge\delta_X^{1/2}H/\log X$ is at most
$12\delta_X^{1/2}\pi(X)\log X\le16\delta_X^{1/2}X$. For every other $x$, any set
of primes in $(x,x+H]$ with at least $\delta_X^{1/2}H/\log X$ elements exceeds
$a(x)$ and contains a configuration.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{AP:P:cor:colour}]
Treat each colour class separately. While the remaining primes of the class
number at least $\delta_X\pi(X)$, Theorem~\ref{AP:P:thm:main} gives a configuration
among them; remove its five terms and repeat. Each class ends with fewer than
$\delta_X\pi(X)$ remaining primes, so at most
$\delta_X^{-1/2}\delta_X\pi(X)=\delta_X^{1/2}\pi(X)$ primes are uncovered.
Only the sets of terms are disjoint; the differences may repeat.
\end{proof}
\section{Remarks}\label{AP:P:sec:remarks}

\subsection{Quasipolynomial inverse inputs}
Theorem~\ref{AP:P:thm:cu4} enters only through Proposition~\ref{AP:P:prop:dm}, and only
its polynomial correlation is used quantitatively. We record what the same
proof gives with a weaker input, keeping the claim to the case we have
checked: progressions with unrestricted difference. Write
$\ell(\delta)=1+\log(2/\delta)$ and suppose that Theorem~\ref{AP:P:thm:cu4} is
replaced by the following hypothesis.
\begin{enumerate}
\item[(Q)] Under the same assumptions, there is $F(g^n\Gamma)$ with $g^P\in\Gamma$
on a nilmanifold of degree at most $3$, whose dimension, logarithmic
complexity and logarithmic Lipschitz norm are at most $C\ell(\delta)^C$, with
correlation at least $\exp(-C\ell(\delta)^C)$.
\end{enumerate}
We do not derive (Q) here; it is the shape one would expect from the interval
theorem of \cite{LSS} after a transfer to cyclic groups. We also do not use
\cite[Theorem~2.5]{AP:P:TW}, which needs $\|\nu-1\|_{U^8}$ to be small: on our
windows a single coincidence among the vertices of an $8$-cube already costs
$2^7=128$ powers of $\log N$.

\emph{Unweighted statement.} Under (Q) there are absolute
$c_{\mathrm Q},c_{\mathrm Q}',\lambda>0$ such that, for $X$ large, every set of primes up to $X$
with at least $\pi(X)\exp(-(\log\log\log X)^{c_{\mathrm Q}})$ elements contains a
nonconstant five-term progression with common difference at most
$(\log X)^{20}\exp\big(u\exp(-c_{\mathrm Q}'(\log u)^{\lambda})\big)$. The proof is that of
Sections~\ref{AP:P:sec:inverse}--\ref{AP:P:sec:transfer} and \ref{AP:P:sec:proofs}, with one
scale $w=\wpl$ and the following changes, each of which we have checked.
\begin{enumerate}
\item The proof of Proposition~\ref{AP:P:prop:sparse} goes through with
$\lambda_{j+1}=\exp(-C\ell(\lambda_j^2/8)^C)$, so after fifteen steps the
correlation is $\exp(-C'\ell(\delta)^{C'})$ under
$\eta\le\exp(-C'\ell(\delta)^{C'})$. On a good window this hypothesis follows
from (G1) when $\eps_0=e^{-V}$ with $V=(\log w)^{\lambda}$ and
$\lambda C'<1$. The energy increment then takes at most
$\exp(3C'(2V)^{C'})\le w^{b_0/2}$ steps, so Proposition~\ref{AP:P:prop:dm} holds
with this $\eps_0$.
\item In Proposition~\ref{AP:P:prop:dualnorm} take $r=\fl{De^{-V/4}}$ and
$H=\cl{De^{V/4}}$. The window estimate becomes
$O(e^{-V/4}+e^{V/4}Ve^{-V})$, so $\Dn{f-g(f)}\ll e^{-v}$ with $v=V/4$.
\item In Section~\ref{AP:P:sec:transfer} every step of the unweighted induction
loses $(c_1m)^{1/2}$, which would swamp $e^{-v}$ with the cutoffs of
Subsection~\ref{AP:P:ssec:param}. Take instead $\log z_1=e^{av}$,
$m=\cl{e^{\beta v}}$, $L=(\log N)z_1$, $S=\fl{D/z_1}$ and
$D=\cl{(\log X)^{20}e^{200u/m}}$. The conditions used in
Sections~\ref{AP:P:sec:sieve} and \ref{AP:P:sec:kernel}, namely $m\log w+\log u=o(\log z_1)$,
$m^2\log z_1=o(u)$ and $\log S-20(1+4/m)\log\log N\ge100u/m$, hold because
$e^{O(v)}=u^{o(1)}$ and $v/\log\log w\to\infty$. Proposition~\ref{AP:P:prop:kernel}
then gives $e^{-e^{(a-\beta)v}/50}$, and Proposition~\ref{AP:P:prop:unweighted}
gives an error $O(e^{(a+\beta)v-v/16})$.
\item Lemma~\ref{AP:P:lem:dense} with \eqref{AP:P:eq:oai} gives a main term
$\exp(-O((\log u)^{c_{\mathrm Q}A_5}))$, which dominates if $c_{\mathrm Q}A_5<\lambda$, and
$u/m\le u\,e^{-\beta v}$ gives the stated width.
\end{enumerate}
Numerically, in Theorem~\ref{AP:P:thm:main}, and hence also for unrestricted
differences, the excess of the exponent over $20$ is $(\log\log X)^{-\tau}$,
while in the unweighted statement under (Q) it is
$\exp(-c_{\mathrm Q}'(\log\log\log X)^{\lambda})$, which tends to zero more slowly than
every negative power of $\log\log X$. Likewise the transference error of
Theorem~\ref{AP:P:thm:transfer} is $O(w^{-\gamma/16})$, a negative power of
$\log\log X$, while under (Q) it is $O(e^{-v/32})$, that is
$\exp(-(\log\log\log X)^{\lambda+o(1)})$. In both cases the bound holds for all
$f_1,\ldots,f_5\in\mathcal F$, with constants independent of the $f_j$ and of
their means.

\emph{The shifted-prime weight.} The changes in (3) do not carry over to
Proposition~\ref{AP:P:prop:weighted} as it stands. In the exceptional branch of
Section~\ref{AP:P:sec:primes} we only know $\log T_t\le4\wmi$,
while the kernel estimate with the smaller cutoff requires
$\log T_t\le\log z_1/(400m)=e^{(a-\beta)v}/400$, which is $w^{o(1)}$. A
natural repair would keep, for the weighted comparison only, a second capped
majorant with cutoff $e^{w^a}$ and order $\cl{\wmi^{\beta}}$, with this order
fixed from $\wmi$ before $w$ is chosen. We have not written out that variant
and make no claim about it. The polynomial input is not used in
Proposition~\ref{AP:P:prop:weighted} itself, which relies only on
$\|t\|_{U^5[D]}$. We make no claim that other methods cannot reach a power
saving with weaker inverse theorems.

\subsection{The exponent $20$}
The exponent $20$ enters only through Shao's two systems. For $\Ps$, Shao
shows $L(\Ps)\le k2^{k-3}=20$ and remarks that the exact value is
$(k+1)2^{k-4}=12$ \cite[Remark~4.1]{AP:P:Sh}. For $\Lm$ restricted to $\Th$, he
shows that the exponent is at least $20+6/(m-1)$ \cite[Remark~4.3]{AP:P:Sh}, so
$20$ is the limit of the restricted linear forms method as $m\to\infty$. All
other systems in this argument have collision exponent at most $16$: the
$U^5$ cube on windows ($16$), the $U^4$ cube ($8$) and the dual moments ($4$).
Because the selector is kept inside the kernel, the shifted-prime restriction
does not add any form to these systems.

\subsection{Questions}
The argument is written for $k=5$. For other fixed $k$ the same structure
should apply to Shao's exponent $k2^{k-3}$, given a polynomial inverse theorem
for $U^{k-1}$ on cyclic groups with the dimension bounds used here; we have
not checked the details. Can the width exponent be lowered below $20$ for
sets of positive relative density, towards the random threshold $4$? Can the
relative density be lowered below $\exp(-(\log\log\log X)^c)$ while keeping a
polylogarithmic width?
\clearpage
\endgroup

\clearpage
\begingroup
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\R}{}\renewcommand{\R}{\mathbb R}
\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\T}{}\renewcommand{\T}{\mathbb T}
\providecommand{\E}{}\renewcommand{\E}{\mathbb E}
\providecommand{\PP}{}\renewcommand{\PP}{\mathbb P}
\providecommand{\ind}{}\renewcommand{\ind}{\mathbf1}
\providecommand{\Lip}{}\renewcommand{\Lip}{\operatorname{Lip}}
\providecommand{\eps}{}\renewcommand{\eps}{\varepsilon}
\providecommand{\Lie}{}\renewcommand{\Lie}{\operatorname{Lie}}
\providecommand{\norm}{}\renewcommand{\norm}[1]{\left\|#1\right\|}
\providecommand{\abs}{}\renewcommand{\abs}[1]{\left|#1\right|}
\providecommand{\nil}{}\renewcommand{\nil}{\mathcal N}
\providecommand{\corr}{}\renewcommand{\corr}{\operatorname{corr}}
\definecolor{deep}{HTML}{006F6A}
\definecolor{ink}{HTML}{19374C}
\definecolor{clay}{HTML}{994421}
\providecommand{\Q}{}\renewcommand{\Q}{\mathbb Q}
\providecommand{\N}{}\renewcommand{\N}{\mathbb N}
\providecommand{\F}{}\renewcommand{\F}{\mathbf F}
\providecommand{\wt}{}\renewcommand{\wt}{\mathcal W}
\providecommand{\tv}{}\renewcommand{\tv}{\mathrm{TV}}
\providecommand{\av}{}\renewcommand{\av}{\operatorname{Av}}
\providecommand{\Di}{}\renewcommand{\Di}{\mathcal D}
\providecommand{\Rot}{}\renewcommand{\Rot}{\mathcal R}
\providecommand{\diam}{}\renewcommand{\diam}{\operatorname{diam}}
\providecommand{\supp}{}\renewcommand{\supp}{\operatorname{supp}}
\providecommand{\one}{}\renewcommand{\one}{\mathbf 1}
\providecommand{\floor}{}\renewcommand{\floor}[1]{\lfloor#1\rfloor}
\providecommand{\dual}{}\renewcommand{\dual}[1]{\widehat{#1}}
\providecommand{\st}{}\renewcommand{\st}{^{\!*}}
\providecommand{\nilgen}{}\renewcommand{\nilgen}{\mathcal I_{\mathrm{gen}}}
\setlength{\emergencystretch}{2em}
\section{Nilsystems do not test convergence of double ergodic averages}\label{AP:E:start}

To decide if a sequence of positive integers $a_j$ gives convergence
of every \emph{single} ergodic average in $L^2$, it suffices to
test rotations of the circle. Indeed the spectral theorem reduces
the problem to convergence of the averages of $e(\beta a_j)$ for
each $\beta\in\T=\R/\Z$, where $e(t)=\exp(2\pi i t)$. For double
averages the analogous question asks if one can test just
two-step nilsystems. We give an example in which even testing all
finite steps misses divergence.

A nilsystem is a translation $R$ on a compact nilmanifold
$Y=G/\Gamma$, with its invariant probability $m_Y$. Here $G$
is a nilpotent Lie group, possibly disconnected, and $\Gamma$
is a discrete cocompact subgroup. We use the convention of
\cite[Definition 1.3]{AP:E:Sh} for a basic generalized nilsequence
\begin{equation}\label{AP:E:eq:basic}
            \psi(n)=F(R^n y).
\end{equation}
The nilrotation is ergodic, $y$ is any starting point and $F$ is
bounded with $m_Y$-null discontinuity set. For continuous $F$ one
can drop the ergodicity assumption by taking the orbit closure.

\begin{theorem}\label{AP:E:thm:main}
Given any $D:\N\to(0,\infty)$ tending to infinity, there is a
strictly increasing sequence $a_j$ with $a_j/j\to\infty$ and
$a_j\le jD(j)$ eventually, having the following properties.
\begin{enumerate}
\item For every basic generalized nilsequence of any finite step,
$J^{-1}\sum_{j\le J}\psi(a_j)$ converges.
\item On every nilsystem, for arbitrary niltranslations
$R_1,\ldots,R_\ell$ on the same space and all bounded measurable
$f_i$, the averages
\[
                \frac1J\sum_{j=1}^J\prod_{i=1}^{\ell}
                                  f_i(R_i^{a_j}y)
\]
converge in $L^2$. This holds for every $\ell$.
\item There exist a compact metric system $(X,S)$ and a Borel set
$E$ with $\mu(E)>0$ and $\mu(\partial E)=0$ for which, writing
\[
        A(n)=\mu(E\cap S^{-n}E\cap S^{-2n}E),
\]
we have
\begin{equation}\label{AP:E:eq:gap}
 \limsup_{J\to\infty}\frac1J\sum_{j=1}^J A(a_j)\ge\frac1{50},
 \qquad
 \liminf_{J\to\infty}\frac1J\sum_{j=1}^J A(a_j)\le\frac1{1000}.
\end{equation}
Here $S$ is a distal homeomorphism, and every positive power
is minimal and uniquely ergodic with the same probability $\mu$.
The inequalities hold also for the triple correlation of a
single continuous function $X\to[0,1]$.
\end{enumerate}
\end{theorem}

Test the double averages of $\one_E\circ S^{a_j}$ times
$\one_E\circ S^{2a_j}$ against $\one_E$. By \eqref{AP:E:eq:gap}
they fail to converge weakly in $L^2$. This disproves the
implication from either nilsystem condition to general convergence
in \cite[Conjecture 3]{AP:E:FJLW}, for each $\ell\ge2$ by adjoining
functions equal to one. It also disproves the implication from
the second condition to the first in \cite[Problem 3]{AP:E:Fr} with
all sequences equal. The example concerns convergence itself,
with no prescription of the limit.

It also disproves Conjecture~1 in \cite{AP:E:FrCorr}, which proposes
removing the linear growth hypothesis in Theorems~1.5 and 1.6
there. In Theorem~1.5 with $\ell=3$ take the three commuting
transformations $\mathrm{id},S,S^2$. In Theorem~1.6 use $S$
and the three powers $1,2,3$, translating the integral by
$S^{-a_j}$. In both cases the nilsequence averages in (i)
converge while the asserted correlation averages diverge.
Since $D$ can tend to infinity arbitrarily slowly, no given
divergent factor multiplying the linear growth bound suffices.

\begin{corollary}\label{AP:E:cor:mixtures}
The sequence $A$ in Theorem~\ref{AP:E:thm:main} is at distance at
least $1/125$ in the supremum norm from the closed linear span
of integral combinations of generalized nilsequences of arbitrary
finite steps. Here we permit any finite complex measure, measurable
coordinate functions and an integrable bound for the supremum
norm of the sequences being integrated.
\end{corollary}
\begin{proof}
Convergence along $a_j$ passes to uniform limits and linear
combinations. It passes to integrals by dominated convergence.
The oscillation in \eqref{AP:E:eq:gap} is at least $19/1000$, and
uniform error $\epsilon$ can change it by at most $2\epsilon$.
\end{proof}

This gives a negative answer to Shalom's Question~1.7
\cite{AP:E:Sh}, already at order two. It concerns the one-variable
special case of Frantzikinakis's Problem~1 \cite{AP:E:Fr} under the
two conventions just stated. Without ergodicity, an irrational
rotation on a circle inside a two-torus allows an arbitrary
bounded sequence to be prescribed on a Haar-null closed circle
and the symbol set to zero elsewhere. And a bound on the integrand
for each $n$ separately, without any integrable envelope, allows
every bounded sequence by mixing the single-point sequences
$\one_{\{m\}}(n)$ with compensating weights. Each single-point
sequence is obtained by an indicator of one point on an
irrational circle orbit. In the two special cases of Problem~3
in \cite{AP:E:Fr}, the negative answers with generalized symbols use
\eqref{AP:E:eq:basic}. With unrestricted nondense orbits the tests
would include all bounded sequences and those two implications
would be trivial. The results about testing convergence on
nilsystems themselves do not depend on this convention.

\begin{theorem}\label{AP:E:thm:rec}
For each $D$ as above there is also a strictly increasing
sequence $b_j$ with the same growth and convergence properties
as in parts 1 and 2. For any commuting niltranslations
$R_1,\ldots,R_\ell$ on $Y$ and measurable $B$ with $m_Y(B)>0$,
\[
 \lim_{J\to\infty}\frac1J\sum_{j\le J}
 m_Y(B\cap R_1^{-b_j}B\cap\cdots\cap R_\ell^{-b_j}B)>0.
\]
Yet in the system of part 3 there is a Borel set $E_*$ of
positive measure such that
\[
             \mu(E_*\cap S^{-b_j}E_*\cap S^{-2b_j}E_*)=0
                            \qquad\text{for every } j.
\]
Both sequences are uniformly distributed modulo every positive integer.
\end{theorem}

The same construction provides a weighted version.
\begin{theorem}\label{AP:E:thm:weights}
For each such $D$ there are real signed weights $w_n$ with
$|w_n|\le D(n)$ eventually and $\sup_{N\ge1}N^{-1}\sum_{n\le N}|w_n|<\infty$,
such that
\[
   \frac1N\sum_{n\le N}w_n\psi(n)\longrightarrow0
       \quad\text{for every $\psi$ in \eqref{AP:E:eq:basic}},\qquad
   \frac1N\sum_{n\le N}w_n A(n)\quad\text{diverges}.
\]
\end{theorem}

\subsection{Context}
Bri\"et and Green \cite{AP:T:BG} construct a multiple correlation
outside the corresponding uniform approximation class for
continuous symbols. Their Appendix A explains why control of
Riemann-integrable symbols is substantially different. On a sparse
set whose image has null closure on some rotation, those symbols
can encode arbitrary data. Here every limiting orbital law of
the sampling sequence on an ergodic nilrotation has a density
with respect to Haar measure. This precludes that obstruction.

For an ergodic nilsystem as the \emph{source} of correlations,
Shalom \cite[Theorem 1.9]{AP:E:Sh} proves the positive inclusion.
Our source is a circle extension of an infinite torus rotation.
There is no conflict with the nilsequence plus null-sequence
theorem of Bergelson, Host and Kra \cite{AP:E:BHK}. The uniform error
in Corollary~\ref{AP:E:cor:mixtures} is stronger than a small error
in uniform density.

Frantzikinakis, Lesigne and Wierdl \cite[Theorems A and B]{AP:E:FLW}
separated adjacent orders of recurrence and convergence. Their
alternating blocks and the skew-shift example following their
Proposition~2.2 are precedents for the construction below.
Here the two choices of blocks must be indistinguishable by the
limiting averages of all the nilsequence tests.

For related decompositions allowing null remainders see Leibman
\cite[Theorems 0.1 and 0.5]{AP:E:Leibman} and
\cite{AP:E:LengMulti,AP:E:AH}. A null remainder can remain large on a
subsequence of density zero. For a finite-colouring obstruction
to recurrence see \cite{AP:E:AF}.

Our construction also draws on the use of rapidly decreasing
rotations in Alweiss's counterexample to nil-Bohr testing of
topological multiple recurrence \cite{AP:E:Al,AP:E:Green}. Here the
recurrence assertion on the testing side concerns positive
averages for measurable sets. Importantly, convergence on
nilsystems in our theorems does not require the same limits
as the averages along all integers. In particular we leave open
the stronger tests by Haar equidistribution in \cite[Conjectures
1 and 2]{AP:E:FK} and \cite[Problem 4]{AP:E:Fr}.

\subsection{Plan}
In a block of pairs of ternary digits we can impose either of
two values of a quadratic form. Each nonconstant Fourier
coefficient of the distribution on a level becomes small as
the block grows. The distributions on the two levels are
therefore hard to distinguish by characters. In a circle
extension, a second difference reads the level directly.

\begin{center}
\begin{tikzpicture}[font=\small,box/.style={draw=ink!60,
 rounded corners=2pt,align=center,inner sep=5pt,
 minimum height=1.02cm,text width=3.8cm},
 arr/.style={-{Latex[length=1.6mm]},ink!70,thick}]
\node[box] (s) at (0,0) {Two quadratic levels\\ in a growing block};
\node[box,fill=deep!5] (a) at (5,0.85) {Same limits on\\ every rotation};
\node[box,fill=deep!5] (b) at (10,0.85) {Same limits on\\ every nilrotation};
\node[box,fill=clay!5] (c) at (5,-0.85) {Different second\\ fibre differences};
\node[box,fill=clay!5] (d) at (10,-0.85) {Different triple\\ return averages};
\draw[arr] (s.east)--(a.west);
\draw[arr] (s.east)--(c.west);
\draw[arr] (a)--(b);
\draw[arr] (c)--(d);
\end{tikzpicture}
\end{center}

The upper route in the diagram uses two facts. Our limiting
measures on rotations have continuous densities positive near
the initial point. Also, a sequence of large time shifts changes
the sampling laws very little in total variation. We use both
facts to pass from rotations to nilrotations. To get convergence
at \emph{every} prefix we sample in short consecutive intervals,
using one random threshold throughout each interval. This retains
the total variation estimate for the actual set of integers.

\section{The system and the two kinds of times}\label{AP:E:sec:system}

\subsection{Quadratic forms on ternary digits}
Let $b=1,2,\ldots$ index blocks. Block $b$ has $2b$ digit
coordinates and one extra coordinate denoted by $*$. Thus the
first $b$ blocks use $d_b=b^2+2b$ coordinates. On
$\F_3^{2b}$ put
\[
     Q_b(x,y)=x\cdot y,\qquad x,y\in\F_3^b,\qquad
     B_b(v,h)=Q_b(v+h)-Q_b(v)-Q_b(h).
\]
For $t=0,1$ write $\lambda_{b,t}$ for the uniform probability on
$Q_b=t$. We use two elementary facts about these measures.

\begin{lemma}\label{AP:E:lem:trits}
For $\xi\in\F_3^{2b}\setminus\{0\}$,
\[
           \left|\E_{h\sim\lambda_{b,t}}e(\xi\cdot h/3)\right|
                         \le 6\cdot3^{-b}.
\]
For fixed $h$ the second difference of $Q_b(v+jh)$ at $j=0,1,2$
equals $2Q_b(h)$. If $Q_b(h)=0$ the three values coincide
for at least one third of the $v$'s.
\end{lemma}
\begin{proof}
Use the three characters of $\F_3$ to expand the indicator of
$Q_b=t$. For $a\ne0$ in $\F_3$, the normalized sum of
$e((a x\cdot y+\xi_1\cdot x+\xi_2\cdot y)/3)$ has modulus
$3^{-b}$, by summing in $y$ first. The constant-frequency term
of the indicator is $(1+O(2\cdot 3^{-b}))/3$, with error at most
$2\cdot3^{-b}/3$. For nonzero $\xi$ the constant character of
$\F_3$ contributes zero, giving the bound by division.
The remaining assertions follow from
\[
        Q_b(v+jh)= Q_b(v)+j B_b(v,h)+j^2 Q_b(h)
\]
and the fact that the kernel of a linear functional has
proportion at least $1/3$.
\end{proof}

Write $Z=\T^\N$ with Haar probability, and write $x_b$ for
block $b$ of $x\in Z$. All finite-dimensional torus distances
use the maximum of the circle distances. The digit of a
coordinate $s$ is $\floor{3\{s\}}\in\F_3$, where $\{s\}\in[0,1)$.
The digit vector of a block is denoted by $v_b(x)$.
Adding $h/3$ to the digit coordinates advances this vector by $h$.

Set $\eta_b=2^{-b-25}$ and $\epsilon_b=\eta_b/(100b)$.
In each digit coordinate call $0,1/3,2/3$ the cuts. Let
$Z_\star$ be the set of $x$ at which every digit coordinate
has distance at least $\epsilon_b$ from its cuts in its block.
With $\epsilon_b$ replaced by
$2\epsilon_b$ or $3\epsilon_b$ the resulting set still has
measure at least $1-\sum_b\eta_b$ by a union bound. In each of
the three sets the digit vectors remain independent and uniform
under the conditional measure, by translation by thirds.

Using the representatives $0,1,2$ of the field elements, let
$R_b$ be a real Lipschitz function of the digit coordinates alone
agreeing with $Q_b(v_b(x))/3$ whenever those coordinates have
distance at least $\epsilon_b$ from the cuts. The prescribed
pieces are separated by $2\epsilon_b$, so the real Lipschitz
extension formula suffices. Define
\[
 L_b(x_b)=R_b(x_b)+w(x_{b,*}),\qquad
 w(s)=\tfrac1{100}\sin(2\pi s),\qquad
 C_b=10/\epsilon_b,\qquad \delta_b=\frac{\eta_b}{100 C_b}.
\]
Here $C_b$ bounds $\Lip(L_b)$ and $\delta_b<\epsilon_b/10$.
The extra coordinate will ensure ergodicity.

\subsection{Time blocks and the skew product}
We record the properties of a rotation vector $\alpha\in Z$
and endpoints $N_0<N_1<\cdots$ that we need for the construction
of the dynamical system. Section~\ref{AP:E:sec:scales} chooses them
with additional separation conditions for the sampling argument.
Use positive real representatives for the coordinates of $\alpha$.
Require rational independence of $1$ and all finite lists of these
coordinates, and
\begin{equation}\label{AP:E:eq:tail0}
                 N_b\sum_{c>b}C_c\|\alpha_c\|_\infty<2^{-b},
\end{equation}
where $\alpha_c$ here is block $c$ and the norm takes real
representatives. Also require multiples $s_b$ of $b!$ with
$b<s_b<N_b$ for which
\begin{equation}\label{AP:E:eq:fibre}
 \sum_{c\le b} C_c\|s_b\alpha_c-u_c\|_{\T^{2c+1}}<2^{-b}.
\end{equation}
For this display only, $u_c=0$ except for the extra coordinate
of block $b$, where it is $1/2$.

On $X=Z\times\T$ with product Haar probability $\mu$ take
\begin{equation}\label{AP:E:eq:skew}
  S(x,z)=(x+\alpha,z+\varphi_1(x)),\qquad
  \varphi_n(x)=\sum_{c\ge1}
                 \big(L_c(x_c+n\alpha_c)-L_c(x_c)\big).
\end{equation}
The series converges uniformly for each integer $n$, by
\eqref{AP:E:eq:tail0}. Telescoping gives precisely $\varphi_n$ for
the fibre addition in $S^n$. This is an invertible continuous
map preserving $\mu$. It is distal. Distinct base points stay
at fixed positive distance in a translation-invariant product
metric, and points with the same base keep their fibre distance.

\begin{lemma}\label{AP:E:lem:unique}
Every positive power of $S$ is minimal and uniquely ergodic.
\end{lemma}
\begin{proof}
Fix $k\ge1$. Any $S^k$-invariant probability projects to Haar
on $Z$ by rational independence. For $l\in\Z\setminus\{0\}$ let
$v_l(x)$ be the conditional integral of $e(lz)$ over the fibre.
For every multiple $n$ of $k$,
\[
                v_l(x+n\alpha)=v_l(x)e(l\varphi_n(x))
                    \quad\text{almost everywhere}.
\]
The modulus is constant almost everywhere by ergodicity on $Z$.
If nonzero, normalize it to one. Take $n=s_b$, divisible by $k$
for large $b$. The shifts $s_b\alpha$ tend to zero in the product
topology, so the left side converges to $v_l$ in $L^2$ by
continuity of translations. But \eqref{AP:E:eq:fibre} and
\eqref{AP:E:eq:tail0} give, uniformly in $x$,
\[
   \varphi_{s_b}(x)=w(x_{b,*}+1/2)-w(x_{b,*})+o(1).
\]
The law of the main term is fixed and is not supported on
$l^{-1}\Z$. This is a contradiction. Thus the conditional fibre
law is Haar, proving uniqueness. A nonempty closed invariant
subset supports an invariant probability, so full support of
$\mu$ gives minimality.
\end{proof}

For $t\in\{0,1\}$ a \emph{centre of level $t$ at stage $b$}
has in every block $c\le b$ the vector $(h_c/3,0)$, with
$Q_c(h_c)=0$ for $c<b$ and $Q_b(h_b)=t$. Call $N_{b-1}<n\le N_b$
a \emph{time of level $t$} if $n\alpha$ is within $\delta_c$
of such a centre in each block $c\le b$.

\begin{lemma}\label{AP:E:lem:detect}
Let $I=[0,1/12]\subset\T$, $E=Z\times I$ and $E_*=Z_\star\times I$.
For all sufficiently large $b$ and every time of level $t$,
\[
 \begin{array}{ll}
 t=0: & A(n)\ge 1/50,\\
 t=1: & A(n)\le 1/1000,\qquad
             E_*\cap S^{-n}E_*\cap S^{-2n}E_*=\varnothing .
 \end{array}
\]
The same bounds on $A(n)$ hold for the triple correlation of
a continuous function of $z$ taking values in $[0,1]$, supported
on $I$ and equal to one on $[1/2000,1/12-1/2000]$.
\end{lemma}
\begin{proof}
Suppose first that $x$ has clearance $2\epsilon_c$ from the
cuts in each block $c\le b$. Then the shifts by $jn\alpha$
for $j=1,2$ advance the digits by $jh_c$ and leave clearance at
least $\epsilon_c$. This applies outside a set of measure at most
$\sum\eta_c$. The same digit identity holds if all three base
points lie in $Z_\star$, since the starting clearance alone
is enough to prevent a digit error and the other two clearances
guarantee the specified formula for $R_c$.

Modulo one, the two increments are therefore
\begin{equation}\label{AP:E:eq:increments}
 \varphi_{jn}(x)=
      \frac{j}{3}\sum_{c\le b}B_c(v_c(x),h_c)+\frac{j^2t}{3}
                     +\text{an error of magnitude at most }1/10000.
\end{equation}
Indeed the contributions of $w$ are bounded in sum by
$2\sum C_c\delta_c$, and the tail costs at most $2^{1-b}$.
For $t=1$ the second fibre difference thus has circle norm
at least $1/3-3/10000$. For any three points in $I$ the
corresponding norm is at most $1/6$. This proves both assertions
for level one.

For $t=0$ the sum of the linear forms in \eqref{AP:E:eq:increments}
vanishes over $\F_3$ with conditional probability at least $1/3$
on the set of clearance $2\epsilon_c$. For such $x$ all
$z\in [1/1000,1/12-1/1000]$ contribute one, giving the claimed
lower bound. The same argument works for the continuous function.
\end{proof}

\section{Sampling times in each block}\label{AP:E:sec:scales}

Hereafter $i$ indexes a single coordinate, $c(i)$ its block,
and $\alpha^{(i)}$ its rotation speed. We write $\alpha_{\le b}$
for the first $d_b$ coordinates. In asymptotic estimates $b\to\infty$
and the letter $t$ can mean either level, varying arbitrarily
with $b$.

\subsection{Kernels with small support}
For a coordinate $i$ of block $c$ let $K_i$ be the triangular
probability density on $\T$ given by
\[
       K_i(u)=\delta_c^{-1}(1-\|u\|_{\T}/\delta_c)_+.
\]
It is the convolution of two normalized intervals of width
$\delta_c$ centred at zero. Thus
\begin{equation}\label{AP:E:eq:sinc}
 \widehat K_i(k)=\left(\frac{\sin(\pi k\delta_c)}
                                 {\pi k\delta_c}\right)^2,
 \qquad \widehat K_i(0)=1 ,
\end{equation}
using the limiting value at zero. Let $V_i=\delta_c^{-2}$
be its Lipschitz constant. Pick integers $D_i\ge1$ with
$D_i\le 2^{O(c+1)}$ so large that for all $R\ge1$
\begin{equation}\label{AP:E:eq:trunc}
 \sum_{|k|>RD_i}|\widehat K_i(k)|
               \le 2^{-c-5}/((2c+1)R)=:\zeta_i/R.
\end{equation}
This is possible by the bound $O(1/(\delta_c^2 RD_i))$.

At stage $b$ take a random centre $\theta$ of level $t$ by
choosing its blocks independently, using $\lambda_{c,0}$
for $c<b$ and $\lambda_{b,t}$ for the last block. Define
\[
 W_b^t(z)=\E_\theta\prod_{i\le d_b}K_i(z_i-\theta_i),
                  \qquad z\in\T^{d_b}.
\]
This is a probability density. If $W_b^t(n\alpha_{\le b})>0$
in the time block, then $n$ is a time of level $t$.
Write $W_b^t(n)$ for this evaluation when the argument is an
integer. Both the supremum and the Lipschitz constant of $W_b^t$
are at most $2^{O((b+1)^3)}$, by the product rule for differences.
We will use the better integrated estimate
\begin{equation}\label{AP:E:eq:translation}
 \int|W_b^t(z+h\alpha_{\le b})-W_b^t(z)|\,dz
             \le \sum_{i\le d_b}V_i\|h\alpha^{(i)}\|_{\T}.
\end{equation}
Indeed, telescope the product at a fixed centre. All factors
except the changed one integrate to one.

\subsection{Choosing all time scales}
We give explicit scale separations to handle short prefixes of
long blocks. No significance attaches to the numerical exponents.
Set
\[
 u=b+100,\qquad \kappa_b=2^{-u^{14}},\qquad B_b'=2^{u^5}.
\]
Use the same formula for $\kappa_0$. We will sample times with
probability $\kappa_b W_b^t(n)$ and use intervals of $B_b'$
consecutive integers to correlate the sampling decisions.
The large drop in sampling density at a boundary allows the new
rotation coordinates time to spread before their contribution
to the sample matters.

Choose the endpoints to satisfy
\begin{align}
 &N_b\ge N_{b-1}^2,\qquad N_{b-1}\ge2^{u^{30}},\label{AP:E:eq:Ngrowth}\\
 &D(j)\ge10/\kappa_b\quad\text{for every integer }
                        j\ge\kappa_{b-1}N_{b-1}/3.\label{AP:E:eq:envelope}
\end{align}
The choice of $N_{b-1}$ will be made after all coordinates through
block $b-1$ and before any in block $b$. In the new block choose
positive speeds in the interval $(r_b/2,r_b)$, where
\begin{equation}\label{AP:E:eq:separation}
 r_b=\frac{2^{-u^{11}}}{N_{b-1}},\qquad
 \Delta_b=\frac{2^{-2u^{11}}}{N_{b-1}},
\end{equation}
so that
\begin{equation}\label{AP:E:eq:nores}
   \|k\cdot\alpha_{\le b}\|_\T\ge\Delta_b
      \quad (k\in\Z^{d_b},\quad 0<\|k\|_\infty\le 2^{u^6}).
\end{equation}
For combinations involving only old coordinates this is secured by
enlarging $N_{b-1}$, using rational independence. For a new
combination, draw the new speeds independently and uniformly in
their intervals. Conditioning on all but a new coordinate with
nonzero coefficient gives failure probability $O(\Delta_b/r_b)$
by counting integer translates of an interval. There are at
most $2^{O(u^8)}$ combinations. The union bound works, and
rational independence including $1$ holds almost surely.
Here and below finitely many initial inequalities can be secured
by increasing the fixed offset $100$ throughout.

After choosing the speeds through block $b$, let $e_b>0$ be the
minimum distance to zero modulo one among the nonzero integer
combinations on that prefix with $|k_i|\le bD_i$. Impose the
tail requirement
\begin{equation}\label{AP:E:eq:tail}
 \sum_{i>d_b}(D_i+V_i+C_{c(i)})\alpha^{(i)}
         <\min\{2^{-b}/N_b,e_b/(2b)\}.
\end{equation}
Indeed the left side is bounded by
$N_b^{-1}\sum_{c>b}2^{O(c+1)-(c+100)^{11}}$ by
\eqref{AP:E:eq:separation}. This gives the first bound and allows
the second by enlarging $N_b$. This also proves \eqref{AP:E:eq:tail0}.

By Kronecker's theorem applied to the finite prefix, take $s_b$
as in \eqref{AP:E:eq:fibre} and a positive integer $H_b>b$ with
\begin{equation}\label{AP:E:eq:H}
                \sum_{i\le d_b}V_i\|H_b\alpha^{(i)}\|_{\T}<2^{-b}.
\end{equation}
Finally choose $N_b$ larger than both integers, meeting all lower
bounds including those for the next stage. This is a recursion,
since no condition on $N_b$ uses the actual future speeds. In
particular
\begin{equation}\label{AP:E:eq:rigidbound}
 P(h):=\sum_i V_i\|h\alpha^{(i)}\|_{\T}<\infty
          \quad(h\in\Z),\qquad P(H_b)\longrightarrow0 .
\end{equation}

\subsection{Estimates for every prefix}
Use the interval $J_b(m)=(N_{b-1},N_{b-1}+m]\cap\Z$ of length
$0\le m\le N_b-N_{b-1}$, and put
\[
             P_b(m)=\kappa_{b-1}N_{b-1}+\kappa_b m.
\]
The first term is the approximate number of samples already
collected. All little-oh errors relative to $P_b(m)$ in this
section are uniform in $m$.

If $F_b:\T^{d_b}\to\C$ has both supremum and Lipschitz
seminorm at most $2^{O(u^3)}$, then
\begin{equation}\label{AP:E:eq:prefix}
 \kappa_b\sum_{n\in J_b(m)}F_b(n\alpha_{\le b})
              =\kappa_b m\int F_b+o(P_b(m)).
\end{equation}
For a proof, convolve in every coordinate with the Fej\'er
probability kernel of order $Q=2^{u^6-2}$. Its first absolute
moment is $O((\log Q)/Q)$ by integrating the bound
$\min(Q,1/(4Q\|x\|_{\T}^2))$. Thus the sup norm error is at most
$O(d_b\Lip(F_b)\log Q/Q)=o(1)$. For the trigonometric polynomial
every nonconstant term sums over the interval to magnitude at
most the coefficient magnitude divided by $2\Delta_b$ by
\eqref{AP:E:eq:nores}. There are at most $2^{O(u^8)}$ terms and the
coefficient magnitudes are at most $\|F_b\|_\infty$. Use
\begin{equation}\label{AP:E:eq:densitygap}
      \frac{\kappa_b 2^{O(u^8)}}{\Delta_b}
                            = o(\kappa_{b-1}N_{b-1}),
\end{equation}
which follows from $u^{14}-(u-1)^{14}\gg u^{13}$.
This proves \eqref{AP:E:eq:prefix}, in particular for $W_b^t$ and
for its absolute translation difference in \eqref{AP:E:eq:translation}.

We now identify the limiting character averages, including
characters involving infinitely many blocks. Let
\[
 \mathcal K=\{k\in\Z^\N:\ \sup_i |k_i|/D_i<\infty\},\qquad
 \Phi(k)=\sum_i k_i\alpha^{(i)}\pmod1 .
\]
This homomorphism is well-defined by \eqref{AP:E:eq:tail} and is
injective. Indeed for a nonzero $k$ choose $b$ larger than the
displayed supremum and containing a nonzero coordinate. The
partial sum is at distance at least $e_b$ from an integer and
the tail has size less than $e_b/2$.

\begin{lemma}\label{AP:E:lem:fourier}
For every fixed $\beta\in\T$ there is a number $c_\beta$,
independent of the choices of $t$, such that
\begin{equation}\label{AP:E:eq:FourierAvg}
     \kappa_b\sum_{n\in J_b(m)} W_b^t(n)e(n\beta)
                =\kappa_b m c_\beta + o(P_b(m)).
\end{equation}
If $\beta\notin\Phi(\mathcal K)$ then $c_\beta=0$.
For $\beta=\Phi(k)$,
\begin{equation}\label{AP:E:eq:product}
 c_\beta=\prod_i\widehat K_i(k_i)
                \prod_{c\ge1}\E_{h\sim\lambda_{c,0}}
                                e(k_{c,\mathrm{dig}}\cdot h/3),
\end{equation}
where $k_{c,\mathrm{dig}}$ uses only digit coordinates in the block.
\end{lemma}
\begin{proof}
Suppose first $\beta=\Phi(k)$. By \eqref{AP:E:eq:tail}, for all
$n\le N_b$ the phase $e(n\beta)$ differs from the phase of the
truncated vector by $o(1)$. This costs $o(P_b(m))$ by positivity
and \eqref{AP:E:eq:prefix} for $W_b^t$. The function
$W_b^t(z)e(k_{\le b}\cdot z)$ obeys the same growth requirements
in \eqref{AP:E:eq:prefix} because $k$ is fixed in $\mathcal K$.
Its integral factors as in \eqref{AP:E:eq:product}, truncated at $b$
and with the last quadratic level $t$. The first product converges
by \eqref{AP:E:eq:sinc}. If infinitely many digit blocks have nonzero
residues modulo three, the second product tends to zero by
Lemma~\ref{AP:E:lem:trits}. Otherwise all sufficiently late factors
equal one for both choices of $t$. This proves the formula.

For the other case, fix an integer $R\ge1$. In $K_i$ keep the
frequencies $|k|\le RD_i$, add the constant $\zeta_i/R$ and
divide by $1+\zeta_i/R$. By \eqref{AP:E:eq:trunc} this gives a
nonnegative trigonometric probability density $K_{i,R}$ with
$K_i\le(1+\zeta_i/R)K_{i,R}$. It has supremum bounded by
$1+\|K_i\|_\infty$ and Lipschitz constant $2^{O_R(c(i)+1)}$,
by summing its Fourier series. Make the same replacements in
$W_b^t$, giving $W_{b,R}^t$. Since $\sum\zeta_i<\infty$,
\[
                 W_b^t\le (1+C/R)W_{b,R}^t.
\]
Both functions have integral one and satisfy \eqref{AP:E:eq:prefix}.
The weighted sum of the absolute difference on a prefix, with
weight $\kappa_b$, is therefore at most
$2C\kappa_b m/R+o_R(P_b(m))$. Here we bounded the positive
part first and used the difference of the sums.

The image under $\Phi$ of $|k_i|\le RD_i$ is compact by uniform
convergence. It stays a positive distance from $-\beta$, because
$\beta\notin\Phi(\mathcal K)$. All frequencies of the truncated
weight occur in this compact set upon evaluation at $n\alpha$.
After multiplication by $e(n\beta)$, the geometric sum bound is
therefore uniform in $b$ for fixed $\beta,R$. The sum of the
absolute coefficients is at most $2^{O_R(u^3)}$ by counting
the modes and using positivity and integral one. This gives
$o_R(P_b(m))$ after scaling by $\kappa_b$, by \eqref{AP:E:eq:Ngrowth}.
Now let $R$ tend to infinity.
\end{proof}

\section{Selecting a single increasing sequence}\label{AP:E:sec:select}

Fix any sequence of levels $t_b\in\{0,1\}$. We will need
two choices, one alternating and one constant. Our use of
compactly supported kernels means that every selected time
has its prescribed level, without any exceptional set of times.

Write $\tau_h$ for translation by $h$ on measures on $\Z$.
We take total variation to be the full norm of a signed
measure, the sum of the absolute masses in the discrete case.

\begin{proposition}\label{AP:E:prop:sampling}
There is an increasing sequence $a_j$ of the stated growth,
using only times of the prescribed levels and no times in
any given finite initial set of blocks. For
$\sigma_J=J^{-1}\sum_{j\le J}\delta_{a_j}$ one has
\begin{align}
   &\int e(n\beta)\,d\sigma_J(n)\longrightarrow c_\beta
                                      &&(\beta\in\T),\label{AP:E:eq:freqconv}\\
   &\limsup_{J\to\infty}\|\tau_h\sigma_J-\sigma_J\|_{\tv}
                        \le P(h) &&(h\ge1).\label{AP:E:eq:TV}
\end{align}
Moreover at the end of each block the proportion of selected
integers coming from that block tends to one.
\end{proposition}

\begin{proof}
The large gap between $N_{b-1}$ and $N_b$ makes the last
assertion natural. The main issue is that the averages must
converge even when we stop very early in a new block.

\emph{Selection rule.} In each sufficiently late block
partition the integers into consecutive intervals of length
$B_b'$ with a possibly shorter final one. Give each interval
an independent uniform variable $U$ on $[0,1]$. Put
\[
               Y_n=\one_{\{U<\kappa_b W_b^{t_b}(n)\}}
\]
using the same variable throughout its interval. The threshold
is at most one by the sup norm bound. In particular
$\E Y_n=\kappa_b W_b^{t_b}(n)$. For two times in the same
interval the probability of disagreement is exactly the
absolute difference of their thresholds. It is this last
property that we need in addition to the means.

\emph{Controlling all prefixes.} We can fix the choices so that
for every prefix $J_b(m)$ the two sums
\begin{equation}\label{AP:E:eq:two}
 \sum_{n\in J_b(m)}Y_n e(n\beta),\qquad
 \sum_{\substack{n,n+h\in J_b(m)}} |Y_n-Y_{n+h}|
\end{equation}
differ from their expectations by $o(P_b(m))$, simultaneously
for $\beta\in\T$ and integers $1\le h\le b$. In fact each real
or imaginary part involves at most $m/B_b'+1$ independent
variables. Changing one alters the sum by at most $4B_b'$.
The bounded differences inequality bounds the probability of
error greater than $P_b(m)/b$ by
\[
             4\exp\left(-\frac{cP_b(m)^2}
                          {b^2 B_b'(m+B_b')}\right)
\]
with absolute $c>0$. This estimate also follows by exposing the
variables successively and applying the exponential martingale
bound to the conditional means.

For $x=N_{b-1}+m$ use a mesh of spacing $x^{-4}$ on $\T$.
The interpolation error for the first sum and its expectation
is $O(x^{-2})$, by summing the Lipschitz constants of the phases.
Since $P_b(m)\ge\kappa_b x$ and $B_b'\le N_{b-1}$, the total
failure probability in a block is bounded by
\[
    C\sum_{x\ge N_{b-1}}(x^4+b)
       \exp\left(-c'\frac{\kappa_b^2 x}{b^2 B_b'}\right)=o(1).
\]
Indeed $\kappa_b^2/(b^2B_b')\ge N_{b-1}^{-1/2}$ for large $b$
by \eqref{AP:E:eq:Ngrowth}, so the tail is dominated by a polynomial
times $\exp(-c'\sqrt{x})$. A good deterministic choice can
therefore be made in each late block.

\emph{Expectations.} By Lemma~\ref{AP:E:lem:fourier} the first
sum in \eqref{AP:E:eq:two} equals
$\kappa_b m c_\beta+o(P_b(m))$ for each fixed $\beta$.
For fixed $h>0$ the second sum is at most
\begin{equation}\label{AP:E:eq:tvblock}
                        \kappa_b m P(h)+o(P_b(m)).
\end{equation}
Indeed the expectation for pairs in a common interval is
bounded by the sum over the prefix of the absolute differences
of the thresholds. Apply \eqref{AP:E:eq:prefix} and
\eqref{AP:E:eq:translation}. At most $h(1+m/B_b')$ pairs cross
an interval boundary. Each costs in expectation at most
$2\kappa_b\|W_b^{t_b}\|_\infty$, and the total extra cost is
$o(P_b(m))$ by \eqref{AP:E:eq:densitygap} and
$\|W_b^{t_b}\|_\infty/B_b'\to0$.

\emph{Concatenation.} Taking $\beta=0$ gives $c_0=1$. Since
$N_{b-1}=o(\kappa_b N_b)$ by \eqref{AP:E:eq:Ngrowth}, the total
count through $N_b$ is $(1+o(1))\kappa_b N_b$, almost all in
that last block. Likewise the sum through $N_b$ at a fixed
frequency is $\kappa_b N_b(c_\beta+o(1))$. Combining the counts
and sums through $N_{b-1}$ with the prefix estimate proves
\eqref{AP:E:eq:freqconv}. The total count through $N_{b-1}+m$ is
$(1+o(1))P_b(m)$. For \eqref{AP:E:eq:TV} combine \eqref{AP:E:eq:tvblock}
for the preceding full block and the new prefix. Earlier times
cost at most $2N_{b-2}=o(\kappa_{b-1}N_{b-1})$, and cutting at
the interval endpoints costs only $O(h)$. Divide by the count.

At the $j$th selected time $x=a_j$ in block $b$ these estimates
give, eventually,
\[
           \tfrac12\kappa_b x\le j\le 2\kappa_{b-1}x,\qquad
                    j\ge\tfrac13\kappa_{b-1}N_{b-1}.
\]
Equation~\eqref{AP:E:eq:envelope} now gives $x\le jD(j)$, while
$\kappa_{b-1}\to0$ gives $x/j\to\infty$.
\end{proof}

\section{Limits on rotations and nilrotations}\label{AP:E:sec:limits}

The next two steps apply to any sequence of finitely supported
positive measures $\sigma_J$ on $\Z$ satisfying
\eqref{AP:E:eq:freqconv} and \eqref{AP:E:eq:TV}. Their total masses tend
to one. For rotation by $a$ on a compact abelian Lie group $U$
we take the initial point to be zero.

\begin{lemma}\label{AP:E:lem:horizontal}
Suppose $\Z a$ is dense in $U$. Then
$\sum_n\sigma_J(n)\delta_{na}$ converges weakly to a probability
with a continuous density for Haar measure, bounded below by a
positive constant on some neighbourhood of zero.
\end{lemma}
\begin{proof}
Every character average has a limit by \eqref{AP:E:eq:freqconv},
so there is a unique weak limit. Call it $\nu$.
Write characters additively, taking values in $\T$. The map
$\chi\mapsto\chi(a)$ is injective on the finitely generated
group $\widehat U$. We will describe the part of this group
that can contribute to $\nu$.

Let $\Lambda$ consist of characters with
$\chi(a)=\Phi(k)$ for $k\in\mathcal K$ satisfying
\begin{equation}\label{AP:E:eq:K}
  k_{c,\mathrm{dig}}\equiv0\pmod3\text{ for all sufficiently large }c,
  \qquad
                    \sum_i k_i^2\delta_{c(i)}^2<\infty.
\end{equation}
By injectivity of $\Phi$ the representing vector is unique.
These conditions define a subgroup. The Fourier averages vanish
off $\Lambda$. Indeed a failure of the first condition makes the
digit product in \eqref{AP:E:eq:product} zero. For the other use
\[
        1-\left(\frac{\sin \pi v}{\pi v}\right)^2
                          \ge c\min(1,v^2)
\]
for an absolute $c>0$, by the expansion at zero and strict
inequality elsewhere. This handles even the case of unbounded
terms $k_i\delta_{c(i)}$.

The group $\Lambda$ is finitely generated as a subgroup of
$\widehat U$, and torsion free since it embeds in $\mathcal K$.
Choose a basis $\chi_1,\ldots,\chi_r$, represented by
$k^1,\ldots,k^r$. The map
\[
             \pi:U\longrightarrow\T^r,\qquad
             y\longmapsto(\chi_1(y),\ldots,\chi_r(y))
\]
is onto since no nonzero integer character annihilates its
image. If $r=0$, $\nu$ is Haar. Otherwise, vanishing of all
Fourier coefficients off $\Lambda$ means $\nu$ is invariant by
the kernel of $\pi$. Thus a continuous density for $\pi_*\nu$
pulls back to the desired density.

Here is the probability law of $\pi_*\nu$. Independently
choose centred real variables $Z_i$ with the triangular densities
$K_i$ on $[-\delta_{c(i)},\delta_{c(i)}]$ and, independently of
them, digit vectors $h_c\sim\lambda_{c,0}$. Take the vector with
coordinates, modulo one,
\begin{equation}\label{AP:E:eq:realization}
       \sum_i k_i^j Z_i+
       \sum_c k^j_{c,\mathrm{dig}}\cdot h_c/3,\qquad 1\le j\le r .
\end{equation}
The first sum converges in $L^2$ by \eqref{AP:E:eq:K}, and only
finitely many terms of the second matter modulo one. Its
character averages are exactly \eqref{AP:E:eq:product} for the
integer combinations of the $\chi_j$, proving the assertion.

Choose $r$ indices $i$ on which the matrix $(k_i^j)$ has
nonzero determinant. Such a minor exists since the integer rows
are independent over $\Q$. The contribution of just these $Z_i$
has a continuous density on $\T^r$ positive near zero, by a
linear change of variables and periodization. The independent
remaining contribution has zero in its support. Indeed there is
positive probability of zero for the finitely many relevant
digit vectors, and a sufficiently long finite prefix of remaining
$Z_i$ can be taken arbitrarily small with positive probability.
The independent tail is small with high probability by $L^2$
convergence. Convolution proves continuity and positivity at zero,
hence also a positive lower bound near zero.
\end{proof}

\subsection{A rigidity argument for measures}
For an ergodic nilsystem write $a$ for the translating element
and $G_i$ for the lower central series, $G_1=G$. We use the
standard presentation $G=\langle G^0,a\rangle$. Indeed that open
subgroup acts transitively since its orbits are open and it
contains the dense orbit of the initial point. One can then
use the standard covering presentation with simply connected
identity component. These changes preserve the topological
system and Haar probability. We use the usual nilmanifold facts
that $G_i$ are closed, connected and rational for $i\ge2$ in
this presentation, and the horizontal rotation is the factor
\[
                    U=G/(G_2\Gamma).
\]
See \cite[Section 2.1]{AP:E:Sh} and \cite[Section 2]{AP:E:ARS}.
We use the fact that every bounded $f$ orthogonal to this
horizontal factor satisfies
\begin{equation}\label{AP:E:eq:mix}
                    \int f(R^n y)\overline{f(y)}\,dm_Y(y)
                                        \longrightarrow0
                             \quad(n\to\infty).
\end{equation}
This is \cite[Theorem 1.6 and Proposition 2.3]{AP:E:ARS}, also
\cite[Theorem 3.7]{AP:E:FK} and \cite[Theorem 1.8]{AP:E:Sh}.
Only this two-function correlation result is required.

\begin{lemma}\label{AP:E:lem:rigid}
Let $\lambda$ be a probability on an ergodic nilsystem $Y$,
projecting to $\rho\,dm_U$ on the horizontal factor
$\pi_Y:Y\to U$ with $\rho$ bounded. If $H_j\to\infty$ and
\[
                \|(R^{H_j})_*\lambda-\lambda\|_{\tv}\to0,
\]
then $\lambda=(\rho\circ\pi_Y)m_Y$.
\end{lemma}
\begin{proof}
First suppose $\lambda$ has a bounded density $p$. Total
variation convergence gives convergence of $p\circ R^{-H_j}$
to $p$ in $L^1$, hence in $L^2$ by boundedness. Conditional
expectation onto the horizontal factor commutes with $R$.
Consequently $f=p-\rho\circ\pi_Y$ is also rigid in $L^2$.
Its correlation in \eqref{AP:E:eq:mix} along $H_j$ tends to
$\|f\|_2^2$, so $f=0$.

We remove the density assumption by induction on the step.
The assertion for a rotation is immediate. At step $s\ge2$,
the last central torus $V=G_s/(G_s\cap\Gamma)$ acts on $Y$ by
translations. The projection to $Y/V$ is an ergodic nilsystem
of smaller step with the same horizontal factor. Its projected
law has the asserted density by induction, since total variation
cannot increase under projection.

Average the translates of $\lambda$ by $v\in V$ against a
nonnegative continuous probability density $p_0$ on $V$.
The result is still rigid in total variation, by centrality.
It has the same horizontal projection and is dominated by
$\|p_0\|_\infty(\rho\circ\pi_Y)m_Y$. To see this, replace the
density by its upper bound and average over the whole torus.
Haar averaging fills each fibre uniformly, and the induced
measure on $Y/V$ has already been identified. The bounded-density
case therefore identifies every such smoothing with
$(\rho\circ\pi_Y)m_Y$. Let the densities on $V$ form an
approximate identity and take weak limits.
\end{proof}

\begin{proposition}\label{AP:E:prop:nil}
For any niltranslation $R$ and any $y$, the orbital measures
$\sum_n\sigma_J(n)\delta_{R^n y}$ converge weakly on the orbit
closure to a probability with continuous density relative to its
Haar measure. This density is bounded below by a positive constant
in some relative neighbourhood of $y$. The limit depends only
on the character limits $c_\beta$, the system and $y$.
\end{proposition}
\begin{proof}
The orbit closure with this translation is an ergodic nilsystem
by the orbit closure theorem of Leibman, in the form
\cite[Lemma 2.9]{AP:E:Sh} and \cite[Proposition 1.1]{AP:E:ARS}.
Work on this closure, translating the horizontal origin to
the initial point. Lemma~\ref{AP:E:lem:horizontal} identifies the
horizontal projection of every subsequential limit $\lambda$.
For each fixed $h\ge1$, weak lower semicontinuity of the
total variation norm gives
\[
                 \|(R^h)_*\lambda-\lambda\|_{\tv}\le P(h).
\]
Here \eqref{AP:E:eq:TV} applies before passage to the limit. Only now
do we take $h=H_b$ and let $b$ tend to infinity. By
\eqref{AP:E:eq:rigidbound} and Lemma~\ref{AP:E:lem:rigid} there is only
one possible limit, and it has the asserted density.
\end{proof}

On an ergodic nilsystem the orbit closure is the whole space.
Thus every bounded symbol with Haar-null discontinuity set has
convergent integrals against these orbital measures, by the
criterion for convergence of integrals under weak convergence.
Equivalently, one can squeeze between semicontinuous envelopes
which agree off the discontinuity set. This conclusion requires
no common rate over the systems or the symbols.

\section{Consequences for convergence and recurrence}

\begin{proof}[Proof of Theorem~\ref{AP:E:thm:main}]
Take $t_b=0$ for even $b$ and $t_b=1$ for odd $b$ in
Proposition~\ref{AP:E:prop:sampling}. Start late enough to use
Lemma~\ref{AP:E:lem:detect}. Proposition~\ref{AP:E:prop:nil} gives part 1.
For part 2 and continuous $f_i$, consider the product translation
$(R_1,\ldots,R_\ell)$ on $Y^\ell$ with starting point
$(y,\ldots,y)$. The product symbol is continuous. The same
proposition gives convergence at every $y$, hence in $L^2$
by bounded convergence. For bounded measurable $f_i$ take
continuous $L^2$ approximants with the same sup bounds.
Changing one factor changes the averages in $L^2$ by at most
its $L^2$ approximation error times the
other bounds, by invariance of $m_Y$. This proves the assertion
by telescoping. Finally the end-of-block assertion of
Proposition~\ref{AP:E:prop:sampling} and Lemma~\ref{AP:E:lem:detect}
give both inequalities in part 3. Lemma~\ref{AP:E:lem:unique} gives
the claimed properties of the system.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{AP:E:thm:rec}]
Take instead $t_b=1$ for all $b$, again starting sufficiently
late. This gives the same convergence properties and exactly
the required nonrecurrence for $E_*$ by Lemma~\ref{AP:E:lem:detect}.
For either choice of levels, $\Phi(\mathcal K)$ contains no
nonzero torsion element, since $\Phi$ is injective on a
torsion-free group. All nonconstant rational character averages
therefore tend to zero. This is uniform distribution in every
finite cyclic quotient.

We verify positive multiple recurrence on nilsystems. Take a
Borel representative for $B$, which leaves all the integrals
unchanged by measure preservation. Write
$\lambda_y$ for Haar measure on the orbit closure of
$(y,\ldots,y)$ under $(R_1,\ldots,R_\ell)$, and $\nu_y$ for
the corresponding sampling limit in Proposition~\ref{AP:E:prop:nil}.
Both families are measurable in $y$ as weak limits of the
ordinary and sampled empirical distributions, respectively.
For the ordinary averages we used unique ergodicity on each
orbit closure. The integrated laws
\[
         dm_Y(y)\,d\lambda_y,\qquad dm_Y(y)\,d\nu_y
\]
have all coordinate marginals $m_Y$, by invariance. Accordingly
the integral of any product of bounded measurable coordinate
functions against either law equals the limit of the corresponding
averages of integrals. First use continuity and then approximate
in $L^1$, telescoping as above.

For a countable topological basis of open sets $U\subset Y$,
we claim that for almost every $y\in B$,
\begin{equation}\label{AP:E:eq:densitypoint}
      y\in U\quad\Longrightarrow\quad
                   \lambda_y((U\cap B)^\ell)>0
               \qquad\text{for every such }U .
\end{equation}
Otherwise some basis member would give a positive-measure set
$B'\subset U\cap B$ where this probability vanishes.
Then $\int_{B'}\lambda_y((B')^\ell)\,dm_Y(y)=0$. This integral
is the limit of the ordinary multiple recurrence averages of
$B'$, contradicting the positive lower limit in the multiple
recurrence theorem of Furstenberg and Katznelson
\cite[Theorem A]{AP:E:FKatz} for commuting transformations, including
the identity as one of the transformations.

By Proposition~\ref{AP:E:prop:nil}, $\nu_y$ dominates a positive
multiple of $\lambda_y$ on some relative neighbourhood of
$(y,\ldots,y)$. Choose a basis member $U$ containing $y$ whose
$\ell$th power, intersected with the orbit closure, lies in
this neighbourhood. Equation~\eqref{AP:E:eq:densitypoint} yields
$\nu_y(B^\ell)>0$ for almost every $y\in B$. Integration over
$B$ proves the result.
\end{proof}

\begin{remark}
In particular, a set of integers of positive density can have
no three-term progression with a difference $b_j$. For example
take the return times to $E_*$ of a point generic for the
indicator under $S$, using the ergodic theorem. Conversely, on
any nilrotation the sample has positive limiting lower frequency
in each open neighbourhood of the starting point, by
Proposition~\ref{AP:E:prop:nil}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{AP:E:thm:weights}]
A signed difference of the two sampling laws cancels their
common nilsequence limit. We make the difference far enough
inside each block to control every ordinary prefix without
the thinning factor $\kappa_b$.

For even $b$ put $J_b^*=N_{b-1}2^{u^{13}}$ and set
\[
       w_n=W_b^0(n)-W_b^1(n)\quad (J_b^*< n\le N_b).
\]
Set $w_n=0$ elsewhere. The asserted eventual bound follows
from \eqref{AP:E:eq:envelope} and the sup bounds for the kernels.

For $t=0,1$ consider a prefix $(J_b^*,J_b^*+m]$ of the
nonzero part of this block, with $m\ge J_b^*/b$. The measures
\[
          \frac1m\sum_{J_b^*<n\le J_b^*+m} W_b^t(n)\delta_n
\]
have mass tending to one and satisfy \eqref{AP:E:eq:freqconv} and
\eqref{AP:E:eq:TV} along \emph{every} such choice of prefixes.
In detail, the proofs of \eqref{AP:E:eq:prefix} and
Lemma~\ref{AP:E:lem:fourier} apply on these intervals, because
the only use of the starting point in the geometric sums is
a phase, and
\[
          2^{O(u^8)}/\Delta_b=o(J_b^*/b).
\]
The infinite tail still costs $o(1)$ in phase since $n\le N_b$.
Use \eqref{AP:E:eq:translation} on the same interval, paying
$2h\|W_b^t\|_\infty/m=o(1)$ at the ends for each fixed $h$.
Proposition~\ref{AP:E:prop:nil} now gives identical limits, also for
the symbols in \eqref{AP:E:eq:basic}. Thus their signed sum divided
by $m$ tends to zero on all these prefixes.
If $m<J_b^*/b$, both unnormalized masses are $O(J_b^*/b)$
by positivity and the estimate at $\lceil J_b^*/b\rceil$.
This suffices with the ordinary denominator $J_b^*+m$.

At even endpoints the total absolute weight of the current
block is at most $(2+o(1))N_b$. Earlier complete blocks cost
$O(N_{b-1})$ in total by \eqref{AP:E:eq:Ngrowth}. The prefix bounds
give a bounded absolute Ces\`aro mean throughout, and the
weighted means of \eqref{AP:E:eq:basic} tend to zero, including
in the gaps since only the denominator increases. In contrast,
at even endpoints Lemma~\ref{AP:E:lem:detect} gives a weighted mean
of $A$ at least $1/50-1/1000-o(1)$, since each law has
mass $1+o(1)$ and $J_b^*/N_b\to0$. At odd endpoints the mean
tends to zero. This proves divergence.
\end{proof}

The bound on the absolute Ces\`aro means passes convergence to
uniform limits of the test sequences. Testing the weighted
double average against $\one_E$ therefore gives a negative
answer in the weighted special case of \cite[Problem 3]{AP:E:Fr}
with convention \eqref{AP:E:eq:basic}. The weights are signed
and need not be bounded. No statement here contradicts the bounded-weight
or positive-density convergence theorems discussed there.
\clearpage
\endgroup

\clearpage
\section{Formal statements, scope and attribution}\label{scope}
\subsection*{Formal verification}
The Lean 4 development is separate from the \TeX\ source.
We give the declarations and revisions for identification. The
formal files are not included in the repository deposit. The declarations
\texttt{Cyclic.Orders.normalized} and \texttt{Cyclic.Orders.optimal}
in \texttt{OrdersAll.lean} give the two cyclic upper estimates for
every $s\ge2$ and every positive $N$. The orbit in each formal
conclusion has least period $N$. The two existential statements do
not identify the orbits or the readouts with one another.
For the normalized estimate, the conventions for commutators
are related as follows.

The original declaration in \texttt{OrdersAll.lean} uses
$xyx^{-1}y^{-1}$, whereas this paper uses $[x,y]=x^{-1}y^{-1}xy$
(Definition~\ref{N:def:presented}). For the existential statement of
Theorem~\ref{N:thm:main} the two conventions are equivalent after a change
of basis. Replacing every basis vector $X_j$ by $-X_j$ replaces
$\gamma_j(t)$ by $\gamma_j(t)^{-1}$ and the ordered coordinates $\sigma$ by
$-\sigma$. It keeps the filtration, the lattice, the word and chain
metrics and the Lie rationality. The Lie structure constants change
sign. For the group commutators we switch conventions at the same time. For the new basis elements $\gamma'_i(1)=\gamma_i(1)^{-1}$,
\[
 \gamma'_i(1)^{-1}\gamma'_j(1)^{-1}\gamma'_i(1)\gamma'_j(1)=
 \gamma_i(1)\gamma_j(1)\gamma_i(1)^{-1}\gamma_j(1)^{-1},
\]
so the ordered coordinates of the commutators in our convention for the
new basis are minus those of the commutators in the Lean convention for
the old basis, and the unit bound transfers at no cost. Without this
change of sign, a basis that satisfies the unit commutator condition in
one convention need not satisfy it in the other. Where the formal
statement places the complex conjugate on the test function, replace $F$
by $\overline F$, which changes neither $\|F\|_\infty$ nor the Lipschitz
constants.

The declarations \texttt{minimum\_exponent} and
\texttt{minimum\_segment\_exponent} in the same namespace prove
the least exponent for the ordered models of the supplement. The
latter allows integer polynomial segments whose ordered coordinates
have degree bounded by the specified weights. Passing from a general
adapted presentation to these coordinates uses the coordinate theorem
and the weighted multiplication law. The lower example in the formal
proof uses sufficiently large primes, which suffice for the
exponent. The construction in Theorem~\ref{D:thm:dim} instead gives
the stated exact dimension for its own family and a limit over all
moduli.

The formal rank statement is
\texttt{Cyclic.Orders.Return.sparse\_rank}.
The sparse agreement declaration
\texttt{Cyclic.Orders.Agreement.sparse\_real} covers each fixed
$k,a,\ell\ge1$ for sufficiently large primes depending on these
parameters and the density threshold. The all-primes extension in
Corollary~\ref{N:cor:smallprimes} is a written argument.
The declaration \texttt{Cyclic.Orders.Coefficients.metric\_height}
treats stable integer-indexed cost balls. The box result at this
checkpoint has a polynomial generator count. The simultaneous
sharp generator count and retained anchors of
Theorem~\ref{R:thm:height} and the examples of
Theorem~\ref{R:thm:sharp} lie outside that check.

The two main declarations are in the supplement
\emph{Inverse theorems for cyclic Gowers norms}. Both appear in
\texttt{OrdersAll.lean} under \texttt{proofs/cyclic-orders} at revision
\begin{center}
\small\texttt{120e4091230a931d7b5a34fb20e93619a1490634}.
\end{center}
The development used Lean 4.33.1 and Mathlib \cite{Lean,Mathlib}.
The proof terms rooted at 214 selected declarations were exported
with \texttt{lean4export} and checked with Nanoda
\cite{LeanExport,Nanoda}. The checker accepted 94,998 declarations,
including dependencies, using only propositional extensionality,
classical choice and quotient soundness. A second check, at source revision
\begin{center}
\small\texttt{b283a5ec8bbcbac244434200066b13862479f995},
\end{center}
covers the change of conventions and formal counterparts of
Theorems~\ref{R:thm:main}, \ref{R:thm:height}, \ref{R:thm:metric}
and~\ref{R:thm:sharp}. Its 232 roots and their dependencies comprise
96,941 declarations, including much of the earlier development.
A separate Lean module, \texttt{OrdersIntervals.lean}, proves
\texttt{normalized\_interval}, \texttt{optimal\_interval} and
\texttt{minimum\_interval\_exponent} in \texttt{Cyclic.Orders}.
It uses the representatives $0,\ldots,N-1$ and the relative norm
in $C_{8N}$. The minimum concerns the ordered polynomial curves above.
The independence of the ambient modulus is explained in the text.
This module was checked by Lean separately from the two Nanoda
exports cited here.

The checks concern formal
statements and their proof terms. Informal deductions, the choice of
definitions and the correspondence with the printed results require
mathematical review.

\subsection*{Joint bounds through order four}
The following refinement comes from a later Lean development. It is
independent of the distinction between the two all-order conclusions
above. We record the statement and its formal dependencies here.
The proof of the fourth-order upper bound is in the formal supplement.

\medskip
\noindent\textbf{Joint estimate.}
Fix $s\in\{2,3,4\}$. Under the hypotheses of Theorem~\ref{N:thm:main},
one can choose its normalized test on a model of dimension at most
$C_s L^{s-2}$, where $L=\log_2(2/\delta)$. In particular, at $s=4$
the same degree-three model, orbit and function satisfy
\[
 d\le C L^2,\qquad \|F\|_\infty+\operatorname{Lip}(F)\le1,\qquad
 \left|\mathbb E_{x\in\mathbb Z/N\mathbb Z}
 f(x)F(g^x\Gamma)\right|\ge(\delta/2)^C .
\]
Both arithmetic heights are at most one and the orbit has least
period $N$. The estimate holds for both metrics. The exponent two
is optimal by Theorem~\ref{D:thm:dim}, which permits even the larger
class of tests with a finite Lipschitz bound depending on $\delta$.

In the namespace \texttt{Cyclic.Orders}, the declaration
\texttt{Joint.Arity.simultaneous\_small} in
\texttt{OrdersArityWitness.lean} gives the cyclic assertion.
At order four, \texttt{OrdersExactFour.lean} derives
\texttt{dyadic\_square} from the frequency graph construction and
the skew estimate. Applying \texttt{normalized\_paper\_of\_dyadic}
gives \texttt{normalized\_square\_paper} in the conventions used here.
The formal optimality assertion is
\texttt{minimum\_normalized\_exponent}.
The interval transfer applied to \texttt{combined\_four} gives
\texttt{normalized\_square\_interval}, with ambient orbit period
$8N$. These declarations postdate the two exports described above.
No higher-order joint estimate is assumed in either all-order proof.

A later export at revision
\begin{center}
\small\texttt{f11ab4f44c087c0d07c4880b345fedc7a1ec921b}
\end{center}
covers the interval declarations and the joint fourth-order result.
In particular it includes the two square bounds and the optimality
declaration identified above. Nanoda checked 4,094 selected declarations
together with their dependencies, 125,246 declarations in total, using
only the three axioms already listed. These counts overlap the earlier
checks. The dimension--correlation tradeoff, the shifted-prime
application and the ergodic counterexample are written proofs outside
this formalization.

\subsection*{Scope of the additional arguments}
The direct third-order upper bound and its interval transfer have
separate formal counterparts. The direct fourth-order argument
includes estimates with formal counterparts, among them the
intersection and metric compression estimates. The joint estimate
above comes from a different development. The polylogarithmic
exponent in Theorem~\ref{U4:thm:inverse} alone does not give that
estimate.
The bracket separation and the integer sumset reductions are also
outside the formal checks described here.
The integer convex progression conjecture and the general simultaneous
normalized sharp dimension problem remain open.

\subsection*{Acknowledgments}
The arguments depend on the work of many authors. In particular,
the comparison of frequency graphs with approximate polynomials and
the passage to periodic models are indebted to Manners. The
quantitative benchmarks of Leng, Sah and Sawhney and the work
of Green and Peluse on random subspaces inform two different aspects
of the problem. We have identified the particular results at their
points of use. The formal proof of weak polynomial Freiman--Ruzsa
over the integers uses the PFR collaboration's work \cite{PFRFormal},
organized by Ya\"el Dillies and Terence Tao.
The imported result uses the improved entropic estimate of
Liao \cite{Liao}. S\'ebastien Gou\"ezel sharpened the constants in the
formal integer estimate. We thank the contributors
to that project, Mathlib, Lean, \texttt{lean4export} and Nanoda for
making their work available.

\subsection*{AI USE DECLARATION}
Andrew Kean Gao directed the project, set its research questions and
quantitative targets, and organized the development and checks.
OpenAI GPT, Anthropic Claude and Google Gemini systems contributed
substantially to the mathematical ideas and proofs throughout this
article. This included the frequency selection, sampling and
normalization arguments in Sections~\ref{N:sec:freq}--\ref{N:sec:resolution},
the sparse agreement induction in
Sections~\ref{N:sec:propagation}--\ref{N:sec:sparse}, the lower examples in
Sections~\ref{D:sec:dimension}--\ref{D:sec:phase}, the compression and
cyclic transfer in Sections~\ref{S:sec:intro}--\ref{S:sec:cyclic}, and
the ordered rank, coefficient and supporting estimates in
Sections~\ref{R:sec:intro}--\ref{A:sec:network}.
The systems assisted with literature searches, exposition, internal
mathematical reviews, correction of earlier drafts and Lean
formalization. Claude Opus 5.5 drafted major parts of the exposition.
GPT models revised the arguments, supplied the extension in
Corollary~\ref{N:cor:smallprimes}, developed the interval corollary
and its Lean proof, and prepared this integrated text.
Generative systems also developed and checked the lattice examples,
the argument for sharp interval cutoffs, the integer sumset reductions,
the information estimates and the applications. The contribution
of these systems included proof construction and the drafting of
substantial portions of the manuscript.

\end{document}